\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,array,enumitem}
\usepackage[hmargin=30mm,vmargin=29mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{mathrsfs,booktabs,tabularx,adjustbox}
\usepackage[pagebackref,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Classification of compact hyper-K\"ahler manifolds},
  pdfauthor={Buer Baji},
  pdfkeywords={hyper-K\"ahler manifolds, Lagrangian fibrations, rational sections, monodromy}}
\bookmarksetup{depth=3}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)},leftmargin=*,itemsep=.18em,topsep=.3em}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\cO}{\mathcal O}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Kum}{Kum}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Gr}{Gr}

\allowdisplaybreaks
\newcommand{\displaybox}[1]{\[\adjustbox{max width=.995\linewidth}{$\displaystyle #1$}\]}
\newcommand{\related}[1]{\par\noindent{\small #1}\par}
\newcommand{\statementmark}[3]{\bookmark[level=#1,dest=theorem.\thetheorem]{#2 \thetheorem. #3}}
\newcommand{\proofmark}[3]{\hypertarget{proof-#2}{}\bookmark[level=#1,dest=proof-#2]{#3}}

\newcommand{\paperpart}[1]{\clearpage\part{#1}}

\title{Classification of compact hyper-K\"ahler manifolds}
\author{Buer Baji}
\address{Qiuzheng College, Tsinhua University}
\email{buerbajimath@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We show that every compact hyper-K\"ahler manifold with second Betti number at least $5$ is deformation equivalent to a Hilbert scheme of points on a K3 surface, a generalized Kummer variety or one of O'Grady's examples in dimensions six and ten.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}\label{sec:all-proof}
In this section, we state the main theorem, explain the two steps of its proof and discuss related work.

\subsection{Main result}
We work over $\CC$. A \emph{compact hyper-K\"ahler manifold} is a simply connected compact K\"ahler manifold $X$ such that $H^0(X,\Omega_X^2)=\CC\sigma$ for an everywhere nondegenerate holomorphic two-form $\sigma$. We also call $X$ \emph{irreducible holomorphic symplectic} (IHS). Write $2n=\dim X$ and $b_i(X)=\dim_{\QQ}H^i(X,\QQ)$.
Two compact complex manifolds are \emph{deformation equivalent} if they are connected by a finite chain of smooth proper holomorphic families over connected complex manifolds.

A K3 surface is a simply connected compact complex surface with trivial canonical bundle. For a smooth surface $S$ and $d\ge1$, let $S^{[d]}$ denote the Hilbert scheme of length-$d$ subschemes of $S$ and $S^{(d)}$ its $d$-th symmetric product. For an abelian surface $A$, put
\[
 \Kum_n(A)=(\Sigma\circ h)^{-1}(0),
 \qquad A^{[n+1]}\xrightarrow{h}A^{(n+1)}\xrightarrow{\Sigma}A,
\]
where $h$ is the Hilbert--Chow morphism and $\Sigma$ is addition.
We write $\mathrm{K3}^{[n]}$ and $\mathrm{Kum}^{[n]}$ for the deformation types of $S^{[n]}$ for a K3 surface $S$ and of $\Kum_n(A)$, respectively \cite{Bea83}. We write $\mathrm{OG6}$ and $\mathrm{OG10}$ for the deformation types of O'Grady's symplectic resolutions of moduli spaces of sheaves on an abelian surface and on a K3 surface, respectively \cite{OG03,OG99}.

\begin{theorem}\label{thm:main}
Let $X_0$ be a compact hyper-K\"ahler manifold of dimension $2n$ with $b_2(X_0)\ge5$.
If $n=1$, then $X_0$ is a K3 surface. If $n\ge2$, then exactly one of the following holds.
\begin{enumerate}
\item $X_0$ is of $\mathrm{K3}^{[n]}$-type.
\item $X_0$ is of $\mathrm{Kum}^{[n]}$-type.
\item $n=3$ and $X_0$ is of $\mathrm{OG6}$-type.
\item $n=5$ and $X_0$ is of $\mathrm{OG10}$-type.
\end{enumerate}
\end{theorem}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:thm:main}.}}\par

\subsection{Strategy of the proof}\label{sec:strategy}

For a $\ZZ$-module $M$ and a field $K$, put $M_K=M\otimes_{\ZZ}K$ and write $M_{\rm tors}$ for its torsion subgroup. Write $\Pic^0(X)$ for the identity component of the Picard group. Let $\NS(X)=\Pic(X)/\Pic^0(X)$ be the Néron--Severi group and $\rho(X)=\rk\NS(X)$ the Picard number. We denote the Beauville--Bogomolov form by $q$ and write $q(a)=q(a,a)$. We first take the primitive integral normalization. In a fibration we will rescale the form using the primitive polarization of a smooth fibre.

A \emph{Lagrangian fibration} on $X$ is a surjective morphism $f\colon X\to B$ with connected fibres onto a normal variety of dimension $n$ such that $\sigma|_{X_b}=0$ for a general fibre $X_b=f^{-1}(b)$. A \emph{rational section} of $f$ is a rational map $s\colon B\dashrightarrow X$ with $f\circ s=\mathrm{id}_B$ on its domain of definition. We call $s$ a \emph{section} if it is everywhere defined.

For $n=1$ the assertion follows from the definition and for $n=2$ from Proposition~\ref{prop:fourfold-type}. Suppose $n\ge3$. For a projective Lagrangian fibration $f\colon X\to B$, let $\eta$ be the generic point of $B$ and put $A_\eta=(\Pic^0_{X_\eta/\CC(B)})^\vee$. Since $X_{\overline\eta}$ is an abelian variety after the choice of an origin, the Albanese morphism identifies $X_\eta$ with a torsor under $A_\eta$. The obstruction to $X_\eta\simeq A_\eta$ as a torsor is the class
$[X_\eta]\in H^1(\CC(B),A_\eta)$.
Thus $[X_\eta]=0\iff X_\eta(\CC(B))\ne\varnothing\iff f\text{ admits a rational section}$. In Part~I we construct a deformation of $X_0$ with such a fibration and section (Theorem~\ref{st:main}). In Part~II we determine $A_\eta$ and hence the birational class of this deformation.

\subsubsection*{The periods of sections over a line}
The Beauville--Bogomolov form on $H^2(X_0,\ZZ)$ has signature $(3,b_2(X_0)-3)$. Since $b_2(X_0)\ge5$, it represents zero nontrivially by Meyer's theorem. We choose a primitive isotropic class and deform $X_0$ so that this class generates the Picard group and is nef up to sign. By the hyper-K\"ahler SYZ theorem \cite[Theorem~1.2]{EM26}, a positive multiple of the nef class defines a Lagrangian fibration. Deforming once more while preserving the fibration, we obtain a projective manifold $X$ of Picard number two with a Lagrangian fibration $f\colon X\to B=\PP^n$ (Lemma~\ref{st:choice}).

Let $U\subset B$ be the open set of smooth values, $\Delta=B\setminus U$ the reduced discriminant and $\Lambda$ the local system on $U$ with fibre $\Lambda_b=H_1(X_b,\ZZ)$. We also write $\Lambda$ for the fibre at a fixed base point of $U$. For a general line $C\subset B$, set $C^\circ=C\cap U$ and denote by $T_i$ the monodromy about $p_i\in C\setminus C^\circ$. By Lemma~\ref{per:origin}, $f^{-1}(C)\to C$ admits a differentiable section in the submersion locus. The differences of such sections up to homotopy are parametrized by
\[
 \mathcal P=\ker\left(H^1(C^\circ,\Lambda)\longrightarrow
 \bigoplus_i\frac{\Lambda/(T_i-1)\Lambda}{\mathrm{tors}}\right).
\]
The local torsion classes record the differences in the component groups of the singular fibres. Put $L=\mathcal P/\mathcal P_{\rm tors}$. We call the image in $L$ the \emph{free period} of the difference.

Let $\lambda$ be the primitive positive integral generator of the ray obtained by restricting K\"ahler classes to a smooth fibre. Via the identification $L_{\QQ}=\im(H^1_c(C^\circ,\Lambda_{\QQ})\to H^1(C^\circ,\Lambda_{\QQ}))$, the cup product of a compactly supported lift of the first argument with the second, followed by contraction with $\lambda$, gives a symmetric pairing $(\, ,\,)$ on $L_{\QQ}$. Let $T_{\QQ}\subset L_{\QQ}$ be the subspace fixed by monodromy as $C$ varies and put $W=T_{\QQ}^\perp$. The pairing is negative definite on $W$, so the monodromy on $W$ is finite (Proposition~\ref{per:saturation}). Let $\pr_W$ be orthogonal projection onto $W$. Put $J=\pr_W L$ and $J^\vee=\{v\in W:(v,J)\subseteq\ZZ\}$.

Choose a differentiable section as origin. For a loop with linear monodromy $g$, comparison of degrees against a relatively ample line bundle before and after transport gives the affine action $p\mapsto gp+(1-g)x$ on $L$, with $x\in W$ independent of the loop. Changing the origin by $p_0\in L$ replaces $x$ by $x-\pr_Wp_0$. Since $W$ has no nonzero invariant vector, $p$ is fixed if and only if $\pr_Wp=x$. Equivalently, a fixed free period exists if and only if the character
\[
 \delta\colon J^\vee\longrightarrow\QQ/\ZZ,\qquad
 v\longmapsto(x,v)\bmod\ZZ
\]
vanishes. Proposition~\ref{per:character} also computes $\delta$ directly from the torsor over $U$.

\subsubsection*{From a fixed period to a rational section}
Let $s$ represent a fixed free period. The obstruction to making $s$ holomorphic by translation is a class in $H^1(C,\Omega_B^1|_C)\simeq H^1(C,\Omega_C^1)$. Up to sign, it is represented by $s^*\sigma$. The number $z_s=\int_Cs^*\sigma$ is unchanged under transport. Thus, for a K\"ahler form $\omega_B$ representing $c_1(\cO_B(1))$, the single degenerate twistor deformation with form $\sigma-z_s f^*\omega_B$ kills the obstruction on every general line. The resulting manifold is projective, and the holomorphic representatives on each line differ by monodromy-invariant torsion translations (Lemma~\ref{jac:twist}).

Modulo these translations, evaluation at $b\in U$ gives a rational map from the space $\PP(T_bB)$ of lines through $b$ to a quotient of $X_b$. The quotient is a torsor under an abelian variety. The restriction of the map to a general line extends to $\PP^1$ and is therefore constant. Hence the map is constant. We obtain a rational section of the quotient fibration. The finite étale cover parametrizing its lifts over a dense open set splits on a general line intersected with this open set. By the Lefschetz theorem for complements it splits over the open set itself. This proves Proposition~\ref{jac:criterion}.

\subsubsection*{Vanishing of the character}
By Proposition~\ref{gn:line}, the discriminant has a nonlinear component and the monodromy on $W$ is absolutely irreducible. At a simple tangency, join the two coalescing punctures by an arc. A primitive moving vector carried along the arc gives opposite local entries and defines a class $a\in L\cap W$. Put $y=-(a,a)/2$. For the short arcs of one orbit, Proposition~\ref{per:character} gives $a/y\in J^\vee$ and $\delta(a/y)=0$. The orbit spans $W$ over $\QQ$. Its integral span $R$ is a simply laced root lattice for the form $-(\, ,\,)/y$. Writing $R^*$ for the dual in this normalization, we have $R\subset L\cap W\subset J\subset R^*$, $x\in R^*$.
It remains to show that the invariant class $x+J\in R^*/J$ vanishes. At an additive tangency the local monodromy may generate only a rotation of a root plane. Hence the argument must allow subgroups which do not contain all the root reflections.

Fix a very general $b\in U$ and let $A_b$ be the abelian variety acting on $X_b$. We call $P_b=\PP(T_bB)$, the space of lines through $b$, the \emph{star} of $b$. On a finite cover of $P_b$ trivializing $W$, each $v\in J^\vee$ gives a map to $A_b^\vee$ by evaluation of sections of the dual family. We call $\xi=\pr_Wp-x$ the label of a section of free period $p$. The set of labels is $-x+J$. For each orbit of labels, a single twistor deformation gives evaluations modulo invariant torsion (Lemma~\ref{jac:dual} and Proposition~\ref{jac:affine}). The intersection numbers of pulled-back polarizations bound the generic ranks of these maps (Proposition~\ref{jac:moments}).

Suppose $\delta\ne0$. Unimodularity excludes sums of $E_8$ factors. For $n\ge4$, cup products on the cover exclude repeated factors of rank at least two by Proposition~\ref{bl:high}. For $R=A_{p-1}$ with $p=3$ or $p\ge5$, let $e_1,\ldots,e_p$ be the standard basis of $\QQ^p$. The same proposition gives rank-one evaluations for the weights $e_i-p^{-1}\sum_j e_j$. For $n=3$ we also need the monodromy on the component groups and the integral period lattice to treat repeated factors and evaluations of rank two. The fixed locus estimates in Sections~\ref{hc:section} and~\ref{ch:order} restrict the possible torsion translations.

Rank-one evaluations give curves which, as $b$ varies, recover a surface with a linear system of hyperplane sections. In the ordinary permutation case, comparison with a pencil on this surface gives even squares on $J^\vee$ and forces $(x,v)\in\ZZ$ for all $v\in J^\vee$ (Proposition~\ref{sur:ordinaryresult}). In the signed case, sign reversal induces an involution on the surface. The varying part of the first cohomology of the fibres occurs in the anti-invariant cohomology of the curves. The restrictions on the double cover and its branch locus exclude a basis permuted up to sign with rank-one evaluations (Lemma~\ref{end:signed}). Section~\ref{ch:end} combines these arguments with the exceptional cases to prove $\delta=0$.

\subsubsection*{The numerical restrictions in Part~II}
We use the rational section to identify the generic fibre with its group of translations. We compactify this group over $B$ and deform the resulting fibration together with its section. We obtain a model with a regular section and Picard number two (Propositions~\ref{prop:section} and~\ref{prop:rank2}). The section singles out a component of multiplicity one over each prime divisor of $B$. Relative Picard number one then gives geometric integrality in codimension one (Lemma~\ref{lem:integral}).

Let $F$ be a smooth fibre of this model and set $\ell=f^*c_1(\cO_B(1))$. The elementary divisors $1=d_1\mid\cdots\mid d_n$ of $\lambda$ are determined by
\[
 H_1(F,\ZZ)^\vee/\lambda H_1(F,\ZZ)\simeq
 \bigoplus_{i=1}^n(\ZZ/d_i\ZZ)^2.
\]
Put $d=\prod_{i=1}^n d_i$. Normalize the Beauville--Bogomolov form $q$ by $\alpha|_F=q(\ell,\alpha)\lambda$. Let $u$ be the $q$-dual of a line in the section and set $h=-q(u)$. Define $t$ by writing the Riemann--Roch polynomial in $z=q(\alpha)/2$ as $P_X(z)=d(z^n+ntz^{n-1}+\cdots)/n!$.

Put $K=\ker(\lambda\colon F\to F^\vee)$. List the invariant factors of the groups $(T_i-1)K$, including factors of order one so that each puncture contributes $\rk(T_i-1)$ entries. Denote the resulting weights by $s_1,\ldots,s_N$. The intersection calculations over $C$ in Section~\ref{sec:heights} give
\[
           12h=\sum_{i=1}^N s_i,\qquad
           12t=\sum_{i=1}^N\frac{1}{s_i}.
\]
The group of rational sections is $K^{\pi_1(U)}$. The images of these sections are pairwise disjoint Lagrangian planes. Using the Looijenga--Lunts--Verbitsky action, we compare the average of their classes with $\sqrt{\mathrm{td}_X}$ in primitive middle cohomology. The resulting inequality of Proposition~\ref{prop:two-vectors} gives $N\le 12\sqrt{ht}\le 6(n+3)$. On this model the lattices $(T_i-1)\Lambda$ are saturated, so that $L$ is the free quotient of $H^1(C,j_*\Lambda)$ for $j\colon C^\circ\hookrightarrow C$. The presentation in Section~\ref{sec:parabolic} gives $\rk L=N-4n$. The fixed part has dimension $b_2(X)-2$, hence $\dim W=N-4n-b_2(X)+2$.

\subsubsection*{Sixfolds}
For $n=3$ we have $N\le36$. Write $(1,a,c)$ for the polarization type of $F$, where $a\mid c$. The local monodromies around the plane components of the discriminant exclude primes at least five from the weights. If some weight is divisible by three, the variable lattice splits into scaled copies of $A_2$. For the remaining mixed weights, evaluation of the corresponding triples has rank at most two. Sections~\ref{sec:mixed}--\ref{sec:mixedrank1} exclude ranks two and one, while the positive first moment excludes rank zero. For weights which are powers of two, the index congruences, the fixed loci of translations and the vanishing orders of theta functions leave $d=1$ or $4$. Write $A=X_\eta$ with origin given by the section. Theorem~\ref{thm:six} distinguishes the following cases.
\begin{enumerate}
\item For $(a,c)=(1,1)$, the principally polarized variety $A_{\overline{\CC(B)}}$ is the Jacobian of a curve of genus three. The divisor of the product of the even theta constants shows that the quadratic twist is trivial. The canonical quartics are plane sections of a single smooth quartic K3 surface. Their relative Jacobian gives $\mathrm{K3}^{[3]}$-type.
\item For $(a,c)=(1,4)$, write $K[2]$ for the two-torsion of the polarization kernel on $A$. The quotient $A/K[2]$ is principally polarized. Theta gradients recover the bitangents of a plane quartic and a distinguished plane in the two-torsion of its Jacobian. The resulting family is dominated by generalized Kummer systems.
\item For $(a,c)=(2,2)$, the dual abelian variety $A^\vee$ is the Prym variety of a double cover of a plane cubic branched at six points. The family of these data is dominated by deformations of O'Grady's sixfold preserving the fibration and its section.
\end{enumerate}
In (b) and (c) the reconstructed abelian variety specializes to $A$ over $\CC(B)$. Smoothness at the generic point of the special fibre gives multiplicity one. Since the section identifies $X_\eta$ with $A$, the corresponding component has function field $\CC(B)(A)=\CC(X)$. Lemma~\ref{lem:six-specialization} gives $\mathrm{Kum}^{[3]}$-type and $\mathrm{OG6}$-type, respectively.

\subsubsection*{Reconstruction in higher dimensions}
Suppose $n\ge4$. We repeat the construction of the root lattice $R\subset W$ for the fibration with a section. Fix a very general $b\in U$. Let $Y$ be the normalization of $\PP(T_bB)$ in the cover trivializing $W$ and $H$ the pullback of the hyperplane class. The trace formula of Lemma~\ref{lem:star-trace} expresses $H$ as a sum of $\dim W$ products of pairs of classes of degree one. Each product has square zero. Since $H^{n-1}\ne0$, we obtain $\dim W\ge n-1$.

The symplectic form and the polarization identify a line direction with a covector annihilating the tangent space to the evaluation image. Thus the incidence of directions and values is birational to the projectivized conormal variety of the image. Applying the point--line correspondence twice controls the cubic cup products of the pullbacks of one-forms. If $W$ is an orthogonal sum of nonzero rational subspaces permuted transitively by monodromy, the joint evaluation of a summand has rank one or $n-1$, and the latter can occur only for a single summand (Sections~\ref{sec:all-cubic}--\ref{sec:all-exceptions}).

The signed permutation case is excluded by Proposition~\ref{prop:signed-exclusion}. This also treats $D_4$ by Proposition~\ref{prop:exc-triality}. For factors of type $A$, the incidence argument of Sections~\ref{sec:all-Ablocks} and~\ref{sec:all-Atriples} leaves a single ordinary permutation representation on the subspace of coordinate sum zero. The rank-one evaluations recover a surface whose minimal model $S$ is a K3 surface or an abelian surface. Let $D$ be the generic curve of the resulting linear system on $S$. The constant part of its first cohomology comes from $S$, and the varying part has rank $2n$. The integral comparison in Section~\ref{sec:all-Acase} identifies the generic fibre over $\CC(B)$ with $\Pic^0(D)$ in the K3 case and with $\ker(\Pic^0(D)\to S)^0$ in the abelian case. Consequently $X$ is birational to a moduli space of sheaves on $S$ or to a fibre of its Albanese morphism. Put $H_S=[D]\in\NS(S)$. The sheaves of degree zero and rank one on $D$ have Mukai vector $v=(0,H_S,-H_S^2/2)$ on $S$. Relative Picard number one and terminality imply that $v$ is primitive. This gives the two infinite series in Theorem~\ref{thm:main} (Proposition~\ref{prop:ordinary-conclusion}).

\subsubsection*{The exceptional case}
For root systems of type $E_6,E_7,E_8$, intersection numbers on the evaluation covers, integral residues on pencils and specialization exclude nonprincipal polarizations. In the principal case Proposition~\ref{prop:exc-princ} leaves $(n,\dim W)=(4,7),(5,6)$ or $(5,8)$. In the Jacobian alternatives of Section~\ref{sec:all-Ecases}, a pencil of the recovered curves has $2n-2$ horizontal exceptional curves. Their differences span $W$ by irreducibility, giving $\dim W=2n-3$, incompatible with each of these pairs.

For $n=4$ the Schottky form forces the Jacobian case. For $n=5$ the rigidified theta bundle $\Theta$ satisfies $f_*\Theta\simeq\cO_B(3)$. The Euler sequence implies that the induced section of $\Theta\otimes f^*\cO_B(-3)$ vanishes to order at least three along the zero section. Having excluded hyperelliptic Jacobians, we recover a smooth cubic threefold as the projectivized tangent cone at the theta triple point. Its intermediate Jacobian is the fibre. The cubic terms define a section of $\Sym^3 T_{\PP^5}\otimes\cO_{\PP^5}(-3)$. By the Euler sequence these cubics are hyperplane sections of a single cubic fourfold in $(\PP^5)^\vee$. Descent over $\CC(B)$ and specialization of the Laza--Saccà--Voisin compactification \cite{LSV17} give $\mathrm{OG10}$-type, even when the ambient cubic is singular (Proposition~\ref{prop:exc-cubic}). Then $b_2(X)=24$ and the equality $b_2(X)=30-\dim W$ forces $R$ to be of type $E_6$ (Proposition~\ref{prop:exc-E}).

\subsection{Related work}\label{sec:related-work}

\subsubsection*{The classification of fourfolds}
Let $X$ be a compact hyper-K\"ahler fourfold. By Guan \cite{Gua01}, $3\le b_2(X)\le8$ or $b_2(X)=23$. Debarre, Huybrechts, Macrì and Voisin \cite[Theorem~1.5 and Corollary~1.6]{DHMV24} proved that $X$ is of $\mathrm{K3}^{[2]}$-type if there exist $\ell,m\in H^2(X,\ZZ)$ with $\int_X\ell^4=0$ and $\int_X\ell^2m^2=2$. This settles O'Grady's conjecture on numerical Hilbert squares.

For $b_2(X)\ge5$, the proof in \cite{Baj26a} recovers a K3 surface or an abelian surface from a Lagrangian fibration after deformation. The corresponding fibre polarizations have types $(1,1)$ and $(1,3)$, respectively. By \cite[Theorem~1.1]{Baj26b}, every compact hyper-K\"ahler fourfold satisfies $b_2(X)\ge5+b_3(X)/4$. Combining these results gives the fourfold classification \cite[Corollary~1.2]{Baj26b}.

\subsubsection*{Lagrangian fibrations}
Sawon \cite{Saw16} and Kamenova \cite{Kam16} obtained finiteness results for Lagrangian fibrations over $\PP^n$ under additional hypotheses. In fixed dimension, Engel, Filipazzi, Greer, Mauri and Svaldi \cite[Theorem~B and Corollary~4.19]{EFGMS25} proved that primitive symplectic varieties admitting a Lagrangian fibration lie in finitely many locally trivial deformation classes. If the fibration admits a rational section, the total spaces are birationally bounded. Combining the finiteness result with their proof of the hyper-K\"ahler SYZ conjecture, Engel and Mauri \cite[Corollary~1.3]{EM26} obtained finiteness up to deformation for compact hyper-K\"ahler manifolds of fixed dimension with $b_2\ge5$. Theorem~\ref{thm:main} determines these deformation types.

Let $f\colon X\to B$ be a Lagrangian fibration on a compact hyper-K\"ahler manifold of dimension $2n$. If $B$ is smooth, Hwang \cite{Hwa08} proved $B\simeq\PP^n$ for projective $X$ and Greb and Lehn \cite{GL14} extended this to the K\"ahler case. For projective fourfolds, Huybrechts and Xu \cite{HX22} settled the case of a normal base using the results of Ou \cite{Ou19}. Z.~Liu \cite[Theorem~1.2]{Liu26} proved that $B\simeq\PP^n$ whenever $B$ has quotient singularities. For the projective fibrations in Sections~\ref{ch:start} and~\ref{sec:all-action} we use \cite[Theorem~1.1]{OAI26}, which allows an arbitrary normal base.

\subsubsection*{Moduli of sheaves and symplectic compactifications}
Let $X$ be a compact hyper-K\"ahler manifold of dimension $2n$. O'Grady \cite[Definition~1.1]{OG22} calls a torsion-free sheaf $E$ on $X$ \emph{modular} if $\alpha\mapsto\int_X\Delta(E)\alpha^{2n-2}$ is proportional to the $(n-1)$-st power of the Beauville--Bogomolov form, where $\Delta(E)=2\rk(E)c_2(E)-(\rk(E)-1)c_1(E)^2$. Put $\mathrm{HT}^2(X)=\bigoplus_{p+q=2}H^q(X,\bigwedge^p T_X)$ and $v(E)=\operatorname{ch}(E)\sqrt{\mathrm{td}_X}$. Following the characterization of Beckmann \cite[Theorem~1.2]{Bec25}, we call $E$ \emph{atomic} if the cohomological obstruction map $\mathrm{HT}^2(X)\to H^*(X,\CC)$, $\xi\mapsto\xi\mathbin{\lrcorner}v(E)$, has rank one. Every torsion-free atomic sheaf is modular. Guo and Z.~Liu \cite{GL25} constructed immersed atomic Lagrangians in Bridgeland moduli spaces associated with Gushel--Mukai varieties. For $n=a^2+b^2+1$ with $a,b$ coprime, they obtained non-rigid stable atomic twisted bundles on every manifold of $\mathrm{K3}^{[n]}$-type.

Markman \cite[\S~7.4]{Mar24} proposed to compactify the relative Picard fibrations of families of Lagrangian submanifolds by irreducible symplectic varieties. Let $Y$ be a general cubic fourfold and let $F(Y)$ be its variety of lines. The Fano surfaces of lines on the smooth hyperplane sections of $Y$ are Lagrangian in $F(Y)$. Bottini \cite[Theorems~1.1 and~1.2]{Bot24} identified the closure of their relative $\Pic^0$ in a moduli space of sheaves on $F(Y)$ with the compactification of Laza, Saccà and Voisin \cite{LSV17}. He also realized manifolds of $\mathrm{OG10}$-type as connected components of moduli spaces of stable bundles on fourfolds of $\mathrm{K3}^{[2]}$-type.

For cubic fivefolds containing $Y$ as a hyperplane section, Y.~Liu, Z.~Liu and Xu \cite[Theorem~1.2 and Remark~1.3]{LLX25} compactified the relative intermediate Jacobian fibration by a $\QQ$-factorial terminal irreducible symplectic variety with $b_2\ge24$. The base $\PP(1^{15},2^6,3)$ has nontrivial quotient singularities. Hence the total space is singular by \cite[Theorem~1.2]{Liu26}, as also observed by Kollár \cite[footnote~2 of the revised version]{LLX25}.

\paperpart{Deformation to a Lagrangian fibration with a rational section}

\section{The choice of a Lagrangian fibration}\label{ch:start}
In this section, we state the deformation theorem and choose the period and divisibility of the isotropic class defining the fibration. Let $X_0$ be as in Theorem~\ref{thm:main}. Put $2n=\dim X_0$ and $r=b_2(X_0)$.

\begin{theorem}\leavevmode\label{st:main}%
\statementmark{2}{Theorem}{Rational sections after deformation}
Let $X_0$ be a compact hyper-K\"ahler manifold of dimension $2n$. Suppose $b_2(X_0)\ge5$. Then $X_0$ is deformation equivalent to a projective hyper-K\"ahler manifold $X'$ admitting a Lagrangian fibration $f'\colon X'\to\PP^n$ with a rational section.
\end{theorem}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:st:main}.}}\par

\begin{lemma}\leavevmode\label{st:low}%
\statementmark{2}{Lemma}{Surfaces and fourfolds}
If $n\le2$, then a deformation of $X_0$ admits a projective Lagrangian fibration over $\PP^n$ with a section.
\end{lemma}
\begin{proof}
For $n=1$ use deformation equivalence of K3 surfaces. For $n=2$ apply \cite[Theorem~1.1]{Baj26a}, using $r\ge5$. Thus it suffices to treat $S^{[n]}$ for a K3 surface $S$ and $\Kum_n(A)$ for an abelian surface $A$. For the first take a projective elliptic K3 surface $S\to\PP^1$ with a section. The morphism $S^{[n]}\to(\PP^1)^{(n)}\simeq\PP^n$ induced by Hilbert--Chow has a section given by subschemes on the section curve. For the second take $A=E\times E'$ for elliptic curves $E,E'$. Projection to $E$ induces
$\Kum_n(A)\longrightarrow |(n+1)0_E|\simeq\PP^n$.
Subschemes on $E\times\{0_{E'}\}$ give a section. In the second construction the general fibre is a fibre of the addition morphism $(E')^{n+1}\to E'$, hence isomorphic to $(E')^n$. In the first it is a product of elliptic curves. Thus the fibres are connected by Stein factorization, and Matsushita's theorem applies.
\end{proof}

We henceforth assume $n\ge3$. For a prime $p$ write $v_p$ for the valuation with $v_p(p)=1$. Let $Q$ be the primitive integral Beauville--Bogomolov form on $H^2(X_0,\ZZ)$, with positive index three. A primitive isotropic vector will be called of minimal divisibility if at every prime $p$ the valuation of its pairing ideal is minimal among primitive isotropic vectors over $\ZZ_p$. An integral vector $e$ is characteristic if $Q(e,v)\equiv Q(v,v)\bmod2$ for all integral $v$.

\begin{lemma}\leavevmode\label{st:choice}%
\statementmark{2}{Lemma}{The period and the divisibility of the isotropic class}
There is a projective deformation $X$ with a Lagrangian fibration $f\colon X\to B=\PP^n$ such that
\begin{enumerate}
\item the primitive generator of the ray of $\ell=c_1(f^*\cO_B(1))$ has minimal divisibility and is noncharacteristic when $Q$ is odd unimodular at two,
\item $\rho(X)=2$ and $\End_{\rm Hdg}(\NS(X)_{\QQ}^\perp)=\QQ$.
\end{enumerate}
At finitely many primes we may prescribe nonempty open sets on the local isotropic quadrics, provided each contains a line satisfying the conditions in \textup{(a)} at that prime. For the resulting rank-two Néron--Severi group we may take the period outside any prescribed countable union of local analytic subvarieties of positive codimension in its period domain.
\end{lemma}
\begin{proof}
Meyer's theorem applies since $Q$ is indefinite of rank $r\ge5$. Projection from a rational isotropic point identifies dense opens of the smooth projective quadric and projective space. The complement of a proper closed subvariety in the smooth quadric is dense in the $p$-adic topology at every $p$. Weak approximation in projective space therefore gives weak approximation on the quadric. On a chart with one coordinate a unit, normalize this coordinate to one. For a primitive generator $a$ of the line,
\[
 0\le v_p\bigl(Q(a,H^2(X_0,\ZZ_p))\bigr)\le v_p(\det Q),
\]
by multiplication by the adjugate of the Gram matrix. Thus the minimum condition is open and automatic outside finitely many primes. We check compatibility with the extra requirement at two. In the odd unimodular case diagonalize the lattice over $\ZZ_2$. Choose two entries of opposite residue modulo four, or four of equal residue if all agree. Put odd coordinates on them and correct the sum modulo eight by a coordinate zero or two on one remaining entry. The congruence lifts by solving for an odd coordinate, since a unit congruent to one modulo eight is a square. The last coordinate used for the correction is even, whereas a characteristic vector in this diagonal lattice has every coordinate odd. The odd coordinates give unit pairing ideal. The condition is open on the isotropic quadric. Hence the required rational line exists. Take its primitive integral generator $e$ up to sign.

By surjectivity of the period map take a very general period in $e^\perp$. The quotient $e^\perp_{\RR}/\RR e$ has signature $(2,r-4)$. Its positive planes span it, and their lifts vary freely by maps to $\RR e$. Hence the only rational vectors orthogonal to every lifted plane are in $\QQ e$. Avoiding the other rational hyperplanes gives $\NS=\ZZ e$. There are no negative classes of type $(1,1)$ in the lattice. By the K\"ahler cone theorem one sign of $e$ is nef. Engel--Mauri \cite[Theorem~1.2]{EM26} gives a Lagrangian fibration defined by a positive multiple of this class. Apply Matsushita \cite[Corollary~1.3]{Mat16} to the pullback of a very ample bundle on the base. Near this period the fibration persists on the Hodge locus of $e$.

Let $\Pi_0\subset e^\perp_{\RR}$ be the oriented positive plane of this period. Choose a rational vector $v$ close to a real $(1,1)$-class pairing nontrivially with $e$, for instance a K\"ahler class. Then $Q(e,v)\ne0$ and the map on $\Pi_0$ given by
\[
a\longmapsto a-\frac{Q(a,v)}{Q(e,v)}e
\]
is an isometry onto a plane in $\langle e,v\rangle^\perp_{\RR}$ arbitrarily close to $\Pi_0$. Local Torelli thus realizes the additional Hodge condition inside the neighbourhood where the fibration persists. Since $\langle e,v\rangle$ has signature $(1,1)$, its integral lattice contains a positive class, and the projectivity criterion applies. Take a very general period in the intersection. Its only rational classes of type $(1,1)$ are in this span. For each nonscalar rational endomorphism of its orthogonal complement the eigenlines lie in a finite union of proper linear subspaces. The period quadric is irreducible and spans the ambient space since $r-2\ge3$. The union of these loci, the additional rational hyperplane sections and the prescribed local analytic subvarieties has measure zero. Choose the period in its complement. Use Stein factorization. The base is normal and projective. By Matsushita the map is equidimensional with Lagrangian fibre components. Thus \cite[Theorem~1.1]{OAI26} gives $B\simeq\PP^n$. Flatness follows by miracle flatness.
\end{proof}

\begin{lemma}\leavevmode\label{st:prime}%
\statementmark{2}{Lemma}{Divisorial fibres and the primitive hyperplane class}
The following assertions hold.
\begin{enumerate}
\item For every prime divisor $D\subset B$, $f^*D$ is reduced and irreducible. At a general point of $D$ the geometric components of the fibre have multiplicity one and are permuted transitively.
\item The class $\ell$ is primitive.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $Z$ be a component of $f^*D$. Its class restricts to zero on a general fibre. On $\NS(X)_{\QQ}$ the restriction has rank one since it kills $\ell$ and is nonzero on an ample class. Thus $[Z]\in\QQ\ell$. Intersect the inverse image of a general line with $n-1$ general very ample divisors. Successive Bertini theorems give a smooth surface over the line with connected general fibre and hence connected fibres by Stein factorization. The restriction of $Z$ has square zero since its class is proportional to the fibre class. The intersection matrices on the distinct fibres are negative semidefinite, each with kernel spanned by the scheme fibre. Since distinct fibres are disjoint, each contribution to the square is zero. Thus the restriction is a sum of multiples of whole fibres. Each component dominates $D$ by equidimensionality. Two such components meet over a general point of $D$ in dimension at most $n-1$. The $n-1$ cuts therefore leave no common curve, whereas ampleness gives a nonempty curve on each component. This contradicts proportionality to the whole fibre. By the no-multiple-fibre theorem of Kim--Oguiso--Shinder \cite[Theorem~1.1]{KOS26}, the coefficient of $Z$ is one. A Cartier divisor on the smooth total space has no embedded components, so this also gives reducedness. The assertions on geometric components follow by generic smoothness at their generic points and irreducibility over the function field of $D$.

By \cite[Theorem~3.4 and Remark~3.5]{KOS26}, $f^*\Pic(B)=\ZZ[f^*\cO_B(1)]$ is primitive in $\Pic(X)$. Since $H^1(X,\cO_X)=0$, the exponential sequence identifies $\Pic(X)$ with $\ker(H^2(X,\ZZ)\to H^2(X,\cO_X))$. This kernel is saturated. Thus $\ell$ is primitive in $H^2(X,\ZZ)$.
\end{proof}

Put $X_b=f^{-1}(b)$ and let $U\subset B$ be the locus of smooth values. Write $\Lambda$ for the local system with stalk $H_1(X_b,\ZZ)$ on $U$, and $V=\Lambda_{\QQ}$. At a fixed base point we use the same symbols for the stalks and put $\Pi=\im(\pi_1(U)\to\Aut(\Lambda))$. The translation abelian scheme over $U$ is denoted by $A$. By the global invariant cycle theorem \cite[Théorème~4.1.1(ii)]{Del71}, $V^\Pi=0$, and the fixed subspace of $\bigwedge^2 V^*$ is the image of $H^2(X,\QQ)$. It has dimension one. Indeed let $a\in\ell^\perp_\RR$ and let $\beta$ be ample. The restriction of $a$ has type $(1,1)$ since the fibre is Lagrangian. In the polarization of Fujiki's relation \cite{Fuj87} for
\[
 \int_X a\beta^{n-1}\ell^n,\qquad \int_X a^2\beta^{n-2}\ell^n
\]
every nonzero term would have to pair the $n$ copies of $\ell$ with distinct copies of $\beta$. Both integrals vanish. The first makes the restriction primitive relative to $\beta|_{X_b}$ and the second makes it zero by Hodge--Riemann. The restriction of $\beta$ itself is nonzero.

Let $\lambda$ be the primitive integral polarization on this ray. In Hodge-theoretic formulas we give $V$ weight one, i.e. we use $H_1(X_b,\QQ)(-1)$, identified with $H^1(X_b,\QQ)$ by $\lambda$. Write $1=d_1\mid d_2\mid\cdots\mid d_n$ for its elementary divisors and $d=\prod_i d_i$. Since the two nonzero linear forms giving the fibre coefficient and $Q(\,\cdot\,,\ell)$ have the same kernel, one can normalize the rational Beauville--Bogomolov form $q$ by $u|_{X_b}=q(u,\ell)\lambda$, and let $\mu$ be the positive generator of $q(H^2(X,\ZZ),\ell)$. We write $q(u)=q(u,u)$. Let $P_X$ be the Riemann--Roch polynomial normalized by $\chi(X,M)=P_X(q(c_1(M))/2)$ for $M\in\Pic(X)$. Define $t$ by the coefficient of $z^{n-1}$ below. Then
\[
 \int_X u^{2n}=\frac{(2n)!d}{2^n n!}q(u)^n,\qquad
 P_X(z)=\frac{d}{n!}(z^n+ntz^{n-1})+\cdots+n+1.
\]
Indeed compare the coefficients of the $n$-th power of $\ell$ by using $\int_{X_b}\lambda^n=n!d$. Hirzebruch--Riemann--Roch, or the index of the Dolbeault operator with a smooth line bundle, gives $P_X(q(u)/2)\in\ZZ$ for every integral class.

Write $\Lambda^\#$ for the dual under $\lambda$, $K=\Lambda^\#/\Lambda$, $G_o=(V/\Lambda)^\Pi$, $k=|G_o|$. For a finite generating set $T_i$ of the monodromy group, the map $v\mapsto((T_i-1)v)_i$ is injective over $\QQ$ since $V^\Pi=0$. Thus the inverse image of $\bigoplus_i\Lambda$ is a lattice containing $\Lambda$ with finite index. Its quotient by $\Lambda$ is $G_o$, proving finiteness.

\section{Local periods and the action on a singular fibre}\label{ch:local}

We prove the radial period comparison, the local monodromy estimates and the primitivity of simultaneous nodal periods without assuming a section. We retain the notation of Section~\ref{ch:start}. Write $\sigma$ for the symplectic form on $X$.

\subsection{The group of translations}

\begin{lemma}\leavevmode\label{geo:group}%
\statementmark{3}{Lemma}{The translation group scheme}
Let $f\colon X\to B=\PP^n$ be a projective Lagrangian fibration, $U\subset B$ its open set of smooth values and $X^{\rm sm}=\{p\in X:\rk df_p=n\}$. There exists a smooth commutative quasi-projective group scheme $\mathcal G\to B$ acting on $X$ over $B$ with the following properties.
\begin{enumerate}
\item $\mathcal G|_U=\Aut^0_U(X_U)$ and $\Lie(\mathcal G/B)\simeq\Omega_B^1$.
\item For every étale or analytic local section $s\colon B'\to X^{\rm sm}$, the orbit map $\mathcal G|_{B'}\to X|_{B'}$, $g\mapsto g\cdot s$, is an open immersion.
\item The stabilizer of each geometric point of $X$ is affine.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathcal T_U$ be the group of translations of the smooth fibres. Each smooth fibre has trivial tangent bundle by symplectic contraction and is projective, hence is an abelian variety after a choice of origin. Choosing the origin étale locally makes the smooth family an abelian scheme. A change of origin conjugates its translations by a translation, so the group and its action descend. The graph construction realizes it as a closed subvariety of the relative Hilbert scheme over $U$, since its map to the automorphism scheme is the inclusion of the identity component over the smooth family and it is proper there.

Take the reduced closure of these graphs in the relative Hilbert scheme of $X\times_B X$. Retain the open of graphs of automorphisms and denote this closure in the relative automorphism scheme by $D$. It is irreducible of dimension $2n$ and quasi-projective. Let $\widetilde D\to D$ be the normalization and $\mathcal G\subset\widetilde D$ the open of smoothness over $B$. We first show that $\mathcal G\to B$ admits a section lifting the identity.

Locally take coordinates $b_i$ on the base, and form the vertical vector fields $v_i$ by contraction of the symplectic form with the requirement $\iota_{v_i}\sigma=f^*db_i$. They are vertical and commute on all of the preimage by the Lagrangian property and density. They give a holomorphic map from a neighbourhood of zero in the cotangent bundle into the analytification of $D$ by flowing and taking graphs. Indeed the flows exist uniformly near any given fibre by properness, preserve the morphism, and act on the open of smooth fibres by translations. Their graphs are flat over the parameter space by flatness of $f$. The analytic family of graphs defines a holomorphic map to the Hilbert scheme by the projective Hilbert--Douady comparison. It lands in the closure by density.

For $0\ne a\in T_b^*B$ the corresponding derivation on the scheme fibre is nonzero. Otherwise, putting $t=\sum a_i(b_i-b_i(b))$, the differential of $f^*t$ would belong to $I_{X_b}\Omega_X^1$ locally at every point of the fibre. In fact the vanishing derivation sends every local function into $I_{X_b}$, and contraction by the symplectic form is invertible. Take a smooth base curve through $b$ transverse to $t=0$, and an arc above it with nonconstant base parameter of order $h>0$. Such an arc is obtained by normalizing a curve in the inverse image dominating the base curve, using general projective cuts and properness. Pulled back to this arc, $I_{X_b}$ has order $h$, whereas the derivative of $f^*t$ has order $h-1$, a contradiction.

The differential of the graph map is therefore injective in the fibre directions (the tangent space of the automorphism scheme at the identity is the space of derivations), and is injective in total since it lies over $B$. The analytic rank theorem after a local embedding into a smooth space identifies its image germ with a smooth $2n$-dimensional analytic branch of $D$. Indeed $D$ is pure dimensional and this closed smooth subgerm has full dimension. The normalization separates the irreducible branches and restricts to an isomorphism on this one. Compatibility of normalization with analytification gives a lift to the smooth-over-$B$ open $\mathcal G$ near the zero section, and these lifts agree by density over $U$. In particular the identity lifts on all of $B$. The graph of the lift is compact in a projective completion of $B\times\widetilde D$. It is algebraic by Chow's theorem.

We next construct the group law. Composition from $\mathcal G\times_B \mathcal G$ lands in $D$ by density and lifts to the normalization by normality and dominance. Each of the smooth source spaces used this way has dense inverse image of $U$ (smooth maps are open), and this inverse image is irreducible. Fix two points over $b$. The second point lies on a local analytic section of $\mathcal G$ since $\mathcal G$ is smooth over $B$. Translation by the corresponding family of automorphisms gives a local isomorphism of $D$ with itself by composition and inversion, again by density over $U$. It lifts to the normalization, preserving smoothness over $B$. This lift agrees with the restriction of the lifted multiplication, by equality over $U$ and density. Consequently multiplication has image in $\mathcal G$, and inversion does as well. All group identities follow by density. The differential of the local graph map at zero identifies the Lie bundle with $\Omega^1_B$. It depends only on the base covector, so the local identifications agree. They are algebraic by GAGA on $B$.

Let $s$ be an étale local section in $X^{\rm sm}$. The Hamiltonian fields span the vertical tangent there. The orbit map is consequently étale, by translating back to the identity. Over the smooth values the orbit map is an isomorphism. The target is smooth and the map is separated and quasi-finite, so Zariski's main theorem gives an open immersion. Analytically, two distinct local inverse branches at one point would give two inverse branches over nearby smooth values as well. This proves the same conclusion for a local analytic section.

The point stabilizers are affine, including on reducible or nonreduced fibres. Indeed for the identity component of a stabilizer consider its connected anti-affine subgroup in Rosenlicht's decomposition. At any point fixed by this subgroup its actions on the finite jets of the scheme fibre are trivial, since the jet automorphism groups are affine. Each element thus acts trivially on the local ring by Krull intersection. The coherent ideal of its equalizer with the identity therefore vanishes near the point, so it fixes every point of every irreducible component through that point. Applying this to all elements and propagating through component intersections by connectedness shows that the subgroup fixes all points. The same jet argument at each point now shows that it acts trivially on the entire scheme fibre. The kernel of this action is finite since the group maps to the fibre automorphism scheme by a restriction of the finite graph normalization. The connected anti-affine subgroup is therefore trivial, proving affineness by Rosenlicht's theorem and finiteness of the component group.
\end{proof}
\related{For the construction of the group action in the K\"ahler case, see \cite[Sections~3.4--3.8]{dCKS26}.}

In particular the identity component $\mathcal G_b^0$ acts transitively on each connected component of the submersion locus of $X_b$. Each orbit is open there. At an ordinary point of a divisorial degeneration we use the transverse models and the calculation of the integral period lattice in Lemma~\ref{per:models}. There is an étale local section through a point of a multiplicity-one component. On the connected orbit of this section the group is the usual identity group of the transverse model. Indeed the orbit map identifies both with the same smooth connected open and the laws agree by density over the punctured disc.

\subsection{Radial monodromy}

Fix a smooth locally closed subvariety $Z\subset B$ of codimension $c\ge1$ and a general point $b\in Z$. For a sufficiently small ball $D_b$ about $b$ put $\Gamma_b=\im(\pi_1(D_b\cap U)\to\Pi)$. Let $M$ be the monodromy of a general radial disc and put $V_b=(M-1)V$. Set $R_b=V_b\cap V_b^\perp$, taking orthogonals with respect to $\lambda$. Here a radial disc is the image of a disc transverse to the exceptional divisor of $\operatorname{Bl}_Z B$ at a general point over $b$, using $Z$ itself when $c=1$. We identify the local systems by transport to a common base point. The connected affine part of $\mathcal G_b^0$ is of the form $F_b=\mathbf G_a^u\times\mathbf G_m^v$.

\begin{proposition}\leavevmode\label{geo:movrank}%
\statementmark{3}{Proposition}{Radial monodromy and its moving part}
Specialization of period covectors identifies the following lattices and gives the following dimension bounds.
\begin{enumerate}
\item $\Lambda^M=\Lambda^{\Gamma_b}=\ker(\exp_b\colon T_b^*B\to\mathcal G_b^0)$.
\item $V_b=\sum_{\gamma\in\Gamma_b}(\gamma-1)V$, $\dim V_b=2u+v$, $u+v\le c$.
\item $\dim V_b+\dim R_b\le2c$. The group $\Gamma_b$ fixes $R_b$ pointwise and $M-1$ is invertible on $V_b/R_b$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a locally flat cycle $\gamma$ let $\xi_\gamma$ be the corresponding period in $\Lie(\mathcal G/B)=\Omega_B^1$ on the smooth open. It is the unique element of the exponential kernel whose straight segment from zero exponentiates to the loop class $\gamma$. It is closed, since up to sign it is the integral of $\sigma$ along a locally varying family of loops representing $\gamma$ and $d\sigma=0$. Extend $\gamma\mapsto\xi_\gamma$ to $V$ by $\QQ$-linearity. Use local coordinates $s_1,\ldots,s_c,z_1,\ldots,z_{n-c}$ with $Z=(s_1=\cdots=s_c=0)$, and put $s_c=r,\ s_i=rq_i$ for $i<c$. Put $L_r=1+|\log|r||$. On each sector of a general transverse disc with bounded argument of $r$, we claim that there are $\epsilon>0$ and $N\ge0$ such that
\begin{equation}\label{eq:all-radonhigher-R}
 \begin{aligned}
 \xi_\gamma(r\partial_r),\ \xi_\gamma(\partial_{q_i})&=O(|r|^\epsilon L_r^N),\\
 \xi_\gamma(\partial_{z_j})&=O(L_r^N).
 \end{aligned}
\end{equation}

To see this, resolve the main pullback family over the blown-up base and the inverse image of $r=0$. By generic smoothness of the strata over the exceptional divisor, around the chosen general fibre the variables $q,z$ lift to independent coordinates on every stratum of this normal crossings divisor. Locally $r$ is a monomial in the remaining divisor parameters, with a unit absorbed into one of them. The displayed logarithmic base fields have logarithmic lifts, using an Euler field divided by the relevant multiplicity for $r\partial_r$. Contract the pulled-back holomorphic symplectic form with these lifts to obtain relative logarithmic one-forms. Differences on overlaps vanish in the relative bundle by the Lagrangian condition on the smooth open. The forms are relatively closed there and hence throughout, since the relative logarithmic bundles in this chart are locally free.

The forms for $r\partial_r,\partial_{q_i}$ vanish along every reduced central component. At its general point these lifts and the vertical logarithmic fields map tangentially to one original fibre, since the radial and angular directions collapse with $z$ fixed. The symplectic form restricts to zero on any subvariety of a Lagrangian fibre. For a subvariety in a singular locus one can take a dominating generically finite lift to a resolution of a containing fibre component. This proves the vanishing in the logarithmic bundle by evaluating against the generating relative logarithmic fields. Restrict to the radial disc and apply semistable reduction dominating this model after $r=t^e$. Pullbacks of the relative logarithmic forms are still logarithmic. On the semistable model the images of the first set of forms vanish on the reduced central fibre. Its ideal is $(t)$, so these images are divisible by $t$ in the locally free relative logarithmic cotangent sheaf. Their quotients are relatively closed by restriction to $t\ne0$ and torsion-freeness. The semistable family is projective over the disc, with smooth total space, simple normal crossings central fibre and locally free relative logarithmic cotangent sheaf. By \cite[Lemma~4.3]{FF25}, its first relative logarithmic de Rham cohomology is the canonical extension. In a flat frame on a sector the change of frame from a canonical frame is a polynomial in $\log t$, since the logarithm of unipotent monodromy is nilpotent. The periods of the logarithmic forms, including the quotients by $t$, are therefore $O((1+|\log|t||)^N)$. This gives \eqref{eq:all-radonhigher-R} with $\epsilon=1/e$.

Since $r\partial_{s_i}=\partial_{q_i}$ for $i<c$ and $r\partial_{s_c}=r\partial_r-\sum_{i<c}q_i\partial_{q_i}$, all coefficients in the original $ds,dz$ coframe are $o(|r|^{-1})$. For an $M$-invariant cycle they extend holomorphically on a blowup chart. Indeed work near a general point of the exceptional divisor away from the strict transform of the discriminant. Each coefficient $a(r,q,z)$ of an invariant period is single-valued there for $r\ne0$. For $h\ge1$ its coefficient of $r^{-h}$ is $(2\pi i)^{-1}\int_{|r|=\rho}r^{h-1}a(r,q,z)\,dr$. This is holomorphic in $(q,z)$ and tends to zero as $\rho\to0$ on general transverse discs, hence vanishes identically.

The limit belongs to $\ker\exp_b$ by continuity in the smooth group of Lemma~\ref{geo:group}. Conversely each element of this discrete kernel extends uniquely to a holomorphic solution of $\exp(\xi)=1$ near $b$, by the implicit function theorem for the relative exponential. Its vertical differential at any period is identified by translation with the differential at zero, since the group is commutative. On the smooth open such a solution is a section of the period lattice. For an $M$-invariant cycle the solution through its limit agrees on the disc with the original extended covector by local uniqueness. It follows that the cycle is fixed by $\Gamma_b$ and that specialization is injective. The converse construction is its inverse. This argument uses the identity of $\mathcal G$ even on a fibre where $f$ has no submersion point.

Taking symplectic annihilators gives the first equality in (b). The exact sequence with kernel $F_b$ and abelian quotient of dimension $n-u-v$ gives
$
 \rk\ker\exp_b=2(n-u-v)+v
$
by the homotopy sequence. The Borel fixed point theorem gives a fixed point of $F_b$ on any projective fibre component. At every $p\in X_b$ we have
\[
 \Lie(\mathcal G_{b,p})=\ker df_p^*,\qquad
 T_bZ\subseteq \im df_p .
\]
The first assertion follows by symplectic contraction. For the second, stratify $f^{-1}(Z)$ into smooth locally closed pieces. Refine them by generic smoothness and Noetherian induction so that each piece either maps submersively to an open of $Z$ or has image in a proper closed subset. A general $b\in Z$ misses the latter images. Hence $\Lie F_b\subseteq (T_bZ)^\perp$ in $T_b^*B$.

The real span of the periods maps onto the Lie algebra of the abelian quotient, since its integral homology lifts to $\pi_1(\mathcal G_b^0)$. The surjection $T_b^*B\to T_b^*Z$ factors through $T_b^*B/\Lie F_b$ by the preceding inclusion. The restrictions of the periods to $T_b Z$ therefore span $T_b^*Z$ over $\RR$. For $\gamma=(M-1)\eta\in R_b$, the form
$
 \xi_\eta-(\log r)\xi_\gamma/(2\pi i)
$
is single-valued and extends in the same chart by the estimates. Its differential on the punctured chart is $-dr\wedge\xi_\gamma/(2\pi i r)$. The extended differential has zero residue. Evaluating the numerator on $\partial_r,\partial_{z_j}$ at $r=0$ gives $\xi_\gamma|_{T_bZ}=0$. Consequently $2(n-c)\le 2n-\dim V_b-\dim R_b$. Finally $R_b\subseteq V_b^\perp=V^{\Gamma_b}$. On the primary space for eigenvalue one, $(M-1)^2=0$ by weight-one monodromy. Its image under $M-1$ is therefore exactly $V_b\cap\ker(M-1)=R_b$. On all other primary spaces $M-1$ is invertible. This proves (c).
\end{proof}

\begin{corollary}\leavevmode\label{geo:purity}%
\statementmark{3}{Corollary}{Purity of the discriminant}
For a projective Lagrangian fibration as in Lemma~\ref{geo:group}, the discriminant $B\setminus U$ has pure codimension one.
\end{corollary}
\begin{proof}
At a general point of a component of codimension at least two the smooth-value complement in a ball would be simply connected. Proposition~\ref{geo:movrank} then gives $u=v=0$. All stabilizers of $\mathcal G_b^0$ are both affine and proper, hence finite. The Hamiltonians have rank $n$ at every point, a contradiction.
\end{proof}

At a general point of a discriminant component, a \emph{transverse model} is the restriction of $f$ to a smooth transverse curve germ. By Lemma~\ref{st:prime} and \cite[Corollary~1.2]{KOS26}, its central fibre is reduced of Kodaira type $I_m$, $\mathrm{II}$, $\mathrm{III}$ or $\mathrm{IV}$, allowing the quotients in \cite[Theorems~5.1.1 and~5.2.1]{Kim26}. In type $I_m$ the normalizations of the $m$ components are ruled over an abelian variety and the two boundary sections are glued cyclically. We call this the nodal case. For a positive meridian $T_i$ of a nodal branch let $e_i$ be a primitive generator of $(T_i-1)V\cap\Lambda$, of rank one by Proposition~\ref{geo:movrank} and the torus of the transverse model. We call the other three types additive.

\begin{lemma}\leavevmode\label{geo:joint}%
\statementmark{3}{Lemma}{Primitivity for simultaneous nodes}
Suppose each divisorial branch at a point has a reduced transverse model of type $I_m$, where $m$ may depend on the branch. Suppose local monodromy fixes all primitive vanishing periods $e_i$. Then
\begin{enumerate}
\item there is a holomorphic section near the point,
\item $\sum_i\ZZ e_i=\Lambda\cap\sum_i\QQ e_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
In a sufficiently small polydisc $D$ at $b$, meridians of the branches normally generate the fundamental group of $D^\circ=D\cap U$, by Corollary~\ref{geo:purity} and transversality. The local moving span is therefore generated by the $e_i$. Take $Z=\{b\}$ in Proposition~\ref{geo:movrank}. Each $e_i$ extends across $b$ as a period covector by Proposition~\ref{geo:movrank}(a). Along the ordinary nodal stratum its Hamiltonian vanishes, since the continued period is the cocharacter of the torus stabilizing the node by Lemma~\ref{per:models}. The zero locus of the resulting vector field is closed and proper over the base. It therefore meets $X_b$. At such a zero the one-parameter subgroup lies in the connected affine stabilizer, whose map to the abelian quotient is trivial. Thus the subgroup lies in $F_b$. Under the identification of Proposition~\ref{geo:movrank}(a) each $e_i$ consequently belongs to the period lattice of $F_b$. This lattice has rank $v$, whereas the $e_i$ span $V_b$ over $\QQ$. Thus $2u+v=\dim V_b\le v$, so $F_b$ is a torus.

No nonidentity torsion element of $\mathcal G_b^0$ fixes an entire fibre component. Such an element extends locally to a section of the same order by étaleness of multiplication. Its action is symplectic since on smooth fibres it is translation by a rational multiple of a closed period. The action is effective as a germ by separatedness and faithfulness on the dense smooth open. Its fixed locus is symplectic of dimension at most $2n-2$ by finite linearization, so its isotropic subvarieties have dimension at most $n-1$. A fibre component is isotropic of dimension $n$. The torsion of $\mathcal G_b^0$ is countable, hence at a very general point of that component the stabilizer contains no nonidentity torsion. The connected stabilizer is affine by Lemma~\ref{geo:group}, so its image in the abelian quotient is trivial. It is therefore a subtorus of $F_b$ and must be trivial. The equality $\Lie(\mathcal G_{b,p})=\ker df_p^*$ now gives a submersion point and a local section.

Put $R=\sum_i\ZZ e_i$ and suppose some $v\in\Lambda\cap R_{\QQ}$ has nonzero image in $\Lambda/R$. Take a finite cyclic quotient $\chi$ of $\Lambda/R$ nonzero on $v$. Each meridian difference has image in $R$. Since every local transport fixes $R$ pointwise, the same holds for all conjugates of the meridians, so local monodromy acts trivially on $\Lambda/R$. Since the section also kills the connecting map $\pi_2(D^\circ)\to\Lambda$, the fundamental group over $D^\circ$ is $\Lambda\rtimes\pi_1(D^\circ)$. We extend $\chi$ to a character of $\pi_1(X_{D^\circ})$ trivial on section loops. Here $X_{D^\circ}=f^{-1}(D^\circ)$.

At a general point of branch $i$, set $E_i=\ZZ e_i$ and let $T_i$ be its meridian operator. A meridian of any geometric fibre component can be taken on a transverse local section through its submersion locus, by multiplicity one. Compare it in first homology with the meridian of the chosen section on $D$. The two classes have the same image in the base, so their difference lies in $\Lambda/(T_i-1)\Lambda$ by the homology sequence of the mapping torus. Both vanish on filling the puncture. By Lemma~\ref{per:specialization}, the map from this summand to the homology of the full tube is the projection to $\Lambda/E_i$. Its kernel $E_i/(T_i-1)\Lambda$ is killed by $\chi$. This kills the meridian on every component, since the character is zero on the chosen section. Equidimensionality excludes divisors over higher-codimension subsets, so transversality gives a finite cyclic unramified covering of $X_D=f^{-1}(D)$ with this character.

The period covector of $v$ extends over $D$ by Proposition~\ref{geo:movrank} and the relative exponential. Lift its Hamiltonian vector field to this covering. It is complete by verticality and properness over the base. The time-one map downstairs is the identity. Upstairs it equals the deck transformation given by $\chi(v)$ on the dense smooth open by path lifting, hence everywhere by continuity. But its value in the central Lie algebra lies in $\Lie F_b$ since $v\in R_{\QQ}$. The Borel fixed point theorem gives a zero of the field on $X_b$, and any lift of this zero is fixed by the time-one map, a contradiction.
\end{proof}

\subsection{Angular periods}

We record the passage from the transverse models to the angular estimates. On the smooth ordinary part of a nodal divisor $D$, with local equation $s=0$, let $e$ be a primitive vanishing period. Then $\xi_e=A\,ds$ along $D$, with $A\ne0$. Indeed the toric Lie algebra is the conormal line by the fixed point argument of Proposition~\ref{geo:movrank}, and its primitive cocharacter is the invariant period on the vanishing line by the transverse model. For an additive divisor write $s=u^{k_0}$ on the good cover of degree $k_0=6,4,3$ in types $\mathrm{II},\mathrm{III},\mathrm{IV}$, respectively. For a meridian $T$ the moving plane is $(T-1)V_\RR$. Fix a symplectic basis of this plane at one base point and transport it along the ordinary locus. Write $A$ for the coefficient of $u^{-1}ds$ in the first moving period.

\begin{lemma}\leavevmode\label{geo:angle}%
\statementmark{3}{Lemma}{Extension of the normal period}
Let $N_{D/B}$ be the normal bundle on the smooth locus of $D$. The following assertions hold on this locus.
\begin{enumerate}
\item In the nodal case $A^{-2}$ extends as a section of $N_{D/B}^2$. Continuation around a divisor there negates $e$ exactly when the vanishing order of $A^{-2}$ is odd.
\item In the additive cases $A^{-h}$ extends as a section of $N_{D/B}^{h(1-1/k_0)}$, where $h=6,4,6$, respectively.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the extension of the Hodge bundle inside the Deligne extension with residue eigenvalues in $(-1,0]$. Both the extension and the period coframe can be computed on an ordinary transverse disc with a local origin. Neither translation by a change of origin nor an additional geometric component alters the invariant differentials. Thus the ordinary equations of Section~\ref{sec:all-radonhigher} apply. In particular the leading additive covector is conormal and nonzero. Two continuations of the chosen basis differ by a symplectic automorphism preserving the integral moving lattice and commuting with its meridian. On the limiting elliptic eigenline this centralizer acts by roots of unity of order dividing $h$ (the units of $\ZZ[i]$ or $\ZZ[e^{2\pi i/3}]$). The choice of $u$ changes $A$ by a $k_0$-th root of unity, and a change $s\mapsto bs$ multiplies $A$ by $b^{1/k_0-1}$ up to that ambiguity. In the nodal case the ambiguity is the sign of $e$, and $A$ transforms by $b^{-1}$ up to sign.

In the nodal case choose real symplectic coordinates with first period $e$. Put $(T_i-1)\Lambda=m_i\ZZ e$ for the transverse meridian $T_i$ and $g_i=\operatorname{div}_{\lambda}(e)$. By Lemma~\ref{per:models} the rank-one logarithmic term in the normalized period matrix is $(m_i/g_i)\log(s)/(2\pi i)$ in the first diagonal entry. The remaining matrix extends holomorphically by Section~\ref{sec:heights}, with positive definite limiting imaginary part on the stationary block. Thus a cycle of length $m_i$ only changes the positive constant in the normal metric estimate. In the additive case the pulled-back Néron Lie lattice in the equivariant good frame is generated by $u e_1,e_2,\ldots,e_n$ by Section~\ref{sec:heights}, since the moving character is unchanged on the untwisting cover. Here $u e_1$ spans the affine direction at the origin in the pulled-back lattice, and this direction corresponds to the conormal of $D$. Hence in the good frame the normal covector $ds$ vanishes to order one in $u$, with stationary coefficients divisible by $s$.

Give $\Omega^1_B$ the dual Hodge metric on the smooth locus and denote its norm by $\|\cdot\|_*$. On an ordinary patch of $D$, locally uniformly in the tangential parameters, one has
\[
 \lim_{s\to0}w(s)\|ds\|_*^2=c|A|^{-2},\qquad
 w(s)=
 \begin{cases}
  \log(1/|s|)&\text{at a node},\\
  |s|^{-2/k_0}&\text{in the additive case},
 \end{cases}
\]
where $c>0$ depends on the normalization of the moving periods. At a node the metric in the $A$-period frame is the inverse of the imaginary part of the period matrix. The first diagonal entry of this inverse is asymptotic to $2\pi g_i/(m_i\log(1/|s|))$, and the stationary coefficients of $ds$ are $O(s)$. In the additive case the moving coefficient of $ds$ in the good frame is $u/A+o(|u|)$ by the leading term of the moving period. The limiting moving and fixed factors are orthogonal, and the elliptic modulus is constant.

Choose a small disc in $D$ transverse at its centre to a general point of an omitted divisor. Translate it to $s\ne0$ inside a general transverse two-disc. After shrinking, the two-disc meets the nonordinary locus only at its centre. By Griffiths semipositivity of the Hodge bundle, $\|ds\|_*^2$ is subharmonic on each translated disc off the discriminant. It is locally bounded at its intersections with the discriminant by the same two metric descriptions, applied there to the holomorphic covector $ds$. The norm squared extends subharmonically over these finitely many intersections. Since $s$ is constant on a translated disc, the maximum principle bounds $w(s)\|ds\|_*^2$ there by its boundary maximum. Passing to the limit gives local boundedness of $|A|^{-1}$ on the punctured disc. The bound is uniform for a small family of parallel discs, since their boundaries remain in ordinary patches. Riemann extension and Hartogs give the asserted sections. In the nodal case continuation of a square root of $A^{-2}$ gives the sign.
\end{proof}

\subsection{Translations near a nodal stratum}

In the next two lemmas we work near a general point of a codimension-two stratum, with only such nodal divisors through it. We use transitivity on the geometric components over each global prime, as in Section~\ref{ch:start}.

\begin{lemma}\leavevmode\label{geo:localtorsion}%
\statementmark{3}{Lemma}{Invariant local torsion}
A torsion translation fixed by the local monodromy extends as a symplectic automorphism on a neighbourhood of the fibre.
\end{lemma}

\begin{proof}
Work in an étale neighbourhood of the given base point. Indeed normalize the base in the finite torsion cover over $U$. A locally fixed sheet gives a copy of the smooth base germ in its analytification by normality and the finite extension theorem. Thus the corresponding point is étale over the centre. The rational translation in this neighbourhood preserves $\sigma$ since it is locally given by a rational period over $U$. It is an isomorphism in codimension one by equality of the discrepancy divisors on a common resolution.

Let $P$ be a relatively very ample line bundle pulled back from the global model and $P'$ its transform. A multiple of $P'-P$ is vertical since its restriction to the generic abelian torsor is a torsion element of $\Pic^0$. At a general divisorial fibre the birational map permutes the components and maps a general ruling birationally to a ruling. Indeed the abelian bases have no rational curves and the inverse gives the reverse correspondence. The $P$-degrees of all rulings of general components over the same divisor agree by transitivity and local constancy. The transformed linear system has degree at least this common degree along each general ruling, since its moving part induces the given birational map there. Hence $P'-P$ has nonnegative degree on every ruling. The matrix of these degrees for the vertical components is the negative cycle Laplacian on a transverse disc, with kernel generated by the full fibre. More explicitly, for coefficients $a_j$ on the cycle of length $m$, the ruling degrees are $a_{j-1}-2a_j+a_{j+1}$ with indices modulo $m$, counting both intersections for $m=2$. Their sum is zero, so they all vanish. Thus $P'-P$ is a rational pullback, since there are no divisors over higher-codimension centres. Relative ampleness of $P'$ and equality of relative section algebras in codimension one prove regularity by relative Proj.
\end{proof}

Let $E$ be a rank-four unimodular symplectic lattice with form $J_E$. Choose generators $\beta_1,\ldots,\beta_5$ with $|J_E(\beta_i,\beta_j)|=1$ for $i\ne j$. Suppose their only relation modulo two is $\sum_i\beta_i=0$. Identify $E_{\QQ}$ with a symplectic subspace of $V$ up to scaling of the form. Assume that in a normal plane the discriminant consists of five smooth branches with distinct tangents, with a generating system of meridians acting on $E_{\QQ}$ by
$T_i z=z+2J_E(z,\beta_i)\beta_i$,
trivially on the symplectic complement, and with radial monodromy $-1$ on $E_{\QQ}$. We can reverse the sign of the common form in this description.

\begin{lemma}\leavevmode\label{geo:five}%
\statementmark{3}{Lemma}{The five branches and even multiplicity}
Suppose each $2\beta_j$ is primitive in $\Lambda$, and $2E\subseteq\Lambda\cap E_{\QQ}\subseteq E$ with
$\dim_{\FF_2}((\Lambda\cap E_{\QQ})/2E)\le1$.
Suppose branch $i$ has geometric type $I_2$, with its two nodal strata preserved individually by angular transport. Then the following hold.
\begin{enumerate}
\item The closures of the strata are smooth disjoint symplectic fixed components.
\item In each map to branch $i$, all components over a general point of the centre have even multiplicity.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $[\beta_j]$ for the class modulo $\Lambda$. It defines a local translation of order two, since the meridians of the transverse arrangement generate and $2E\subseteq\Lambda$. Use Lemma~\ref{geo:localtorsion} for their action. The two nodal strata on branch $i$ are pointwise fixed by the toric involution $[\beta_i]$. Each stratum has dimension $2n-2$ and connected fibres over the punctured branch. Separate angular invariance gives two distinct irreducible closures $Z_i^+,Z_i^-$. The fixed locus of a nonidentity symplectic involution is smooth and symplectic of dimension at most $2n-2$. Thus these closures are components of it and are disjoint. For $j\ne i$ the winding
\[
 (T_i-1)\beta_j=\pm2\beta_i\pmod{4\ZZ\beta_i},\qquad
 (T_i-1)\Lambda=4\ZZ\beta_i
\]
gives the nonidentity component on the ordinary $I_2$ group by the nodal component calculation of Lemma~\ref{per:models}. The translation commutes with the torus, so it preserves the orientation of the cycle given by the two opposite normal weights at the nodes. Exchanging the two components therefore exchanges the two nodes as well. Consequently $[\beta_j]$ exchanges $Z_i^+$ and $Z_i^-$.

No involution independent of $[\beta_i]$ in this translation group can fix a point of $Z_i^+\cup Z_i^-$ over the centre. Indeed a rank-two elementary abelian stabilizer would act faithfully on the tangent space. At a common fixed point, pullbacks of $n-2$ local parameters on the centre have independent differentials by Proposition~\ref{geo:movrank} and its proof. Their Hamiltonian vectors are invariant and span an isotropic space, so the fixed symplectic subspace has dimension at least $2n-4$. Distinct character spaces are symplectically orthogonal since the characters take values in $\{\pm1\}$. Each character space is therefore symplectic. Faithfulness requires two independent nontrivial characters, and the dimension bound leaves exactly one plane for each. Hence two different involutions have fixed components of codimension two through the point. For each such fixed component $Z$, the fibres of $f|_Z$ are isotropic in $Z$, so $\dim f(Z)\ge (2n-2)-(n-1)=n-1$. Since $f(Z)\subset B\setminus U$ by freeness over $U$, its image is a divisor. On an ordinary branch $j$ an involution fixing a point must be the toric involution $[\beta_j]$, since the primitive torus period is $2\beta_j$. Indeed a nonzero rotation fixes no stratum, the abelian quotient acts freely on the nodal strata, and the identity torus has a unique involution. The second involution would therefore exchange the disjoint components, which is impossible.

Choose $j,k\ne i$ distinct and signs so that $\eta=\pm\beta_j\pm\beta_k\in\beta_i^\perp$ and $[\eta]$ is independent of $[\beta_i]$. Such a choice exists. The pair sums on the other four indices span a three-dimensional space modulo $2E$, whereas $\beta_i$ and $(\Lambda\cap E_{\QQ})/2E$ span at most two dimensions. The involution $[\eta]$ preserves each $Z_i^\pm$ and gives translation by its stationary class on the abelian torsor of each ordinary nodal stratum. This class is nonzero by the preceding description of point stabilizers.

On the ordinary branch the first homology of the abelian quotient is
$\Lambda^{T_i}/\ZZ(2\beta_i)$, by the period identification of Proposition~\ref{geo:movrank} and the homotopy sequence of the torus extension. The angular monodromy on the image of $E_{\QQ}\cap\beta_i^\perp$ in the stationary quotient $\beta_i^\perp/\QQ\beta_i$ is $-1$. Indeed after blowing up the ordinary transverse multiple point it differs from the radial meridian by a power of $T_i$, which is trivial on that quotient. Suppose a component has odd multiplicity $a$. Work on a common étale neighbourhood as in Lemma~\ref{geo:localtorsion}. In the smooth algebraic fixed locus choose a smooth transverse curve through a general point of the component, by taking local parameters. If $t$ cuts out the centre on the branch, on the strictly henselian trait of the curve one has $t=s^a$, after absorbing a unit. The arc gives an origin on the generic torsor. Its local monodromy on the indicated stationary subspace is $(-1)^a=-1$, since its intersection number with the centre is $a$. Write $\bar\eta$ for the projection of $\eta$ to the rational stationary space. Since $2\eta\in\Lambda^{T_i}$, the class of $-\bar\eta/2$ has order dividing four. The monodromy on the punctured trait sends it to $\bar\eta/2$. After $s=z^2$ add this single-valued class of $-\bar\eta/2$ to the origin. The result is algebraic by the finite torsion cover. Its conjugate by $z\mapsto-z$ differs by $\bar\eta$, precisely the action of $[\eta]$. The two sections extend by properness and have the same limit, since the involution $z\mapsto-z$ fixes the closed point of the trait. By closedness this limit belongs to the chosen $Z_i^\pm$. Equivariance then makes it a fixed point of $[\eta]$, a contradiction.
\end{proof}

\section{Integral periods on a line}\label{ch:periods}

We determine the integral classes of $X$ on the inverse image of a general line and compute their Beauville--Bogomolov squares. We retain the component groups of the singular fibres in these calculations.

\subsection{The moving lattices}
Fix Whitney stratifications of $X$ and $B$ for which $f$ is a stratified submersion, with $U$ the open stratum of $B$. We refine the divisorial strata whenever necessary. Call a line $C\subset B$ good if it misses the strata of codimension at least two and is transverse to the remaining strata. At a point of $f^{-1}(C)$ the image of $df$ contains the tangent space of the corresponding base stratum. Thus $f$ is transverse to $C$ and $f^{-1}(C)$ is smooth. For such lines the Lefschetz map $\pi_1(C\cap U)\to\pi_1(U)$ is surjective, by the theorem for a general line and stratified isotopy. We may shrink this open set of lines in considering the monodromy.

The set $B\setminus U$ is nonempty, since otherwise $\pi_1(B)=1$ would contradict $V^\Pi=0$. It is divisorial by Corollary~\ref{geo:purity}, so a good line has at least one puncture.

For a good line $C$, put $Y=f^{-1}(C)$, $C^\circ=C\cap U$, $j_C:C^\circ\hookrightarrow C$, and $F=\ell|_Y$. Write $A$ for a smooth fibre with a choice of origin. Choose a generating system of positive meridians $\gamma_i$ of product one at the punctures of $C^\circ$, using disjoint stems except at their common base point, write $T_i$ for their linear monodromies, and put
\[
 E_i=(T_i-1)V\cap\Lambda,\qquad V_i=(T_i-1)\Lambda,\qquad m_i=[E_i:V_i].
\]
We take Pfaffians in the symplectic orientation. The sign of the transvection is fixed by the convention $T v=v+\lambda(e,v)e$ on a principally polarized elliptic plane with primitive vanishing vector $e$.

\begin{lemma}\leavevmode\label{per:models}%
\statementmark{3}{Lemma}{Transverse models and vanishing lattices}
On sufficiently small transverse discs about the punctures the following assertions hold.
\begin{enumerate}
\item After choosing a local origin, the submersion locus is the Néron model $\mathcal N$ with $\Lie\mathcal N=\Omega^1_B|_C$. The central component group identifies with $E_i/V_i$ by the loop period of a local section. The lattice of periods of its identity component identifies with $\Lambda^{T_i}$.
\item In the semistable case the fibre is a cycle of type $I_{m_i}$. Write $E_i=\ZZ e_i$, $g_i=\operatorname{div}_{\lambda}(e_i)$. Then $(T_i-1)v=m_i\lambda(e_i,v)e_i/g_i$.
\item In an additive case $E_i$ has rank two. Write $\lambda|_{E_i}=s_i J_i$ for a unimodular alternating form $J_i$, $s_i>0$, and $j_i=\det((T_i-1)|_{E_i})$. The types are $\mathrm{II},\mathrm{III},\mathrm{IV}$ or their transitive quotients, with $j_i=1,2,3$, respectively, and $m_i=j_i$ or $1$. Projection of $\Lambda$ onto $E_{i,\QQ}$ along the fixed space has image containing $E_i$ with index $j_i/m_i$. In particular $j_i/m_i\mid s_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
The geometric components have multiplicity one by Lemma~\ref{st:prime}. At a smooth point of the reduced fibre choose a local origin after étale localization. By adjunction $K_Y=(n-1)F$, so the smooth total space is minimal over the transverse trait. The identity component $\mathcal N^\circ$ of the Néron model acts on $Y$ over this trait by \cite[Theorem~2.1.5]{Kim26}. The action of $\mathcal G^\circ|_C$ in Lemma~\ref{geo:group} factors through it by the Néron property and density. The resulting homomorphism on central identity components is an isomorphism. Its composite with the orbit map at the chosen submersion point is an open immersion by Lemma~\ref{geo:group}. Thus the kernel is trivial and the image is an open subgroup, since both groups have dimension $n$. The target is connected. At every point of $Y$ the $n-1$ Hamiltonians of local equations cutting out $C$ are independent by smoothness. Since the connected affine part of the central group has a fixed point by the Borel fixed point theorem, its dimension is at most one. This is $\delta$-regularity in the sense of \cite[Definition~2.2.1]{Kim26}. By \cite[Proposition~2.2.2]{Kim26} the submersion locus is an $\mathcal N$-torsor, trivialized by the local origin. Symplectic contraction along the local origin identifies the Lie algebra with $\Omega^1_B|_C$.

By \cite[Theorems~5.1.1 and~5.2.1]{Kim26} the reduced semistable models are cycles of ruled bundles over an abelian variety of dimension $n-1$, with the two boundary sections glued by translations. The ruling bundles are projectivizations of a sum of two line bundles differing by a member of $\Pic^0$. In the reduced additive cases the central fibre, on the untwisting étale cover, is the product of the Kodaira curve and an abelian variety of dimension $n-1$. The deck group translates the abelian factor and acts freely on the set of components. The possible covering degrees are $1$ or the number of components of the Kodaira curve. These are the reduced cases of \cite[Lemma~4.2.1 and Proposition~4.2.4]{Kim26}. The transverse singularities are the corresponding plane singularities.

Proposition~\ref{geo:movrank}(a), applied at an ordinary point of the divisor, identifies the period lattice of the central identity component with $\Lambda^{T_i}$. For every $a>0$, the $T_i$-fixed points of $\Lambda/a\Lambda$ specialize bijectively to the central $a$-torsion. Indeed normalize the transverse trait in the finite étale $a$-torsion over its generic point. A monodromy-fixed sheet is unramified at the closed point, so it gives a point over the fraction field of the strict henselization. This point extends by the Néron property. Conversely multiplication by $a$ is étale, so each central torsion point has a unique such local lift. Under the torsion comparison the subgroup $\Lambda^{T_i}/a\Lambda^{T_i}$ maps onto the $a$-torsion of the central identity component, by division of the continued periods. Passing to all torsion and dividing by the subgroup from the continued periods identifies the component group with
\[
 (V/\Lambda)^{T_i}/\im(V^{T_i})\longrightarrow E_i/V_i,\qquad
 v\bmod\Lambda\longmapsto (T_i-1)v\bmod V_i .
\]
Indeed, for a point $q_0$ on a component of order $a$, choose $q_1\in\mathcal N^\circ_{p_i}$ with $a q_1=a q_0$. Then $q_0-q_1$ is torsion on that component. Sections specializing to the same component differ locally by an exponential and have the same loop period modulo $V_i$. This proves the first assertion.

By Proposition~\ref{geo:movrank}(b), $\rk\Lambda^{T_i}=2n-1$ for a cycle and $2n-2$ in the additive case. At a node $\ker(T_i-1)=e_i^\perp$ on $V$, so $(T_i-1)v=c_i\lambda(e_i,v)e_i$ and $|c_i|g_i=m_i$. Complete $e_i$ to a real symplectic basis. In the normalized period matrix continuation adds $c_i$ to the first diagonal entry $Z_{11}$. For a transverse parameter $s$ the function $\exp(i(Z_{11}-c_i\log(s)/(2\pi i)))$ is single-valued with modulus at most $|s|^{-c_i/(2\pi)}$ by $\Im Z_{11}>0$. It has winding number zero, hence extends as a unit. Thus $\Im Z_{11}=(c_i/2\pi)\log(1/|s|)+O(1)$ and $c_i>0$.

In the additive cases, by \cite[Propositions~6.2.1--6.2.2 and Corollary~6.2.4]{Kim26}, the good reduction cover has degree $k_0=6,4,3$, respectively. On the moving plane the eigenvalues are $\exp(\pm2\pi i/k_0)$, whence $j_i=2-2\cos(2\pi/k_0)=1,2,3$, respectively. If $\pi_i$ is the projection onto $E_{i,\QQ}$ along $V^{T_i}$, then $(T_i-1)\pi_i\Lambda=V_i$, so $[\pi_i\Lambda:E_i]=j_i/m_i$. Since $\pi_i\Lambda\subset s_i^{-1}E_i$, the prime $j_i/m_i$ divides $s_i$ whenever $j_i/m_i>1$.
\end{proof}

\begin{lemma}\leavevmode\label{per:specialization}%
\statementmark{3}{Lemma}{Specialization of the first homology}
Let $Z_i$ be the central fibre over the $i$-th puncture. Specialization induces an exact sequence
\[
 0\longrightarrow E_i\longrightarrow\Lambda
 \longrightarrow H_1(Z_i,\ZZ)\longrightarrow0.
\]
In the semistable case the period lattice of the torus is $E_i$, and $\lambda$ induces a polarization on the stationary lattice $\Lambda^{T_i}/E_i$.
\end{lemma}
\begin{proof}
A small tube retracts to $Z_i$ by local triangulation, and its fundamental group is generated by the smooth fibre since the local section kills the base meridian. In a cycle the gluing sequence gives free first homology of rank $2n-1$. The summands are the stationary first homology and the cycle graph. In an additive case the projection to the stationary quotient has simply connected Kodaira fibre, so the first homology is free of rank $2n-2$. The kernel contains $V_i$, since transport around the puncture is trivial in the homology of the filled tube. The quotient is free of rank $\rk\Lambda-\rk V_i$, so the kernel is the saturation $E_i$. At a cycle the period of the central torus is primitive in $\Lambda^{T_i}$ by the homotopy sequence of the semiabelian group. It maps to zero in $H_1(Z_i,\ZZ)$, since the torus orbit compactifies to a ruling. Thus it generates $E_i$. The stationary first homology is identified with $\Lambda^{T_i}/E_i$. The induced form on this lattice is a polarization. Indeed, a relatively ample class restricts to a positive multiple of $\lambda$ on smooth fibres. On a normalized component its restriction to the complement of the two sections is pulled back from its restriction to a boundary section, by the projective bundle formula and the $\Pic^0$ difference of the sections. Pairing with a pair of continued periods gives the same integer on the smooth and central orbits, by exponentiating their real spans modulo the two periods.
\end{proof}

\begin{corollary}\leavevmode\label{per:generation}%
\statementmark{3}{Corollary}{Generation by the moving lattices}
For any good line $C$ one has $\sum_i E_i=\Lambda$.
\end{corollary}
\begin{proof}
If $\sum_i E_i\subsetneq\Lambda$, then $\Hom(\Lambda/\sum_i E_i,\FF_p)\ne0$ for some prime $p$. Fix a nonzero character in this group. Such a character kills every $V_i$, so it is monodromy invariant by Lefschetz surjectivity from $C^\circ$. It extends to a section of $R^1 f_*\FF_p$ over the complement of a closed subset of codimension at least two in $B$. Indeed the generization map on a transverse disc is the injection
$\Hom(\Lambda/E_i,\FF_p)\to\Hom(\Lambda,\FF_p)$
of Lemma~\ref{per:specialization}. Its image contains the character. On an ordinary divisorial stratum this image is a local subsystem of the transverse invariants by stratified local triviality. Each prime divisor meets the general line and the character is global on $U$, so it belongs to that image along the whole stratum. The extensions are unique and hence agree. The corresponding deletion in $X$ also has codimension at least two. Denote the remaining opens by $B'$ and $X'$. The low-degree Leray sequence contains
\[
 H^1(X',\FF_p)\longrightarrow H^0(B',R^1 f_*\FF_p)
 \longrightarrow H^2(B',\FF_p)\xrightarrow{f^*}H^2(X',\FF_p).
\]
Deletion preserves degrees one and two on each smooth space by cohomology with supports. Since $H^1(X,\FF_p)=0$ and $f^*c_1(\cO_B(1))=\ell\notin pH^2(X,\ZZ)$, the coefficient exact sequence gives $H^0(B',R^1 f_*\FF_p)=0$, a contradiction.
\end{proof}

Put $u_i=g_i/m_i$ at a node, $u_i=s_i/j_i$ at an additive point. Write $\mathcal U$ for the multiset with one entry $u_i$ at a node and two entries $u_i,s_i$ at an additive point. Define $M_{\mathrm{pol}}$ to be the least common denominator of its entries. We also use a multiset $\mathcal U_{\mathrm{sp}}$ obtained by replacing $u_i$ at a node by $m_i$ copies of $g_i$, and the pair at an unquotiented additive fibre by $j_i+1$ copies of $s_i$. The pair at a nontrivial quotient is unchanged. Define
\[
 12h=\sum_{u\in\mathcal U}u,\qquad
 12h_{\mathrm{sp}}=\sum_{u\in\mathcal U_{\mathrm{sp}}}u.
\]

\subsection{Sections and homology}
Write $\mathcal P\subset H^1(C^\circ,\Lambda)$ for the subgroup of classes with torsion restrictions to all boundary circles. In Sections~\ref{ch:periods} and~\ref{ch:sections} a smooth section means a differentiable section in the submersion locus. Its difference from another such section is a section of the group of translations. We call the connecting class of this difference under the exponential sequence on $C^\circ$ its \emph{period}.

\begin{lemma}\leavevmode\label{per:origin}%
\statementmark{3}{Lemma}{Smooth sections and integral homology}
The following assertions hold.
\begin{enumerate}
\item There exists a smooth section $\sigma$ of $Y\to C$. Differences of smooth sections up to homotopy are classified by $\mathcal P$. The torsion subgroup is $G_o$, realized by translation by invariant torsion sections.
\item One has $H_1(Y,\ZZ)=0$. The group $H_2(Y,\ZZ)$ is generated by the image of $H_2(A,\ZZ)$, the rulings of the normalized components of all singular fibres, and the classes of smooth sections.
\end{enumerate}
\end{lemma}

\begin{proof}
The sheaf of smooth sections of the Néron identity group is the quotient of the fine sheaf of smooth Lie sections by $j_{C*}\Lambda$, by local logarithms and Lemma~\ref{per:models}. Adjoining all components gives the full sheaf with skyscraper quotient of stalks $E_i/V_i$. The connecting map to $H^2(C,j_{C*}\Lambda)=\Lambda_{\pi_1(C^\circ)}$ is
\[
 \bigoplus_i E_i/V_i\longrightarrow\Lambda/\sum_i V_i,\qquad
 (v_i)_i\longmapsto\sum_i v_i .
\]
Indeed $j_{C*}\Lambda/j_{C!}\Lambda$ is supported at the punctures, so
\[
 H^2(C,j_{C*}\Lambda)=H_c^2(C^\circ,\Lambda)
   =\Lambda/\sum_i V_i .
\]
Excision sends the oriented local loop periods to their sum in this quotient. The choice of stems is immaterial in the coinvariants. This map is onto by Corollary~\ref{per:generation}. The full sheaf therefore has zero first cohomology. The local origins identify the sheaf of sections in the submersion locus with a torsor under the full group sheaf. In fact the change of two origins acts by translation on the smooth open and hence on the full Néron model by separatedness. The torsor is therefore trivial, giving $\sigma$.

The possible component choices of a difference of two sections form the kernel of this same map. They are exactly the boundary values of $\mathcal P$ by the cohomology sequence of a sphere with discs removed. In fact, with $\mathcal K_\partial$ denoting this kernel, restriction gives
\[
 0\longrightarrow H^1(C,j_{C*}\Lambda)
 \longrightarrow\mathcal P\longrightarrow\mathcal K_\partial\longrightarrow0 .
\]
Exactness at the first two terms follows from the low-degree Leray sequence for $j_C$. After realizing the boundary values of a given period, realize the remaining class by a section of the identity group using the smooth exponential sequence. Conversely a difference of period zero lies in the identity group everywhere, since its boundary values vanish. Its obstruction to a global smooth logarithm vanishes by the displayed injection. Scaling that logarithm gives a homotopy to zero, and homotopies preserve the connecting class. We may always choose representatives algebraic on smaller puncture discs in étale local charts, by cutting off a logarithm of the difference with a local algebraic section in the same component. Since $V^{\pi_1(C^\circ)}=(\sum_i E_{i,\QQ})^\perp=0$ by Corollary~\ref{per:generation}, the coefficient sequence of $\Lambda\subset V$ identifies $G_o$ with the kernel of $H^1(C^\circ,\Lambda)\to H^1(C^\circ,V)$. This kernel is the torsion subgroup and is contained in $\mathcal P$. Invariant torsion extends by the full Néron property. Before filling the punctures, the smooth fibre and the section generate the fundamental group. Filling kills the section loops and all the subgroups $E_i$ by specialization. Since $\sum_i E_i=\Lambda$, this gives $H_1(Y,\ZZ)=0$.

For the degree-two assertion, first work over one disc. The subgroup of $H_2(Z_i,\ZZ)$ generated by the $m_i$ rulings is free and primitive, with free quotient of rank $\binom{\rk H_1(Z_i)}2$. At a cycle this follows by the gluing sequence. The normalization contributes one copy of the stationary second homology after identifying adjacent sections and one ruling per component. The kernel on the first homology of the double loci is the stationary first homology. Here the two sections have the same homology maps by their degree-zero difference, and translations act trivially on homology. In an additive model use the homology spectral sequence of the bundle of Kodaira curves over the stationary quotient $A_0$. The fibre has trivial first homology and the common singular point gives a section, so no differential leaves the base row. The only terms in degree two are
\[
 E^\infty_{0,2}=H_0(A_0,H_2(C_{\rm Kod},\ZZ))=\ZZ^{m_i},
 \qquad E^\infty_{2,0}=H_2(A_0,\ZZ).
\]
The first equality uses the permutation of the components, with one coinvariant generator per orbit. This proves the assertion. The exterior products of the first cohomology of $Z_i$ restrict to a primitive subgroup of the indicated rank on $A$, by the degree-one calculation. They vanish on the rulings. They span the rational annihilator by the rank calculation, and any integral class in this annihilator has integral coefficients in their basis since their restrictions on $A$ span a primitive sublattice. Thus they form the integral annihilator. Dualizing its primitive inclusion into $H^2(A,\ZZ)$ shows that $H_2(A,\ZZ)$ surjects onto the quotient by the rulings.

Let $\Sigma$ be the complement of the interiors of the discs. On each boundary the first homology is $\ZZ\oplus\Lambda/V_i$, split by $\sigma$. Over $\Sigma$ the section splits first homology as $H_1(\Sigma,\ZZ)\oplus\Lambda/\sum_i V_i$, by abelianizing the split fundamental group sequence. The map to the $i$-th tube kills its base circle and projects the fibre summand onto $\Lambda/E_i$. The only relation between the oriented boundary circles in $\Sigma$ is their sum. Thus the kernel in Mayer--Vietoris is generated by this diagonal base class and by the tuples in $\bigoplus_i E_i/V_i$ killed by the displayed sum. The class of $\sigma$ supplies the first generator. Section differences supply the tuples because their boundary classes are precisely the local loop periods already computed.

Over $\Sigma$ the quotient of second homology by the smooth fibre image is $H_1(\Sigma,\Lambda)$, since $\Sigma$ retracts onto a graph. By Poincaré--Lefschetz duality and the relative smooth exponential sequence this last group is realized by section differences supported in the interior. In detail the fine Lie sheaf on the interior has vanishing first cohomology with compact supports, so each class of $H^1(\Sigma,\partial\Sigma,\Lambda)$ is represented by a translation equal to zero in a collar. Let $s$ be the translated section and $\alpha=[s]-[\sigma]$ over $\Sigma$. This is an absolute cycle since the sections agree near $\partial\Sigma$. Write $z$ for the real Betti coordinates relative to $\sigma$, and $v$ for local Betti logarithms of $s$. For a closed one-form $\eta$ with values in the real dual system,
\[
 \int_\alpha\langle\eta\wedge dz\rangle
       =\int_\Sigma\langle\eta\wedge dv\rangle .
\]
The left side tests the homological edge class, and the right side tests the Poincaré--Lefschetz dual of the relative period, up to the common orientation convention. The equality determines the integral edge class since $H_1(\Sigma,\Lambda)$ is free, being the kernel of a cellular boundary on a graph with free coefficients. This proves generation.
\end{proof}

\subsection{Parabolic cohomology}
Put $L=\mathcal P/\operatorname{tors}$, $P=H^1(C,j_{C*}\Lambda^\vee)$, where $\Lambda^\vee=\Hom(\Lambda,\ZZ)$. Identify $\Lambda^\vee$ with $\Lambda^\#$ via $\lambda$. We use the symmetric parabolic pairing $(\, ,\,)$ on $L_{\QQ}$ with the following sign convention. In Betti coordinates, for periods $p,p'$ represented by one-forms with one compactly supported, this is $-\int_{C^\circ}\lambda(p\wedge p')$. The mixed lift of $p$ is represented using a compact representative and the vertical Betti coordinates $z$ by $-\sum\lambda_{ij}p^i\wedge dz^j$. Its value on a section of period $p'$ relative to $\sigma$ is $(p,p')$.

\begin{lemma}\leavevmode\label{per:disc}%
\statementmark{3}{Lemma}{Duality and the discriminant of the period lattice}
Write $\Lambda_o$ for the inverse image of $G_o$ in $V$, $D_o=\Lambda_o^\#$ and $k=|G_o|$. Then
\begin{enumerate}
\item $P=L^\vee$, $M_{\mathrm{pol}}L\subset P$, and
\[
 |\det L|=\frac{k^2}{d^4}\prod_{u\in\mathcal U}u,\qquad
 \rk L=|\mathcal U|-4n.
\]
\item One has $D_o=\sum_i(T_i-1)\Lambda^\#$, $M_{\mathrm{pol}}\Lambda\subset D_o\subset\Lambda^\#$, and $\Pf(\lambda|_{D_o})=k/d$.
\item Let $G_{\mathrm{sp}}\subset G_o$ consist of the elements specializing to the identity component everywhere on $C$. Then $G_{\mathrm{sp}}\subset K$. The lattice $\Lambda_{\mathrm{act}}=\sum_i V_i$ has index in $\Lambda$ equal to $|(V^\vee/\Lambda^\vee)^{\pi_1(U)}|$. The loop periods give an injection
\[
 G_o/G_{\mathrm{sp}}\ \hookrightarrow\
 \ker\left(\bigoplus_i E_i/V_i\longrightarrow \Lambda/\Lambda_{\mathrm{act}}\right).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $P_i=T_1\cdots T_{i-1}$. Evaluation of a cocycle on the meridians identifies $\mathcal P$ with the middle cohomology of
\[
 \Lambda\xrightarrow{\ \partial\ }\bigoplus_i P_iE_i
     \xrightarrow{\ \Sigma\ }\Lambda,\qquad
 \partial a=(P_i(T_i-1)a)_i,\qquad\Sigma(x_i)=\sum_i x_i.
\]
Indeed the relation $\gamma_1\cdots\gamma_l=1$, where $l=|C\setminus C^\circ|$, gives $\Sigma=0$ on cocycles, and the torsion boundary condition is exactly membership in $E_i$ before transport. The sum is onto by Corollary~\ref{per:generation} since preceding transports preserve successive sums. The first arrow is injective, with saturation index $k$ by Lemma~\ref{per:origin}. The dual parabolic group $P$ is torsion free. In fact a torsion class in $P$ is represented on the open by the coboundary of a rational functional $a$. Its restriction to each circle is zero integrally, so there is an $a_i\in\Lambda^\vee$ with $a-a_i$ invariant under $T_i$. This difference annihilates $E_i$, whence $a|_{E_i}$ is integral. These lattices generate $\Lambda$, so $a$ itself is integral. This argument uses vanishing of the dual boundary classes, even when the open cohomology has torsion. Now $P$ is the image of compactly supported degree one on $C^\circ$ with dual coefficients. Poincaré--Lefschetz duality identifies compactly supported degree one with $H_1(C^\circ,\Lambda^\vee)$. For a cellular model on a graph, universal coefficients give
\[
 H^1(C^\circ,\Lambda)/\mathrm{tors}
   \simeq \Hom(H_1(C^\circ,\Lambda^\vee),\ZZ).
\]
Here the homology on the right is free. Dualizing and restricting to $L$ therefore maps compactly supported degree one onto $L^\vee$, since $L$ is saturated in that free cohomology group. Indeed $L$ is the kernel of restriction to the sum of the boundary coinvariants modulo their torsion. The kernel of pairing with $L$ is the kernel of passage to $P$ by rational parabolic duality and torsion-freeness. This gives $P=L^\vee$.

For $x_i=P_i(T_i-1)a_i$ with $a_i\in V$, the relative cup product calculation in \eqref{eq:parabolic-2} gives the pairing, up to a common sign, by
\[
 \mathcal B(x,y)=\sum_i\lambda(P_i a_i,y_i)-\sum_{j<i}\lambda(x_j,y_i).
\]
Only rational local primitives enter this identity, so no primitivity of $V_i$ is required. The diagonal blocks before transport are $B_i(v,w)=\lambda((T_i-1)^{-1}v,w)$, $v,w\in E_i$.
Their absolute determinants are $g_i/m_i$ and $s_i^2/j_i$, respectively, and $M_{\mathrm{pol}}$ clears all their denominators. Indeed at a node an inverse image of $e_i$ has pairing $\pm g_i/m_i$ with $e_i$. In the additive case the inverse matrix is the adjugate divided by $j_i$, and the alternating form has matrix $s_i J_i$. The off-diagonal blocks in the triangle are integral. For a coboundary $\partial a$ the sum of its entries preceding $i$ is $(P_i-1)a$. Thus $\mathcal B(\partial a,x)=\lambda(a,\Sigma x)=\mathcal B(x,\partial a)$, the second equality following from $\mathcal B(x,y)-\mathcal B(y,x)=-\lambda(\Sigma x,\Sigma y)$ and $\Sigma\partial=0$. Choose bases first for the saturated coboundaries, then extending to $\ker\Sigma$, then lifting a basis of $\Lambda$. The saturated coboundaries are $\partial\Lambda_o$. The two opposite corner pairings therefore have absolute determinant $d^2/k$, since $|\det\lambda|=d^2$ and $[\Lambda_o:\Lambda]=k$. Their other pairings with $\ker\Sigma$ vanish. Expanding the determinant gives
\[
 \prod_{u\in\mathcal U}u=(d^2/k)^2|\det L|.
\]
The middle rank is $\sum_i\rk E_i-2\rk\Lambda=|\mathcal U|-4n$. The denominator bound for the triangle gives $M_{\mathrm{pol}}L\subseteq L^\vee$.

Dualizing the displayed sum defining the claimed description of $D_o$ gives precisely $\Lambda_o$. At a node the local image is $(m_i/g_i)\ZZ e_i$. At an additive point it is $s_i^{-1}(T_i-1)E_i$, since the projection of $\Lambda^\#$ to the moving plane is $s_i^{-1}E_i$ by primitivity. At a node $M_{\mathrm{pol}}g_i/m_i$ is integral. At an additive point $M_{\mathrm{pol}}s_i$ is a multiple of $j_i$, which kills $E_i/(T_i-1)E_i$. Thus in either case the local image contains $M_{\mathrm{pol}}E_i$. Sum over $i$ and use Corollary~\ref{per:generation}. The Pfaffian follows from $[\Lambda^\#:D_o]=k$.

An element of $G_{\mathrm{sp}}$ represented by $v$ has $(T_i-1)v\in V_i$, so $v$ pairs integrally with each $E_i$. Thus $v\in\Lambda^\#$. Invariant dual torsion is the character group of $\Lambda/\Lambda_{\mathrm{act}}$, giving the index assertion. The injection is the component map of Lemma~\ref{per:origin}.
\end{proof}

\subsection{Integral invariant cycles}

\begin{lemma}\leavevmode\label{per:invariant}%
\statementmark{3}{Lemma}{Integral invariant cycles}
The restriction $H^2(X,\ZZ)\to H^2(Y,\ZZ)$ is injective and has image the invariant lattice for the family of general lines. The same holds for general lines through a fixed general smooth value.
\end{lemma}
\begin{proof}
For injectivity use polarized Fujiki. A class in the kernel has zero fibre coefficient, and pairing with every class in $\ell^\perp$ on $Y$ after multiplication by the $(n-1)$-st power of an ample class gives zero. Thus it belongs to $\QQ\ell$, and $F$ pairs to one with $\sigma$.

Fix a general $b\in U$ and blow up $X$ along $X_b$. This is the pullback of $\operatorname{Bl}_b B$ by flatness, so the exceptional divisor is $X_b\times\PP(T_bB)$. The map from the blowup to the projective space of lines through that value has fibre $Y$ over the good open and has a section on the exceptional divisor by choosing one point of the fibre. Its first higher direct image over that open vanishes by Lemma~\ref{per:origin}. In integral Leray the target of $d_2^{0,2}$ vanishes. The only remaining obstruction is $d_3^{0,2}$ into the third cohomology of the open base. The term $E_3^{3,0}$ is this full group since $E_2^{1,1}=0$. The image of $d_3^{0,2}$ is killed by pullback, which is injective by the section. Hence every invariant class extends over this open. The difference of two extensions lies in base degree two, since the term of bidegree $(1,1)$ vanishes. Subtracting the pullback of the restriction to the section therefore gives a unique extension with zero restriction there. Deligne's global invariant cycle theorem \cite[Théorème~4.1.1(ii)]{Del71} gives a rational extension on the entire blowup. The normalization on the same section, defined over the entire parameter space, makes the extensions agree rationally on the open.

The obstruction to extending the integral class lies in degree three with supports in the complement. This group is torsion free. Indeed deleting the singular and intersection loci of divisorial components and all strata of codimension at least two is injective on supports in this degree, and purity gives the first integral cohomology of smooth divisors. Thus the obstruction vanishes. The blowup formula adds in degree two just the exceptional class. Each $Y$ contains the centre as the Cartier divisor given by the fibre at the chosen value. Its strict transform is therefore isomorphic to $Y$, and the exceptional class restricts to $F$. This proves surjectivity onto the invariants for the lines through the chosen point and hence also for the full family.
\end{proof}

Write $T_{\QQ}$ for the invariant subspace of $L_{\QQ}$ under variation of the line and $W=T_{\QQ}^\perp$. Put $T=L\cap T_{\QQ}$, $W_0=L\cap W$ and $W_1=P\cap W$. Once $T_{\QQ}$ is nondegenerate, write $\pr_T,\pr_W$ for the orthogonal projections and $J=\pr_W L$. For $v\in L_{\QQ}$ let $\widehat v$ denote its mixed lift on $Y$ of degree zero on $\sigma$.

\begin{proposition}\leavevmode\label{per:saturation}%
\statementmark{3}{Proposition}{The fixed and variable lattices}
Put $H=(\ell^\perp\cap H^2(X,\ZZ))/\ZZ\ell$ with its normalized form $q$. Then
\begin{enumerate}
\item $T_{\QQ}$ is nondegenerate and the lattices satisfy
\[
 H=P\cap T_{\QQ}=(\pr_T L)^\vee,\qquad
 W_1=J^\vee,\qquad
 |\det H|=\frac{|\det W_0|}{|\det L|},
\]
\item $W$ has rank $w=|\mathcal U|-4n-r+2$, is negative definite and has finite line monodromy.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $f_C\colon Y\to C$ be the restriction. Write $D\subset H^2(Y,\ZZ)$ for the kernel of restriction to a smooth fibre and to all rulings. By Lemmas~\ref{per:specialization} and~\ref{per:origin} we have $R^1 f_{C*}\ZZ=j_{C*}\Lambda^\vee$ and
\[
 D=\ker\big(H^2(Y,\ZZ)\longrightarrow H^0(C,R^2 f_{C*}\ZZ)\big).
\]
Indeed $H_1(Z_i,\ZZ)=\Lambda/E_i$ is free and the images of the smooth fibre classes and the rulings generate $H_2(Z_i,\ZZ)$. Thus this assertion holds integrally by universal coefficients and proper base change. Since $H^0(C,j_{C*}\Lambda^\vee)=0$ and $H^3(C,\ZZ)=0$, Leray gives
$0\longrightarrow\ZZ F\longrightarrow D\longrightarrow P\longrightarrow0$.
This sequence is natural under transport of the good line. Locally the punctures can be followed in disjoint discs, and the stratified trivializations of the family of maps preserve the groups of restrictions to the fibres. Thus $D$ is a sub-local system. The marking is used only to split the sequence on an individual line.
Evaluation on $\sigma$ splits this sequence. Over $\QQ$ the splitting is the mixed lift defined above. In fact its representative is supported away from the punctures, has degree zero on $\sigma$, and maps on $C^\circ$ to the prescribed mixed class with the chosen sign. The map $P\to H^1(C^\circ,\Lambda^\vee)$ is injective. This proves both independence of the representative and integrality of $\widehat v$ exactly for $v\in P=L^\vee$.

Every restricted class from $\ell^\perp$ has zero ruling degrees. On the ordinary stratum of a prime the ruling class of each geometric component is locally constant after labelling the components. Indeed on the normalization it is the fibre of the ruling over the Albanese variety. One can spread out the normalization, the Albanese morphism and its fibre class from the geometric generic point after finite base change and shrinking the stratum. Transport thus permutes these classes transitively by Lemma~\ref{st:prime}, so a global class has equal ruling degrees. We show that they sum to zero by identifying the kernel of the restriction from a tube to a smooth fibre. Indeed the second homology computation of Lemma~\ref{per:origin} shows that exterior products from $H^1(Z_i)$ and one ample class restrict independently to the smooth fibre. The last class is independent since its restriction is nondegenerate and each exterior product combination has the specialization kernel in its radical. Thus the local restriction kernel has dimension at most $m_i-1$. The matrix of degrees of the component divisors against the rulings is the intersection matrix of the transverse Kodaira curve, since the sections of the rulings meet in the transverse model. It has rank $m_i-1$ and zero column sums, including for a single component where the matrix is zero. The component divisors therefore span the kernel rationally, and the ruling degrees of any class in it sum to zero.

Conversely every invariant mixed class lifts to an invariant rational class in $D_\QQ$ by semisimplicity of the degree-two local system of the smooth projective family of inverse images of good lines. Any other lift differs by a multiple of $F$, so the marked lift itself is invariant. If the mixed class belongs to $P$, its marked lift is integral and comes from $H^2(X,\ZZ)$ by Lemma~\ref{per:invariant}. Its smooth fibre restriction vanishes, so the class on $X$ belongs to $\ell^\perp$. The kernel on passage to mixed classes is exactly $\ZZ\ell$, by injectivity of restriction and $\ell|_Y=F$.

The pairing on the fixed part is $q$ by the polarized Fujiki and compact mixed calculations of Section~\ref{sec:parabolic}. In more detail, for an ample class $\beta$ on $X$ with fibre class $b\lambda$, the product of two mixed lifts with $\beta^{n-1}$ integrates to $(n-1)!d b^{n-1}$ times their parabolic pairing. Only the vertical part of $\beta$ contributes. The same factor multiplies $q$ on $X$ after inserting $\ell^{n-1}$. This also identifies $T_{\QQ}$ with the rank-$(r-2)$ transcendental space. One has $h^{2,0}(Y)=1$ by Matsushita's direct image theorem and base change to $C$, since $\Omega_B^1|_C=\cO(-2)\oplus\cO(-1)^{n-1}$ gives $h^1(C,\Omega_B^1|_C)=1$ and $h^0(C,\Omega_B^2|_C)=0$. Indeed, each hyperplane in a flag cutting out $C$ acts injectively by its defining equation on the locally free higher direct images of $\cO_X$. The restriction exact sequences thus give $R^if_{C*}\cO_Y=\Omega_B^i|_C$. The kernel $D_{\QQ}$ is a Hodge substructure by restriction to a smooth fibre and to the algebraic ruling curves. Its quotient by $\QQ F$ is pure of weight two. The fixed subspace is the image of the Hodge morphism from $\ell^\perp_{\QQ}$, and the pairing on this quotient is induced by cup product against $\beta^{n-1}$ up to a nonzero scalar. Thus $W$ is a Hodge substructure. The restriction of the symplectic form to $Y$ is nonzero by symplectic duality at any submersion point, so the fixed subspace accounts for the full $(2,0)$-line and its conjugate. For $a=\beta|_Y$ the number $\int_Y F a^n$ is positive. Thus each real $(1,1)$-lift in the variable part can be made primitive by subtracting a multiple of $F$ to kill its pairing with $a^n$. This leaves the mixed pairings unchanged, since every mixed class restricts to zero on a smooth fibre and $F^2=0$. The Hodge index theorem gives negative definiteness on $W$, hence finiteness since the lattice is preserved. The rank follows from Lemma~\ref{per:disc}. Since $q$ is nondegenerate on $\ell^\perp_{\QQ}/\QQ\ell$, the same holds for $T_{\QQ}$. The two dual identities follow by orthogonal projection. Lifting a basis of $\pr_T L$ and adjoining a basis of $W_0$ gives $|\det L|=|\det W_0|\cdot|\det(\pr_T L)|=|\det W_0|/|\det H|$.
\end{proof}

\subsection{The marked polarization}

Fix a relatively ample line bundle of class $\beta$ on $X$ with fibre class $b\lambda$. Here $\sigma$ again denotes the differentiable section of Lemma~\ref{per:origin}. Use it as origin on the smooth locus and take it algebraic in local charts near the punctures. On $Y|_{C^\circ}$ the origin identifies the differentiable torus bundle with $(\Lambda\otimes\RR)/\Lambda$. Its constant vertical form $\lambda$ defines the \emph{Betti class}. This class is rational. Indeed, pull the first Chern class of the Poincaré bundle back by the graph of the polarization using this origin. It restricts to $2\lambda$ and is invariant under inversion. Inversion fixes the Betti class as well. Since $C^\circ$ retracts to a graph, the kernel of restriction to a smooth fibre is $H^1(C^\circ,\Lambda^\vee_\RR)$, on which inversion acts by $-1$. The two invariant classes with restriction $2\lambda$ therefore agree.

\begin{lemma}\leavevmode\label{per:heights}%
\statementmark{3}{Lemma}{The marked polarization and the two weight sums}
The following statements hold.
\begin{enumerate}[beginpenalty=10000]
\item There is a unique $\theta_\sigma\in H^2(Y,\QQ)$ of degree zero on $\sigma$, with the Betti class on the open and equal degrees on the rulings at each puncture. These degrees are $u_i$.
\item One has
\[
 \int_Y\theta_\sigma^{n+1}=\frac{(n+1)!}2 d h,\qquad
 12t=\sum_{u\in\mathcal U}u^{-1}=\sum_{u\in\mathcal U_{\mathrm{sp}}}u^{-1}.
\]
\item Concentrating the total ruling degree of each reducible fibre on the component through $\sigma$ replaces $h$ by $h_{\mathrm{sp}}$ in the first formula.
\end{enumerate}
\end{lemma}
\begin{proof}
Over a small disc about the $i$-th puncture take the identity cover in the nodal case and the étale cover with product central fibre of Lemma~\ref{per:models} in the additive case. Its covering degree $a_i$ is one at a cycle and $j_i/m_i$ in an additive case. Denote the moving degree by $d_i=g_i$ at a cycle and $d_i=s_i$ otherwise. By the stationary torus we mean the real subtorus of dimension $2n-2$ obtained by continuing the periods of the abelian quotient, using a splitting of the period sequence at a node. Write $d_U$ for its polarization degree. At a cycle use $e_i^\perp/\ZZ e_i$, choosing an integral complement to $\ZZ e_i$ in $e_i^\perp$. This torus acts freely on each normalization and on every double locus by translation on the abelian base. Its quotient on the tube is the transverse oriented four-manifold with central cycle of length $m_i$. The quotient lattice has an oriented basis $e_i,v$, with $\lambda(e_i,v)=g_i$, $T_i v=v+m_i e_i$. The continued period $e_i$ stays nonzero in the normal plane to the induced section, since it specializes to the torus period. At the additive points the covering calculation in Section~\ref{sec:heights} applies with $a_i=1$ in the product case. The covering lattice is $E_i\oplus\Lambda^{T_i}$. For the nontrivial cover it contains $E_i=V_i$ since the deck group is constant, and the fixed lattice lifts by continuation from the central identity component. The indices agree by Lemma~\ref{per:models}. The quotient there has the full Kodaira curve with $j_i$ components. At a cycle, expansion of the Pfaffian along $e_i$ gives $d=g_i d_U$. In the additive case $\Pf(\lambda|_{E_i\oplus\Lambda^{T_i}})=s_i d_U=a_i d$. Thus in both cases $d_U=a_i d/d_i$.

On the collar use the $\lambda$-orthogonal projection of Subsection~\ref{sec:heights-sub2}, onto the chosen stationary subspace. The projection need only be rational. The complementary alternating form is $d_i$ times the area-one form of the quotient torus. The sum of the ruling degrees of $\beta/b$ on the covering fibre is $d_i$. Indeed the $2n-2$ invariant real covectors defining its stationary form extend over the covering tube by degree-one specialization. The divided $(n-1)$-st power of the alternating form built from them restricts to $d_U$ times the point class on each stationary base. This holds at a cycle on each normalized component, since the covectors vanish on the rulings and the double locus maps isomorphically to the stationary base. Writing $\beta_U$ for the extended stationary form and $r_j$ for the covering rulings, specialization gives
\[
 d_U\sum_j\deg_{r_j}(\beta/b)
   =\int_{\widetilde A}\frac{\beta_U^{n-1}}{(n-1)!}\,\frac{\beta}{b}
   =a_i d=d_U d_i ,
\]
where $\widetilde A$ is a smooth covering fibre. By transitivity and deck symmetry the individual degrees are $u_i$.

Construct the desired class by the local gluing argument of Section~\ref{sec:heights}. On each tube extend the stationary covectors with the specified collar values and zero restriction to the local origin. On the transverse quotient take first the closed class $\gamma_0$ of boundary fibre area one, zero restriction to the section and degree one concentrated at the marked component. Use the Thom form and collar primitive of Lemma~\ref{lem:height-square}. The self-intersection in an additive model is $(j_i+1)/12$. At a cycle of length $m=m_i$ it is $m/12$. Indeed the boundary expression for the self-intersection pulls back by the degree-$m$ cover of the Betti mapping torus of a primitive transvection. The framing agrees up to homotopy, since in each case the continued torus period supplies its first vector, including over the central point. The Thom form on the collar and the primitive can therefore be taken to be the pullbacks in this expression.

For equal degrees at a cycle subtract $\sum_{a=1}^{m-1} a(m-a)[D_a]/(2m)$ from $\gamma_0$, numbering the transverse components cyclically from the marked one $D_0$. Indeed put $c_a=a(m-a)/(2m)$ for $0\le a\le m$. Then $2c_a-c_{a-1}-c_{a+1}=1/m$ for $1\le a<m$, with $c_0=c_m=0$. The degree is $1/m$ on each unmarked component and hence on the marked one by conservation of degree. The correction is orthogonal to $\gamma_0$ and changes the square by
\[
 -\frac1m\sum_{a=1}^{m-1}c_a=-\frac{m^2-1}{12m}.
\]
The new square is $1/(12m)$. In types $\mathrm{III},\mathrm{IV}$ the unmarked matrices are $(-2)$ and $\left(\begin{smallmatrix}-2&1\\1&-2\end{smallmatrix}\right)$. Subtracting $1/4$ times the unmarked component or $1/3$ times the sum of the two unmarked components subtracts $1/8$ or $2/9$ from the square, respectively. This gives $(j_i+1)/(12j_i)$ in both cases. A nontrivial deck action requires these equal degrees in either calculation downstairs, as there is only one component downstairs.

Multiply the transverse class by $d_i$ and add the extended stationary form. For the equal degrees the resulting class on each covering tube agrees in ordinary cohomology with the pullback of $\beta/b$. Indeed both have the same smooth fibre restriction and the same ruling degrees. The restriction kernel and component matrix argument of Proposition~\ref{per:saturation} applies also on the cover, with the full list of components there. On the collar the constructed class is the pullback of the Betti class. Transfer for the finite cover thus identifies $\beta/b$ with the Betti class on each original collar. Their difference on the punctured line has zero smooth fibre restriction, hence is mixed by Leray since $C^\circ$ retracts onto a graph. Its boundary classes vanish by the collar calculation, so it has a compactly supported mixed lift. Subtracting that lift and a base term from $\beta|_Y/b$ gives $\theta_\sigma$. For uniqueness, a difference vanishing on the open is a rational combination of the fibre components by the cohomology sequence with supports. Equal ruling degrees force the coefficients at each puncture to be constant by the component matrix. The difference is therefore a multiple of $F$, and evaluation at $\sigma$ determines that multiple. The same matrix, with the marked component omitted, gives the unique correction for concentrated degrees on every reducible fibre.

Choose a global representative of either class equal to the Betti form outside the discs and on the collars, by cutting off a primitive of the difference there. The discs may be taken arbitrarily small. Subtract the pullback of its restriction to $\sigma$, supported in the discs and of integral zero. Lemma~\ref{lem:height-local} permits replacing the form on each lifted tube by the one just constructed. Indeed both have the same cohomology class and collar form and vanish on the section. In the integral of the $(n+1)$-st power, the factor multiplying the transverse square before multiplication by $d_i^2$ is $\binom{n+1}{2}(n-1)!d_U/a_i$. This is fibre integration over the free torus, using the local independence of representatives with fixed collar and section of Section~\ref{sec:heights}. If the transverse square is $s$, this contribution is $(n+1)!d\,d_i s/2$ since $d_U=a_i d/d_i$. For a cycle the two possible values of $12d_i s$ are $g_i/m_i$ and $m_i g_i$. For a full additive fibre they are $s_i/j_i+s_i$ and $(j_i+1)s_i$. For a nontrivial quotient only the former occurs. This gives the two asserted self-intersections.
For $c_2(X)$ the critical-scheme calculation of Section~\ref{sec:heights} counts $m_i$ nodal strata, or one additive stratum with transverse Milnor number $j_i+1$ before division by $a_i$. Use the global class $\beta/b$, which agrees with $\theta_\sigma$ on each tube. Thus the stationary factor of each contribution is $(n-1)!d_U/a_i$. Comparing with the term of degree $2n-2$ in Riemann--Roch gives
\[
 12(n-1)!d t
 =\int_Y c_2(X)|_Y\,(\beta/b)^{n-1}
 =(n-1)!d\left(\sum_{\rm nodal}\frac{m_i}{g_i}
                 +\sum_{\rm additive}\frac{j_i+1}{s_i}\right).
\]
This proves the formula for $t$.
\end{proof}

\begin{lemma}\leavevmode\label{per:degree}%
\statementmark{3}{Lemma}{Degrees on sections}
For $p\in\mathcal P$ write $\sigma+p$ for a section in the corresponding homotopy class, and use the same letter $p$ for its image in $L$. Then
$\deg_{\sigma+p}\theta_\sigma=-\tfrac12(p,p)$.
\end{lemma}
\begin{proof}
With an algebraic local origin, inversion and translation by a local algebraic section extend to automorphisms of the transverse model by \cite[Proposition~2.2.4(2)]{Kim26}, since this model is minimal and $\delta$-regular by the proof of Lemma~\ref{per:models}. Thus inversion about $\sigma$ and translations by smooth sections algebraic near the punctures give diffeomorphisms of $Y$.

Inversion preserves $\theta_\sigma$ by uniqueness. Translation by $p$ changes it by a mixed class modulo $F$, since all the ruling degrees agree. On the open, replacing $z$ by $z+v$ in the constant vertical form, where $v$ is a local logarithm, adds mixed term $\sum\lambda_{ij}dv^i\wedge dz^j$. The mixed coefficient is therefore $-p$, since $dv$ represents the period and the chosen mixed lift has a minus sign. The remaining multiple of $F$ pairs trivially with every section difference. Evaluating the difference of the translated class and the original one on $[\sigma+p']-[\sigma]$ gives
\[
 \deg_{\sigma+p+p'}\theta_\sigma-\deg_{\sigma+p'}\theta_\sigma-
 \deg_{\sigma+p}\theta_\sigma=-(p,p').
\]
Taking $p'=-p$ and using equality of the two degrees by inversion gives $-2\deg_{\sigma+p}\theta_\sigma=(p,p)$.
\end{proof}

\subsection{The character of the torsor}
Write
\[
 \beta|_Y/b=\theta_\sigma+\widehat{x_0}+c_0F,\qquad
 x_0\in L_{\QQ},\qquad x=\pr_W x_0 .
\]
This decomposition exists by Proposition~\ref{per:saturation} and Lemma~\ref{per:heights}. Monodromy of the lines acts on periods of sections relative to $\sigma$ by affine transformations $p\mapsto Ap+c$. Here and below this formula is on the free quotient unless otherwise specified. Indeed along a path of general lines one can continue a section by submersivity along its image, choosing local origins in the transported components on puncture discs and using smooth trivializations of the torus bundle on the remainder. Over a small parameter ball the component sets are constant after labelling. On a collar a change of trivialization for the smooth group, relative to an origin, preserves the exponential sequence. A class of differences is determined by its restriction to the punctured line by Lemma~\ref{per:origin}. Hence two local continuations agreeing up to homotopy on one line agree up to homotopy on the ball, since their difference period is locally constant. This gives a local system of homotopy classes, with linear transport on differences. By Lemma~\ref{per:degree} the degree of $\beta/b$ is the function $p\mapsto c_0+(x_0,p)-(p,p)/2$. It is unchanged under transport. Substituting $Ap+c$ and comparing linear terms gives $(x_0-c,Ap)=(x_0,p)$ for all $p\in L$. Since $A$ is an isometry and fixes $T_\QQ$ pointwise, $c=x_0-Ax_0=x-Ax$. Changing $\sigma$ by a section of period $p$ changes $x$ by $-\pr_W p$.

Choose a multisection of degree $N>0$, for example by taking successive general very ample divisors on $X$. The sum of its geometric generic points is Galois invariant in the pushout of the torsor by multiplication by $N$, and hence defines a rational section $\tau$ there. Over $U$ the section extends by the extension theorem for abelian schemes over a smooth base, applied after étale localization. The inverse image of $\tau$ under the natural map from the original torsor is a torsor under $A[N]$. Denote its class after extension of coefficients $A[N]=N^{-1}\Lambda/\Lambda\subset V/\Lambda$ by $z\in H^1(U,V/\Lambda)$, with the sign specified by the local logarithms of $\tau-N\sigma$ over a line. For $v\in W_1$ choose $\widetilde v\in H^1_c(C^\circ,\Lambda^\vee)$ mapping to $v$ and put $\delta(v)=\int_{C^\circ}z|_{C^\circ}\smile\widetilde v\in\QQ/\ZZ$. We take the cup product with the restricted class first, then evaluate the dual coefficient on the primal one. Indeed under $b\mapsto\lambda(b,\cdot)$ the evaluation on $a$ is $-\lambda(a,b)$, in agreement with the parabolic sign.

At a simple tangency with the ordinary part of a prime, choose a nearby transverse line and a disc containing the two merging punctures. Take their meridians first, based inside the disc. Both act by the same operator $T_i$, since the local ambient complement has cyclic fundamental group and both meridians are positive. For an endpoint $u\in E_i$ define the arc by the transported tuple $(u,-u,0,\ldots,0)$ in the complex of Lemma~\ref{per:disc}. Its entries satisfy the saturated boundary condition and sum to zero. Its image in $L$ and all transports of that image will be called tangency arcs. In an additive plane we call $e\in E_i$ cyclic if $E_i=\ZZ e\oplus\ZZ T_i e$.

\begin{proposition}\leavevmode\label{per:character}%
\statementmark{3}{Proposition}{The character and its values on tangency arcs}
The following assertions hold.
\begin{enumerate}
\item The character $\delta$ is well defined, independent of $\tau$, and satisfies $\delta(v)=(x,v)\bmod\ZZ$ for every $v\in W_1$.
\item Let $a$ be a transported tangency arc at a nonlinear component. Use a primitive nodal vector $e_i$, a cyclic vector $e\in E_i$ in an additive plane, or $(T_i-1)e$ in that plane as endpoint. Put $y=u_i,u_i,s_i$, respectively. Then
\[
 a\in W_0,\qquad (a,a)=-2y,\qquad a/y\in W_1,\qquad \delta(a/y)=0 .
\]
\item Suppose that arcs of one weight $y$ span $W$. Let $R$ be their integral span and $R^*$ its dual for the form $-(\, ,\,)/y$. Then $R$ is a simply laced root lattice, $R\subseteq W_0\subseteq J\subseteq R^*$ and $x\in R^*$.
\end{enumerate}
\end{proposition}
\begin{proof}
On a line $\tau-N\sigma$ has period $p_\tau\in\mathcal P$, by the Néron property after choosing local algebraic origins. More explicitly choose local real logarithms $w_\alpha$ in Betti coordinates on $C^\circ$. The local roots of $\tau$ are then $\sigma+\exp(w_\alpha/N)$, and their differences are represented by $(w_\alpha-w_\beta)/N$ modulo $\Lambda$. Thus $z|_{C^\circ}$ is obtained by mapping $p_\tau$ to rational cohomology, dividing there by $N$ and reducing modulo the lattice. In particular torsion in $p_\tau$ has zero image. For $v\in W_1\subset P$ choose an integral compactly supported lift with dual coefficients. Pairing with $z|_{C^\circ}$ gives the reduction modulo $\ZZ$ of the rational pairing with $p_\tau/N$. This is independent of the lift since $p_\tau/N$ is parabolic, so it too comes from compact supports and annihilates the kernel of passage to ordinary cohomology on the dual side.

The marked origin $N\sigma$ of the multiplied torsor changes by $Nc$ under transport, while $\tau$ is global. Consequently on the free quotient $p_\tau=Ap_\tau+Nc$. As $c=x_0-Ax_0$, we have $p_\tau/N-x_0\in T_{\QQ}$, giving the character formula. Any other global choice, even with a different multiplier, has the same projection by this computation.

To see orthogonality, take a fixed class. By Proposition~\ref{per:saturation} it comes from $\ell^\perp_{\QQ}$. The Leray edge map on $U$ therefore gives a class of $H^1(U,V)$ restricting to it, using $\lambda$ and the chosen sign. A transverse meridian generates the fundamental group of the ambient ball complement, and restriction to that meridian is rationally a coboundary by parabolicity. Both entries of a representative at the two punctures can thus be made zero by a single coboundary. In the triangular pairing the later entries are multiplied by the sum $u-u=0$, proving orthogonality. For the square the off-diagonal term vanishes since the transported entries are opposite. The absolute value is $2|\lambda((T_i-1)^{-1}u,u)|$, which is $2g_i/m_i$ at a node. At an additive point take a cyclic basis $e,T_i e$, so $T_i$ has columns $(0,1)^t,(-1,2-j_i)^t$. Such a basis exists since $E_i$ is a torsion-free rank-one module over the Gaussian or Eisenstein integers. Here
\[
 (T_i-1)^{-1}e=\big((1-j_i)e-T_i e\big)/j_i .
\]
Thus the absolute values of the squares for $u=e$ and $u=(T_i-1)e$ are $2s_i/j_i$ and $2s_i$. All signs are negative by definiteness on $W$. For dual integrality the nodal coefficient $(m_i/g_i)e_i$ belongs to $(T_i-1)\Lambda^\#$. In the additive case both $(j_i/s_i)e$ and $(T_i-1)e/s_i$ belong to $s_i^{-1}(T_i-1)E_i$ by the determinant formula. The divided tuple is therefore integral with dual coefficients and is a coboundary on the two small boundary circles. On the outside circle its value is the sum of the two transported entries, hence zero. Taking zero primitive there and the indicated integral primitives at the two ends gives a compactly supported dual class on the punctured tangency disc. Extension by zero gives the divided arc. To test $z$ on the twice-punctured disc, first restrict it to the complement of the smooth branch in a small ambient ball. This complement has cyclic fundamental group generated by a transverse meridian. With a local algebraic origin the transverse period of $\tau$ relative to its multiple lies in $E_i$ modulo $V_i$. Dividing by $N$ and reducing as above gives a meridian value in $(T_i-1)(V/\Lambda)$, so the class on the ball complement is zero. Pullback gives vanishing on the whole twice-punctured disc and hence on any transport of this configuration. The character therefore vanishes on the dual arc. Pairing with $L$ and with $x$ gives the inclusions. In the stated normalization each generator has square two and pairs integrally with $J$ and with $x$. In particular $R$ is positive definite and integral. Its finite set of square-two vectors is stable under their reflections $v\mapsto v-(v,a)_y a$, where $(\, ,\,)_y=-(\, ,\,)/y$, and generates $R$. This is a simply laced root system.
\end{proof}

\subsection{The full integral formula}

\begin{proposition}\leavevmode\label{per:formula}%
\statementmark{3}{Proposition}{Integral restrictions and Beauville squares}
The following statements hold.
\begin{enumerate}[beginpenalty=10000]
\item The restrictions of $H^2(X,\ZZ)$ to $Y$ are exactly the classes
\[
 E|_Y=b'\theta_\sigma+\widehat{b'x+v}+cF
\]
with $b'\in M_{\mathrm{pol}}\ZZ$, $c\in\ZZ$, $v\in T_{\QQ}$ and $(b'x+v,p)-b'(p,p)/2\in\ZZ$ for every $p\in L$.
\item Their normalized squares are
\[
 q(E)=(b')^2\bigl(h+(x,x)\bigr)+(v,v)+2b'c .
\]
\item For $M_{\mathrm{pol}}\mid b'$, existence of some $v$ is equivalent to the same integrality test on $W_0$ with $v=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
For any invariant rational class subtract $b'\beta|_Y/b$ to kill its fibre coefficient $b'$. By Lemma~\ref{per:invariant} the difference comes from $\ell^\perp_\QQ$ and by Proposition~\ref{per:saturation} its mixed projection belongs to $T_\QQ$. Conversely the marked lifts from $T_\QQ$ and the class $F$ are invariant, so this gives precisely the indicated rational classes. Smooth fibre, section and ruling evaluations give the integer conditions by Lemmas~\ref{per:origin} and~\ref{per:degree}. They suffice by the same homology generation and Lemma~\ref{per:invariant}. For the last assertion the failure of additivity of $p\mapsto (b'x,p)-b'(p,p)/2$ is $-b'(p,p')$, integral since $M_{\mathrm{pol}}L\subset P$. Its reduction modulo integers is therefore a character on $L$. If zero on $W_0$, it factors through $\pr_T L$ and can be cancelled by a rational $v$ by lifting its values on a basis.

For $b'\ne0$ use $\int_Y E^{n+1}=(n+1)!d(b')^{n-1}q(E)/2$ by polarized Fujiki. A mixed lift is compactly supported away from the singular fibres, where $\theta_\sigma$ can be taken purely vertical. Thus its product with $\theta_\sigma^n$ integrates to zero, the product of two mixed lifts against $\theta_\sigma^{n-1}$ gives $(n-1)!d$ times the parabolic pairing, and three mixed lifts have zero product. Lemma~\ref{per:heights} gives the formula. For $b'=0$ use Proposition~\ref{per:saturation}.
\end{proof}

A Smith exponent of a rational pairing over $\ZZ_p$ is the valuation of a diagonal factor in Smith form, counted with multiplicity. For a lattice $D$ and a rational pairing $B$ put $\operatorname{rad}(B\bmod\ZZ|_D)=\{a\in D:B(a,D)\subset\ZZ\}$.

\begin{corollary}\leavevmode\label{per:glue}%
\statementmark{3}{Corollary}{The least fibre coefficient}
Endow $L$ with the integral form $B'=M_{\mathrm{pol}}(\, ,\,)$.
\begin{enumerate}[beginpenalty=10000]
\item The least positive fibre coefficient $\mu$ satisfies
\[
 \frac{\mu}{M_{\mathrm{pol}}}
 =\ord\bigl[p\longmapsto B'(x,p)-B'(p,p)/2
                     \bmod\ZZ\bigr]_{W_0}.
\]
\item At a prime $p$, the Smith exponents of $H$ exceeding $v_p(M_{\mathrm{pol}})$, decreased by $v_p(M_{\mathrm{pol}})$, are the elementary exponents of the $p$-part of $J/\operatorname{rad}(B'\bmod\ZZ|_J)$.
\end{enumerate}
\end{corollary}
\begin{proof}
The first formula follows from Proposition~\ref{per:formula}. For $p,p'\in L$ one has
\[
 B'(\pr_W p,\pr_W p')\equiv-B'(\pr_T p,\pr_T p')\pmod{\ZZ}.
\]
The projections of $L/(W_0\perp T)$ onto $J/W_0$ and $\pr_T L/T$ are isomorphisms, so these quotient pairings are opposite, including their radicals. For $B'$ the dual of $\pr_T L$ is $M_{\mathrm{pol}}^{-1}H$. For a lattice $D$ with a rational nonsingular pairing, $(D^\vee+D)/D$ has elementary exponents the positive Smith exponents of the pairing on $D$, as is seen by diagonalizing the inclusion in dual coordinates. Apply this to $D=M_{\mathrm{pol}}^{-1}H$ with the form $B'$, so $D^\vee=\pr_T L$. The radical on $\pr_T L=D^\vee$ is $D^\vee\cap D$. Thus the opposite pairings identify
\[
 J/\operatorname{rad}(B'\bmod\ZZ|_J)
 \simeq D^\vee/(D^\vee\cap D)\simeq (D^\vee+D)/D .
\]
The Gram matrix on $D$ is that on $H$ divided by $M_{\mathrm{pol}}$, giving precisely the indicated shifts.
\end{proof}

For the spanning arcs of Proposition~\ref{per:character} the two tests factor through $W_0/R\subset J/R\subset R^*/R$, since $M_{\mathrm{pol}}y$ is integral. In particular $W_0=R$ gives $\mu=M_{\mathrm{pol}}$. If $M_{\mathrm{pol}}=1$ and $L$ is even, the test for a class with $v=0$ is just $b'x\in P$.

\subsection{Choice of the isotropic class}
A Jordan constituent of exponent $j$ over $\ZZ_p$ is an orthogonal block $p^j$ times a unimodular lattice.

\begin{lemma}\leavevmode\label{per:cusp}%
\statementmark{3}{Lemma}{The local divisibility inequality}
Let $p$ be a prime and $u,v\in H\otimes\ZZ_p$ with $q(u)=0$. Then $q(u,v)\in\mu\ZZ_p$. In particular the sum of the Jordan constituents of $H$ of $q$-exponents $<v_p(\mu)$ is anisotropic.
\end{lemma}
\begin{proof}
Fix $p$ and write $D$ for the minimum valuation of the pairing ideal of a primitive isotropic vector for $Q$ over $\ZZ_p$. The scalar $q/Q$ has valuation $v_p(\mu)-D$. Lift $u,v$ to $\ell^\perp$ over $\ZZ_p$. The lift of $u$ is isotropic, hence has pairing ideal contained in $p^D\ZZ_p$, after extracting its primitive part. Thus $q(u,v)\in\mu\ZZ_p$. A primitive isotropic vector in the indicated sum would have a pairing of valuation $<v_p(\mu)$, a contradiction.
\end{proof}

\section{Sections over lines and the obstruction to a rational section}\label{ch:sections}

We show that vanishing of the character of Section~\ref{ch:periods} suffices for the existence of a rational section after deformation. We construct the evaluation maps for the other character classes and deduce numerical restrictions from them.

\subsection{Translations and the index}

Let $A^\vee\to U$ be the dual of $A\to U$. All torsor quotients below are by finite subgroups of $A$. We use the invariant torsion group $G_o$, its order $k$, and $M_{\mathrm{pol}}$ of Section~\ref{ch:periods}. For a nonzero integer $b_0$, write $K_{b_0}=\ker(b_0\lambda)$ on a smooth fibre and denote its perfect alternating theta pairing by $e_{b_0\lambda}$.

\begin{lemma}\leavevmode\label{jac:translation}%
\statementmark{3}{Lemma}{Global translations}
The elements of $G_o$ act on $X$ by automorphisms over $B$, trivially on $H^2(X,\ZZ)$.
\end{lemma}
\begin{proof}
An invariant torsion point gives an algebraic section of a finite étale group over $U$, and hence a birational translation of $X$. It is an isomorphism in codimension one. The strict transform of a relatively ample divisor is relatively ample since the relative Picard number is one and the restriction to the generic fibre is ample. Normality and relative Proj give an automorphism. It preserves the symplectic form since this form spans $H^{2,0}(X)$ and contraction with any vertical Hamiltonian is preserved over $U$. It acts trivially on the transcendental part by simplicity, and on the Néron--Severi plane since it fixes $\ell$ and preserves the pairing. The assertion follows by torsion-freeness of $H^2(X,\ZZ)$.
\end{proof}

\begin{lemma}\leavevmode\label{jac:theta}%
\statementmark{3}{Lemma}{The theta pairing and divisibility of the index}
Let $E\in H^2(X,\ZZ)$ with $b_0=q(E,\ell)\ne0$. Write $\chi(X,E)=\int_X\exp(E)\operatorname{td}(X)$.
\begin{enumerate}
\item One has $G_o\subset K_{b_0}$. For the radical $R_{b_0}$ of $e_{b_0\lambda}|_{G_o}$ one has
\[
 \sqrt{k/|R_{b_0}|}\ \bigm|\ \chi(X,E).
\]
\item For $b_0=j M_{\mathrm{pol}}$ and elementary divisors $d_1,\ldots,d_n$ of $\lambda$ one has
\[
 |R_{b_0}|\ \bigm|\
 \frac{M_{\mathrm{pol}}^{2n}d^2}k
 \prod_{i=1}^n\gcd(j,M_{\mathrm{pol}}d_i)^2 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By Proposition~\ref{per:formula} we have $M_{\mathrm{pol}}\mid b_0$. Dualizing $M_{\mathrm{pol}}\Lambda\subseteq D_o$ from Lemma~\ref{per:disc} gives $\Lambda_o\subseteq M_{\mathrm{pol}}^{-1}\Lambda^\#$, hence $G_o\subseteq K_{M_{\mathrm{pol}}}\subseteq K_{b_0}$. Choose a Hermitian line bundle of topological class $E$ and a unitary connection with invariant curvature, obtained by averaging the curvature and changing the connection by a one-form. Unitary lifts of the translations exist by Lemma~\ref{jac:translation} and can be modified to preserve the connection since $H^1(X,\RR)=0$. They are unique up to constant scalars. On a smooth fibre the curvature can be replaced by its translation-invariant representative without changing these lifts, since the difference has a $G_o$-invariant primitive by averaging. The commutator of the lifts is therefore the restricted theta pairing, up to inversion, by the theta group formula on the torus.

With an invariant metric the Dolbeault--Dirac index with this connection is a virtual projective representation for the same multiplier. Its ordinary index is the displayed Riemann--Roch integral. Every irreducible representation for this multiplier has dimension $\sqrt{k/|R_{b_0}|}$. Indeed the centre of the twisted group algebra has basis the elements of the radical, and each simple central summand has dimension $k/|R_{b_0}|$, by freeness over this centre. This gives the divisibility even for a nonalgebraic $E$. On $K_{M_{\mathrm{pol}}}$ the commutator for $b_0\lambda$ is the $j$-th power of that for $M_{\mathrm{pol}}\lambda$. The inverse image by multiplication by $j$ of the annihilator of $G_o$ contains $R_{b_0}$. Its order is the order of the $j$-torsion times the order of the intersection of the annihilator with $jK_{M_{\mathrm{pol}}}$, giving the divisibility.
\end{proof}

\subsection{The passage from smooth sections to holomorphic sections}

For a good line $C$ write $Y_C=f^{-1}C$. Use the differentiable marking of Section~\ref{ch:periods}. The periods of differences of smooth sections, modulo torsion, constitute $L$, and the affine monodromy in this coordinate is $p\mapsto gp+x_0-gx_0$, where $g$ is linear monodromy and $\pr_W x_0=x$. We call
$\xi=\pr_W(p-x_0)$
the label of the section. Thus the set of labels is $-x+J$. Changing the sign convention for the difference period changes both signs. Every label occurs, by Lemma~\ref{per:origin}. In particular
\begin{equation}\label{jac:diff}
 g\xi-\xi\in W_0\qquad\text{for every line monodromy element }g ,
\end{equation}
since the fixed projection of a difference within one orbit vanishes. We use only the free mixed period here. The possible changes of components by torsion are retained.

\begin{lemma}\leavevmode\label{jac:twist}%
\statementmark{3}{Lemma}{The degenerate twistor deformation}
Fix a free period over a good line.
\begin{enumerate}
\item A single projective member of the degenerate twistor family admits a holomorphic representative of every transport of this period to any good line.
\item On each line the representatives of a given transported free period form a single $G_o$-orbit.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\sigma$ here for the symplectic form, and $s$ for a section. For a smooth section $s$, choose local holomorphic origins in the components met by $s$ and smooth local logarithms $v_i$ of the differences. On overlaps the origins differ locally by a holomorphic logarithm, since their specializations lie in the same component and the relative exponential of the identity component is locally invertible. The periods are holomorphic. Thus the $\bar\partial v_i$ glue to an $\Omega_B^1|_C$-valued $(0,1)$-form. Its class vanishes precisely when $\bar\partial v_i=\bar\partial v$ for a global smooth Lie section $v$. Then the logarithms $v_i-v$ are holomorphic and give the desired translated section. The conormal sequence of $C$ identifies $H^1(C,\Omega^1_B|_C)$ with $H^1(C,\Omega_C^1)$ since the conormal bundle is $\cO_C(-1)^{n-1}$. It is represented there, up to sign, by $s^*\sigma$. Indeed in the cotangent description translation contributes $d(v_i|_{TC})$, and a holomorphic origin over a curve pulls $\sigma$ back to zero. The equality extends across the punctures by smoothness.

Put $z_s=\int_Cs^*\sigma$. This integral depends only on the free mixed period. Indeed by Lemma~\ref{per:origin} two representatives are homotopic after a torsion translation, which preserves $\sigma$ by Lemma~\ref{jac:translation}. It is unchanged under transport, by restriction of the global class of $\sigma$. With $\omega_B$ a K\"ahler form of class $c_1(\cO_B(1))$, use the degenerate twistor form
$\sigma-z_s f^*\omega_B$.
The resulting complex manifold is K\"ahler by Soldatenkov--Verbitsky \cite[Theorem~4.7]{SV24}. All members on the path with forms $\sigma-t z_s f^*\omega_B$, $0\le t\le1$, are K\"ahler by the same result. Constancy of the Betti numbers, Hodge decomposition and upper semicontinuity give locally constant Hodge numbers. In particular the members are simply connected with $h^{2,0}=1$. The local description by cotangent translation identifies the translation groups before and after the change. Indeed on a base ball choose a smooth $(1,0)$-primitive of the change of base form, using a local potential. For such a primitive $\alpha$, take the vertical real vector field $\zeta$ defined by $\iota_\zeta\sigma=f^*\alpha$, including over the discriminant by Lemma~\ref{geo:group}. The flow exists for all time on the compact fibres and satisfies $\mathcal L_\zeta\sigma=f^*d\alpha$. For the flow $\varphi_t$ one has
\[
 \varphi_t^*\sigma=\sigma+t f^*d\alpha,\qquad
 T^{0,1}_t=\ker(\sigma+t f^*d\alpha).
\]
Hence $\varphi_1$ identifies the new complex structure with the original one. Two choices differ by a translation, since the vertical Hamiltonians commute and the difference of the primitives is a closed holomorphic one-form. The vertical Hamiltonians and the period lattice are unchanged. On a transverse line the identifications extend to the full smooth Néron loci by the same local translations, including over the punctures. Since $\int_C\omega_B=1$, the new obstruction has integral $z_s-z_s=0$ on every transported branch. Integration identifies $H^1(C,\Omega_C^1)$ with $\CC$, so the obstruction vanishes. Scaling the correcting smooth logarithm gives a homotopy, hence the corrected holomorphic sections have the prescribed periods.

In particular the family of differentiable torsors over the good lines, its marking and the affine transport of free periods can all be kept fixed during the deformation. The translation groups glue with unchanged law because the changes of local identifications act by conjugation by translations. The fibre complex structures and the primitive polarization are unchanged. Thus $L,P,T_{\QQ},W,J$ are the same, and so is $x$ for a fixed marking. Indeed $x\in W$ is the unique solution of $c=x-gx$ for all line monodromies $g$, since $W$ has no nonzero invariant vector. This argument compares the affine transport without requiring a common holomorphic origin on the different torsors.

The Beauville--Bogomolov dual of a section curve is rational of type $(1,1)$ and pairs to one with $\ell$. Adding a large multiple of $\ell$ gives positive square, so projectivity follows from the projectivity criterion for hyper-K\"ahler manifolds. The period changes by a multiple of $\ell$, so the Hodge structure on $\ell^\perp/\QQ\ell$ is unchanged. It has no nonzero rational $(1,1)$-class by the original choice of period. Thus any rational $(1,1)$-class orthogonal to $\ell$ is proportional to $\ell$. If $u_s$ is the dual of the section curve, $q(u_s,\ell)=1$. Consequently $\NS_{\QQ}=\QQ\ell\oplus\QQ u_s$.

The torsion of the period group is $G_o$ by Section~\ref{ch:periods}. Each torsion period is realized by the invariant torsion section extending over the line by the Néron property. A difference with zero integral period lies in the identity component at each puncture by Lemma~\ref{per:models}. Its local holomorphic logarithms have a difference cocycle in $j_{C*}\Lambda$ that vanishes in $H^1(C^\circ,\Lambda)$, hence in $H^1(C,j_{C*}\Lambda)$ by Leray. It therefore has a global logarithm in $H^0(C,\Omega_B^1|_C)=0$. This proves the last assertion, including at punctures with disconnected group.
\end{proof}

\begin{proposition}\leavevmode\label{jac:criterion}%
\statementmark{3}{Proposition}{From the zero character to a rational section}
If $\delta=0$ on $J^\vee$, then $X$ deforms to a projective Lagrangian fibration with a rational section.
\end{proposition}
\begin{proof}
By Proposition~\ref{per:character}, $\delta=0$ implies $x\in(J^\vee)^\vee=J$. Choose $p\in L$ with $\pr_W p=x$. For each linear monodromy operator $g$ we have $gp+x-gx=p$, since $p-x\in T_\QQ$. By Lemma~\ref{jac:twist}, a single projective member of the deformation admits holomorphic representatives of this free period on all good lines.

On this member fix an ample bundle. All the section curves under consideration have the same degree, by transport and the trivial action of $G_o$ on degree two. Each curve is isomorphic to $\PP^1$, so for common degree $d_0$ their Hilbert polynomial is $d_0t+1$. In the corresponding relative Hilbert scheme over the space of good lines take the open subscheme of graphs of sections. The prescribed free period defines a union of connected components, since it is invariant and locally constant in families. The analytic and algebraic connected components agree. These finitely many components cover the base by Lemma~\ref{jac:twist}, so some irreducible component dominates. This construction of a dominating family also works after passing to the finite orbit cover of any transported free period. On the marked incidence the evaluations of the prescribed sections agree modulo $G_o$ by Lemma~\ref{jac:twist}. More explicitly, take the reduced dominating family and a generically finite multisection of it over the line space. After shrinking the base, the multisection is finite étale. On the marked incidence pulled back to the double fibre product of that cover, the two quotient evaluations agree at every closed point and hence as morphisms. Descent gives an evaluation over the function field of the incidence. For the invariant free period the orbit cover has degree one. The generic fibre of this incidence over $B$ is therefore open in $\PP^{n-1}_{\CC(B)}$, and its evaluation takes values in the geometric quotient $X_\eta/G_o$ over the generic point $\eta$ of $B$. After base change to an algebraic closure of $\CC(B)$, join two general points of the domain by a line. The restriction to this line extends by properness and is constant since an abelian torsor contains no rational curves. The resulting point is fixed by the Galois group and hence is defined over $\CC(B)$.

Write $U'\subset U$ for an open set on which this section is defined, and $E\to U'$ for its pullback of the finite étale quotient map by $G_o$. For a general line $C$ the chosen holomorphic section above $C$ lifts the quotient section on a dense open of $C\cap U'$, hence on $C\cap U'$ by separatedness. The group $G_o$ is constant, so $E$ splits there. By the Lefschetz theorem for complements,
$\pi_1(C\cap U')\to\pi_1(U')$
is surjective. The monodromy of $E$ is therefore trivial. A component of $E$ maps isomorphically to $U'$, giving a rational section of the deformed fibration.
\end{proof}

\subsection{Integral evaluations}

Assume $W\ne0$ and take a very general $b\in U$. Consider the star $P_b=\PP(T_bB)$. For any orbit in $W$ its cover of good directions is the finite étale cover associated to the permutation action on the orbit, by the Riemann existence theorem. We call the normalization of $P_b$ in this cover the star cover of the orbit. For extension to the normal star cover assume $A_b$ simple and the period differential injective at $b$. Proposition~\ref{gn:monodromy} establishes these hypotheses independently of the evaluations. We identify $H^1(A_b^\vee,\ZZ)$ with $\Lambda$ by the convention $u\mapsto(\alpha\mapsto-\alpha(u))$ on $\Lambda^\vee$.

\begin{lemma}\leavevmode\label{jac:star}%
\statementmark{3}{Lemma}{Connected covers on stars}
A connected finite étale cover of the good lines stays connected on the good directions of a general star.
\end{lemma}
\begin{proof}
By the incidence comparison of Section~\ref{sec:all-radonhigher}, the inclusion of these directions into the space of good lines induces a surjection on fundamental groups.
\end{proof}

\begin{lemma}\leavevmode\label{jac:dual}%
\statementmark{3}{Lemma}{Integral dual evaluations}
Every $v\in J^\vee=W\cap P$ defines a dual evaluation $\nu_v$ to $A_b^\vee$ on its star cover. The evaluations are additive on common covers. Their rational degree-one pullbacks extend linearly to all $v\in W$.
\end{lemma}
\begin{proof}
By the integral Leray sequence in Proposition~\ref{per:saturation}, the mixed lift of $v\in P$ of degree zero on the differentiable section is integral. Any two integral lifts of the same $v$ with zero fibre restriction and zero ruling degrees differ by a multiple of $F=\ell|_{Y_C}$. The class is of type $(1,1)$ by Proposition~\ref{per:saturation}, since its image modulo $F$ has that type in the variable part and $F$ has type $(1,1)$. Also $H^1(Y_C,\cO)=0$. The corresponding line bundle, unique up to pullback from $C$, gives the dual section on $C^\circ=C\cap U$. With the convention $a\mapsto t_a^*\mathcal L\otimes\mathcal L^{-1}$ for the polarization of a line bundle $\mathcal L$, use the inverse of the degree-zero restriction as $\nu_v$. The sign compensates for the minus in the mixed lift of Section~\ref{ch:periods}. More precisely, identify $H_1(A_b^\vee,\ZZ)$ with $\Lambda^\vee$ by pairing the Chern class of the Poincaré bundle against a dual cycle followed by a primal cycle. The polarization on homology then sends $a$ to $\lambda(a,\cdot)$, by pulling the bundle back via addition and removing the two pure terms. On degree one the pullback therefore sends $u$ to $a\mapsto-\lambda(a,u)=\lambda(u,a)$. The logarithm cocycle has class $v$ on $C^\circ$ by the Betti coordinate computation of Section~\ref{sec:all-linecomparison}. One may take a holomorphic origin on $C^\circ$. Indeed this curve is Stein and retracts to a graph, so $H^1(C^\circ,\Lie A)=H^2(C^\circ,\Lambda)=0$ and the analytic exponential sequence trivializes the torsor. The see-saw principle identifies the inverse bundle with the pullback of the Poincaré bundle up to a line bundle from the base. Its mixed term is $\sum\lambda_{ij}v^i\wedge dz^j$, unchanged by translation of the origin modulo base forms. This gives the asserted sign. In particular distinct integral labels give different sections, and additivity has no torsion indeterminacy.

To obtain a family, work on the orbit cover of the good lines and denote the smooth projective family of inverse images by $g$. On a sufficiently small contractible Stein open $S$ there is a flat integral lift of $v$, by the exact sequence of Proposition~\ref{per:saturation}. It gives a class in $H^2(g^{-1}S,\ZZ)$ by local triviality. Its image in $H^2(g^{-1}S,\cO)=H^0(S,R^2g_*\cO)$
vanishes by fibrewise Hodge type and base change. Thus the exponential sequence gives a holomorphic line bundle. On overlaps the lifts differ fibrewise by multiples of $F$, so their restrictions give the same section of the dual family on the marked incidence over $U$.

For algebraicity, after a fixed ample twist on a smaller $S$ the line bundle is generated on each fibre and has vanishing higher direct images. Lift a nonzero section of one fibre, shrinking $S$ so that its zero scheme is a family of effective Cartier divisors flat over $S$. This gives a local analytic section of the relative Hilbert scheme of the fixed Hilbert polynomial. On the open of relative Cartier divisors the untwisted Chern class, its fibre and ruling degrees and its mixed image are locally constant under transport. Retain the connected components with zero fibre restriction, zero ruling degrees and image $v$. They are algebraic, and some irreducible component dominates the orbit cover since the image contains $S$. Restrict the universal divisor to a generically finite multisection and undo the twist. On the marked incidence the dual sections agree on the double fibre product over a dense open, by uniqueness modulo $F$. Thus the analytic section is rational. It is regular on the smooth marked incidence over $U$ by extension for abelian schemes.

Let $\pi\colon \widetilde P\to P$ resolve the normal star cover $P$. Pull the universal line through $b$ back to $\widetilde P$ and restrict its incidence to marks in $U$. This space is smooth. The rational evaluation extends there by the extension theorem for abelian schemes. On a connected exceptional fibre it gives a family of sections over a fixed line meeting $U$ at $b$. The constant trace of the restricted abelian scheme vanishes. Indeed a nonzero map from a constant abelian variety extends over the smooth part of the line. Its rank on first homology is locally constant, so the image at $b$ is positive-dimensional. Simplicity makes this image the entire fibre. A complementary constant factor to the connected kernel then gives an isogeny along an open neighbourhood of $b$, contradicting injectivity of the period differential there. By Lang--Néron \cite{LN59}, only countably many sections occur. At $b$ the image of each connected fibre of $\pi$ is thus a connected algebraic set with at most countably many points, hence a point. The reduced image of the graph in $P\times A_b^\vee$ is proper, quasi-finite and birational over $P$, hence isomorphic to $P$ by normality.
\end{proof}

For $a_0\in V=H^1(A_b^\vee,\QQ)$ and $v\in W$ choose $m>0$ with $mv\in J^\vee$. Put $X_v(a_0)=m^{-1}\nu_{mv}^*a_0$. The orbit covers for $v$ and $mv$ coincide, and additivity makes this definition independent of $m$. If the moving images are saturated, the lifting criteria of Section~\ref{sec:all-lift} apply without change to monodromy-stable overlattices of the integral labels. In fact the lifting torsor there is constructed solely from the additive maps in Lemma~\ref{jac:dual}. Saturation and $\sum_i E_i=\Lambda$ give $(A_b^\vee[N_0])^{\pi_1(U)}=0$ for all $N_0>0$. For precision, on a quotient of labels killed by $N_0$, use the criterion there that each nonlinear tangent inertia acts trivially on the quotient and has fixed representatives of its generators. The obstruction over a general pencil then comes from the punctures indexed by the fixed bad points of a general plane. With trivial quotient action it vanishes by the preceding torsion assertion. The same holds for a $p$-primary quotient acted on by a $p$-group, by the filtration by trivial simple quotients of Section~\ref{sec:all-lift}. In the remaining case the criterion using generation by nonlinear moving images, or its quotient by the annihilator, is exactly the one there. Without saturation we use this argument only with the indicated torsion or annihilator hypothesis.

\begin{proposition}\leavevmode\label{jac:affine}%
\statementmark{3}{Proposition}{Evaluation modulo invariant torsion}
For $m'\in\ZZ$ and $\xi\in -m'x+J$, the classes $X_\xi(a_0)$ on the actual orbit cover of $\xi$ are pullbacks by a morphism to a torsor under $A_b/G_o$. With the rational identification via $\lambda$, they are integral for $a_0\in D_o=H^1(A_b/G_o,\ZZ)$.
\end{proposition}
\begin{proof}
First take $m'=1$. Choose a free period above $\xi$. Its orbit is in bijection with the orbit of the label by the fixed and variable decomposition. Apply Lemma~\ref{jac:twist} to this orbit and apply the Hilbert scheme construction of Proposition~\ref{jac:criterion} on its finite label cover. This gives the evaluation $\phi_\xi$ in the quotient torsor. The extension proof in Lemma~\ref{jac:dual} works also here since the sections over a fixed line, if present, form a torsor under a group of zero trace. Over a fixed $b$ the underlying complex torsors in all these twists are canonically identified. Their analytic translation groups over $U$ agree by the local translations of Lemma~\ref{jac:twist}.

Within the orbit the difference $\phi_{g\xi}-\phi_\xi$ is evaluation of a section of the translation group with free period $g\xi-\xi\in W_0$, modulo $G_o$. This evaluation depends only on the difference of periods since a zero free period gives precisely $G_o$. Thus all integral relations between differences hold in the quotient, also between differences obtained on distinct twists. Indeed each difference is taken within one twist before passing to the common translation group on the line. An integral relation among the free periods gives there a holomorphic section with torsion period, necessarily in $G_o$ by Lemma~\ref{jac:twist}.

For $\xi=m' z+v$, $z=-x$, $v\in J$, take
$\Phi_\xi=(m'-1)\phi_z+\phi_{z+v}$
in the corresponding multiple of the quotient torsor, using its opposite for negative coefficients. Transport both terms by the same line monodromy to define the other branches. The preceding difference rule shows that the stabilizer of $\xi$ fixes this sum, so it descends to the orbit cover. For this assertion the difference of the two sums for $\xi$ and $g\xi$ is the evaluation modulo $G_o$ of the sum of section differences with free period $(m'-1)(gz-z)+g(z+v)-(z+v)=g\xi-\xi$.
This applies with either sign of $m'$ and gives zero whenever $g$ stabilizes $\xi$. The maps can first be added on the normalization in a common finite Galois cover of the good directions. Equality on the dense open extends by separatedness, and the quotient of this normalization by the stabilizer is the normal orbit cover. This also constructs the map for $m'=0$.

Put $M=M_{\mathrm{pol}}$. The induced isogeny $\bar\lambda_M\colon A_b/G_o\to A_b^\vee$ has degree-one pullback $M\Lambda\subset D_o$ in the rational coordinates. For a section difference of period $v'\in W_0$, its image under this isogeny agrees with $\nu_{Mv'}$ up to torsion. Indeed $Mv'\in P\cap W$ by Lemma~\ref{per:disc}. Let $t_s$ be translation by the section difference on the original torsor over $C^\circ$. The bundle $t_s^*\beta\otimes\beta^{-1}$, writing $\beta$ also for the chosen bundle, represents $b\lambda(s)$ fibrewise. Its mixed coefficient is $-bv'$ by the calculation of Lemma~\ref{per:degree}. The bundle defining $\nu_{Mv'}$ has coefficient $-Mv'$ by inversion. Comparing after multiplication by $M$ and $b$ respectively gives equality of the rational periods. After multiplication to kill the finitely many Néron components and torsion periods, the difference has a global holomorphic logarithm on $C$. The polarization and a reverse isogeny extend by the Néron property. Their composites are multiplication by a nonzero integer by density, so their differentials are isomorphisms of Lie bundles in characteristic zero. The dual Lie bundle is thus also isomorphic to $\Omega_B^1|_C$ and this logarithm vanishes. At the fixed mark the remaining difference is a morphism with values in the torsion of a fixed abelian variety on a dense open of the common cover. Its image is constructible and countable, hence finite. It is constant on each irreducible component and has zero pullback on degree one.

Write $\cO_\xi$ for the orbit of $\xi$ and $l=|\cO_\xi|$. Its sum is invariant in $W$, hence zero. By \eqref{jac:diff} and $\xi\in-m'x+J$ we get $l\xi=\sum_{\xi'\in\cO_\xi}(\xi-\xi')\in W_0$. The sum of the maps over all branches descends to $P_b$, hence is constant. Choosing origins, summing the differences on a common splitting cover gives
\[
 [l]\bar\lambda_M\Phi_\xi=\nu_{Ml\xi}+\text{constant}
\]
on each connected component. Dividing on rational degree one by $Ml$ proves the assertion. Pullback by a finite surjection is injective rationally here, by trace on the smooth open and the degree-one injection from the normal cover. Integrality on $D_o$ follows from the morphism $\Phi_\xi$ itself.
\end{proof}

\subsection{Moments and the divisor covered by sections}

Assume that $W\ne0$ is absolutely simple and the very general fibre has Hodge group $\Sp(V,\lambda)$. We give $W_\RR$ the Euclidean form $-(\, ,\,)$, write $\|v\|^2=-(v,v)$ and denote the corresponding Laplacian by $\Delta_W$. On a common finite Galois star cover of degree $D'$, let $H_0$ be the hyperplane class from the star and let $\eta_v$ be the pullback of the rational dual polarization by the linear evaluation of $v$. For rational $v$ multiply to an integral dual label and divide the pulled-back polarization by the square of the multiplier. The rank of the resulting morphism at a general point is the \emph{evaluation rank} of $v$. It is independent of the multiplier by additivity. Set
\[
 F_j(v)=\frac{\int H_0^{n-1-j}\eta_v^j}
 {D'\,n(n-1)\cdots(n-j+1)},\qquad
 L_j(v)=|\cO_v|F_j(v)
\]
for $v\in W$ and $0\le j\le n-1$, where $\cO_v$ is the full orbit and the empty product is one. The degree-$2j$ polynomial $F_j$ in $v$ extends to $W_\RR$. We write $F_j$ and $L_j$ when $v$ is fixed.

\begin{proposition}\leavevmode\label{jac:moments}%
\statementmark{3}{Proposition}{The moments of the evaluation}
The following formulas hold.
\begin{enumerate}
\item $F_0=1$, $F_1(v)=\|v\|^2/w$, $\Delta_W F_j=2j F_{j-1}$ for $j>0$, with the positive Euclidean metric on $W$.
\item $F_j(v)>0$ precisely for evaluation rank at least $j$, and
$F_{j+1} F_{j-1}\le (n-j+1)F_j^2/(n-j)$ for $1\le j<n-1$.
\item Let $D_1\subset V$ be a full lattice such that $X_v(D_1)$ is integral on the orbit cover. Write $\epsilon_1\mid\cdots\mid\epsilon_n$ for the rational alternating elementary divisors of $\lambda|_{D_1}$, where $a\mid b$ means $b/a\in\ZZ$. Then
$L_j\epsilon_1\cdots\epsilon_j\in\ZZ$.
One can take $\Lambda$ for a dual label and $D_o$ for a label of Proposition~\ref{jac:affine}, and the sum lattice if both apply.
\end{enumerate}
\end{proposition}
\begin{proof}
For an orthonormal basis $v_1,\ldots,v_w$ the trace formula is
\[
 \sum_i X_{v_i}(a_0)X_{v_i}(a'_0)=\lambda(a_0,a'_0)H_0 .
\]
We apply the plane calculation in Subsections~\ref{sec:radon-sub2} and~\ref{sec:radon-sub7}. The input is the rational middle extension of $V$, absolutely simple on a general plane by Proposition~\ref{gn:monodromy} and Lefschetz surjectivity. By the incidence comparison of Section~\ref{sec:all-radonhigher}, a general pencil has the full line monodromy. Thus $W\ne0$ gives a nonconstant full-support summand of the plane transform, excluding summands on smaller supports. The pencil duality calculation only uses this transform and the vanishing of the invariants and coinvariants of $V$ on the good lines. By Lemma~\ref{jac:dual} the rational logarithm class of each dual evaluation on a good line is parabolic and equals its label. Thus the Gysin comparison in Section~\ref{sec:all-linecomparison} applies without an origin on $X$ or a saturation assumption on $(T_i-1)\Lambda$.

For $v\in J^\vee$ let $\Gamma_v$ be the complete orbit cover of the pencil. By \eqref{eq:orbit},
\[
 \int_{\Gamma_v}X_v(a_0)X_v(a'_0)
 =\frac{|\cO_v|\|v\|^2}{w}\lambda(a_0,a'_0).
\]
On the inverse image of the pencil in the common cover the integral is multiplied by $D'/|\cO_v|$. By additivity the resulting quadratic identity extends from $J^\vee$ to $W_\RR$. Summing over the orthonormal basis gives $D'\lambda(a_0,a'_0)$. The sum in the trace formula is deck invariant, and the invariant part of degree two is $\RR H_0$ by the finite quotient formula. Since $H_0$ has degree $D'$ over the pencil, the trace formula follows.

Take a symplectic basis $a_h,b_h$ of $V$ over $\QQ$, and write $\partial_i$ for differentiation in the label direction $v_i$. In the positive dual convention,
$\eta_v=\sum_h X_v(a_h)X_v(b_h)$.
The trace identity gives
\[
 \Delta_W\eta_v=2nH_0,\qquad
 \sum_i(\partial_i\eta_v)^2=-2H_0\eta_v .
\]
Indeed in the second formula only the cross terms with the same index $h$ survive. Moving the degree-one factors into the order in the trace contributes the minus sign. The product rule gives
$\Delta_W(\eta_v^j)=2j(n-j+1)H_0\eta_v^{j-1}$,
which yields the stated recurrence. Also $F_0=1$ by the degree of the cover, and $F_1$ is an invariant quadratic form, so $F_1=\|\cdot\|^2/w$ by absolute simplicity and the recurrence.

On a resolution $\eta_v$ is represented by a semipositive form whose rank is the rank of the evaluation differential, and $H_0$ has a representative positive where projection to the star is étale. This proves the strict positivity criterion. Khovanskii--Teissier for these nef classes gives the inequality after division by the indicated falling factorials. On the orbit cover the linear cut of dimension $j$ defines an alternating functional of $2j$ degree-one pullbacks. After clearing denominators this is the functional of an algebraic cycle. The full symplectic Hodge group makes it proportional to $\lambda^j/j!$. Evaluation on the $j$-th power of the dual polarization gives the scalar $|\cO_v|F_j$, since the pairing with $\lambda^j/j!$ is $n!/(n-j)!$. The functional is integral on $D_1$, by pulling the $2j$ integral classes to a resolution and pairing their product with $H_0^{n-1-j}$ there. In an elementary-divisor basis its values generate the ideal $L_j\epsilon_1\cdots\epsilon_j\ZZ$, proving (c).
\end{proof}

\begin{corollary}\leavevmode\label{jac:quotient}%
\statementmark{3}{Corollary}{Divisibility on the quotient}
For a nonzero label as in Proposition~\ref{jac:affine}, put $C_1=L_1$. Then $kC_1^{n-1}/d$ and $kC_1/d_n$ are positive integers.
\end{corollary}
\begin{proof}
Let $\delta_1,\ldots,\delta_n$ be the alternating elementary divisors on the homology lattice $\Lambda_o$ of $A_b/G_o$. Since $\Lambda\subset\Lambda_o$, the Smith inequalities at every prime give $\delta_i\mid d_i$, and $\prod_i d_i/\delta_i=k$. Indeed a matrix of the restricted pairing is obtained by integral multiplication on either side. The elementary divisors on $D_o$ are $1/\delta_n,\ldots,1/\delta_1$. Proposition~\ref{jac:moments}(c) gives $C_1/\delta_n\in\ZZ$. Since $\delta_i\mid\delta_n$, every $C_1/\delta_i$ is integral. Also $\delta_1^{-1}$ is integral since $\delta_1\mid d_1=1$. Now
$kC_1^{n-1}/d=\delta_1^{-1}\prod_{i>1}(C_1/\delta_i)$
and $d_n/\delta_n\mid k$.
\end{proof}

Take a single section label $\xi\in-x+J$ on the member of Lemma~\ref{jac:twist}. Put $h_\xi=h-\|\xi\|^2$ and let $b_\xi$ be the least positive algebraic fibre coefficient there. We use the parabolic pairing $(\, ,\,)$ of Section~\ref{ch:periods}, negative on $W$. Proposition~\ref{per:formula} gives
\[
 b_\xi=\min\{b'>0:M_{\mathrm{pol}}\mid b',\
 b'((\xi,p)-(p,p)/2)\in\ZZ\ \text{for all }p\in L\}.
\]
To see this, use a holomorphic representative as origin on the marked line. To construct the corresponding uniform rigidified class algebraically, extend half the symmetric Poincaré representative of $2\lambda$, correct its multidegrees by the finite component matrices and rigidify at the section. On the smooth part symmetry kills the mixed term, and the marking fixes the base term, giving the class of Lemma~\ref{per:heights}. In the new marking the variable part of the shift is $x-\pr_W p=-\xi$, where $p$ is the chosen free period. The marked class is algebraic, and $\widehat{\xi}$ is of type $(1,1)$ by Proposition~\ref{per:saturation}. Thus in Proposition~\ref{per:formula} an algebraic class must have $v\in T_{\QQ}\cap H^{1,1}=0$, where the Hodge structure on $T_{\QQ}$ is that of $\ell^\perp_\QQ/\QQ\ell$. Conversely with zero correction the integral lift is algebraic since its restriction to the inverse image of the line is of type $(1,1)$, and the restriction of the symplectic form is nonzero. The two expressions for $\pm\xi$ in the congruence sum to $-b'(p,p)\in\ZZ$. With degree zero on the marked section we get a basis $E,\ell$ of the Néron--Severi group with
\[
 q(E,\ell)=b_\xi,\qquad q(E)=b_\xi^2 h_\xi,\qquad
 u_\xi=E/b_\xi-h_\xi\ell,\qquad q(u_\xi)=-h_\xi .
\]
Here $u_\xi$ represents the degree functional on every section curve in this orbit, including all its torsion translates. Indeed $q(u_\xi,\ell)=1$, $q(u_\xi,E)=0$.
The degrees of $\ell,E$ are constant by transport and Lemma~\ref{jac:translation}. Both the degree functional and $q(u_\xi,\cdot)$ vanish on the transcendental part by Hodge type.

\begin{proposition}\leavevmode\label{jac:divisor}%
\statementmark{3}{Proposition}{The divisor swept out by section curves}
Suppose the evaluation rank of $\xi$ is $n-1$. Let $Z$ be the reduced closure of the union of the sections of the orbit over general lines, including all their torsion translates. Put $c_Z=kL_{n-1}(\xi)/d$. Then
\begin{enumerate}
\item $[Z]=c_Z u_\xi$ and $c_Z\in b_\xi\ZZ_{>0}$.
\item $c_Z h_\xi\in\ZZ_{\le2}$ and $c_Z^n d/k\in\ZZ_{>0}$.
\end{enumerate}
In particular $h_\xi\le2/b_\xi$.
\end{proposition}
\begin{proof}
The free periods of the orbit give a connected finite cover of the good lines. Over a dense open of this cover the Hilbert scheme construction of Proposition~\ref{jac:criterion} supplies representatives. Taking all $G_o$-translates accounts for every representative there by Lemma~\ref{jac:twist}. Take an irreducible component of this family dominating the space of lines. The fibres of this family over general lines are finite by Lemma~\ref{jac:twist}. Its dimension is therefore $\dim\Gr(2,n+1)=2n-2$. Each dominating component maps densely to the connected orbit cover, so these components are permuted transitively by $G_o$. At a general member $s(C)$ one has
\[
 0\longrightarrow\Omega_B^1|_C\longrightarrow s^*T_X
 \longrightarrow T_B|_C\longrightarrow0
\]
by submersivity and symplectic duality. Split $T_B|_C=T_C\oplus\cO_C(1)^{n-1}$. The summand $\Omega_C^1\subset\Omega_B^1|_C$ pairs perfectly with $ds(T_C)$ by symplectic duality. Thus their sum is a symplectic direct summand. Its orthogonal complement, isomorphic to $T_C^\perp/T_C$, fits into
\[
 0\longrightarrow\cO_C(-1)^{n-1}
   \longrightarrow T_C^\perp/T_C
   \longrightarrow\cO_C(1)^{n-1}\longrightarrow0 .
\]
Since $\operatorname{Ext}^1(\cO_C(1),\cO_C(-1))$ has dimension one, row and column operations on the extension matrix split the extension into copies of $\cO_C^2$ and $\cO_C(1)\oplus\cO_C(-1)$. The nonsplit rank-two extension is the Euler sequence twisted by $\cO_C(-1)$. The normal bundle is the direct sum of $\cO_C(-2)$ and this extension, hence $h^0(C,N_{s(C)/X})=2n-2$. Forgetting the line is generically injective on this family of curves in $X$, since a curve determines its image under $f$. In characteristic zero the differential is therefore injective at a general point, and the equality of dimensions shows that it supplies every section of the normal bundle. Thus the image of the differential of marked evaluation is the globally generated part of $s^*T_X$, of constant rank along the curve. The incidence projects dominantly to the $n$-dimensional base, and over a very general mark the rank is $n-1$ by hypothesis, unchanged by the finite étale quotient by $G_o$. Thus the general rank is $2n-1$. The only negative summand is the already identified $\cO_C(-2)$, so the splitting is
$\cO_C(2)\oplus\cO_C^{2n-2}\oplus\cO_C(-2)$.
In particular the quotient by the tangent image is $\cO_C(-2)$.

The symplectic form on the marked family is pulled back from the parameter space by the relative differential sequence for a projective line bundle. Thus the section direction at a general smooth point of the image is the characteristic line of the divisor. Two general sections through that point have the same germ by uniqueness of the integral curve. The evaluation is therefore generically one-to-one on each component and distinct components have different images. We take the parameter spaces in the Hilbert scheme, so the curves have no auxiliary labelling multiplicity.

For a prime component $Z'$ and a divisor class $a_0$, fibre integration on the marked family gives
\[
 \int_X[Z']a_0(\sigma\bar\sigma)^{n-1}
   =(a_0\cdot s(C))\int_X[Z']\ell(\sigma\bar\sigma)^{n-1}.
\]
One may use a smooth projective resolution of the family and of the rational evaluation. The two-form on the dense open comes from the base of the family. Pull it back by a rational section of the projective line bundle. The resulting rational map from a smooth projective model of the parameter space to $X$ is defined in codimension one, hence its pullback of the symplectic form extends by Hartogs. The two pullbacks agree on the resolved incidence by density. In the polarized Fujiki formula both integrals are the same nonzero constant times $q([Z'],a_0)$ and $q([Z'],\ell)$, respectively, by Hodge type. Since $(a_0\cdot s(C))=q(u_\xi,a_0)$ and the Néron--Severi plane is nondegenerate, $[Z']=q(\ell,Z')u_\xi$.

On a very general fibre the image in $A_b/G_o$, up to translation, is reduced and generically parametrized with degree one by the orbit cover, by the same uniqueness of the characteristic curve after taking all translates. Its inverse image is $Z$ on the fibre, with multiplicity one by generic reducedness in characteristic zero. We have $[Z]|_{X_b}=q(\ell,[Z])\lambda$. Writing $\bar\lambda$ for the rational class on the quotient pulling back to $\lambda$, we obtain
\[
 n!d\,q(\ell,[Z])=\int_{Z_b}\lambda^{n-1}
        =k\int_{Z_b/G_o}\bar\lambda^{n-1}
        =k\,n!L_{n-1}(\xi)
\]
by Proposition~\ref{jac:affine}. Hence $q(\ell,[Z])=kL_{n-1}(\xi)/d=c_Z>0$ and $[Z]=c_Zu_\xi$. The basis $E,\ell$ gives $c_Z\in b_\xi\ZZ$. For the descended divisor $\bar Z_b$ on $A_b/G_o$, Riemann--Roch gives $\chi(\cO(\bar Z_b))=\bar Z_b^n/n!=c_Z^n d/k\in\ZZ_{>0}$. Finally the differential of a local equation of the reduced divisor along a general section annihilates the tangent image computed above. It gives a generically nonzero map $\cO_C(-2)\to\cO_C(Z)$. Hence $-c_Z h_\xi=\deg_{s(C)}Z\ge-2$, including when the divisor is singular along part of the curve.
\end{proof}

\subsection{A compactification of the translation scheme}

\begin{lemma}\leavevmode\label{jac:neutral}%
\statementmark{3}{Lemma}{The compactified translation scheme}
There exists a projective primitive symplectic variety $Y\to B$ with $\QQ$-factorial terminal singularities such that
\begin{enumerate}
\item $Y$ contains the smooth graph group $\mathcal G$ of Lemma~\ref{geo:group} and has $k$ disjoint sections in its smooth locus,
\item at the general point of every divisor of $B$ the fibration is étale locally isomorphic to $X\to B$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $p\colon\mathcal G\to B$ for the structure map. Over $U$ the difference map $d\colon X_U\times_U X_U\to A$ is smooth and surjective with connected fibres, the orbits of simultaneous translation. Contraction of $\pr_1^*\sigma-\pr_2^*\sigma$ by a diagonal Hamiltonian vector field gives zero, since the two contractions are pullbacks of the same base covector. These fields span $\ker d_*$. Thus the form is horizontal and, by closedness and Cartan's formula, constant along the fibres in local submersion coordinates. It descends to a unique closed form $\sigma_{\mathcal G}$ on $A$. It is algebraic, as can be seen by pulling back along étale local sections of $d$.

For an étale local origin $s$ in the submersion locus, let $o_s(g)=g\cdot s(p(g))$. Then $\sigma_{\mathcal G}=o_s^*\sigma-p^*s^*\sigma$ over $U$. Such origins exist at general divisorial points by Lemma~\ref{per:models}. The same expression extends the form there by Lemma~\ref{geo:group}, and the extensions agree by density. The remaining inverse image has codimension at least two by smoothness of $p$, so the form extends over $\mathcal G$. For addition $m$ we have
\[
 m^*\sigma_{\mathcal G}=\pr_1^*\sigma_{\mathcal G}+\pr_2^*\sigma_{\mathcal G}.
\]
Indeed pulling back by $(x,y,z)\mapsto(x-y,y-z)$ over $U$ gives $\pr_1^*\sigma-\pr_3^*\sigma$ on both sides, and the identity extends by density. At the identity the vertical-horizontal pairing is the evaluation pairing $\Omega_B^1\otimes T_B\to\cO_B$ by the Hamiltonian description over $U$ and hence everywhere. The vertical-vertical pairing is zero. Thus the form is nondegenerate there. Translation by a local section $t$ adds $p^*t^*\sigma_{\mathcal G}$ and preserves $\sigma_{\mathcal G}^n$, since any term involving a base two-form has more than $n$ base differentials. Smoothness gives a local section through every point, proving nondegeneracy everywhere.

Let $Z$ be any smooth projective compactification of $\mathcal G$. Resolve the graph of the rational difference map from the closure of $X_U\times_U X_U$ in $X\times_B X$ to $Z$. The resulting morphism to $Z$ is projective and dominant, and the pullback of the rational form on $Z$ is regular, being the difference of the two pullbacks from $X$. Take a closed point of the generic fibre of this morphism and resolve its closure. This gives a smooth projective variety mapping generically finitely onto $Z$, still with regular pullback. For any prime divisor of $Z$ there is a prime divisor above it dominating it, by surjectivity and the principal ideal theorem. Tangential differentials remain independent in the residue field by separability. For a parameter $t$ with $t=u s^e$ upstairs, $u$ a unit, the basis with normal differential $dt/t$ pulls back to a basis with normal differential $ds/s$ up to an invertible change. Negative orders of coefficients in this logarithmic basis persist, and a nonzero logarithmic residue is multiplied by $e$. Both are excluded by regularity of the pulled-back difference form.

The morphism $\mathcal G\to B$ is smooth and surjective, and is a Lagrangian fibration over $U$. The total space is smooth, quasi-projective and symplectic. Since $\sigma_{\mathcal G}$ extends to $Z$, Saccà \cite[Theorem~2.3]{Sac24}, applied with domain of definition the whole base $B$, gives a $\QQ$-factorial terminal symplectic compactification $Y$ projective over $B$. A generically finite multisection of $X$ of degree $l$, obtained by general hyperplane cuts, gives a dominant rational map $X\dashrightarrow Y$ by summing differences from its $l$ points. It is a translate of multiplication by $l$ on the geometric generic fibre. Thus forms on a resolution of $Y$ inject into forms on $X$. Rational singularities and the Greb--Kebekus--Kovács--Peternell extension theorem for reflexive differentials give $H^1(Y,\cO_Y)=0$ and $\dim H^0(Y,\Omega_Y^{[2]})=1$, so $Y$ is primitive symplectic. For $g\in G_o$, composition with the automorphism of Lemma~\ref{jac:translation} preserves the graph closure, lifts to its normalization and preserves its smooth open. Applying it to the identity gives the $k$ sections. For two of the sections their difference is killed by a common order by density. Its equalizer with zero is both open by étaleness of multiplication and closed by separatedness. It misses $U$, hence is empty.

Let $S'$ be the spectrum of the strict henselization at a generic divisorial point of $B$. Both models remain projective over $S'$ and are flat by torsion-freeness over the discrete valuation ring. They are minimal in the sense of \cite[Definition~2.1.1]{Kim26}. Indeed localization and étale base change preserve triviality of the canonical class and terminality, as is seen by pulling back log resolutions. A local origin on $X$ identifies the generic fibres, hence also their Néron models. As in Lemma~\ref{per:models}, the identity component of the Néron model acts on $X_{S'}$ by \cite[Theorem~2.1.5]{Kim26}. The map from $\mathcal G^\circ_{S'}$ to that component is an isomorphism on closed identity components. Indeed the composite with evaluation at the local origin is an open immersion by Lemma~\ref{geo:group}, so the homomorphism has trivial kernel and open image by equality of dimensions. The target is connected. The connected affine part of the closed fibre has a fixed point on the projective fibre by the Borel fixed point theorem. At that point the Hamiltonian action has rank at least $n-1$ by the stratification argument of Proposition~\ref{geo:movrank} with $c=1$. Thus the affine part has dimension at most one. Both models have the same generic abelian variety and the same Néron model. The affine rank bound at the closed point and rank zero at the generic point give $\delta$-regularity on the trait for both. By \cite[Proposition~2.2.4(2)]{Kim26} the generic isomorphism extends over $S'$. By finite presentation it descends to an étale neighbourhood.
\end{proof}

Normalize $q_Y$ by the same smooth fibre restriction as for $X$. In particular $\int_Y a_0^{2n}=(2n-1)!!\,d\,q_Y(a_0)^n$, by the Fujiki relation and comparison of the term containing $\ell^n$. The restriction of $H^2(Y,\QQ)$ is contained in the invariant line $\QQ\lambda$ since the local system over $U$ is unchanged, and it is nonzero by ampleness. We write $\ell$ also for the pullback on $Y$. For the Beauville--Bogomolov form and Fujiki relation on $Y$ see Bakker--Lehn \cite[\S~5 and Proposition~5.15]{BL22}.

Let $b_D$ be the number of orbits of geometric components other than the one meeting the identity over the general point of a base prime $D$ on this model. Put $r'=r+\sum_D b_D$. Write $T_Y$ for the rational transcendental subspace of $H^2(Y,\QQ)$.

\begin{lemma}\leavevmode\label{jac:twoforms}%
\statementmark{3}{Lemma}{The two polarizations on the compactification}
There are rational divisor classes $\theta,\theta_{\mathrm{sp}}$ on $Y$ with restriction $\lambda$ to the generic smooth fibre and squares $h,h_{\mathrm{sp}}$, respectively.
\begin{enumerate}
\item The space $V_0=\QQ\ell+\QQ\theta+T_Y$ is nondegenerate of rank $r$. On $V_0$ every section line for $G_o$ has degree functional represented by $u_0=\theta-h\ell$.
\item Let $V_1$ be the sum of $\QQ\ell+\QQ\theta_{\mathrm{sp}}+T_Y$ and the span of the nonmarked component divisor classes. It is nondegenerate of rank $r'$. On $V_1$ every section line for $G_{\mathrm{sp}}$ has degree functional represented by $u_1=\theta_{\mathrm{sp}}-h_{\mathrm{sp}}\ell$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take half the generic rigidified symmetric class of $2\lambda$ from the Poincaré bundle, and extend by closure, using $\QQ$-factoriality. Adjust by the nonmarked component divisors to give, respectively, uniform degrees on all geometric components and the whole degree on the marked one. The finite Cartan matrix on each transverse disc gives a unique correction with coefficient zero on the marked component, and hence invariant coefficients on the other orbits. Subtract the pullbacks of the restrictions to the zero section. A general line misses the exceptional set of codimension at least two left by Lemma~\ref{jac:neutral}. Its inverse image is smooth by transversality on the local models. The ruled components, local Betti forms and stationary quotients used in Lemma~\ref{per:heights} are therefore the same as for $X$ after choosing local origins. Symmetry on the smooth locus kills the mixed terms. The total ruling degree on the covering tube is $d_i$ by the specialization calculation in Lemma~\ref{per:heights}, which uses only the class on the smooth fibre. Transitivity in that proof served to deduce equal degrees from the choice of an ample class on $X$. Here the component corrections impose the prescribed degrees directly. The local calculation of the two powers therefore gives $\int_Y\ell^{n-1}\theta^{n+1}=(n+1)!d h/2$ and $\int_Y\ell^{n-1}\theta_{\mathrm{sp}}^{n+1}=(n+1)!d h_{\mathrm{sp}}/2$. Since $q_Y(\ell,\theta)=q_Y(\ell,\theta_{\mathrm{sp}})=1$, polarized Fujiki gives $q_Y(\theta)=h$ and $q_Y(\theta_{\mathrm{sp}})=h_{\mathrm{sp}}$. On the inverse image of a general line, with the zero section as origin, the proof of Lemma~\ref{per:degree} applies to the same transverse models. Hence $\theta$ has degree zero on every torsion section, since its free period is zero. The difference $\theta_{\mathrm{sp}}-\theta$ is supported on the nonmarked components over this line, disjoint from the $G_{\mathrm{sp}}$-sections.

The dominant rational map from $X$ in Lemma~\ref{jac:neutral} gives a Hodge morphism on degree two by resolving and projecting off exceptional classes. The map is generically finite in characteristic zero, so pullback takes the symplectic form to a nonzero multiple of the symplectic form on $X$. For each of $Y$ and $X$ the transcendental subspace is the smallest rational Hodge substructure containing the $(2,0)$-line. Indeed the orthogonal complement of any substructure containing that line is of type $(1,1)$, hence algebraic by the rational $(1,1)$ theorem. Semisimplicity and the one-dimensionality of the line give simplicity. Projection along the algebraic classes on $X$ is nonzero on the $(2,0)$-line. Simplicity on both sides now gives $T_Y\simeq\NS(X)_{\QQ}^\perp$ and $\dim T_Y=r-2$. Every section line vanishes on $T_Y$ by Hodge type.

For each nonmarked component divisor $D_j$ we have $q_Y(\ell,D_j)=0$ by restriction to the fibre and $q_Y(\theta_{\mathrm{sp}},D_j)=0$ by the zero ruling degree and polarized Fujiki on the line model. Indeed on a covering tube the restriction of $\theta_{\mathrm{sp}}$ to a nonmarked component comes from its stationary base. In the construction of Lemma~\ref{per:heights} the transverse term there has degree zero on the ruling, and the remaining term is a product of stationary covectors. Its $n$-th power vanishes since the stationary base has dimension $n-1$. Thus the corresponding intersection with $\theta_{\mathrm{sp}}^n$ on the line model is zero. Applying the same formula with two components and $\theta_{\mathrm{sp}}^{n-1}$ identifies the matrix of the $D_j$, up to a positive factor, with the sum of the negative finite Cartan forms with positive stationary factors, restricted to invariant combinations. It is therefore negative definite. The $G_{\mathrm{sp}}$-section lines miss these divisors. The remaining assertions follow by pairing with the indicated generators.
\end{proof}

\subsection{The two norm estimates}

Write $N=|\mathcal U|$ and $A_n(s)=\prod_{j=0}^{n-1}(s+j)/(s+2j)$.

\begin{proposition}\leavevmode\label{jac:bounds}%
\statementmark{3}{Proposition}{Bounds on the two heights and the shift}
One has
\begin{enumerate}
\item $A_n(r)k h^n\le d(n+1)!$ and $A_n(r')|G_{\mathrm{sp}}| h_{\mathrm{sp}}^n\le d(n+1)!$.
\item $A_n(r)d t^n\le(n+1)!$.
\end{enumerate}
In particular $N\le12\sqrt{ht}\le12\bigl((n+1)!/(A_n(r)\sqrt{k})\bigr)^{1/n}$.
\end{proposition}
\begin{proof}
On the intersection cohomology $\mathrm{IH}^*(Y,\RR)$ hard Lefschetz holds for multiplication by any nonisotropic degree-two class. Indeed failure of a Lefschetz isomorphism is homogeneous algebraic and invariant under locally trivial monodromy, which acts on intersection cohomology compatibly with cup product by ordinary classes. Local triviality holds in the real analytic category, as used in the proof of \cite[Proposition~7.3]{BL22}. Transport respects both the intersection complex and the action of the constant sheaf. The ordinary degree-two cohomology group has rank at least $r\ge5$ by Lemma~\ref{jac:twoforms}. Bakker--Lehn \cite[Theorem~1.1(1)]{BL22} gives finite index on the degree-two lattice. For each Lefschetz map the projectivized failure locus is closed, being cut out by minors. Borel density for signature $(3,b_2(Y)-3)$ makes it invariant under the complex special orthogonal group. The latter acts transitively on the complement of the projective quadric, and an ample class belongs to that complement and satisfies hard Lefschetz. The failure locus is therefore contained in the quadric. Likewise the closed locus $a_0^{n+1}=0$ contains the whole quadric, since it contains the isotropic class $\ell$ pulled back from $\PP^n$ and the group is transitive on isotropic lines. The signed middle pairing is positive definite on real primitive $(n,n)$-classes for each positive real $(1,1)$-class in the component containing the ample cone. Indeed for such a class $a$ hard Lefschetz gives the orthogonal Hodge decomposition
\[
 \mathrm{IH}^{2n}(Y,\RR)
  =a\,\mathrm{IH}^{2n-2}(Y,\RR)
    \oplus\ker\bigl(a\colon\mathrm{IH}^{2n}\to\mathrm{IH}^{2n+2}\bigr).
\]
The first summand is nondegenerate by the isomorphism $a^2$ and has constant Hodge numbers. Thus the real primitive $(n,n)$-pairing is nondegenerate of constant rank, and its signature agrees with that at an ample class by continuity. Apply Hodge--Riemann for intersection cohomology \cite[Theorem~2.2.3(d)]{dCM05}.

Use either space $V_i$ of Lemma~\ref{jac:twoforms}, of dimension $s$, and its corresponding vector $u_i$. By products of classes in $V_i$ we mean cup action on the unit. We use the natural Hodge morphisms from $H^*(Y)$ and $H_c^*(Y_{\rm reg})$ to $\mathrm{IH}^*(Y)$. For the former, in the category of mixed Hodge modules take the map from the shifted constant complex $\QQ_Y[2n]$ to its zeroth perverse cohomology and project its weight-$2n$ quotient onto the summand with full support. This is the intersection complex, since the original complex has perverse degrees at most zero, weights at most $2n$, and restricts to the shifted constant sheaf on the smooth locus. For the latter map first extend by zero from the smooth locus. By Verdier duality their pairings with products of ordinary classes are computed by ordinary integration, and the pairing of two classes with compact support in the smooth locus is computed there. We write $\int_Y uv$ for the intersection pairing on complementary degrees, using cup product by ordinary classes for any further factors. The pairing on $\Sym^n V_i$ is nondegenerate, and the images of $\Sym^{n-1}V_i$ and $\Sym^{n+1}V_i$ pair perfectly. Indeed on a compact real form of the complex quadratic space, polarized Fujiki gives the pairing of two polynomials $P_1,P_2$ of total degree $2n$ as
\[
 d\,2^n(s/2)_n\int_{S^{s-1}} P_1(v)P_2(v)\,d\omega(v),
\]
where $d\omega$ is probability measure and $(z)_n=\prod_{a=0}^{n-1}(z+a)$. To see the constant, take both polynomials to be powers of the same linear form. For a standard Gaussian vector the moment of order $2n$ in a unit direction is $(2n-1)!!$ and the moment of order $2n$ of the radius is $2^n(s/2)_n$. Polarization gives the formula. The sphere integral is positive for a nonzero real polynomial of degree $n$ paired with itself. For degree $n-1$ multiply the second polynomial by the quadratic form, which restricts to one on the sphere. Thus the pairing between degrees $n-1$ and $n+1$ has rank $\dim\Sym^{n-1}V_i$. For the reverse dimension bound, the kernel in degree $n+1$ contains all isotropic powers. Their annihilator in the dual symmetric power consists of polynomials vanishing on the isotropic quadric, namely multiples of its quadratic equation. This space has dimension $\dim\Sym^{n-1}V_i$, proving perfectness on the images.

Set $k'=k$ for $i=0$ and $k'=|G_{\mathrm{sp}}|$ for $i=1$. Let $p$ be the average of the indicated $k'$ section classes, obtained by the Gysin map with compact support in the smooth locus followed by the natural map to intersection cohomology, and $p_0$ its orthogonal projection to $\Sym^n V_i$. Write $e'$ for $\theta$ or $\theta_{\mathrm{sp}}$ as appropriate. Its square is $h$ or $h_{\mathrm{sp}}$, strictly positive by the weight sums. The pairing $q_Y(e',\ell)=1$ selects the component containing the ample cone since $\ell$ is nef, nonzero and isotropic. The restriction of $e'$ to each section is zero since its degree on a line is zero, hence $e'p=0$. For $a\in\Sym^{n-1}V_i$ we have $\int_Y e'p_0 a=\int_Y p e'a=0$ by the defining projection. The perfect pairing just proved gives $e'p_0=0$. The class $p$ has type $(n,n)$ by compatibility of the map from compactly supported cohomology of the smooth locus with Hodge structures. The projected class has the same type since $V_i$ is a Hodge substructure. The disjoint sections have normal bundle $\Omega_B^1$, hence $(-1)^n\int p^2=(n+1)/k'$. The pairing of $p_0$ with a product $a_1\cdots a_n$ is $\prod_j q_Y(u_i,a_j)$ by restriction to the sections, so its functional is evaluation at $u_i$. On the compact real form the squared norm of evaluation at a unit vector is the sum of squares there of an orthonormal basis of $\Sym^n V_i$. This sum is constant by orthogonal invariance. Integrating on the sphere gives $\dim\Sym^n V_i/(d\,2^n(s/2)_n)$. Polynomial continuation and Hodge--Riemann for $p-p_0$ give
\[
 \frac{A_n(s)(-q_Y(u_i))^n}{d\,n!}
    =(-1)^n\int p_0^2\le\frac{n+1}{k'} .
\]
This proves the first part.

By Corollary~\ref{cor:sym} applied to $X$, the leading coefficient in the normalized Gegenbauer expansion is $V_n=A_n(r)dt^n/n!$. Hence $V_n\le\sum_iV_i=n+1$, proving (b). Finally
\[
 N^2\le\left(\sum_{u\in\mathcal U}u\right)
         \left(\sum_{u\in\mathcal U}u^{-1}\right)=144ht,
 \qquad A_n(r)^2 k(ht)^n\le((n+1)!)^2
\]
by Cauchy--Schwarz and multiplication of the first inequality in (a) by (b).
\end{proof}

\section{A lower bound for the square root of the Todd class}\label{hc:section}

In this section, we prove nonnegativity of the local Lefschetz contributions and give a pointwise lower bound for the top component of the square root of the Todd class in the five dimensions needed for the fixed component estimate. Write $Z$ for a compact hyper-K\"ahler manifold of dimension $2j$, with Beauville form $q_Z$. For $a\in H^2(Z,\RR)$ define $d_Z,t_Z,D_Z$ by the Riemann--Roch polynomial
\[
 \int_Z e^a\operatorname{td}_Z=P_Z(q_Z(a)/2),\qquad
 P_Z(x)=\frac{d_Z}{j!}x^j+\frac{d_Zt_Z}{(j-1)!}x^{j-1}+\cdots,\qquad D_Z=d_Zt_Z^j.
\]
Use the Chern--Weil representatives of a hyper-K\"ahler metric and label their components by complex codimension. In particular $t_Z>0$, since $12\operatorname{td}_2(Z)=c_2(Z)$ and $\int_Z c_2(Z)\omega^{2j-2}>0$ for the K\"ahler form $\omega$ by the Ricci-flat curvature formula and nonflatness.

\begin{lemma}\leavevmode\label{lem:positive-contributions}%
\statementmark{2}{Lemma}{Positivity in the holomorphic Lefschetz formula}
Let $\tau$ be a symplectic automorphism of finite order on a compact hyper-K\"ahler manifold $X$. Let $F\subset X^\tau$ be a connected component of dimension $2j$.
The contribution of $F$ to the holomorphic Lefschetz number of $\cO_X$ is nonnegative.
\end{lemma}
\begin{proof}
Choose a Ricci-flat metric in an invariant K\"ahler class. By uniqueness the automorphism preserves the metric, and by preservation of the symplectic form it commutes with the full hyper-K\"ahler structure. Thus $F$ is totally geodesic and $T_{\RR}F$ is preserved by the three parallel complex structures. The bundles $T_F$ and the eigenbundles of $N_{F/X}$ are parallel summands of $T_X|_F$. The curvature of each summand is a matrix of $\mathrm{SU}(2)$-invariant two-forms on $F$. Indeed the curvature tensor on the ambient manifold takes values in the commutant of the quaternionic structures, and the pair symmetry of Riemannian curvature gives this invariance on the two input vectors as well. The same conclusion holds for the tangent bundle of any hyper-K\"ahler manifold.

In the holomorphic Lefschetz formula \cite[Theorem~4.6]{AS68} use the Hermitian curvature matrix $\mathcal R=iR/(2\pi)$ of any of these summands. Its entries are even forms, so scalar power series identities for the characteristic factors apply to matrices via determinants. The tangent factor, since the trace vanishes, is
\displaybox{\det\left(\frac{\mathcal R/2}{\sinh(\mathcal R/2)}\right).}
The normal eigenbundles of eigenvalues $e^{i\theta},e^{-i\theta}$ are dual by the symplectic form. When these eigenvalues are distinct, the pair contributes
\displaybox{\det\big(2-2\cos(\theta+i\mathcal R)\big)^{-1}}
using the curvature on one member and an appropriate sign of $\theta$. The eigenbundle of eigenvalue $-1$ is itself symplectic and contributes $\det(2\cosh(\mathcal R/2))^{-1}$. Every constant factor here is positive.

Put $\mathcal R=iY$ formally. After dividing by the constants the three scalar functions inside these determinants become
\displaybox{\frac{Y/2}{\sin(Y/2)},\qquad
 \left(\frac{\sin(\theta/2)}{\sin((\theta-Y)/2)}\right)^2,
 \qquad \frac{1}{\cos(Y/2)} .}
Each is a coefficientwise limit at zero of finite products of factors $(1-Y/a)^{-1}$ with real nonzero $a$. This is the Euler product for sine, using a shifted argument and dividing by its value at zero in the second and third cases. Take the two factors of each quadratic together to ensure convergence.

For a Hermitian matrix $Y$ with $\|Y\|_{\mathrm{op}}<|a|$, the identity
\displaybox{\det(1-Y/a)^{-1}
          =\mathbf E\exp(z^*Yz/a)}
uses a standard complex Gaussian column $z$. For a diagonal entry $x$ the corresponding expectation is $\int_0^\infty e^{-(1-x/a)t}\,dt=(1-x/a)^{-1}$ for $x$ near zero. Unitary invariance and diagonalization give the identity for Hermitian matrices. Its homogeneous coefficients are polynomial identities in matrix entries, valid on all complex matrices since the Hermitian matrices form a real form. We can therefore substitute commuting entries of positive even degree. Use independent columns for all factors. Restoring $Y=-i\mathcal R$, any finite product in the approximation is a positive constant times an expectation of $\exp(-i\alpha)$ for a real, $\mathrm{SU}(2)$-invariant two-form $\alpha$. In complex dimension $2j$, the top part is nonnegative for the complex orientation. Indeed the eigenvalues of the real $(1,1)$-form relative to the K\"ahler metric occur in opposite pairs since the skew endomorphism for $\alpha$ commutes with a second quaternionic unit. If the eigenvalues are $\pm t_1,\ldots,\pm t_j$, the polynomial of elementary symmetric functions is $\prod_h(1-t_h^2 z^2)$. Thus $(-1)^j\alpha^{2j}\ge0$, which is precisely the sign from the top term of $\exp(-i\alpha)$. Passing to the coefficientwise limit proves the assertion.
\end{proof}

For $q_Z(a)\ne0$, the characteristic value of Nieper-Wi{\ss}kirchen, as recalled in \cite[Definition~2.2]{Jia23}, is
\[
 \lambda_Z(a)=24j\,\frac{\int_Z e^a}{\int_Z c_2(Z)e^a}=\frac{q_Z(a)}{t_Z}
\]
by the first two coefficients of $P_Z$. By \cite[Corollary~4.6]{Jia23} we have
\begin{equation}\label{hc:jiang}
 \int_Z e^a\sqrt{\operatorname{td}_Z}
 =\big(1+q_Z(a)/t_Z\big)^j\int_Z\sqrt{\operatorname{td}_Z}.
\end{equation}
Comparing terms of degree $2j$ in $a$ gives $2^j j!\int_Z\sqrt{\operatorname{td}_Z}=D_Z$.

\subsection{A finite identity for Schur polynomials}

Let $j\in\{3,4,6,8,10\}$, $r_3=r_4=r_6=1$, $r_8=16$, $r_{10}=500$ and $c=(j+1)/(r_j4^j)$. Write $\mathbf a=((\pi k)^{-2})_{k\ge1}$ and let $(\mathbf a,\mathbf a)$ denote the sequence with each entry repeated twice. For a finite or absolutely summable sequence $v$ put $e_h(v)=[z^h]\prod_i(1+v_i z)$ for $h\ge0$ and $e_h(v)=0$ for $h<0$. For a partition $\lambda$ of length at most $j$, append zeros to obtain $j$ parts. Write $\lambda'$ for its conjugate and $s_\lambda$ for the Schur function. By the dual Jacobi--Trudi identity,
\[
 s_\lambda(v)=\det\big(e_{\lambda'_r-r+t}(v)\big)_{1\le r,t\le\lambda_1}.
\]
Put
\[
 A_\lambda=\prod_{i=1}^j \frac{(2\lambda_i+2j-2i+1)!}{(2j-2i+1)!}.
\]

\begin{lemma}\label{lem:schur-identity}
There is a finite set of vectors $b\in\ZZ_{\ge0}^j$ and there are $u_b\in\QQ_{>0}$ such that, for every partition $\lambda$ of $j$,
\[
 A_\lambda\big(s_\lambda(\mathbf a)-c\,s_\lambda(\mathbf a,\mathbf a)\big)=\sum_b u_b s_\lambda(b).
\]
\end{lemma}
\begin{proof}
In the following tables we omit trailing zeros from $b$. For each $j$, order the partitions of $j$ in decreasing lexicographic order. For $j=3,4,6$ omit the last partition $(1^j)$. Indeed
\[
 e_k(\mathbf a)=\frac1{(2k+1)!},\qquad e_k(\mathbf a,\mathbf a)=\frac{2^{2k+1}}{(2k+2)!}
\]
by the expansion of $\sinh(z)/z$ and its square, so that $e_j(\mathbf a)=c\,e_j(\mathbf a,\mathbf a)$ in these three cases. Also $e_j(b)=0$ for each of the corresponding vectors.

Write $b_1,\ldots,b_m$ for the vectors in the order given, and $\lambda_1,\ldots,\lambda_m$ for the remaining partitions. For $1\le i,k\le m$ define the entries of the augmented matrix by
\[
 B_{ik}=s_{\lambda_i}(b_k),\qquad
 B_{i,m+1}=A_{\lambda_i}\big(s_{\lambda_i}(\mathbf a)-c\,s_{\lambda_i}(\mathbf a,\mathbf a)\big).
\]
The preceding formulas for $e_h$ and $s_\lambda$ give $B\in\operatorname{Mat}_{m\times(m+1)}(\QQ)$.

Set $p_0=1$. At step $k=1,\ldots,m$ put $p_k=B_{kk}$ and for $k<i\le m$ and $k<h\le m+1$ replace $B_{ih}$ by
\[
 B_{ih}\longleftarrow
 \frac{p_k B_{ih}-B_{ik}B_{kh}}{p_{k-1}}.
\]
Set the entries below the pivot in column $k$ to zero after this update. The $p_k$ are the leading principal minors by the determinant identity for bordering a matrix. The third column below gives their least residues modulo $1009$. Equivalently one computes this column in $\FF_{1009}$, since all the preceding pivots are units there. In reverse order the last column is obtained from
\[
 u_{b_k}=\frac{B_{k,m+1}-\sum_{h=k+1}^{m}B_{kh}u_{b_h}}{p_k},
 \qquad
 U_k=\left\lfloor\frac{u_{b_k}(\sum_t (b_k)_t)^j}{10^{a_j}}\right\rfloor ,
\]
where $(a_3,a_4,a_6,a_8,a_{10})=(2,2,5,10,13)$. For $j=3$ the two rows of $B$ before elimination are $(1,4,462)$ and $(0,2,28)$. The weights are $406$ and $14$.

\begin{center}
\small
\begin{tabular}{@{}rlrr@{}}
\toprule
$j$ & $b_k$ & $p_k\bmod 1009$ & $U_k$ \\
\midrule
$3$ & $(1)$ & $1$ & $4$ \\
 & $(1,1)$ & $2$ & $1$ \\
\midrule
$4$ & $(1,1,1)$ & $15$ & $2$ \\
 & $(8,1)$ & $94$ & $45$ \\
 & $(13,1)$ & $87$ & $411$ \\
 & $(12,1,1)$ & $151$ & $164$ \\
\midrule
$6$ & $(6,6,1)$ & $320$ & $79$ \\
 & $(300,260,26,5,2)$ & $935$ & $92$ \\
 & $(300,39,6,4,4)$ & $497$ & $983$ \\
 & $(300,51,18,2,1)$ & $471$ & $2570$ \\
 & $(300,24,16,12,7)$ & $684$ & $4$ \\
 & $(300,60,12,9,1)$ & $222$ & $4762$ \\
 & $(300,23,14,8,1)$ & $398$ & $36$ \\
 & $(300,15,3,1,1)$ & $188$ & $6766$ \\
 & $(300,26,7,6,3)$ & $971$ & $10371$ \\
 & $(300,20,8,1,1)$ & $555$ & $750$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\small
\begin{tabular}{@{}rlrr@{}}
\toprule
$j$ & $b_k$ & $p_k\bmod 1009$ & $U_k$ \\
\midrule
$8$ & $(10000,3400,1252,567,281,218,69,5)$ & $635$ & $30$ \\
 & $(10000,1802,523,369,201,43,5,2)$ & $518$ & $1255$ \\
 & $(10000,1273,602,295,168,74,23,7)$ & $274$ & $3347$ \\
 & $(10000,2565,633,245,86,30,19,4)$ & $646$ & $2034$ \\
 & $(10000,880,328,183,85,16,5,1)$ & $708$ & $16001$ \\
 & $(10000,1840,742,156,82,68,14,6)$ & $833$ & $1656$ \\
 & $(10000,2270,1004,287,179,143,13,5)$ & $790$ & $283$ \\
 & $(10000,2668,454,242,158,98,46,5)$ & $673$ & $660$ \\
 & $(10000,1742,273,100,43,26,16,4)$ & $463$ & $2220$ \\
 & $(10000,8248,2941,570,364,202,87,23)$ & $1004$ & $15$ \\
 & $(10000,576,235,140,110,40,13,1)$ & $857$ & $123$ \\
 & $(10000,1042,730,364,200,151,116,7)$ & $514$ & $174$ \\
 & $(10000,4118,1211,537,313,121,23,9)$ & $178$ & $193$ \\
 & $(10000,2588,1255,595,251,113,44,7)$ & $550$ & $83$ \\
 & $(10000,723,148,70,43,29,12,3)$ & $72$ & $2696$ \\
 & $(10000,8323,195,142,111,49,4,1)$ & $197$ & $23$ \\
 & $(10000,2146,920,304,240,85,68,38)$ & $113$ & $42$ \\
 & $(10000,3684,1139,609,113,109,23,2)$ & $799$ & $328$ \\
 & $(10000,74,68,64,36,36,12,8)$ & $591$ & $117$ \\
 & $(10000,388,80,67,52,23,20)$ & $346$ & $3158$ \\
 & $(10000,4017,2243,1398,1153,521,9,4)$ & $331$ & $1$ \\
 & $(10000,447,431,49,48,39,25,25)$ & $469$ & $3978$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\small
\begin{tabular}{@{}rlrr@{}}
\toprule
$j$ & $b_k$ & $p_k\bmod 1009$ & $U_k$ \\
\midrule
$10$ & $(1)$ & $1$ & $186$ \\
 & $(6,2,1,1,1)$ & $888$ & $20$ \\
 & $(3,3,2,2,2)$ & $806$ & $1$ \\
 & $(10000,1329,565,455,360,224,71,43,7,2)$ & $651$ & $58252$ \\
 & $(10000,1343,214,127,88,42,30,16,7,1)$ & $174$ & $22588$ \\
 & $(10000,1669,443,353,214,118,47,21,7,1)$ & $705$ & $7464$ \\
 & $(10000,5072,644,361,142,108,50,24,5)$ & $453$ & $59398$ \\
 & $(10000,2303,640,213,134,70,34,23,6)$ & $491$ & $208941$ \\
 & $(10000,3446,1506,967,379,176,126,48,26,3)$ & $273$ & $9598$ \\
 & $(10000,2182,781,269,223,140,93,42,17,2)$ & $8$ & $56115$ \\
 & $(10000,5883,1889,879,410,338,135,80,23,2)$ & $585$ & $939$ \\
 & $(10000,7642,1745,572,268,183,117,56,16,9)$ & $224$ & $2183$ \\
 & $(10000,3749,1399,394,287,169,66,19,8,2)$ & $611$ & $46129$ \\
 & $(10000,2224,1183,378,219,104,32,20,12,1)$ & $91$ & $131470$ \\
 & $(10000,2561,911,391,268,116,68,28,13,5)$ & $640$ & $4152$ \\
 & $(10000,2159,788,412,184,62,38,17,12,1)$ & $189$ & $154001$ \\
 & $(10000,2737,976,516,114,86,50,20,8,3)$ & $254$ & $27305$ \\
 & $(10000,2351,1112,360,115,95,41,27,10)$ & $153$ & $50000$ \\
 & $(10000,1062,616,289,155,106,35,20,8,2)$ & $841$ & $807863$ \\
 & $(10000,2239,456,326,128,73,43,17,9,1)$ & $845$ & $545130$ \\
 & $(10000,877,281,129,88,45,28,8,2,1)$ & $149$ & $3426029$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\small
\begin{tabular}{@{}rlrr@{}}
\toprule
$j$ & $b_k$ & $p_k\bmod 1009$ & $U_k$ \\
\midrule
$10$ & $(10000,1182,412,203,107,55,19,15,4,1)$ & $712$ & $2430551$ \\
 & $(10000,1342,937,262,174,128,68,48,9,3)$ & $647$ & $35050$ \\
 & $(10000,1505,645,174,114,57,35,22,18,1)$ & $356$ & $614237$ \\
 & $(10000,921,387,332,141,54,26,15,8)$ & $493$ & $857274$ \\
 & $(10000,2190,517,319,198,117,73,24,16,1)$ & $815$ & $393159$ \\
 & $(10000,1444,620,251,71,53,32,12,6)$ & $961$ & $35971$ \\
 & $(10000,3408,1271,658,294,152,88,45,15,6)$ & $242$ & $27777$ \\
 & $(10000,1880,979,434,206,124,86,25,10,3)$ & $49$ & $89280$ \\
 & $(10000,3184,939,669,381,172,111,37,20,5)$ & $620$ & $18042$ \\
 & $(10000,791,504,166,147,46,25,8,2)$ & $357$ & $120532$ \\
 & $(10000,5247,1590,979,367,227,165,96,50,3)$ & $381$ & $2213$ \\
 & $(10000,716,705,361,145,120,63,23,12,10)$ & $790$ & $16130$ \\
 & $(10000,560,103,74,36,10,6,3)$ & $257$ & $299424$ \\
 & $(10000,314,177,152,107,60,21,20,5,1)$ & $295$ & $878664$ \\
 & $(10000,507,270,66,43,32,20,15)$ & $636$ & $1517860$ \\
 & $(10000,442,390,359,177,72,31,19,15,8)$ & $652$ & $451963$ \\
 & $(10000,1798,201,112,97,61,14,13,8,4)$ & $402$ & $379834$ \\
 & $(10000,5245,1186,1128,405,312,227,131,105,37)$ & $899$ & $120$ \\
 & $(10000,636,299,243,32,28,9,3,1)$ & $496$ & $750991$ \\
 & $(10000,204,108,72,26,17,11,10,3,3)$ & $600$ & $56692$ \\
 & $(10000,1995,621,87,33,18,8,1,1)$ & $885$ & $84700$ \\
\bottomrule
\end{tabular}
\end{center}

Each nonzero residue in the third column certifies a nonzero integer pivot, so the recurrence defines the unique rational solution. Each entry $U_k\ge1$ gives $u_{b_k}\ge10^{a_j}/(\sum_t(b_k)_t)^j>0$. Thus the weights satisfy all the required identities and signs.
\end{proof}

\subsection{The pointwise inequality}

\begin{proposition}\leavevmode\label{hc:integral}%
\statementmark{2}{Proposition}{The pointwise Todd inequality}
For the five values of $j$ above,
\[
 (\sqrt{\operatorname{td}_Z})_{2j}\ge c\,\operatorname{td}_{2j}(Z),\qquad
 D_Z\ge\frac{(j+1)(j+1)!}{r_j 2^j}.
\]
\end{proposition}
\begin{proof}
Let $G=\Sp(j)$ be the compact symplectic group in its complex representation of dimension $2j$. For $X,Y\in i\Lie(G)$ use the pairing $\langle X,Y\rangle=\tr(XY)/2$. Write $\pm x_i,\pm y_i$ for their eigenvalues and put $x^2=(x_1^2,\ldots,x_j^2)$, $y^2=(y_1^2,\ldots,y_j^2)$. With Haar probability measure, the Harish-Chandra formula \cite[\S~4.4]{McS21} gives
\[
 \int_G \exp(i\langle X,gYg^{-1}\rangle)\,dg
 =\sum_\lambda \frac{(-1)^{|\lambda|}}{A_\lambda}s_\lambda(x^2)s_\lambda(y^2).
\]
Indeed the alternating numerator is proportional to $\det(\sin(x_i y_k))_{i,k}$, and the denominator to
$\prod_i x_i y_i\prod_{i<k}(x_i^2-x_k^2)(y_i^2-y_k^2)$.
Expand the determinant by Cauchy--Binet with exponents $2(\lambda_i+j-i)+1$ and normalize the constant term to one. Division by the two Vandermonde determinants gives the two Schur polynomials. The ratio of the factorial coefficients to the coefficient for the empty partition is $1/A_\lambda$, with the sign $(-1)^{|\lambda|}$ coming from the two-step increments in the sine series. This expansion extends to the repeated eigenvalues used below by continuity in each homogeneous degree.

The Euler product for $\sinh$ and the Cauchy identity give
\[
 T(X):=\prod_{i=1}^j\frac{x_i/2}{\sinh(x_i/2)}
       =\sum_\lambda(-1/4)^{|\lambda|}s_\lambda(\mathbf a)s_\lambda(x^2).
\]
The analogous expression for $T(X)^2$ has $(\mathbf a,\mathbf a)$ in place of $\mathbf a$.

For each $b$ in Lemma~\ref{lem:schur-identity} choose $Y_b\in i\Lie(G)$ with $y^2=b$. By the lemma, the homogeneous parts of degree $2j$ in $X$ agree for $T(X)-cT(X)^2$ and
\[
 4^{-j}\sum_b u_b\int_G \exp(i\langle X,gY_bg^{-1}\rangle)\,dg.
\]
Both are polynomial functions on $i\Lie(G)$, so the equality holds for the curvature $X=iR/(2\pi)$, whose entries are commuting two-forms. The two terms on the left give the Chern--Weil forms for $\sqrt{\operatorname{td}_Z}$ and $c\operatorname{td}_Z$. For $\alpha=\langle X,gY_bg^{-1}\rangle$, the argument in Lemma~\ref{lem:positive-contributions} gives $(-1)^j\alpha^{2j}\ge0$ since $\alpha$ is real and $\mathrm{SU}(2)$-invariant. This proves the pointwise inequality. Integrating it yields
\[
 D_Z=2^j j!\int_Z\sqrt{\operatorname{td}_Z}\ge 2^j j!\,c\,\chi(Z,\cO_Z)
 =\frac{(j+1)(j+1)!}{r_j2^j}.\qedhere
\]
\end{proof}

\section{The order of an automorphism with a fixed component of codimension two}\label{ch:order}
Our goal is to bound the order of a symplectic automorphism by the holomorphic Lefschetz formula and the indices of the powers of a normal eigenline.

\begin{proposition}\leavevmode\label{ord:main}%
\statementmark{2}{Proposition}{The order bound}
Let $X$ be a compact hyper-K\"ahler manifold of dimension $2j+2$ with $b_2(X)\ge5$. Let $\tau\ne1$ be a symplectic automorphism of finite order acting trivially on $H^2(X,\QQ)$. Suppose that a connected component $Z\subset X^\tau$ of codimension two is hyper-K\"ahler. If $j\ge3$, then $\tau$ has order two.
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:ord:main}.}}\par

\subsection{The normal eigenline and its index}

Assume that the order is $l\ge3$. Write $i\colon Z\hookrightarrow X$ for the inclusion and $q_X$ for a Beauville form on $X$ positive on K\"ahler classes. By linearization the normal representation is faithful. After replacing $\tau$ by a generator we have
$N_{Z/X}=M\oplus M^\vee$
with eigenvalues $e^{2\pi\sqrt{-1}/l},e^{-2\pi\sqrt{-1}/l}$. Put $m=c_1(M)$. Write $q_Z$ for a rationally normalized Beauville form, positive on K\"ahler classes, and $\chi_Z(a)$ for the Riemann--Roch index $\int_Ze^a\operatorname{td}_Z$. We use the notation of Section~\ref{hc:section}, so
\[
  \int_Z a^{2j}=(2j-1)!!\,d_Z q_Z(a)^j,\qquad
  \chi_Z(a)=P_Z(q_Z(a)/2),\qquad
  P_Z(z)=\frac{d_Z}{j!}(z^j+jt_Z z^{j-1}+\cdots).
\]

\begin{lemma}\leavevmode\label{ord:normal}%
\statementmark{3}{Lemma}{The normal eigenline}
The following hold.
\begin{enumerate}
\item The restriction $i^*\colon H^2(X,\QQ)\to H^2(Z,\QQ)$ is injective.
\item One has $m\perp i^*H^2(X,\QQ)$ and $q_Z(m)<0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By local Torelli and the trivial action on $H^2$, the induced action on the Kuranishi space is the identity. The action lifts to the local universal family, with the same order by universality since $H^0(X,T_X)=0$. Its relative fixed locus is smooth by finite group linearization and submersive over the base. Indeed at a fixed point one can average a tangent lift of any base vector to an invariant lift. By properness, after shrinking the base, the component $Z$ deforms with $X$ and its transported class remains of type $(2,2)$. Thus $\int_Z(i^*a)^{2j}=c q_X(a)^j$, with $c>0$, by the generalized Fujiki relation \cite[Theorem~2.1]{Jia23}. If $i^*v=0$, differentiation in direction $v$ gives $q_X(a,v)=0$ whenever $a\in H^2(X,\RR)$ and $q_X(a)>0$. This is a nonempty open subset of the full real cohomology space, so nondegeneracy gives $v=0$.

For every K\"ahler class $\omega$ on $X$, the Ricci-flat representative is $\tau$-invariant since $\tau^*\omega=\omega$. The normal eigenline is parallel on $Z$ and its curvature is $\mathrm{SU}(2)$-invariant by the curvature calculation in the proof of Lemma~\ref{lem:positive-contributions}. Thus $\int_Z m(i^*\omega)^{2j-1}=0$. Polarization of the Fujiki relation on $Z$ gives $m\perp i^*\omega$. The K\"ahler cone spans $H^{1,1}(X,\RR)$, and orthogonality to the other two Hodge summands follows by type. By the self-intersection formula, $c_2(N_{Z/X})=-m^2$, and the Hodge--Riemann relations,
\[
  -\int_Z m^2(i^*\omega)^{2j-2}
   =\int_X[Z]^2\omega^{2j-2}
   \ge\frac{(\int_X [Z]\omega^{2j})^2}{\int_X\omega^{2j+2}}>0 .
\]
Indeed put $A=\int_X[Z]\omega^{2j}/\int_X\omega^{2j+2}$. Differentiating the Fujiki relations for $Z\subset X$ and for $X$ in any direction $v\in H^2(X,\RR)$ gives
\[
 \int_X[Z]\omega^{2j-1}v
 =\frac{q_X(\omega,v)}{q_X(\omega)}\int_X[Z]\omega^{2j}
 = A\int_X\omega^{2j+1}v .
\]
Thus $([Z]-A\omega^2)\omega^{2j-1}=0$ by Poincaré duality. The primitive real $(2,2)$-class $[Z]-A\omega^2$ has nonnegative square against $\omega^{2j-2}$, which gives the displayed bound. Since $q_Z(m,i^*\omega)=0$, the polarized Fujiki formula on $Z$ now gives $q_Z(m)<0$.
\end{proof}

Put $\theta_Z=-q_Z(m)/2$, $\gamma=d_Z\theta_Z^j$, $T=t_Z/\theta_Z$, so that $D_Z=\gamma T^j$. Write
$R(x)=P_Z(\theta_Z x)=\sum_{a=0}^j\beta_a x^a$.
By Riemann--Roch, $R(-a^2)=\chi(Z,M^a)\in\ZZ$ for $a\in\ZZ$. Comparing coefficients gives
\[
 \beta_a=\frac{1}{(2a)!}\int_Z(-m^2)^a\operatorname{td}_{2j-2a}(Z),\qquad
 \beta_0=j+1,\qquad \beta_j=\gamma/j!>0 .
\]
Define $C_s^\nu$ by $\sum_{s\ge0} C_s^\nu(z)y^s=(1-2zy+y^2)^{-\nu}$. Put $Z_s(z)=C_s^3(z)/C_s^3(1)$.

\begin{lemma}\leavevmode\label{ord:mass}%
\statementmark{3}{Lemma}{The Gegenbauer expansion of the index}
The following statements hold.
\begin{enumerate}[beginpenalty=10000]
\item There are $V_s\ge0$ for $0\le s\le j$ with $s\equiv j\bmod 2$ such that
\[
 R(x)=\sum_s V_s Z_s(1+x/T),\qquad \sum_s V_s=j+1,\qquad V_j>0 .
\]
\item $R(-2T-x)=(-1)^jR(x)$ and $\beta_a>0$ for $0\le a\le j$.
\item For $a\in\RR$ one has $\int_Z e^{am}\sqrt{\operatorname{td}_Z}=\gamma(T/2-a^2)^j/j!$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{ord:normal}, $r_Z=b_2(Z)\ge b_2(X)+1\ge6$. Apply Corollary~\ref{cor:sym} to $Z$, substituting $q_Z(a)=2\theta_Z x$ in the polynomial identity. Since $T=t_Z/\theta_Z$, we obtain
\[
 R(x)=\sum_{\substack{0\le s\le j\\s\equiv j\bmod 2}}
   U_s\frac{C_s^{r_Z/2}(1+x/T)}{C_s^{r_Z/2}(1)},\qquad U_s\ge0 .
\]
To replace $r_Z/2$ by $3$, restrict the kernel $C_s^{r_Z/2}((u,v))/C_s^{r_Z/2}(1)$ on the unit sphere in $\RR^{r_Z+2}$ to the unit sphere in $\RR^8$. By the addition formula for spherical harmonics the original kernel is positive semidefinite, hence so is its restriction. On the latter sphere, with probability measure, the integral operator with kernel $Z_h((u,v))$ is the orthogonal projector onto the space of harmonics of degree $h$ divided by its dimension. Thus each coefficient in the $Z_h$-expansion of the restriction is nonnegative. Parity gives $h\equiv s\bmod 2$. Since $Z_h(-z)=(-1)^h Z_h(z)$, the expansion gives $R(-2T-x)=(-1)^jR(x)$.

Now $\sum_sV_s=R(0)=j+1$, and $V_j>0$ by $\beta_j>0$. The identity $(C_s^\nu)'=2\nu C_{s-1}^{\nu+1}$ gives $Z_j^{(a)}(1)>0$ for $0\le a\le j$. Hence $\beta_a>0$ for all $a$. Finally \eqref{hc:jiang} gives
$\int_Ze^{am}\sqrt{\operatorname{td}_Z}=\gamma(T/2-a^2)^j/j!$.
\end{proof}

\subsection{The holomorphic Lefschetz number}

Put $f(x)=(2-2\cos x)^{-1}$ and $c_{2a}=f^{(2a)}(2\pi/3)$. Since the odd Todd components of $Z$ vanish, its contribution is
\[
 \int_Z\operatorname{td}_Z\, f(2\pi/l+\sqrt{-1}m)
   =\sum_{a=0}^j f^{(2a)}(2\pi/l)\,
                 \frac{\int_Z(-m^2)^a\operatorname{td}_{2j-2a}(Z)}{(2a)!}
   =\sum_{a=0}^j f^{(2a)}(2\pi/l)\beta_a .
\]
By Lemma~\ref{lem:positive-contributions} the other contributions are nonnegative, and $\beta_a>0$ by Lemma~\ref{ord:mass}(b). For $0<x\le\pi$, the partial fraction expansion of the cotangent gives
\begin{equation}\label{ord:fractions}
 \frac{d^{2a}}{dx^{2a}}\frac{1}{2-2\cos x}
   =(2a+1)!\sum_{\nu\in\ZZ}(x-2\pi\nu)^{-2a-2}.
\end{equation}
Pair the terms indexed by $-k$ and $k+1$ for $k\ge0$. Since $x+2\pi k\le2\pi(k+1)-x$, the derivative of each pair is nonpositive. Thus the value at $2\pi/l$ is at least $c_{2a}$. The Lefschetz number of $\cO_X$ is $j+2$, since $\tau$ fixes the symplectic form. Since $\beta_0=j+1$ and $c_0=1/3$, we obtain
\begin{equation}\label{ord:cost}
 \sum_{a=1}^j c_{2a}\beta_a\le (2j+5)/3.
\end{equation}

\subsection{Interpolation at squares and their reflections}\label{ord:large}

We exclude $l\ge3$ by the integrality of $R(-a^2)$ and the symmetry of $R$ about $-T$.

Put $L=2T=N/D$, with $N,D$ coprime positive integers. Rationality follows from the rational normalization of $q_Z$ and the coefficients of the index polynomial. We have $R(x-L)=(-1)^j R(-x)$ by Lemma~\ref{ord:mass}. For a prime $p$ put $q_p(0)=0$, $q_p(s)=v_p((2s)!/2)$ for $s>0$. For odd $p$ put
\[
 h_p=\left\lfloor\frac{3p+1}{4}\right\rfloor,\qquad
 a_p=\left\lfloor\frac j{h_p}\right\rfloor,\qquad
 d_p=a_p+v_p(a_p!)=v_p((pa_p)!).
\]
Then $q_p(\lfloor j/2\rfloor)\le d_p\le q_p(j)$, since $h_p\le p\le2h_p$. Indeed $\lfloor 2\lfloor j/2\rfloor/p\rfloor\le a_p\le\lfloor 2j/p\rfloor$ and one can compare the factorial valuations term by term.

\begin{lemma}\leavevmode\label{ord:reflection}%
\statementmark{3}{Lemma}{Interpolation on squares and their reflections}
The following bounds hold.
\begin{enumerate}
\item For every prime $p$ we have $-v_p(\beta_j)\le q_p(j)$. For $p\mid D$ we have
$-v_p(\beta_j)\le q_p(\lfloor j/2\rfloor)-\lceil j/2\rceil v_p(D)$.
\item Let $p$ be odd and $p\nmid D$. If $p\equiv3\bmod4$ or $p\nmid N$, then
$-v_p(\beta_j)\le d_p$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $S=\{y^2:y\in\ZZ_p\}$. By continuity and reflection, $R(-x)\in\ZZ_p$ on $S\cup(L-S)$. For any distinct $x_0,\ldots,x_j$ in this union Lagrange interpolation gives
\[
 -v_p(\beta_j)\le \max_i \sum_{k\ne i}v_p(x_i-x_k).
\]
For $0^2,\ldots,s^2$ the unsigned products of differences are $(s!)^2$ at zero and $(s-i)!(s+i)!/2$ at $i^2$ for $i>0$. Their valuations are at most $q_p(s)$, since $\binom{2s}s$ is even for $s>0$. This proves the first bound. For $p\mid D$ use initial squares and reflected initial squares in numbers differing by at most one. Every difference between the two sets has valuation $-v_p(D)$. Each argument has at most $\lfloor j/2\rfloor$ other arguments in its own set and at least $\lceil j/2\rceil$ in the opposite set. Adding these valuations proves the second bound in part~(a).

For part~(b) write $h=h_p$, $a=a_p$. Say that a class modulo $p$ is full if all its lifts to $\ZZ_p$ lie in $S\cup(L-S)$. Each nonzero square class and its reflection are full by Hensel's lemma. If $p\mid N$ and $p\equiv3\bmod4$, the union contains all $p-1\ge h$ unit residue classes by Hensel's lemma. If $p\nmid N$, write $\chi$ for the quadratic character of $\FF_p$. The set of nonzero squares in $\FF_p$ and its reflection have intersection of cardinality
$(p-\chi(-1)-2-2\chi(L))/4$.
Indeed $u^2+v^2=L$ has $p-\chi(-1)$ solutions by the norm on the quadratic étale algebra $\FF_p[t]/(t^2+1)$. Remove those with $uv=0$ and divide by four. Hence the two sets give $h$ full residue classes in $\ZZ_p$ if $\chi(L)=1$ and $h-1$ if $\chi(L)=-1$.

Divide the $j+1$ arguments into $h$ groups of sizes differing by at most one. In a full class take successive arguments of step $p$, so the valuation of each product of differences is at most $a+v_p(a!)$. If $\chi(L)=-1$, use the two additional classes $0,L$ for the last group. Divide this group as evenly as possible between $p^2S$ and $L-p^2S$, again using initial squares. The bound is now
$2\lfloor a/2\rfloor+q_p(\lfloor a/2\rfloor)\le a+v_p(a!)$.
Differences across distinct residue classes are units.
\end{proof}

Let $u_p=d_p$ for $p\equiv3\bmod4$ and $u_p=q_p(j)$ otherwise. Put $M_j=\prod_{p\le2j}p^{u_p}$ and $c=\lceil j/2\rceil$. Lemma~\ref{ord:reflection} implies
\begin{equation}\label{ord:div}
 \beta_j\in \frac{D^c}{M_j}\ZZ_{>0}.
\end{equation}
This includes prime factors of $D$ greater than $2j$. By \eqref{ord:fractions},
\[
 c_{2a}=(2a+1)!\left(\frac{3}{2\pi}\right)^{2a+2}
      \sum_{n\ge1,\ 3\nmid n} n^{-2a-2}
  >(2a+1)!\left(\frac{21}{44}\right)^{2a+2}.
\]

To compute the derivatives exactly, put $u=2-2\cos x$. Then $d^2/dx^2=u(4-u)d^2/du^2+(2-u)d/du$. In particular, starting with $u^{-1}$, apply the linear substitution
\[
 u^{-h}\longmapsto 2h(2h+1)u^{-h-1}-h^2u^{-h}
\]
$a$ times and evaluate at $u=3$ to obtain $c_{2a}$.

Let $\xi_s=(\sqrt{\operatorname{td}_Z})_{2s}$ be the component of complex codimension $2s$. By Lemma~\ref{ord:mass},
\begin{equation}\label{ord:F}
 F_s=\int_Z m^{2j-2s}\xi_s=(-L/4)^s\binom js(2j-2s)!(-1)^j\beta_j .
\end{equation}

\begin{lemma}\leavevmode\label{ord:chern}%
\statementmark{3}{Lemma}{The second Chern class test}
The following statements hold.
\begin{enumerate}[beginpenalty=10000]
\item For a prime $p$ with $j+1<p<2j$ and $p\nmid N$ we have $\beta_j\in\ZZ_p$.
\item We have $576\big((-1)^j(2j-4)!\beta_{j-2}-2F_2\big)\in\ZZ$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $p>2s+1$ the class $\xi_s$ is $p$-integral. Indeed $(1-e^{-x})/x$ has $p$-integral coefficients through degree $2s$ and constant term one. Apply the splitting principle to its reciprocal square root. Taking $s=\lfloor j/2\rfloor$ in \eqref{ord:F} gives part~(a), since $\binom js(2j-2s)!$ is a unit and $v_p(L)=-v_p(D)\le0$. The number in part~(b) is $\int_Z m^{2j-4}c_2(Z)^2$, since $\operatorname{td}_4(Z)=2\xi_2+\xi_1^2$ and $24\xi_1=c_2(Z)$.
\end{proof}

Put $m_0=\lfloor j/2\rfloor$ and $B=(2j+5)/3$. For $p\le 2j$ set
\[
 w_p=\begin{cases}
 0 & p>j+1,\\
 d_p & 2<p\le j+1,\\
 q_2(j)&p=2.
 \end{cases}
\]
Write $P=\prod_{u_p>w_p}p$ and $\sigma=\gcd(P,N)$. For each divisor $s$ of $P$ put
\[
 A_s=\prod_{p\le 2j}p^{w_p}\prod_{p\mid s}p^{u_p-w_p},\qquad
 E(D)=\prod_{p\mid D,\ p\le2j}p^{w_p-q_p(m_0)}.
\]
Indeed $w_p\ge q_p(m_0)$ by the bounds for $d_p$, with both sides zero for $p>j+1$. By Lemmas~\ref{ord:reflection} and~\ref{ord:chern},
\begin{equation}\label{ord:leading}
 \beta_j\in\frac{D^c E(D)}{A_\sigma}\ZZ_{>0}.
\end{equation}
Indeed at $p\mid D$ we use part~(a) of Lemma~\ref{ord:reflection}, at $p\mid N$ we use~\eqref{ord:div}, and at all other primes we may replace $u_p$ by $w_p$.

\begin{lemma}\leavevmode\label{ord:cutoff}%
\statementmark{3}{Lemma}{The upper bound on the dimension}
We have $j\le20$.
\end{lemma}
\begin{proof}
Put
\[
 G_j=\prod_{p\le2j}p^{q_p(j)-\max\{w_p,u_p-1\}}.
\]
By~\eqref{ord:leading},
\[
 \beta_j L\ge \frac{ND^{c-1}E(D)}{A_\sigma}
  \ge\frac{\sigma}{A_\sigma}\ge\frac{2G_j}{(2j)!}.
\]
For the last inequality the exponent in $A_\sigma/\sigma$ is either $w_p$ or $u_p-1$, and $\prod_p p^{q_p(j)}=(2j)!/2$. Symmetry about $-L/2$ gives $\beta_{j-1}=jL\beta_j/2$. Hence~\eqref{ord:cost} implies $B\ge c_{2j-2}\beta_{j-1}>\tfrac12 G_j(21/44)^{2j}$. For $21\le j\le110$ the following table gives the index of the minimum of $G_j(21/44)^{2j}/(2B)$ on each interval and a strict lower bound for that minimum.
\[
\begin{array}{c|rrrrrrrrr}
\text{First }j&21&31&41&51&61&71&81&91&101\\
\text{Last }j&30&40&50&60&70&80&90&100&110\\ \hline
\text{Minimum at }j&21&36&42&52&61&72&82&92&106\\
\text{Lower bound}&80&10^6&10^{10}&10^{15}&10^{22}&10^{23}&10^{33}&10^{39}&10^{42}
\end{array}
\]
For $j+1<p<2j$ include a factor $p$. For each odd $p\le j+1$ form
\[
 e_p=\sum_{r\ge0}\left(\left\lfloor\frac{2j}{p^{r+1}}\right\rfloor-
 \left\lfloor\frac{j}{h_p p^r}\right\rfloor\right)=q_p(j)-d_p,
\]
stopping when $p^{r+1}>2j$. Include $p^{e_p}$ if $p\equiv3\bmod4$ and $p^{\min(1,e_p)}$ otherwise. There is no factor at two. Compare $3G_j21^{2j}$ with $2(2j+5)44^{2j}$ times the stated lower bound.

For the remaining range let $\vartheta(x)=\sum_{p\le x}\log p$. Each summand defining $e_p$ is nonnegative. For $3\le p\le j/2$ the first is at least one, since $h_p\ge 2p/3$ and $j(2/p-1/h_p)\ge1$. Thus $\log G_j$ is at least
\[
 \vartheta(2j)-\vartheta(j+1)+\vartheta(j/2)-\log 2
 +\sum_{p\in\{3,7,11,19\}}(e_p-1)\log p.
\]
For these four primes use $\lfloor x\rfloor-\lfloor y\rfloor>x-y-1$ on the first $a_p'$ summands, where $a_3'=a_7'=2$ and $a_{11}'=a_{19}'=1$. Their contribution in the last sum is at least
\[
 \sum_p\left(j(2/p-1/h_p)\sum_{0\le r<a_p'}p^{-r}-a_p'-1\right)\log p
 >0.67j-20.
\]
For example, $1.0986<\log 3<1.0987$, $1.9459<\log 7<1.9460$, $2.3978<\log 11<2.3979$ and $2.9444<\log 19<2.9445$ give these strict bounds. They follow by summing $2\sum_{h=0}^{99}z^{2h+1}/(2h+1)$ with $z=(p-1)/(p+1)$ and bounding the remainder by $2z^{201}/(201(1-z^2))$.
For $110\le j\le 5\cdot10^7$ use $x-2.05282\sqrt{x}<\vartheta(x)<x$ from \cite[Theorem~18]{RS62}. This gives
\[
 \log G_j>2.17j-4.36\sqrt j-22>1.48j+\log(2B).
\]
The second inequality holds at $110$ and the difference is increasing. For $j>5\cdot10^7$ use $0.96x<\vartheta(x)<1.04x$ for $x\ge 2.5\cdot10^7$ by \cite[Theorem~4]{RS62}. This gives $\log G_j>2.03j-22$. In either case we have a contradiction since $2\log(44/21)<1.48$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ord:main}]%
\leavevmode\proofmark{3}{ord:main}{Proof of Proposition 7.1}\leavevmode\phantomsection\label{pr:ord:main}
Write
\[
 z(s,a)=[x^a]Z_s(1+2x)
  =\binom sa\prod_{i=0}^{a-1}\frac{2(s+6+i)}{7+2i}.
\]
The formula for $z(s,a)$ follows by successive differentiation of
$(1-u^2)Z_s''(u)-7u Z_s'(u)+s(s+6)Z_s(u)=0$ at $u=1$.
By Lemma~\ref{ord:mass} we have
\[
 \beta_a L^a=\sum_{s\ge a} V_s z(s,a),\qquad
 \beta_j L^j=V_j z(j,j).
\]
Since $0<V_j\le j+1$ and the other summands are nonnegative, we obtain
$\beta_jL^j\le(j+1)z(j,j)$ and
$\beta_a\ge\beta_j L^{j-a}z(j,a)/z(j,j)$.

We first determine $L$. For $s\ge 1$ put
\[
 f_s(L)=\sum_{a=1}^s c_{2a}z(s,a)L^{-a},\qquad
 C_j(L)=L^j f_j(L)/z(j,j).
\]
Thus $C_j$ is an increasing polynomial on the positive real axis. In the five cases of Proposition~\ref{hc:integral} set $K_j=(j+1)^2/r_j$, and put $K_j=0$ otherwise. Since $\beta_j L^j=2^j D_Z/j!$, the necessary inequalities are
\begin{equation}\label{ord:two-bounds}
 \max\{K_j/L^j,D^c E(D)/A_\sigma\}
 \le \beta_j\le
 \min\{(j+1)z(j,j)/L^j,B/C_j(L)\}.
\end{equation}

We give the short lists for~\eqref{ord:two-bounds}. By Lemma~\ref{ord:cutoff} it suffices to use $3\le j\le20$. First $D^c c_{2j}< B M_j$ by~\eqref{ord:div} and~\eqref{ord:cost}. Denote by $D_0$ the largest positive integer satisfying this inequality. For each divisor $s$ of $P$ apply the test
\[
 E(D)\sum_{k=0}^c
 c_{2j-2k}\frac{z(j,j-k)}{z(j,j)}s^k D^{c-k}\le B A_s .
\]
This follows by retaining the first $c+1$ terms of $D^c E(D)C_j(N/D)$ in increasing powers of $N$ and using $N\ge\sigma$. It suffices first to take $D=1$, since every term of the sum is nondecreasing in $D$ and $E(D)\ge1$. The table gives $P$ and the divisors passing this first test, with $P$ specified by its distinct prime factors.
\begin{center}
\small
\begin{tabular}{@{}rrll@{}}
\toprule
$j$ & $D_0$ & Prime factors of $P$ & Divisors $s$ \\
\midrule
$3$&5&$5$&$1,5$\\
$4$&7&$\varnothing$&$1$\\
$5$&5&$5,7$&$1,5,7,35$\\
$6$&5&$5$&$1,5$\\
$7$&3&$5,13$&$1,5,13,65$\\
$8$&8&$5,11,13$&$1,5,11,13,55,65,143$\\
$9$&4&$5,11,13,17$&$11,13,17$\\
$10$&6&$5,13,17$&$1,5,13,17,65,85$\\
$11$&2&$5,13,17$&$\varnothing$\\
$12$&2&$5,17$&$1,5,17,85$\\
$13$&2&$5,13,17$&$5,65,85$\\
$14$&2&$5,13,17,19$&$\varnothing$\\
$15$&3&$5,13,17,19,29$&$\varnothing$\\
$16$&3&$5,13,19,29$&$5,65,95$\\
$17$&3&$5,13,17,19,23,29$&$\varnothing$\\
$18$&3&$5,13,17,23,29$&$5,65,85$\\
$19$&2&$5,13,17,23,29,37$&$\varnothing$\\
$20$&4&$5,13,17,23,29,37$&$\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
For $2\le D\le D_0$, retaining $\gcd(D,s)=1$, the same sum leaves only $(j,s,D)=(4,1,3),(4,1,7)$. In these cases $D^c E(D)C_j(N/D)\le BA_s$ gives $N\le16,7$, respectively. But $K_4 f_4(7)>Bz(4,4)$, so $L>7$ by~\eqref{ord:two-bounds}. Hence $D=1$.

For each remaining $s$ the upper limit $U_s$ for $N$ is the largest integer $u$ satisfying both $u^j\le(j+1)A_s z(j,j)$, $C_j(u)\le BA_s$.
It is enough to substitute the tabulated integer and its successor. The lower limit $N_0$ is the least positive integer with $K_j f_j(N_0)\le Bz(j,j)$, since $f_j$ is strictly decreasing. The entries $U_s$ follow the order in the preceding table. The last column counts $N_0\le N\le U_s$ with $\gcd(N,P)=s$, summed over $s$.
\[
\begin{array}{r|r|l|r}
j&N_0&U_s&\#N\\ \hline
3&6&10,17&6\\
4&8&25&18\\
5&1&14,27,29,40&20\\
6&14&36,48&25\\
7&1&8,27,38,52&14\\
8&14&29,49,59,60,72,74,82&26\\
9&1&15,18,22&3\\
10&14&16,67,58,62,100,103&20\\
12&1&11,45,69,97&23\\
13&1&24,80,85&6\\
16&1&48,116,126&11\\
18&1&12,94,102&4
\end{array}
\]

We use only the two highest independent coefficients of $R$. Write $j=2m_0+\epsilon$ with $\epsilon\in\{0,1\}$. By reflection about $-L/2$ we have
\[
 R(x)=(x+L/2)^\epsilon\sum_{i=0}^{m_0} b_i\big(x(x+L)\big)^{m_0-i}.
\]
In particular $b_0=\beta_j$ and $\beta_{j-2}=b_1+gL^2b_0$, where $g=\binom{m_0}2+\epsilon m_0/2$. For $0\le a\le j$ take the rows
\[
 \big((L/2-a^2)^\epsilon(a^2(a^2-L))^{m_0-i}\big)_{0\le i\le m_0}.
\]
Their scalar products with $(b_i)_i$ are integral. The rows span $\QQ^{m_0+1}$, by interpolation at the $j+1$ distinct numbers $-a^2$. In their integral span the rows supported on the first two columns have a basis
\[
 (u,0,\ldots,0),\qquad (v,w,0,\ldots,0),
 \qquad u,w>0,\quad 0\le v<u .
\]
For the entries in the next table, double the rows and proceed from the last column to the first. For two rows $r,t$ with nonzero entries in column $i$, replace the pair by $t,r-\lfloor r_i/t_i\rfloor t$. Repeat until one entry remains nonzero in that column, give it positive sign and set its row aside. These unimodular operations preserve the integral span. Since just one selected row among the current rows has nonzero entry in column $i$, the remaining rows generate the kernel of that column in the current lattice. Induction gives the intersection with the plane spanned by the first two coordinate vectors. Divide the resulting rows by two and reduce $v$ modulo $u$.

Put $k=u b_0$ and $h=v b_0+w b_1$. Both are integers. For the first column take
\[
 \max\{1,\lceil u K_j/L^j\rceil\}\le k\le
 \left\lfloor u\min\{(j+1)z(j,j)/L^j,B/C_j(L)\}\right\rfloor ,
\]
retaining $k/u\in\ZZ_p$ for $j+1<p<2j$ with $p\nmid N$ by Lemma~\ref{ord:chern}. The nonempty sets of $k$ are as follows.
\[
\begin{array}{rr|rrr|l}
 j&L&u&v&w&k\\ \hline
3&10&60&36&1&1,2\\
4&9&480&208&4&2\\
4&10&360&333&3&1\\
4&11&360&124&2&1\\
4&13&288&144&12&1\\
4&14&360&347&1&1\\
4&16&720&531&3&1\\
6&25&7257600&3991680&1440&2,\ldots,19\\
7&10&3628800&2407320&360&1\\
7&13&4717440&2021760&720&1\\
10&25&52306974720000&689762304000&4790016000&13
\end{array}
\]

For the second column put $V=V_j=kL^j/(u z(j,j))$, $W=V_{j-2}$. Then
\[
 \begin{aligned}
 y&=v k/u+w\left(z(j,j-2)V/L^{j-2}-gL^2 k/u\right),\\
 h&=y+w z(j-2,j-2)W/L^{j-2},\\
 0&\le W\le\min\{j+1-V,(B-f_j(L)V)/f_{j-2}(L)\}.
 \end{aligned}
\]
For $j=3$ we also have $W=4-V$. Thus rounding the lower endpoint for $h$ up and the upper endpoint down gives the following pairs. The last column gives the fractional part of
\[
 (-1)^j576(2j-4)!\left(
 \frac{h-vk/u}{w}+\left(g-\frac18\binom j2\right)L^2\frac{k}{u}\right).
\]
\[
\begin{array}{rr|l|c}
 j&L&(k,h)&\text{Fractional part}\\ \hline
 3&10&(2,2)&2/5\\
 4&9&(2,2)&1/5\\
 6&25&(3,2),(8,5),(13,8)&4/5\\
 6&25&(4,3),(9,6),(14,9)&2/5\\
 6&25&(6,4),(11,7),(16,10)&3/5\\
 10&25&(13,h),\quad 1\le h\le6&1/5
\end{array}
\]
By~\eqref{ord:F} this fractional part must vanish by Lemma~\ref{ord:chern}(b). This excludes $l\ge3$.
\end{proof}

\section{The variable lattice and the numerical restrictions}\label{ch:general}
We determine the monodromy groups used in the evaluation formulas and give the restrictions on the transverse weights. We apply the fixed component estimate of Section~\ref{ch:order} to invariant torsion translations. We return to the fibration chosen in Section~\ref{ch:start}.

\subsection{Monodromy of the variation}

\begin{proposition}\leavevmode\label{gn:monodromy}%
\statementmark{3}{Proposition}{Full symplectic monodromy}
The variation on $U$ has the following properties.
\begin{enumerate}
\item The period map has generic rank $n$.
\item The identity component of the algebraic monodromy group on $V$ is $\Sp(V,\lambda)$.
\end{enumerate}
\end{proposition}
\begin{proof}
We first identify the Hodge structure $\mathrm{IH}^1(B,R^1 f_*\QQ|_U)$ with $\NS(X)_{\QQ}^\perp$. Here and below we use unshifted intersection cohomology. The other full-support summands contributing to $H^2(X,\QQ)$ in the decomposition theorem are
$H^2(B,\QQ)=\QQ\ell$ under pullback and
$H^0(U,R^2f_*\QQ)=(\bigwedge^2 V^*)^\Pi=\QQ\lambda$
by Section~\ref{ch:start}. To check the proper supports, index the summands of $Rf_*\QQ$ by $i$ so that a full-support summand has generic fibre degree $i$. A summand supported in codimension $c'$ has generic stalk degree $i+c'$. Since fibres have dimension $n$, $i+c'\le 2n$. Relative hard Lefschetz gives a summand on the same support with index $2n-i$, hence $c'\le i$. Thus $i+c'\le2$ allows a proper support only for $i=c'=1$. The contribution for $i=c'=1$ is dual along the perverse Lefschetz string to the nonconstant component space of top fibre cohomology. At a general divisorial point the top fibre cohomology has a basis indexed by the geometric components. The full-support term there is the line of the total fibre, since all multiplicities are one and a general ample class restricts with equal top degrees on the conjugate components. Thus the excess term is the permutation system modulo constants. Its invariant subspace vanishes by transitivity in Lemma~\ref{st:prime}. The two Tate summands exhaust the rational $(1,1)$-classes since $\rho(X)=2$. In a decomposition by Hodge structures the remaining summand thus projects isomorphically to $\NS(X)_{\QQ}^\perp$ along $\NS(X)_{\QQ}$.

These identifications use the variation of the smooth fibres, which agrees with the variation of the acting abelian scheme since translations act trivially on cohomology. If the variation were isotrivial, its polarized monodromy would be finite. It acts irreducibly on the complex tangent space. Otherwise the imaginary parts of the Hermitian forms on two orthogonal summands give two independent invariant alternating forms. By Lemma~\ref{per:models} and simple connectivity of $B$, the monodromy is generated by complex reflections of orders three, four or six. The image of $T_i-1$ on a fibre is an elliptic curve with complex multiplication. Its conjugates span, so the fibre is isogenous to a power of this elliptic curve. If $E$ is this elliptic curve, then $\End^0(A_b)=\operatorname{Mat}_n(K')$ with $K'=\End^0(E)$ imaginary quadratic. The finite monodromy acts by holomorphic group automorphisms on the constant marked fibre, so the scalar field $K'$ commutes with it. It acts by endomorphisms of the variation, hence by Hodge endomorphisms on the intersection cohomology group above. This action is faithful, since the group has dimension $r-2>0$ and the field acts with identity. This contradicts Lemma~\ref{st:choice}.

By Bakker's dichotomy \cite{Bak25} the period map has generic rank $n$. We apply Steps~2 and~3 of the proof of Proposition~\ref{prop:variation}. Indeed $(\bigwedge^2 V^*)^\Pi=\QQ\lambda$, the contraction periods are closed since the symplectic form is closed, and Lemma~\ref{per:models} gives
$\rk(T_i-1)\le2$ and $\ker(T_i+1)=0$. In particular the flat endomorphisms on a cover with connected monodromy are self-adjoint by symmetry of the period cubic. Their primitive idempotents cannot be permuted by a meridian. This gives absolute irreducibility and, for $n\ge4$, the symplectic group. A nontrivial unipotent transvection also gives this group in dimension six by the Lie bracket argument there.

In the remaining case let $n=3$. The Lie algebra of the identity component of the algebraic monodromy group is semisimple. Indeed the unipotent radical has a nonzero invariant space, hence acts trivially by irreducibility. The connected centre acts by scalars and the symplectic condition leaves only the identity. For a proper irreducible symplectic subalgebra of $\mathfrak{sp}_6(\CC)$ the possible pairs of Lie algebra and module are
\begin{enumerate}
\item $\mathfrak{sl}_2$ acting on $\Sym^5\CC^2$,
\item $\mathfrak{sl}_2\oplus\mathfrak{sl}_2$ acting on $\CC^2\otimes\Sym^2\CC^2$.
\end{enumerate}
Indeed the rank is at most three. For a simple algebra the other degree-six representations in the Weyl dimension formula are the symmetric squares for $A_2$, the exterior square for $A_3$ and the standard representation for $C_3$. The first are not self-dual and the second is orthogonal. For two factors the dimensions must be two and three, both self-dual. The normalizer in either proper case acts by inner automorphisms of the Lie algebra. Type $A_1$ has no diagram automorphisms, and in the product the two factors cannot be interchanged since their highest weights differ. The scalar centralizer in the symplectic group consists of signs, already in the connected group. In the first case a semisimple element has eigenvalues $z^{\pm1},z^{\pm3},z^{\pm5}$. Four eigenvalues equal to one imply that two of the pairwise coprime exponents $1,3,5$ are multiples of the order of $z$, hence $z=1$. In the second the eigenvalues are $z^{\pm1}$ times $1,u,u^{-1}$. If $z\ne z^{-1}$ each of the three factors $1,u,u^{-1}$ gives at most one eigenvalue one. If $z=1$, four ones require $u=1$. The only nonidentity possibility is $z=u=-1$, giving two eigenvalues $-1$. Both alternatives contradict the meridian list.
\end{proof}

Consequently the very general fibre has Hodge group $\Sp(V,\lambda)$ and endomorphism ring $\ZZ$, by the fixed tensor argument of Section~\ref{sec:all-radonhigher}. We use the positive form $\langle a,b\rangle=-(a,b)$ on $W$ and write $\|a\|^2=\langle a,a\rangle$.

\begin{proposition}\leavevmode\label{gn:line}%
\statementmark{3}{Proposition}{The monodromy on the variable part}
Let $\Gamma$ be the image of monodromy on $W$ as the line varies.
\begin{enumerate}
\item There is a nonlinear discriminant prime.
\item The representation on $W$ is absolutely irreducible. The group is unchanged on a general star or on the lines in a general plane.
\item For $N=|\mathcal U|$ we have $N=w+4n+r-2$ and $w\ge n-1$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{st:prime} the geometric fibres over the generic points of divisors are reduced, and by Proposition~\ref{gn:monodromy} the period map is nonconstant. Thus Proposition~\ref{prop:nonlinear-prime-six} gives the first assertion.

For the second assertion we use the inversion formula for the plane Radon transform in Subsection~\ref{sec:radon-sub2} and the incidence comparison of Section~\ref{sec:all-radonhigher}. We identify the fixed part directly, allowing reducible geometric fibres in codimension one. The simple input on a general plane is the middle extension of $V$ by Proposition~\ref{gn:monodromy} and Lefschetz surjectivity. Its constant part on lines is the intersection cohomology group identified above, by weak Lefschetz down to the plane and invariant cycles on the incidence. Its embedding in the line cohomology is the fixed part of Proposition~\ref{per:saturation}. A general plane section of a nonlinear prime is irreducible and has an ordinary simple tangency away from all other strata by Bertini and plane duality in characteristic zero. Proposition~\ref{per:character} produces a vector of strictly negative square orthogonal to the fixed part at that tangency. Hence the nonconstant Radon transform is nonzero. Simplicity modulo constants and semisimplicity give a single absolutely simple varying local system. For equality of the monodromy images use the incidence projections of Section~\ref{sec:all-radonhigher}. The image from a general fibre is normal by the homotopy sequence over a locally trivial open, and it contains meridians by transverse intersection with each boundary divisor, as proved there. By Lemma~\ref{per:disc} and Proposition~\ref{per:saturation},
$N-4n=\rk L=\rk T+\dim W=r-2+w$.
We may now use the trace identity of Proposition~\ref{jac:moments}, since $W$ is nonzero and absolutely simple. Choose $a_0,a'_0$ with $\lambda(a_0,a'_0)=1$. The left hand side is a sum of $w$ products of two degree-one classes, each product having square zero, so its $(w+1)$-st power vanishes. The hyperplane class on the right has nonzero powers through $n-1$, giving $w\ge n-1$.
\end{proof}

In particular, each tangent orbit spans. With the notation of Proposition~\ref{per:character} the factors of $R$ are isomorphic and are transitively permuted. For two orbits of vectors $v,v'\in W_0$ of squared lengths $2y,2y'$, with $v/y,v'/y'\in J^\vee$, one has
\begin{equation}\label{gn:ratio}
 \frac{yy'}{\gcd(y,y')^2}\le4.
\end{equation}
Here the gcd generates $y\ZZ+y'\ZZ$. Indeed the two orbits span $W$, so some pairing is nonzero. It lies in $y\ZZ\cap y'\ZZ$, whose positive generator is $yy'/\gcd(y,y')$. Its absolute value is at most $2\sqrt{yy'}$ by Cauchy--Schwarz. If $y'=3y$ the splitting argument of Subsection~\ref{sec:parabolic-sub5} gives the orthogonal sum of scaled $A_2$'s for the short roots. It applies also to rational weights, after division by $y$. By Section~\ref{sec:radon}, a half-twist at a nonlinear prime acts in the moving arc space by $-T_i$ up to inversion, by reversal of the joining interval. The fixed complement is pointwise fixed.

\subsection{Fixed components}

\begin{lemma}\leavevmode\label{gn:bb}%
\statementmark{3}{Lemma}{Irreducibility of the symplectic manifold}
Let $Z$ be a connected smooth projective holomorphic symplectic manifold. Let $j>0$. Suppose there is a surjective morphism $Z\to\PP^j$ whose general fibre is connected and Lagrangian. Then $Z$ is hyper-K\"ahler.
\end{lemma}
\begin{proof}
Take a finite \'etale Galois Beauville--Bogomolov cover
$T_0\times\prod_i Z_i\to Z$
with group $F$, where $T_0$ is an abelian variety and $Z_i$ are hyper-K\"ahler. The symplectic form is a sum of symplectic forms on the factors, precluding any Calabi--Yau factor with no two-form. The Galois closure merely replaces the torus by an isogenous one. Deck maps act by affine transformations on the torus and permute the other factors by symplectic isomorphisms, by the parallel splitting for a lifted Ricci-flat metric.

The pullback of the hyperplane bundle is an exterior product of line bundles since the $Z_i$ have trivial first cohomology and $\Pic^0$. The factors are semiample by restriction to the individual factors. By the tensor product formula for global sections the maps of sufficiently divisible powers factor through the product of the maps on the factors followed by a Segre embedding. Hence the Stein base upstairs is $A_0\times\prod_i B_i$, where $T_0\to A_0$ is a quotient of abelian varieties up to translation. Each fibre factor is isotropic, hence Lagrangian by the sum of the dimensions. In particular each positive-dimensional factor has positive-dimensional image. The group acts on the Stein base preserving its torus projection. The induced finite map from the quotient to $\PP^j$ is generically one-to-one. Indeed the components over a general point form a single $F$-orbit since the fibre downstairs is connected. Thus the quotient is $\PP^j$ by normality.

For $s>0$ all $F$-invariant holomorphic $s$-forms on $A_0$ vanish. Indeed pull them back to the product Stein base and descend in the invariant function field. At a generic divisorial point the normal source is regular. Under a local power map $t=u^e$ a pole of order $a\ge1$ on a coefficient of $dt$ gives order $e-1-ea<0$, and a purely tangential pole gives order $-ea$. Thus the descended forms have no divisorial pole. Expanding the determinant in exterior powers and averaging, all the positive exterior degrees give these zero invariant dimensions, so
\[
 \frac1{|F|}\sum_{g\in F}\det(1-g^*|H^0(A_0,\Omega^1_{A_0}))=1 .
\]
Choose $g$ with nonzero determinant. The linear part on $T_0$ has no eigenvalue one since the kernel tangent space is dual to the quotient tangent space. In fact the kernel is Lagrangian and the pairing with the quotient by the symplectic form is equivariant. Consequently the identity minus the linear part is an isogeny and the affine action has a fixed point. On every cycle of factors $Z_i$, the composite is symplectic. Its holomorphic Lefschetz number on the structure sheaf is $1+\dim(Z_i)/2$, since the antiholomorphic forms are generated by the conjugate symplectic form. It therefore fixes some point, whose successive images give a fixed tuple on the cycle. Hence $g$ has a fixed point upstairs. Freeness gives $g=1$, so $A_0=T_0=0$. The same fixed point argument now gives $F=1$. The Picard number of $\PP^j$ leaves just one factor.
\end{proof}

\begin{proposition}\leavevmode\label{gn:fixed}%
\statementmark{3}{Proposition}{Torsion fixing a singular stratum}
Let $f\colon X\to\PP^n$ be a Lagrangian fibration with $X$ projective, $n\ge3$, $\rho(X)=2$ and $b_2(X)\ge5$. Define $G_o=(V/\Lambda)^\Pi$ as in Section~\ref{ch:start}. Suppose that the geometric generic fibre over a hyperplane of the discriminant is integral. No element of $G_o$ of order at least three fixes its singular abelian stratum pointwise. More precisely,
\begin{enumerate}
\item for a node of primitive axis $e$,
$ |G_o\cap((\QQ e+\Lambda)/\Lambda)|\le2$.
\item for type $\mathrm{IV}/3$ the intersection of $G_o$ with the image of $(T_i-1)^{-1}E_i$ in $V/\Lambda$ is zero, with inverse taken on the moving plane.
\end{enumerate}
\end{proposition}
\begin{proof}
The relative Proj argument of Lemma~\ref{jac:translation} uses only $\rho(X)=2$. Hence $G_o$ acts by symplectic automorphisms trivial on $H^2(X,\ZZ)$. Choose a submersive origin on a transverse disc. For a node the primitive vanishing circle is the circle of the torus. Its fractions specialize to roots of unity in the toric stabilizer. For $\mathrm{IV}/3$ one has $\Lambda\cap E_{i,\QQ}=E_i$ and $|\det((T_i-1)|_{E_i})|=3$. Thus a nonzero class as in the assertion generates the moving projection of the gluing subgroup on the splitting cover. It is trivial on the stationary factor and permutes the three Kodaira components cyclically by Subsection~\ref{sec:heights-sub2}. In both cases the indicated translations fix the singular stratum pointwise. A nontrivial torsion translation cannot fix a submersion point, since its derivative there would be trivial on the vertical tangent space and the base quotient, hence trivial by semisimplicity.

For a nonidentity element fixing the stratum over the geometric generic point, shrink the ordinary open so that it fixes the family of singular strata there. This also follows from fixation over one ordinary point by using the local finite torsion in the toric or stationary group. The family is irreducible since the general stratum is connected and smooth. Its dimension is $2n-2$, the maximum dimension of a fixed component of a nonidentity symplectic automorphism. Its closure is thus such a component $Z$. It maps to the hyperplane with general fibre precisely the singular stratum. Indeed no submersion point is fixed and the singular stratum is unique. Its general fibre has dimension $n-1$ and is isotropic for the restricted symplectic form by vertical isotropy. It is connected since the singular abelian stratum is unique. Thus Lemma~\ref{gn:bb} applies.

Suppose the order is at least three. If $n=3$, apply Lemma~\ref{lem:order-fixed-six} to $Z\subset X$. Its proof uses only the fourfold classification and the holomorphic Lefschetz formula with the normal bundle estimate. If $n\ge4$, apply Proposition~\ref{ord:main} with $j=n-1$. Both give a contradiction. In the nodal case the group in question is cyclic, and in type $\mathrm{IV}/3$ its order divides three.
\end{proof}

\subsection{Bounds in dimension six}
Let $n=3$, let $(1,a,c)$ be the polarization type, and put $D=dt^3$, $A_3(r)=(r+1)/(r+4)$.

\begin{lemma}\leavevmode\label{gn:RR}%
\statementmark{3}{Lemma}{Riemann--Roch in dimension six}
The following identities and bounds hold.
\begin{enumerate}
\item One has
\[
 P_X(z)=\frac d6 z(z+t)(z+2t)+4\frac{z+t}{t},\qquad
 A_3(r)\max\{D,kh^3/d\}\le24 .
\]
\item One has $17\le N\le39$, $k\le1296(12/N)^6$ and $120D\in\ZZ$.
\item If all $m_i\le2$, then $120D\ge2488-14N$. If all $m_i=1$, then $120D\ge2488-8N$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Corollary~\ref{cor:sym}, $P_X$ is odd about $-t$. The polynomial $(d/6)z(z+t)(z+2t)$ has this same symmetry and leading term. Their difference is therefore a multiple of $z+t$, determined by $P_X(0)=4$. Proposition~\ref{jac:bounds} gives both bounds in \textup{(a)}, since $A_3(r)=(r+1)/(r+4)$. Since $A_3(r)\ge2/3$, multiplying the two bounds gives $k(ht)^3\le36^2$. Thus $k(N/12)^6\le1296$ by $N^2\le144ht$. In particular $N\le12\sqrt[3]{36}<40$, and $N=w+10+r\ge17$ by Proposition~\ref{gn:line}. With $\chi^i=\chi(X,\Omega_X^i)$, the Chern number identities and curvature inequality of Subsection~\ref{sec:arithmetic-sub5} give
\[
 120D=3948+19\chi^1+\chi^2\ge2424+\chi^1,\qquad
 \chi^1=b_3-2(r-2)-h^{3,1}.
\]
For the last estimate put $\mathcal V=R^1 f_*\QQ|_U$. By Shen--Yin \cite[Theorem~0.2]{SY22}, the perverse number in bidegree $(3,1)$ equals $h^{3,1}$. Its full-support contribution is $\dim \mathrm{IH}^1(B,\bigwedge^3\mathcal V)\le6N-40$ by weak Lefschetz to a general line. Indeed the rank is twenty and there are no invariants or coinvariants since $-1$ in the connected algebraic monodromy acts by $-1$. For a meridian split the six-space over $\QQ$ into its two-dimensional nontrivial block and a fixed four-space. In the third exterior power only the terms with exactly one entry from the two-dimensional block can move, since its determinant is one. They are six copies of that block. The rank of the difference from the identity, namely the conductor, is therefore six at a node and twelve at an additive point. The parabolic complex of Lemma~\ref{per:disc} over $\QQ$ then gives dimension $6N-2\cdot20$ on a general line.

In bidegree $(3,1)$ a support of codimension $c'$ contributes intersection cohomology of degree $1-c'$ on the support. Thus only divisors can contribute further. On a transverse disc each full-support intersection complex has stalk only in its generic degree, given by the meridian invariants there. The excess in degree four is consequently the generic rank of the divisorial term of index three. It equals $6(m_i-1)$. For a cycle, the normalization and gluing sequence gives the invariant part from the stationary abelian surface and the cycle graph, and $m_i$ copies of the second cohomology of the stationary surface multiplied by the ruling class. Gluing by translations acts trivially. For an additive product the curve has first Betti number zero and second Betti number $m_i$. For an additive quotient take invariants on the product cover, with the components permuted transitively over each component downstairs. Thus in each case the difference from the rank of meridian invariants is as asserted. Explicitly, writing $V=E\oplus V_0$ with $E$ the moving two-dimensional block and $V_0$ the fixed four-space, the three terms of $\bigwedge^4 V$ have dimensions $1,8,6$. The middle term has fixed dimension four at a node and zero in the additive case. Thus
\[
 \begin{array}{c|cc}
 & b_4(Z_i)&\dim(\bigwedge^4 V)^{T_i}\\ \hline
 \text{cycle}&1+4+6m_i&11\\
 \text{additive}&1+6m_i&7
 \end{array}
\]
where $Z_i$ is the transverse central fibre. The degree-zero intersection cohomology of each support is its invariant space and has dimension at most its generic rank. Each divisor meets the general line at least once, so summing the excesses over the punctures gives an upper bound. Hence
$h^{3,1}\le6N-40+6\sum_i(m_i-1)$.
Since $b_3\ge0$ and $r=N-w-10\le N-12$, we obtain
\[
 120D\ge2424-2(N-14)-(6N-40)-6\sum_i(m_i-1)
       \ge2488-8N-6\sum_i(m_i-1).
\]
The sum is at most $N$ when all $m_i\le2$, and vanishes when all $m_i=1$.
\end{proof}

For a prime $p$, write $v_p$ for its normalized valuation and put
\begin{equation}\label{gn:B}
 B_p=\max\bigl\{0,\lfloor v_p(D/6)/3\rfloor,
                  \lfloor(v_p(D/6)-v_p(4))/2\rfloor\bigr\}-v_p(t).
\end{equation}

\begin{lemma}\leavevmode\label{gn:Jordan}%
\statementmark{3}{Lemma}{Local bounds on the fixed lattice}
The following statements hold.
\begin{enumerate}[beginpenalty=10000]
\item The form $p^{B_p}q$ on $H$ is integral over $\ZZ_p$ with even norms at two.
\item At most four exponents of $H$ are negative.
\item If $B_2=1$, the negative part at two is zero or half of an even anisotropic unimodular plane. In the latter case the unimodular part of $H$ is even.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $z=q(v)/2$ with $v\in H\otimes\ZZ_p$. Lifting integral vectors to $\ell^\perp$ and using continuity gives $P_X(z)\in\ZZ_p$. If $v_p(z/t)=-j<0$, the two terms of $P_X(z)$ have valuations $v_p(D/6)-3j$ and $v_p(4)-j$. If either is negative they are equal. If both valuations are nonnegative then $3j\le v_p(D/6)$. Otherwise equality of the two negative valuations gives $2j=v_p(D/6)-v_p(4)$. These are precisely the two bounds in \eqref{gn:B}, and for $v_p(z/t)\ge0$ the initial zero suffices. Thus $p^{B_p}q(v)/2$ is integral. Polarization gives the assertion on the pairing, also at two. Lemma~\ref{per:cusp} and the local $u$-invariant give the assertion on negative exponents. For $B_2=1$ the exponent $-1$ constituent after doubling is even unimodular. In rank at least four its quadratic reduction has a nonzero isotropic vector, which lifts by Hensel's lemma. The anisotropic binary possibility has half-norm form equivalent up to a unit to $u^2+uv+v^2$ and represents all units. Indeed the equation $u^2+u+1=a$ for odd $a$ has the simple root zero modulo two. An odd unit vector in the unimodular part of $H$ could therefore be cancelled by a primitive vector of the negative part. The resulting isotropic vector lifts to $\ell^\perp$ and has pairing of valuation $-1$ against a lift from $H$, contrary to minimal divisibility.
\end{proof}

\subsection{Prime divisors of the weights in the signed cases}
We use the first moments for the two integral coefficient lattices to bound the prime divisors of the weights.

\begin{proposition}\leavevmode\label{gn:binary}%
\statementmark{3}{Proposition}{Powers of two in the signed cases}
Assume $n=3$, $\delta\ne0$, and one of the following holds.
\begin{enumerate}
\item A tangent orbit gives $D_w$, $w\ge3$, with $D_3=A_3$. Its prime is geometrically integral. All primes with more than one geometric component are linear of type $I_2$ or $\mathrm{III}$ with $g=2y$ in the notation of Proposition~\ref{ang:linear}, where $2y$ is the squared length of a tangent root.
\item A tangent orbit gives $A_1^w$, every $m_i=1$, and the root axes have evaluation rank two.
\item A tangent orbit gives $D_4$ or $D_8$, all $m_i\le2$, and each prime with $m_i=2$ has the same odd valuations on its weights as the chosen nonlinear orbit.
\end{enumerate}
In \textup{(a)} and \textup{(b)} every member of $\mathcal U$ is a nonnegative power of two. In \textup{(c)} every member is a power of two at least $1/2$.
\end{proposition}
\begin{proof}
Choose $v$ to be a root for $A_1^w$, and $2e_1$ for $D_w$ in coordinates of square $y$. For $D_4$ use a monodromy-stable coordinate frame. Indeed $J/R\subset R^*/R$ is proper and invariant, and $x+J\ne0$ is fixed. If $J=R$, the class of $x$ gives such a frame. Otherwise use the nonzero class of $J/R$. These classes each have eight shortest vectors, the four signed coordinates of a frame. In either root system the orbit of $v$ has size $2w$ by irreducibility. In fact the axes are transitive and an orbit selecting a single sign of each would give a nonzero invariant sum.

Write $C=4$ for $A_1^w$ and $C=8$ for $D_w$. We have $v\in R\subset J$ and $v/y\in J^\vee$ by Proposition~\ref{per:character}. Apply Propositions~\ref{jac:affine} and~\ref{jac:moments}, using $m'=0$ for the first label. The integral alternating forms supplied by the first moments are $Cy\,\lambda|_{D_o}$, $(C/y)\lambda|_\Lambda$.
Primitivity gives $C/y\in\ZZ$. Since the chosen prime has $m_i=1$ in \textup{(a)} and \textup{(b)}, and $m_i\mid2$ in \textup{(c)}, Lemma~\ref{per:models} gives $y\in\ZZ$ in the first two cases and $2y\in\ZZ$ in the third. Thus $y$ is a power of two. At every odd prime $p$ the first form now gives
\[
          D_o\otimes\ZZ_p\ \subset\
          D_o^\#\otimes\ZZ_p
          =\Lambda_o\otimes\ZZ_p .
\]
By the description of $D_o$ in Lemma~\ref{per:disc}, the $p$-primary part of each image of $(T_i-1)\Lambda^\#$ in $V/\Lambda$ therefore lies in $G_o$ and is globally fixed by monodromy.

If $a'$ is any tangent arc with squared length $2y'$, put $\rho=y'/y$. We have $a'\in J\subset R^*$ and $a'/\rho\in R^*$ since $(a'/\rho,r)_y=-(a'/y',r)\in\ZZ$ for $r\in R$ by Proposition~\ref{per:character}. Their squares $2\rho,2/\rho$ in the root normalization belong to $\frac14\ZZ$ by the coordinate descriptions of $A_1^*$ and $D_w^*$. Thus $\rho$ is a power of two. This applies also to both entries at a nonlinear additive prime. The hypotheses account for the odd valuations at every prime with $m_i=2$, since type $\mathrm{III}$ has entries $g/2,g$.

An entry divisible by an odd prime $p$ must therefore occur on a hyperplane with geometrically integral fibre. At a node the local image contains $e_i/p$, and we obtain a contradiction to Proposition~\ref{gn:fixed}. At an additive prime we have $p\mid s_i$. If $p\nmid j_i$, the image $s_i^{-1}(T_i-1)E_i$ contains $p^{-1}E_i$ locally at $p$, on whose reduction modulo $E_i$ the operator $T_i-1$ is invertible. This contradicts fixedness. Finally suppose $p=j_i=3$. Use the cyclic basis $e,T_i e$ of $E_i$. Then $(T_i-1)e/3$ has order three modulo $\Lambda$, belongs to the local image and has meridian difference $-T_i e\in E_i$. Proposition~\ref{gn:fixed} again gives a contradiction. This proves the assertions.
\end{proof}

\section{Monodromy on the geometric components}\label{ch:angular}

The goal of this section is to restrict the discriminant primes with more than one geometric component and to relate the tangency classes of such a prime to the intersection points on a general line.

\subsection{The component torsor}
We use the conventions of Sections~\ref{ch:periods} and~\ref{ch:sections}. Let $D_0$ be a discriminant prime, $D_0^o$ its ordinary open, $T_0$ a transverse meridian operator and $M_0=\Lambda\cap(T_0-1)V$. Put $\Phi_0=M_0/(T_0-1)\Lambda$, $m_0=|\Phi_0|$.
A choice of local origin identifies the geometric components with $\Phi_0$. We call a discriminant prime $D_0$ disconnected if the smooth locus of the geometric generic fibre over $D_0$ is disconnected, i.e. $m_0>1$. The boundary map for $0\to\Lambda\to V\to V/\Lambda\to0$ gives
\[
 (V/\Lambda)^{T_0}\longrightarrow\Phi_0,\qquad
 \bar u\longmapsto (T_0-1)u\bmod (T_0-1)\Lambda .
\]
Its kernel is the image of $V^{T_0}$. This map is specialization to the component group by Lemma~\ref{per:models}.

Let $z$ be the torsion cocycle of the fibration on $U$. Choose a torsion origin with $z(\mu_0)=0$ for the transverse meridian $\mu_0$, possible by the local parabolic condition. A loop on $D_0^o$ lifts to a loop $\gamma$ in its punctured normal bundle. The fibre meridian is central in this bundle, so $z(\gamma)\in(V/\Lambda)^{T_0}$. Denote its image in $\Phi_0$ by $c_\gamma$. Write $A_\gamma$ for the induced linear action on $\Phi_0$. The component action is
$j\longmapsto A_\gamma j+c_\gamma$.
Both terms are independent of the lift. To verify the formula, use the finite torsor of roots of the section $\tau$ in Section~\ref{ch:periods}, replacing the multiplier and $\tau$ by a common multiple to realize the chosen change of origin. The meridian now fixes the chosen sheet. This sheet extends to a point of the N\'eron model on the transverse disc, by the N\'eron property after \'etale localization. Indeed the normalization of the finite cover over a neighbourhood of an ordinary point is unramified along this sheet, by triviality of its local meridian. More explicitly, normalize the base in the finite cover and take the sheets unramified at the generic point of $D_0$. The associated rational maps to $X$ extend there by properness, and their images are in the submersion locus by the section property. After shrinking $D_0^o$ these sheets form a finite \'etale cover of that open with a morphism to the submersion locus. This shrinking does not change the image of the original component action, by surjectivity on fundamental groups. The difference on continuation is the invariant torsion point $z(\gamma)$, which specializes as above. This proves the formula. The action is transitive by Lemma~\ref{st:prime}. At a node, $A_\gamma$ is multiplication by the sign of transport of the primitive vanishing cycle. At III and IV, it is multiplication by a unit of $\ZZ/2$ and $\ZZ/3$, respectively.

\begin{lemma}\leavevmode\label{ang:order}%
\statementmark{3}{Lemma}{The order of the component character}
Let $b$ be the order of $\delta$ on $J^\vee=W\cap P$. Then $m_0\mid 2b$. If $4\nmid m_0$, then $m_0\mid b$.
\end{lemma}
\begin{proof}
We show that $bz$ on $U$ is the reduction of a rational cocycle whose restrictions to transverse meridians are coboundaries. On a general line Proposition~\ref{per:character} gives the rational lift $p_\tau/N$ of $z$ with variable projection $x$. The condition $b\delta=0$ means that $bx$ pairs integrally with $J^\vee$, hence $bx\in J$. Choose $p\in L$ projecting to $bx$. Then $bp_\tau/N-p$ is a fixed rational class reducing to $bz$ on the line. By Proposition~\ref{per:saturation} this fixed class is the restriction of the Leray edge class on $U$ of an element of $\ell^\perp_{\QQ}$, using $\lambda$ to identify the coefficients. Indeed restriction to the smooth fibres vanishes on $\ell^\perp_\QQ$, so the Leray filtration gives the required edge class in $H^1(U,V)$ with the sign fixed by the mixed lift. Its restriction to each meridian is a coboundary since this holds at the punctures of the line. Reduction of this class agrees with $bz$ on $U$ because restriction to $C^\circ$ is injective on $H^1(U,V/\Lambda)$. A crossed homomorphism that is a coboundary after precomposition by a surjection on fundamental groups is already that coboundary. Normalize the rational cocycle to vanish on $\mu_0$. Its values at $\gamma$ lie in $V^{T_0}$. The coboundary comparing it with $bz$ is given by an element of $(V/\Lambda)^{T_0}$. For a fixed $t\in\Phi_0$ we thus have $bc_\gamma=(A_\gamma-1)t$.
The orbit of the zero component under the affine action is all of $\Phi_0$. The identity $bc_\gamma+t=A_\gamma t$ therefore identifies $b\Phi_0+t$ with the linear orbit of $t$. Its size is $m_0/\gcd(m_0,b)$, at most two since $A_\gamma$ acts by a sign. If there are two, they are $t,-t$ and their difference has order two, so $t$ has order four. This proves both assertions.
\end{proof}

\subsection{Local vanishing on a surface model}
The following criterion will be used when the variation is realized by a linear system of curves. All local systems in its proof are rational unless coefficients are indicated.

\begin{lemma}\leavevmode\label{ang:local}%
\statementmark{3}{Lemma}{Meridians along a discriminant component}
Suppose the homology variation of the smooth fibres is an equivariant quotient of the first homology of hyperplane sections of a fixed normal projective surface, for a base point free system defining a finite map to its image. Let $Z\subset D_0$ be a codimension-two stratum of the base. If the hyperplane section at a general point of $Z$ is reduced, then a meridian about $Z$ on an ordinary local branch of $D_0$ has $c_\gamma=0$. This holds for every choice of the path on $D_0^o$ used to base the meridian.
\end{lemma}
\begin{proof}
Take a general transverse two-disc and a nearby pencil disc in it. Remove also the discriminant of the curve system. For additional meridians the operators on $V$ are the identity and the cocycle values are zero. Take distinguished meridians $\mu_1,\ldots,\mu_l$ on the pencil disc, starting with the selected branch. Choose the base point near the first critical value, so the first stem and the angular lift may be taken in its ordinary tube. They generate the local fundamental group by Zariski--van Kampen. Use the corresponding paths to base the angular meridian, and put $T_i=T_{\mu_i}$, $M_i=\im(T_i-1)\subset V$.

We first describe the local system needed in the argument. Take disjoint Milnor balls in the fixed surface about the singular points of the reduced central section, including its intersections with the singular locus of the surface. Write $F$ for the union of the parts of a nearby regular section in those balls. Their homology $E=H_1(F,\QQ)$ is a local system on the complement after shrinking. Denote its operators by $S$ and the equivariant map to $V$ by $j$. There are independent subspaces $E_i\subset E$ such that
\[
 (S_i-1)E\subset E_i,\qquad M_i\subset j(E_i),\qquad S_\gamma E_1=E_1 .
\]
Indeed, choose the pencil direction nonvanishing at the centres of the balls. The family there is a family of level sets of a holomorphic function depending on the second parameter. At the central parameter the Milnor tube in each ball is contractible by the Milnor fibration and the local conical structure theorem. The total tube remains homeomorphic to it for a small change of the second parameter, by stratified isotopy of the transverse boundaries, with the interior singularities of the fixed surface left in the interior. The boundary map from the relative second homology of the union of tubes modulo $F$ to $E$ is an isomorphism. Retract the pencil disc to the critical discs and their distinguished paths, lifting the retraction outside the critical discs by local triviality. If $Q$ is the union of tubes and $Q_i$ the part above the $i$-th disc with its path, the resulting pieces meet only in $F$. Relative Mayer--Vietoris gives
\[
 \bigoplus_i H_2(Q_i,F,\QQ)
     \xrightarrow{\sim}H_2(Q,F,\QQ)
     \xrightarrow[\partial]{\sim}H_1(F,\QQ).
\]
Use the images of the summands for $E_i$. Variation about the $i$-th meridian is supported on its critical neighbourhoods, both in the balls and in the global section, since the complementary family is trivial on the disc. In particular $E_1$ is the kernel of $H_1(F,\QQ)\to H_1(Q_1,\QQ)$. Moving the small normal disc with its regular base point along the ordinary branch transports this pair by stratified isotopy and preserves that kernel. Changing the normal lift by a meridian also preserves the kernel since $(S_1-1)E\subseteq E_1$. This proves the three assertions. No independence in the global curve homology is needed.

Choose lifts $v_i\in M_i$ of $z(\mu_i)$ with $v_1=0$. On the subspace $(S_i^{-1}-1)E\subset E_i$ prescribe
$L'((S_i^{-1}-1)u)=\lambda(v_i,j(u))$.
This is well defined since
$j(\ker(S_i-1))\subseteq\ker(T_i-1)=M_i^\perp$.
The inclusion $(S_i^{-1}-1)E\subset E_i$ follows from $S_i^{-1}-1=-(S_i-1)S_i^{-1}$. Since $v_1=0$ and the $E_i$ are independent, the prescriptions extend to a linear functional on $E$ with $L'|_{E_1}=0$. Let $v(w)$ be the crossed homomorphism on the free group with generator values $v_i$. For words $w,w'$ one has
\[
 \lambda(v(ww'),j(u))
 =\lambda(v(w),j(u))+\lambda(v(w'),j(S_w^{-1}u)).
\]
The function $L'((S_w^{-1}-1)u)$ satisfies the same identity, by expanding $S_{ww'}^{-1}-1$. Equality on the generators thus proves equality on all words, irrespective of the relations in the local fundamental group.
Take a word representing $\gamma$ and $u\in E_1$. The functional vanishes on $(S_\gamma^{-1}-1)E_1$ since $S_\gamma E_1=E_1$. As $j(E_1)$ contains $M_1$, this gives $v(w)\in M_1^\perp=V^{T_1}$. The reduction of $v(w)$ is $z(\gamma)$ by construction on the generators, so its specialization to $\Phi_0$ is zero. For a different basing path transport the chosen meridian-fixed origin along that path and apply the same proof.
\end{proof}

\subsection{Classes of loops at a linear prime}
Let $D_0$ be a hyperplane. We call a simple loop based at $p$ in the ordinary open of a general line in $D_0$ a \emph{petal}. Choose a side of the loop as its interior. Displace the line slightly while keeping $p$ fixed. The path on the new line, issuing from and returning to $p$, with coefficient $e\in M_0$ and with its end difference capped at $p$, defines a parabolic class. We call this class a \emph{lasso} and denote it by $v(e)$. Close the displaced loop by a small arc about $p$ on the chosen interior side. Write $\gamma$ for this closed loop and $P_0$ for its transport, the ordered product of the meridians in its interior. It preserves $M_0$ and commutes with $T_0$.

\begin{lemma}\leavevmode\label{ang:lasso}%
\statementmark{3}{Lemma}{The period of a lasso}
One has $v(e)\in W_0$. Suppose $g>0$ satisfies $e/g\in\Lambda^\#$ and $(P_0^{-1}-1)e/g\in(T_0-1)\Lambda^\#$. Then $v(e)/g\in J^\vee$, and for any lift $u\in V$ of $z(\gamma)$ its character is $\pm\lambda(e,u)/g\bmod\ZZ$.
\end{lemma}
\begin{proof}
Order first the punctures inside the loop, then $p$, then the remaining punctures. Write $P_i$ for the product preceding the $i$-th puncture. The transported entries are
\[
       P_i(T_i-1)e\ \text{inside the loop},\qquad
       (1-P_0)e\ \text{at }p,\qquad 0\ \text{elsewhere}.
\]
This gives the saturated integral condition and the stated ordinary dual condition. To compute the pairing with a fixed rational class, take its global representative on $U$ with meridian value zero at $p$. Write $y_i$ for the transported entries of that representative. In the triangular formula of Section~\ref{sec:parabolic} the sum of the preceding entries of the loop tuple is $(P_i-1)e$ at an inside puncture. Its contribution is therefore
$\lambda(P_i e,y_i)-\lambda((P_i-1)e,y_i)=\lambda(e,y_i)$.
Summing gives the pairing of $e$ with the value on the cluster loop. The cap at $p$ contributes zero. The loop centralizes the meridian in the punctured normal bundle, so the cluster value belongs to $V^{T_0}$ and the pairing is zero. This proves $v(e)\in W_0$. For the torsion cocycle use the divided tuple as relative cochain. At the inside punctures its local primitive is $e/g\in\Lambda^\#$. At $p$ take $a^\#\in\Lambda^\#$ with $(T_0-1)a^\#=(P_0^{-1}-1)e/g$ and elsewhere take zero. The relative cup formula of Section~\ref{sec:parabolic} thus holds in $\QQ/\ZZ$ by evaluation of integral dual vectors. The cap pairs with the zero meridian value. The interior sum is $\pm\lambda(e,u)/g\bmod\ZZ$ as claimed. Changing the meridian-fixed origin by $\bar q\in(V/\Lambda)^{T_0}$ changes the representative of the answer up to sign by $\lambda(a^\#,(T_0^{-1}-1)q)\in\ZZ$, since $(T_0^{-1}-1)q\in\Lambda$.
\end{proof}

Substitution of the transported entries of $v(e)$ in the triangular formula and summation of the successive differences give
\begin{equation}\label{ang:norm}
 \|v(e)\|^2=\left|\lambda(e,P_0 e)+
 \lambda\big((T_0-1)^{-1}(P_0^{-1}-1)e,(P_0^{-1}-1)e\big)\right|.
\end{equation}
The inverse means any rational inverse lift. The formula does not require saturation of the meridian image.

\begin{proposition}\leavevmode\label{ang:linear}%
\statementmark{3}{Proposition}{Disconnected fibres over a hyperplane}
Suppose $D_0$ is linear and $m_0>1$.
\begin{enumerate}
\item At a node one has $m_0=2$. Put $g=\operatorname{div}_\lambda(e)$ for a primitive generator $e$ of $M_0$.
\item At an additive prime of type III or IV put $g=|\lambda(e,T_0e)|$ for a cyclic basis $e,T_0e$ of $M_0$. Then $m_0=2$ or $3$, respectively.
\end{enumerate}
In each case some petal gives a class $v=v(e)$ with
\[
         v\in W_0,\quad \|v\|^2=2g,\quad
         v/g\in J^\vee,\quad \ord\delta(v/g)=m_0 .
\]
In the additive cases the same petal gives $v(T_0e)$ of the same squared length, making angle $\pi/2$ or $2\pi/3$, respectively, with $v(e)$.
\end{proposition}
\begin{proof}
At a node let $P_0e=\epsilon e$, with $\epsilon\in\{1,-1\}$. By \eqref{ang:norm}, $\|v(e)\|^2=(1-\epsilon)^2g/m_0$. If $\epsilon=1$, the lasso is zero by definiteness, and its quotient by $g$ satisfies the hypotheses of Lemma~\ref{ang:lasso}. Thus $c_\gamma=0$, since its residue divided by $m_0$ equals $\pm\lambda(e,u)/g\bmod\ZZ$.
Choose the geometric generators about the deleted points on the original line so that products of consecutive generators are represented by simple loops. This is obtained by taking the boundaries of regular neighbourhoods of consecutive paths in an ordered system of disjoint paths from $p$. Between consecutive negative generators, including all intervening positive generators, the product is positive. Hence all negative generators have the same translation constant and their common action is an involution. A general punctured line surjects on $\pi_1(D_0^o)$ by Lefschetz. Transitivity therefore gives $m_0=2$ and a negative generator interchanging the two components. Now $(P_0^{-1}-1)e/g=-2e/g$ is in the ordinary dual meridian image. The lemma gives the assertion.

In the additive cases $\Lambda=M_0\perp M_0^\perp$ integrally by the component computation of Section~\ref{ch:periods}. The centralizer on $M_0$ consists of the units of the Gaussian or Eisenstein ring, with $T_0=i$ or $T_0=\exp(2\pi i/3)$ in the cyclic basis. Its kernel on $\Phi_0$ is $\langle T_0\rangle$. At III every petal acts linearly as the identity on the component group. Transitivity forces a nonzero translation among the generators. At IV, if every simple petal of trivial linear action had $c_\gamma=0$, the consecutive-product argument would again give a group of order at most two, which cannot act transitively on three components. Hence in both cases there is a simple petal with $P_0\in\langle T_0\rangle$ and $c_\gamma\ne0$.
The moving projection of $u$ belongs to $(T_0-1)^{-1}M_0$. The character $\lambda(e,u)/g\bmod\ZZ$ is injective on $(T_0-1)^{-1}M_0/M_0$, as its value on $(T_0-1)^{-1}e$ is $\pm1/m_0$. Lemma~\ref{ang:lasso} applies since $e/g\in\Lambda^\#$ and $(P_0^{-1}-1)e\in(T_0-1)M_0$. By \eqref{ang:norm},
\[
  \|v(e)\|^2/g=\frac{\operatorname{Im}P_0}{\operatorname{Im}T_0}
                       +\frac{|1-P_0|^2}{m_0}\in\{0,2\}.
\]
Indeed the values for $P_0=1,T_0,T_0^2,T_0^3$ at III are $0,2,2,0$, and those for $P_0=1,T_0,T_0^2$ at IV are $0,2,0$. The character excludes zero. The quadratic form in \eqref{ang:norm} on $M_0$ is invariant under $T_0$ since $P_0$ commutes with it. Thus the two vectors have the same length. At III one has $T_0^2e=-e$, giving orthogonality by invariance. At IV one has $e+T_0e+T_0^2e=0$, so the three equal lengths give angle $2\pi/3$.
\end{proof}

\subsection{Comparison with a tangency orbit}
For a tangency orbit of weight $y$, let $R$ be its lattice and use the form $(\ ,\ )_y$ obtained by dividing the positive form of $W$ by $y$. Thus $R\subset W_0\subset J\subset R^*$, where $R^*$ is taken with respect to $(\ ,\ )_y$. The character is zero on $R/y$ by the tangency calculation of Section~\ref{ch:periods}. We assume $\delta\ne0$ in the rest of this section whenever we classify possibilities for $R$.

\begin{lemma}\leavevmode\label{ang:weights}%
\statementmark{3}{Lemma}{The possible weights of a lasso}
Let $v,g$ be as in Proposition~\ref{ang:linear}, and write $g/y=A/B'$ in lowest terms. Put $u=v/A$. Then
\[
 u\in R^*,\qquad (u,u)_y=2/(AB'),\qquad
             m_0\mid\ord_{R^*/R}(B'u).
\]
Up to signs, Weyl group actions and permutations of isomorphic factors, the possibilities are as follows.
\begin{enumerate}
\item For $R=A_1^w$, $B'=1$, $A\in\{1,2,4\}$, and $u$ is half the sum of $4/A$ different simple roots.
\item For factors $A_2$, $m_0=3$, $B'=1$. Either $A=3$ and $u$ is a shortest nonzero weight on one factor, or $A=1$ and $u$ is a sum of three such weights on distinct factors.
\item For factors $A_l$, $l\ge4$, one has $A=B'=1$. The only possibilities are $A_7$ with the fourth weight on one factor, and $A_8$ with the third or sixth weight on one factor.
\item For factors $D_l$, $l\ge3$, including $D_3=A_3$, one has $m_0=2$, $B'=1$. For $A=2$, $u$ is a weight of square one on a single factor. For $A=1$, $u$ is a sum of two such weights on distinct factors, or a spin weight on one $D_8$. The weights of square one are the signed coordinate vectors and, for $D_4$, also the spin weights.
\item No exceptional factor is possible.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $v\in J$ and $v/g\in J^\vee$, both $v$ and $yv/g$ belong to $R^*$. B\'ezout gives $u\in R^*$, and the square follows from Proposition~\ref{ang:linear}. The character on $B'u/y=v/g$ has order $m_0$, proving the divisibility.

All factors are isomorphic by simplicity. In $A_{p-1}$ the least square in class $j$ modulo the root lattice is $j(p-j)/p$, attained by the Weyl translates of the corresponding fundamental weight, as is seen in the sum-zero realization. A nonminimal representative has square larger by a positive even integer. For $A_1$ a nonzero minimum is $1/2$, so there are $4/(AB')$ such terms and $B'$ is odd by the order condition. For $A_2$ the minimum is $2/3$, so there are $3/(AB')$ such terms and $3\nmid B'$. This gives the first two cases. For $p\ge5$ every nontrivial class has minimum at least $4/5$. A nonzero root-lattice component already has square at least two and would leave no room for a nonzero discriminant class. Thus $AB'\le2$, and only squares one and two need be tested. A single nonzero class cannot have square one. For square two the equation $j(p-j)=2p$, with $j\le p/2$, gives $(p,j)=(8,4),(9,3)$. For two nonzero classes the smaller index has to be one after taking complements, since $4(p-2)>2p$. The other index $j$ satisfies $j(p-j)=p+1$, so $p=j+1+2/(j-1)$ with $2\le j\le p/2$. This gives $(p,j)=(5,2)$. The resulting class has order five, which is divisible by neither possible component order, two or three.

In $D_l^*$ all coordinates are integral or all are in $1/2+\ZZ$. An integral vector of square two is a root. The half-integral vectors have square at least $l/4$, with increments in $2\ZZ$. The smallest positive square is at least $3/4$, so $AB'\le2$. Square one occurs for one signed coordinate or a spin weight in $D_4$, both of order two modulo the roots. Thus for $AB'=2$ the order condition forces $B'=1$. For square two the only nontrivial classes come from two weights of square one on separate factors, or a single spin weight in $D_8$. Indeed two spin minima sum to $l/2$ and a coordinate and a spin minimum sum to $1+l/4$, so equality to two in either case requires $l=4$. For the exceptional lattices the nonzero discriminant classes have minimum $4/3$ or $3/2$, or the discriminant group is zero, by the inverse Cartan matrices.
\end{proof}

We transport each arc in $\mathcal P$ before passing to the free quotient. For a short arc $a'$ at a disconnected prime, choose its tangency disc first in the meridian presentation. Thus $T_1=T_2=T$, and the first two transported entries of $a'$ are $e,-e$. Set $t_0=(T-1)^{-1}e$, choosing any preimage in $V$ in the nodal case. For a saturated cocycle with first two entries $h_1,h_2$ before transport, the triangular pairing of Section~\ref{sec:parabolic} with $a'$ is, up to the common sign,
\[
 \lambda(t_0,h_1)-\lambda(t_0,Th_2)-\lambda(e,Th_2)
 =\lambda(t_0,h_1-h_2),
\]
since $Tt_0=t_0+e$. Changing either entry by $(T-1)z$, $z\in\Lambda$, changes this value by $\pm\lambda(T^{-1}e,z)\in g\ZZ$, where $g$ is the divisibility of the nodal vector or the moving alternating divisor in the additive case. Indeed in the latter case the moving plane splits integrally by Lemma~\ref{per:models}.

\begin{lemma}\leavevmode\label{ang:cross}%
\statementmark{3}{Lemma}{Two nonlinear discriminant components}
For two distinct disconnected nonlinear primes let $g_i$ be the period divisibility at a node and the moving alternating divisor at an additive prime. Let $m_i$ be the orders of the component groups. Then
\[
                 m_1m_2\frac{\operatorname{lcm}(g_1,g_2)}
                                    {\gcd(g_1,g_2)}\le4 .
\]
Equality makes all nonorthogonal pairs of short tangent vectors collinear.
\end{lemma}
\begin{proof}
The short weights are $g_i/m_i$ by Lemma~\ref{per:models}. The pairing of the two saturated arcs is divisible by both $g_i$. Indeed their ends are disjoint, so the two entries of the second arc at the ends of the first vanish modulo the meridian images. Apply the preceding formula in both orders. Both orbits span $W$, so some pairing is nonzero. Apply Cauchy--Schwarz with squared lengths $2g_i/m_i$.
\end{proof}

\subsection{The ends of the short arcs}
Let $D_0$ be a disconnected nonlinear prime and put $d_0=\deg D_0$, $m=m_0$, $y=g/m$, with $g$ as in Lemma~\ref{ang:cross}. Number its intersection points with the general line from $1$ to $d_0$. At each point identify the component group with $\ZZ/m$ by taking as generator the class of a primitive vanishing period in the nodal case and the class of a cyclic basis vector of the moving plane in the additive case. For a transported short arc $a'$ let $u(a')\in(\ZZ/m)^{d_0}$ be the ordered residues of its boundary periods in these groups. There are two nonzero entries $\pm1$. Their positions form its support. We include the negatives of all arcs.

\begin{lemma}\leavevmode\label{ang:gram}%
\statementmark{3}{Lemma}{The Gram matrix and the endpoints}
The boundary vectors of the transported short arcs have the following properties.
\begin{enumerate}
\item For any two such arcs $(a',b')_y\equiv u(a')\cdot u(b')\pmod m$.
\item Every unordered pair occurs as support.
\item If two arcs give the same oriented vector in $W$, their boundary vectors agree or their difference has nonzero entries of the same order at all $d_0$ positions.
\end{enumerate}
\end{lemma}
\begin{proof}
In the preceding formula normalize the sign so that the square of $a'$ is $2y$. Testing on $a'$ itself gives $h_1=e$, $h_2=-T^{-1}e$, and both contributions equal $y$ in this sign convention since $\lambda(t_0,T^{-1}e)=\lambda(Tt_0,e)=\lambda(t_0,e)$. The two residues of $a'$ in these generators are $1,-1$. Since changes by meridian images contribute multiples of $g=my$, the normalized pairing with $b'$ is precisely the indicated dot product modulo $m$. For a meridian $\mu$ replaced by $\mu'=w'\mu(w')^{-1}$ an integral cocycle satisfies $h(\mu')=T_{w'}h(\mu)+(1-T_{\mu'})h(w')$. Thus its residue is transported by the component action on differences, which is a common sign at that endpoint by the nodal sign or the cyclic additive group of order two or three. Thus the formula is independent of these choices.

The ordered-pair incidence is irreducible, since two distinct general points of $D_0$ determine the line. Hence the intersection-point monodromy is doubly transitive. Ordinary contact gives a transposition, so the group is $\mathfrak S_{d_0}$, proving the second assertion. For the last assertion the difference of the two integral tuples is the rational coboundary of some $v\in V$. Thus $v\bmod\Lambda\in G_o$ by Lefschetz for the punctured line. The orders of its component specializations at points of $D_0^o$ agree, by transport. The specialization of this difference is precisely the difference of the two boundary vectors, since changing an interior path adds ordinary meridian differences.
\end{proof}

Write $R$ for the lattice generated by these short arcs. It is simply laced by the normalized integrality and the squares. For $d_0\ge3$ it is irreducible. In fact two supports meeting at exactly one endpoint give nonorthogonal vectors, and the graph of pairs joined by such intersections is connected. Two arcs with the same support can be joined through any support meeting it at just one endpoint. For each prime $p\mid m$ the Gram matrix of the generators has rank at most $d_0$ modulo $p$. For even $m$ the rank of the reduced bilinear form is
\[
        \rk_{\FF_2}\big((\, ,\,)_y\bmod 2\big)
          = \begin{cases}d_0-1& d_0\text{ odd},\\ d_0-2&d_0\text{ even}.\end{cases}
\] The boundary vectors span the even-sum space, whose radical consists of the constant vectors in it. The normalized Gram matrix modulo two therefore has the displayed rank by Lemma~\ref{ang:gram}. It computes the rank on $R/2R$ since the arcs generate $R$ integrally. More precisely the map from the free module on the arcs onto $R$ remains surjective modulo two, and pullback of a bilinear form along a surjection preserves its rank. The rows of this binary Gram matrix distinguish the pairs when $d_0\ne4$, and distinguish the three partitions into complementary pairs when $d_0=4$. To see this, a row is the function of intersection parity against all pairs, and equality of rows means the difference is constant. In particular when $d_0=4$ the partition attached to a root line is well defined and equivariant.

\par\smallskip\noindent\phantomsection\label{par:grassmannian-form}\emph{The two-form on a cover of the Grassmannian.}
We give the construction used below without assuming a section of $X$. Write $B=\PP(V')$ and $\mathbb G=\Gr(2,V')$. For $v\in W$ take an integer $a>0$ with $av\in J^\vee$. Take a smooth projective model of the cover of $\mathbb G$ recording the transported label $v$, with a morphism to $\mathbb G$. Over this model the universal line is a projective line bundle. On its open incidence of good lines and marks in $U$, Lemma~\ref{jac:dual} gives the rational evaluation to $A^\vee$. Compose it with a reverse isogeny $\psi\colon A^\vee\to A$ such that $\psi\lambda=[d_n]$, which exists since $d_n$ kills $\ker\lambda$. This gives a rational map to the compactification of Lemma~\ref{jac:neutral}.

Choose a projective resolution of $Y$ that is an isomorphism over $\mathcal G$. The form extends to this resolution by the proof of Lemma~\ref{jac:neutral}. Since the generic image of the evaluation lies in $A$, the rational map lifts to the resolution. Properness of the target gives a morphism at every codimension-one point of the smooth projective line bundle. Its pullback of the extended form, divided by $ad_n$, therefore extends by Hartogs to a holomorphic two-form on the whole bundle. The addition identity in Lemma~\ref{jac:neutral} gives $[j]^*\sigma_{\mathcal G}=j\sigma_{\mathcal G}$ for positive integers $j$. Taking common multiples of the denominators and using Lemma~\ref{jac:dual} proves independence of $a$ and additivity in $v$ on common covers. For the bundle projection $\pi$, the quotient of the sheaf of two-forms by pullbacks of base two-forms is $\pi^*\Omega^1_{\mathrm{base}}\otimes\Omega^1_\pi$. Its restriction to each fibre is a sum of copies of $\cO_{\PP^1}(-2)$, so the quotient has no sections. Since $\pi_*\cO=\cO$, the form descends uniquely to the parameter space. Denote it by $\beta_v$.

At a general line $\PP(L')$, identify the tangent space of the cover with $\Hom(L',V'/L')$. The form $\beta_v$ vanishes on pairs of variations fixing any one mark on the line, since their evaluations lie in a Lagrangian fibre. In the decomposition
\[
 \bigwedge^2\!\big(L'\otimes(V'/L')^*\big)
 =\big(\det L'\otimes\Sym^2(V'/L')^*\big)
 \oplus\big(\Sym^2 L'\otimes\bigwedge^2(V'/L')^*\big)
\]
this kills the second summand by testing all lines in $(L')^*$. The first summand represents a symmetric form on $V'/L'$ up to a scalar. Its rank equals the evaluation rank on a general star. Indeed contracting with a variation fixing the mark pairs its vertical evaluation derivative with the displacement of the mark by symplectic duality. Motion of the mark along the line pairs to zero by descent, and arbitrary transverse displacements give all vectors in $V'/L'$ up to the choice of a representative of the mark. Thus the kernel in the star is precisely the kernel of that symmetric form. In particular $\beta_v\ne0$ for $v\ne0$ by Proposition~\ref{jac:moments}.

\begin{proposition}\leavevmode\label{ang:end}%
\statementmark{3}{Proposition}{Component orders and tangent lattices}
Suppose $w\ge2$ and $\delta\ne0$. For a disconnected nonlinear prime the following are the possibilities for the short root system.
\begin{enumerate}
\item For $d_0=2$, one has $m=2$, $R=A_1^w$, or $m=4$, $R=A_1^2$, or $m=3$, $R=A_2$ or $A_2\oplus A_2$.
\item For $d_0=3,4$ and $m=2$, one has $R=A_3=D_3$ or $D_4$. For $d_0=3$ the supports are the three pairs. For $d_0=4$ they are distinguished up to complement by the Gram rows.
\item For $d_0\ge5$ and $m=2$, one has $R=A_{d_0-1}$ or $D_{d_0}$. The unsigned positions in the usual coordinates of the root system are the $d_0$ intersection points.
\item For $d_0\ge3$ and $m>2$, the only remaining possibility is a nodal prime with $d_0=m=3$, $R=A_2$.
\end{enumerate}
A disconnected nonlinear prime of type IV is impossible.
\end{proposition}

\begin{proof}
We first treat nodes. The half-twist of a nodal tangency acts by $-1$ on its short arc and trivially on the orthogonal complement. By conjugating, the line monodromy contains the reflection in every transported short arc. Every root is represented by a short arc. Indeed write it as a sum of as few represented roots as possible, allowing both signs. If there are at least two terms then some pair has negative inner product, since the square of the sum is two. Opposite terms cancel, and for a pair with inner product $-1$ the sum is the reflection of one in the other. That reflection is represented by transport, contradicting minimality in both cases.

Let $d_0=2$. The normalized pairings are congruent to $0,\pm2\bmod m$. Unless $m=3$ this excludes inner products $\pm1$ between roots. For $m>2$ two roots with the same boundary vector up to sign cannot be orthogonal, since their inner product is $\pm2\bmod m$. There are only two boundary vectors up to sign, represented by $(1,1)$ and $(1,-1)$. Thus in the orthogonal case with $m>2$ there are at most two axes. Multiplication by $y$ realizes $J^\vee/(R/y)$ as a subgroup of $R^*/R$, of exponent at most two in this orthogonal case. Since $\delta$ vanishes on $R/y$, Lemma~\ref{ang:order} gives $m\mid4$. For $m=3$ the two possible boundary lines are mutually orthogonal and nonisotropic. In each family distinct root lines are nonorthogonal. Thus each factor has rank at most two, since every simply laced irreducible system of larger rank contains orthogonal roots. There are at most two factors and all have the same rank. Rank one is impossible by Lemma~\ref{ang:order}.

Suppose $d_0\ge3$. Except possibly at $(d_0,m)=(4,2),(3,3)$, the root line determines its support. Indeed, by Lemma~\ref{ang:gram}, two distinct supports giving the same oriented root must cover all points. In degree four they are disjoint, so $2\equiv0\pmod m$, and in degree three they meet once, so $2\equiv\pm1\pmod m$. In the cases with unique support the endpoint action therefore factors through the action on the roots, by faithfulness on all pairs. The Weyl group maps onto $\mathfrak S_{d_0}$, taking every root reflection to the transposition of its support, since the conjugates of a tangency realize all pairs.

Suppose $d_0\ge4$ and the support is unique. Nonadjacent simple reflections have commuting images, hence disjoint or equal transpositions. If two adjacent images agree, the image of any neighbour of one commutes with the other, since the diagram is a tree. Commutation and the braid relation force this third image to agree with both. By connectedness all images would agree, contradicting surjectivity. Thus adjacent images share exactly one endpoint by the braid relation. Two equal images must have identical sets of neighbours, since adjacency is now detected by failure to commute. In a tree this requires two leaves with a common neighbour. At a trivalent vertex two of the three neighbours must have the same image, since three disjoint pairs cannot all meet a given pair. This rules out the exceptional diagrams. In a chain repeated edges would require the two leaves of $A_3$ to agree, giving just three letters. With distinct edges, each successive edge meets the preceding one and misses all earlier ones. Thus the chain is a path on $d_0$ letters by transitivity, giving $A_{d_0-1}$. For $D_l$ the two short leaves coincide and the remaining edges give a path on $l=d_0$ letters, up to a choice of the repeated pair at $D_4$. In the latter case all three leaves equal would give only three letters. Thus the quotient is the usual coordinate permutation, after choice of frame. The full monodromy preserves this quotient and acts on those same positions, since conjugation on all transpositions determines the permutation. For $D_4$ the kernel of the coordinate quotient is the group of even sign changes. Its four distinct simultaneous eigenspaces determine the coordinate lines, so the full monodromy preserves the resulting frame.

When $m=2$ and $d_0=3,4$, the rank bound modulo two leaves $A_2,A_3,D_4$ by the Cartan matrices. Indeed the rank modulo two is $l$ or $l-1$ for $A_l$ according as $l$ is even or odd, and $l-2$ or $l-1$ for $D_l$ in the same order. For $E_6,E_7,E_8$ the ranks are $6,6,8$. These follow by subtracting the binary dimension of the discriminant group modulo two from the rank. The case $A_2$ is excluded since the order of $\delta$ divides the exponent three of $R^*/R$, whereas Lemma~\ref{ang:order} would force it to be even.

Suppose $d_0=3$ and an odd prime $p$ divides $m$. Then the rank modulo $p$ is at most three. The odd primary discriminant groups of the irreducible simply laced lattices are cyclic or zero, so the rank over $\QQ$ is at most four. In rank four the reduction must be singular, leaving only $A_4$ at $p=5$. In smaller ranks the possibilities are $A_2,A_3$. The order condition leaves only $A_2$ with $m=3$, or $A_4$ with $5\mid m$. The latter would give a surjection $\mathfrak S_5\to\mathfrak S_3$. Its restriction to the simple subgroup $\mathfrak A_5$ must be trivial by order, so this is impossible. For $d_0=3$ and $m$ a power of two greater than two, the rank bound modulo two leaves $A_2,A_3,D_4$. Lemma~\ref{ang:order} excludes $A_2$. In the other two diagrams the leaves have equal image since commuting transpositions in $\mathfrak S_3$ agree. For $A_3=D_3$ this gives the usual coordinate quotient on three letters. For $D_4$ the twelve root lines distribute equally over the three supports. Each support would have four mutually orthogonal lines by parity, impossible since only two signed boundary lines occur on it and $2\ne0\bmod m$.

In every remaining coordinate quotient with $m>2$, a root has coefficients $\pm1$ on its two endpoints, in the sum-zero realization for $A_{d_0-1}$ and the orthonormal realization for $D_{d_0}$. For two roots meeting just at $i$, the product of their coefficients at $i$ agrees with the product of their boundary signs there, since the signs are distinct modulo $m$. In fact the ratio of the boundary sign to the coordinate sign at $i$ is the same for two such roots, as it is a sign whose product with the other ratio is one. Two roots on the same support can each be compared with one on a different support through $i$. Hence after one fixed sign choice per position, the boundary signs agree with the coordinate signs. The action on the signed positions is consequently the transport of the oriented vanishing periods at the intersection points. For the sum-zero realization this includes any simultaneous sign. Indeed the coefficient function at a position is represented there by the orthogonal projection of its coordinate vector.

Such an oriented position cover is birational to the incidence of a line with a point of the orientation double cover of $D_0^o$. The orientation is pulled back from $D_0^o$ since transverse meridians fix the vanishing period. Its compact model is a projective bundle over a resolution of the corresponding cover of $D_0$. Thus the holomorphic two-form $\beta_v$ of this position label is pulled back from the resolution of the cover of $D_0$. Its contraction with every direction fixing the point is zero. By the universal-line calculation above it lies in $\det L'\otimes\Sym^2(V'/L')^*$. In a basis of $L'$ starting with the fixed point, the directions fixing it are all maps with first column zero. Pairing each of these with maps with second column zero recovers every entry of the symmetric form. It must therefore vanish. This contradicts the nonzero first moment for the label. This finishes the nodal cases.

In type IV every support carries the three lines of an $A_2$ plane, since the tangency acts as the rotation $-T_0$. For $d_0\ge3$ any short arc on a support meeting the first in one position is nonorthogonal to all three. Orient their roots to sum to zero. Unless the new arc lies on one of the three lines its three products would be $\pm1$ with sum zero, impossible. Connectivity then puts all arcs in that plane. For $d_0=2$, the two boundary lines modulo three again give at most two orthogonal planes by the same three-root calculation. In either case the order-six tangent rotation acts by inversion on the discriminant of its own plane and trivially on the others, as its negative on that plane belongs to the Weyl group. In particular $yJ^\vee/R\subset R^*/R$ is stable under these separate inversions. Subtracting an inversion from the identity and dividing by two in the groups of order three gives the corresponding coordinate projection. Hence the subgroup splits as the sum of its coordinate subgroups. An invariant character on it vanishes since it equals its negative on each coordinate and has order dividing three. Applying this to $u\mapsto\delta(u/y)$ contradicts $\delta\ne0$.

In type III, each support carries two orthogonal short arcs exchanged up to sign by the quarter turn. For $d_0=2$, parity forces all distinct root lines represented by arcs to be orthogonal, so the lattice they generate is $A_1^w$. For $d_0=3,4$ the same rank bound gives the second assertion, since the Cartan rank and the exclusion of $A_2$ used only the endpoint congruence and the character order. Let $d_0\ge5$. Each root line represented by an arc has unique support by Lemma~\ref{ang:gram}. Distinct lines over the same or disjoint supports are orthogonal. Lines over supports meeting in one endpoint have inner products $\pm1$. Take four distinct endpoints $i,j,k,l$. For each distinct root line over $ij$ the orthogonal projection of a short arc over $ik$ to that line has square $1/2$, since the inner product has absolute value one and the root has square two. There are at least two such mutually orthogonal lines over $ij$ and at least two over $kl$. The two spans are orthogonal. The arc has square two, so equality holds throughout. Both spans are planes and the arc belongs to their sum.

Take a maximal matching of endpoints. The corresponding planes are orthogonal and contain in their sum all arcs on the matched endpoints. In each plane take the two orthogonal unit vectors given by the half-sum and half-difference of its short generators. Every arc sharing one endpoint with the matched edge projects to one of those unit vectors up to sign. These two directions are consistently assigned to its two endpoints. Indeed, for a matched edge $ij$, compare arcs $ik,il$ with $k,l$ in different other matching groups, counting a possible unmatched endpoint as a group. For a matched $k$ the remaining projection lies in its own matching plane by the four-endpoint calculation. For an unmatched $k$ it is orthogonal to all the other matching planes by disjointness. The two projections off the $ij$-plane are therefore orthogonal, so the projections in it must agree up to sign. For $ik,jl$ the two projections in it must instead be orthogonal. There are at least two other groups, so the comparisons also give consistency for ends within one group. For an unmatched endpoint the remaining projections have length one, and for two arcs from different matched groups to it they have inner product $\pm1$. Hence they give a single further line. This produces exactly the $D_{d_0}$ roots, since each pair carries both orthogonal lines. Its signed frame is preserved and the coordinate supports are the actual endpoint pairs. This proves the last outstanding assertion.
\end{proof}

\subsection{Position covers}

A position is an unsigned coordinate for $D_l$, or the unsigned projection of a coordinate to the sum-zero space for $A_{l-1}$. Its two signed labels are the opposite vectors in that pair. We use the two-form $\beta_v$ on the corresponding cover of $\mathbb G$ constructed above. It changes sign under exchange of the signed labels by additivity.

\begin{lemma}\leavevmode\label{ang:positions}%
\statementmark{3}{Lemma}{Rank one from the endpoint cover}
Suppose the cover of the unsigned positions is the cover of the intersection points with $D_0$. Then the individual position evaluations have rank one.
\end{lemma}
\begin{proof}
The unsigned cover is birational to the incidence of $(p,L')$ with $p\in D_0\cap L'$. Over it take the two orientations and an equivariant smooth projective resolution, resolving also the projection to $D_0$. Write $Y_p$ for a general smooth fibre of this projection, mapping generically two to one to the space $\PP^{n-1}$ of directions through $p$. We allow the two orientations to form a disconnected cover, in which case the involution exchanges the two components. The universal two-form $\beta$ is anti-invariant and restricts to zero on $Y_p$ by the determinant factor of the universal-line formula. The vanishing on variations fixing a mark is polynomial in the mark, so it holds also at $p\notin U$. For a fixed tangent vector in $T_pD_0$ choose local holomorphic lifts along $Y_p$ and contract $\beta$ with them. Two lifts differ by a vertical field, so the restrictions of their contractions to $Y_p$ agree. This gives a holomorphic one-form on $Y_p$ for each such vector. Their pairwise wedges are invariant, hence descend to holomorphic two-forms on $\PP^{n-1}$ and vanish. Indeed descent holds on function fields, and regularity can be checked over the generic points of the divisors, where a pole would remain a pole after a finite ramified pullback.

At a general point of this incidence, $L'$ is transverse to $D_0$. Thus $T_pD_0$ maps isomorphically to the tangent of the ambient space modulo the line direction. The vertical tangent is the full tangent of the star through $p$. The mixed contraction just computed is therefore the symmetric tensor of $\beta$, up to a nonzero factor. Its rank is at most one. The tensor is not identically zero by the first moment, proving the assertion.
\end{proof}

\begin{lemma}\leavevmode\label{ang:signedA}%
\statementmark{3}{Lemma}{The sign on the letters}
Suppose $n\ge3$, $W$ is a single augmentation space on $l\ge3$ letters, and the monodromy acts by permutations up to a simultaneous sign, inducing a primitive permutation group on the letters. If all one-letter evaluations have rank one, the simultaneous sign is trivial.
\end{lemma}
\begin{proof}
For an oriented letter $v$ the symmetric form of $\beta_v$ has rank one. Its kernel in $V'/L'$ determines a hyperplane $H_v\subset B$ containing $\PP(L')$, unchanged under $v\mapsto-v$. These hyperplanes are distinct at a general line. Otherwise equality gives a nontrivial invariant partition, so primitivity makes them all equal. On the star the evaluation differentials would then have the same kernel, giving joint rank one. The sum of their pulled-back polarizations is a positive multiple of the hyperplane class by Proposition~\ref{jac:moments} and the scalar orbit sum. Its $(n-1)$-st power is nonzero, impossible for joint rank one since $n\ge3$.

Suppose the simultaneous sign is nontrivial. Its kernel is transitive on the letters. Indeed its orbits form an invariant partition, and singleton orbits would make the permutation group of order at most two. Hence the oriented cover is connected. We give the incidence argument for this cover.

On a Grassmannian chart write the two columns of the graph of a line as $x,y$. Locally the form is a nonvanishing multiple of $(a\,dx)\wedge(a\,dy)$ for a nonzero row $a$. It is closed, so its kernel is involutive by Cartan's formula. For $u,v'\in\ker a$ evaluate $d(a\,dx)$ and $d(a\,dy)$ on $(u,0),(0,v')$. This gives $(d_{(0,v')}a)u=0$, $(d_{(u,0)}a)v'=0$.
Thus $[a]$ is constant to first order on the kernel. So is the hyperplane, whose equation has coefficients $(-ax,-ay,a)$. The hyperplane map has rank at most two, and exactly two since the oriented cover is generically finite over $\mathbb G$ and the lines in any hyperplane have codimension two.

Resolve this map and let $S'$ be the surface in its Stein factorization. For general $s\in S'$ the fibre is irreducible and maps generically finitely onto the Grassmannian of lines in $H_s$, by dimension. Over an open it gives a connected finite étale cover. Its restriction to the lines through a general $b\in H_s$ stays connected by the incidence argument of Lemma~\ref{jac:star} in $H_s$. On this restricted cover evaluation of a common integral multiple of the letters has zero differential, since the tangent directions fixing $b$ and staying in $H_s$ lie in the kernel of $\beta_v$. It is therefore constant. Distinct labels on a general line give distinct sections by Lemma~\ref{jac:dual}, hence distinct evaluations at a general mark. These open conditions apply here since the incidence over the oriented cover dominates the original marked-line space. Thus the degree of the fibre map is one.

Consequently the oriented cover is birational to the incidence of $s\in S'$ with a line in $H_s$. On the open of general lines the two choices over each hyperplane are precisely its two orientations, by distinctness of the hyperplanes. The incidence of $s_1,s_2\in S'$ with $H_{s_1}\ne H_{s_2}$ and a line in $H_{s_1}\cap H_{s_2}$ is irreducible, being a Grassmann bundle over an open of $S'\times S'$. On a general line it parametrizes all ordered pairs of oriented letters with different underlying positions. Monodromy would be transitive on these pairs, whereas it preserves their relative sign.
\end{proof}

\begin{corollary}\leavevmode\label{ang:large}%
\statementmark{3}{Corollary}{Degrees at least five}
For $n\ge3$, in Proposition~\ref{ang:end} with $d_0\ge5$ one has $R=D_{d_0}$, and the signed coordinates have rank-one evaluations.
\end{corollary}
\begin{proof}
Lemma~\ref{ang:positions} applies. In type $A$, Lemma~\ref{ang:signedA} removes the simultaneous sign. The cover of a letter is then the incidence with $D_0$, contradicting the projective-bundle contraction in the proof of Proposition~\ref{ang:end}.
\end{proof}

\subsection{An endpoint on a smooth quadric}

We need one consequence of the angular calculation for a nonlinear prime. Let $n=3$ and $D_0$ be a smooth quadric of nodal type. Suppose its tangencies act by single sign changes of orthogonal axes $a_i$ of squared length $2y$. Put $R=\bigoplus_i\ZZ a_i$.

\begin{lemma}\leavevmode\label{ang:quad}%
\statementmark{3}{Lemma}{The disconnected quadric}
If $m>1$, then $m=2$ or $4$, and there exist two distinct axes whose signs can be chosen so that
\[
       (a_i-a_j)/(2y)\in J^\vee,\qquad
       \delta((a_i-a_j)/(2y))=1/2 .
\]
In particular $w\ge3$ and a 2-homogeneous action on the axes exclude disconnection.
\end{lemma}
\begin{proof}
The alternatives for $m$ follow from Proposition~\ref{ang:end}. Take a general ruling line $L'$ and two nearby ordinary points $p,q$ on it. In a chart of $\mathbb G$ about $L'$, fix a projection of nearby lines to $L'$. The three coefficients of the restricted quadratic equation are transverse coordinates to the ruling family. Indeed the normal sequence gives a surjection
$H^0(N_{L'/B})\to H^0(\cO_{L'}(2))$ since $N_{L'/D_0}=\cO_{L'}$.
Displace to a general line having $p,q$ as the projected roots. Use a small joining arc with their two ends, representing a signed axis $a_i$.

Move $p$ along a simple petal of the punctured ruling while keeping $q$ fixed. The petal avoids $q$ and the finitely many bad points of the ruling. This motion lifts to a loop of displacements, using a small nonzero scalar times a binary quadratic with the prescribed roots. To see the path comparison, choose the joining arc disjoint from the petal except at its initial point. On a narrow neighbourhood of their union the nearby discriminant intersections are only the two prescribed ones, by compactness after removing small discs about the bad points. One can perturb the loop in the open of good lines, leaving these paths unchanged up to isotopy, since the excluded complex algebraic subsets have real codimension at least two. Choose the side of the petal away from the joining arc. Dragging the endpoint along the petal adds the petal to the joining arc, up to homotopy in the indicated neighbourhood. Changing the approach to either endpoint by a meridian fixes the carried nodal vector. The corresponding arc period is additive under this concatenation, as follows by subdividing the interval with its flat coefficient and cancelling the two intermediate caps, with rational inverse images of the vanishing vectors if necessary. The coefficient at $q$ is unchanged, since this root moves in an ordinary disc and the transverse meridian fixes the vanishing period. Subtraction of the two arcs therefore leaves the lasso $v$ based at $p$ with coefficient $e$, a primitive period. The transport along the lasso on the displaced line equals transport along the petal in the normal tube up to powers of the transverse meridian.

Lemma~\ref{ang:lasso} and \eqref{ang:norm} apply to this loop, since they use only the ordinary tube and the indicated cluster on the displaced line. For positive period sign the lasso is zero, giving $c_\gamma=0$ by division by $g=my$. For negative sign it has square $4y$, hence is the difference of two different unsigned axes with suitable signs. For division by $2y$ the end coefficient is $e/y\in(T_0-1)\Lambda^\#$ and $e/(2y)\in\Lambda^\#$ since $g=my$ with $m$ even. Thus Lemma~\ref{ang:lasso} gives $v/(2y)\in J^\vee$. The character is $c_\gamma/2$ modulo one.

The punctured lines of the two rulings through the same general point generate $\pi_1(D_0^o)$. Indeed after deleting finitely many fibres of one projection we have a differentiable fibration with connected fibre. The transverse punctured ruling, after further punctures if needed, supplies lifts of generators of its base. Restoring the omitted fibres induces a surjection on fundamental groups. If every translation were even the component action would preserve parity. Thus some petal gives the stated character. Finally, under 2-homogeneity every pair is a translate of this pair. The dual membership and the character $1/2$ persist under either sign change since $R/y\subset J^\vee$ and $\delta(R/y)=0$. For three axes this contradicts the sum of the differences around a triangle.
\end{proof}

\section{The factors of the root lattice}\label{ch:blocks}

We exclude the exceptional factors, the repeated factors of rank at least two and the higher rank evaluations in type $A$. As in Proposition~\ref{jac:criterion}, it suffices to work with $\delta\ne0$. We use the cusp of Lemma~\ref{per:cusp}.

\subsection{The evaluation on the star}

Let $b\in U$ be very general and let $P_b=\PP(T_b B)$. For a rational label $v\in W$ we use the evaluation of Lemma~\ref{jac:dual} after multiplication by a positive integer, dividing the resulting pullback on degree one by this integer. We use the same convention for the differential and for the pullback of the symplectic form. The rank of the differential is called the rank of $v$.

By the construction of $\beta_v$ in Section~\ref{ch:angular}, the evaluation differential takes values in the annihilator of the marked direction in $\Lie\mathcal G_b=T_b^*B$. Inversion negates the form of Lemma~\ref{jac:neutral}, and a torsion section pulls it back to zero by additivity.

On the star the differential is symmetric, in the following sense. Lift a direction locally to $v_0\in T_b B$, and lift evaluation locally to a cotangent vector $u$. Then $v_0\cdot du=0$. Taking the exterior derivative gives $dv_0\wedge du=0$, so $du$ gives a symmetric form on the tangent of the star in these coordinates. The common factor from rescaling $v_0$ does not affect ranks. If the evaluation has rank $n-1$, the direction is the conormal to its image.

\begin{lemma}\leavevmode\label{bl:gauss}%
\statementmark{3}{Lemma}{The Gauss map inequality}
Suppose an orbit of labels has rank $n-1$, and let $D'\subset V$ be a full lattice of integral pullbacks in Proposition~\ref{jac:moments}. With $\epsilon_i$ the elementary divisors there, one has
\[
       L_{n-2}\le 2\Bigl(\prod_i\epsilon_i\Bigr)L_{n-1}^{\,2}.
\]
The inequality holds also for a union of orbits of rank $n-1$ with a common lattice $D'$, summing the coefficients.
\end{lemma}
\begin{proof}
Let $S$ be a resolution of the orbit cover of $v$ and let $A'$ be the abelian variety with $H^1(A',\ZZ)=D'$ and the rational Hodge structure of $A_b^\vee$. It is polarizable since $D'$ and $\Lambda=H^1(A_b^\vee,\ZZ)$ are commensurable. Integrating the holomorphic forms in $X_v(H^{1,0}(A'))$ from a base point of $S$ gives a morphism $\nu\colon S\to A'$ with $\nu^*|_{D'}=X_v$, since the period homomorphisms belong to $\Hom(D',\ZZ)$.

Choose $m>0$ with $m\Lambda\subset D'$ and $mv\in J^\vee$. The isogeny $\psi\colon A'\to A_b^\vee$ with $\psi^*a=ma$ satisfies $(\psi\nu)^*a=m X_v(a)=\nu_{mv}^*a$ for $a\in\Lambda$. Thus $\psi\nu-\nu_{mv}$ is constant, since its pullback on holomorphic one-forms vanishes. In particular $d\psi$ identifies the conormal directions for $\nu$ and $\nu_{mv}$. In an elementary-divisor basis $a_i,b_i$ of $D'$ with $\lambda(a_i,b_j)=\epsilon_i\delta_{ij}$, set
\[
 \eta=\sum_i\epsilon_i^{-1}a_i\wedge b_i,\qquad
 d'=\prod_i\epsilon_i .
\]
Then $\nu^*\eta=\eta_v$ and $\int_{A'}\eta^n=n!/d'$. Put $Z=\nu_*[S]$. Since $\NS(A')_{\QQ}=\QQ\eta$ by the symplectic Hodge group and $\int_Z\eta^{n-1}=n!L_{n-1}$ by the definition of the moments, $[Z]=d'L_{n-1}\eta$.

Write $D_{\rm red}$ for the reduced image. Its local equations differentiated in invariant directions give sections of $\cO_{D_{\rm red}}(D_{\rm red})$. On the resolution let $s_i$ be their pullbacks and $h_i$ the corresponding coordinates of the direction, generating the pullback $H_0$ of the hyperplane class of the star. By the conormal calculation $s_i h_j=s_j h_i$ generically and hence everywhere. The quotients $s_i/h_i$ on $h_i\ne0$ glue to a nonzero section of the pullback of $\cO(D_{\rm red})$ tensored by $\cO(-H_0)$. With $m'=\deg(S\to D_{\rm red})$, we have $Z=m'D_{\rm red}$ and
\[
 \nu^* Z-H_0\sim m'(\nu^*D_{\rm red}-H_0)+(m'-1)H_0,\qquad
 |\nu^*Z-H_0|\ne\varnothing .
\] Intersect with $\nu^*\eta^{n-2}$, which is a product of nef classes. The moment normalization and the projection formula give
\[
 \int H_0\nu^*\eta^{n-2}=\frac{n!}{2}L_{n-2},\qquad
 \int \nu^*\eta^{n-2}\nu^*[Z]
 =(d'L_{n-1})^2\int\eta^n=n!d'L_{n-1}^2.
\]
Here the last integral is on the target. Summing the inequalities over the orbits and using $\sum L_{n-1}^2\le(\sum L_{n-1})^2$ proves the last assertion.
\end{proof}

For $n=3$ we frequently use strictness in $L_2\le3L_1^2/(2|\cO_v|)$. Equality implies numerical proportionality of the pulled-back polarization and $H_0$ by the Hodge index theorem. It is impossible if some inertia over a branch divisor of the star has $v$ in its moving space. Indeed pass to the Galois normalization, on which all integral evaluations are defined. Along the fixed divisor the evaluations of $u$ and of its inertia translate agree. A multiple of $v$ is a difference of this form, so its evaluation is constant there, whereas $H_0$ is positive on a curve lying above that divisor. If two orbits are interchanged by negation, they have equal size and equal moments of every order. Doubling both sides gives the corresponding strict inequality for their union.

We recall the rank-one incidence of Sections~\ref{sec:mixedrank1}, \ref{sec:all-star} and~\ref{sec:all-groups}. The orbit cover on the star is connected by Lemma~\ref{jac:star}. Distinct labels, after any fixed common multiplication, have distinct evaluations at a general marking since the corresponding sections have distinct rational periods on the line. Hence the incidence of the direction and the evaluation is birational to the orbit cover. For rank one it is the projective conormal of the image curve by the annihilator equation and equality of dimensions. In particular over a general evaluation point the directions fill a hyperplane with degree one. The corresponding hyperplane in $B$, called the position of the label, is independent of the marking by the \hyperref[par:grassmannian-form]{symmetric tensor} of $\beta_v$ in Section~\ref{ch:angular}.

Thus the positions form a nondegenerate integral surface in the dual projective space by Section~\ref{sec:all-groups}. We specify the degree assertion used there. On fixing a general point of the Stein surface of the position map, the remaining cover of the Grassmannian of lines in its hyperplane splits on general pencils by the preceding conormal description. Indeed for a general line of the pencil all sheets lie in the conormal open, and each section over the pencil stays at the given point of the finite Stein fibre. The pencils meet every branch divisor transversely in the general locus, so purity and simple connectivity give degree one. The contraction formula there uses the pairing of a vertical tangent with motion of the base, unchanged by our group form. The resulting holomorphic two-form on the covering surface is nonzero.

When the labels at the several positions span a direct sum decomposition, the corresponding coefficient system on the position surface is absolutely simple. In fact transport on one summand descends to the surface since its labels are pulled back from that surface and span the summand. The incidence projection is surjective on fundamental groups by connectedness of its open Grassmannian fibres. A proper subsystem would induce one in $W_{\CC}$ by the direct sum over positions. The degree-one and Morse calculations of Subsection~\ref{sec:all-Ablocks-sub2} now use the simple middle extension on the surface and the varying summand $V$ of Proposition~\ref{gn:line}. The constant part is computed by invariant cycles on a resolution of the covering surface. The two-form belongs to the indicated coefficient summand by additivity of the group form. These arguments allow nontrivial component groups.

\subsection{Higher dimensions}

In what follows we choose the short tangency orbit at a nonlinear prime, of weight $y$ (the lesser of the two entries of $\mathcal U$ at an additive prime, which coincide in type $\mathrm{II}$). Its lattice is $R$ and the root form is $\langle\, ,\,\rangle/y$. Put
\[
       \mathcal B=W_0/R,\qquad \mathcal J=J/R,\qquad
       b_0=|\mathcal B|,\qquad u=|\mathcal J| .
\]
These are subgroups of $R^*/R$. The action on $\mathcal J/\mathcal B$ is trivial. Indeed, for $p\in L$, sending $\pr_W p\bmod W_0$ to $\pr_T p\bmod T$ gives an equivariant isomorphism with $\pr_T L/T$, on which $\Gamma$ acts trivially. We have $x\in R^*$, $x\notin J$, $(\gamma-1)x\in W_0$ for $\gamma\in\Gamma$, by Proposition~\ref{per:character} and the comparison of section differences in Section~\ref{ch:sections}.

\begin{proposition}\leavevmode\label{bl:high}%
\statementmark{3}{Proposition}{The factor and rank bounds in higher dimensions}
Suppose $n\ge4$.
\begin{enumerate}
\item If the factors of $R$ have rank at least two, there is just one factor.
\item For $R=A_{p-1}$, $p=3$ or $p\ge5$, the action is the ordinary permutation action and the weights $f_i=e_i-p^{-1}\sum_j e_j$ have rank one.
\end{enumerate}
\end{proposition}
\begin{proof}
We specify the use of the cup products and the contraction argument of Sections~\ref{sec:all-cubic}--\ref{sec:all-exceptions}. The odd and quadratic comparisons are for the middle extension of $V$ and its transform. By Proposition~\ref{gn:line} the splitting cover of the star has deck group $\Gamma$. Write $\pi\colon Y\to P_b$ for the finite normalization in this cover. Over the unramified open the coefficient module is the regular representation $\QQ[\Gamma]$. Since $\pi$ is finite and the invariant metric identifies $W^*$ with $W$, we have
\[
 \Hom_\Gamma(W,\pi_*\mathrm{IC}_Y)=\mathrm{IC}_{P_b}(W)
\]
in the normalization with generic degree zero. Here the right regular action on $\QQ[\Gamma]$ induces the line monodromy on $\Hom_\Gamma(W,\QQ[\Gamma])$. On a finite base cover marking the group the symplectic monodromy remains Zariski dense by Proposition~\ref{gn:monodromy} and connectedness of the symplectic group. Thus the double transform of Section~\ref{sec:all-cubic} gives the same multiplicities, with at most one varying copy of $V$ in degree three up to twist. The classes $X_v(a)$ of Proposition~\ref{jac:moments} realize the varying copy in degree one. In degree three it is exhausted by $H_0X_v(a)$, since for $v\ne0$ the form
\[
       (a,a')\longmapsto \int H_0^{n-2}X_v(a)X_v(a')
\]
is a nonzero multiple of $\lambda$. By the comparison of ordinary and intersection cohomology in Section~\ref{sec:all-cubic}, pullback to a resolution of $Y$ factors through $\mathrm{IH}^*(Y,\QQ)$. The comparison is $\Gamma$-equivariant on an equivariant resolution. Thus the same multiplicity bound holds in the image ring used for the trace argument.

In Subsection~\ref{sec:all-exceptions-sub2}, the relative torsion test uses the mixed class of a degree-zero section. For a compact complement of the colliding discs, the sections extend at the marked smooth values by Lemma~\ref{jac:dual} and its extension argument in the family. The periods on a system of generating loops there specialize by local topological triviality. When they vanish rationally in cohomology, subtracting one coboundary gives the required representative supported in the discs. In parts~3--7 use the forms just constructed on the labelled families. The vanishing on torsion, the sign of inversion and the restriction to the line direction give respectively the torsion-locus vanishing, the anti-invariance on double covers and the tangent equation used there. All arguments concerning curves contracted by the evaluation use the pullback of an ample class from an abelian variety, available after clearing the common denominators. This verifies the required comparisons in the absence of a section.

Consequently Sections~\ref{sec:all-block}--\ref{sec:all-groups} give a single factor whenever some label in a factor has rank at least two. Indeed simultaneous rank at least two forces rank $n-1$ and factor rank at least $n-1$ by Section~\ref{sec:all-block}. Every ramification of the factor cover is then an incidence divisor, since even an additive tangency has moving rank at most two. The argument applies equally to any width and to a rotation of order three, four or six on the arc plane. The $A$-weights in the assertion have rank one by the permutation argument of Section~\ref{sec:all-block} and the single signed block argument of Subsection~\ref{subsec:67-7}. A single $A_2$ is excluded by $w\ge n-1$.

If every label in each factor has rank at most one, the last part of Section~\ref{sec:all-groups} and the cone bound of Section~\ref{sec:all-Ablocks} exclude repeated factors of rank at least three. For the $A$-weights the supported permutations are primitive by Section~\ref{sec:all-groups}. Indeed the nodal operations generate the symmetric group, and rotations of order three on connected triples generate the alternating group. For type $\mathrm{IV}$ one uses the square of the operation. The two weights in type $\mathrm{III}$ are impossible in these $A$-systems, since their ratio two would give a weight of squared norm one. Indeed the minimum in the class indexed by $j$ in $A_{p-1}^*/A_{p-1}$ is $j(p-j)/p$, and other norms in that class differ from it by an even integer. Equality $j(p-j)=p$ forces $p=4,\ j=2$. Thus distinct positions within a factor give the ordinary single factor by Subsection~\ref{sec:all-Ablocks-sub1}. In a single factor all positions cannot coincide since the positions sweep out a nondegenerate surface. In repeated factors coincidences give the sole remaining possibility of three $A_2$'s on the cubic cone in $\PP^4$, by parts~2--3 there. The ordinary case is excluded by adjunction there.

To exclude a sign in this last case, the image on $(R^*/R)=\FF_3^3$ is a signed permutation group. If the kernel on the three positions is nontrivial, a diagonal element negates some coordinate. Conjugation by a transitive group gives such an element at every coordinate, so the common invariant subspace is zero. It has none on any quotient either, by averaging over this two-group. This contradicts the class of $x$. Hence the image projects isomorphically to $\mathfrak S_3$, the monodromy of the three points in a general section. A simple tangency interchanges two points and fixes the coefficient at the residual point pointwise, since it moves in an unramified neighbourhood. Such tangencies can be taken on a general hyperplane curve of the cone, a twisted cubic, away from the finitely many exceptional points. This transposition generates the stabilizer of the residual point in $\mathfrak S_3$, so its diagram character is trivial. Transporting the orientation gives the ordinary case.
\end{proof}

\subsection{Indices and the orbit inequalities}\label{bl:indices}

We put $M=M_{\mathrm{pol}}$ and
\[
 S=(D_o+\Lambda)/\Lambda,\qquad
 k_0=|K^{\pi_1(U)}|,\qquad
 m_*=\exp S,\qquad q_*=\exp(S/(S\cap S^\perp)).
\]
The perpendicular is taken in $K=\Lambda^\#/\Lambda$ for the alternating pairing induced by $\lambda$ modulo $\ZZ$. By Lemma~\ref{per:disc}, $S^\perp=K^{\pi_1(U)}$, $|S|=d^2/k_0$, and $k/k_0\mid M^{2n}$. The last divisibility follows since the image of $\Lambda_o$ in $V/\Lambda^\#$ is killed by $M$. At a node the denominator of $(T_i-1)\Lambda^\#$ relative to $\Lambda$ is the numerator of $u_i$. At an additive point it is $s_i$, since $T_i-1$ on $E_i$ has first elementary divisor one. Thus $m_*$ is the least common multiple of the numerators in $\mathcal U$. In particular $m_*\mid d_n$ and $m_*K\subset S^\perp$. If $M=1$, then $k=k_0$.

Write $p_R=|R^*/R|$, $e_R=\exp(R^*/R)$, and put
\[
    \Delta=M^{r-2+w}|\det L|,\qquad
    A_R=\frac{p_R(My)^w}{b_0u}.
\]
Then $A_R\in\ZZ$, $A_R\mid\Delta$, $\Delta/A_R\mid(Mm_*)^{r-2}$. Indeed $\mathscr L=(L,M(\ ,\,))$ is integral, and $m_*P\subset L$ by the description of dual cocycles in Lemma~\ref{per:disc}. Thus $Mm_*\mathscr L^\vee\subset\mathscr L$. The determinant of $W_0$ for this integral form is $p_R(My)^w/b_0^2$. Dividing by the gluing order $u/b_0$ gives $A_R$, by the inclusion of the projection in the dual of the intersection. For the fixed space the corresponding quotient is $\Delta/A_R$, the index of $\pr_T L$ in the scaled dual of $T$. The latter dual is the projection of $\mathscr L^\vee$ by primitivity.

For a vector $v$ on an orbit of size $O$ we use the unscaled coefficients
\[
       C=O\,\frac{\|v\|^2}{wy},\qquad B=\frac{L_2(v)}{y^2}.
\]
Assume $y$ integral, $v/y$ has integral dual evaluations, and $zv\in J+\ZZ x$ for an integer $z\ge1$. Thus the coefficient lattice for $v/y$ contains $\Lambda+zyD_o$, by Proposition~\ref{jac:affine}. The unscaled coefficients use the alternating form $\lambda/y$ on this lattice. Its Pfaffian is
\[
      D_z=\frac{d}{y^n|zyS|},\qquad
      \operatorname{lcm}\left(
       \frac{|S|}{\gcd(|S|,|K[zy]|)},\frac{m_*}{\gcd(m_*,zy)}
                   \right)\ \bigm|\ |zyS|.
\]
The divisibility follows by counting the kernel and using the exponent. In particular $y\mid C$ and $q_*\mid Cz^2y$, by restricting $C\lambda/y$ to the two summands separately. Hence $m_*\mid k_0Cz^2y$, since $|S\cap S^\perp|\mid k_0$. Here and below $s\mid t$ for rational numbers with $s\ne0$ means $t/s\in\ZZ$.

For $n=3$ write $(1,a,c)$ for the elementary divisors of $\lambda$ on $\Lambda$, so $a\mid c$ and $d=ac$. For an evaluation of rank two, Proposition~\ref{jac:moments} and Lemma~\ref{bl:gauss} give
\begin{equation}\label{bl:three}
 0<B\le\frac{3C^2}{2O},\qquad
 \frac{aB}{y^2}\in\ZZ,\qquad
 \frac{z^4yk_0}{d}\ \ge\ D_z\ \ge\ \frac{C}{2B^2}\ \ge\ \frac{2O^2}{9C^3}.
\end{equation}
Indeed $|K[zy]|=\gcd(zy,a)^2\gcd(zy,c)^2\le (zy)^4$, so $|zyS|\ge |S|/(zy)^4$. For the other bounds, $v/y$ has coefficients $C/y,B/y^2$ for $\lambda$, equivalently $C,B$ for $\lambda/y$. The integrality assertion uses the first two divisors of $\lambda|_\Lambda$, and the Gauss map estimate uses the larger lattice with form $\lambda/y$. For rank-two labels $\xi\in x+J$ one can instead apply Lemma~\ref{bl:gauss} directly on $D_o$, obtaining
\begin{equation}\label{bl:aff}
 2k L_2(\xi)^2\ge d L_1(\xi),\qquad
 c_Z=kL_2(\xi)/d\in M\ZZ_{>0},\qquad c_Z h_\xi\in\ZZ_{\le2}.
\end{equation}
Here the last two assertions are Proposition~\ref{jac:divisor}, applied to $-\xi$. The same proposition gives $c_Z^3d/k\in\ZZ$.

For each $\xi\in x+J$ we can choose a differentiable section on the line giving $x=\xi$, by changing its period by an element of $L$ with the prescribed projection. The polynomial $P_X$ is integral at $b'^2 h_\xi/2+b'\ZZ$ when $b'=c_Z$, and also whenever $2M\mid b'$ and $b'(\xi,J)\subseteq\ZZ$, by Proposition~\ref{per:formula}. In particular $b'=2\operatorname{lcm}(M,e_R)$ gives the progression $b'^2 h/2+b'\ZZ$ for integral $y$. When $M=1$ and $W_0=J=R$, the lattice $L=R\perp T$ is integral. Write $\eta\in T^\vee$ for a characteristic functional on $T$, so $(\eta,t_0)\equiv(t_0,t_0)\bmod 2$ for $t_0\in T$. The same formula gives
\begin{equation}\label{bl:cosets}
 \tfrac12 h_\xi+\tfrac18(\eta,\eta)+\ZZ,\qquad
 2h_\xi+\tfrac12(\zeta,\zeta)+2\ZZ,\quad \zeta\in T^\vee .
\end{equation}
For the first progression use $b'=1,\ v=\eta/2$ in Proposition~\ref{per:formula}, and for the second use $b'=2,\ v=\zeta$. The congruence on $R$ holds since $y$ is integral, $R$ is even and $\xi\in R^*$ for the root form. In particular $\mu=1$.

\subsection{Supported permutations and rotations}

We write $R=R_1^s$ for a sum of $s$ isomorphic factors. In the classical cases a coordinate frame of $D_l$ means the $l$ unoriented coordinate axes, using $D_3=A_3$. For $D_4$ there are three possible frames.

\begin{lemma}\leavevmode\label{bl:rot}%
\statementmark{3}{Lemma}{Reflections and rotations on the root lines}
Let the tangency orbit generate factors of rank at least two.
\begin{enumerate}
\item The subgroup generated on one factor by the tangency operations supported there is transitive on its root lines and irreducible over $\RR$. Outside $A_2$ it is transitive on the roots.
\item On $A_{p-1}$, $p=3$ or $p\ge5$, it contains the alternating group on the $p$ letters. On $D_l$ with equivariant frames it is transitive on signed coordinate vectors and primitive on the $l$ axes. For $l=3$ it contains the even Weyl group.
\item In $E_6,E_7$ it is transitive on each Weyl orbit of minuscule weights. The quartic $F_2$ has the values of its spherical average on roots and minuscule weights of a single factor, with the average taken in that factor.
\end{enumerate}
\end{lemma}
\begin{proof}
Nodal operations are reflections. For type II we use the argument with rotations of $A_2$-planes in Section~\ref{sec:all-groups}, which up to the construction of the complex structure is a statement about root systems. It applies on each factor since a rotation is supported on the span of two nonorthogonal roots. In type $A$ the connected triples generate the alternating group as proved there. Type $\mathrm{IV}/3$ gives $A_2$'s by \eqref{gn:ratio}, and squaring the operation gives a three-cycle. In this last case the order-six rotation acts by inversion on its own discriminant group and trivially on the others. By averaging the independent inversions over $\FF_3$, no quotient can have a nonzero invariant vector. Thus this type cannot be the chosen prime under our assumption.

If the supported subgroup contains the determinant-one Weyl group, use its orbits. For $D_l$ it contains all even sign changes and projects onto the alternating group. For $E_6,E_7$ the invariant quartics are radial by the Weyl invariant degrees. In the complex alternative for rotations of order three, the rank is even. For $D_l$ each rotation is a signed three-cycle. Two triples meeting in one index would generate $A_4$, which the complex alternative excludes. Two distinct nonorthogonal planes therefore give $D_4$ on four letters. Their translates give all four triples on those letters. A triple meeting but departing from the four would meet one of these triples in one letter. Hence $l=4$ by connectedness. Use the two rotations
\[
 (x_1,x_2,x_3,x_4)\longmapsto
   (x_3,x_1,x_2,x_4),\qquad (x_4,-x_1,x_3,-x_2)
\]
of Section~\ref{sec:all-groups}. The two permutations on the coordinate axes generate $\mathfrak A_4$. To see the sign action, denote the displayed maps by $g,h$ in order. Then $(gh)^2=-1$. The stabilizer of the support $\{1,2\}$ contains a lift of $(1\,2)(3\,4)$, namely a conjugate of $gh$, whose square is $-1$. Its two signs on that support are opposite. Hence both root lines on each support occur and the root orbit has size $24$. The coordinate orbit has size eight. On each of the two half-integral frames the generators fix different axes. Indeed a $g$-fixed vector has its first three entries equal, whereas an $h$-fixed vector satisfies $x_2=-x_1$. Thus both frames also have permutation group $\mathfrak A_4$ and signed orbit size eight.

For the complex alternative in $E_6$, write $J_0$ for the complex structure. The map $\rho=(-1+\sqrt3 J_0)/2$ preserves the lattice since on each generating plane it is one of the two rotations. Use the realization
$E_6=A_2^3+\ZZ(f_1,f_1,f_1)$.
This lattice is even of determinant three and generated by an irreducible system of roots. One chosen plane can be made the first factor. Indeed any root $A_2$ becomes a pair of adjacent simple roots by moving a general vector in its orthogonal complement into a Weyl chamber. Adjacent edges of the Dynkin diagram are conjugate in their $A_3$. The remaining two factors form the orthogonal complement and are preserved by $\rho$, of order three. Relabel so that $\rho$ is the same three-cycle in each.

Number the factors $1,2,3$ cyclically and index the letters by $\ZZ/3$, with $\rho$ adding one to each letter. Write $f_i^{(a)}$ for a letter weight in factor $a$ and $v_{ijk}=(f_i,f_j,f_k)$. The root planes invariant under $\rho$ are the three factors and the nine planes of $v_{0jk}$, since the roots off the factors are the $\pm v_{ijk}$. These twelve planes split into four triples of pairwise orthogonal planes. One consists of the factors and the others are given by $j+k$ constant. Indeed in the root form the inner product of two mixed roots $v_{ijk},v_{i'j'k'}$ is the number of equal indices minus one.

Our collection has at least five planes. The first factor and a mixed plane give four in their four-dimensional span by rotating the latter with the first factor rotation. Another is needed to span $E_6$. Thus the collection contains an orthogonal pair, which we can now take to be the first two factors by the same conjugacy argument. Their rotations applied to any mixed plane give all nine mixed planes. Thus $\tau_v=s_v s_{\rho v}$, with $s_v$ the root reflection, is available for every mixed root $v$. The following identities hold also cyclically on the three factors. For $v=v_{ijk}$ and $u=f_i^{(1)}-f_{i+1}^{(1)}$,
\[
  \tau_v u=v_{i,j+1,k+1},\qquad
  \tau_v^2 u=-v_{i+1,j,k},\qquad
  \tau_{v_{i,j+1,k}}(f_i^{(1)}-f_j^{(2)})=f_{j+2}^{(2)}-f_k^{(3)}.
\]
The first factor rotation gives all three choices of $u$, whose images cover both signs of the mixed roots. Thus all $72$ roots are in one orbit. The first two factor rotations give all nine weights on this pair, so cycling the last identity gives all $27$ weights $f_i^{(a)}-f_j^{(a+1)}$. The negatives give the other minuscule orbit. Averaging $F_2$ over the Weyl group preserves these values and gives a radial quartic. The analogous averaging of a quadratic form proves real irreducibility here and in the preceding $D_4$ case, since the squares of the roots span the symmetric square. For this last fact use the squares of simple roots and the sums along paths of the Dynkin diagram, inducting on path length.

For type $\mathrm{III}$, including $\mathrm{III}/2$, use the quarter-turn on each pair of orthogonal short roots in a generating plane. Indeed the cyclic basis $e,T_i e$ of $E_i$ gives the two short arcs and the half-twist acts there by $-T_i$ up to inversion, both for the integral splitting and for the splitting after a cover. These lie in one factor, since interchanging two factors of rank at least two would give moving rank greater than two or two eigenvalues $-1$. In $A_{p-1}$, $p=3$ or $p\ge5$, and in the exceptional types the second weight is impossible by the norm test of Section~\ref{sec:all-groups}. In $D_l$ with an invariant frame the operation is a negative two-cycle. Its square changes both endpoint signs. The graph of these pairs is connected on a factor. Thus the supported group projects onto the full permutation group and contains all even changes of signs. In particular in $D_3$ it contains the even Weyl group.

For $D_4$ the twelve root lines split into three tetrads of mutually orthogonal lines. Choose roots $a,b,c,d$ in the first tetrad so that $a,b$ support a generating quarter-turn. The other roots are $(\pm a\pm b\pm c\pm d)/2$, grouped by sign parity. A quarter-turn in a tetrad interchanges the other two tetrads. There are generating pairs in at least two tetrads, so the group is transitive on the three.

The square of a quarter-turn from another tetrad acts on the first by a double transposition. Indeed its two defining roots have signs agreeing in two places and differing in two, and the two places of each kind are exchanged up to signs. If one of these double transpositions fails to preserve some generating pair in the first tetrad, name that pair $a,b$. The quarter-turn is transitive on $\{\pm a,\pm b\}$ and the double transposition sends this set onto $\{\pm c,\pm d\}$. This gives transitivity on the first tetrad, including signs. Otherwise every such double transposition is $(a\,b)(c\,d)$ and the only possible generating pairs in the first tetrad are $a,b$ and $c,d$. Take the coordinates $(a\pm b)/2,(c\pm d)/2$. Every generating pair, including those in the other two tetrads, now has the form $e_i+e_j,e_i-e_j$ up to signs. The connected graph argument applies. In either case we have transitivity on roots, giving irreducibility by the root-square argument.
\end{proof}

\subsection{One exceptional factor}

Suppose $R=E_l$ with $l=6,7,8$ and put $p=9-l$. Since $x\in R^*\setminus J$, the unimodular case $l=8$ is impossible. For $l=6,7$ the group $R^*/R$ has prime order $p$. Hence $W_0=J=R$, and the nonzero fixed class $x+R$ generates $R^*/R$. Each nonlinear weight $y'$ satisfies $y'/y\in\ZZ$ and $2y/y'\ge4/3$, by the arc and dual arc inclusions in Proposition~\ref{per:character}, evenness of $R$ and the minimum of $R^*$. Thus $y'=y$, and only nodes and type II occur at nonlinear primes.

Every $m_i=1$. For a hyperplane this follows from Lemma~\ref{ang:weights}. At a nonlinear prime all arcs are roots of $R$. In $E_7$ they form the entire root system by Lemma~\ref{bl:rot}. In $E_6$ the possible disconnected systems of rank six in Proposition~\ref{ang:end} are $A_1^6,A_6,D_6$. None has determinant three times a square, as required for a sublattice of $E_6$. This proves the assertion. In particular $y$ is integral, $M=1$, $\Lambda\subset D_o\subset\Lambda^\#$, and $py\mid m_*$ since $L=R\perp T$ with the scaled negative form on $R$ and $m_*P\subset L$.

\begin{lemma}\leavevmode\label{bl:excmom}%
\statementmark{3}{Lemma}{The polarization for exceptional factors}
We have $q_*\mid l-5$. For each odd prime $p'$ we have $v_{p'}(m_*)=v_{p'}(y)$.
\end{lemma}
\begin{proof}
Take a minuscule weight $\xi\in x+R$, of squared norm $4y/3$ or $3y/2$, respectively. By Lemma~\ref{bl:rot} the orbit has size $27$ or $56$. For $i\le n-1$ put $B_i=L_i(\xi)/y^i$. The rotational average of $F_2$ is $c\|v\|^4$. Commuting the Laplacian with averaging gives $4(w+2)c\|v\|^2=4\|v\|^2/w$ by Proposition~\ref{jac:moments}, so $c=1/(w(w+2))$. Hence Lemma~\ref{bl:rot} gives
$(B_1,B_2)=(6,1),\ (12,2)$
in $E_6,E_7$, respectively. Apply the integral moment formulas on the common lattice $\Lambda+yD_o$ for $\xi/y$, since $\xi/y\in J^\vee$ and $\xi\in x+J$. Thus $B_2\lambda^2/(2y^2)$ is integral there. Take $a_1,a_2\in\Lambda$ with $\lambda(a_1,a_2)=1$ and $u_1,u_2\in D_o$. Evaluation on $a_1,a_2,yu_1,yu_2$ gives
$B_2\lambda(u_1,u_2)\in\ZZ$, since the mixed products are integral. This gives $q_*\mid B_2$.

Consequently $S_{(p')}\subset S^\perp$ for $p'$ odd. An entry divisible by $p'$ on a hyperplane is impossible by the last paragraph of the proof of Proposition~\ref{gn:binary}. That local argument only uses the fixedness of the $p'$-primary parts of the local images, geometric integrality and Proposition~\ref{gn:fixed}. Thus the entire odd part of $m_*$ comes from nonlinear entries, all equal to $y$.
\end{proof}

\begin{proposition}\leavevmode\label{bl:highsix}%
\statementmark{3}{Proposition}{Exclusion of a single E6}
The case $R=E_6$ is impossible.
\end{proposition}
\begin{proof}
Here $p=9-6=3$. The inclusion $m_*P\subset L$ on the $E_6$ summand gives $3y\mid m_*$. Thus $v_3(m_*)\ge v_3(y)+1$, contrary to Lemma~\ref{bl:excmom}.
\end{proof}

For $E_7$ write $N=4n+r+5$, $U_r=(n+1)!/A_n(r)$. By Propositions~\ref{gn:line} and~\ref{jac:bounds}, $3\le n\le8$ and $k\le U_r^2(12/N)^{2n}$.

\begin{lemma}\leavevmode\label{bl:exctwo}%
\statementmark{3}{Lemma}{The three possibilities for E7}
In type $E_7$ the possibilities for $(y,m_*)$ are $(1,2),(1,4),(2,4)$. If $m_*=4$, then $q_*=2$.
\end{lemma}
\begin{proof}
Write $1=d_1\mid d_2\mid\cdots\mid d_n$ for the elementary divisors on $\Lambda$. The first two moments of $\xi/y$ on $\Lambda$ give $y\mid12$ and $y^2\mid2d_2$. As $S\subset K[m_*]$ and $d_1=1$, one has $|S|\mid m_*^{2(n-1)}$. If $3\mid y$, then $v_3(d)\ge2(n-1)$ and $v_3(m_*)=1$ by Lemma~\ref{bl:excmom}. Thus $v_3(k)=2v_3(d)-v_3(|S|)\ge 4(n-1)-2(n-1)$, so $k\ge3^{2(n-1)}$, whereas the integral upper bounds at $r=5$ are $34,126,482,1895,7604,31050$, respectively, for $3\le n\le8$. They decrease with $r$. Hence $m_*$ is a power of two.

Since $2y\mid m_*$, an entry $m_*$ occurs on a hyperplane. At a node the local image contains the primitive axis divided by $m_*$. At an additive prime the image contains an element of order $m_*$ represented on the moving plane, since $T_i-1$ on $E_i$ has first elementary divisor one. In either case multiplication by $q_*$ gives a globally fixed element of order $m_*/q_*$. This order is at most two by Proposition~\ref{gn:fixed} at a node. On an additive moving plane the same follows from the invertibility of $T_i-1$ at two for types II and $\mathrm{IV}/3$, and from $(T_i-1)^2=-2T_i$ for $\mathrm{III}/2$. Now use $q_*\mid2$.
\end{proof}

\begin{lemma}\leavevmode\label{bl:excpf}%
\statementmark{3}{Lemma}{A Pfaffian bound in type E7}
For $E_7$, write $m_*=2^m$. Then $D_1\ge3/2$ for $n=3$ and $D_1\ge2^{(m-1)(n-4)}$ for $n\ge4$.
\end{lemma}
\begin{proof}
For a root $\alpha$ put $R_i=L_i(\alpha)/y^i$. The $126$ roots form a single orbit and $R_2=8$. Both orbits use the form $\lambda/y$ on $\Lambda+yD_o$, of Pfaffian $D_1$. For $n=3$, apply Lemma~\ref{bl:gauss} to the minuscule orbit, giving $12\le2D_1\cdot 2^2$.

For $n\ge4$ the invariant polynomial computation of Subsection~\ref{sec:all-Ecases-sub3} gives $R_3+2B_3=2$, $10B_4=R_4-2R_3+3$,
where the second identity is used only for $n\ge5$. Indeed the determinant-one Weyl group acts by Section~\ref{sec:all-groups}, since the complex alternative has even rank. Thus the invariants through degree eight are the Weyl invariants, and the Laplacian and positivity formulas are precisely Proposition~\ref{jac:moments}. In particular $B_3\le(n-1)B_2^2/((n-2)B_1)\le1/2$, so $0<R_3\le2$. For $n=4$ apply Lemma~\ref{bl:gauss} to the roots to obtain $8\le2D_1R_3^2$.

Let $n\ge5$. Write $a_1\le\cdots\le a_n$ for the two-adic exponents of the alternating elementary divisors of the common form. The common form is integral at every odd prime. If $a_1\ge0$, we have $y=1$ by primitivity and $q_*=1$, hence $m=1$. Otherwise $a_1=-1$, since $q_*\mid2$, $y\mid2$ and $\lambda(\Lambda,D_o)\subset\ZZ$. We have $a_2\ge0$ by $B_2=2$. If $a_4=0$, then $R_3,R_4,B_4\in2\ZZ_2$ by integrality of each moment times the corresponding initial product of elementary divisors. The second identity is impossible modulo two. Thus $a_4\ge1$, giving $D_1\ge2^{n-4}$.
\end{proof}

\begin{proposition}\leavevmode\label{bl:highseven}%
\statementmark{3}{Proposition}{Exclusion of a single E7}
The case $R=E_7$ is impossible.
\end{proposition}
\begin{proof}
Write $d=2^{a'}o,\ k=2^{b'}o^2,\ |S|=2^j$, with $o$ odd. The form of $k$ follows from $k=d^2/|S|$.
\begin{enumerate}
\item For the three pairs of Lemma~\ref{bl:exctwo} use $m\le j=2a'-b'\le2m(n-1)$, and $a'\ge n-1$ if $y=2$ by $y^2\mid2d_2$. In Lemma~\ref{bl:excpf} use $D_1=k/d$ for $y=1$ and $D_1\le d/2^{n+\max(1,j-2(n-1))}$ for $y=2$, since $|2S|\ge2$ and $|K[2]|\le2^{2(n-1)}$ in the latter case.

\item Write $c_v$ for the multiplicity of $v=1,2,4$ in $\mathcal U$, setting $c_4=0$ when $m=1$. Then $c_y\ge2$ and $c_{m_*}\ge2$, the latter by the product relation on $2^{m-1}K$. Indeed precisely the meridians with an entry of maximal order act nontrivially there. By Subsection~\ref{bl:indices} we have
\[
    |\det T|=2^f,\qquad f=c_2+2c_4-2j-1-7v_2(y),\qquad 0\le f\le m(r-2).
\]
Use the bounds $k\le U_r^2(12/N)^{2n}$, $kh^n\le dU_r$ and $dt^n\le U_r$, starting at $r=5$. In particular $12t\ge N/m_*$ and
$12h\ge N+2j+1+7v_2(y)+2(2^m-1-m)$ by summing $2^i\ge1+i$ and keeping the excess for two highest entries. Test $d(2n-1)!!(4h)^n\in\ZZ$. At three this follows by taking the top power of a class of multiplicity one in \eqref{bl:cosets}, since the correction to $h$ is dyadic, and elsewhere $4h$ is integral.

\end{enumerate}
For $n=3$ one can finish directly. Proposition~\ref{jac:divisor} for $-\xi$ gives $c_Z=2y^2k/d$, $c_Z(h-3y/2)\le2$.
If $y=1$, then $k/d=D_1\ge3/2$, hence $12h\le26$. Since $N\ge22$, part~\textup{(b)} gives $j=m=1$. Thus $k=d^2/2$, and $d\ge4$ since $d$ is even and $d/2\ge3/2$. But $12h\ge25$, giving $c_Z(h-3/2)\ge7/3$. If $y=2$, then $3/2\le D_1\le\min(d/16,2k/d)$. Hence $d\ge24,\ c_Z\ge6,\ 12h\le40$. Since $k\le34$, we have $2^j=d^2/k>16$, so $12h\ge22+10+8+2=42$, a contradiction.

Let $4\le n\le8$. We use only the first progression of \eqref{bl:cosets}. Put $h_\xi=h-3y/2$ and $I=o\,2^{\max(0,b'-a'+m-1)}$. On each such progression $I$ divides $P_X$. Indeed $G_o=S^\perp$ and the radical on $G_o$ is $S\cap S^\perp$. The square root of $|S/(S\cap S^\perp)|$ is divisible by $2^{m-1}$ by Lemma~\ref{bl:exctwo} and the perfect alternating pairing on the quotient. Now apply Lemma~\ref{jac:theta}.

We give the details of the finite differences used to exclude these cases.
\begin{enumerate}
\item For fixed $n,y$ take $y\le m\le2$ and $r\ge5$ up to the last value with $N^n\le12^n U_r$. The right-hand side decreases with $r$. Choose $c_4,c_2$ between zero and $N$ with $c_1=N-c_2-c_4\ge0$, subject to \textup{(b)} above. Then $12h=N+c_2+3c_4$, $48t=4N-2c_2-3c_4$.
Take $m\le j\le2m(n-1)$ with $0\le f\le m(r-2)$. Since $k=d^2/2^j$, the range for $d$ is
\[
 D_{\min}\le d\le U_r\min(t^{-n},2^jh^{-n}),\qquad
 D_{\min}=2^{(m-1)(n-4)}
 \begin{cases}
 2^j& y=1,\\
 2^{n+\max(1,j-2(n-1))}& y=2.
 \end{cases}
\]
Take only multiples of $2^{\lceil j/2\rceil}$, also of $2^{n-1}$ when $y=2$, and test $d(2n-1)!!(4h)^n\in\ZZ$. This parametrizes the initial rows without repetition.

\item Write $A$ for the set of characteristic norms of $T$ modulo eight. To find the possibilities, split $T$ over $\ZZ_2$ into summands of scale $s'=2^i$, $0\le i\le m$, using $m_*T^\vee\subset T$. Divide each summand by its scale. If some norm realizes the minimum valuation, split off a line of odd norm $v$. Otherwise a pair realizing the minimum pairing valuation splits off a plane with diagonal $2u,2v$ and off-diagonal one after multiplying one vector by a unit.

In dual coordinates $x/s'$ on a line we have $x\equiv s'\bmod2$. The characteristic norm is $vx^2/s'$. On a plane both numerators are even, say $2x,2z$, and the norm is $8(ux^2+xz+vz^2)/s'$. In particular all these norms are integral. The possible sets of residues, with $v$ odd in the line column, are
\[
\begin{array}{c|cc}
 s'&\text{line}&\text{plane}\\\hline
 1&\{v\}&\{0\}\\
 2&\{0,2v\}&\{0,4\}\\
 4&\{0,v,4\}&\{0,2,6\}\ \text{or}\ \{0,2,4,6\}.
\end{array}
\]
In forming the inclusion-minimal sets below, one may omit the larger of the two plane entries of scale four, since it contains the smaller. For the last entry at least one of $(1,0),(0,1),(1,1)$ gives an odd value of $ux^2+xz+vz^2$. Varying one coordinate by two gives both odd residues modulo four since one partial derivative is odd. The zero pair gives zero. The only other possibility is two modulo four. The local characteristic residues occur globally by approximation in $T^\vee$, since the characteristic condition is a congruence at two.

Let $\mathcal A_{q,b}$ be the family obtained in rank $q$ with determinant valuation $b$. Start with $\mathcal A_{0,0}=\{\{0\}\}$ and use the empty family for $q<0$ or $b\notin[0,mq]$. For each entry $E$ of rank $a=1,2$ at scale $2^i\le2^m$ take $E+A'$, $A'\in\mathcal A_{q-a,b-ia}$,
using addition modulo eight. Keep the inclusion-minimal sets among these sums. This suffices since each progression for a subset must also pass the test. Take $A$ in the resulting family at $(q,b)=(r-2,f)$. If $f=0$ use instead $A=\{6-r\bmod8\}$, by unimodularity, signature $(2,r-4)$ and van der Blij's lemma.

\item Put $z_a=h_\xi/2+a/8$ for $a\in A$. The two highest forward differences on $z_a+\ZZ$ require
\[
           I\mid d,\qquad I\mid d\bigl(t+z_a+(n-1)/2\bigr).
\]
To test the remaining coefficients use Section~\ref{sec:all-ineq}, which gives
\[
 P_X(z)=\sum_{i=n,n-2,\ldots}V_i Z_i(1+z/t),\qquad
 V_i\ge0,\quad \sum V_i=n+1,\quad V_n=dt^n A_n(r)/n! .
\]
Here $Z_i$ is the Gegenbauer polynomial of parameter $r/2$ normalized at one. We use only the square root of the Todd class in the spherical calculation there, whose primitive sign uses a negative real $(1,1)$-vector. For clarity the recurrence is
\[
 Z_0(X)=1,\quad Z_1(X)=X,\quad
 (i+r-1)Z_i(X)=(2i+r-2)XZ_{i-1}(X)-(i-1)Z_{i-2}(X).
\]
Write $\partial F(z)=F(z+1)-F(z)$. For $a_0=\min A$ in representatives $0,\ldots,7$, set
$R_{ij}=\partial^j[Z_i(1+z/t)]_{z=z_{a_0}}$.
Proceed in descending order $i=n-2,n-4,\ldots$ and put
\[
     L=n+1-\sum_{h'>i}V_{h'},\qquad
     C=\sum_{h'>i}V_{h'}R_{h'i}.
\]
The $i$-th difference requires
\[
 V_i=\frac{Iu-C}{R_{ii}},\qquad
 \left\lceil C/I\right\rceil\le u\le
 \left\lfloor (C+LR_{ii})/I\right\rfloor .
\]
Indeed $R_{ii}>0$ and all lower terms disappear. At $i=0,1$ take only $V_i=L$. For $i=0,1$ test $I\mid C+LR_{ii}$ as well. When $i>0$ require $I\mid\sum_{h'\ge i}V_{h'}R_{h',i-1}$. These are all the difference orders on the first progression, since the next undetermined term has degree at most $i-2$. For every other $a\in A$ take $I\mid P_X(z_a+j')$ for $0\le j'\le n$.
\end{enumerate}
The counts below record each initial row once whenever some choice remains. The four columns for each $y$ give the initial count, the count after the two highest differences for all $a\in A$, the count after the recurrence at $a_0$, and the count after the remaining progressions.
\[
\begin{array}{c|rrrr|rrrr}
 n&\multicolumn{4}{c|}{y=1}&\multicolumn{4}{c}{y=2}\\\hline
 4&341&102&10&0&337&334&29&0\\
 5&565&211&8&0&507&507&4&0\\
 6&951&442&8&0&570&570&4&0\\
 7&2004&1098&10&0&872&872&6&0\\
 8&4308&2678&56&0&1635&1635&9&0
\end{array}
\]
This excludes $E_7$.
\end{proof}

\subsection{Positions coinciding on one factor}

Throughout the rest of this section $n=3$. When a nonlinear prime has more than one geometric component we use its short arcs first, as in Proposition~\ref{ang:end}. Thus, apart from a single factor or orthogonal roots, the only such case to treat is $A_2^2$ for a degree-two nodal discriminant of component order three. Otherwise take a geometrically integral nonlinear prime, using its short weight when there are two weights. Orthogonal factors of rank one are treated in Lemma~\ref{end:axis}.

At a point over a general line through $b$ let $Q_v$ be the symmetric two-by-two matrix of the evaluation derivative. If roots in one factor have rank one, all its differential matrices are proportional to one rank-one matrix. Indeed the sum of adjacent simple roots is a root, forcing equality of the image lines of their two matrices. We will also use the following fact. Suppose $s>1$ and a primitive permutation system on a factor consists of rank-one labels up to sign, spanning that factor. The positions coincide within the factor. Otherwise all positions are distinct, since a supported permutation separates coincidences between factors. This gives an imprimitive action on the general codimension-two linear section of an integral surface, whereas the monodromy is symmetric by Subsection~\ref{sec:all-Ablocks-sub1}.

\begin{lemma}\leavevmode\label{bl:cone}%
\statementmark{3}{Lemma}{Coincident positions and a quadric cone}
Suppose $W$ is a transitive direct sum of $s>1$ factors of rank at least two, with all the differential matrices on each factor proportional to a rank-one matrix. Then $s=2$ and the position surface is a quadric cone, with one factor at each position.
\end{lemma}
\begin{proof}
Use the incidence constructed above with the orbit of a general rational vector in one factor. The labels over a position span one or more entire factors. Let $R_0$ be the rank of the resulting coefficient system on the position surface and $q_0$ its fixed irregularity, the dimension of the fixed part of the holomorphic differentials in the curve system with these coefficients. Since $R_0\ge2$ and the moving rank at a hyperplane of the base is at most two, the focal curve argument of Lemma~\ref{lem:coefficient-cone} shows that the surface is a cone. This argument in dimension three only uses the inertia on the summands at a tangency and requires no degree bound. Apply the local Euler characteristic calculation of Subsection~\ref{sec:mixedrank1-sub3}, at the vertex. For degree $\delta_0$, sectional genus $g_0$ and fixed rank $r_0$ of inertia at the negative section $E$ of the ruled resolution, the vertex inequality there is
$(\delta_0-1)r_0+(\delta_0+2g_0-2)(R_0-r_0)\le2$.
It excludes $\delta_0\ge4$. At $\delta_0=3$ it gives $g_0=r_0=0,\ R_0=2$. The quadric cone also has $g_0=0$. Write $L_0$ for the sum of the moving ranks on horizontal branch curves weighted by intersection with a ruling. The conductor bounds of Subsection~\ref{sec:all-Ablocks-sub3}, here give
\[
        R_0+r_0+2q_0+2\le L_0,\qquad
        \delta_0 L_0\le 2R_0+6+2q_0 .
\]
Indeed the hyperplane irregularity is $3+q_0$, and the ruling conductor includes $R_0-r_0$ at $E$. The punctured ruling group has normal image and no invariant coefficients, since otherwise the system would descend to the ruling base and the hyperplane cohomology would be constant. The $q_0$ fixed one-forms restrict injectively on the general ruling cover. Their restrictions are flat, and a form vanishing there would be horizontal with invariant coefficients by closedness. Contraction of the nonzero surface two-form $\beta$ gives another ruling differential orthogonal to these restrictions. Indeed on a resolution the pushforward of $\beta\wedge\bar\omega$ for each such one-form $\omega$ is a closed $(1,0)$-current on $\PP^1$, hence holomorphic and zero. For the cubic they would give $3(4+2q_0)\le10+2q_0$. For the quadric, subtracting $2L_0$ from the conductor $2R_0+6+2q_0$ leaves at most $2-2r_0-2q_0$ for the moving ranks on branch rulings and the horizontal contributions at $E$.

On a quadric cone each horizontal branch is nonlinear. Its general contact in the incidence gives a nonlinear tangency of the discriminant by biduality. It cannot interchange factors of rank at least two. Indeed an interchange moves at least the factor rank, with equality in rank two requiring two eigenvalues $-1$. A permutation on a ruling would therefore be a single transposition at one ruling and impossible by the product relation on the general conic. These meridians generate the coefficient monodromy. Equivalently a general hyperplane pulls back to an integral curve on the connected normal cover splitting the system, by Bertini since the image is a surface. Thus no two factors are interchanged at a position. Transitivity on the factors implies the assertion.
\end{proof}

\begin{lemma}\leavevmode\label{bl:classicalrank}%
\statementmark{3}{Lemma}{Ranks of classical weights}
For $s>1$ in type $A_{p-1}$, $p=3$ or $p\ge5$, or in type $D_l$ with equivariant frames, the weights $f_i$ or the signed axes $e_i$, respectively, have rank two. So do the roots. In $D_3$ the spin weights also have rank two.
\end{lemma}
\begin{proof}
By the preceding observation and Lemma~\ref{bl:rot}, a rank-one possibility gives Lemma~\ref{bl:cone}. For $D_3$ the four spin lines carry the primitive action of the alternating group on four letters.

In type $A_2$ the signed permutation image on $(R^*/R)=\FF_3^2$ has order prime to three. Averaging gives an invariant lift of the nonzero class of $x$ modulo $\mathcal J$. Its entries are nonzero by transitivity, so orientations give the ordinary action. For $p\ge5$, a minus permutation on one factor moves at least $\lceil p/2\rceil-1$ dimensions, since only even cycles give fixed vectors. Equality in rank two requires disjoint transpositions with at most one fixed letter, giving two eigenvalues $-1$. Thus no horizontal branch has a diagram sign and a ruling with a sign contributes at least two, the full upper bound for the ruling contribution. The conic product relation excludes it. On the ordinary $p$-sheeted cover the general hyperplane has genus $3+q_0$, since the constant system on a conic contributes nothing. Its pullback class has square $2p$, so adjunction and the nonzero two-form give $2p\le4+2q_0$. Thus $p=3,q_0=1,r_0=0$. Equality in the conductor bound forces all other branch curves to miss $E$, so $T_E^2=1$ by the circle bundle of degree $-2$. A permutation of three letters of order dividing two fixes a line in the standard representation or acts trivially, a contradiction.

In $D_l$ use the signed cover and its quotient under sign reversal. Write $g,g'$ for the two sectional genera. Then $g=g'+3+q_0$ since the odd part is the coefficient system. Each unsigned cycle contributes at most its signed moving rank. Hence $2g'-2+2l\le 2l+6+2q_0$ and $g'\le4+q_0$. For the pullback $H'$ of the hyperplane class to the signed surface on a smooth model we have $4l=(H')^2$, $0\le K H'\le12+4q_0-4l$
by the nonzero odd two-form. If $q_0=0$, then $l=3$ and equality of conductors forces every signed cycle of each meridian to be positive. Hence the action is in the Weyl group of $D_3=A_3$. On the four weights of one spin parity it is transitive, since their augmentation representation is irreducible. The ordinary cover of degree four would have sectional genus three and hyperplane square eight, contrary to $8\le2\cdot3-2$ by adjunction.

If $q_0=1$, then $r_0=0$ and $T_E^2=1$ as above. Thus $T_E=-1$. Over a neighbourhood of $E$ the signed cover consists of $l$ double covers branched at $E$, since $E$ is simply connected. On an equivariant resolution unchanged there the ramification curves $F_i$ are disjoint, have square $-1$ and are fixed pointwise by sign reversal. Write the zero divisor of the odd two-form as $\sum m_iF_i+Z$, with $Z$ containing none of them. Each $m_i$ is even by the normal sign. Adjunction gives $ZF_i=m_i-1\ge0$, hence $ZF_i\ge1$. Since $H'$ pulls back $E$ plus twice a ruling, $KH'=ZH'\ge2\sum_i ZF_i\ge2l$, contrary to the inequality above.
\end{proof}

\begin{proposition}\leavevmode\label{bl:signedpositions}%
\statementmark{3}{Proposition}{Separation of the signed positions}
For a rational frame permuted up to signs with evaluations of rank one in dimension six, distinct axes have distinct positions.
\end{proposition}
\begin{proof}
Suppose a position carries $l\ge2$ axes. Take as factors the spans of the axes at the respective positions. The rank-one symmetric matrices at each position have the same kernel and hence are proportional. If there were only one position, the joint evaluation would have rank one. Every product of four of its degree-one pullbacks would then vanish, whereas squaring the trace identity for $\lambda(a,a')=1$ gives $H_0^2\ne0$. Thus Lemma~\ref{bl:cone} applies. The group of the coefficient system at one position acts irreducibly, since a proper invariant subspace would give by transport a proper invariant subspace of $W$.

If $l\ge3$, apply the signed-cover calculation of Lemma~\ref{bl:classicalrank}, which uses only the incidence on the cone. In its $l=3,\ q_0=0$ case the even sign changes identify the system with the augmentation system on four letters. The action on those letters is transitive by irreducibility of that system. Their four vectors on each factor have rank one and the same position since the matrices on that factor are proportional. Thus the ordinary adjunction argument there applies as well.

Let $l=2$. On each factor take also the frame $(e_i+e_j)/2,(e_i-e_j)/2$. These frames are permuted up to sign, and all evaluations are nonconstant by the first moment. They have rank one with the same positions. For each of the two frames the signed cover of the cone is connected by irreducibility and has degree four. Denote the respective sectional genera of the unsigned double covers by $g_1,g_2$. The signed covers have sectional genera $g_i+3+q_0$, since their odd systems are the same. At each meridian the sum of the two unsigned moving ranks is at most the moving rank on the factor. A reflection exchanges the unsigned letters in just one frame, a quarter-turn in both, and minus the identity in neither. Thus
$(2g_1+2)+(2g_2+2)\le10+2q_0$.
On the signed covers the hyperplane classes $H_i$ have square eight. The odd two-forms give $K_iH_i=2g_i-4+2q_0\ge0$. This contradicts the genus bound when $q_0=0$. For $q_0=1$ the calculation on the two ramification curves over $E$ in Lemma~\ref{bl:classicalrank} gives $K_iH_i\ge4$, so $g_i\ge3$ for each $i$, also impossible.
\end{proof}

\begin{lemma}\leavevmode\label{bl:mixedrank}%
\statementmark{3}{Lemma}{A label on several factors}
Let the factors be permuted transitively, each of dimension at least two. Suppose each admits a rank-two evaluation and its supported group acts irreducibly. Every label with nonzero projections to two or more factors has rank two.
\end{lemma}
\begin{proof}
Otherwise $\det Q_v=0$ throughout its orbit. Taking differences independently in the two factors shows that the two spaces of matrices are orthogonal for the polarization of the determinant, because differences of a supported orbit span the factor. Indeed, for supported operations $g_1,g_2$ in the two factors, the alternating sum of the determinants for $g_1g_2v,g_1v,g_2v,v$ is twice the polar pairing of $Q_{(g_1-1)v}$ with $Q_{(g_2-1)v}$. The differences span by irreducibility and the absence of fixed vectors. The two matrix spaces have equal generic dimension $d'$ by transitivity. Orthogonality in the nondegenerate three-dimensional space of symmetric matrices gives $2d'\le3$. If the matrix line in a factor is generated by an invertible matrix, the pullbacks of all invariant one-forms for two independent rational labels are proportional with a common meromorphic ratio $f$. For two independent pulled-back forms $\alpha,\beta$, closedness gives $df\wedge\alpha=df\wedge\beta=0$, hence $df=0$. To exclude a constant ratio, take two independent rational labels $v_1,v_2$ in that factor. On the common splitting cover of degree $D'$ with hyperplane class $H_0$, the pairing
\[
 (a,a')\longmapsto
 \frac1{D'}\int H_0\,X_{v_i}(a)X_{v_j}(a')
\]
is a rational Hodge tensor up to Tate twist. The Hodge group is $\Sp(V,\lambda)$ by Proposition~\ref{gn:monodromy} and the fixed tensor argument. Hence this pairing is $c_{ij}\lambda(a,a')$. Graded commutativity gives $c_{ij}=c_{ji}$, so polarization of the first moment gives $c_{ij}=\langle v_i,v_j\rangle/w$. For a nonzero holomorphic one-form $a$ the Hermitian Gram matrix of the two pullbacks is therefore a positive multiple of $(\langle v_i,v_j\rangle)_{i,j=1,2}$. It is nonsingular, contradicting proportionality over $\CC$. The alternative of an isotropic line contradicts the rank hypothesis.
\end{proof}

\subsection{The finite ranges in dimension six}\label{bl:ranges}

We first give the common arithmetic restrictions and a recurrence for the multiplicities of the weights. Throughout this subsection $n=3$.

\begin{enumerate}
\item Use $N=r+10+w\le39$, $r\ge5$ and $U_r=24(r+4)/(r+1)$. Take $k\le U_r^2(12/N)^6$, $k_0\mid k$, $k/k_0\mid M^6$, $k_0\mid d^2$. For each rank-two test $(O,C,z)$ of \eqref{bl:three}, take $y\mid C$ and
\[
            \frac{2O^2 y^3}{9C^3}\le d\le
                      \frac{9 C^3 z^4 y k_0}{2O^2}.
\]
For $a\mid c$, $ac=d$, use $m_*\mid\gcd(c,d^2/k_0)$, $m_*\mid k_0Cz^2y$, and $\bigl(ac/(\gcd(a,m_*)m_*)\bigr)^2\mid k_0$ by $m_*K\subset S^\perp$. In \eqref{bl:three} use the upper bound for $D_z$ from Subsection~\ref{bl:indices}. Where indicated, round the upper bound for $B$ down to a multiple of $y^2/a$, denoted by $Y$, and impose $2Y^2D_z\ge C$.
\item List entries of $\mathcal U$ as divisors of $m_*$ when all $m_i=1$, in decreasing order with repetitions. For the remaining cases the modified entries are specified in Subsection~\ref{bl:discnumbers}. At least two entries equal $y$ for a nonlinear prime of weight $y$. Test $kh^3\le dU_r,\ dt^3\le U_r$, the conditions on $120dt^3$ in Lemma~\ref{gn:RR}, and the determinant and gluing tests of Subsection~\ref{bl:indices}. Always $b_0\mid u\mid p_R$ and $u<p_R$. Test integrality of $P_X$ on the indicated progressions at four consecutive arguments, sufficient since its degree is three.
\item For each prime $p'\mid m_*$, require at least two entries whose numerator has the highest $p'$-valuation, by the product relation on $p'^{v_{p'}(m_*)-1}K_{(p')}$. When all $m_i=1$, require at least $4(1+\mathbf1_{p'\nmid a})$ entries prime to $p'$. Their number is even for $p'=2$. Indeed on the nondegenerate quotient of $\Lambda/p'\Lambda$ the sum of moving ranks is at least twice the dimension by generation, duality and the parabolic rank formula. The individual ranks are counted by these entries by the transverse table in Section~\ref{sec:parabolic}. For $p'=2$ apply the sign calculation of Subsection~\ref{sec:all-Earithmetic-sub3}, to the meridian product on the symplectic space of dimension two or four.
\end{enumerate}

Fix the type, $s$, and the rank of the evaluations under consideration. Thus $w\le24$, $5\le r\le29-w$. The bounds in \textup{(a)} give $y,k,k_0,d$. For $m_*$ take the divisors of $\gcd(d,d^2/k_0)$ divisible by $y$, and for $a$ the divisors of $d/m_*$ with $a^2\mid d$. In the moment tests put
\[
 Q_z=\operatorname{lcm}\left(
 \frac{d^2/k_0}{\gcd(d^2/k_0,(\gcd(a,zy)\gcd(c,zy))^2)},
 \frac{m_*}{\gcd(m_*,zy)}\right).
\]
Thus the rounded test is $2Y^2d\ge C y^3Q_z$, with
$Y=(y^2/a)\lfloor3C^2a/(2Oy^2)\rfloor$.
For the unrounded test replace $Y$ by $3C^2/(2O)$.

Write $t=A/B'$ in lowest terms. Then $B'\mid12m_*$ and $(B')^3\mid120d$, since each reciprocal multiplied by $m_*$ is integral and $120dt^3\in\ZZ$. Thus $1\le A\le16$ by $120dt^3\le4320$. For the ordinary entries write $1=q_1<\cdots<q_b=m_*$ for the positive divisors of $m_*$. For a prescribed count $v$, upper bound $H$ on their sum and required reciprocal sum $T'/m_*$, let $\mathcal F_i(v,H,T')$ be the set of multiplicities for $q_1,\ldots,q_i$. We use
\begin{equation}\label{bl:weightrec}
 \mathcal F_i(v,H,T')=
 \coprod_{0\le e\le v}
 \mathcal F_{i-1}(v-e,H-eq_i,T'-em_*/q_i)\times\{e\}.
\end{equation}
At $i=0$ take only the empty tuple when $v=T'=0$ and $H\ge0$. At $i\ge1$ the set is empty unless
\[
        H\ge v,\qquad vm_*/q_i\le T'\le vm_*,
        \qquad HT'\ge m_*v^2 .
\]
The last inequality is Cauchy--Schwarz. At $i=2$ the multiplicity of $q_2$ is already $(vm_*-T')/(m_*-m_*/q_2)$. The recurrence follows by removing all entries equal to $q_i$, so each multiset occurs exactly once.

For integral divisorial fibres start with
\[
 v=N,\qquad H=\left\lfloor 12(dU_r/k)^{1/3}\right\rfloor,
 \qquad T'=12m_*t .
\]
For each resulting list use \textup{(b)} and \textup{(c)} with
$\Delta=M^{r-2+w}k^2\prod_{\nu\in\mathcal U}\nu/d^4$.
A row counts one choice of the parameters, multiplicities and orders $(b_0,u)$, irrespective of the number of subgroups with these orders. To test a progression $\alpha+\beta\ZZ$ use
\[
 \sum_{i=0}^j(-1)^{j-i}\binom ji
 P_X(\alpha+i\beta)\in\ZZ,\qquad 0\le j\le3,
\]
by the binomial expansion of the cubic in Lemma~\ref{gn:RR}.

We recall the integral lifting test used with these ranges. Suppose the extension of the dual labels has finite quotient $F'$. Assume that nonlinear tangent inertias act trivially on $F'$ and admit fixed representatives of generators. Suppose all $m_i=1$ and, for each $p'\mid |F'|$, the action on the $p'$-primary part of $F'$ factors through a $p'$-group. Then the dual labels lift on the star. Indeed the obstruction of the moving pencil has coefficients in the dual of $F'$ tensored with the free coefficient lattice of the dual torus. After filling the ordinary tangencies the other punctures are individually marked. Each primary part of the finite dual has a filtration with constant simple factors. The cohomology sequences give a filtration $0=F_0\subset\cdots\subset F_e$ on the first cohomology of the punctured pencil with this primary coefficient group, with trivial successive quotients. For the corresponding flat homomorphism $\varphi$ from $\Lambda$, Lefschetz surjectivity and moving generation give, for $1\le j\le e$,
\[
 \varphi(\Lambda)\subset F_j\quad\Longrightarrow\quad
 \varphi(\Lambda)=\sum_i(T_i-1)\varphi(\Lambda)\subset F_{j-1}.
\]
Thus every primary obstruction vanishes. This also explains the use of finite groups of exponent greater than $p'$. We will explicitly restrict the coefficient lattice when this generation assertion is unavailable.

\subsection{Repeated exceptional factors in dimension six}

Here all $m_i=1$. Indeed a disconnected nonlinear prime would have been chosen first, contrary to Proposition~\ref{ang:end}, and a disconnected hyperplane is excluded by Lemma~\ref{ang:weights}.

\begin{lemma}\leavevmode\label{bl:excone}%
\statementmark{3}{Lemma}{Rank-one roots in the exceptional case}
If the roots of repeated exceptional factors have rank one, then $s=2$, $y=1$ and $S\subset S^\perp$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{bl:cone}. The type $E_8$ is excluded by unimodularity. In $E_6^2$ averaging the signed permutation action on the two discriminant groups over $\FF_3$ gives an invariant lift of $x$ modulo $\mathcal J$. It is nonzero in both coordinates. Thus the diagram signs can be removed. In $E_7$ the diagram action is trivial.

In the dual plane $b^\perp$ the position surface cuts out a smooth conic. A general pencil $D\simeq\PP^1$ of the star projects this conic from a general point. The two simple tangencies interchange the factors by inverse isometries, since they avoid the branch points on the conic. At each other branch point only one factor moves, with moving rank at most two. Indeed the projection separates the finitely many branch points on the conic. Use the nonlinear tangency bound on horizontal curves and the ruling bound in Lemma~\ref{bl:cone}.

Let $D^\circ$ be the open of good lines. Every rationally parabolic class in $H^1(D^\circ,R^*)$ lies in both images
\[
 H_c^1(D^\circ,R^*)\longrightarrow H^1(D^\circ,R^*)
 \longleftarrow H^1(D^\circ,R).
\]
For an interchange $\tau$ the coinvariants of $R^*$ are free. At a supported inertia $\tau$ the operation lies in the Weyl group. In its moving space $W'$ one has
$R^*\cap W'=R\cap W'=(1-\tau)R^*$.
Indeed by the pointwise stabilizer theorem for Weyl groups the moving root system in positive rank is $A_1,A_2$ or $A_1^2$. Its nonzero discriminant norms modulo $2\ZZ$ are among $1/2,2/3,1$, excluding $4/3,3/2$. Thus its root lattice equals both intersections. Projection of $R^*$ onto $W'$ is the dual of this primitive lattice, and $1-\tau$ maps that dual onto the root lattice by the determinants $2,3,4$, respectively. This proves integral local parabolicity, giving the first image. In a cocycle modulo $R$ only the two interchanges can have nonzero values. Kill the first by a coboundary, hence the second by the meridian relation. This gives the other image. Consequently the parabolic pairing with the root form is integral, by compactly supported cup product.

For $v\in R$ use the evaluations $\nu_{v/y}$ in $A_b^\vee$ and $\Phi_v$ in $A_b/G_o$ of Lemma~\ref{jac:dual} and Proposition~\ref{jac:affine}. Both are additive and equivariant. For $\Phi_v$, the mixed class of the symplectic form on a line lies in $T_{\CC}$ by invariance. Its integrals on sections with free periods differing by $v\in W_0$ therefore agree by Proposition~\ref{per:saturation} and its mixed pairing formula. All these periods occur on one twist by Lemma~\ref{jac:twist}. Fixing a free period $p_0$, the evaluation $\Phi_v$ is the difference of evaluations of sections of periods $p_0+v,p_0$ modulo $G_o$. It is independent of $p_0$ on that twist by uniqueness modulo $G_o$, so the differences add.

Composition with a character of the underlying real torus, indexed by $a\in\Lambda$ or $a\in D_o$, respectively, gives a section of $\Hom(R,\RR/\ZZ)$ on $D^\circ$. Its logarithm cocycle lies in $H^1(D^\circ,R^*)$ and is rationally parabolic, since on a finite splitting cover the evaluations extend to the compactified curve. To compute the pairing pull back to this curve and divide by the degree. The compactly supported lift gives the usual extended degree-one class there, by injectivity of restriction from the compact curve. With $v_i$ orthonormal for the root form the contractions are the sums over $i$ of the products of $X_{v_i/y}$ and of $X_{v_i}$, respectively, on the two arguments. Thus Proposition~\ref{jac:moments} gives $\lambda/y$ on $\Lambda$ and $y\lambda$ on $D_o$. Integrality and primitivity of $\lambda$ give $y=1$ and $\lambda(D_o,D_o)\subset\ZZ$.
\end{proof}

\begin{proposition}\leavevmode\label{bl:repeatE}%
\statementmark{3}{Proposition}{Repeated exceptional factors}
No repeated exceptional factors occur.
\end{proposition}
\begin{proof}
Put $p=9-l$ as before. The possibilities are $s=2,3,4$ for $E_6$ and $s=2,3$ for $E_7$. In rank one use Lemma~\ref{bl:excone}, so $|S|\mid k,\ d\le k$. In rank two the root orbit has $O=72s,126s$, respectively, and $C=24,36$. Apply \eqref{bl:three} with $z=1$. In $E_6^2$ the invariant lift of the preceding proof can always be chosen with both components minuscule, since the averaging only uses the action on the two discriminant groups. Its class is orthogonal to $\mathcal J$, which is zero or the anti-diagonal in the chosen orientations. If $3\nmid y$, then $\mathcal B=0$ by anisotropy of the discriminant plane.

Use Subsection~\ref{bl:ranges} with the progression $2p^2h+2p\ZZ$, and in $E_6^2$ also $2(h-8y/3)+2\ZZ$. For rank one take $s=2$, $y=1$ and $|S|\mid k$ in place of the rank-two tests. For rank two use the unrounded root estimate. Formula~\eqref{bl:weightrec} gives
\[
\begin{array}{c|rrr}
 &\text{rank one}&\text{rank two, } y=1&\text{rank two, } y=2\\\hline
 E_6^2&0&0&0\\
 E_6^3&0&1&0\\
 E_6^4&0&0&0\\
 E_7^2&1&13&8\\
 E_7^3&0&1&0
\end{array}
\]
No other $y$ occurs. The two rows with $s=3$ have $b_0=p,\ u=p^2,\ y=\Delta=1$. For $E_7$ the line $\mathcal B$ has all coordinates nonzero by transitivity, contradicting integrality of its norm $9/2\bmod\ZZ$. For $E_6$, $r=8$, $H=T$ has determinant three, and $W_0$ is even by odd index. Since $L$ is unimodular, $J^\vee=W_0$. Hence $\mu=3$ by Corollary~\ref{per:glue}. The rank-five unimodular part of $H$ at three contradicts Lemma~\ref{per:cusp}.

All remaining rows are $E_7^2$. The sole rank-one row has $r=12,\ d=y=m_*=1,\ h=t=3,\ b_0=u=2$. Thus $H=T$ is unimodular of signature $(2,8)$, hence odd. Take $b'=2$ in Proposition~\ref{per:formula}. Since $2x\in R$, one gets $q(E)/2=2h_x+(\zeta,\zeta)/2$ for arbitrary $\zeta\in T$, with $2h_x$ integral. Odd norm gives a half-integer, impossible for $P_X(z')=\binom{z'+4}{3}$.

Let the roots have rank two. On either $E_7$ factor the quartic agrees on roots and minuscule weights with its spherical average by Lemma~\ref{bl:rot}. For a root $\alpha$ and a minuscule weight $v$ of that factor,
\[
 F_2(v)=\left(\frac{\|v\|^2}{\|\alpha\|^2}\right)^2 F_2(\alpha)
       =\frac9{16}F_2(\alpha)>0 .
\]
Thus the minuscule evaluations have rank two. The weights divided by $y$ lift on the dual side. Indeed $\mathcal J$ is zero or the diagonal by transitivity and properness. In the latter case the extension quotient has order two, generated by a weight on either factor. Each nonlinear tangent inertia is supported on one factor. An interchange would move at least seven dimensions, and two nontrivial restrictions would have to be reflections, giving two eigenvalues $-1$. The untouched factor therefore gives a fixed representative. Apply the lifting test in Subsection~\ref{bl:ranges}. On the minuscule orbit $O=112,C=12$, hence $B\le27/14$, $aB/y^2\in\ZZ_{>0}$ and $d/y^3\ge6/B^2$. This rules out $y=2,a=2$, and $y=a=1,d\le4$. The only remaining row has $r=6,\ y=1,\ m_*=2,\ d=4,\ h=7/2,\ t=2,\ b_0=u=1$, $|\det T|=16$. The representative $\xi$ consists of two minuscule weights. Thus \eqref{bl:cosets} includes $1+(\zeta,\zeta)/2$ for all $\zeta\in T^\vee$. Here $P_X(z')=2(z'+1)(z'+2)(z'+3)/3$ is nonintegral when $v_2(z')<0$. Hence every norm in $T^\vee$ is even at two, forcing $T^\vee\subseteq T$ there by polarization, a contradiction.
\end{proof}

\subsection{Factors of type \texorpdfstring{$A$}{A} with integral divisorial fibres}

We now assume all $m_i=1$ and $R=A_{p-1}^s$, with $p=3$ or $p\ge5$. The integer $p$ need not be prime. Use $f_i=e_i-p^{-1}\sum_j e_j$, with the index of the factor specified when necessary. The $sp(p-1)$ roots have $C=2p$, taking both orientations if necessary. The bound in \eqref{bl:three} is $B\le6p/w$, $D_1\ge w^2/(36p)$. In the repeated case they have rank two by Lemma~\ref{bl:classicalrank}. We use Subsection~\ref{bl:ranges} with the rounded bound for the roots and the progression $2p^2 h+2p\ZZ$.

\begin{proposition}\leavevmode\label{bl:Arepeat}%
\statementmark{3}{Proposition}{Repeated factors on five or more letters}
If $p\ge5$, then $s=1$.
\end{proposition}
\begin{proof}
For $s\ge2$ take $5\le p\le13$ and $s\le24/(p-1)$. Formula~\eqref{bl:weightrec} gives the following nonzero counts, separated by $m_*$. All have $y=1$ except three with $(p,s,m_*,y)=(5,2,4,2)$.
\[
\begin{array}{c|rrrr}
 (p,s)\backslash m_*&1&2&3&4\\\hline
 (5,2)&4&5&0&12\\
 (5,3)&1&1&0&0\\
 (6,2)&3&41&5&17\\
 (7,2)&1&2&0&1\\
 (8,2)&3&0&0&0\\
 (9,2)&2&0&0&0
\end{array}
\]
For $p=5,7$ one has $p\nmid m_*y$. Thus $L$ is unimodular at $p$ and $\mathcal J=\mathcal B^\perp$ on the discriminant group there. The invariant character gives a nonzero invariant functional on $\mathcal B$. Average a vector where it does not vanish over the signed permutation image, whose order is prime to $p$. This gives an invariant vector in $\mathcal B$ with coordinates equal up to sign by transitivity. Its self-pairing has denominator $p$, contrary to integrality.

For $p=6$, $y=1$. The three-primary discriminant plane is anisotropic, so $\mathcal B_{(3)}=0$. Then $\mathcal J_{(3)}$ is pointwise fixed and has dimension at most one by factor interchange. This forces $3\mid m_*$, by the determinant test. The remaining entries have $r=6,\ m_*=k=d=3,\ h=8/3,\ t=2,\ \Delta=3$. Now $\mathcal J_{(3)}$ has dimension one and the signed interchange has eigenvalues $1,-1$. There is no fixed vector in the quotient by $\mathcal J_{(3)}$. At two, unimodularity gives $\mathcal J_{(2)}=\mathcal B_{(2)}^\perp$. If $\mathcal B_{(2)}=0$ the binary permutation plane would be fixed pointwise. Therefore both subgroups at two are the diagonal. We may take $\xi=f_1+f_2+f_3$ in one factor, of square $3/2$, representing $x$ modulo $J$. Since $2\xi\in R$, Proposition~\ref{per:formula} gives $z'=2(h-3/2)=7/3$. But $P_X(z')=(z'+2)^3/2$ is nonintegral.

For $p=8$, $m_*=d=y=1$. Adjoining all $f_i$ to $J^\vee$ gives a two-group with two-group action. A nonlinear inertia is supported on one factor, acts by permutations and fixes at least one letter there by the moving rank bound. Thus all $f_i$ lift by Subsection~\ref{bl:ranges}. By Lemma~\ref{bl:classicalrank} both signs of these labels give a set of size $32$ of rank two with $C=2$. Then $B$ is a positive integer at most $3/16$, impossible.

For $p=9$, $m_*=d=y=1,\ r=10$. The lattice $W_0=J^\vee$ is even by odd index over $R$. Corollary~\ref{per:glue} gives $3\mid\mu$, whereas $H=T$ has rank eight with determinant of order $u/b_0\le9$. Its unimodular part at three has rank at least six, contradicting Lemma~\ref{per:cusp}.
\end{proof}

\begin{proposition}\leavevmode\label{bl:Atwo}%
\statementmark{3}{Proposition}{Repeated factors on three letters}
For $p=3$ one has $s=1$.
\end{proposition}
\begin{proof}
Use the same root tests for $s\ge2$. For an ordinary permutation action, whenever the $f_i/y$ lift to dual evaluations the bounds of \eqref{bl:three} with $O=3s,C=1,z=3$ give
\begin{equation}\label{bl:Athree}
               y=1,\qquad a\ge2s,\qquad D_3\ge2s^2 .
\end{equation}
Indeed $B\le1/(2s)$ and $aB/y^2$ is a positive integer by Lemma~\ref{bl:classicalrank} and \eqref{bl:three}. The first moment gives $y\mid1$, and the Gauss bound gives $2B^2D_3\ge1$. The root tests in \eqref{bl:weightrec} give
\[
\begin{array}{c|rrrr}
 s\backslash y&1&2&3&6\\\hline
 2&3266&5653&5633&1074\\
 3&393&332&1152&105\\
 4&24&4&0&0\\
 5&2&0&0&0\\
 6\le s\le12&0&0&0&0
\end{array}
\]

For $s=4,5$ all rows have $3\nmid y$. Choose a transitive subgroup of the signed permutation image of order prime to three. On four positions use a Sylow two-subgroup containing a Sylow two-subgroup of a point stabilizer, and on five positions a five-cycle, taking the inverse image under the sign kernel. If $3\nmid m_*$, averaging as for $p=5,7$ in Proposition~\ref{bl:Arepeat} gives a contradiction. Otherwise $s=4,\ u\ge9$. Average a lift of $x$ modulo $\mathcal J$ over the chosen subgroup. Its class in the discriminant group is a vector $v$ with all entries equal up to sign and nonzero norm. The invariant space is the line of $v$, so $\mathcal J\subset v^\perp$ by averaging, and $\mathcal J$ has no trivial quotient. Hence $\mathcal J=\mathcal B$ is totally isotropic of dimension at least two in a nondegenerate three-space, a contradiction.

For $s=2$ the action is ordinary after choosing orientations by averaging on $\FF_3^2$. If $\mathcal J=0$, use \eqref{bl:Athree} and the representative $\xi=(f_i,f_j)$, of rank two by Lemma~\ref{bl:mixedrank}. Here $\|\xi\|^2=4/3$, $O=9$ and $L_2(\xi)\le3/2$. Otherwise $\mathcal J$ is the anti-diagonal. Take $\xi$ a single $f_i$ of norm squared $2y/3$. Then $O=6,\ L_2(\xi)\le y^2/4$. Thus $ky^2\ge4d,\ ky^3\ge8d$ by \eqref{bl:aff}. Also $3\mid m_*/y$, since
$(m_*/y)\mathcal J^\perp\subseteq\mathcal B$ by $m_*P\subseteq L$, and $\mathcal J^\perp$ is the diagonal. For $3\nmid y$ in this latter case the multiplicity $b_\xi$ is divisible by three by pairing with $\mathcal J$, so $h_\xi\le2/3$. In the other cases $h_\xi\le2$. Of the $4296$ rows with $u=1$, condition~\eqref{bl:Athree}, using $D_3\le d/(y^3Q_3)$, leaves $33$. Of the $11330$ rows with $u=3$, conditions $3\mid m_*/y$, $ky^2\ge4d$, $ky^3\ge8d$ leave seven. In both lists the indicated upper bounds on $h_\xi$ exclude every row.

Let $s=3$. The kernel of the action of the signed permutation image on the three positions is trivial by the averaging argument in Proposition~\ref{bl:high}. Thus the action on $\FF_3^3$ is ordinary or its twist by sign, since after coherent choices it is determined by the character of one stabilizer. For a three-cycle the invariant subspaces are $0$, the constant line, the zero-sum plane and the entire space, by its single Jordan block.

In the ordinary case with $u\le3$ all $f_i/y$ have integral dual evaluations. In fact $\mathcal J$ is zero or the constant line. Thus the extension quotient is zero or constant of order three. A nonlinear tangent inertia cannot interchange two factors, since in moving rank two an interchange gives two eigenvalues $-1$. Thus it fixes at least one of the three factors pointwise. A letter there represents a generator in the nontrivial case. Apply \eqref{bl:Athree}. For the zero-sum plane the invariant class is represented by a single $f_i$ with orbit size nine. In particular $ky^2\ge6d$ by \eqref{bl:aff}. For $u=1,3,9$ the respective counts $177,611,1194$ all become zero under these tests.

For the sign twist, a nonzero invariant in the quotient requires $\mathcal J$ to be the constant line, since the top and bottom factors carry the sign. Hence $\mathcal B=\mathcal J$ by triviality of the gluing action. Take $\xi=(f_i,-f_j,0)$, up to an overall sign. Its class generates the zero-sum plane modulo the constant line. It has rank two by Lemma~\ref{bl:mixedrank}, squared norm $4y/3$ and orbit size $27$. Since $\xi/y\in J^\vee$, we have $C=6,\ B\le2,\ aB/y^2\in\ZZ,\ B^2D_1\ge3$. Of the $360$ rows with $b_0=u=3$, the bounds $4d\ge3y^3Q_1$ and $h_\xi\le2$ leave eight. Integrality on $2h_\xi+2\ZZ$ leaves $(y,a,d,k,h_\xi)=(2,2,24,12,1)$, $(3,3,27,9,1/3)$.
In both cases $D_1\le d/(y^3Q_1)=1$. By \eqref{bl:aff} we have $B=c_Zd/(ky^2)$ with $c_Zh_\xi=1,2$. In the first case $B\le1$, contrary to $B^2D_1\ge3$. In the second $B=1,2$ and $aB/y^2$ is nonintegral.
\end{proof}

\begin{lemma}\leavevmode\label{bl:singleweight}%
\statementmark{3}{Lemma}{Ranks of the fundamental weights}
Let $s=1$ in type $A_{p-1}$, with $p=3$ or $p\ge5$. If $f_i$ has rank two, then so do the roots and all fundamental weights $\omega_j=\sum_{i=1}^j f_i$.
\end{lemma}
\begin{proof}
The assertion for roots follows from the simple-root observation before Lemma~\ref{bl:cone}. Suppose $2\le j\le p-2$ and $\omega_j$ has rank one. By transitivity on $j$-subsets the quadratic form $Q(v)=\det Q_v$, of rank at most three, vanishes on every $j$-letter sum. Taking differences in two independent positions gives $Q(e_i-e_k,e_a-e_b)=0$ for four distinct indices, using the polar form. Hence $Q(v)=\sum c_i v_i^2$ on the sum-zero space. Indeed for a symmetric matrix extension the difference of two rows is constant off their two indices. These constants are additive in the row indices by using an unused column. Subtracting a matrix with entries $u_i+u_j$ for suitable $u_i$ thus leaves a diagonal matrix. The diagonal entries are unique by testing all differences. For $2j\ne p$, comparison of two $j$-subsets differing in one index makes the $c_i$ equal, hence zero. For $2j=p\ge6$, either all vanish identically or all are nonzero at a general point by transitivity. In the latter case the rank is at least $p-2>3$, by restriction of the diagonal pairing to a hyperplane. Vanishing contradicts the rank of $f_i$.
\end{proof}

\begin{proposition}\leavevmode\label{bl:singleA}%
\statementmark{3}{Proposition}{A single A factor with integral fibres}
For a single factor as in Lemma~\ref{bl:singleweight} with all $m_i=1$, the weights $f_i$ have rank one and the action is ordinary.
\end{proposition}
\begin{proof}
Suppose their rank is two. Choose $1\le j\le p/(2u)$ with $\xi=\omega_j$ representing $x$ modulo $J$, up to sign. In the signed case $2ju=p$, $u\mid2b_0$, $p\mid2jb_0$, by invariance and the gluing action. The cyclic discriminant pairing gives $ub_0\mid yp$ by integrality on $W_0\times J$, and $p\mid (m_*/y)ub_0$ by $(m_*/y)\mathcal J^\perp\subseteq\mathcal B$.

Take $m'=1$ in the ordinary case and the odd part of $u$ in the signed case. The $m'f_i/y$ lift to dual evaluations. For $p=3$ we have $J=R$ since $R^*/R$ has prime order and $x\notin J$. For $p\ge5$, every nonlinear inertia permutes the letters by a transposition or three-cycle and hence fixes a letter, by the sign argument of Lemma~\ref{bl:classicalrank}. The quotient for adjoining these labels is constant in the ordinary case, and a two-group with two-group action in the signed case. Apply Subsection~\ref{bl:ranges}. Set $e=\gcd(j,p/u)$ and $z=e/\gcd(e,m')$. Then $zm'f_i\in J+\ZZ x$. Use \eqref{bl:three} with the rounded upper bounds for the roots and for these weights. The latter have $(O,C)=(p,1)$ or $(2p,2m'^2)$.

By Lemma~\ref{bl:singleweight}, \eqref{bl:aff} applies with $h_\xi=h-yj(p-j)/p$. The multiplicity $b_\xi$ is divisible by $v=u/\gcd(u,2yj)$, by the pairing with $\mathcal J$ in Proposition~\ref{per:formula}. Hence $h_\xi\le2/v$ and, for $h_\xi>0$, one of $1/h_\xi,2/h_\xi$ belongs to $v\ZZ$. Test the progression of multiplicity $\operatorname{lcm}(2,u/\gcd(u,yj))$.

Take $p=3$ or $5\le p\le25$. For $p=3$ the signed case is excluded by $2ju=p$. With the multiplicity just specified, formula~\eqref{bl:weightrec} leaves only $p=6$ and the following rows.
\[
\begin{array}{c|ccc|rr}
 \text{action}&u&j&y&r=5&r=6\\\hline
 \text{ordinary}&1&3&1&2&0\\
 \text{signed}&1&3&1&6&0\\
 \text{signed}&3&1&3&1&0\\
 \text{signed}&3&1&6&17&4
\end{array}
\] For $u=1$ one has $j=3,\ y=1,\ h_\xi=2$. The orbit has size $20$, $L_1(\xi)=6,\ L_2(\xi)\le27/10$. But $c_Z=1$ and \eqref{bl:aff} gives $L_2(\xi)\ge3$.

Otherwise $u=b_0=3,\ j=1,\ y=3,6,\ h_\xi=1,2$. The orbit consists of the twelve signed weights. Thus $L_1(\xi)=2y,\ L_2(\xi)\le y^2/2$. Moreover $3\xi/y\in J^\vee$, so on the affine target the coefficient lattice contains $D_o+(3/y)\Lambda$. Its index over $D_o$ is at least $(y/3)^2$, by the unit elementary plane in $\Lambda$ and $D_o\subseteq\Lambda^\#$. Lemma~\ref{bl:gauss} gives $kL_2(\xi)^2/d\ge y(y/3)^2$. In the four rows with $r=6$ we have $y=6,\ d=216,\ h_\xi=2$, so $c_Z=1$. For $k=9$ we obtain $L_2(\xi)=24>18$, and for $k=18$ we obtain $kL_2(\xi)^2/d=12<24$. Thus $r=5$. Inserting $L_2(\xi)=c_Zd/k,\ c_Z h_\xi=1,2$ leaves
\[
 (y,d,k,h_\xi,|\det T|)=(3,108,27,2,6),\quad
             (6,216,27,1,4),\quad(6,288,48,1,4).
\]
Here $|\det T|=3\Delta/(2y^5)$, $L=W_0\perp T$, $W_0$ is even by odd index, and $\xi$ pairs integrally with $W_0$.

For $y=3$, $c_Z h_\xi\le2$ and $b_\xi\mid c_Z$ give $b_\xi=1$. The congruence defining $b_\xi$ on $T\perp W_0$ gives $(p,p)\in2\ZZ$ for $p\in T$. Thus Proposition~\ref{per:formula} with $b'=1$ and $v=\zeta$ gives $P_X(1+(\zeta,\zeta)/2)\in\ZZ$ for every $\zeta\in T^\vee$. Since $v_2(\det T)=1$, the only nonunimodular Jordan summand at two is a line of scale two. A dual generator on that line has norm of valuation $-1$, and approximation in $T^\vee$ gives $\zeta$ of the same norm valuation. With $d=108,t=2/3$, the polynomial has leading coefficient $18$ and all lower coefficients two-integral. Its value is nonintegral.

For $y=6$ one has $t=1/2$. With $\eta\in T^\vee$ characteristic, Proposition~\ref{per:formula} gives $2z'=1+(\eta/2+\zeta,\eta/2+\zeta)$ for every $\zeta\in T^\vee$. In the variable $v'=2z'$ the polynomial is $v'(v'+1)(v'+2)d/48+4(v'+1)$. Since $v_2(d/48)=-1,1$, integrality requires $v'\in\ZZ_2$. Adding the values of $v'$ at $\zeta$ and $-\zeta$ and subtracting twice its value at zero gives $2(\zeta,\zeta)\in\ZZ_2$. This excludes a scale-four line, whose dual generator would have norm of valuation $-2$. Thus the rank-three determinant-four lattice is a unit line plus twice a unimodular binary lattice locally. Put $T_2=T\otimes\ZZ_2$. Take $\eta\in T^\vee$ congruent modulo $4T_2^\vee$ to a local characteristic functional with odd coordinate on the line and zero binary part. Then $\eta$ is characteristic and $(\eta,\eta)/4\notin\ZZ_2$, a contradiction.

The rank-one case has no simultaneous sign by the incidence argument of Lemma~\ref{ang:signedA}, which uses primitivity, and transitivity of the supported alternating permutations on single letters.
\end{proof}

\subsection{Repeated \texorpdfstring{$D_l$}{D l} with integral divisorial fibres}

Assume $R=D_l^s$, $l\ge3,\ s\ge2$, with all $m_i=1$. In coordinates write $e_i$ for the signed unit vectors, of norm squared $y$.

\begin{lemma}\leavevmode\label{bl:trial}%
\statementmark{3}{Lemma}{Equivariant frames}
An equivariant choice of frames exists.
\end{lemma}
\begin{proof}
It suffices to treat $l=4$. Suppose a factor stabilizer permutes its three frames transitively. For $s=2,3$ the subgroup fixing all factors has index at most two in that stabilizer, so its diagram image still projects onto a group containing a three-cycle. Intersect the diagram image in $\mathfrak S_3^s$ with $\mathfrak A_3^s$. By squaring and transitivity this odd-order subgroup still projects onto a three-cycle at every factor. It has no invariants in the product of discriminant planes, so by averaging none in any quotient, a contradiction.

For $s\ge4$ the roots have rank two by Lemmas~\ref{bl:rot} and \ref{bl:cone}. With $C=12,O=6w$, \eqref{bl:three} gives $D_1\ge w^2/216>1$. Since $N\ge31$, $k\le4$, whereas $k\ge y^2(w^2/216)^2$. Hence $y=1$, $D_1=k/d>1$, giving $d=2,k=4$ since $k\mid d^2$. Now $m_*=1,\ t=N/12$ and $2t^3\le36$ give $N=31$, contrary to $120dt^3\in\ZZ$.
\end{proof}

In a chosen equivariant frame the quotient for adjoining $e_i/y$ to $J^\vee$ is a quotient of the binary permutation representation on the $s$ factors. A nonlinear tangent inertia cannot exchange factors. Each generator has a fixed representative for such inertia. Indeed, a reflection affects at most two axes, and a rank-two operation has no eigenvalue $-1$, so is a positive three-cycle or negative two-cycle. Even for a positive three-cycle on all of $D_3$, the signed sum of its three vectors fixed by the cycle represents the class of the axis, by odd coordinate sum. Thus Subsection~\ref{bl:ranges} gives the lifts whenever the permutation image is a two-group.

By Lemma~\ref{bl:classicalrank} we have rank two for roots and axes. Use Subsection~\ref{bl:ranges} with $(O,C,z)=(2w(l-1),4(l-1),1)$ for roots, with the rounded upper bound. For the labels $m'e_i$ take $m'=1$ for $s=2$ and $m'=2$ otherwise. The corresponding triple is $(2w,2m'^2,2/m')$. For the axes require $3C^2a\ge4wy^2$. Use the progression $2e_R^2h+2e_R\ZZ$ with $e_R=2,4$ for $l$ even, odd respectively. For $3\le l\le12$, $2\le s\le24/l$, the nonzero counts from \eqref{bl:weightrec}, using the unrounded estimate for the axes, are
\[
\begin{array}{c|rrrrr}
 (l,s)&(3,2)&(3,3)&(3,4)&(4,3)&(5,3)\\\hline
 y=1&523&53&55&40&3\\
 y=2&19&8&14&0&0
\end{array}
\]

\begin{proposition}\leavevmode\label{bl:Dmany}%
\statementmark{3}{Proposition}{Three or more D factors}
There are no repeated factors of type $D_l$ with $s\ge3$ under these hypotheses.
\end{proposition}
\begin{proof}
The list for these $s$ has $l=3,\ s=3,4,\ y=1,2$, or $l=4,5,\ s=3,\ y=1$. Always $a\le2$. We prove that the dual axis lifts exist in some equivariant frame. The resulting bound $B\le3/w,\ aB/y^2\in\ZZ_{>0}$ will be impossible since $w\ge9$.

For $l=3$ and permutation image not a two-group, that image contains $\mathfrak A_s$ by transitivity. Reduce $\mathcal B\subseteq\mathcal J\subseteq(\ZZ/4)^s$ modulo two. The reduction of $\mathcal B$ is totally isotropic for the dot product by integrality and the discriminant entry $3y/4$ on a generator. If the reduction of a member of $\mathcal J$ is nonconstant, subtracting its translate by a suitable three-cycle gives a weight-two vector in the reduction of $\mathcal B$. All pairs then occur, contrary to isotropy. Thus all the reductions in $\mathcal J$ are constant, so the axis classes give identical functionals on $\mathcal J$. The extension quotient has order at most two.

For $l=4,5$ lift a three-cycle of factors and take a power prime to three so it has order three on the discriminant group. This is possible since the frame stabilizer has diagram image of order at most two. Choose identifications by this three-cycle, so it acts by ordinary permutations. Split into the constant and zero-sum parts by averaging. The zero-sum part of $\mathcal J$ belongs to $\mathcal B$, hence is isotropic. In $D_5$ the discriminant entry $5/4$ on a generator forces all three entries of an isotropic vector to be even by reduction modulo four. Thus each member of $\mathcal J$ has the same parity on every factor, giving the same conclusion as above.

In $D_4$ denote by $A_0$ the binary discriminant plane and by $V_0$ the binary zero-sum plane of the three-cycle. The zero-sum part of $\mathcal J$ is an isotropic submodule of $V_0\otimes A_0$, so is zero or $V_0\otimes\langle\beta\rangle$ for some $0\ne\beta\in A_0$. Indeed it has dimension at most two and is a sum of simple planes. In the graph description in two copies of $V_0$ its intertwiner is self-adjoint for the dot product. The endomorphism field is $\FF_4$ with adjoint inverting the three-cycle, hence fixed field $\FF_2$. If the zero-sum part is nonzero, all elements of $\mathcal J$ supported at exactly two positions are the pairs of entries $\beta$, since a vanishing coordinate makes the constant part a multiple of $\beta$. This selects an equivariant frame, with identical functionals on $\mathcal J$ for its axis classes. If the zero-sum part is zero the original frame has that property. Thus the lifting test applies in each case.
\end{proof}

\begin{proposition}\leavevmode\label{bl:Dtwo}%
\statementmark{3}{Proposition}{Two D factors}
There are no repeated factors of type $D_l$ with $s=2$ under these hypotheses.
\end{proposition}
\begin{proof}
The calculation gives only $l=3$, with $y=1,\ a=2,4$ or $y=2,\ a=8,12$. If $a=2y^2$, equality holds in the axis estimate $B\le1/2$. Thus no inertia can have a negative cycle, since the corresponding moving space would contain an axis. In particular a nonlinear inertia has trivial diagram action on $D_3=A_3$, hence is a permutation of four letters by a transposition or a three-cycle. It fixes a spin representative in each factor. The extension quotient for adjoining the spin weights divided by $y$ is a two-group with two-group action, since the diagram and factor action is by signed permutations of two positions. Subsection~\ref{bl:ranges} gives integral dual lifts. For the union of the $16$ spin labels $C=2$ and $B\le3/8$, contrary to rank two and $B\ge y^2/a$.

The remaining rows have $y=1,\ a=4,\ d=32,\ k=8,16$, or $y=2,\ a=12,\ d=288,\ k=36$. If $(J+\ZZ x)/R$ contains a one-factor axis, \eqref{bl:three} gives $D_1\ge4$ by the axis estimate with $z=1$. For $y=1$, $D_1=k/d$. For $y=2$, $|2S|\ge|S|/16=144$. Neither is possible. Thus both projections of $(J+\ZZ x)/R$ into $\ZZ/4$ are injective, since every nonzero subgroup contains the order-two element. By transitivity this group is a diagonal of order two or four, up to sign. A minimal representative $\xi$ of $x+J$ is either a pair of axes with $\mathcal J=0$, or a pair of spin weights. Both have rank two by Lemma~\ref{bl:mixedrank}.

For $y=2$ we have $h=13/2$, hence $h_\xi>2$. For $y=1$ we have $h=7/2,4,9/2,5$, whereas $\|\xi\|^2=2,3/2$. Thus \eqref{bl:aff} forces $h_\xi=2,\ c_Z=b_\xi=1$. In the spin case $h=7/2$ and the orbit has at most $32$ labels, since $u\le2$ and each class has $16$ shortest representatives. Hence $L_2(\xi)\le3$, giving $k=16$.

In the remaining rows $d=32,t=1$, and $P_X(z')=4\binom{2z'+3}{3}$. Since $b_\xi=1$, the value $z'=1+(\zeta,\zeta)/2$ occurs for every $\zeta\in H$. Negative valuation of $(\zeta,\zeta)$ at two would give valuation $1+3v_2((\zeta,\zeta))<0$ for the polynomial. Hence the doubled pairing on $H$ is even integral at two. We obtain
$-v_2(\det H)=v_2(\Delta)-4+2v_2(b_0)\le r-2$
by the determinant of $W_0$, with equality possible only in even rank. The spin case has $r=5,\Delta=128$, impossible. For the axes $h=4,\ \mathcal J=0$ and either $r=5,\Delta=128,512$ or $r=6,\Delta=256,1024$. Only $r=6,\Delta=256$ satisfies the bound. The doubled pairing is now even unimodular of rank four. Its nonsingular quadratic reduction has a nonzero zero, which lifts by Hensel's lemma. Hence the constituent of exponent $-1$ is isotropic, contradicting Lemma~\ref{per:cusp}.
\end{proof}

\subsection{Component groups in type \texorpdfstring{$A$}{A} and in repeated \texorpdfstring{$D_l$}{D l}}\label{bl:discnumbers}

Suppose some $m_i>1$. By Proposition~\ref{ang:end} and Corollary~\ref{ang:large}, for the cases of this subsection we can choose either
\begin{enumerate}
\item a disconnected nonlinear nodal prime of component order three with $R=A_2^s,\ s=1,2$, or
\item a geometrically integral nonlinear prime with $R=A_{p-1}^s,\ p=3$ or $p\ge5$, or $R=D_l^s,\ l\ge3,\ s\ge2$, when all disconnected primes are linear.
\end{enumerate}
In type $A$ with $s=1$ we treat rank-two $f_i$. When they have rank one the action is ordinary by Lemma~\ref{ang:signedA}, and we use Section~\ref{ch:surfaces}.

\begin{lemma}\leavevmode\label{bl:an}%
\statementmark{3}{Lemma}{The factors at a nonlinear disconnected prime}
In the first case $J=R$ and the orientations of all factors can be chosen so that $x$ is represented by one $f_i$ in each factor. In the rank-two calculation $y=1$.
\end{lemma}
\begin{proof}
For $s=1$ the first assertion follows from $\delta\ne0$. For $s=2$ the degree is two and the two boundary lines of Lemma~\ref{ang:gram} give the two $A_2$ factors. Orient adjacent simple roots $\alpha,\beta$ in one factor with scalar product $-1$. Their boundary residues agree modulo three since $-1\equiv2\bmod3$. For every $v\in L$ the cap calculation of Lemma~\ref{ang:gram} gives $(\alpha-\beta,v)/y\equiv0\bmod3$. Indeed the arcs have equal boundary residues and all interior pairings with the transported primitive nodal period are divisible by $3y$. This forces the projection of $v$ into the root lattice on that factor by the Cartan matrix. Thus $J=R$. Since the class of $x$ is invariant, orientations can be chosen as asserted by transitivity.

The $3s$ labels $f_i/y$ are integral dual labels with first coefficient $1/y$, so $y=1$ or $1/3$. Suppose $y=1/3$. No other nonlinear disconnected prime occurs by Lemma~\ref{ang:cross}. At a disconnected linear prime the only possibility by Lemma~\ref{ang:weights} is IV with $g=3y=1$. Write $j$ for the number of entries $1/3$, counting both sources. All other entries are positive integers. For $\xi$ the indicated representative we have rank two by hypothesis or Lemma~\ref{bl:mixedrank}. Thus $N-2j/3\le12h\le12(2/3+2s/9)$, $N+2j\le39$.
Here $M=3$, and the last inequality follows by Cauchy--Schwarz on $\mathcal U_{\mathrm{sp}}$, whose reciprocal sum is $12t$, and Proposition~\ref{jac:bounds}. For $s=1$ this gives $N=17,\ j=10,11$, and for $s=2$ it gives $N=19,\ j=9,10$. The excess of the other entries above one is at most one, so $12t\ge N+2j-1/2\ge 73/2$. Hence $d=1$ by Lemma~\ref{gn:RR}. All other entries are therefore one, and $12t=37,39$, contrary to $120dt^3\in\ZZ$.
\end{proof}

We list the consequences of Lemma~\ref{ang:weights} needed for the second case. Denote the two data of each disconnected prime by $(m,g)$, component order and moving divisibility as in Proposition~\ref{ang:linear}. A lasso $v$ has $v\in W_0,\ v/g\in J^\vee$. In particular, if $g=y$, its translates in the discriminant group belong to $\mathcal B\cap\mathcal J^\perp$, with orthogonality for the root form. Their pairing with $x$ has order $m$. These conditions hold for every such prime.

\begin{enumerate}
\item For $A_7$ use $(2,y)$ and the fourth weight. Each individual class $4\bmod8$ lies in $\mathcal B\cap\mathcal J^\perp$. Thus $2^s\le b_0\le u\le4^s$. The coordinates of the class of $x$ are odd, so we may use one signed $f_i$ per factor by adding the fourth weights. For $A_8$ use $(3,y)$ and the third weight. Then $b_0=u=3^s$, and the same description of $x$ holds by reduction modulo three.
\item For $A_2$ and $(3,3y)$, each $f_i/y$ is dual, hence $J=R$ and the action is ordinary, with $\xi$ as in Lemma~\ref{bl:an}. These conditions also apply to that lemma with $y=1$, since at the nonlinear prime $g=3$. For $A_2$ and $(3,y)$ a lasso has three nonzero coordinates modulo $R$, and $3\le b_0\le u\le3^{s-1}$. The two alternatives cannot coexist.
\item For $D_l$ and $(2,2y)$ a lasso is $2e_i$. The classes of $J$ in each factor are perpendicular to the coordinate class and thus lie in its span. In particular $u\mid 2^s$. The character gives half-integral nonintegral coordinates of $x$ in each factor, so take a spin weight on each. The $e_i/y$ are integral dual labels. In $D_4$, if two different frame classes occur at one factor, they are the two nonzero classes pairing nontrivially with the class of $x$, and $\mathcal J=0$ by transitivity. The third class then selects an equivariant frame. In this frame all axes divided by $y$ are still dual, and $\xi$ consists of a unit vector on each factor, of the same square $l/4$ as a spin weight. The bound $2^{ls}$ for the number of shortest representatives still holds.
\item For $D_8$ and a spin lasso with $(2,y)$, the individual spin classes generate $\mathcal B=\mathcal J$ since each is its own orthogonal line. Take one signed coordinate vector on each factor for $\xi$.
\item For $D_l$ and $(2,y)$ with a lasso on two factors, join the factors of each translate by an edge. When one frame class occurs at every vertex, the condition on $x$ makes the graph bipartite, with spin classes on exactly one end of each edge. If two frames occur at one vertex of $D_4$, the corresponding edges must have the same pair of vertices by orthogonality. They span a graph of order four on that pair, as detailed in Subsection~\ref{num:mix}. In either case there is an equivariant frame and $s$ is even, by regularity and transitivity. The edges of a spanning forest give at least $s/2$ independent binary classes, so $b_0\ge2^{s/2},\ u\le2^{2s-s/2}$. For $s=2$ one has $b_0\ge4$. Indeed in the first case the difference of $x$ and its factor interchange has spin entries on both factors, independent of the edge. The second case already gives order four. In the first case take $\xi$ supported on one factor by adding the edge class to remove an integral entry on the other factor. In the second the graph is its own perpendicular, and one may take a single unit vector in the selected frame. Both choices have squared norm $ly/4$ and orbit size at most $2^{l+1}$.
\end{enumerate}

The three $D_l$ alternatives are mutually exclusive. A spin lasso in $D_8$ precludes the other entries by perpendicularity with $\mathcal J$. In the $2e_i$ case a two-factor class in $\mathcal B$ would either be excluded by $\mathcal J=0$, or pair trivially with $x$, since the two coordinate classes both pair to $1/2\bmod\ZZ$.

In the last case the spin representative supported in one factor has rank two. This is Lemma~\ref{bl:classicalrank} for $l=3$. For $l\ge5$, vanishing of $\det(\sum_i\varepsilon_i Q_{e_i})$ on signs of a fixed parity would force pairwise orthogonality of all the matrices for the polarization of the determinant. Indeed the even sign changes are available by Lemma~\ref{bl:rot} and its proof, and the pair characters are nontrivial and distinct. There cannot be more than three orthogonal matrices of nonzero determinant. For $l=4$, if the stabilizer fixes the spin class, its frame is equivariant, so apply Lemma~\ref{bl:classicalrank}. Otherwise the orbit contains both parities by the frame transitivity in Lemma~\ref{bl:rot} and its proof. Apply the same orthogonality argument using all signs.

\begin{lemma}\leavevmode\label{bl:ternary}%
\statementmark{3}{Lemma}{The lasso on three factors}
In the case of a three-factor lasso in $A_2^s$, $s=4$ is impossible. If $s=3$ the orientations can be chosen with $\mathcal B=\mathcal J$ the zero-sum plane and $\xi$ a single $f_i$.
\end{lemma}
\begin{proof}
For $s=4$, transitivity gives four distinct supports. The span of the lasso classes is totally isotropic, so of dimension at most two, and has at least four distinct lines. Hence all lines of the plane occur, whereas the functional of $x$ kills one of them. For $s=3$, two orthogonal full-support vectors over $\FF_3$ are proportional, so there is just one line. The nonzero character distinguishes its two orientations. Take the invariant vector to be constant. The group acts by ordinary permutations, and $x$ has nonzero sum. Its differences under a three-cycle generate the zero-sum plane by the single Jordan block, so $\mathcal B=\mathcal J$ is that plane. The assertion follows.
\end{proof}

In addition to Subsection~\ref{bl:ranges} we use the following conditions.
\begin{enumerate}
\item List $j\ge1$ entries $g/m$ with the common data $(m,g)$ above. If every disconnected prime is linear of type $\mathrm{IV}$, retain at least $j$ further entries equal to $g$. Omit this requirement if a disconnected nonlinear node of component order three is allowed. At a linear III the additional $g$ is among the ordinary entries, so allowing nodes in its place only enlarges the list. Thus $M=m/\gcd(m,g)$, and $k/k_0\mid m^j$ by the component map. Indeed $G_o\cap K$ has order $k_0$, and $G_{\mathrm{sp}}\subset G_o\cap K$. Hence $k/k_0$ divides $|G_o/G_{\mathrm{sp}}|$, which divides $m^j$ by Lemma~\ref{per:disc}. Replace the $j$ entries by $mj$ copies of $g$ for $\mathcal U_{\mathrm{sp}}$. Test
\[
   N+(m-1)j\le39,\qquad
   \frac{k}{\gcd(k,m^j)} h_{\mathrm{sp}}^3\le dU_{r+1}
\]
by Lemma~\ref{per:disc} and Proposition~\ref{jac:bounds}, since a nonmarked component orbit gives $r'\ge r+1$. For the lower multiplicity and parity tests at primes dividing $m_*$, use the same tests away from $m$. At the prime $m$ omit these tests if $M>1$. If $M=1$, omit the $j$ distinguished entries from the lower count and the parity test there. Indeed the corresponding moving spaces have zero projection to the nondegenerate quotient since $m\mid g$.
\item Use the rounded root tests and the progression with $b'=2\operatorname{lcm}(M,e_R)$. In the $D_l$ cases also use the axes multiplied by two with $O=2w,C=8,z=1$, except in the $2e_i$ case where we use the axes themselves with $C=2,z=2$. In $A_2$ with $g=3y$ use $O=3s,C=1,z=3$ for the one-letter labels. In all these tests take the rounded upper bound for $B$. For $A_2$ with a three-factor lasso and $s=3$ require $ky^2\ge6d,\ ky^3\ge18d$ by \eqref{bl:aff} and $O=9$.
\item Apply the following tests to the representatives listed above, except for the three-factor lasso with $s\ge4$ and the two-factor lasso with $s\ge4$. All indicated representatives have rank two by Lemmas~\ref{bl:classicalrank}, \ref{bl:mixedrank} and the single-factor hypothesis. Use $O\le(2p)^s$ for $A_7,A_8$, $O=3^s$ for $A_2$ with $g=3y$, $O\le2^w$ for the $2e_i$ case, and $O\le(2l)^s$ for the $D_8$ spin lasso. Require $h_\xi\le2/M$, $d/k\le L_{\max}:=3O\|\xi\|^4/(2w^2)$
using the orbit upper bound for $O$. If $h_\xi>0$, test $c_Z=1/h_\xi,2/h_\xi$ for membership in $M\ZZ$, $c_Zd/k\le L_{\max}$ and the progression with $b'=c_Z$. Test also the progression with $b'=8M,6M,6M$ in $A_7,A_8,A_2$, respectively, taking $b'=2$ for $A_2$ when $g=3y$. In type $D_l$ take $2M$, doubled for the two-factor case when $lyM$ is odd. These choices satisfy $b'(\xi,J)\subset\ZZ$ by the class descriptions above.
\end{enumerate}

For the recurrence~\eqref{bl:weightrec} take $1\le j\le(39-N)/(m-1)$ and put $k'=k/\gcd(k,m^j)$. The arguments for the remaining entries are
\[
 \begin{aligned}
 v&=N-j,\qquad T'=12m_*t-jm_*m/g,\\
 H&=\left\lfloor\min\left\{
 12(dU_r/k)^{1/3}-jg/m,\;
 12(dU_{r+1}/k')^{1/3}-mjg
 \right\}\right\rfloor .
 \end{aligned}
\]
Indeed each distinguished entry contributes $g/m$ to the sum on the original fibre and $mg$ to the sum after specialization. Take $m_*$ divisible by the numerator of $g/m$. Count the distinguished multiplicity separately even when $g/m$ is integral. The nonzero counts, before applying Lemma~\ref{bl:ternary}, are
\[
\begin{array}{c|c|rrrr}
 &s\backslash y&1&2&4&6\\\hline
 A_2\text{ on three factors}&4&125&6&0&0\\
 A_7&2&11&0&0&0\\
 A_8&1&0&0&0&4\\
 D_l,\ 2e_i&2&289&0&0&0\\
 D_8,\ \text{spin}&2&2&0&0&0\\
 D_l\text{ on two factors}&2&42&78&172&0\\
 D_l\text{ on two factors}&4&212&30&0&0
\end{array}
\]
Thus Lemma~\ref{bl:ternary} excludes every remaining $A_2$ row. In the two-factor case with $s=2$ the respective counts for $l=3,\ldots,9$ are $128,87,48,13,7,6,3$. For $s=4$ only $l=3$ occurs.

\begin{lemma}\leavevmode\label{bl:largeletters}%
\statementmark{3}{Lemma}{The cases A7, A8 and D8}
The rows of types $A_7,A_8$ and $D_8$ with a single-factor lasso are impossible.
\end{lemma}
\begin{proof}
The $A_8$ rows have $s=1,\ y=6,\ d=108,\ k=9$. The action on the discriminant quotient of order three is trivial. Thus $O=9$ and $L_2(\xi)\le6<d/k$.

In the remaining rows $s=2,\ y=d=1,\ k\le2$. Adjoin all the $f_i$ for $A_7$, or all $e_i$ for $D_8$, to $J^\vee$. The extension quotient is a two-group with two-group action, since there are two factors and the diagram actions on the discriminants have order at most two. A nonlinear inertia has moving rank at most two, so it cannot exchange the factors. In $A_7$ a simultaneous minus sign would leave a fixed space of dimension at most four, by counting even cycles. An ordinary permutation of moving rank at most two leaves a letter fixed. In $D_8$ a signed permutation of that rank affects at most four coordinates, so again an axis vector is fixed. These fixed representatives on the two factors generate the extension quotient. We detail the version of the lifting test when vanishing generation can fail. Filter the dual of the finite extension quotient by constant binary factors, say $j'$ of them. As in Subsection~\ref{bl:ranges} the obstruction is a flat homomorphism from $\Lambda$ to a group filtered by $j'$ trivial binary factors, allowing arbitrary multiplicities. Indeed the punctures remaining in the pencil after filling nonlinear tangencies are individually marked. The cohomology exact sequences of the filtration give a filtration of length at most $j'$ on degree one with quotients that are subquotients of trivial binary spaces. Each monodromy difference lowers this filtration by one, as does multiplication by two. Thus the obstruction vanishes on the lattice generated by $2^{j'}\Lambda$ and all $(T_1'-1)\cdots(T_{j'}'-1)\Lambda$, where the $T_i'$ are arbitrary monodromies. This is the degree-one integrality assertion on that lattice, by the lifting torsor of Section~\ref{sec:all-lift}.

Modulo two the moving images span a space of codimension at most one, since its annihilator is $G_o[2]$ by unimodularity. The nonzero generating images are transvection lines and nondegenerate order-three planes by the local table. Let $U'$ be the span of the images and $R'$ its radical. Images outside $R'$ span $U'/R'$. A transvection axis outside $R'$ pairs nontrivially with their span, and on an order-three plane the difference from the identity is invertible. Thus if an iterated sum contains every such image, so does the next sum. Induction gives the claim at every iteration. Thus the restriction has nondegenerate rank at least four modulo two. The index is a power of two, so the first two elementary divisors are one. The union of both signs has $C=2$ and $O=32$ in either case, giving a positive integral second coefficient at most $3/16$, impossible.
\end{proof}

\begin{lemma}\leavevmode\label{bl:Dvec}%
\statementmark{3}{Lemma}{Twice a coordinate vector}
The $2e_i$ case is impossible.
\end{lemma}
\begin{proof}
The list gives $l=3,\ s=2,\ a=2,\ y=1,\ h_\xi=h-3/2\ge1/2$. The second coefficient of the coordinate orbit is $1/2$ by integrality and the Hodge bound. Thus no inertia on the star has a negative cycle. The total sign parity on the axes is even for each generating meridian, hence for all of $\Gamma$. Each orbit of spin weights on both factors has size at most $32$.

Write $f=F_2(e_i)=1/24$, and denote by $g_{ij}$ the coefficients of $v_i^2v_j^2$ in $F_2(v)$. Independent even sign changes on both triples force every monomial of degree four to have even exponents. Indeed odd exponents on a triple would require odd exponents also on the other triple by parity of the degree. The Laplacian identity gives $12f+2\sum_{j\ne i}g_{ij}=4/w$ at $e_i$, where $g_{ji}=g_{ij}$. Summing over $i$ gives $3wf+\sum_{i<j}g_{ij}=1$. Hence $F_2(\xi)=(1-2wf)/16=1/32$. We have $L_1(\xi)=O/4,\ L_2(\xi)=O/32$, so \eqref{bl:aff} gives $c_Z\ge L_1(\xi)/(2L_2(\xi))=4$. Therefore $c_Z=4,\ h_\xi=1/2$.

For $h=2$ the rows have $d=4,k=16,\Delta=m_*=1$, and $W_0=J$ is the coordinate lattice by $u\mid4$ and the determinant test. The difference of shortest spin representatives of the two total sign parities lies in $W_0$. Their fixed corrections therefore agree, so both occur on the same fibration in Lemma~\ref{jac:twist}. Their degree functionals agree, since both have pairing one with $\ell$ and square $-h_\xi$ in the same algebraic plane. Their divisors must be distinct by the characteristic-curve uniqueness of Proposition~\ref{jac:divisor}. But either divisor has negative degree on the curves covering the other, a contradiction.
\end{proof}

\subsection{A lasso supported on two different factors}\label{num:mix}

We exclude the remaining rows in which the lasso has the form $e_i+e_j$ on two distinct $D_l$ factors.
Here $e_i$ denotes a signed coordinate vector, of square $y$ for the positive form, and $s$ denotes the number of factors. We use the coordinate frame containing the projections of the lasso, with one exception for $D_4$ described below.
We are in the case of rank two for the coordinate evaluations. By the preceding calculation $s=2$ or $4$.

Join two factors whenever they occur in a monodromy translate of the lasso. First suppose the translates use a single frame at every vertex. Write $x_i$ for the coordinate of $x$ at $e_i$.
The identities
\[
 \delta((e_i+e_j)/y)=\tfrac12,\qquad
 \delta((e_i\pm e_k)/y)=0
\]
for an edge $ij$ and for different coordinates $i,k$ of the same factor imply that exactly one factor on an edge has half-integral nonintegral coordinates of $x$.
The graph is bipartite with at most two connected components, since all vertices have positive valency.
For $D_4$ suppose two frames occur at one vertex. By the discriminant pairing the corresponding edges have the same other vertex, as do all edges incident at either vertex. On this pair the two discriminant vectors span the graph of an isometry of the two discriminant planes. This graph is its own orthogonal complement, so both $W_0/R$ and $J/R$ split off this graph. The character $v\mapsto\delta(v/y)$ on it is nonzero. Its kernel singles out a nonzero element, whose two entries select the coordinate frames. In particular these frames are equivariant. The sum of a coordinate vector at each vertex represents that kernel element and divided by $y$ belongs to $J^\vee$.

In both cases, for each connected component the vectors $(e_i\pm e_j)/y$ along edges and the corresponding roots within factors belong to $J^\vee$. They generate the even-sum lattice divided by $y$ on the component. In particular the quotient obtained by adjoining the $e_i/y$ to $J^\vee$ is a quotient of the permutation module on the connected components over $\FF_2$.

\begin{lemma}\leavevmode\label{num:second-lift}%
\statementmark{3}{Lemma}{Lifting by two successive monodromy differences}
Let $\Pi$ denote the monodromy group on $\Lambda$, and put
\[
 \Lambda'=2\Lambda+\sum_{T,T'\in\Pi}(T-1)(T'-1)\Lambda .
\]
If $a_1'=1$ and $a'$ are the first two elementary divisors of $\lambda|_{\Lambda'}$, then
$ (2/y)\lambda|_{\Lambda'}$ is integral and $w y^2\le 3a'$.
\end{lemma}
\begin{proof}
Use the torsor of weight lifts on the pencil in Section~\ref{sec:all-lift}. Its coefficient module for the lines is the dual of the quotient just described. This module has a filtration of length at most two with constant factors, also on the total space of the moving pencil.
The rank of the difference of nonlinear inertia from the identity is at most two. Hence it cannot interchange factors of rank at least three. For each component of the graph there is a fixed letter up to a choice of sign, fixed as a vector, in some factor of the component. Indeed at most two signed permutation coordinates can be moved in a factor on which the moving rank is one. If a factor has moving rank two, every other factor is fixed. This supplies invariant representatives for the generators, so the lifting torsor extends at the ordinary nonlinear tangencies.

After filling in these tangencies, only the lines through a fixed finite set of points of the general plane are deleted from the pencil. Their punctures are individually marked. Thus the degree-one cohomology of the punctured pencil with the above coefficient module has a filtration of length at most two with constant quotients, by the cohomology sequence. The obstruction is a flat homomorphism from $\Lambda/2\Lambda$ to this cohomology group. By Lefschetz surjectivity for the smooth-value complement in the plane, its kernel contains $\Lambda'/2\Lambda$. Equivalently the lifts exist after passing from $A_b^\vee$ to the quotient with first cohomology $\Lambda'$, since the kernel of the isogeny is the annihilator of $\Lambda'$ in $A_b^\vee[2]$. The pencil surjects on the fundamental group of the open star. Normality extends the resulting evaluations to their finite covers.

On the $2w$ labels the first coefficient is $2/y$. The second coefficient $L_2$ satisfies
$0<L_2\le 3/(wy^2)$ and $a_1'a'L_2\in\ZZ$, where $a_1'$ is the first elementary divisor.
The result follows.
\end{proof}

Let $V_0$ be the quotient of $\Lambda/2\Lambda$ by the radical of $\lambda$. For even $y$, the images of the differences $T-1$ span $V_0$. Indeed saturated moving lattices generate and the disconnected terms have even divisibility, hence zero projection. Applying the differences again shows that $\Lambda'$ still surjects onto $V_0$. Consequently the first elementary divisor is odd. Since $2\Lambda\subseteq\Lambda'$, the index is a power of two, so $a_1'=1$ and the first coefficient gives $y\le2$. Also $a'\mid 4a$, by $2\Lambda\subseteq\Lambda'$ and the elementary divisor theorem. At $y=2$, $w\ge8$, the remaining rows have $a=2$, giving $32\le wy^2\le3a'\le24$ by Lemma~\ref{num:second-lift}.

At $y=2$, $w=6$, one has $s=2$, $d=8$, $k=16$, $|J/R|=8$, and $S=D_o/\Lambda$ is elementary of order four. In the discriminant group $(\ZZ/4)^2$ of $D_3^2$, the subgroup $J/R$ has index two and hence contains twice the whole group. A coordinate class is twice a spin class, so $J$ contains all coordinate vectors. By Proposition~\ref{jac:affine} we can add $2D_o$ to $\Lambda'$ in Lemma~\ref{num:second-lift}. The image of $2D_o$ modulo $2\Lambda$ has dimension two and lies in the radical since $D_o\subseteq\Lambda^\#$. Thus the enlarged lattice has index at most four and Pfaffian at most $32$. Its first divisor remains one, since it contains $\Lambda'$ and lies in $\Lambda$. The same moment inequality on this larger lattice gives second divisor at least $wy^2/3=8$, hence Pfaffian at least $8^2>32$.

For $y=1$, the remaining degrees are $d=1,3,4$.
At $d=3$ one has $l=3$, $s=2$, $k=18$, $h=7/4$. The representative supported on one factor has $h_\xi=1$. Then $c_Z=2$ by $M_{\mathrm{pol}}=2$, but $c_Z^3d/k=4/3$, contradicting Proposition~\ref{jac:divisor}.

When $d=1$, all effective weights are $1/2$ or 1. First suppose $k\le2$. Here $w\ge10$.
By unimodularity the sum of the moving images modulo two has codimension at most one, since its annihilator is $G_o[2]$. If it is a hyperplane $H$, then $(T-1)H=\im(T-1)$ for each generating transvection $T$ with axis outside the radical of $H$. The same assertion holds for the order-three reductions on a symplectic plane, since their images are nondegenerate planes contained in the hyperplane. These are all the nontrivial reductions by the transverse table. Therefore the second sum has codimension at most two. In particular $a_1'=1$, since a totally isotropic subspace has dimension at most three, and $(a')^2\le[\Lambda:\Lambda']\le4$. This contradicts the lemma.

Let $d=1$, $k=4$. For $s=2$ one has $w\ge10$. The coefficient module in Lemma~\ref{num:second-lift} is constant, so only one difference is needed. We can take $\Lambda_{\mathrm{act}}$, containing $2\Lambda$ since all $m_i\mid2$. Its index is $k=4$ by unimodularity and Lemma~\ref{per:disc}. This gives the same contradiction. For $s=4$ one has $l=3$, and the $48$ roots have first coefficient $8$. On the dual target their second coefficient is at most $2$, and at least $2$ by Lemma~\ref{bl:gauss}. Equality in the Hodge index theorem is impossible since the moving space of a nonlinear tangency contains a root of this orbit.

There remain two possibilities with $d=1$ and $k>4$. They have $s=2$, $r=6$, $t=3$, $W_0=J$, $|J/R|=8$, and
$(l,k,h)=(3,16,5/4),\quad (4,8,3/2)$.
The exceptional graph of $D_4^2$ has order four and hence does not occur. In either row take $\xi$ to be a spin weight on one factor, with $h_\xi=1/2$. The group $J/R$ is the annihilator of the sum of the two coordinate classes. It is generated by the two individual coordinate classes and a pair of spin classes. Thus $2(\xi,p)-(p,p)\in\ZZ$ on $W_0$, by testing on the coordinate vectors and the pair of spin weights. The determinant of $L$ is $1/64$ in absolute value, that of $W_0$ is $1/4$, and $L=W_0\perp T$. Hence $2(\ ,\,)$ on $T$ is unimodular of signature $(2,2)$. For its characteristic vector $\eta\in T$, $2(\eta,\eta)\equiv0\bmod 8$ by the characteristic vector congruence of van der Blij. Proposition~\ref{per:formula} with $b'=2,\ v=\eta$ allows $q(E)/2=1+(\eta,\eta)/2+2\ZZ$, in particular $3$. Since $\chi(X,E)=\binom{7}{3}=35$, Lemma~\ref{jac:theta} makes $G_o$ isotropic in the principal two-torsion. This excludes $k=16$.

For $k=8$ this subspace is Lagrangian, and the moving images modulo two are contained in it. The nonlinear prime defining $R$ must be nodal. In fact the additive quotients III and IV would require $2\mid d$ or $3\mid d$, respectively, and II has nondegenerate moving image modulo two. At the nodal tangencies all interior intersections of the arcs are even, and each common end contributes one modulo two. Thus the Gram rows distinguish meeting of the pairs of ends in a single point, as in Lemma~\ref{ang:gram}. For degree at least three this makes $R$ irreducible since all supports occur. For degree two it gives orthogonal root lines. Both conclusions contradict $R=D_4^2$.

For $d=4$, $s=2$, the list of weights is two entries $1/2$, nineteen entries 1 and two entries 2. This contradicts the sign of the product of the meridians on $V_0$. Indeed the groups in dimensions two and four are $S_3$ and $S_6$, with transvections odd. The sign is $(-1)^{19}$ by the local table. In particular a disconnected III with moving plane of divisor one gives a single transvection, counted once among the nineteen entries.

Finally, at $d=4$, $s=4$, one has $l=3$, $h\ge23/8$. A minimal representative consists of one spin weight on each of two factors and zero elsewhere. Indeed each connected component has equal part sizes by regularity, and an integral entry on the other side can be removed by the edge vectors, changing only the sign selected for the spin weight. Its square is $3/2$.
The evaluation has rank two. Otherwise all the determinants
$\det(\sum\varepsilon_i Q_i)$ vanish for independent even sign changes on the two triples by Lemma~\ref{bl:rot}\textup{(b)}, where $Q_i$ are the symmetric two-by-two matrices of the six coordinate evaluations at a general marked line. The fifteen pair characters on these signs are distinct and nontrivial. Taking their coefficients shows that the matrices are pairwise orthogonal for the polarization of the determinant. This is impossible for six vectors of nonzero square in dimension three.
Since $M_{\mathrm{pol}}=2$, the divisor estimate gives $h-3/2\le1$, a contradiction.

\section{Signed evaluations in dimension six}\label{ch:quadric}

We determine the nonlinear tangencies which can act by changing one sign when the evaluation of a signed axis has rank two. We also treat the ambiguity of the four intersection points of a line with a quartic discriminant component.

\subsection{The signed cover of a star}

Let $n=3$, $B=\PP^3$, and let $G=\Gr(1,3)$ be the Grassmannian of lines in $B$. We use the line evaluations of Sections~\ref{ch:sections} and \ref{ch:general}. Suppose a rational orthogonal frame $e_1,\ldots,e_w$ of $W$ is permuted up to sign, with the signed labels in one orbit. Write $Y\to G$ for the finite normal cover of signed labels and $Y^+\to G$ for its quotient by negation, the cover of positions. For a space $P\to G$ write $I_P\to P$ for the projective line bundle of marked lines, $q_P\colon I_P\to B$ for the mark, and $P_b=q_P^{-1}(b)$. Thus $Y_b$ is a finite cover of the plane of directions at $b$, called the star at $b$.

Write $A=\mathcal G|_U$. After multiplication by one common integer and composition with a dual polarization isogeny, we have the rational evaluation $I_Y\dashrightarrow A$ over $U$. We use its additivity on the common splitting cover. Multiplication permits removal of finite torsion ambiguities. We suppose that the very general abelian threefold is simple and the period derivative is injective at a general point. By the extension argument of Section~\ref{sec:all-lift}, the evaluation is a morphism
$
 \nu_b\colon Y_b\to A_b
$
over a dense open of marks. Indeed a rational evaluation on the smooth model extends over the inverse image of $U$, and on exceptional fibres it is constant at a very general mark by the zero trace argument there. Properness and normality give descent, and the exceptional image of the remaining indeterminacy in the base is closed. Through Proposition~\ref{geo:sign} we assume that $\dim\nu_b(Y_b)=2$ at a general mark.

\begin{lemma}\leavevmode\label{geo:wedge}%
\statementmark{3}{Lemma}{Injections on the signed cover}
For a very general $b$, evaluation gives injections
\[
 H^1(A_b,\QQ)\longrightarrow H^1(Y_b,\QQ),\qquad
 \bigwedge\nolimits^2 H^1(A_b,\QQ)\longrightarrow H^2(Y_b^+,\QQ).
\]
\end{lemma}
\begin{proof}
Choose a component whose image is a divisor. This divisor is ample by simplicity. On a resolution of that component, pushforward after pullback is cup product with the class of this divisor times the generic degree. Hard Lefschetz gives injectivity in degrees one and two. In degree two the image on $Y_b$ is invariant under negation. For a finite quotient, pullback with rational coefficients identifies the cohomology of the quotient with the invariant part by proper base change and averaging. The same holds over open subsets and for pairs.
\end{proof}

Fix a smooth projective resolution $P\to Y$. By Lemma~\ref{jac:neutral} the two-form $\sigma_A$ on $A$ extends to a smooth projective model. With $m\colon X_U\times_U X_U\to A$ the difference map, one has
$
 m^*\sigma_A=\pr_1^*\sigma-\pr_2^*\sigma .
$
Its pullback by evaluation is a holomorphic two-form on $I_P$, necessarily from $P$ since the fibres over $P$ are projective lines.

\subsection{Restriction of stationary classes}

Let $D\subset B$ be a nonlinear prime of the discriminant and $b_0$ a very general point of $D$. Take a small ball $B_0$ about $b_0$, with an étale local origin through the submersion locus, and a transverse disc of marks $b_t$, centred at $b_0$. Put $V_t=H^1(A_{b_t},\CC)$ for $t\ne0$, and denote the transverse monodromy by $M$. For $p$ in the ordinary open of $D$, write $\mathcal B_p$ for the abelian quotient of $\mathcal G_p^0$. This is an abelian surface. We call its degree-one cohomology the stationary part. These quotients form an abelian scheme after shrinking the ordinary open, by spreading out the Chevalley quotient at its generic point.

\begin{lemma}\leavevmode\label{geo:ordinary}%
\statementmark{3}{Lemma}{The invariant cycles at an ordinary point}
There are canonical identifications
\[
 H^1(X_{B_0},\CC)\simeq H^1(X_{b_0},\CC)\simeq V_t^M,\qquad
 \Gr^W_1H^1(X_{b_0},\CC)\simeq H^1(\mathcal B_{b_0},\CC).
\]
Contraction by $a\in T_{b_0}D$ defines a class $y_a\in F^1H^1(X_{b_0},\CC)$ and induces an isomorphism $T_{b_0}D\simeq H^0(\mathcal B_{b_0},\Omega^1)$.
\end{lemma}

\begin{proof}
A small tube retracts onto the central fibre by local triangulation along the ordinary stratum. By Lemma~\ref{per:specialization}, on a transverse disc one has $H_1(X_{b_0},\ZZ)=\Lambda/E$, where $M_*$ denotes the monodromy on homology and $E=(M_*-1)(\Lambda\otimes\QQ)\cap\Lambda$. Duality gives the first identifications. The restriction to the submersion orbit of the origin pairs $V_t^M$ with $\Lambda^{M_*}$, since the loops given by extended periods move continuously to the loops on this orbit by Proposition~\ref{geo:movrank}. The pairing has rank four. Indeed the radical on $\Lambda^{M_*}\otimes\CC$ is its intersection with $E_{\CC}$. For a nodal transvection this intersection is the vanishing line and the invariant space has dimension five. For additive monodromy the moving plane has no fixed vector and the invariant space has dimension four. The radical is therefore the toric line in the first case and zero in the second.

Let $R$ be the normalization of the component containing this orbit. By the models of Lemma~\ref{per:models}, $R$ is ruled over an abelian surface. In the additive quotient this follows because the deck group acts freely on the set of components before taking the quotient. Thus restriction $H^1(X_{b_0})\to H^1(R)$ is onto. On the orbit this image is the pullback of $H^1(\mathcal B_{b_0})$, by the homotopy sequence for the affine kernel and the radical calculation. In the nodal case the kernel of restriction to $R$ is the weight-zero line from the cycle graph by the normalization sequence, including the self-gluing for one component. In the additive case the kernel is zero. Strictness therefore gives
$
 F^1H^1(X_{b_0},\CC)\simeq H^0(R,\Omega^1)\simeq H^0(\mathcal B_{b_0},\Omega^1).
$

After shrinking the ordinary open and labelling étale locally, the normalized components and their reduced boundary branches are smooth families over $D$, by spreading out the normalizations and the boundaries of the geometric generic fibre. Contract the pullback of $\sigma$ with a lift of $a$ on the family containing $R$ and restrict to $R$. This gives a holomorphic one-form independent of the lift by vertical isotropy. On the submersion orbit the mixed symplectic pairing is perfect and the affine Lie line is the conormal to $D$, by Lemma~\ref{geo:group} and Proposition~\ref{geo:movrank}. Thus contraction gives the asserted isomorphism, and its unique lift to $F^1H^1(X_{b_0},\CC)$ defines $y_a$.

On each other normalized component the pullback of $y_a$ is the same contraction. Indeed on adjacent components the two contractions agree on a common cover of the branches over the shared singular stratum, by lifting $a$ there. Restriction to this cover is injective on holomorphic one-forms, since each branch projects onto the abelian base of its ruling. The normalized components are connected by these incidences. This description also holds on a general fibre of a smooth projective family over a curve of ordinary marks mapping into $X_D$, even if its image lies in a singular stratum. One can lift the map to a normalized component after dominant base change on the source and resolution, and use injectivity on holomorphic one-forms under dominant pullback.
\end{proof}

Add the local origin to evaluation to obtain a meromorphic map from $q_P^{-1}(B_0)$ to $X_{B_0}$. It pulls a class $y\in H^1(X_{B_0},\CC)$ back uniquely over the indeterminacy locus, by general position on the smooth source in complex codimension at least two. Denote the pullback by $\widetilde y$. On a resolution of the graph this agrees with ordinary pullback, by injectivity in degree one on removing a proper analytic subset from a smooth space. The two-form pulled back from $X$ differs from that pulled back from $P$ by the basic form of the local origin.

The class $\widetilde y$ is independent of the origin. Indeed over $B_0\setminus D$ the two identifications with the abelian scheme give classes on the scheme differing by a pullback from the base, by Leray and translation invariance on fibres. Restriction to the zero section gives zero for both since both origins extend over $B_0$. After pullback by evaluation the equality extends over $q_P^{-1}(B_0)$ by the same injectivity in degree one.

For a line $L$ let $P(L)$ be the reduced fibre of $P\to G$ at $L$. We use the same notation on a resolution of any further finite cover. Over $P(L)$ the marked space is $P(L)\times L$.

\begin{lemma}\leavevmode\label{geo:stationary}%
\statementmark{3}{Lemma}{The stationary quotient}
For each line $L$ through $b_0$ we have the following restrictions on $P(L)\times\{b_0\}$.
\begin{enumerate}
\item If $L\not\subset D$, then $\widetilde y$ restricts to zero for every $y\in V_t^M$.
\item If $L\subset D$, then $\widetilde y_a$ restricts to zero for $a\in T_{b_0}L$.
\end{enumerate}
They hold on every smooth projective model over $Y$ dominating $P$, including models after a finite extension of the line parameters.
\end{lemma}

\begin{proof}
Within a disc of marks on $L\cap B_0$ the restrictions agree in cohomology by homotopy on the product. If $L\not\subset D$, take a smooth-value mark there. The abelian family on $L\cap U$ has zero constant trace. Indeed the failure of simplicity or of injectivity of the period derivative is contained in a countable union of proper algebraic subsets of $B$. For simplicity one uses the relative Hilbert schemes of abelian subvarieties. Take the closures of all exceptional loci in $B$. Each irreducible component of these closures either equals $D$ or meets $D$ in a proper closed subset, since $\dim D=2$. Choose $b_0$ outside all these proper intersections. No line through $b_0$ outside $D$ lies in any of the closures, so the exceptional loci meet such a line in at most countably many points. Hence a positive-dimensional constant part would give an isogeny from a constant abelian variety over the function field, contradicting the period derivative along $L$. The evaluation on the smooth model is regular over $U$, by extension of rational sections of abelian schemes. Its values at the auxiliary mark on $P(L)$ belong to the countable group of values of sections over $L\cap U$, by Lang--Néron \cite{LN59}. It is constant on each connected component. This proves (a).

Suppose $L\subset D$. Resolve the graph over the smooth marked space. For each irreducible component of $P(L)$ take a component above its product with a disc of ordinary marks dominating that product, and resolve it. At a general point lift the tangent moving the mark along $L$ with the parameter fixed, and a second tangent in the parameter at fixed mark. The value of the pulled-back symplectic form on them is zero. Its term from $P$ vanishes on the first tangent and the basic term on the second. By the contraction description in Lemma~\ref{geo:ordinary}, the corresponding holomorphic one-form pulls back to zero on a general mark slice. This includes images in singular strata. Taking the fibre product with a smooth projective model of the chosen component and resolving a dominating component, we get vanishing there by injectivity under dominant pullback.

For precision about variation of the mark, the pullback at $p\in L\cap B_0$ to a fixed smooth projective model $Z'$ of a component of $P(L)$ is a constant map of the underlying local systems
$H^1(X_p,\QQ)\longrightarrow H^1(Z',\QQ)$
on a sufficiently small disc. It is a morphism of mixed Hodge structures. In fact the restriction to $P(L)$ itself is such a morphism. Pull it back to the entire resolved graph above $P(L)\times\{p\}$. There it is induced by a morphism to the proper fibre $X_p$, and the projection of this graph fibre to $P(L)$ has connected fibres by normality of the smooth marked space. Its degree-one pullback is therefore injective by Leray, and Hodge strictness gives the assertion. The restrictions to these compact projective fibres are algebraic, using an étale algebraic origin. In particular the maps to $Z'$ kill the weight-zero part. Their vanishing on the moving contraction line at the general mark extends to $b_0$ by holomorphicity of that line in the stationary Hodge bundle. The kernel of restriction from $H^1(P(L))$ to smooth models of its components has weight zero by proper cohomological descent. It meets $F^1$ trivially. This proves (b).
\end{proof}

We shall use two consequences of this proof. First, the same Hodge argument works on any proper reduced subset of $q_P^{-1}(b_0)$. Secondly, vanishing on such a set implies vanishing on a sufficiently small neighbourhood by continuity of cohomology, using a triangulation. Over $t\ne0$ near zero we may test degree-one vanishing on $Y_{b_t}$ on the smooth model $P_{b_t}$. The projection is proper with connected fibres and remains so over every open by base change, hence its pullback is injective on $H^1$. For $t\ne0$ the graph over the smooth values is the graph of a morphism, so $\widetilde y|_{P_{b_t}}$ equals pullback by evaluation. The disc is chosen in a general direction so the smoothness and extension assertions hold on the punctured disc.

\subsection{The critical loci of the families of stars}

Stratify each normalization $Y,Y^+$ by an algebraic Whitney stratification with the entire étale locus over $G$ as open stratum. Use the inverse images of these strata on the marked spaces. For the map to marks, outside finitely many points over $b_0$, the only possible stratified critical points are over the pencil of tangent lines at $b_0$, at ordinary ramification points for the tangent divisor of $D$.

Indeed a positive-dimensional set of such critical points gives a component of dimension at least three dominating $D$. If the line stratum has dimension at most two, its entire projective line bundle must have image in $D$. A two-dimensional family of distinct lines in a surface would fill its tangent plane through a general point, impossible for a nonlinear surface. For a three-dimensional line stratum the image of the differential contains $T_{b_0}D$ by generic smoothness on the critical component, so it equals $T_{b_0}D$. In particular the line direction lies in this plane. A general line of this stratum has only finitely many such marks, since lines contained in $D$ form at most a curve. Thus the line stratum is dense in the tangent divisor. Over its general point the unramified sheets lie in the smooth étale open, where the mark map is submersive. This proves the assertion.

Write $m$ for the length of a nontrivial inertia cycle on the chosen sheet. On the transverse family of stars the ordinary critical curves have local equation
$z^m=a^2+t$,
with one further parameter along the tangent pencil. Indeed the general tangent has contact two. Weierstrass preparation of the intersection equation on the line gives the discriminant locally, and at $t=0$ it vanishes to order two in the transverse direction $a$ to the pencil. Its $t$-derivative is nonzero. Taking roots of units and changing the transverse coordinate gives the asserted equation. The excluded directions include the zeros of the second fundamental form at $b_0$. That binary quadratic is nonzero since a surface with vanishing Gauss differential in characteristic zero is a plane.

We say that a line $L\subset D$ contributes if there is a nonzero restriction from the stationary part to a smooth model of a component of $P(L)$, as in Lemma~\ref{geo:stationary}. Thus on a line which does not contribute all holomorphic stationary classes restrict to zero, by the weight-zero kernel used there.

\begin{proposition}\leavevmode\label{geo:quadric}%
\statementmark{3}{Proposition}{The additive quadric}
Suppose that ordinary tangency to $D$ changes one sign and fixes the other signed labels, or that $D$ is additive. Then $D$ is a smooth quadric and both lines through a very general point contribute.
\end{proposition}

\begin{proof}
Suppose at most one line through $b_0$ contributes. Use the class $y=y_a$ from Lemma~\ref{geo:ordinary} with $a$ a nonzero tangent to this line, and use any nonzero tangent to $D$ if no line contributes. Then $\widetilde y$ vanishes on the entire inverse image in $P_{b_0}$ of each single line. At a node take $u\in V_t$ with $x=(M-1)u\ne0$. The class $y$ is independent of $x$, since $x$ vanishes on invariant periods whereas $y$ is nonzero on the stationary quotient. At an additive prime take $u$ an eigenvector of a primitive eigenvalue on the moving plane. In all cases $u\wedge y$ has nonzero image on the position cover by Lemma~\ref{geo:wedge}.

At a nodal sign change there is no ramification on the position cover over the general tangent divisor. The mark map there is a stratified submersion outside finitely many points over $b_0$. Remove small disjoint balls about these points, with boundaries transverse to the strata on the central fibre. In the additive cases below include the ordinary critical curves among the strata on that fibre. The compact exterior with boundary in the nodal case is topologically trivial over the disc by stratified isotopy. The class of $y$ vanishes on the nearby signed preimages of the balls for sufficiently small balls and $t$, by Lemma~\ref{geo:stationary} and properness. By injectivity under the finite quotient in Lemma~\ref{geo:wedge}, the descended product $u\smile y$ restricts to zero on the nearby pieces of the position cover inside the balls. The exact sequence of the pair lifts it to relative degree two on the nearby fibre. By excision this relative group has trivial monodromy. This gives $x\smile y=0$, contrary to Lemma~\ref{geo:wedge} applied to the independent classes $x,y$.

For an additive prime the ordinary tangency acts by $-M$ up to inversion on the moving plane and trivially on its orthogonal by the calculation following~\eqref{gn:ratio}. In type $\mathrm{IV}$ a signed permutation cannot have a moving plane with primitive sixth-root eigenvalues and no other moving part. In types $\mathrm{III}$ and $\mathrm{II}$ it is respectively a negative two-cycle and a positive three-cycle, up to orientation choices. These assertions follow by decomposing a signed cycle of length $s$ according to the roots of $z^s=\pm1$.

In type $\mathrm{III}$ the ordinary critical curve on the position cover has transverse model $z^2=a^2+t$. The Milnor fibre is an annulus with identity monodromy in cohomology. Remove balls about the finitely many exceptional points as above, including the nonordinary points on the critical curve. The cohomology of the nearby exterior relative to the boundary has only eigenvalue one. Indeed the stalks of the nearby cycle sheaves have only eigenvalue one, by this model and stratified submersivity elsewhere. Constructibility and the finite stratification give a common exponent for the nilpotence of monodromy minus identity on the sheaves. The spectral sequence from their cohomology to nearby cohomology then gives unipotence on the compact exterior. The same holds on the transverse boundary, so the assertion follows also for the pair. The relative lift of $u\smile y$ would then have image in the generalized eigenvalue-one subspace, impossible for a nonzero fourth-root eigenclass with eigenvalue different from one.

It remains to treat type $\mathrm{II}$. Work on the signed cover. The two ordinary critical germs $z^3=a^2+t$ over each general tangent direction are exchanged by negation. Let $C$ be the reduced closure of this critical locus over the tangent pencil. We first show that every component of its normalization is rational.

The evaluated class of $u$ on the nearby signed surface restricts nontrivially to the exterior of balls about the exceptional points. By the exact sequence of the pair and excision it suffices to show that each isolated local piece has zero relative first cohomology with respect to its boundary. Its interior is a normal Stein surface, by normality of the general marked fibre in characteristic zero and the choice of local balls. On a normal Stein surface $S$ we have $H^1_c(S,\cO_S)=0$ by Serre duality and Cartan vanishing, since $S$ is Cohen--Macaulay of pure dimension two. Also $\cO_S/\CC$ has no nonzero compactly supported section. Its local derivatives on the smooth locus would vanish by analytic continuation on each noncompact component, and normality then gives local constancy. The compactly supported cohomology sequence of $0\to\CC\to\cO_S\to\cO_S/\CC\to0$ consequently gives $H^1_c(S,\CC)=0$. The boundary collar identifies this group with the required relative cohomology.

On the exterior the zeroth nearby cohomology sheaf is constant, by connectedness of the local Milnor fibres. The nearby cycle spectral sequence in total degree one therefore injects the nontrivial eigenclass into the sections of the first nearby cohomology sheaf on the ordinary critical locus. More precisely, writing $R\psi$ for nearby cycles, the kernel of the edge map to $H^0(R^1\psi\CC)$ comes from the cohomology of $R^0\psi\CC$, with trivial monodromy. The section is locally constant on each of the two signed germs. It is nonzero on both, since negation exchanges them, the class is anti-invariant and the tangent pencil minus finitely many directions is connected.

Take a small circle in that pencil about an omitted direction where the second fundamental form is nonzero. The quadratic preparation of the local smooth branch at $b_0$ works over the full little disc. In particular the transverse coordinates of the discriminant $a^2+t$ can be chosen there, irrespective of other intersections of the line. Along the circle a sufficiently small tube avoids the other branching loci. In this tube continuation of a three-sheet germ, after identification by negation in case of exchange, acts by a cube root of unity on the root coordinate. Indeed the base coordinates are single-valued and the cover is the cyclic root of the same discriminant. Its return on the Milnor cohomology has order dividing three. An exchange would require it to negate the nonzero section just obtained. Thus the double cover of the tangent pencil can branch only at the at most two zero directions of the second fundamental form. Riemann--Hurwitz proves the rationality assertion.

On the compact inverse image of $C$ in $P_{b_0}$ the class $\widetilde y$ belongs to $F^1$ and vanishes on all fibres over $C$. The map to $C$ has connected fibres by base change from the resolution of the normal space $Y$. Proper base change identifies the edge map in degree one with restriction to these fibres. Thus the Leray sequence places the class in the image of $H^1(C,\CC)$, which has weight zero by the normalization sequence and rationality of the normalized components. Strictness gives vanishing on the entire inverse image. Thus $y$ vanishes in nearby tubes of $C$ and of all other isolated critical points. The class of $u$ restricts to zero on the exterior of these tubes by stratified triviality there and its eigenvalue different from one. Choose an inner tube $U_1$ with closure in an outer tube $U_2$, and write $F_t$ for the nearby signed surface. Then $u$ lifts to $H^1(F_t,F_t\setminus U_1)$ and $y$ to $H^1(F_t,U_2)$. Their relative product lies in $H^2(F_t,F_t)=0$, contrary to Lemma~\ref{geo:wedge}.

Consequently at least two lines through a very general point contribute. A nonlinear integral surface in $\PP^3$ with two such families of lines is a smooth quadric. Indeed each covering component of the scheme of lines is a curve. If two lines of the same component passed through a general point, infinitely many other members would meet its general member. By closedness of incidence the family would be pairwise incident, hence planar or concurrent, both impossible here. There are therefore two distinct covering families. A general member of the first meets infinitely many members of the second, hence all of them. Three general members of the first family are skew, since concurrency would force every transversal to pass through their common point, precluding two distinct lines through a general point. The lines of the second family meet all three. They sweep out the smooth quadric of transversals.
\end{proof}

\subsection{The group over a ruling}\label{geo:angular}

Retain the hypotheses of Proposition~\ref{geo:quadric} and put $Q=D$. Let $L$ be a general line of either ruling, and $L^o$ the ordinary open in $L$. In the nodal case the angular sign on $L^o$ is the monodromy character on the rank-one lattice of toric cocharacters.

\begin{lemma}\leavevmode\label{geo:ruling}%
\statementmark{3}{Lemma}{Extension over a ruling}
There are an elliptic curve $E$ and a smooth connected-fibre subgroup scheme $\mathcal H\subseteq\mathcal G|_L$, with
$\Lie(\mathcal H/L)=N^*_{L/B}=\cO_L(-1)^{\oplus2}$.
After shrinking $L^o$, the restriction of $\mathcal H$ to $L^o$ is the inverse image of a constant subgroup $E\times L^o\subseteq\mathcal B$. The homomorphism to $E\times L$ extends over $L$ and is smooth and surjective.
\end{lemma}

\begin{proof}
By Proposition~\ref{geo:quadric} take a smooth projective model $Z'$ of a component of $P(L)$ on which the stationary restriction is nonzero. As $p$ varies on $L^o$ the maps
$H^1(\mathcal B_p,\QQ)\longrightarrow H^1(Z',\QQ)$
form a morphism of variations of Hodge structure by the proof of Lemma~\ref{geo:stationary}. Here $P(L)$ is fixed and the space of marks on it is the product with $L$. Local comparison maps agree on overlaps because changing origins acts trivially on nearby degree one and specialization into it is injective. The dual image in $H_1(\mathcal B_p,\QQ)$ is a constant subvariation, being a quotient of a constant variation by a sub-local system of Hodge substructures. Its tangent space is annihilated by the nonzero contraction of the tangent of $L$. Hence it has rank two. Its intersection with the actual integral homology lattice is fixed pointwise by continuation. The resulting integral subvariation gives a constant elliptic subgroup $E\times L^o$ of $\mathcal B$. For algebraicity, the graphs of the analytic homomorphisms have fixed Hilbert polynomial for relative polarizations. They lie in a finite-type part of the relative Hom scheme, with discrete fibres. After shrinking, the dominating reduced components are finite étale and the single-valued analytic section selects a component of degree one.

Take the reduced closure of its inverse image in $\mathcal G^0|_{L^o}$ inside $\mathcal G|_L$. This closure is flat over the smooth curve because its components dominate the curve. Multiplication preserves it by density in the flat product, and the same holds for inversion and identity. Every finite-type group scheme in characteristic zero over a field is smooth, so the closure is smooth over $L$. Retain the open of fibrewise identity components, denoted by $\mathcal H$. Its Lie algebra is a subbundle of $\Omega_B^1|_L$. On $L^o$ it is the conormal of $L$, by the contraction calculation and the fact that the affine line is the conormal of $Q$. Saturation gives the equality over $L$.

The projection to $E$ extends by the extension theorem for rational maps from smooth varieties to abelian varieties. The resulting map $\Phi\colon\mathcal H\to E\times L$ respects addition by density. Its differential kills the first line of the exact sequence
\[
 0\longrightarrow N^*_{Q/B}|_L=\cO_L(-2)
 \longrightarrow N^*_{L/B}\longrightarrow N^*_{L/Q}=\cO_L
 \longrightarrow0 .
\]
The induced nonzero homomorphism $\cO_L\to\Lie(E)\otimes\cO_L$ is an isomorphism. Thus $\Phi$ is smooth by translation and its fibrewise images are open subgroups of $E$, hence all of $E$.
\end{proof}

\begin{proposition}\leavevmode\label{geo:sign}%
\statementmark{3}{Proposition}{A tangency changing one sign}
Under the signed rank-two hypotheses there is no nonlinear additive prime. Every nonlinear nodal prime whose tangent inertia changes just one sign is a smooth quadric, with nontrivial angular sign on each general ruling.
\end{proposition}

\begin{proof}
Suppose first that $Q$ is additive. The kernel $\mathcal J$ of $\Phi$ in Lemma~\ref{geo:ruling} is smooth of relative dimension one, with Lie algebra $\cO_L(-2)$ and general fibre $\mathbf G_a$. No special fibre has nonidentity torsion. Indeed multiplication by a positive integer is étale and a local section of its kernel is the identity on a dense open, hence everywhere. A nonidentity component of order $m$ would contain an $m$-torsion point by divisibility of the identity component. Thus every fibre is connected and additive. The relative analytic exponential identifies $\mathcal J$ with the holomorphic vector group of $\cO_L(-2)$. It is holomorphic near zero, extends by division of the argument and multiplication in the group, and is an isomorphism on every fibre.

It follows that $\Phi$ is a torsor under $\pr_L^*\cO_L(-2)$ on $E\times L$. By Künneth, restriction to $\{0\}\times L$ induces an isomorphism on $H^1$ for this sheaf, since $H^0(L,\cO_L(-2))=0$. The identity trivializes the restricted torsor, so the torsor is trivial. Choose a holomorphic section and translate it to preserve the identity. Its differential in the elliptic direction would split the conormal sequence in Lemma~\ref{geo:ruling}, contradicting $H^0(L,N^*_{L/B})=0$.

Suppose next that $Q$ is nodal with trivial angular sign on $L^o$. Then the torus in $\mathcal H|_{L^o}$ is split. The extension of $E$ by this torus is constant by the classification of extensions by $\mathbf G_m$ by rigidified algebraically trivial line bundles. Indeed a morphism from an open of $\PP^1$ to $E^\vee$ is constant. Let $H_0$ be this constant extension. The isomorphism over $L^o$ extends to a homomorphism
$\Psi\colon\mathcal H\longrightarrow H_0\times L$.
To see this, its projection is $\Phi$. A lift is a rational trivialization of the pullback of the invertible sheaf defining $H_0$. Its divisor is supported on whole fibres because the fibres of $\mathcal H$ are smooth and connected. Every coefficient vanishes by restricting to the identity section, where the trivialization is the canonical one.

The determinant of $d\Psi$ has an effective zero divisor of degree two. At each zero the image of the fibre is a connected one-dimensional subgroup of $H_0$ mapping onto $E$, hence elliptic. Quotienting by one such subgroup gives a character $\chi\colon H_0\to\mathbf G_m$ nontrivial on the original torus. Indeed the quotient is connected of dimension one and is the image of the original torus with finite kernel. Every homomorphism from an elliptic curve to this affine group is constant, so the same character kills every elliptic subgroup.

At any zero of the determinant let $t$ be a local parameter. Write $\chi\Psi=1+t^m g$ with $m\ge1$ the exact order along the fibre. The function $g$ is regular near that fibre and its reduction is a nonzero homomorphism to $\mathbf G_a$ by the multiplicative identity. Its differential is nonzero on the connected affine part, since otherwise the homomorphism would factor through the abelian quotient. It is therefore independent of $d\Phi$. In the target rows given by $E$ and $\chi$, the determinant has order exactly $m$, and the character row vanishes to this order. Hence the nonzero section $d(\chi\Psi)$ of $N_{L/B}=\cO_L(1)^{\oplus2}$ is divisible by the full zero divisor of the determinant. This is impossible.
\end{proof}

\subsection{Four endpoints and the lattice \texorpdfstring{$D_4$}{D4}}

In this subsection let $D$ be an irreducible quartic discriminant component with ordinary fibre of type $I_2$. On a general line number its four points of intersection with $D$. We use the endpoint calculation of Section~\ref{ch:angular}. The tangent roots are normalized to square two. We write $(\, ,\, )$ for this normalized form. A transported short arc $\alpha$ has an associated pair of endpoints. The mod-two inner product of two transported roots equals the parity of intersection of their endpoint pairs.

\begin{lemma}\leavevmode\label{geo:d4}%
\statementmark{3}{Lemma}{The four endpoints}
Suppose $R=D_4$. Either $J=R$, or $J/R$ has order two and its nonzero coset gives a monodromy-stable signed frame of rank-one evaluations whose positions are the four endpoints.
\end{lemma}

\begin{proof}
The component residues at the four punctures give an equivariant homomorphism
\[
 \rho\colon J=\pr_W L\longrightarrow
        \FF_2^4/\langle(1,1,1,1)\rangle .
\]
Indeed a saturated period is represented by a meridian cocycle. Read its four local periods in the component groups of order two. Differences coming from integral coboundaries have zero residues, and an integral cocycle which is a rational coboundary comes from an invariant torsion point. Its component residues are equal on the four conjugate punctures, since the fundamental group of the punctured general line surjects onto that of $U$. Thus the map is defined on $L$. On $T=L\cap W^\perp$ the image is fixed by all endpoint permutations, hence zero. This proves the factorization. A short arc $\alpha$ with endpoints $i,j$ maps to the class of the vector supported on this pair.

Let $c$ represent $\rho(v)$ for $v\in J$. Pair a lift of $v$ in $L$ with the short arc $\alpha$ using the local calculation of Lemma~\ref{ang:gram}. This gives
$
 (v,\alpha)\equiv c_i+c_j\bmod 2.
$
Indeed one can move the pair to its ordinary tangency disc. In the triangular formula only the two caps and interior terms paired with a moving period occur. The latter vanish modulo two after normalization, since the polarization pairs a primitive nodal period with $\Lambda$ in $2y\ZZ$. Each cap contributes the corresponding component residue. If $c$ has even weight, subtract a short arc with the same residue, or zero when the residue is zero. The difference belongs to $2R^*\subseteq R$. Thus parity embeds $J/R$ in $\FF_2$. In the nontrivial case the eight shortest vectors of its nonzero coset form a signed frame. Indeed in $D_4=\{z\in\ZZ^4:\sum z_i\ \text{even}\}$ the possible frames are the coordinate vectors with signs and the two parities of $(\pm1,\pm1,\pm1,\pm1)/2$. The residue of a shortest vector marks a unique singleton modulo complementation. Opposites have the same residue, and all four singletons occur by equivariance and transitivity. This identifies the positions with the four endpoints.

Lemma~\ref{ang:positions} gives rank one for these evaluations.
\end{proof}

\subsection{The cubic resolvent of four endpoints}

Let $D$ be a quartic of the preceding type. Suppose $R=D_3$ and use the signed orthonormal frame $e_1,e_2,e_3$. We assume their evaluations have rank two. Denote the corresponding two-forms on the common splitting cover by $\omega_1,\omega_2,\omega_3$. Each $\omega_i^2$ is nonzero by the universal-line formula of Sections~\ref{sec:radon} and~\ref{sec:all-star}. Indeed on $\Hom(L_0,\CC^4/L_0)$ at $\PP(L_0)$ the two-form is the tensor of a nonzero alternating form on the first factor with the symmetric evaluation matrix on the other. It has rank four exactly when this matrix has rank two. We always compute holomorphic forms on smooth projective models.

\begin{lemma}\leavevmode\label{geo:quartic}%
\statementmark{3}{Lemma}{Resolution of the quartic}
The three positions are equivariantly the three partitions of the four endpoints into two pairs. The quartic $D$ is normal with at worst rational double points and its minimal resolution is a K3 surface.
\end{lemma}

\begin{proof}
In $D_3$ the root lines have representatives $e_i\pm e_j$. Two root lines have even pairing precisely when they have the same coordinate support. By the mod-two calculation of Lemma~\ref{ang:gram}, this means that their endpoint pairs give the same partition. All pairs occur. Indexing a support by the complementary coordinate gives the first assertion.

The stabilizer of the partition fixes $\omega_k^2$, so this form descends to a rational top form on the cubic cover of partitions. It is holomorphic on a smooth projective model. Indeed, after resolving the map from the splitting cover, over a prime divisor a top form of order $b$ pulls back to order $eb+e-1$ on a dominating divisor of ramification index $e$. A pole would persist. We use the same argument for the other descents of top forms below. There is a dominant generically finite rational map from $D\times D$ to this cover, given by the secant with the partition marked by its two chosen endpoints. Thus a resolution $\pi\colon\widetilde D\to D$ carries a nonzero holomorphic two-form, by the product formula for top forms. Adjunction gives $\omega_D=\cO_D$. Trace in duality embeds $\pi_*\omega_{\widetilde D}$ in $\omega_D$, since it is the identity on the smooth locus and its kernel is torsion. The nonzero global form therefore maps to a generator. Factoring through the finite normalization, its image lies in the conductor times $\omega_D$ by finite duality. Indeed maps of the normalization module to the structure sheaf are multiplications by rational functions lying in the conductor. Hence $D$ is normal. The adjunction generator has no poles on the resolution, so the singularities are canonical, thus rational double points by the classification of surface singularities. The crepant resolution has trivial canonical class and irregularity zero by rationality of the singularities and the hypersurface exact sequence. In particular $D$ contains only finitely many lines, since a curve of lines would make its K3 resolution uniruled.
\end{proof}

\begin{lemma}\leavevmode\label{geo:scalar}%
\statementmark{3}{Lemma}{Scalar inertia}
Every divisorial inertia on the line space other than the ordinary tangent inertia of $D$ acts on the frame by a scalar.
\end{lemma}

\begin{proof}
The bad divisors parametrize ordinary tangencies or lines through a curve of nonordinary values of the base. Lines through an isolated point and lines contained in a plane have codimension at least two. The tangent divisor of $D$ has the ordinary simple contact at its general line. One can see the separation from other divisors by the tangent space at such a line. For a surface tangency at $p$ with tangent plane $\Pi$, the normal functional on a line deformation is evaluation at $p$ modulo $\Pi$. For incidence with a curve at $p$, use the plane spanned by the line and the tangent to the curve. Thus a coincident divisor would have the same marked point for its general line, which is impossible since that point ranges over $D$.

Every other inertia preserves the three partitions, hence is diagonal in the signed frame. Its signs commute with the position monodromy along the divisor because the positive normal meridian is central in the punctured normal circle bundle.

Consider lines through a general point $p$ of a fixed curve $S$. If $S\subset D$, projection from $p$ acts transitively on the residual three intersections and hence on the partitions. Here $p$ is smooth on $D$ and the residual cover is irreducible by projection from this point. If $S\not\subset D$, projection from $p$ has degree four and is transitive. A nontransitive action on the three partitions would fix one, giving an intermediate quadratic field. The upper quadratic extension defines a nonidentity birational involution of $D$ preserving the projection. It lifts to an automorphism of the minimal K3 resolution by minimality. There are at most countably many such automorphisms by the Hilbert schemes of graphs and $H^0(T_{\widetilde D})=0$. Each such involution determines its centre. Otherwise on a dense open the line through a point and its distinct image would be the fixed line through two centres, forcing $D$ into that line. Thus a very general $p\in S$ has transitive action on the partitions in this case also. Removing further proper subvarieties of the direction space does not decrease monodromy by general position. It follows that all three signs are equal.

At another nonlinear prime the only nontrivial diagonal tangent inertia is a single sign change by the moving eigenvalues computed after~\eqref{gn:ratio}. Proposition~\ref{geo:sign} requires this prime to be a smooth quadric $Q$. For a general $p\in Q$ the plane $\Pi=T_pQ$ cuts $D$ in a smooth quartic $C$. Indeed it avoids the finitely many singularities and the dual quadric is not contained in the dual of $D$ by biduality. Also $p\notin D$. The pencil in $\Pi$ through $p$ fixes a partition, namely the position with changed sign. Projection of $C$ from $p$ therefore has a deck involution. By adjunction the plane embedding is the complete canonical system, so this involution is projective linear. It preserves every line of the pencil, since a general line contains at least two distinct points of $C$ and their images. It is thus a reflection with centre $p$, taking its lift to be the identity on the quotient by that centre.

Write $F,G_0$ for the quartic and quadratic equations of $D,Q$, and use the same letters for their symmetric polarizations. Put $p^\perp=\ker G_0(p,-)$. The reflection preserves $F|_{p^\perp}$ because $F(p)\ne0$ and it negates $p$. Its fixed plane of vectors is annihilated by $F(p,p,p,-)$. With $A=F(p,p,p,z)$ it is therefore $z\mapsto z-2Ap/F(p)$ on $p^\perp$. Expanding and clearing denominators gives
$-8AF(z,z,z,p)F(p)^2+24A^2F(z,z,p,p)F(p)-16A^4=0$.
By density the identity holds whenever $G_0(p)=G_0(p,z)=0$. For $p\in D\cap Q$ it yields $A=0$ throughout $p^\perp$. Thus the divisor of $F|_Q$ has all multiplicities at least two. They are even. Indeed an odd multiplicity must equal three, since the total bidegree is $(4,4)$. In a coordinate in which this component has positive degree it has degree one, leaving residual degree one. This is impossible since every other multiplicity is at least two. By $\Pic(Q)=\ZZ^2$ and surjectivity of restriction of quadrics, $F=H^2+G_0 K_0$ for quadrics $H,K_0$.

On $p^\perp$ the coefficient $A/F(p)$ now equals $H(p,z)/H(p)$. This reflection preserves $H$ and also $G_0$ since $p$ is radical there. Cancelling $G_0|_{p^\perp}$ shows that it preserves $K_0$. Thus $K_0(p,z)=K_0(p)H(p,z)/H(p)$ for $z\in p^\perp$, by the common reflection axis. This gives $d(K_0/H)|_Q=0$ at a general point, so $K_0=cH+d_0G_0$ for constants $c,d_0$. The resulting binary quadratic in $H,G_0$ factors, contrary to irreducibility of $F$. This excludes the additional nonlinear prime.
\end{proof}

\begin{proposition}\leavevmode\label{geo:d3}%
\statementmark{3}{Proposition}{The four weights of D3}
The four spin positions of $D_3=A_3$ have rank-one evaluations. Their monodromy on the standard weights is ordinary permutation monodromy.
\end{proposition}

\begin{proof}
For distinct $i,j,k$, the four-form $\omega_i\wedge\omega_j$ transforms by a sign under the stabilizer of position $k$. Pull the corresponding sign cover back along the secant map of Lemma~\ref{geo:quartic}, marking partition $k$. This cover is unramified in codimension one on $(D_{\rm sm})^2$. In fact the map to the line space is defined and quasi-finite at a general point of each divisor, since the diagonal and the pairs on contained lines have codimension two. The scalar signs of Lemma~\ref{geo:scalar} preserve the product. At an ordinary tangency of $D$, a root reflection fixing $k$ interchanges $i,j$ with equal signs, preserving the product. If it moves $k$, the loop obtained from the marked pair projects to an even power of the reflection.

By purity, the sign cover is étale on $(D_{\rm sm})^2$. Its character is a product of characters of the two factors. It therefore splits on the product of the corresponding connected covers of the smooth loci, each of degree one or two. Each normalized covering surface over $D$ has trivial canonical divisor with at worst rational double points. Indeed over a rational double point the finite cover of a punctured neighbourhood is given by a subgroup of the finite local group in $\SL_2(\CC)$, and the pulled-back generator extends on the crepant resolution. Thus each resolved covering surface has just one independent holomorphic two-form.

On the product of these resolutions every holomorphic four-form is consequently proportional to the nonzero pullback of $\omega_k^2$. Applying this to $\omega_i\wedge\omega_j$ gives the same proportionality on the splitting cover by comparison on a common generically finite cover. The Weyl group contains the sign change of $i,k$ fixing $j$, which negates the product and preserves the square. Hence $\omega_i\wedge\omega_j=0$. Also $\sum_i\omega_i^2=0$ by descent to the Grassmannian, which has no holomorphic top forms. Every signed sum of these three two-forms therefore has square zero. In particular the four vectors
\[
 \tfrac12(\epsilon_1e_1+\epsilon_2e_2+\epsilon_3e_3),\qquad
 \epsilon_i\in\{1,-1\},\quad \epsilon_1\epsilon_2\epsilon_3=1
\]
have rank-one evaluations by the universal-line formula and positivity of the first moment.

The Weyl action of $D_3=A_3$ is the full permutation action on these four weights, and the only further diagram action is a simultaneous sign. Lemma~\ref{ang:signedA} excludes it. This gives the ordinary permutation case of Section~\ref{ch:surfaces}.
\end{proof}

\section{Pairs of positions on a star}\label{ch:pairs}

We prove transitivity on unordered pairs for a signed orbit of rank-two evaluations in dimension six, under the hypothesis of a nodal tangency reversing one sign.

\subsection{The two products}

Let $n=3$, let $A\to U$ be the translation scheme and let $e_1,\ldots,e_w$ be an orthogonal frame of equal lengths on which line monodromy acts by signed permutations, transitively on the positions. Assume $w\ge2$. Take the splitting cover of the space of good lines for this representation. Clearing a common denominator and composing dual evaluations with a polarization isogeny, we use evaluations to $A$ on marked lines. We suppose that the evaluations have rank two on a general star, that the symplectic Hodge group of the very general fibre is full and that a general tangency to a nonlinear nodal component $Q$ reverses just one sign. Conjugating the sign change gives independent sign changes, hence transitivity on signed labels. The period map has generic rank three by Proposition~\ref{gn:monodromy}. The results of Section~\ref{ch:quadric} give a smooth quadric $Q$, with nontrivial sign on the vanishing period on the ordinary open of each general ruling. We use Lemma~\ref{geo:stationary} for the stationary classes.

\begin{proposition}\leavevmode\label{jac:pairs}%
\statementmark{3}{Proposition}{Transitivity on unordered pairs}
Under these hypotheses the group on positions is transitive on unordered pairs of distinct positions.
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:jac:pairs}.}}\par

Fix a very general $b\in Q$. Let $P_*$ be a smooth projective model of the common splitting cover of the line space, dominating the resolved signed covers for all positions and unchanged over the good lines. Such a model is obtained by resolving the closure of the simultaneous graph of the finitely many maps to these resolutions. On the marked space $I_{P_*}$ all the evaluations extend over $q_{P_*}^{-1}(U)$ by the extension theorem for abelian schemes. Over a dense open of centres the fibres of $q_{P_*}$ are smooth by generic smoothness, and the locus of good lines is dense in each fibre by the fibre dimension theorem applied to its complement. Choose the transverse disc $b_t$ on a general algebraic curve through $b$, shrinking it so that its punctured disc lies in this open. Take $Y_t=q_{P_*}^{-1}(b_t)$ there, retaining all components. Put $V_t=H^1(A_{b_t},\QQ)$, let $J_t$ denote the inverse polarization pairing, and denote the degree-one pullbacks by $A_i\colon V_t\to H^1(Y_t,\QQ)$. Write $N_t$ for the monodromy logarithm on $V_t$ and put $x_t=N_tu\ne0$. We use $N_t$ also on the images of the evaluated products, with its derivation action. The maps on a general star are obtained in algebraic families over an open of centres, so the identities below, first proved at a very general centre, hold by parallel transport. A finite base change multiplies the logarithm by its degree.

\begin{lemma}\leavevmode\label{jac:sym2}%
\statementmark{3}{Lemma}{The pairing on the symmetric square}
For $i\ne j$ put $S_{ij}(a^2)=A_i(a)A_j(a)$ on $\Sym^2 V_t$. There is a nonzero constant $d_{ij}$ such that
\[
 \int_{Y_t} S_{ij}(a^2) S_{ij}(c^2)=d_{ij} J_t(a,c)^2 .
\]
\end{lemma}
\begin{proof}
Consider the map from $\Sym^2V_t$ given on squares by $a^2\mapsto A_i(a)A_j(a)$. If zero on general stars, it vanishes on holomorphic forms as an identity of forms, by Hodge decomposition. Use the two-forms $\omega_i,\omega_j$ on the connected splitting cover of the Grassmannian, obtained by the pullback construction on the universal line of Section~\ref{sec:all-star}. Here we pull back the form on the compactification in Lemma~\ref{jac:neutral}. It extends on a resolution. On the smooth open of the parameter space the pulled-back forms extend over the projective line bundle by properness in codimension one and Hartogs, and thus descend from its base. At a general line their matrices are the products of the same nondegenerate alternating tensor in dimension two with symmetric matrices $Q_i,Q_j$ of size two. These latter matrices give the differentials of the two evaluations on each general star on the line. In particular both are nonsingular. Vanishing on squares says $Q_i(a)\wedge Q_j(a)=0$ for every $a$ in the two-dimensional quotient by the line direction. Thus $Q_j=fQ_i$ and $\omega_j=f\omega_i$. Closedness gives $df\wedge\omega_i=0$. Nondegeneracy in dimension four gives $df=0$. The ratio is nonzero, contradicting reversal of the $i$-th sign alone, available by conjugacy. The kernel is a rational Hodge substructure and the pairing induced by integration is a Hodge tensor up to Tate twist. The full symplectic Hodge group therefore acts on this kernel and preserves the pairing. Irreducibility gives injectivity and uniqueness of the pairing up to scale. If $0\ne a\in V_t^{1,0}$, then $S_{ij}(a^2)$ is a nonzero holomorphic two-form. Its integral pairing with its complex conjugate is positive. This proves $d_{ij}\ne0$.
\end{proof}

Let $f_i\colon\bigwedge^2 V_t\to H^2(Y_t,\QQ)$ be the alternating product for a single position. On the primitive summand the invariant pairing is unique up to a scalar. Thus, provided $J_t(a,c)=0$, there are constants $g_{ij}$ with
\[
 \int_{Y_t} f_i(a\wedge c) f_j(d'\wedge h')
 =g_{ij}\bigl(J_t(a,d')J_t(c,h')-J_t(a,h')J_t(c,d')\bigr).
\]
There is no condition on the second argument, since the primitive summand has no trivial quotient.

\begin{lemma}\leavevmode\label{jac:altsum}%
\statementmark{3}{Lemma}{Relations among the pairings}
One has $g_{ii}\ne0$ and $\sum_jg_{ij}=0$.
\end{lemma}
\begin{proof}
The image of the rank-two evaluation is a divisor on the simple abelian threefold, hence ample. The projection formula and hard Lefschetz give the first assertion, using the generic degree and the fact that the ample class is a multiple of the polarization. For the second, $\sum_j f_j$ on holomorphic two-forms descends by the signed permutation action to rational two-forms on the star. There is no pole at a general point of any divisor, since a pole would persist under finite pullback by the local parameter formula. There are no holomorphic two-forms on $\PP^2$. Irreducibility of the primitive summand now gives the vanishing there.
\end{proof}

\subsection{The periods on a transverse circle}

Choose a common integer $d'>0$ with $d'e_i\in J^\vee$ and a reverse isogeny $\psi$ with $\psi\lambda=[h']$, $h'>0$. On each good line the logarithm cocycle of $\psi\nu_{d'e_i}$ has rational class $d'h'e_i$ by Lemma~\ref{jac:dual}. Thus the mixed periods used below have the same normalization for all positions.

Order the two intersections with $Q$ by taking the full finite cover of orderings over the good lines. Take the closure of this family over the transverse curve, including in its graph both ordered points, the map to $I_{P_*}$, and the map to the blowup of the family of stars at the two ruling directions over $t=0$. Retain the components dominating the curve and resolve, preserving the smooth open of good lines. After shrinking, this gives a smooth projective family over the punctured disc with a generically finite map to the original family there. Summing over all sheets multiplies the pairings by the common degree of the ordering cover, by the projection formula. Apply one-parameter projective semistable reduction to this model. After finite base change $t=(t')^\kappa$ we thus have a smooth total space $\mathscr Y$, a reduced simple normal crossings central fibre and a morphism $\mathscr Y\to I_{P_*}$ over the mark. All graph projections persist under the modification. We keep the notation $Y_t$ for the nearby fibres and pull back all classes. The evaluation pullbacks commute with parallel transport over the punctured disc since the maps are defined in family. In particular $N'A_i(v)=\kappa A_i(N_tv)$, where $N'$ is the logarithm on the new family. For each position, using the same multiple and reverse isogeny in the evaluation, the pullback of $\widetilde y$ from Lemma~\ref{geo:stationary} gives a specified extension of $A_i(y)$ to $\mathscr Y$ for every invariant class $y$.

On $H_1(A_{b_t},\QQ)$ let $M$ be the nodal monodromy, with $\im(M-1)=\QQ e$. At a general point of a double curve use the transverse circle in the nearby fibre. Its oriented homology class is locally constant along the double curve away from triple points, by the annulus bundle description. The circle can be perturbed within a small ball on the nearby surface into the good-line open by transversality. Its projection is then a loop of good lines, with both the ordered roots and the signed frame returning to their initial values. We write $t'$ for the new parameter.

\begin{lemma}\leavevmode\label{jac:circle}%
\statementmark{3}{Lemma}{Periods along a joining path}
In a disc about $b$, take coordinates with $b_t=0$ and punctures $p_d\to0$. Fix a second mark $z\ne0$ distinct from the limiting punctures. Let $c$ be the logarithm cocycle of the evaluation of a label $v$, based at $z$. Write $c(\delta_d)=k_de$ for the positive meridians. For each loop $\gamma$ as above, let $\gamma_b,\gamma_z$ be the lifts at the two marks. Use the initial joining path to base $\gamma_b$ at $z$. Then $c(\gamma_b)\in\QQ e$ and
\[
 c(\gamma_b)-c(\gamma_z)=\sum_d k_d\,\operatorname{wind}(-p_d)e .
\]
\end{lemma}
\begin{proof}
The classes in $\ker N_t$ extend over the local total space of the nodal degeneration after choosing an étale origin. Their pullbacks extend across the indeterminacy of the evaluation on a smooth ball about the specified point by general position in degree one, as in Lemma~\ref{geo:stationary}. They vanish on the loop. Their annihilator is the vanishing line. We may perturb the loops on the nearby surface into the open of general lines.

On the punctured family use the usual cocycle from continuation of logarithms, with $c(gh)=c(g)+T_g c(h)$, where $T_g$ acts in homology. Its indeterminacy is addition of $(1-T_g)v_0$. The meridian values are as stated by rational parabolicity. Since all $T_{\delta_d}=M$ fix $e$, the restriction to the punctured disc is additive and computed by meridian counts. The loop $\gamma_b\gamma_z^{-1}$ comes from this punctured disc by the homotopy sequence over the parameter circle. Its counts are
$\operatorname{wind}(-p_d)-\operatorname{wind}(z-p_d)=\operatorname{wind}(-p_d)$, by the functions $\zeta-p_d$ on the family of punctured discs with mark $\zeta$. The initial joining paths cancel. Its monodromy is a power of $M$, and $c(\gamma_b)\in\QQ e$. Applying the cocycle identity first shows $c(\gamma_z)\in\QQ e$ and then gives the equality.
\end{proof}

We recall the endpoint pairing in Section~\ref{sec:parabolic}. For two nearby punctures the short tangent arc, denoted by $a$, is orthogonal to $v$ precisely when the two coefficients $k_p,k_q$ of the evaluation of $v$ agree. Indeed the local primitives at the ends have values $h_d$ with $(1-M)h_d=k_de$ in a common convention. Their pairings with $e$ are the same nonzero multiple of $k_d$. Subtracting the local primitives with cutoffs in the integral along the joining arc gives the difference of these pairings. This calculation is unchanged by the common polarization isogeny and clearing denominators.

\begin{lemma}\leavevmode\label{jac:otherline}%
\statementmark{3}{Lemma}{The contribution from another line}
Above a line not contained in $Q$ every period on the indicated circles vanishes off at most one position.
\end{lemma}
\begin{proof}
Choose $z$ with smooth-value limit. The evaluation there extends on the smooth parameter ball by the extension theorem for abelian schemes, so $c(\gamma_z)=0$. There are at most two nearby punctures and the sum of their windings is zero by Weierstrass preparation, since the value of the quadric at $b_t$ is fixed along the loop. In the two-point case the difference is supported on the short arc by the endpoint pairing. This is a tangent axis even at an exceptional direction, by perturbing to an ordinary tangency while retaining the isolated disc about the mark.
\end{proof}

\subsection{Lines contained in the quadric}

For a ruling $L'$ through $b$ the restriction of the quadric to a moving line provides three local coordinates on the family of stars. Indeed $H^0(N_{L'/B})\to H^0(\cO_{L'}(2))$ is surjective with kernel $H^0(N_{L'/Q})=H^0(\cO_{L'})$. The tangent space of the family of stars prescribes displacement at $b$ in the transverse direction, excluding this kernel. Trivialize the lines with the mark at zero and infinity away from the two limiting roots. On the blowup with ordered roots write
\[
 Q|_{\ell'}(\zeta)=\rho(\zeta-p)(\zeta-q),\qquad Q(b_t)=\rho p q ,
\]
using the same local trivializations, up to units. The windings of $\rho,p,q$ sum to zero.

Take a negative angular lasso $A$ on $L'$ based at $z$. Choose $z$ in a small ordinary disc about $b$, outside the limiting endpoints, and use the same base point and access paths in this disc when comparing lassos. Negativity means that the vanishing period changes sign along the ordinary part of the lasso. Such lassos exist by Subsection~\ref{geo:angular}. Choose it disjoint from the limiting endpoints and transport it at fixed mark coordinates to sufficiently nearby lines. The monodromy $T_A$ sends $e$ to $-e$ and commutes with $M$ by the oriented normal circle. Encircling a limiting endpoint changes transport by a normal meridian, which fixes $e$. For sufficiently small displacements the compact lasso avoids the moving punctures throughout the parameter loop. The resulting map of a torus to the marked incidence gives $[\gamma_z,A]=1$. At $z$ the winding of $Q|_{\ell'}(z)$ is $m=\operatorname{wind}(\rho)$ since the endpoint factors wind zero. The parameter loop at $z$ stays in a small ordinary tube and has monodromy $M^m$. The cocycle identity gives
\begin{equation}\label{jac:commute}
 (1-T_A)c(\gamma_z)=(1-M^m)c(A).
\end{equation}

\begin{lemma}\leavevmode\label{jac:rulingpair}%
\statementmark{3}{Lemma}{The pair associated to a ruling}
On a double curve above a ruling all periods vanish off at most two positions. Whenever two distinct positions are needed, their unordered pair belongs to a single orbit depending only on the ruling.
\end{lemma}
\begin{proof}
If neither endpoint limits to $b$, then $m=0$. By Lemma~\ref{jac:circle} and \eqref{jac:commute} the periods vanish.

Suppose first that both endpoints tend to $b$. Besides the short arc $a$, use the arc $a'$ obtained by detouring the path to $p$ about a simple negative lasso $A$. Both are tangent axes. In fact the normal quadratic chart permits moving $p$ along the lasso with $q$ fixed. Transport of the short arc gives the detour, up to orientation and winding about its own endpoint. This transport can be made with $\rho$ sufficiently small, since the compact paths outside the small disc are in the ordinary locus of the limiting ruling. Within the disc use distinct endpoints and parallel paths for the stem of the lasso. Choose a compact narrow neighbourhood of the lasso and short arc containing no other singular marks of the limiting ruling. For sufficiently small $\rho$ the point-pushing isotopy may be supported there. One may perturb the path of lines off the other bad incidences while preserving these conditions. This uses the full line space for transport, without a fixed star.

Put $(1-M)c(A)=h_A e$. For the windings $\alpha,\beta$ of $p,q$, respectively, we have $m=-\alpha-\beta$. By Lemma~\ref{jac:circle} and \eqref{jac:commute},
\[
 2c(\gamma_b)=\bigl((\alpha-\beta)(k_p-k_q)
       +(\alpha+\beta)(k_p+k_q-h_A)\bigr)e .
\]
Both $k_p-k_q$ and $k_p+k_q-h_A$ are independent of the coboundary, since changing $k_p,k_q$ by $h$ changes $h_A$ by $2h$. For a word $w'$ in $A,\delta_p,\delta_q$ define $\epsilon(w')$ and $h_{w'}$ by $T_{w'}e=\epsilon(w')e$, $(1-M)c(w')=h_{w'}e$. Then
\[
 h_{w'w''}=h_{w'}+\epsilon(w')h_{w''},\qquad
 h_{\delta_p}=h_{\delta_q}=0,\quad \epsilon(A)=-1 .
\]
In particular $h_{w'}=h_A$ if $\epsilon(w')=-1$. The detoured path to $p$ replaces $\delta_p$ by $w'\delta_p(w')^{-1}$ with $\epsilon(w')=-1$, since after filling the two endpoints the change of stem goes once around the lasso in the chosen neighbourhood. The cocycle on this meridian is $(h_A-k_p)e$, independently of the endpoint windings. Keeping the path to $q$ fixed, the endpoint pairing therefore identifies the kernels of the two functionals with $a^\perp$ and $(a')^\perp$, respectively. Thus for $v\perp a,a'$ one has $c(\gamma_b)=0$.

If $p$ alone tends to $b$, choose a negative lasso with its enclosed small disc away from the limiting $q$. There are at least two negative punctures on a punctured projective line with nontrivial sign. Normalize $k_p=0$ by a rational coboundary, possible since $\im(1-M)=\QQ e$. All remaining coboundaries are induced by vectors in $\ker(1-M)$. They do not change $(1-M)c(A)$ because $M$ commutes with $T_A$. Now $c(\gamma_b)=c(\gamma_z)$, and \eqref{jac:commute} gives $2c(\gamma_b)=m(1-M)c(A)$. It therefore suffices to show $(1-M)c(A)=0$. For this test transport $q$ into the small disc about $b$, avoiding the lasso and its enclosed disc, $z$, the short path to $p$, and the first root. The complement of the small lasso disc with its stem and the attached short path is connected. This movement is possible also if the limiting $q$ is a bad point of the ruling, by first moving in its small neighbourhood and then along a compact path away from the prescribed mark paths. As above, a perturbation in the normal quadratic chart avoids the remaining bad incidences. The lasso, the short path and the meridian at $p$ persist in the smooth-value open throughout. To compare the cocycles, lift this path of good lines to the splitting cover and transport the coefficients at $z$ along it. The meridian at $p$ and the lasso trace cylinders in the marked incidence over $U$. Continuation of the evaluation logarithm along the path at $z$ identifies the two restricted cocycles up to the same coboundary, by applying the cocycle rule to the boundaries of these cylinders. The normal meridian $M$ is identified throughout by the ordinary tube at $z$. Once $k_p=0$ at both ends, the remaining coboundary comes from $v_0\in\ker(1-M)$ and leaves $(1-M)c(A)$ unchanged. At the final configuration take the short and detoured arcs and transport them back along this path. For a label orthogonal to both transported arcs, the first endpoint test gives $k_q=0$ at the final configuration, and the second gives $(1-M)c(A)=0$ there. The same vanishing therefore holds at the initial configuration. This proves the support assertion without transporting a transverse circle from one star to another.

Finally compare any two choices of negative lasso at two fixed distinct general roots close to the mark. Vary only $\rho$, and take a finite radial power so the labels return along the loop at $z$. Here the centre need not be fixed. The evaluation at $z$, with an étale origin, extends over the radial disc. Indeed after the finite radial power the line labels extend to the finite normalization. The evaluations are rational maps with proper target along the arc and are defined at its generic point, so they extend by the valuative criterion. The invariant classes extend over the local degeneration, so $c(\gamma_z)\in\QQ e$ for this radial loop too. Indeed on the inverse image $X_{\mathrm{tube}}$ of the small transverse disc of auxiliary marks, subtracting the origin loop gives the logarithm displacement in $H_1(X_{\mathrm{tube}},\QQ)=H_1(A_{b_t},\QQ)/\QQ e$ by Lemma~\ref{per:models}, using parallel transport on the ordinary tube. Hence \eqref{jac:commute} gives
$(1-M)c(A)=2c(\gamma_z)/m$ independently of the lasso. Thus $k_p+k_q-h_A$, with kernel $(a')^\perp$, is independent of the lasso. This determines the second position if it is distinct from the first. For a fixed lasso take both roots in a smaller ordinary disc disjoint from the lasso. The space in the quadratic chart with distinct ordered roots there and sufficiently small nonzero $\rho$ is connected, and deleting the remaining proper analytic subsets of bad lines preserves path connectedness. The short arc line is unchanged under braiding inside the disc, since the local half-twist acts on it by a sign. With the same access path to the disc the detoured test is also unchanged up to transport, since a change of stems inside the disc is a word in $\delta_p,\delta_q$ with sign one and $h_{w'}=0$. Thus one can compare all configurations at fixed general roots. Two choices of lifting a comparison path differ by line monodromy. Together with independence of the negative lasso this gives a single orbit of unordered pairs for the ruling.
\end{proof}

\subsection{Comparison of the two rulings}

For an oriented double curve $C$ in a reduced semistable degeneration of projective surfaces, denote by $r_C(\alpha)$ the period of a degree-one class on the corresponding oriented transverse circle. Denote the monodromy logarithm of the semistable family by $N'$.

\begin{lemma}\leavevmode\label{jac:residues}%
\statementmark{3}{Lemma}{The residue pairing}
For classes $\alpha,\beta$ of degree one on the nearby fibre $Y_t$ and a degree-two class $\eta$ on the total family,
\[
 \int_{Y_t} (N'\alpha)\,\beta\,\eta
   =\pm\sum_C r_C(\alpha)r_C(\beta)\int_C\eta ,
\]
with a common sign determined by the monodromy convention.
\end{lemma}
\begin{proof}
Represent $\eta$ by a closed form vanishing near all triple points, using the Poincaré lemma with cutoffs. On the remaining compact exterior the local smoothing $xy=t'$ has monodromy a single twist on the annular bundle over each double curve and identity away from these bundles. Explicitly, the two normal bundles are paired by the smoothing parameter. In the tubular neighbourhoods lift a full turn of the base with fractions $h_0,1-h_0$ in the two normal circles, where $h_0$ is a monotone radial cutoff from zero to one. This description commutes with changes of unitary trivializations and matches the exterior trivializations on the two ends. Equivalently one obtains this model by the tubular neighbourhood theorem on the double stratum, with the second normal coordinate adjusted by a unit to give the product parameter. To arrange compatibility at the ends, take two nested coordinate polydiscs about each triple point in the region where $\eta$ vanishes. On the collar of the cut the local parameter is $xyz=t'$. A lift of angular rotation is a sum of rotations in the three coordinates with real coefficients summing to one. Near each incident double stratum use the two prescribed fractions and coefficient zero on the third coordinate. The three such regions are disjoint on the collar for sufficiently thin tubes. Where only one coordinate is small, rotate that coordinate alone, in agreement with the trivialization fixing the other two coordinates. These prescriptions agree at the ends of each twist. Interpolate with equal fractions inside the smaller polydisc by a partition of unity. These fields preserve the absolute values of the coordinates, so the triple-point cuts are invariant. On the complement of the tubes and triple-point polydiscs the family extends as a proper submersion on every boundary stratum as well as the interior over the disc. Use a smooth trivialization there, with the product trivializations at the tube ends, obtained by extending the prescribed horizontal lifts on collars and integrating along radial segments in the base. In this way all further monodromy is confined to the regions where $\eta$ vanishes.

On a neighbourhood of the support of the twist, replace $\alpha$ by a radially constant circle-invariant representative by radial retraction, averaging and exact corrections supported on a larger annular bundle. Its angular contraction for a circle of period one is $r_C(\alpha)$, constant by closedness. Similarly $\eta$ there may be taken from the base curve by the tube retraction in the total family. For $\eta$ the homotopy operator of the contraction of the total normal tube toward the cut double curve gives a primitive vanishing near the triple ends, since the form already vanishes there. The corrections for $\alpha$ can be cut off inside these neighbourhoods. Where $\eta$ is supported, the difference of $\alpha$ under monodromy is therefore zero off the twists and $r_C(\alpha)\,dh_0$ on the corresponding annular bundle, up to the common sign. Wedging with the form pulled back from $C$ selects only the angular component of $\beta$ after multiplication by $dh_0$. Integrating first on the annulus gives $\pm r_C(\alpha)r_C(\beta)$ since the cutoff changes by one. Reversing the choice of the two branches reverses both circle periods, leaving the product unchanged. The complex orientations fix the same sign at every double curve. The omitted ends contribute nothing since $\eta$ vanishes there. Finally, writing $T'$ for the monodromy, $(T'-1)^2=0$ on degree one by the monodromy theorem for this semistable family, so $N'=\log T'=T'-1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{jac:pairs}]%
\leavevmode\proofmark{3}{jac:pairs}{Proof of Proposition 12.1}\leavevmode\phantomsection\label{pr:jac:pairs}
Fix $i\ne j$ and set $P=A_i(x_t)A_j(u)$, $P'=A_i(u)A_j(x_t)$. Then $N_t P=N_t P'=A_i(x_t)A_j(x_t)$, so $P-P'$ extends to a degree-two class $\eta$ on the total space by the local invariant cycle theorem \cite[Theorem~1.7.1(2)]{dCM09}. Since $J_t(x_t,u)\ne0$ by the transvection formula, Lemma~\ref{jac:sym2} gives
\[
 \int_{Y_t} P\,\eta
 =-\int_{Y_t}P P'
 =\int_{Y_t} S_{ij}(x_t^2)S_{ij}(u^2)\ne0 .
\]
Apply Lemma~\ref{jac:residues} to $A_i(u),A_j(u),\eta$, observing that $N'A_i(u)$ is a nonzero multiple of $A_i(x_t)$. There is a double curve on which both transverse periods are nonzero. By Lemmas~\ref{jac:otherline} and~\ref{jac:rulingpair} every pair belongs to one of at most two orbits, one for each ruling.

Take $i\ne j$ with $g_{ij}\ne0$, possible by Lemma~\ref{jac:altsum}. Let $y_0\in\ker N_t$ be the restriction to the nearby fibre of the class $y_a$ associated to a nonzero tangent $a$ to the first ruling, as in Lemma~\ref{geo:stationary}. We have $J_t(x_t,y_0)=0$ since $x_t=N_tu$ and $N_ty_0=0$. To see that $J_t(y_0,\overline{y_0})\ne0$, pair the two extending classes with the square of an ample class on $X$. On a smooth fibre this integral is a nonzero constant times $J_t(y_0,\overline{y_0})$, since the ample class restricts to a multiple of the polarization. Specializing the fundamental cycle gives the sum of the integrals on the normalized central components. There the classes come from holomorphic one-forms and their conjugates by Lemma~\ref{geo:ordinary}. After multiplication by $\sqrt{-1}$ every term is nonnegative, and the term on the component through the origin is positive since the form is nonzero and the ample class pulls back to a positive form on the open orbit. Hence
\[
 \int_{Y_t} A_i(x_t)A_i(y_0)A_j(u)A_j(\overline{y_0})
    =g_{ij}J_t(x_t,u)J_t(y_0,\overline{y_0})\ne0 .
\]
Apply Lemma~\ref{jac:residues} to $A_i(u),A_j(u)$ and the extended product $A_i(y_0)A_j(\overline{y_0})$. There is only the common base change factor in $N'$. Every contributing edge is over a ruling by Lemma~\ref{jac:otherline}. For the extension in this application take the product of the specified pullbacks of the stationary classes from $I_{P_*}$. If the general point of a double curve projects to the first ruling $L'$, the entire curve maps to $P_*(L')\times\{b\}$ by closedness. Lemma~\ref{geo:stationary}(b) then kills the restriction of the first factor, since $a\in T_bL'$. Hence the integral of this particular extension is zero on every double curve above the first ruling. Thus the pair occurs for the second ruling. Interchanging the two rulings proves occurrence for both. The two orbits have a common unordered pair and therefore coincide. Since every unordered pair was shown to belong to one of them, the action is transitive.
\end{proof}

\section{Two numerical tests in dimension six}\label{jac:numbers}

We exclude two rank-two affine orbits for which the fixed and variable lattices split integrally. We return to the numerical notation $t,h,D=dt^3$ and $N$ of Section~\ref{ch:general}. In this section $u_i$ ranges over entries of $\mathcal U$, counting both entries at an additive point. Here $y$ is the squared length of a coordinate vector, so the tangent roots have squared length $2y$.

\begin{lemma}\leavevmode\label{jac:d3}%
\statementmark{2}{Lemma}{A cubic component with two geometric components}
Suppose that a nonlinear component of degree three and geometric type $I_2$ gives the root lattice $D_4$. Then $J=R$.
\end{lemma}
\begin{proof}
Write $R=D_4$ in the normalization of Section~\ref{ch:angular}. For a saturated period its three component residues give an element of $\FF_2^3/\langle(1,1,1)\rangle$, since the residues of an invariant torsion point agree at all three punctures. This construction on $L$ is equivariant for line monodromy. A tangent root maps to the vector of its endpoint pair, by Section~\ref{ch:angular}. If $J/R\ne0$, choose a frame $e_i$ of the eight shortest vectors in a nonzero coset in $J/R$, allowing triality. Take $p\in L$ with projection $e_1$. The four periods $p-e_1+e_i$ lie in $L$, since $e_i-e_1\in R\subset W_0$. Their residues are distinct, as all pairwise differences are roots.

The Weyl group $W(D_4)$ fixes the chosen discriminant coset and permutes its four positions as $S_4$. The endpoint action is the quotient to $S_3$ on the three partitions into two pairs. Indeed the three root support classes are detected by inner products modulo two with all the roots, which distinguish the three nonzero residues. In the chosen frame these are precisely the three partitions. A double transposition of the four coordinates with positive signs is in the Weyl group and acts trivially on the endpoints. It fixes the fixed projection of $p$ and interchanges two periods with distinct residues, a contradiction.
\end{proof}

\begin{proposition}\leavevmode\label{jac:d4e8}%
\statementmark{2}{Proposition}{The two exceptional signed cases}
Use the six-dimensional restrictions of Sections~\ref{ch:general} and \ref{ch:angular} with $m_i\le2$ for every $i$ and each $u\in\mathcal U$ a power of two at least $1/2$. Suppose that $x\equiv e_1\bmod J$ in a signed frame, with full affine orbit $\{\pm e_i\}$ of evaluation rank two. The following cases are impossible.
\begin{enumerate}
\item $w=4$, $W_0=J=R=D_4$, with at least three entries $y$ from a nonlinear nodal prime.
\item $w=8$, $R=D_8$, $W_0=J=E_8$ obtained by adjoining a spin weight, with at least two entries $y$ and an entry $y/2$ from a disconnected linear prime.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose the marking so that $x=e_1$, by changing it by a period projecting to $x-e_1$. Write $m=M_{\mathrm{pol}}$. In these cases $m=2$ in the presence of half-integral weights and $m=1$ otherwise. By Section~\ref{ch:periods}, $L=T\perp W_0$ and the mixed pairing on $L$ multiplied by $m$ is integral. Put $\epsilon=4$ in the first case and $\epsilon=1$ in the second. The determinant formula of Section~\ref{ch:periods} gives
\[
 m^{r-2}\left|\det T\right|
 = m^{r-2}\frac{k^2\prod_{u\in\mathcal U}u}{d^4\epsilon y^w}\in\ZZ .
\]
We use only the valuation at two. Taking multiplicity $2mj$ with zero fixed correction in the integral class formula is allowed since $me_1$ pairs integrally with $W_0$ in the first case, and $2me_1$ does in the second. For $1\le j\le6$, $0\le l\le3$, this gives the index test
\[
 z=2m^2j^2(h-y)+2mjl,\qquad
 \frac d6 z(z+t)(z+2t)+\frac{4(z+t)}t\in\ZZ .
\]
Indeed $2me_1$ pairs integrally with the spin lattice because $my\in\ZZ$. No theta divisibility is used in the enumeration.

Let $p=1$ for $w=4$, $p=2$ for $w=8$. We have $pe_i/y\in J^\vee$. Denote by $L_2$ the second moment on the full orbit of $e_i$ and by $c_D$ the coefficient of the swept divisor. The dual first and second moments and the affine estimates of Section~\ref{ch:sections} give
\[
 \frac{2p^2}y,\quad aL_2(p/y)^4\in\ZZ,\qquad
 0<L_2\le\frac{3y^2}w,\qquad
 c_D=\frac{kL_2}d\in m\ZZ_{>0}.
\]
Moreover $c_D(h-y)\in\ZZ_{\le2}$, and $c_D^2 L_2\ge1$, the latter by the volume of the descended divisor. The factor $a$ is the second elementary divisor of $\lambda$.

We give the full ranges of the enumeration. By Proposition~\ref{jac:bounds} and Lemma~\ref{gn:RR},
\[
 N=r+10+w\le39,\quad (r+1)\max(dt^3,h^3 k/d)\le24(r+4),
 \quad 120D\in\ZZ,\quad 120D\ge2488-14N .
\]

Set $M=\max(\{1\}\cup\mathcal U)$. The images of the meridians on $K$ have exponents the numerators of the weights at nodes and $s$ on additive planes by the two Smith factors $1,j$. Thus $M\mid c$ and $MK\subset G_o$. Also $G_o\subset\ker(m\lambda)$ and the two inclusions agree at odd primes. Consequently
\[
 k_0=\left(\frac a{\gcd(a,M)}\,\frac cM\right)^2,\qquad
 k/k_0\in 2^{\ZZ_{\ge0}},\qquad
 k\le36^2\left(\frac{12}{15+w}\right)^6 .
\]
Here we used $N\le12\sqrt{ht}$. We have $d/k\le M^2$, and $M\le12h$, so $M\le36\cdot12^3<2^{16}$. Enumerate these powers, $c/M\le\sqrt{k}$, $a\mid c$, and $k$ as above. For $t=A/B'$ reduced, $B'\mid12M$, $(B')^3\mid120d$, $d A^3\le36(B')^3$. For each choice enumerate the numbers of the weights $1/2,1,2,\ldots,M$ in descending order subject to
$\sum_{u\in\mathcal U} M/u=12Mt$, $k(\sum_{u\in\mathcal U} 2u)^3\le36\cdot24^3d$ and $15+w\le N\le39$. More precisely, take $v=N$, $H=\lfloor24(36d/k)^{1/3}\rfloor$ and $U'=12Mt$. For the entry with $2u=2^i$ and multiplicity $e$ replace
\[
     (v,H,U')\quad\text{by}\quad
     (v-e,H-2^ie,U'-2^{1-i}Me)
\]
as in \eqref{bl:weightrec}, starting at $i=1+\log_2 M$. Require a positive initial multiplicity if $M>1$. At $i=0$ take $e=v$ and require $H\ge v$ and $U'=2Mv$, allowing $v=U'=0$. At any earlier step $HU'\ge2Mv^2$ by Cauchy--Schwarz. For every resulting multiset impose the two bounds involving $D$ above.

The successive counts are as follows. The first column counts the choices of $(a,c,k,t)$ and the multiplicities. Each multiset occurs once, since $M$ is determined by it and the recurrence removes the full multiplicity of each entry in turn. In the second choose also $y$ with the required occurrences of $y$ and, in rank eight, $y/2$, and impose $2p^2/y\in\ZZ$. In the third impose the determinant inequality at two and $m(h-y)\le2$. For the last column take $c_D/m$ between one and $\lfloor3ky^2/(mwd)\rfloor$, substitute $L_2=c_Dd/k$, and impose the remaining moment and index conditions.
\[
\begin{array}{c|rrrr}
 w&\text{multisets with parameters}&y&\text{determinant and height}&c_D\\\hline
 4&25988&21940&466&9\\
 8&12712&23480&657&1
\end{array}
\]

For $w=8$ the only row has $y=4$, weights $2^{[22]},4^{[4]}$, where brackets indicate repetitions. At a node the divisibility $g_i=m_i u_i$ is even. On an additive plane both $s_i/j_i$ and $s_i$ are even, so the plane also pairs evenly with $\Lambda$ by Lemma~\ref{per:models}. Corollary~\ref{per:generation} would make $\lambda$ divisible by two. For $w=4$ there are nine rows. Five have $y=1$ and a half-integral entry. This is impossible by the linear lasso and nonlinear arc comparisons of Section~\ref{ch:angular}. Indeed for a single $D_4$ factor Lemma~\ref{ang:weights} forces $g=2y$ at a disconnected linear prime, including the triality alternatives. At a different nonlinear prime its short arc in $R$ has square at least $2y$.

Two more rows have $(a,c)=(8,8)$, $y=2$ and at most two entries of weight one. The quotient of $\Lambda/2\Lambda$ by the radical has dimension two. The disconnected primes have zero projected saturated moving groups, since their moving periods pair evenly with $\Lambda$. For the integral fibres the moving ranks on this quotient count the odd weights by Section~\ref{sec:parabolic}. The projected moving groups generate and have no common fixed vector by nondegeneracy. Their ranks must sum to at least four by the product relation, or by the parabolic Euler formula, a contradiction.

The remaining two rows, in the order $(y,r,a,c,k,t,h,m)$, are $(1/2,6,1,1,32,3,1,2)$, $(1,6,2,4,32,3/2,2,1)$.
Here $mT$, meaning $T$ with the pairing multiplied by $m$, is unimodular of signature $(2,2)$. Choose a characteristic vector $\kappa$ for this pairing. Its square in the multiplied pairing is divisible by eight by van der Blij's lemma. The integral formula in Section~\ref{ch:periods} allows multiplicity $m$ and fixed term $m\kappa/2$ since the fixed congruence is the characteristic condition and $mW_0$ in the same convention is even with $e_1$ in its dual. We obtain $q/2\equiv m^2(h-y)/2\bmod m$, so we may take $q/2=3,3/2$, respectively. Each index is $35$. In both rows the kernel of $m\lambda$ has order $64$ with its perfect theta pairing, and $G_o$ is an index-two subgroup. The annihilator has order two and lies in $G_o$, since its generator pairs trivially with itself and its own annihilator is $G_o$. The restricted radical therefore has order two, so Lemma~\ref{jac:theta} requires divisibility by four. This contradiction proves the proposition.
\end{proof}

\section{The signed lattices in dimension six}\label{ch:signednum}

We exclude rank two for the remaining signed evaluations when $n=3$. The two numerical arguments below apply to the cases of Proposition~\ref{gn:binary}.

\subsection{The numerical tests}
Write $M=2^m=\max\mathcal U$, and let $n_i$ count the entries $2^i$ for $0\le i\le m$. Set $S=G_o^\perp\subset K$ with respect to the polarization pairing. Since all effective weights are integral, $G_o\subset K$. By Lemma~\ref{per:disc}, $S=D_o/\Lambda$ has exponent $M$. In fact the image of a nodal generator on $\Lambda^\#$ is generated by $e_i/u_i$, and that of an additive generator is $s_i^{-1}(T_i-1)E_i$. Hence $M\mid c$, $MK\subset G_o$, and
\begin{equation}\label{num:enum}
 k_0=\left(\frac{c}{M}\frac{a}{\gcd(a,M)}\right)^2,\qquad
 k/k_0\in 2^{\ZZ_{\ge0}},\qquad
 k\le\min\{160,d^2/M\}.
\end{equation}
Here we used Lemma~\ref{gn:RR}. For the determinant put
$E=\sum i n_i-2v_2(d^2/k)$.
Then $|\det L|=2^E$, so $E\ge0$.

The nondegenerate quotient of $\Lambda/2\Lambda$ has dimension two if $2\mid a$, four if $2\nmid a$ and $2\mid c$. The moving images generate the quotient. Indeed the additional linear primes with $g=2y$ have zero projection of their saturated moving lattices, since at an unquotiented III the moving plane splits. Hence the sum of moving ranks is at least twice the dimension by the parabolic complex. Each prime contributes at most the number of its entries equal to one. Thus $n_0\ge4$ or $8$, respectively. If $c$ is odd, then $M=1$ and $n_0=N\ge17$. Also $L$ is even if every $m_i=1$ and $a$ is even, since the unique odd quadratic refinement on the nondegenerate binary plane pulls back to a monodromy-invariant refinement. The triangular calculation in Subsection~\ref{sec:parabolic-sub4} gives the assertion without using a section.

We use the bound $120D\ge2488-14N$ in the following enumeration, since $m_i\le2$ for all $i$ here.
\begin{enumerate}
\item Take $0\le m\le8$, $1\le c/M\le12$ and $a\mid c$. Indeed $t\ge1/3$, $12h\le12\cdot36^{2/3}/t<512$, and \eqref{num:enum} applies.
\item Take $t=A/B$ in lowest terms with $B\mid12M$, $B^3\mid120d$ and $1\le A\le16$. These follow from the reciprocal sum, $120D\in\ZZ$ and $120D\le4320$.
\item For each integer $12h$ allowed by $h^3 k_0\le36d$ and $144ht\ge17^2$, solve
\[
 \sum_i 2^i n_i=12h,\qquad \sum_i 2^{m-i} n_i=12Mt
\]
by choosing counts downwards from $m$, retaining $n_m>0$, $17\le N=\sum n_i\le39$, the lower bounds on counts above. At step $i$ write $H',U'$ for the two remaining sums. Term by term, the ratio of the contribution to $MH'$ to that to $U'$ is $4^j$ for $0\le j\le i$. Thus $U'\le MH'\le4^iU'$ and $U'\equiv MH'\bmod3$. The remaining count lies between $U'/M$ and $H'$.
\item Take $k$ as in \eqref{num:enum}, impose $E\ge0$ and use $\max(D,kh^3/d)\le36$ from Lemma~\ref{gn:RR}. This gives $4735$ rows with $45$ triples $(a,c,t)$. Once $w$ is chosen, take $r=N-w-10\ge5$ and impose the sharper bound $(r+1)\max(D,kh^3/d)\le24(r+4)$.
\end{enumerate}

For an integral class of multiplicity $b$ and half-square $z\bmod b\ZZ$, we apply Lemma~\ref{jac:theta} to $j$ times the class plus $u\ell$ for $1\le j\le6$, $0\le u\le3$. Explicitly, put $R_j=\gcd(a,jb)\gcd(c,jb)$. If a subscript ${\rm odd}$ denotes the odd part of an integer, we require
\[
 2^{\max\{0,v_2(k)-v_2(d)-v_2(R_j)\}}
      \frac{d_{\rm odd}}{(R_j)_{\rm odd}}
      \ \bigm|\ P_X(j^2z+jbu).
\]
Indeed the radical has order dividing $(d^2/k)R_j^2$ by the annihilator bound of Lemma~\ref{jac:theta}. At odd primes $G_o$ contains the full primary kernel. Let $R$ be the chosen tangent root lattice and take $\xi\in-x+J\subset R^*$. In the $D_w$ case, $2\xi\in J^\vee$ for the representatives below. In the $A_1^w$ case the same inclusion follows from $2R^*=R$ and the integrality of $y$. Thus Proposition~\ref{per:formula} allows $b=2$ with zero fixed correction. Since $2\|\xi\|^2\in\frac12\ZZ$ for $D_w$ and $2\|\xi\|^2\in\ZZ$ for $A_1^w$, the index test must hold for $z=2h-i/2$ for some $i\in\{0,1,2,3\}$ or $i\in\{0,2\}$, respectively. Denote the corresponding counts by $N_D,N_A$. For the two sums in \textup{(c)}, at a positive index $i$ take
\[
 0\le n_i\le\min\{\lfloor H'/2^i\rfloor,\lfloor 2^iU'/M\rfloor,
                         39-\textstyle\sum_{l>i}n_l\}
\]
and subtract $(2^i,2^{m-i})n_i$ from $(H',U')$. At $i=0$ we must have $n_0=H'=U'/M$. This gives the following subtotals before choosing $w$.
\[
\begin{array}{c|rrrrrrrrr}
 m&0&1&2&3&4&5&6&7&8\\\hline
 \text{rows}&12&110&685&1708&1715&498&7&0&0\\
 N_D&5&53&332&1230&1084&263&7&0&0\\
 N_A&5&40&314&1230&1084&263&7&0&0
\end{array}
\]

In applying Proposition~\ref{per:formula} to a chosen $\xi\in-x+J$, take $p\in L$ projecting to $x+\xi$ and change the differentiable marking by that period. This replaces $x$ by $-\xi$ and leaves $h$ unchanged. Thus the term $h-\|\xi\|^2$ in the square formula uses the chosen representative, even if $L$ does not split.

For the fixed lattice put $e=-v_2(\det H)$. In the cases below the positive Smith exponents at two are all one. Write $p$ for their number, given by Corollary~\ref{per:glue}. At odd primes $H$ is unimodular by Proposition~\ref{per:saturation} and the determinants of the signed lattices. By Lemma~\ref{gn:Jordan},
\begin{equation}\label{num:jordan}
 0\le e+p\le B_2\min\{4,r-2-p\},\qquad
 e+p\in\{0,2\}\ \text{if } B_2=1 .
\end{equation}
If $p=0$ and $B_2=0$, the even unimodular lattice has signature $(2,r-4)$, so $8\mid6-r$. If $p=0$, $B_2=1$ and $e=2$, the unimodular part is even at two and $r$ is even. If $W_0=J$, $e=p=0$ and $L$ is even, then $T=H$ is even unimodular, giving the same signature test.

For an orbit of size $O$, let $C_1=O\|v\|^2/w$ and $L_2=OF_2(v)$ as in Proposition~\ref{jac:moments}. On an integral target for degree-one pullbacks, write $D'$ for the Pfaffian of the rational alternating form. At rank two,
\begin{equation}\label{num:kt}
 0<L_2\le\frac{3C_1^2}{2O},\qquad L_2^3(D')^2\ge1.
\end{equation}
Indeed if $\epsilon_i$ are the three alternating divisors then $L_2\epsilon_1\epsilon_2$ is a positive integer and $(\epsilon_1\epsilon_2)^3\le(D')^2$.
When the pullbacks are integral on both $D_o$ and $\Lambda/y$, take the sum of these lattices. Its Pfaffian is at most $k/(dy^2)$, since $D_o\subset\Lambda^\#$ and the first polarization plane is unimodular. This applies also with any positive integral divisor of $y$ in place of $y$.

\subsection{A single factor of type \texorpdfstring{$D$}{D}}

\begin{proposition}\leavevmode\label{num:D}%
\statementmark{3}{Proposition}{A single factor of type D}
In case \textup{(a)} of Proposition~\ref{gn:binary}, some signed coordinate frame stable under $\Gamma$ has rank-one evaluations, or $w=3$ and the four ordinary weights of $A_3$ have rank-one evaluations.
\end{proposition}
\begin{proof}
Use the positive form divided by $y$, so $R$ is the even-sum lattice on orthonormal vectors $e_i$. In type $D_4$ choose an invariant frame as follows. For $J=R$ take the eight shortest vectors of $x+J$. Otherwise use the eight shortest vectors of the unique nonzero class in $J/R$. In other ranks take the usual signed frame. Suppose there is no invariant frame of rank one. The axes are transitive by irreducibility. The signed orbit has $2w$ labels, since an orbit selecting one sign at each position would give a nonzero invariant sum. Proposition~\ref{geo:sign} excludes nonlinear additive primes. The root system generated by the nodal orbit has lattice $R$. Since every norm-two vector of a simply laced root lattice is a root, this system contains all roots of $R$. The reflections in the orbit therefore generate the Weyl group. In particular we have all even sign changes and all permutations.

The possibilities for $J$ and a shortest representative of $-x+J$, denoted by $\xi$, are as follows. A spin weight is a vector with every coordinate $\pm1/2$.
\begin{enumerate}
\item For $J=R$ use a coordinate vector or a spin weight, the former in rank four.
\item For $J=\ZZ^w$ use a spin weight.
\item For $J$ obtained by adjoining a spin weight to $R$, use a coordinate vector. Here $w$ is even, and in rank four this case has already been written in the preceding frame.
\end{enumerate}
These follow from the discriminant group of $D_w$. If a disconnected linear prime occurs, Proposition~\ref{ang:linear} and Lemma~\ref{ang:weights} give the signed coordinate $e_i/y\in J^\vee$ with nonzero character, in its corresponding frame. Thus outside rank four only the spin representative is possible. The count of entries $y$ is at least three in this case and $2y\mid c$.

We have integral pullbacks on $\Lambda$ for the labels $e_i/y$. This follows from $e_i/y\in J^\vee$ except for the spin extension. There apply the lifting argument of Section~\ref{sec:all-lift} as in Section~\ref{ch:sections}. The quotient obtained by adjoining these labels has order two, all nonlinear inertia operators are signed reflections and each fixes a coordinate vector. All moving images are saturated in this case. Thus $2/y$ is integral by the first moment, so $y=1,2$. For $L_{\rm ax}=2wF_2(e_i)$,
\begin{equation}\label{num:ax}
 0<L_{\rm ax}\le 3y^2/w,\qquad a L_{\rm ax}/y^4\in\ZZ.
\end{equation}
In particular $wy^2\le3a$. If $e_i\in \ZZ x+J$, use also the Pfaffian bound in \eqref{num:kt} with $D'\le k/(dy^2)$. This includes the spin representative for odd $w$, since twice that weight has odd coordinate sum.

If a spin orbit has rank one in rank three, apply Lemma~\ref{ang:signedA} to its four positions. In rank four an orbit of eight such vectors is itself a stable signed frame. In all remaining cases the spin orbit has rank two. Indeed for the line $\PP(L')\subset\PP(V')$ each evaluation differential is represented by a symmetric $2\times2$ matrix, by the \hyperref[par:grassmannian-form]{two-form calculation} in Section~\ref{ch:angular}. If the spin determinants vanish, expand the determinants on all the sign choices of the orbit. On the subgroup of even sign changes two monomials in the signs give the same character precisely when their index sets coincide or are complementary. Thus $\varepsilon_i\varepsilon_j$, $i<j$, are distinct nonconstant characters for $w\ge5$, and this also holds on the full sign group in rank four. Multiplying by each pair character and averaging isolates the corresponding polar pairing, so the matrices are pairwise orthogonal for the determinant. They are nonisotropic and there are more than three of them, a contradiction.

Write $O=2w$ for a coordinate orbit and $O=2^{w-1}$ or $2^w$ for a spin orbit. For $J=R$ a spin orbit has fixed parity. Put $h_0=h-\|\xi\|^2$. We use the following tests.
\begin{enumerate}
\item Put $b_0=\log_2[W_0:R]\in\{0,1\}$. Then
$e=E-wv_2(y)-2+2b_0$.
One has $p=0$, except that $p=1$ for a spin extension with $4\nmid wy$, by the pairing of the added vector with itself. Apply \eqref{num:jordan} and integrality, or evenness when available, on $W_0$.
\item In each case $2\xi$ pairs integrally with $J$. Indeed $2\xi\in R^*$ if $J=R$, $2\xi\in\ZZ^w$ if $J=\ZZ^w$, and $2\xi\in R$ for a spin extension. Thus $(b,z)=(2,2h_0)$ passes the index test by Proposition~\ref{per:formula}. If $e=p=0$, then $H$ is unimodular. If $\langle\xi,v\rangle-\|v\|^2/2$ is integral for all $v\in J$, we can use a characteristic vector of $H$ divided by two as the fixed coordinate. The characteristic vector has square $6-r\bmod8$ by van der Blij's formula. Indeed $H=(\pr_T L)^\vee$ and $H$ unimodular imply $\pr_T L=H$. For $p'\in L$ the congruence of Proposition~\ref{per:formula} therefore splits into the stated congruence on $J$ and the characteristic congruence on $H$, even if $p'$ itself is not the sum of two integral periods. Thus $(1,h_0/2+(6-r)/8)$ passes the test. On $R$ the integrality condition is automatic. On the integer extension it holds since $\xi$ is a spin weight. On a spin extension it is $8\mid wy-4y$.
\item Apply Corollary~\ref{jac:quotient} to $C_1$. For the spin case set $j_0=2$ if $J=\ZZ^w$, and set $j_0=1$ otherwise, including coordinate cases. Then $j_0\xi/y$ has integral pullbacks on $\Lambda$ by the dual lattice or the lift above. For $L_2=L_2(\xi)$ and $c_Z=kL_2/d$, use
\[
 aL_2(j_0/y)^4\in\ZZ,\qquad
 1\le c_Z\le\frac{3kC_1^2}{2dO},\qquad
 c_Z h_0\in\ZZ_{\le2},\qquad c_Z^3 d/k\in\ZZ
\]
with $c_Z$ integral, by Propositions~\ref{jac:moments} and~\ref{jac:divisor}. Thus $c_Z$ is a multiple of the least common multiple of the reduced denominators of $h_0$ and $(ad/k)(j_0/y)^4$.
\item For spin orbits, except $w=4,O=8$, use the additional identity
\begin{equation}\label{num:quartic}
 L_{\rm ax}=y^2-16L_2/O.
\end{equation}
Indeed, with coordinates $t_i$ in the basis $e_i$, the invariant quartic $F_2$ has the form $A'\sum t_i^4+B'\sum_{i<j}t_i^2t_j^2$. In rank four with both parities the group contains every sign change. For the other ranks the even sign characters suffice in degree four. The Laplacian formula gives $3wA'+\binom w2 B'=y^2$. At a spin weight the quartic equals $(wA'+\binom w2 B')/16$, whereas $L_{\rm ax}=2wA'$. Subtracting gives \eqref{num:quartic}.
\end{enumerate}
For a coordinate representative use $L_{\rm ax}=c_Zd/k$. For a spin representative with $(O,w)\ne(8,4)$ use \eqref{num:quartic}. For a spin representative with $(O,w)=(8,4)$ use only the upper bound of \eqref{num:ax} in the Pfaffian test. We give intermediate counts to specify the choices of the lattices. For each of the $N_D$ rows take $3\le w\le N-15$, $r=N-w-10$ and impose the sharper bound with this $r$. Count the two cases of all $m_i=1$ and some $m_i>1$ separately. Choose $y$ as above with at least two occurrences and $wy^2\le3a$, then $J,\xi,b_0$ as in the list, counting the type of $\xi$ only. If $J=R$ take $b_0=0$, otherwise take $b_0=0,1$. For $b_0=1$ the additional generator of $W_0$ has square $y$ or $wy/4$, respectively, in the integer or spin extension. Require its integrality and its evenness when $L$ is even.

The first column counts the choices through \textup{(a)} and \textup{(b)}, including $h_0\le2$. For this count the index at multiplicity one is used for $e=p=0$ in the cases $J=R$, $J=\ZZ^w$, or $J=W_0$ a spin extension with $8\mid wy-4y$. For the second column choose also $O$ as above and impose $c\mid kC_1$ and $d\mid kC_1^2$. For the last column require some $c_Z$ satisfying \textup{(c)}, \textup{(d)} and \eqref{num:ax}. Whenever $e_i\in\ZZ x+J$, impose $L_{\rm ax}^3 k^2\ge d^2y^4$ by \eqref{num:kt}.
\[
\begin{array}{c|rrr}
 w&\text{lattices and representatives}&O&\text{admissible choices}\\\hline
 3&47&72&0\\
 4&23&38&2\\
 5&21&35&0\\
 6&38&55&4\\
 7\le w\le24&0&0&0
\end{array}
\]
The remaining choices are given below. Rank four occurs only when some $m_i>1$. Both rank-six possibilities occur in each case. Both rows have $r=6$, $y=1$, $(a,c)=(2,4)$, $t=3/2$ and $h_0=1$.
\begin{center}
\begin{tabular}{ccccccc}
\toprule
$w$&$W_0=J$&$(n_0,n_1)$&$O$&$k$&$e$&first $c_Z$\\
\midrule
4&$\ZZ^4$&$(16,4)$&8 or 16&32&2&2\\
6&$D_6$&$(14,8)$&32&8 or 16&0 or 2&1 or 2\\
\bottomrule
\end{tabular}
\end{center}
In the second row $(k,e)=(8,0),(16,2)$, respectively.

When $e=2$, $B_2=1$ and $T=H^\vee$ is even by Lemma~\ref{gn:Jordan}. The congruence for $\xi$ on $J$ holds, so the fixed coordinate zero gives an integral class of multiplicity one and square one. Adding $\ell$ gives $P_X(3/2)=35$, impossible by Lemma~\ref{jac:theta} since $k>d=8$.

For $k=8$, \eqref{num:quartic} and $L_{\rm ax}>0$ force $c_Z<2$. Thus $b_\xi=1$ by Proposition~\ref{jac:divisor}. This implies that $T=H$ is even, by the defining congruence for $b_\xi$ on the orthogonal summand $T$. The integral class $E_0$ of multiplicity one, fixed coordinate zero and section degree zero has square one. The lattice for $q$ is the orthogonal sum of $H$ and the unimodular plane on $\ell,E_0$ with Gram matrix $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$, directly by Proposition~\ref{per:formula}. Hence $Q=q$ and $\ell$ is characteristic. This contradicts Lemma~\ref{st:choice}\textup{(a)}.
\end{proof}

\subsection{Orthogonal tangent roots}

\begin{proposition}\leavevmode\label{num:short}%
\statementmark{3}{Proposition}{Orthogonal tangent roots}
Suppose $R=A_1^w$, $w\ge3$, $\delta\ne0$ and all $m_i=1$. Then the evaluations of the root axes have rank one.
\end{proposition}
\begin{proof}
Suppose the rank is two. Use Proposition~\ref{gn:binary}\textup{(b)}. Write $a_i$ for the roots with $\|a_i\|^2=2y$, one for each of the $w$ axes. By Propositions~\ref{geo:sign} and~\ref{jac:pairs}, the tangencies of a smooth quadric give the individual sign changes and the permutation group is transitive on unordered pairs. Let
\[
 B_0=W_0/R\subset C_0=J/R\subset\FF_2^w ,
 \qquad b_0=\dim B_0,\quad u_0=\dim C_0 ,
\]
using the classes of $a_i/2$. We have $0<u_0<w$ by Lemma~\ref{two:binary} below, whose proof uses only the tangent cover and moving generation. Choose a shortest representative $\xi=\sum_{i\in I}a_i/2$ of $-x+J$, and put $j=|I|$, $z=|\Gamma I|$. Then $O=2^j z$ and $\|\xi\|^2=jy/2$.

If $j=1$, all differences of unit words lie in $B_0$ by \eqref{jac:diff}, so $b_0=u_0=w-1$, $z=w$. Otherwise $C_0$ has no word of weight one or two by transitivity and minimality. Also $j\ne2$, since the differences within the set of all pairs include every pair. Hence $j\ge3$. The following bounds give the possible pairs $(j,z)$.
\begin{enumerate}
\item The columns of a generator matrix of $C_0$ are nonzero by transitivity. If two coincide, then all columns coincide by transitivity on pairs, so $C_0$ consists of the two constant words. Then $\Gamma$ preserves the partition $\{I,I^c\}$, impossible by transitivity on pairs since both parts have at least two elements. The columns are therefore distinct, and $w<2^{u_0}$, and the weights on every coset have mean $w/2$ and positive variance by pairwise independence. In particular $2j<w$. By reducing on pivot columns, $j\le w-u_0$. The zero word and the $w$ unit words occupy distinct cosets, none equal to the chosen coset, whence $w+1<2^{w-u_0}$.
\item The incidence counts
$r_0=zj/w$ and $\lambda_0=zj(j-1)/(w(w-1))$ are integers. As all the supports are congruent modulo $C_0$, sum the words through one position and subtract the analogous sum for a second position. This gives $(r_0-\lambda_0)$ times their difference in $C_0$, so $r_0-\lambda_0$ is even. Distinct supports have distance at least four, hence $zj\le\binom{w}{j-1}$.
\item The affine span of the supports has dimension $i\le b_0$ by \eqref{jac:diff}, so $z\le2^i$. No coordinate is constant on that span. All words have the parity of $j$.
Let $z'$ count \emph{all} words of weight $j$ in this affine span. They form a $\Gamma$-stable set, so the preceding incidence and distance tests hold also for $z'$. The remaining words have weight between $j+2$ and $w$. Consequently $z\le z'\le2^i$ and
$z'j+(2^i-z')(j+2)\le w2^{i-1}\le z'j+(2^i-z')w$.
\end{enumerate}

For the axes use Proposition~\ref{jac:moments} with integral target $D_o+\Lambda/y$, and Corollary~\ref{jac:quotient} with $C_1=4y$. The first inequality in \eqref{num:kt} is strict on the upper side. Indeed the signed label and its opposite coincide over the ordinary ramification divisor of the quadric. The dual evaluation maps it into the two-torsion by additivity, whereas the hyperplane class has positive degree there. The two classes on a resolution are therefore not proportional, so strict Hodge index applies. Hence
\[
 wy^2<12a,\qquad (12y^2/w)^3\bigl(k/(dy^2)\bigr)^2>1 .
\]
If $j=1$ apply this also to $\xi=a_i/2$, with integral target $D_o+2\Lambda/y$. This gives
\[ \bigl(3y^2/(4w)\bigr)^3\bigl(k/(d\max(1,y/2)^2)\bigr)^2>1 . \]

For $j>1$ the rank of $\xi$ is two as well. Otherwise expansion of the determinant on the independent signs on $I$ shows that the coordinate matrices on $I$ are pairwise orthogonal. Transitivity on unordered pairs gives the same for all coordinates. This contradicts $w>2j\ge6$, by the determinant argument in Proposition~\ref{num:D}.

We now determine the remaining possibilities.
\begin{enumerate}
\item Take each $y$ occurring at least twice, $1\le u_0<w$ and $\max(0,u_0-r+2)\le b_0\le u_0$. The lower bound follows by projection to the fixed lattice. Use $e=E-w(v_2(y)+1)+2b_0$. For even $y$ we have $p=0$. For $y=1$ the pairing modulo integers on $J$ is half the binary dot product on $C_0$. Its radical contains $B_0$, so $b_0+u_0\le w$ and
$\max(0,2u_0-w)\le p\le\min(u_0-b_0,r-2)$.
Apply \eqref{num:jordan} and the signature tests.
\item For each $N_A$ row take $3\le w\le N-15$, $r=N-w-10$, the sharper bound with this $r$, and the two strict inequalities for the axes. Use $c\mid4ky$ and $d\mid16ky^2$. Count a choice through \textup{(a)} only if it admits some $(j,z)$ satisfying the incidence and distance bounds. For $j>1$ use
\[
 3\le j\le\min\{\lfloor(w-1)/2\rfloor,w-u_0\},\qquad
 1\le z\le\min\{2^{b_0},\tbinom{w}{j-1}/j\}.
\]
For each such pair, $i$ runs from $\lceil\log_2 z\rceil$ to $b_0$, and $z'$ from $z$ to $2^i$, subject to the displayed incidence, distance and mean bounds. When $j=1$ impose also the strict inequality for $a_i/2$. The two counts before and after this last inequality are
\[
\begin{array}{c|rrrrrr}
 w&3&4&5&6&7&8\le w\le24\\\hline
 \text{before}&122&53&11&0&3&0\\
 \text{after}&0&2&0&0&3&0
\end{array}
\]
\item Put $h_0=h-jy/2$. All five choices have $u_0=b_0=3$, $p=0$, $d=8$, $t=3/2$, and $z=w$. They are
\[
 \begin{array}{c|rrrrrrrr}
 w&r&y&a&c&k&j&h&h_0\\\hline
 4&6&2&2&4&32&1&2&1\\
 4&8&2&2&4&16&1&5/2&3/2\\
 7&6&1&2&4&4&3&3&3/2\\
 7&5&1&1&8&4&3&11/4&5/4\\
 7&6&1&1&8&4&3&3&3/2
 \end{array}
\]
In the first row $a,y$ are both even, so $L$ is even and $\xi\in J^\vee$. Thus $b_\xi=1$. In all other rows $h_0>1$ implies $b_\xi=1$ by Proposition~\ref{jac:divisor}. Hence $(1,h_0/2)$ must pass the index test. But
\[
 P_X(1/2)=10,\qquad P_X(3/4)=231/16,\qquad P_X(5/8)=1547/128 .
\]
The first value must be divisible by $k/d=4$ in the first row. The other two values are nonintegral.
\end{enumerate}
This proves the proposition.
\end{proof}

\section{The signed axes in ranks two and four}\label{ch:two}
The goal of this section is to exclude an orbit of orthogonal tangent roots with rank-two evaluations when $w=2$ or a discriminant prime has reducible geometric general fibre.

Let $n=3$, and let $Q_0$ be a nonlinear prime whose short tangent vectors are the signed axes $\{\pm a_i:1\le i\le w\}$, with $\|a_i\|^2=2y$. We assume the evaluations of these vectors have rank two. By Proposition~\ref{geo:sign} nonlinear additive primes are absent and $Q_0$ is a smooth quadric. The tangencies give all independent sign changes, and the group on the positions is transitive on unordered pairs by Proposition~\ref{jac:pairs}.

\begin{proposition}\leavevmode\label{two:result}%
\statementmark{2}{Proposition}{The number of axes and the component groups}
Suppose $n=3$ and $\delta\ne0$. If the short tangent vectors at a nonlinear prime form $w$ mutually orthogonal pairs $\{\pm a_i\}$ of evaluation rank two, then $w\ge3$ and $m_i=1$ at every puncture.
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:two:result}.}}\par

\subsection{The two binary subspaces}
Put $R=\bigoplus_i\ZZ a_i$. By Proposition~\ref{per:character} we have
$B_0=W_0/R\subset C_0=J/R\subset\tfrac12R/R=\FF_2^w$.
The lattice $J^\vee$ consists of $\sum_i b_i a_i/(2y)$ with $b_i\in\ZZ$ and $\bar b\in C_0^\perp$, for the usual dot product over $\FF_2$. Write $x=\sum_i x_i a_i/2$ modulo $J$, where $x_i\in\{0,1\}$. Thus
\[
 \delta\bigg(\sum_i b_i a_i/(2y)\bigg)=\tfrac12\sum_i b_i x_i\bmod\ZZ,
 \qquad \gamma x-x\in W_0\quad\text{for every }\gamma\in\Gamma .
\]
We assume $\delta\ne0$ throughout. In particular $C_0\ne\FF_2^w$. If one vector $(a_i-a_j)/(2y)$ belongs to $J^\vee$, then all such vectors do and all have the same character. For $w\ge3$ this value is zero by summing around a triangle.

\begin{lemma}\leavevmode\label{two:binary}%
\statementmark{3}{Lemma}{The binary quotient of the lattice}
One has $C_0\ne0$. If $m_{Q_0}>1$ then $w=2$.
\end{lemma}
\begin{proof}
When $m_{Q_0}>1$, Lemma~\ref{ang:quad} and the triangle calculation give $w=2$ and $x_1\ne x_2$. Applying the transposition shows $(1,1)\in B_0$.

Now let $m_{Q_0}=1$. Suppose $C_0=0$. Then the ordinary dual arc $a_i/y$ is divisible by two in $P$. Take a general line tangent to $Q_0$ with a smooth mark $b$ outside the contact disc. Separate the two punctures by a small perturbation through $b$. On the perturbed line $C$ let $\widehat P$ be the inverse image of $P$ in $H^1(C^\circ,\{b\},\Lambda^\vee)$. There is an exact sequence
\[
 0\longrightarrow\Lambda_b^\vee\longrightarrow\widehat P
     \longrightarrow P\longrightarrow0
\]
since there are no invariants on $C^\circ$. It remains exact modulo two by Lemma~\ref{per:disc}. The dual arc with its two local caps, of coefficient $\lambda(e,-)/y$ up to sign for the primitive vanishing period $e$, gives a relative class by extension by zero out of the contact disc. Thus its reduction is the image of a unique $\alpha\in\Lambda_b^\vee/2\Lambda_b^\vee$. If $z_j$ are the values of the based cocycle on meridians, this says
$z_j\equiv(T_j-1)\alpha\bmod 2(T_j-1)\Lambda^\vee$.
Indeed relative cohomology uses based cocycles before dividing by coboundaries, with the usual local image conditions in $\widehat P$. At either end $z_j=\pm\lambda(e,-)/y$ for the corresponding access path to the short arc, so $\alpha(e)=1$.

The class $\alpha$ continues flatly on the incidence of marked simple tangencies. Transport the contact disc and the relative class supported inside it, keeping the mark outside. Changing the small perturbation acts by a power of the half twist on the local two-end class, preserving it up to sign. The primitive period on the contact disc is itself unique up to sign. There is no additional ambiguity from the support condition. Indeed for the contact disc $D$ and the complement of the two punctures in it $D^\circ$, the map $H^0(D^\circ,\Lambda^\vee)\to H^0(\partial D,\Lambda^\vee)$ is an isomorphism since $\ker(T-1)=\ker(T^2-1)$ for the common unipotent meridian $T$. Thus $H^1(D^\circ,\partial D;\Lambda^\vee)\to H^1(D^\circ,\Lambda^\vee)$ is injective. Consequently the relative class modulo two and its unique inverse image continue without ambiguity.

The tangencies through a general $b$ form a dense open of the smooth contact conic of $Q_0$. Thus the incidence has connected general fibre over $U$, and its fundamental group surjects onto $\pi_1(U)$, by shrinking to a locally trivial family and then restoring the deleted subset. We obtain an invariant $\alpha$. Invariance of $\alpha$ means $\alpha((T_j-1)v)=0\bmod2$ for every $v\in\Lambda_b$. At either puncture in the contact disc the image of the meridian difference is $\ZZ e$ because $m_{Q_0}=1$. This contradicts $\alpha(e)=1$.
\end{proof}

\subsection{Other tangent vectors and linear primes}
Every nonlinear nodal tangency acts by a reflection in the signed permutation group. A reflection changes one sign or interchanges two positions up to equal signs. In the former case its short arc is $\pm a_i$. Indeed a multiple $\beta a_i$ belongs to $W_0$, and $\beta$ cannot be strictly half-integral since $C_0$ would then contain every singleton. Its normalized dual $a_i/(\beta y)$ belongs to $J^\vee$. Thus $|\beta|=1,2$, and the second possibility forces $C_0=0$.

For a signed transposition the arc is $\beta(a_i\pm a_j)$. Its normalized dual is $(a_i\pm a_j)/(2\beta y)$, so $|\beta|=1/2,1$. If $|\beta|=1$, all half-differences divided by $y$ are in $J^\vee$ with character zero. Hence $C_0\subset\langle\mathbf1\rangle$ and the $x_i$ are constant. Lemma~\ref{two:binary} gives $x\in J$, a contradiction. Thus all such arcs are $\tfrac12(\pm a_i\pm a_j)$, $u'=y/2$.
Here $u'$ denotes their weight. Pair an arc with $a_i$. The pairing has absolute value $y$. The disjoint-end calculation in the proof of Lemma~\ref{ang:cross} applies also when a nodal component group is trivial. At either end of the first arc the entry of the second belongs to $(T-1)\Lambda$, so the cap pairing is a multiple of the first period divisibility. Interchanging the arcs gives divisibility by the second. Thus both $m_{Q_0}y$ and $m_i y/2$ divide $y$, giving $m_{Q_0}=1$ and $m_i\mid2$.

\begin{lemma}\leavevmode\label{two:swap}%
\statementmark{3}{Lemma}{A transposition at a disconnected fibre}
If some nonlinear prime acting by a signed transposition has $m_i>1$, then $w=2$ or $4$. For $w=2$ every such prime has degree two.
\end{lemma}
\begin{proof}
By sign changes and transitivity on unordered pairs its roots generate $D_w$ in the coordinates $a_i/2$, with $D_2=A_1^2$. For $w=2$ use Proposition~\ref{ang:end}. For degree at least five Corollary~\ref{ang:large} gives rank-one coordinate evaluations, impossible. The frame is unique in $D_w$ for $w\ge5$, since its positions are the pairs of shortest nonzero weights. It remains to exclude $w=3$ in degree three or four.

In degree three, two roots $ (a_i\pm a_j)/2$ have even normalized pairing precisely when their coordinate supports coincide. By Lemma~\ref{ang:gram} this is equivalent to coincidence of their endpoint pairs. Taking complementary letters gives an equivariant identification of the three positions with the three endpoints, contrary to Lemma~\ref{ang:positions}. In degree four Lemma~\ref{geo:scalar} makes the tangent inertia of $Q_0$ scalar, which it is not.
\end{proof}

\begin{lemma}\leavevmode\label{two:linear}%
\statementmark{3}{Lemma}{The remaining linear components}
If a linear prime has $m_i>1$, it is nodal or of type $\mathrm{III}$, and $m_i=2$. In the notation of Proposition~\ref{ang:linear} one has either $w=2,\ g=2y$ or $w=4,\ g=y$.
\end{lemma}
\begin{proof}
By Proposition~\ref{ang:linear} and Lemma~\ref{ang:weights}, $m_i=2$, and for $A=g/y\in\{1,2,4\}$ the lasso satisfies
\[
 v=\tfrac A2\sum_{i\in I}\pm a_i,\qquad |I|=4/A,\qquad
 v/g\in J^\vee,\qquad \delta(v/g)=1/2 .
\]
The singleton would force $C_0=0$, and for a pair the triangle calculation gives $w=2$.

Suppose $|I|=4$. The incidence vector belongs to $B_0\cap C_0^\perp$. If there are $z_0$ distinct translates, their intersections have size zero or two. The numbers containing a fixed letter and a fixed pair are $r_1=4z_0/w$, $r_2=12z_0/(w(w-1))$. Count translates other than $I$ meeting $I$, first by letters and then by pairs. This gives $2r_1-2=6r_2-6$, $z_0=w(w-1)/(2(10-w))$.
Thus $4\le w\le9$. At $w=5$ one obtains $r_1=8/5$, and at $w=6$ one obtains $z_0=15/4$, both impossible. The span of the incidence vectors is self-orthogonal, so its dimension is at most $\lfloor w/2\rfloor$. The functional defined by $x$ takes value one on each vector, and its fibre over one has half the cardinality of the span. Hence $z_0\le 2^{\lfloor w/2\rfloor-1}$, excluding $w=7,8,9$, where $z_0=7,14,36$, respectively.
\end{proof}

\subsection{The lattice and the evaluation coefficients}
For the proof of Proposition~\ref{two:result}, suppose $w=2$ or some $m_i>1$. By Lemmas~\ref{two:binary}, \ref{two:swap} and~\ref{two:linear} only $w=2,4$ remain. We claim
\begin{equation}\label{two:lattice}
 B_0=C_0=\mathbf1^\perp,\qquad
 W_0=J,\qquad x=a_1/2\bmod J,\qquad L=T\perp W_0 .
\end{equation}
For $w=2$ this follows from the nonzero proper invariant $C_0$ and from applying the transposition to $x$. In rank four either a signed transposition gives all the pair words in $B_0$, or a linear prime gives $\mathbf1\in B_0\cap C_0^\perp$ with $x$ of odd weight. In the latter case choose a representative of weight one by adding $\mathbf1$. The differences $\gamma x-x$ then give all the pair words in $B_0$. In either case properness gives $C_0=\mathbf1^\perp$. The two projections of $L$ give the asserted splitting. In the positive convention $W_0$ is $D_w$ with form multiplied by $y/2$. In particular
\[
 |\det W_0|=4(y/2)^w,\qquad H=T^\vee .
\]

Put $l_2=L_2(a_1/2)$, $z=h-y/2$, and denote the coefficient of the swept divisor of this orbit by $c_D$. By Propositions~\ref{jac:moments} and~\ref{jac:divisor} we have
\begin{equation}\label{two:orbit}
 0<l_2\le\frac{3y^2}{4w},\quad a l_2(2/y)^4\in\ZZ,\quad
 c_D=k l_2/d\in M_{\mathrm{pol}}\ZZ_{>0},\quad
 c_D z\in\ZZ_{\le2},\quad c_D^2 l_2\in\ZZ .
\end{equation}
Indeed the orbit has size $2w$, with first average $y/(2w)$, and $a_i/y$ is a dual label. Its integral first coefficient is $4/y$.
For $w=2$ put $f_1=(a_1+a_2)/2,\ f_2=(a_1-a_2)/2$. Then $W_0=\ZZ f_1\perp\ZZ f_2$ and $f_i/y\in J^\vee$, giving $2/y\in\ZZ$.

\begin{lemma}\leavevmode\label{two:moment}%
\statementmark{3}{Lemma}{The second moment in rank two}
In rank two, $L_2(f_1)=y^2-4l_2\ge0$ and $a L_2(f_1)/y^4\in\ZZ$.
\end{lemma}
\begin{proof}
Write $v=z_1a_1+z_2a_2$. By the independent signs and the transposition,
$F_2(v)=A(z_1^4+z_2^4)+B'z_1^2 z_2^2$.
Applying $(\partial_1^2+\partial_2^2)/(2y)$ gives $4F_1(v)=4y(z_1^2+z_2^2)$ by Proposition~\ref{jac:moments}. Hence $12A+2B'=8y^2$. Both orbits in question have size four, giving $l_2=A/4$ and $L_2(f_1)=(2A+B')/4$. Use the dual label $f_1/y$ for integrality.
\end{proof}

\subsection{The nonintegral possibilities for \texorpdfstring{$y$}{y}}

\begin{lemma}\leavevmode\label{two:theta}%
\statementmark{3}{Lemma}{The index with full two-torsion}
In dimension six the data $d=1,\ t=3,\ G_o=A_b[2],\ \mu=2$ are impossible.
\end{lemma}
\begin{proof}
Take an integral class of fibre coefficient two. Write $Z$ for half its normalized square. Its twists by $i\ell$ have indices $\binom{Z+2i+4}{3}$ by Lemma~\ref{gn:RR}. Integrality implies $Z\in\ZZ$, since at any prime with $v_p(Z)<0$ the three numerator factors all have this negative valuation. Taking $Z+2i=0$ or $1$ gives index four or ten. Both contradict divisibility by eight in Lemma~\ref{jac:theta}, since the theta pairing for twice the principal polarization is perfect on $A_b[2]$.
\end{proof}

\begin{lemma}\leavevmode\label{two:half}%
\statementmark{3}{Lemma}{Integrality of the weight}
The weight $y$ is integral.
\end{lemma}
\begin{proof}
Otherwise $m_{Q_0}>1$, so $w=2$, $m_{Q_0}=2$ or $4$, and $y=1/4,1/2$ by $2/y\in\ZZ$. Let $\epsilon_1\mid\epsilon_2\mid\epsilon_3$ denote the elementary divisors of $\lambda$ on $D_o$. Lemma~\ref{per:disc} and Proposition~\ref{jac:moments} give
\[
 k/d=\epsilon_1\epsilon_2\epsilon_3,\qquad
 l_2\epsilon_1\epsilon_2\in\ZZ_{>0},\qquad
 k/d\ge l_2^{-3/2}\ge8/y^3 .
\]
The last inequality uses Lemma~\ref{two:moment}. For $y=1/4$ this contradicts $k\le1296(12/17)^6$ from Lemma~\ref{gn:RR}.

Let $y=1/2$. Then $k/d\ge64$ and $kh^3/d\le36$, so $12h<10$. Every effective weight is a positive multiple of $1/2$. Indeed no transposition prime occurs when $m_{Q_0}>1$, and a disconnected linear prime has $g=2y$. At least fifteen of the $N\ge17$ entries equal $1/2$. If exactly fifteen do, the remaining two equal one. Thus $12t\ge32$ and $dt^3\le36$ gives $d=1$. It follows that $m_{Q_0}=2$ since $g_{Q_0}\mid c$. All integral weights equal one, by Lemma~\ref{per:disc}, since at a node the numerator divides $c$ and at an additive point $s_i\mid c$. Also $G_o\subset A_b[2]$, hence $G_o=A_b[2]$.

Integrality of $120t^3$ gives $2t\in\ZZ$. Since $N\le19$, we have $32\le12t\le38$, so $t=3$. If $j$ entries equal $1/2$ then $N+j=36$ and $N-j/2<10$. Thus $j=N=18$, $r=6$. In the orthogonal basis $f_1,f_2$ we have $2(x,f_i)=(f_i,f_i)=-1/2$ for $x=a_1/2$. As $M_{\mathrm{pol}}=2$, the character of Corollary~\ref{per:glue} vanishes on both generators of $W_0$, giving $\mu=2$. This contradicts Lemma~\ref{two:theta}.
\end{proof}

\subsection{The finite calculation}
Write $m=M_{\mathrm{pol}}$. We record the remaining restrictions and the enumeration, using no restriction to powers of two on the integral weights.

\begin{lemma}\leavevmode\label{two:weights}%
\statementmark{3}{Lemma}{The weight and determinant restrictions}
The following conditions hold.
\begin{enumerate}
\item Either $m=1$ and $y=1,2$ for $w=2$ or $y=2,4$ for $w=4$, or $m=2,\ y=1$ and the only nonintegral weight is $1/2$. There are at least two entries $y$, and for $w=4$ at least one $y/2$.
\item If $m=1$, at least four weights are odd.
\item For $w=2$ the lattice $T$ is integral even when $m=2$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{two:half} and the first moments, $y\in\ZZ_{>0}$ with $y\mid2$ for $w=2$ and $y\mid4$ for $w=4$. By Lemmas~\ref{two:swap} and~\ref{two:linear}, a disconnected transposition prime has weight $y/2$ and a disconnected linear prime contributes $g/2$ and possibly $g$, with $g=2y$ in rank two and $g=y$ in rank four. The remaining entries are integral by Lemma~\ref{per:models} and the single-sign comparison. In rank four at least one prime of the indicated disconnected types occurs.

For (b) take the nondegenerate quotient of $\Lambda/2\Lambda$ under $\lambda$. Disconnected primes have zero projected $E_i$ since their moving divisibilities are even. At the others the projected $E_i$ are the meridian images and have dimensions bounded by the numbers of odd entries. At a node the projection of $e_i$ is nonzero precisely when $g_i$ is odd, since $\lambda(e_i,\Lambda)=g_i\ZZ$. In the additive case use the projection of $\Lambda$ to the moving plane of index $j_i$ over $E_i$. The pairing with $E_i$ has Smith factors $s_i/j_i,s_i$. The images generate the quotient and their common annihilator is zero, by Corollary~\ref{per:generation}. The sum of their dimensions is at least twice the dimension of the quotient, by the parabolic complex of Lemma~\ref{per:disc} over $\FF_2$. Indeed the sum map is onto and its kernel contains the coboundaries of the whole quotient, with zero kernel for the coboundary map. Primitivity gives dimension at least two.

For (c) only $m=2$ needs proof. Here $y=1$ and all nonintegral terms come from signed transposition primes with $m_i=2$, each of degree two by Lemma~\ref{two:swap}. At the two points of such a prime take a short arc $b'$. For every saturated period $p$ its pairing with $b'$ is integral by \eqref{two:lattice}, since the $f_i$ are orthonormal. Modulo one this pairing is half the sum of the two component residues of $p$, by the two local caps as in Lemma~\ref{ang:gram}. Thus the residues are equal at the two points. In the triangular formula for any two saturated periods the two half-integral terms at this prime consequently sum to an integer. All other terms are integral. This proves integrality on $L$, hence on $T$.
\end{proof}

Let $M$ be the least common multiple of the numerators in $\mathcal U$. By Lemma~\ref{per:disc}, $M\mid c$, since the local images of $\Lambda^\#$ under $T_i-1$ modulo $\Lambda$ have exponents the nodal numerator and the additive $s_i$, respectively. Put $S_m=m^6d^2/k$, the order of the annihilator of $G_o$ in $\ker(m\lambda)$. For $m=1$ the annihilator is $\sum_i(T_i-1)K$ by the perfect pairing on $K$. This group has exponent $M$, so $M\mid S_1$. By Lemmas~\ref{per:disc} and~\ref{two:weights} the determinant
\[
 |\det T|=\frac{k^2\prod_{u\in\mathcal U}u}{4d^4(y/2)^w}
\]
is integral in rank two. In rank four $m^{r-2}|\det T|$ is integral.
For $1\le j\le6,\ 0\le i\le3$, put $b'=2mj$ and $Z=(b')^2 z/2+b'i$. With fixed correction zero Proposition~\ref{per:formula} applies, since $2(x,W_0)\subset\ZZ$ and $mL\subset P$. By Lemma~\ref{jac:theta},
\[
 P_X(Z)\in\ZZ,\qquad
 k\mid P_X(Z)^2 S_m
       \bigl(\gcd(2j,m)\gcd(2j,ma)\gcd(2j,mc)\bigr)^2 .
\]
Indeed the order of the radical divides the order of the annihilator times the order of the kernel of multiplication by $2j$ on $\ker(m\lambda)$.

We now determine the finite ranges. By \eqref{two:orbit} we have
$15+w\le N=r+10+w\le12mh\le24+6my$.
For each integer $12mh$ and each $N$ in these ranges take all partitions of $12mh-N$ into at most $N$ parts, pad with zeros, add one to each part and divide by $m$. Apply Lemma~\ref{two:weights}. The sum of the reciprocals gives $12t$. Take $c$ a multiple of $M$, $a\mid c$, and $k\mid m^6d^2$, subject to
\[
 d=ac,\qquad (r+1)\max(dt^3,kh^3/d)\le24(r+4),\qquad 120dt^3\in\ZZ .
\]
These are the conditions of Lemma~\ref{gn:RR}. We also impose $120dt^3\ge2488-14N$ unless $w=2,\ m=1,\ 4y\mid c$. Indeed an $m_i>2$ would require a sign prime with $m_i=4$, whence $4y\mid c$, and the transposition comparison excludes the nonintegral weight in rank two. Apply the annihilator, determinant and index tests above. Finally take positive multiples $c_D$ of $m$ up to $3ky^2/(4wd)$, and apply \eqref{two:orbit} and Lemma~\ref{two:moment}.

For the partitions let $\mathcal Q_i(b,v)$ be the set of multiplicities of positive parts at most $i$ with sum $b$ and at most $v$ parts. For $v\ge0$ use
\[
 \mathcal Q_i(b,v)=
 \coprod_{e=0}^{\min\{v,\lfloor b/i\rfloor\}}
        \mathcal Q_{i-1}(b-ie,v-e)\times\{e\},
\]
starting with $\mathcal Q_0(0,v)$ consisting of the empty tuple and $\mathcal Q_0(b,v)=\varnothing$ for $b>0$. As in \eqref{bl:weightrec}, removal of all parts equal to $i$ proves the recurrence. Take $i=b=12mh-N$ and $v=N$. The counts for the successive choices are given below. The first column after $y$ counts the multisets satisfying Lemma~\ref{two:weights}\textup{(a),(b)} in the displayed range for $N$. To specify this count, the bound $N\le39$ has not yet been imposed. For $(w,m,y)=(4,1,4)$ the required entries $4,4,2$ use seven of the $12h-N$ units above the minimum. This gives two additional multisets for $N=40$ and one for $N=41$, all excluded in the next column by the bound on $dt^3$. For the next column choose $c\le U_r/t^3$ and $a$ as above and impose the restrictions on $dt^3$. For the last two columns choose $k$ and $c_D$ in this order subject to the respective tests.
\[
\begin{array}{ccc|rrrr}
 w&m&y&\mathcal U&(\mathcal U,a,c)&(\mathcal U,a,c,k)&
  (\mathcal U,a,c,k,c_D)\\\hline
 2&1&1&1263&162&96&2\\
 2&1&2&4548&322&140&24\\
 2&2&1&993&48&2&2\\
 4&1&2&2453&126&51&1\\
 4&1&4&18763&342&77&0\\
 4&2&1&622&23&23&1
\end{array}
\]

\begin{proof}[Conclusion of the proof of Proposition~\ref{two:result}]%
\leavevmode\proofmark{3}{two:result}{Proof of Proposition 15.1}\leavevmode\phantomsection\label{pr:two:result}
The enumeration gives the following table. In the column $\Delta$ we give the absolute determinant of $T$ for $w=2$ and of $T$ with pairing multiplied by $m$ for $w=4$. A dash denotes a varying entry.
\[
\begin{array}{ccccccccccr}
 \toprule
 w&m&y&r&d&k&t&h&c_D&\Delta&\text{Number}\\
 \midrule
 2&1&1&6&8&64&3/2&3/2&2&1&2\\
 2&2&1&5&8&64&3/2&3/2&2&1&2\\
 4&1&2&6&8&32&3/2&2&2&1&1\\
 4&2&1&6&1&32&3&1&4&1&1\\
 2&1&2&-&-&d&-&3&1&-&24\\
 \bottomrule
\end{array}
\]

In the second row $H=T^\vee$ is unimodular of signature $(2,1)$. It is odd by the signature congruence and is isometric to the odd diagonal lattice by the classification of indefinite unimodular integral lattices. Hence it contains a primitive isotropic vector with unit pairing at two. This contradicts Lemma~\ref{per:cusp} since $2\mid\mu$.

In the other three rows with $\Delta=1$, take a characteristic vector $\eta$ for $T$ with pairing multiplied by $m$. This lattice is unimodular of signature $(2,2)$, so $m(\eta,\eta)\equiv0\bmod8$ by van der Blij's lemma. Take multiplicity $m$ and fixed correction $m\eta/2$ in Proposition~\ref{per:formula}. On $T$ this is precisely the characteristic congruence. On $W_0$ in rank two use $2(x,f_i)=(f_i,f_i)$. In rank four the form multiplied by $m$ is the even $D_4$ form up to sign and $x$ pairs integrally for it. Thus
$q(E)/2\equiv m^2 z/2\bmod m$.
Twist to $q(E)/2=1/2$ when $m=1$, and to $q(E)/2=1$ when $m=2$. The index is ten. But $\ker(m\lambda)$ has order $64$, and $G_o$ has index at most two in it. Hence Lemma~\ref{jac:theta} requires divisibility by four.

In the last row $k=d,\ c_D=1$. The reduced swept divisor of Proposition~\ref{jac:divisor} is invariant under $G_o$ and restricts to class $\lambda$ on the general smooth fibre. Its line bundle on that fibre descends to the quotient by $G_o$, since the divisor itself is invariant. Thus the theta pairing is trivial on $G_o$. Its order implies
\[
 G_o=G_o^\perp=\sum_i(T_i-1)K,\qquad (T_i-1)^2 K=0 .
\]
Write $n_j$ for the number of entries $2^j$. The twenty-four choices in this row are the Cartesian products within the following two lines, where $i=0,1,2$.
\[
 \begin{array}{c|c|l}
 t&(n_0,n_1,n_2)&(a,c)\\\hline
 1&(8-2i,6+5i,4-2i)&(1,8),(2,8),(4,8),(1,16),(2,16),(1,32)\\
 3/2&(16-2i,2+5i,4-2i)&(2,4),(1,8)
 \end{array}
\]
Indeed $n_0+2n_1+4n_2=36$ and $4n_0+2n_1+n_2=48t$. Thus the maximum weight is four or two. Suppose it is four. At an additive point attaining this maximum one has $s_i=4$. Since $(T_i-1)^2=-j_iT_i$ on the moving plane and $\Lambda^\#$ projects onto $E_i/s_i$, the last vanishing gives $s_i\mid j_i$, impossible. Every nonlinear weight is at most two, and a disconnected linear node has weight two. Thus the maximum would be attained at a geometrically integral nodal hyperplane. Its primitive period $e$ gives $e/4\in G_o$ modulo $\Lambda$, contrary to Proposition~\ref{gn:fixed}.

If the maximum is two, the weights in the enumeration are one and two. Hence $2K\subset G_o\subset K[2]$ by the local exponents, so $c\le4$. In the two displayed families the only possible pair with $c\le4$ is $(2,4)$, in the second family. There $n_2=0$ gives $i=2$, so $n_0=n_1=12$ and the remaining row has
$
 r=12,\ a=2,\ c=4,\ t=3/2,\ |\det T|=16 .
$
Here $B_2=1$ in \eqref{gn:B}. The Smith exponents of $H=T^\vee$ at two are nonpositive and sum to $-4$. By Lemma~\ref{gn:Jordan} they are at least $-1$, with at most two equal to $-1$. This final contradiction proves the proposition.
\end{proof}

\begin{corollary}\leavevmode\label{two:rotate}%
\statementmark{3}{Corollary}{The second frame in rank two}
Suppose $n=3,\ w=2,\ \delta\ne0$. Let $e_1,e_2$ be orthogonal labels of equal length permuted up to signs, each with evaluation rank one. There is no nonlinear additive prime and no nonlinear nodal prime whose tangency interchanges the two positions.
\end{corollary}
\begin{proof}
The nonnegative quartic $F_2(z_1e_1+z_2e_2)$ vanishes on both coordinate axes. Hence both $z_1^2$ and $z_2^2$ divide it. The coefficient of $z_1^2z_2^2$ is positive by the Laplacian formula in Proposition~\ref{jac:moments}. Thus the orthogonal frame $e_1+e_2,e_1-e_2$ has rank-two evaluations. Its positions are permuted transitively by irreducibility. The signed labels are also transitive, since otherwise the sum over one orbit would be a nonzero fixed vector. Apply Proposition~\ref{geo:sign}. A nodal tangency interchanging the original positions would change just one sign of the new frame. Its short arc would therefore give the orbit of Proposition~\ref{two:result} after a common rescaling, which is impossible.
\end{proof}

\section{The systems of curves on surfaces}\label{ch:surfaces}

The goal of this section is to treat the ordinary permutation representation and to determine the possible signed surfaces, including the geometric component groups of their divisorial degenerations. We work at the cusp chosen in Section~\ref{ch:start}. The notation for the lattices is that of Section~\ref{ch:periods}. Throughout this section an integral divisorial fibre means a geometrically integral fibre at the generic point of a divisor of the base. We denote by $m_i$ the number of geometric components at a nodal prime, by $g_i$ the divisibility of its primitive period for $\lambda$, and by $s_i=g_i/m_i$ its weight. We reserve $M_i$ for the thickness of a node in a system of curves.

\subsection{The incidence calculation}\label{sur:incidence}

For the ordinary representation on $p$ letters use the sum-zero subspace of $\QQ^p$. For the signed representation use a frame of $w$ orthogonal axes. Suppose the evaluations of the one-letter labels, respectively of the signed axes, have rank one. We use the rank-one incidence construction of Sections~\ref{sec:all-groups}, \ref{sec:all-Ablocks}, \ref{sec:all-Acase} and~\ref{sec:all-signed}. We first establish the incidence formulas for a torsor.

\begin{lemma}\leavevmode\label{sur:inc}%
\statementmark{3}{Lemma}{Cohomology of the incidence}
Suppose the positions of the labels are distinct, identifying opposite labels in the signed case. Let $S$ be a smooth model of the surface of labels and $C_b$ its general hyperplane section. For signed labels let $\tau$ denote sign reversal. Write $\mathcal V$ for $H^1(C_b,\QQ)$, respectively $H^1(C_b,\QQ)^-$. Then
\begin{enumerate}
\item The system $\mathcal V$ is the sum of its constant part from $S$ and one copy of the varying system of the abelian fibres.
\item The holomorphic two-forms on $S$, respectively their anti-invariant subspace, have dimension one. Contraction of the form with the variations of the hyperplane equation gives the varying differentials.
\item The varying summand of the pencil cohomology fixed by motion of the pencil identifies, in weight two, with the transcendental part of $H^2(X,\QQ)$. It has no nonzero rational classes of type $(1,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The rank-one construction uses the two-form on the incidence of the labels with the universal line. The orbit cover remains connected over a general star by Lemma~\ref{jac:star}. A multiple of each label has a dual evaluation by Lemma~\ref{jac:dual}. After an isogeny this gives an evaluation in the translation group. Its two-form is defined by the difference of the two pullbacks of the symplectic form on the fibre product, as in Section~\ref{ch:sections}. Thus the conormal equation, the incidence with the distinguished hyperplane, and the contraction calculation of Sections~\ref{sec:all-groups} and~\ref{sec:all-Ablocks} are unchanged. A common nonzero factor in these equations has no effect. The map of the incidence over $C_b$ to the star of $b$ is finite. Indeed a second hyperplane containing the whole image of $C_b$ would cut a divisor containing the general hyperplane divisor, so the two defining sections would be proportional. Thus each direction selects only finitely many positions. The incidence is a projective bundle over the curve. In the ordinary case the trivial summand of the permutation system contributes zero to degree one on the star. In the signed case the anti projector gives precisely the signed system. Consequently $\mathcal V$ is the degree-one intersection cohomology on the star with coefficients in $W$. Apply the point--line--point calculation of Section~\ref{sec:all-cubic} in generic degree two. The exceptional summands of the blowup of $B\times B$ along the diagonal are indexed by $1\le j\le n-1$ and shifted by $2j$. Thus only $j=1$ contributes a varying summand in this degree, also for $n=3$. With $V_b=H^1(A_b^\vee,\QQ)$ as in Section~\ref{sec:all-cubic}, the varying part of $\mathcal V(-1)$ contains at most one copy of $V_b(-1)$ and no other simple summand. Proposition~\ref{jac:moments} realizes this copy by nonzero pullback in degree one. The invariant cycles theorem identifies the constant part since the total incidence is a projective bundle over $S$. Restriction of one-forms from $S$ is injective by positivity of the big generated hyperplane class.

The total surface of a general pencil is the blowup at its base points. The decomposition theorem over the pencil identifies the degree-two summand other than the parabolic degree-one term with algebraic classes. The constant part of the curve system has zero parabolic first cohomology. The same calculation on the inverse image of a general line in $X$ gives at most one holomorphic two-form by Matsushita's direct images. The nonzero form from the incidence proves equality. Finally the fixed part in the varying parabolic cohomology is the restriction of the corresponding intersection cohomology on the base, by Section~\ref{ch:periods}. Picard number two gives the last assertion, since the pullback of the base and the relatively ample class already supply two independent classes.
\end{proof}

\subsection{A unit hyperbolic plane and the ordinary torsor}\label{sur:recognition}

Let $S$ be a K3 or abelian surface, $D=mD_0$ an ample divisor with $D_0$ primitive, and $B\subseteq|D|$ a base point free linear system of dimension $n\ge3$. Denote the universal curve by $p\colon\mathcal C\to B$. For a smooth member $C_b$, put
\[
 A_b'=\Pic^0(C_b)\quad\text{on a K3 surface},\qquad
 A_b'=\ker\bigl(\Pic^0(C_b)\to S\bigr)\quad\text{on an abelian surface}.
\]
The second homomorphism is addition of a degree-zero divisor. Its kernel is connected by integral weak Lefschetz. On an abelian surface we assume $D^2=2n+2$, so $g(C_b)=n+2$. The elementary divisors of the form on the constant part of $H^1(C_b,\ZZ)$ are those of $D$, by integration on $S$. The orthogonal complement has the same discriminant group by primitivity and unimodularity. This group has at most four generators. If the first elementary divisor of the complement were divisible by a prime, its discriminant group would require at least $2n\ge6$ generators at that prime. Thus the induced polarization on $A_b'$ is primitive, with volume $n+1=D^2/2$. On a K3 surface the volume is one.

\begin{lemma}\leavevmode\label{sur:unit}%
\statementmark{3}{Lemma}{A hyperbolic plane in the fixed lattice}
Suppose that the polarized integral variation of the abelian fibres is that of $A_b'$. Over the generic point of each divisor in $B$, assume that the curve is smooth, integral with one ordinary node, or the union of two smooth curves meeting transversely at two points. Assume that the corresponding transverse degenerations of $X$ are smooth or reduced nodal cycles. Then $\mu=1$ in each of the following cases.
\begin{enumerate}
\item $\rho(S)=1$ and $B=|D|$.
\item The orthogonal complement in $H^2(S,\ZZ)$ of $D$ and the classes of the components of members over the generic points of divisors in $B$ contains an integral hyperbolic plane.
\end{enumerate}
\end{lemma}

\begin{proof}
Restrict to an open $B'$ with complement of codimension at least two on which these descriptions hold, and write $j$ for the inclusion of the common smooth open. Put $\mathcal E=R^1p_*\ZZ$ there, including the singular values. We have
\[
 \mathcal E=j_*H^1(C_b,\ZZ),\qquad
 R^1 f_*\ZZ=j_*\Lambda^\vee .
\]
Indeed the specialization maps on first homology are surjective by moving loops in the total space off the special fibre and killing the meridian by a local section. Retraction to the central fibre and invariant cycles give the equalities, since the dual of a quotient is saturated. For the curves one can also pinch the necks directly. The homomorphism $\mathcal E\to j_*\Lambda^\vee$ is surjective with kernel the constant $H^1(S,\ZZ)$. This is the ordinary dual sequence over the smooth base. A lift of a meridian-invariant class changes by a vector in the intersection of the moving line with the nondegenerate constant summand, hence by zero. In the K3 case use the principal polarization.

Let $K\subset H^2(S,\ZZ)$ be the orthogonal of $D$ and the fibre components over $B'$. In Picard number one, $K=D^\perp$. For $u\in K$ its pullback to $\mathcal C$ has degree zero on every component. Leray gives a class in $H^1(B',\mathcal E)$, hence in $H^1(B',R^1f_*\ZZ)$. The latter lifts to $H^2(X,\ZZ)$. Indeed the only outgoing Leray differential from bidegree $(1,1)$ is $d_2$ to $H^3(B',\ZZ)$. Put $Z=B\setminus B'$. Since $H^3(B,\ZZ)=0$, the support sequence injects this target into $H^4_Z(B,\ZZ)$, free on the codimension-two components of $Z$ by duality with top Borel--Moore homology. The image of $d_2$ is killed by pullback. Pullback is rationally injective, as integration against the $n$-th power of an ample class gives a positive multiple of the identity by the projection formula. Thus $d_2=0$. Equidimensionality gives $\operatorname{codim}_X f^{-1}Z\ge2$, so restriction in degree two is an integral isomorphism by the support sequence. The ambiguity of the lift is the image of $H^2(B',\ZZ)=\ZZ$ in the Leray filtration. Its restriction to every smooth fibre is zero.

We verify the pairing on these lifts. Over a general line the incidence is the blowup of $S$ at the distinct base points of the pencil, by Bertini applied twice to the given base point free system. For the mixed terms use compactly supported representatives on the punctured line, paired by fibre integration. These representatives compute the pairing on the compact families since the edge classes are parabolic and two lifts with the same mixed term and zero restriction on every fibre differ by a pullback from the line. The constant summand contributes zero since $H^1(\PP^1,H^1(S,\QQ))=0$. On a smooth fibre the orthogonal decomposition $H_1(C_b,\QQ)=H_1(A_b',\QQ)\perp H_1(A_b',\QQ)^\perp$ identifies the dual of the first summand with the annihilator of the second. Hence the inverse alternating form on this annihilator is the inverse of the restricted polarization. For two lifts $u',v'$ to $X$, take an ample $\theta$ restricting to $b\lambda$. The two computations, by fibre integration and by the polarized Fujiki identity, give
\[
 (n-1)!b^{n-1}d\,(u,v)_S
  =\int_X u'v'\theta^{n-1}\ell^{n-1}
  =(n-1)!b^{n-1}d\,q(u',v').
\]
Here $q(u',\ell)=q(v',\ell)=0$ by vanishing of the restrictions to the fibre and the polarized Fujiki formula. Hence the calculation is independent of both lifts modulo $\ZZ\ell$. It identifies the pairing on $K$ with that on the resulting classes in $H$. The pairing is nondegenerate since the span of the component classes contains the ample class $D$.

In Picard number one, $K=D_0^\perp$ contains a hyperbolic plane by Eichler's criterion applied to $D_0$, since each surface lattice contains three such planes. In the general case use the plane in the hypothesis, shrinking $B'$ in codimension at least two to keep the generic component classes. Lift a basis to $u',v'$ as above. Thus $q(u')=q(v')=0$ and $q(u',v')=1$. Lemma~\ref{per:cusp} now gives $1\in\mu\ZZ_p$ for every $p$. Hence $\mu=1$.
\end{proof}

\begin{proposition}\leavevmode\label{sur:ordinarytorsor}%
\statementmark{3}{Proposition}{The character of the ordinary system}
Under the hypotheses of Lemma~\ref{sur:unit} with $\rk\NS(S)=1$, suppose every divisorial degeneration of the curves is a single ordinary node with transverse smoothing and the corresponding fibres of $X$ are integral. Then $\delta=0$.
\end{proposition}
\begin{proof}
Use a general pencil $C\simeq\PP^1$ and denote the restrictions of the sheaves by the same letters. On it the maps
\[
 H^1(C,j_*\Lambda)\longrightarrow H^1(C,\mathcal E)
             \longrightarrow H^1(C,j_*\Lambda^\vee)
\]
are surjective and rational isomorphisms. For the first map use Poincaré duality on the curve and the integral sequence on the smooth locus with cokernel the constant $H_1(S,\ZZ)$. After taking invariants at a node this cokernel is still the same. Indeed a lift of a class in $H_1(S,\ZZ)$ can be corrected by a multiple of a cycle in the kernel pairing to one with the pinching circle. In the abelian case such a correction exists since the normalization maps onto the surface homology. Otherwise the image on homology is a proper sublattice of finite index, since the curve generates the abelian surface by ampleness. The normalization lifts to the isogeny of this degree $j_0\ge2$. Its lifted image maps birationally to the nodal curve, so its $j_0$ translates are distinct and together form the full pullback. They are numerically equivalent. Squaring the pullback therefore gives square $D^2/j_0$ for the lifted image. Its arithmetic genus $1+D^2/(2j_0)$ would be less than the normalization genus $D^2/2=n+1$. Correct a dual neck cycle by a cycle in this normalization. Surjectivity of the first map follows since the constant system has zero first cohomology. For the second, the map from $H^2(C,H^1(S,\ZZ))$ to $H^2(C,\mathcal E)$ is injective by rational splitting and freeness of the source. This proves the assertions, including the K3 case where both constant systems vanish.

The composite is given by $\lambda$. Since every local component number is one, the saturated periods on this pencil are the ordinary integral parabolic classes. Surjectivity identifies their free quotient $L$ with $P$ inside the common rational parabolic group, with the pairing of Section~\ref{ch:periods}. Moreover the free quotient of the middle group, with its pairing, is $F^\perp/\ZZ F$ on the pencil surface, where $F$ is the fibre class. Indeed the fibres are integral and Leray gives precisely this quotient, the exceptional curves providing sections. The pairing identification follows from the same compactly supported computation as in Lemma~\ref{sur:unit}. The group $W\cap P$ is of type $(1,1)$. Each of its elements is represented in the blowup by a class $A+\sum_i b_i E_i$ with $A\in\NS(S)$ and $E_i$ the exceptional classes. Orthogonality to $F$ gives $\sum_i b_i=-AD$, an even integer since $A\in\ZZ D_0$. Thus every such element has even square. By Lemma~\ref{sur:unit} a class of multiplicity one exists. Proposition~\ref{per:formula} applied to this class gives $(x,p)\in\ZZ$ for every $p\in W\cap P$. This is precisely the assertion.
\end{proof}

\subsection{The ordinary image surface}\label{sur:ordinary}

Suppose $W$ is the standard sum-zero space of a primitive permutation action on the letters, with rank-one evaluations on them. In the applications the letter group contains the alternating group by Section~\ref{sec:all-groups} or Lemma~\ref{bl:rot}, and the absence of a diagram sign is as in Lemma~\ref{ang:signedA} when needed. We argue by contradiction, assuming $\delta\ne0$. This includes the representation on the four letters of $A_3=D_3$ when its weight evaluations have rank one and the action on them is the ordinary permutation action. The letter positions are distinct by primitivity. Otherwise all the rank-one symmetric differentials at a general line would be proportional, since the defining hyperplane is their common kernel. The trace formula of Proposition~\ref{jac:moments} would give $H_0^2=0$, impossible for $n\ge3$. In this subsection write $D$ for the hyperplane class on the surface.

\begin{lemma}\leavevmode\label{sur:ordinaryimage}%
\statementmark{3}{Lemma}{The ordinary image surface}
The complete system descends to the smooth minimal model $S$. Exactly one of the following holds.
\begin{enumerate}
\item $S$ is a K3 surface and the system embeds the normal contraction $\Sigma$ of the $D$-null curves.
\item $S$ is an abelian surface with $\rk\NS(S)=1$. The differential of the morphism has rank at least one everywhere and rank two outside a finite set.
\end{enumerate}
Apart from hyperplanes through the singular points of $\Sigma$ in the K3 case, the only divisorial degeneration is the ordinary tangent divisor.
\end{lemma}
\begin{proof}
The argument of Proposition~\ref{prop:minimal-ordinary} uses the conclusions of Lemma~\ref{sur:inc} and birationality of the system. We verify its numerical hypotheses also for $n=3$. The moving sections have genus $n+q_S$, where $q_S=h^{1,0}(S)$, and if the canonical degree on the initial resolution is positive, it is strictly less than $2q_S$ by Clifford's equality case. Thus $q_S\le2$, the elliptic and general type exclusions there apply without change, and on the abelian minimal model the sum of the blowup multiplicities is at most three. For all multiplicities one, a multiplicity two, or a multiplicity three the respective lower bounds on the square of the system on the abelian surface are $8,10,14$, from $2n+2+\sum_j m_j(m_j-1)$. The Reider argument there therefore applies. In the K3 case $D^2=2n-2\ge4$ and Saint-Donat's theorem applies to the birational complete system. On the abelian surface $D^2=2n+2$, so the only new possibility is the system of square eight, since Reider gives an embedding at square at least ten.

We first show that in this last case there is no divisorial family of reducible or nonreduced curves. If $D=A+B'$ is a decomposition into effective classes, then both are nef and every elliptic curve has degree at least three by birationality on its translates. If both squares are positive, the index theorem forces $A^2=(B')^2=AB'=2$. Then $D$ is a translate of twice a principal polarization, whose system factors through an involution. Otherwise a square-zero part is one reduced elliptic translate by the degree bound and $D^2=8$. The other part is either a principal polarization or an elliptic translate of a different direction. The choices have dimension at most one, since the first translate moves in one parameter and the remaining system has dimension zero. Only finitely many numerical classes occur, by the degree bound, nefness and index. The claim follows as $\dim |D|=3$.

The incidence decomposition of Subsection~\ref{sec:all-Acase-sub3} now gives $\NS(S)_{\QQ}=\QQ D$ for the abelian surface also in this case. Indeed every divisorial family has integral general member, so no additional divisor over the base contributes to degree two of the incidence. Its remaining summand is the varying intersection cohomology of Lemma~\ref{sur:inc}. The same proof on the K3 resolution gives $\NS(S)_{\QQ}=\QQ D+\langle\text{contracted curves}\rangle_{\QQ}$. In particular in the abelian case of square eight the class has type $(1,4)$.

We give the differential check for this last polarization. A divisorial rank-drop locus would be invariant under $K(D)\simeq(\ZZ/4)^2$, hence its reduced divisor descends by the polarization isogeny. Its class is $m'D$ with $m'>0$. The alternating Chern form of a descended divisor is integral on the enlarged lattice. For a symplectic pair of value four for $D$, both vectors divided by four belong to the enlargement and have pairing $1/4$. Thus $4\mid m'$. On the other hand the first jet sequence gives $\det J^1(D)=3D$ since the canonical bundle is trivial. A nonzero maximal minor of the jet evaluation would then have an effective residual divisor of class $(3-m')D$, which has negative intersection with $D$.

The surface can be taken very general of its polarization type. Indeed in this case the primitive degree-two structure of the abelian surface is the varying intersection cohomology of Lemma~\ref{sur:inc}. Its period is the period of the very general rank-two model under a rational identification. The primitive structure has rank five, and the abelian period domain maps openly into its period quadric by the exterior-square description. More explicitly the Plücker map sends the two-plane $F^1$ to its exterior square in the primitive space, and one recovers the plane from a generator $\omega$ by $\{v:v\wedge\omega=0\}$. Thus on a marked period chart this is a local analytic isomorphism onto the open satisfying positivity. The locus of systems having a point of zero differential is algebraic and closed by properness, as one sees after passing to a level cover with universal family. If proper, it gives only a countable union of proper local analytic loci after rational changes of marking. Lemma~\ref{st:choice} allows us to avoid these loci. It suffices to exhibit one generated system whose differential is nowhere zero.

Take elliptic curves $E_1,E_2$, divide their product by a cyclic group generated by a pair of points of order four, and descend an exterior product of two degree-four line bundles with a cyclic linearization. Its square on the quotient is eight and the type is $(1,4)$ since in the product period lattice a generator of the new overlattice pairs to one with a primitive complementary period. The four invariant sections are $a_i(z)b_i(u)$ for opposite characters of the two translations. Each character space has dimension one by descent to degree one on the elliptic quotient, twisting the linearization by the character. Each eigenbasis has disjoint simple zero sets, since each eigenvector vanishes on a free orbit of size four and proportional divisors give proportional sections. Projection of either elliptic normal quartic from any coordinate point is immersive. Indeed the centre is off the curve and the plane system is nondegenerate of degree four. A degree-two map to a conic would give a reflection on the elliptic curve commuting with the order-four translation, impossible. A birational projection with ramification would have at least four distinct ramification points by translation, impossible by the plane quartic genus formula. Fixing $u$ in the product leaves at least three nonzero coefficients $b_i(u)$, which proves the required differential assertion. The projected system is generated by the same observation.

Consequently the ordinary conormal over the dense embedded open gives one simple node at a general tangent hyperplane by duality. Along any other immersive curve the hyperplanes containing a tangent plane have codimension at least two in the base, and the finitely many rank-one points give the same bound. The general nodal member $C$ is connected by ampleness. By adjunction $\omega_C\simeq\cO_C(D)$ is globally generated, whereas at a separating node all residues vanish. Thus $C$ is integral. In the K3 case, projection from a singular point of $\Sigma$ has two-dimensional image since $\Sigma$ is not ruled. By Bertini, a general hyperplane through that point cuts out an integral curve.
\end{proof}

\begin{lemma}\leavevmode\label{sur:reduced}%
\statementmark{3}{Lemma}{Generic immersion}
On the finite normal model of the ordinary surface in Lemma~\ref{sur:ordinaryimage}, the hyperplane section over a general point of any irreducible codimension-two subvariety of the base is reduced. The same holds for a signed K3 cover of a noncone quotient with a birational morphism immersive generically along each uncontracted curve, except for the hyperplanes containing a branch line.
\end{lemma}
\begin{proof}
At a general point of a repeated component, differentiation along a family of hyperplanes shows that every tangent vector to the affine cone of the parameter locus vanishes on the image of that point. Indeed the derivative along the surface of the defining equation is zero. At a smooth parameter of the codimension-two locus the affine tangent space has codimension two. Its common zero set in the dual projective space is a projective line. Finiteness then forces the image of the repeated component to be that line. For a fixed line this locus consists of all hyperplanes containing the line, and these do not contain the entire tangent plane at its general point. Thus generic immersion leaves only the branch lines in the double-cover case. If the line varies, the surface is ruled by lines, impossible in the ordinary case and on an Enriques quotient. On a rational quotient the strict transform $F$ of a general moving line has $F^2\ge0$ by mobility and $F^2\le1/H_T^2<1$ by index. Distinct general members are disjoint and give a ruling after Stein factorization. Its base is rational since the surface is rational, and the general hyperplane section has degree one over this base. Thus the section is rational. The restriction series is complete by vanishing of $H^1(\cO_T)$, so its degree is $n-1$ and the image is a surface of minimal degree. A smooth rational normal scroll has two positive ruling degrees. In the standard two blocks of binary monomials the tangent planes along a general ruling span a three-space, by independence of the value and first derivative in both blocks. Thus a repeated ruling imposes four conditions before varying the ruling, also impossible. The Veronese surface contains no lines.
\end{proof}

\subsection{The ordinary integral comparison}

Write $U_C=H_1(C_b,\ZZ)$ with pairing $J_C$. Write $y$ for the ordinary tangent weight and $m_t$ for its component number. Let $\eta$ be a vanishing circle at a general tangency. Lemma~\ref{sur:inc} gives the rational comparison, unique up to scalar by Proposition~\ref{gn:monodromy}. Scale it so that the primitive tangent period is $\eta$. Every conjugate is then primitive in $\Lambda$, and transvection comparison gives $\lambda=yJ_C$, $J_C(\Lambda,\eta)=m_t\ZZ$.
We regard $\Lambda$ as a lattice in the varying summand of $U_C\otimes\QQ$. We first prove $\Lambda\subset U_C$.

If there are no contracted curves on the minimal surface, generation by the primitive periods and van Kampen on a pencil give precisely the full Jacobian lattice or the kernel of addition, since all the vanishing circles belong to $\Lambda$. The polarization there is primitive, hence $y=1$. The pinching circle has divisibility one also on the abelian kernel by the normalization argument in Proposition~\ref{sur:ordinarytorsor}. This proves $m_t=1$, so that proposition applies.

Suppose next that the K3 image $\Sigma$ is singular. The calculation in Subsection~\ref{sec:all-Acase-sub3} applies to the general section through each singularity, including the orientation test for the moving plane. This test depends only on the sign of the polarization comparison. Since $\lambda=yJ_C$ with $y>0$, the oriented real monodromies excluded there are also excluded here. In particular only singularities $A_{M_i-1}$ occur, giving nodes of thickness $M_i$. All their point hyperplanes have integral fibres of $X$ by Lemmas~\ref{ang:local} and~\ref{sur:reduced} and the simple connectivity of a hyperplane.

\begin{lemma}\leavevmode\label{sur:point}%
\statementmark{3}{Lemma}{Periods at singular points of the surface}
For a node at a singularity of $\Sigma$ let $\delta_i$ be the pinching circle. Then
\[
 (T_i-1)\Lambda=M_i\ZZ\delta_i,\qquad
 U_C/\Lambda=H_1(\Sigma_{\rm sm},\ZZ).
\]
The quotient is pointwise invariant and $M_i=2$ for every $i$.
\end{lemma}
\begin{proof}
First consider the finite quotient $(\Lambda+U_C)/U_C$. All ordinary tangent meridians act trivially on it. Fix a point hyperplane and displace a general line in it to a general pencil. At a limiting pencil member through a second singular point the curve is reduced. In fact its only possible fixed component maps to the joining line and has multiplicity one, and Bertini applies to the remainder. The meridian for the second point fixes the transported first circle, since the respective local vanishing groups are supported in disjoint Milnor balls. At simultaneous collisions one uses the same balls, trivializing the family outside them. To specify the transports, choose a base point and disjoint access paths on the limiting pencil to small discs about the exceptional values. The first neck varies along each path in a neighbourhood of the first singularity. On the displaced pencil choose the paths close to these, separating the punctures inside each terminal disc. A meridian arising at any other singularity is supported in its own Milnor ball and fixes the first neck. This holds also when several punctures lie in one terminal disc. Ordinary meridians act trivially on the quotient. The one meridian of the selected point hyperplane is the inverse of the ordered product of the others, after a cyclic reordering of the pencil relation. Thus it too fixes the selected class. These distinguished meridians generate the pencil group, whose image is the full monodromy by Lefschetz. This proves global invariance of the primitive classes. Their conjugates generate the quotient, since the ordinary tangent periods already lie in $U_C$. Thus $(T_i-1)\Lambda\subset U_C$ for every $i$. At each point hyperplane $(T_i-1)\Lambda$ contains the primitive period by geometric integrality, so $\Lambda\subset U_C$.

Repeat the argument for $U_C/\Lambda$, using this time the classes of $\delta_i$. Ordinary tangent meridians again act trivially by the transvection formula. The classes are invariant and generate by van Kampen on the resolved K3 pencil. In particular
\[
 M_i\ZZ\delta_i=(T_i-1)U_C\subset
 \Lambda\cap\QQ\delta_i=(T_i-1)\Lambda .
\]
Here the first equality is primitivity on the integral nodal member, and the last is saturation at the connected point degeneration. The reverse inclusion follows from $\Lambda\subset U_C$. The smooth-locus calculation in Subsection~\ref{sec:all-Acase-sub3} now gives the quotient formula using generation by the primitive periods. Indeed at an ordinary tangency the coinvariant relation on $U_C$ is $(T_t-1)U_C=\ZZ\eta$, even when $(T_t-1)\Lambda=m_t\ZZ\eta$ with $m_t>1$. The invariant toric translation $[\delta_i]$ at the point hyperplane has order $M_i$. The fixed-component order bound of Section~\ref{ch:general} gives $M_i=2$.
\end{proof}

\begin{lemma}\leavevmode\label{sur:distinct}%
\statementmark{3}{Lemma}{Distinct labels of the nodes}
If $P_i\ne P_j$ are singular points of $\Sigma$, then $[\delta_i]\ne[\delta_j]$ in $U_C/\Lambda$.
\end{lemma}
\begin{proof}
No line lies on $\Sigma$. Its strict transform would be a smooth rational curve meeting each exceptional curve over a point on it transversely once, by the blowup description of an ordinary double point. Its projected square would be $-2+s/2$, with $s$ the number of such points. This cannot equal $1/D^2$ as required by the rank-one rational divisor class group and $D^2\ge4$.

A general hyperplane through two points of $\operatorname{Sing}\Sigma$ thus has no fixed curve and cuts a nodal member, with nodes only at the singular points on the joining line. At a smooth base point of the system the joining line cannot force containment of the tangent plane. At a singular base point the allowed linear parts have codimension at most one in the cotangent space and cannot all be tangent to the nonsingular projective tangent conic. Bertini applies elsewhere.

The two chosen circles are linearly independent modulo two on a nearby curve. Otherwise normalizing at one or both of the chosen nodes disconnects the central member, by the boundary relations for cutting a surface along disjoint circles. On a nodal hyperplane curve the dualizing sheaf is $D|_{C_b}$ and is very ample. A separating node would be a base point by residues. A separating pair without a separating single node gives proportional residue evaluations at the two nodes by the residue theorem on either separated subcurve, also impossible. Hence the claimed independence holds. At each node the Morse lemma with parameters gives $uv=t_j^2$ up to a unit, where $t_j$ is evaluation at that surface node in a local trivialization. Indeed the quadratic form of the surface restricts nondegenerately to the section plane, so its critical value on the translated plane has a nonzero quadratic term in $t_j$. The family is smooth outside the disjoint node neighbourhoods after shrinking the base. Each local meridian therefore acts by a twist squared supported in the corresponding annulus. The coordinates $u,v$ above distinguish the two ends of each annulus throughout the local complement. Thus local monodromy fixes all the pinching circles. The primitive periods on their axes are $2\delta_j$ by Lemma~\ref{sur:point}. If the two labels agreed, the sum of their circles would belong to $\Lambda$ since the labels have order two. Its reduction modulo $2U_C$ is nonzero by independence, whereas every integral combination of the local axes reduces to zero. This contradicts Lemma~\ref{geo:joint}.
\end{proof}

\subsection{The finite cover of the ordinary surface}

By Lemmas~\ref{sur:point} and~\ref{sur:distinct}, the maximal abelian cover of $\Sigma_{\rm sm}$ fills to a smooth K3 or abelian surface, with group $G'=U_C/\Lambda$ of exponent two. Indeed the link at each node maps injectively on first homology, with image generated by $[\delta_i]$. Thus the local covers are punctured planes and the symplectic form extends without zeros. Since the labels are distinct, Lemma~\ref{lem:label-configurations} gives either fifteen nodes labelled by the nonzero elements of $\FF_2^4$, or sixteen nodes labelled by $\{1\}\times\FF_2^4$ in $\FF_2^5$. In the latter case $\Sigma$ is the inversion quotient of an abelian surface.

\begin{lemma}\leavevmode\label{sur:ordhigh}%
\statementmark{3}{Lemma}{Smoothness in higher dimension}
If $n\ge4$, then $\Sigma$ is smooth.
\end{lemma}
\begin{proof}
Suppose otherwise. Write $E_i$ for the exceptional curves on $S$ and $m=D^2=2n-2$. Choose a set $I$ of nodes labelled by $a,b,a+b$ for independent $a,b$ in the first case, or by an affine two-plane in the second. Put $r_0=|I|$. Then $\sum_{i\in I}[\delta_i]=0$ and $m\ge2r_0$. Indeed in the second case $4\mid m$ by Subsection~\ref{sec:all-Acase-sub7}. On the inversion cover the pullback of the hyperplane bundle has trivial weights at all fixed points, hence even Chern class by the quadratic-refinement identity, so its square $2m$ is divisible by eight.

We apply the nefness and fixed part calculations of Subsection~\ref{sec:all-Acase-sub7}. Their inputs are $\NS(S)_{\QQ}=\QQ D+\sum_i\QQ E_i$ by Lemma~\ref{sur:ordinaryimage} and the relation $\sum_i(RE_i)[\delta_i]=0$ for every nonexceptional irreducible curve $R$, obtained by taking its boundary in $H_1(\Sigma_{\rm sm},\ZZ)$ after removing small neighbourhoods of the $E_i$. Thus $D'=D-\sum_{i\in I}E_i$ is nef. For $m=2r_0$ one can choose $I$ as there with $D'$ primitive, giving an elliptic pencil. For $m>2r_0$ the complete system is big and base point free. In either case it is the system of hyperplane sections through the chosen points after removing the indicated exceptional curves.

A general member of $|D'|$ is smooth and integral by Bertini in the big case and by the pencil description otherwise. It misses all unselected exceptional curves and meets each selected $E_i$ transversely at two distinct points, since the restricted system is base point free of degree two. Thus the linear part of the hyperplane at each selected point cuts the projectivized tangent conic in two distinct points, so lies outside the dual conic. The image curve is integral with precisely the chosen ordinary nodes. Near it the discriminant consists only of the corresponding point hyperplanes. Indeed at each node the local family has equation $uv=t_i^2$ up to a unit, where $t_i$ denotes evaluation at that point. The parameter Morse lemma gives this equation since the surface quadratic form is nondegenerate on the kernel of the linear part, and hence its critical value on the translated plane has nonzero quadratic coefficient in $t_i$.

The pinching circles $\delta_i$ on a nearby smooth member are independent by connectedness of the normalization. The disjoint Milnor balls show that local monodromy fixes each circle. The primitive periods are $2\delta_i$ by Lemma~\ref{sur:point}. But $\sum_{i\in I}\delta_i\in\Lambda$, contrary to Lemma~\ref{geo:joint}.
\end{proof}

\subsection{The ordinary quartic in dimension six}

Suppose $n=3$ in the singular case. With fifteen nodes a general pencil on the resolution has total Euler defect $24+4-2(2-2\cdot3)=36$. Each node contributes two, from the exceptional curve meeting the strict transform in two points. Thus the ordinary dual has degree $36-2\cdot15=6$. The general fibre of $X$ over this divisor is integral by Proposition~\ref{ang:end}, since $w=3$. Thus $m_t=1$, so $y=g_t$ is an integer. Since $J_C$ is integral on $\Lambda$, primitivity of $yJ_C$ forces $y=1$. Unimodularity on $U_C$ gives $d=[U_C:\Lambda]=16$. At a point hyperplane Lemma~\ref{sur:point} gives $J_C(\delta_i,\Lambda)=\ZZ$, so the primitive period $2\delta_i$ has weight two. Consequently $12t=6+15/2$, $120dt^3=10935/4$,
contrary to Lemma~\ref{gn:RR}.

For sixteen nodes write $\Sigma=A/\{\pm1\}$, $A$ an abelian surface, and denote the covering by $\pi$. The pullback of the hyperplane class has square eight. Its Chern class is twice an integral class by the symmetric bundle calculation in Subsection~\ref{sec:all-Acase-sub7}. It is therefore twice a principal polarization up to translation, and $A$ has Picard number one since inversion acts trivially on its numerical classes and $\operatorname{Cl}(\Sigma)_{\QQ}$ has rank one. The four pulled-back sections exhaust the complete system on $A$.

\begin{lemma}\leavevmode\label{sur:Kummer}%
\statementmark{3}{Lemma}{The Kummer quartic}
The integral comparison on $\Sigma$ identifies the fibre lattice with the polarized Albanese kernel for $|\pi^*D|$ on $A$. In this case $m_t=2$ and $g_t=1$.
\end{lemma}
\begin{proof}
For a smooth plane quartic $C_b$ the preimage $\widetilde C_b$ is connected by ampleness and is an étale double cover. The sublattice $\Lambda\subset U_C$ has elementary quotient of order $2^5$. Its image modulo two is thus a single line generated by an ordinary vanishing circle $\eta$. Since $2U_C\subset\Lambda$, the pairing ideal of $\eta$ on $\Lambda$ is precisely two, and the same holds for the whole alternating form there. Thus $m_t=2, y=1/2, g_t=1$.

The class of $\eta$ modulo two is dual to the character of the étale double cover. The character vanishes on the ordinary vanishing circles and takes value one on every pinching circle at a singular point. The functional $J_C(\eta,-)\bmod2$ has the same values, since the ordinary generators are equal modulo two and $J_C(\Lambda,\delta_i)=\ZZ$ by Lemma~\ref{sur:point}. These circles generate $U_C$ by the resolved pencil. For an étale connected double cover, pushforward of invariant first homology has image the inverse image modulo two of the line dual to the covering character. Indeed choose a symplectic handle basis in which the character is nonzero only on the first generator of the first handle. Cut off that handle along a separating circle. The complement lifts to two copies, each attached along one boundary circle of the connected lifted handle. These separating circles contribute no homology, so one may cap all boundaries to compute $H_1$. The invariant part on the two copies is the diagonal and pushes forward to twice the complement lattice. On the capped first handle the cover is a degree-two isogeny, whose homology maps onto the lattice generated by twice the first generator and the second generator. The second generator is dual modulo two to the character. The intersection form on this invariant lattice is one half the pairing of the pushforwards by transfer. Finally the invariant lattice is the kernel of addition on $A$, since this equality holds over the rationals by sign and dimension and both lattices are saturated. This proves the claimed identification.
\end{proof}

Over a general tangent hyperplane the quartic has one ordinary node. Its pullback to $A$ has two nodes and is the union of two smooth curves meeting twice. To verify the latter assertion, the normalization downstairs has genus two. If its étale cover were connected, the two exchanged pinching circles upstairs would be independent. But the covering character is dual to the pinching circle downstairs, so it vanishes on the exterior of that neck. Thus the normalization splits. Since the pullback divisor is ample and hence connected, at least one of the two nodes joins the components. The other does as well by the deck involution. A general hyperplane through a surface node cuts an ordinary node downstairs. On the uniformizing plane its equation has a nondegenerate quadratic part, hence one ordinary node upstairs. This member is integral since its normalization is the connected double cover of the downstairs normalization ramified at the two branches at the node, by the local inversion model. Applying Lemma~\ref{sur:unit} to the polarized variation of Lemma~\ref{sur:Kummer} gives $\mu=1$. On the other hand the ruling degree of an integral topological class of multiplicity $b'$ is $b'g_t/m_t$, by Proposition~\ref{per:formula} or the component comparison preceding it. This precludes $b'=1$, completing the quartic case.

\begin{proposition}\leavevmode\label{sur:ordinaryresult}%
\statementmark{3}{Proposition}{The ordinary case}
For a single ordinary permutation representation with rank-one evaluations on its letters, $\delta=0$.
\end{proposition}
\begin{proof}
Lemmas~\ref{sur:ordinaryimage} and~\ref{sur:ordhigh} and the quartic calculation leave only the smooth case. The ordinary integral comparison and Proposition~\ref{sur:ordinarytorsor} apply.
\end{proof}

\subsection{The signed incidence surface}\label{sur:irreg}

We turn to a signed frame with rank-one evaluations. Here and below we assume distinct unsigned positions. Use $S,\tau$ as in Lemma~\ref{sur:inc}, and let $T$ be the smooth quotient after blowing up the isolated fixed points. Denote the hyperplane class by $H_T$, its pullback by $H_S$, and the general double curve by $C\to B_0$. Write
\[
 p=h^{1,0}(S)^+,\quad q_-=h^{1,0}(S)^-,\quad g=g(B_0),\quad
 m=K_SH_S/2,\quad 2l=\deg\operatorname{Branch}(C/B_0).
\]
The morphism on $T$ is birational to its image. The adjunction calculation of Sections~\ref{sec:all-signed}--\ref{sec:all-signedq}, using Lemma~\ref{sur:inc}, gives
\[
 H_T^2=w,\quad H_S^2=2w,\quad g=n+1+q_--l,\quad
 m=2q_-+2n-w-l,\quad K_TH_T=m-l.
\]
Indeed $g(C)=g+n+q_-$ by the varying differentials. With the natural linearization of the invariant divisor $C$, adjunction and vanishing for $H_S$ big and nef give
\[
 0\to H^0(K_S)^-\to H^0(K_S+H_S)^-\to H^0(K_C)^-
        \to H^1(K_S)^-\to0 .
\]
Hence $h^0(K_S+H_S)^-=1+(n+q_-)-q_-=n+1$. For a generator $\sigma\in H^{2,0}(S)^-$ we have
\[
 \sigma H^0(T,H_T)\subseteq H^0(K_S+H_S)^-,\qquad h^0(T,H_T)\ge n+1 .
\]
This gives equality and proves completeness on $T$. In particular $m\ge0$. We may contract equivariantly exceptional curves of the first kind orthogonal to $H_S$ whenever the smooth quotient is not needed. If $n=3$, exclude cones from the following analysis, as they are treated independently in Proposition~\ref{kt:cone}. We now assume $q_->0$ until Proposition~\ref{sur:regular}.

\begin{lemma}\leavevmode\label{sur:minimum}%
\statementmark{3}{Lemma}{The minimal model in positive irregularity}
The minimal model $S_0$ of $S$ is abelian unless $n=3,\ w=4,\ g=3$.
\end{lemma}
\begin{proof}
For $n\ge4$ apply Subsections~\ref{sec:all-signedq-sub1}--\ref{sec:all-signedq-sub5}. They use just the preceding identities, the birational map of the quotient and surface theory. For $n=3$ and nonspecial $H_T|_{B_0}$ one has $m\le q_-$ by Riemann--Roch on $B_0$. The anti-invariant differentials have rank one generically, since a nonzero wedge would give a section of $K_T$ restricting nontrivially to $B_0$. On the Stein factor of the anti-invariant Albanese map, of genus $h_0\ge q_-$, the involution is nontrivial. Thus a general fibre is mapped birationally, of degree at least three since $p_g(S)>0$. Relative canonical nefness gives $m\ge3(h_0-1)$. Therefore $q_-=1$, $m\le1$. Debarre's inequality $K_{S_0}^2\ge2p_g(S_0)$ in general type contradicts the index theorem since $H_S^2\ge4$, $K_SH_S\le2$ and contraction can only strengthen the inequality. Kodaira dimension one is impossible by the nonspecial case of Subsection~\ref{sec:all-signedq-sub5}. These arguments also apply to a smooth quadric image.

Suppose $n=3$ and $H_T|_{B_0}$ is special. The plane genus bound and Clifford imply $w\ge4$ with $g=3$ at equality. For $w\ge5$ and $m>0$ apply the adjoint separation test of Subsection~\ref{sec:all-signedq-sub2}, since $H_S^2>8$. Its moving pencil exception gives $g=p$, $p+q_-\le2$, hence $m=p+q_-+2-w<0$. Otherwise there is a nef invariant cycle $E$ with $H_SE=2$, $E^2=0$, equal to a cycle $E_0$ or $E_0+\tau E_0$, with $\cO_{E_0}(E_0)$ trivial. If $k_0=K_SE>0$, the calculation preceding \eqref{eq:all-signedq-3} there gives $k_0\ge2$, $m\ge\lceil w/2\rceil-2+wk_0/2$.

We show $q_-\le1+k_0/2$. Write a connected component of $E_0$ as $aF_0$ with $F_0$ primitive. It is nef and isotropic. The kernel of the intersection matrix of its support is generated by the multiplicity vector, by connectedness and the index theorem. Thus $F_0$ is 1-connected, since a decomposition with nonpositive mutual intersection would give a proper subcycle in the kernel. Consequently $h^0(\cO_{F_0})=1$. The sum of the genera of the normalized components is at most $p_a(F_0)=1+K_SF_0/2\le1+k_0/2$, by restriction to the reduction followed by normalization. If $q_->1+k_0/2$, quotienting the anti-invariant Albanese by the abelian subvariety generated by these components gives a nonconstant map contracting $F_0$. Its image is a curve by the index theorem. The fibre of the Stein factorization here is $bF_0$ by connectedness and nefness.

The normal bundle of $F_0$ on $F_0$ has order $b$. Indeed normalize after extracting a $b$-th root of a local parameter on the base. The parameter is locally a unit times a $b$-th power of an equation of $F_0$, so the normalized covering is étale there. Its restriction to $F_0$ is the cyclic torsor of the normal bundle. The support of this fibre is connected by Stein factorization over the normal root disc, since the general fibre is connected. This proves the order assertion. Triviality of $\cO_{E_0}(E_0)$ implies $b\mid a$. Thus the general fibre has degree at most two, whereas the sign moves it and its genus is positive. This proves the bound.

For $q_-\ge2$ the bounds imply $(w-2)q_-\le8-\lceil w/2\rceil-l$, impossible for $w\ge5$. For $q_-=1$ the bound $m\le8-w$ suffices. Hence $K_SE=0$. The minimal canonical class is then zero numerically or proportional to the image of $E$ by the Hodge index theorem. Subsection~\ref{sec:all-signedq-sub5}, excludes Kodaira dimension one. Indeed the numerical inputs in the special case are $m\le2q_-+1$, $2w-6>0$, and, for the trivial action on the base, $8-2(w-4)\le6<w+4$. For $m=0$ the minimal canonical class is already numerically trivial by index. Since $p_g(S)>0$ and $q_->0$, the claim follows.
\end{proof}

\subsection{The special quartic quotient}

Let $n=3,\ w=4,\ g=3$, and let $U_0\subset\PP^3$ be the quartic image of $T$. The general plane section is a smooth plane quartic, so $U_0$ is normal. We have $m=l=q_-+1$, $K_TH_T=0$, $H_S^2=8$. If $p_g(T)>0$, then $H_T$ descends to the minimal model and its canonical class is numerically trivial by index. This model is K3, since a big generated divisor of square four on an abelian surface has only two sections. In particular $p=0$ in this case. If $p_g(T)=0$, then $\chi(\cO_S)=2-p-q_-\ge0$. Recall also that $U_0$ with rational singularities would imply $p_g(T)=1$ by adjunction.

\begin{lemma}\leavevmode\label{sur:quartic}%
\statementmark{3}{Lemma}{The special quartic}
In the special quartic case $S_0$ is abelian.
\end{lemma}
\begin{proof}
If the anti-invariant differentials have generic rank two, their wedges descend to $T$. The determinant estimate of Subsection~\ref{sec:all-signedq-sub3} gives $q_--1\le h^0(B_0,K_T|_{B_0})\le1$. Hence $q_-=2$, $p=0$, $p_g(S)=2$, $\chi(\cO_S)=1$. The surface has maximal Albanese dimension and is of general type. Indeed $\chi(\cO_S)=1$ excludes an abelian model, and in Kodaira dimension one the positive Euler characteristic forces all one-forms to come from the elliptic fibration base. The Severi inequality gives $K_{S_0}^2\ge4$, so $K_SH_S=6$ and index give $K_{S_0}^2=4$, with no positive blowup multiplicity. In fact such a blowup would give degree at most five against a class of square at least nine on the minimal surface. Work on $S_0$. For every irreducible $H_S$-null curve $D$ one has $-D^2\ge2(K_SD)^2$ by index on the span of $H_S,K_S$, so adjunction gives a rational curve. The wedge of the two anti-invariant forms is supported on the null and fixed curves, since $K_TH_T=0$. All these curves are contracted by the Albanese map, the fixed ones because inversion up to translation has finite fixed set. This contradicts $K_{S_0}^2=4$ by index.

In rank one use again $m\ge3(h_0-1)$. If $q_-\ge2$ then $q_-=h_0=2$ and the fibre degree is three. The general fibre is elliptic by the birational plane cubic system. The elliptic canonical bundle formula gives $\chi(\cO_S)=0$, no multiple fibres and no positive blowup multiplicities. There are no singular fibres by the Euler number. This elliptic bundle has a finite étale product cover, since the $j$-invariant is constant and a relative ample bundle reduces the structure group to automorphisms preserving a positive-degree polarization line bundle. On the product any effective curve has nonnegative square by translations on the elliptic factor. Thus there are no contractions on $S_0$, and $U_0$, a finite involution quotient, has rational singularities. But $p=0$, since otherwise $p_g(T)>0$ and the quotient would have irregularity zero. Hence $p_g(T)=0$, a contradiction.

It remains to consider $q_-=1$. In general type, Debarre's inequality and $K_SH_S=4$ give $p_g(S)=1$, $K_{S_0}^2=2$ and $H_S\equiv2K_S$ on the minimal model, with no positive blowup multiplicities. Contraction there gives only rational double points. Their finite quotient has rational singularities, contradicting $p_g(T)=0$.

Suppose now $S_0$ is elliptic. Write $F$ for a general fibre, $a=H_SF$, and $\chi_0=\chi(\cO_S)$. For $\chi_0=0$, the case $p_g(T)>0$ is impossible by the preceding invariants. Hence $p=q_-=1$. If all differentials came from the base of genus two, the canonical degree would be at least six. Otherwise the product description in Subsection~\ref{sec:all-signedq-sub5} gives base genus one and at least two multiple fibres. If the base action is trivial, $a$ is even and $a=2$ would give a ruling of degree one on the quotient, hence $g=p=1$. If it is nontrivial, $a\ge3$. At $a=3$ each multiple has order three and reduced degree one, requiring a further positive blowup by the degree-one obstruction of Subsection~\ref{sec:all-signedq-sub5}. This exceeds the canonical degree four. Thus $a=4$, with two double fibres and no positive blowup multiplicities. The finite product cover in the same argument excludes negative curves on $S_0$, again giving rational singularities of $U_0$.

For $\chi_0>0$ all one-forms come from the elliptic fibration base $Z$. Thus $g(Z)\ge1$, and the nonzero anti-invariant form forces nontrivial action on $Z$, so $a\ge3$. The canonical degree satisfies $4\ge a(2g(Z)-2+\chi_0)$, giving $g(Z)=1$. Hence $p=0,\ \chi_0=p_g(S)=1,\ a=3$ or 4, and there are no multiple fibres. We exclude the two possibilities separately below.

Write $H_0$ for the transform of $H_S$ on $S_0$. Assume first $a=3$. Then $H_0$ has square nine and the four given sections, spanning $W'$, have one simple base point $x$. Indeed there is just one unit of positive multiplicity. The exceptional line maps isomorphically to a line, so is pointwise fixed. Thus $x$ is isolated in the fixed locus on $S_0$.

Let $\pi:S_0\to Z$ be the elliptic fibration. On every scheme fibre $F$ the line bundle $D=\cO_F(H_0)$ has degree three and a section nonzero at each generic point, by the base locus calculation. We have $h^0(\cO_F)=1,\ \omega_F\simeq\cO_F$ by the elliptic bundle formula and base change. Thus $H^1(D^j)=0$ for $j>0$, since $D^{-j}$ injects into $\cO_F$ with nonempty zero scheme. The complete system of $D$ is generated. Indeed let $P_0$ be the Cartier zero scheme of the chosen section. The image of restriction to $D|_{P_0}$ is the kernel of trace on $\omega_{P_0}$ by adjunction and duality. The trace is nonzero on each local socle. A base point would make the kernel the hyperplane of sections vanishing at that point, which contains a nonzero socle on which trace is nonzero, since the length is three.

The section ring of $D$ is generated in degree one. Choose a generating pencil $s_0,t_0$ and a complementary section $u_0$. For the sequence
\[
 0\longrightarrow D^{-1}\xrightarrow{(-t_0,s_0)}
 \cO_F^2\xrightarrow{(s_0,t_0)}D\longrightarrow0
\]
the connecting map $\partial:H^0(D)\to H^1(D^{-1})$ has kernel the pencil. Its image is the kernel of multiplication by $(-t_0,s_0)$ in degree one. By Serre duality and $\omega_F\simeq\cO_F$ this is the annihilator of the pencil in $H^0(D)^\vee$. It follows that $\partial(u_0^2)=u_0\partial u_0\ne0$ in the sequence tensored with $D$, since $u_0$ is complementary to the pencil. This proves surjectivity of multiplication in degree two. For $j\ge2$ tensor the pencil sequence by $D^j$. Vanishing of $H^1(D^{j-1})$ gives surjectivity of multiplication by the pencil onto $H^0(D^{j+1})$.

The bundle $\pi_*\cO_{S_0}(H_0)$ has rank three, commutes with base change and has degree four by Riemann--Roch. Evaluation from $W'\otimes\cO_Z$ has generic rank three by the birational cubic system. It has smaller rank at $\pi(x)$ by generation of $D$. The base involution has four fixed points. At the other three fixed fibres the odd degree forces at least one pointwise fixed component of positive degree, since exchanged components and invariant nonfixed curves contribute even degrees. The total fixed degree is four, including the exceptional line. Hence each of these three fibres has reduced fixed degree exactly one.

Evaluation has rank less than three there too. Otherwise the whole section ring is fixed by normal generation. The sign would be trivial on the scheme fibre away from the components of degree zero and their inverse images under the contraction. Indeed the Proj of the complete section ring is the Stein factor of the generated morphism, agreeing with the fibre on its finite open. Every component of positive degree would be pointwise fixed. A component of higher multiplicity would retain its conormal line at the generic point in the scheme fibre, on which the involution acts by minus one, a contradiction. This gives fixed degree three. Thus all maximal minors vanish at four points of $Z$. As sections of one line bundle of degree four, they are proportional. The generic kernel line in $W'$ is constant, impossible for sections on the surface.

Finally assume $a=4$. Work on $S_0$, since there are no positive blowup multiplicities. Then $K_{S_0}=\pi^*L$ for a line bundle of degree one on $Z$. For a horizontal null curve $P_0$ of degree $d_0=FP_0$, the index theorem on the span of $F,H_0$ and adjunction give
$d_0^2/2\le -P_0^2\le d_0$.
Hence $d_0\in\{1,2\}$, $P_0^2=-d_0$, and $P_0$ is smooth elliptic. At degree two equality gives $P_0\equiv H_0/2-F$, with no other horizontal null curve and no vertical null curve meeting it. For a sum $Y$ of $j$ distinct such sections the same index bound gives $j^2/2\le-Y^2\le j$, so $j\le2$. Equality for $j=2$ forces disjointness and $Y\equiv H_0/2-F$. The two sections cannot be exchanged. In fact every fixed curve is vertical and would miss both of them, so would have degree zero, whereas $2l=4$. Thus each horizontal null curve is invariant with anti-invariant $H^1(\cO_{P_0})$. A vertical null curve $D$ has square $-2$. If it meets a section $P_0$, applying index to $P_0+D/2$ gives $P_0D=1$ and equality, so the connected pair meets no further null curve.

For an isolated horizontal null curve, formal functions and the positive conormal degree show that the contraction has anti-invariant first higher direct image of the structure sheaf. For a pair put $Z_0=2P_0+D$. To pass from $jZ_0$ to $(j+1)Z_0$ add $P_0,D,P_0$ in order. The successive kernel sheaves on the added curves have degrees $j,-1,j$, so their first cohomology vanishes for $j\ge1$. At $j=0$ the first term contributes $H^1(\cO_{P_0})$, and the last term contributes only if $\cO_{P_0}(-P_0-D)$ is trivial. By adjunction this means $L=\cO_Z(z)$ for $z=\pi(P_0\cap D)$. The anti-invariant two-form then vanishes simply along the local fibre through $P_0\cap D$. The sign on the tangent to the section is negative, so comparison with the simple zero gives determinant $+1$ and normal eigenvalue $-1$ there. The trivial bundle $\cO_{P_0}(-P_0-D)$ therefore has trivial linearization. Its first cohomology is again anti-invariant. Formal functions and exactness of invariants give a rational quotient singularity also for this pair. The other contractions, of vertical null curves, are rational double points. Thus $U_0$ has rational singularities, contradicting $p_g(T)=0$. This proves the lemma.
\end{proof}

\subsection{The systems on an abelian surface}

Write $S_0=(E_+\times E_-)/F$, with $E_\pm$ the elliptic eigencurves of the linear part of the sign and $F$ a graph of order $k_0=1,2,4$ in their two-torsion. The system on $S_0$ pulls back to $N_b\boxtimes M_a$, the subscripts denoting the degrees. Indeed its mixed part is anti-invariant. One has $p=q_-=1,\ b\ge3$ by birationality on a general translate of $E_+$. We first record the details for a free sign in dimension six.

\begin{lemma}\leavevmode\label{sur:free}%
\statementmark{3}{Lemma}{The linear system on the quotient}
Suppose $n=3$ and the sign is free on $S_0$. Then $m=0,\ k_0=2,\ a=b=4$. The system on the quotient of $S_0$ has rank two off a finite set and rank at least one everywhere.
\end{lemma}
\begin{proof}
Since $l=0$, the special quartic case does not occur. A special restriction with $m>0,\ w\ge5$ is excluded by the argument of Subsection~\ref{sec:all-signedq-sub6}, using the isotropic divisor from Lemma~\ref{sur:minimum}. Indeed its elliptic translates would map two-to-one to lines, forcing fixed points. Otherwise $m\le1$. If $m=1$, two exchanged simple centres occur and $w=7$. In this case and for $m=0,\ w=8$ the minimal quotient line bundle has square eight.

After a translation the sign lifts to $(z,u)\mapsto(z+t_0,-u)$, with $t_0\in E_+[2]$ outside the projection of $F$. Thus $k_0\le2,\ b\ge4$ is even, and $a\ge3$ by birationality on the other translates. Since $ab=8k_0$, we get $k_0=2,\ a=b=4$. Write $(e,f_0)$ for the gluing pair. On the first elliptic curve the translations generated by $e,t_0$ have commuting lifts on $N_4$, by the Weil pairing. The lifts on the second factor therefore commute as well. Rescale them compatibly to have square one. The sections of $N_4$ give the regular representation by descent to the isogeny quotient, with eigensections $a_i$ for the four characters. Their zeros are disjoint simple four-point orbits, by independence and degree. The invariant system before imposing centres has dimension four. It has no base point. Indeed at most one $a_i$ vanishes at any first coordinate, so a base point would force the second coordinate evaluation to be supported on a single character. The translation by $f_0$ would fix a point in the degree-four elliptic embedding. This also proves $m=0$.

Reflection about any zero of $a_i$ preserves all the eigendivisors, since any two zeros of these sections differ by a four-torsion point, by the common divisor sum. It acts on $a_i$ by the opposite sign from the other three, by the simple zero. If $M_4$ has divisor sum zero, inversion has eigenspace dimensions three and one by the elliptic functions of pole order at most four. Pair the exceptional eigensection with $a_i$. The product of inversion with the reflection just constructed acts projectively trivially on the invariant system and does not belong to the deck group. This contradicts birationality.

Otherwise the divisor sum is a nonzero two-torsion point. Inversion and $u\mapsto f_0-u$ have trace zero. Indeed translating the origin to a fixed point leaves the sum unchanged. For either involution a section of a given sign has fixed vanishing parities at the four fixed points. Exactly two are odd, since zero or four would give divisor sum zero by pairing the other zeros. Removing the two forced zeros gives the pullback of a degree-one system on the quotient line. Translation by $f_0$ also has trace zero, so the four characters occur once. Denote the eigensections paired with $a_i$ by $b_i$. Each has four simple zeros. A free four-point orbit has sum zero, and a doubled two-point orbit does also, so the zeros form two distinct orbits with stabilizer of order two. At each such point exactly two $b_i$ vanish, by the stabilizer character.

The map $[a_i(z)b_i(u)]_i$ has rank at least one everywhere. If all $a_i$ are nonzero the second variable gives an embedding. Otherwise the derivative in the vanishing coordinate is nonzero or a second vanishing $b_j$ gives a nonzero derivative. On $a_i=0$ the first variable gives a transverse derivative generically and the other $b_j$ have varying ratios. On $b_i=b_j=0$ the second variable supplies the transverse derivative and the remaining $a_k$ have varying ratio. Off these curves the rank drops precisely where the two logarithmic derivative maps
\[
 z\longmapsto [a_i'/a_i]_i,\qquad u\longmapsto[b_i'/b_i]_i
 \quad\text{in }\PP\bigl(\CC^4/\CC(1,1,1,1)\bigr)
\]
agree. Derivatives use translation-invariant coordinates with arbitrary common trivializations. The first map has pullback degree at most sixteen, since multiplying the logarithmic derivatives by their common pole divisor gives sections of a line bundle of degree sixteen. The map factors through $E_+[2]$ and a reflection. Indeed each eigensection changes by a scalar under the chosen lifts, the change of trivialization adds a common logarithmic derivative and the reflection reverses the chosen parameter. Hence the degree onto the image is at least eight. The image has degree at most two and at the simple zeros contains the four coordinate projections $[e_i]$, no three collinear. It is a smooth conic. The second map passes through $[e_i+e_j]$ for each simultaneous zero, off this conic by the secant through $[e_i],[e_j]$. It is nonconstant by the two distinct character partitions for the two nontranslation stabilizers. Thus equality holds at most at finitely many pairs, as required.
\end{proof}

\begin{lemma}\leavevmode\label{sur:noblow}%
\statementmark{3}{Lemma}{The case of fixed curves}
In the presence of fixed curves on $S_0$ we have $m=0$.
\end{lemma}
\begin{proof}
Use a fixed origin. By Subsection~\ref{sec:all-signedq-sub6}, $a=2c_0$, since the linearization must be trivial along the fixed curves, and $M_a$ descends from $\cO_{\PP^1}(c_0)$. Write $s=b/k_0$. For $n\ge4$ the assertion is proved there by independence of the imposed jets. Assume $n=3$ and $m>0$. Then $m+l=8-w$. If $H_T|_{B_0}$ is nonspecial, the proof of Lemma~\ref{sur:minimum} gives $m\le q_-=1$. If it is special and $w\ge5$, the isotropic curve argument gives $l\ge w$, contrary to $m+l=8-w$. For $w=4$ and special restriction one has $g=3$, hence $l=2$ and $m=2$. Thus $m=1$ or $m=2$, with $w=4$ in the latter case.

Write $b_i$ for the positive blowup multiplicities. The degree on the fixed curves before blowing up is $4s$, and one centre changes it by at most $b_i$. From the square and the dimension of the original invariant system we get
\[
 \sum b_i=2m,\quad 4c_0s=2w+\sum b_i^2,\quad
 |4s-2l|\le2m,\quad (c_0+1)s\ge4.
\]
For $k_0>1$, $b$ is even, and $c_0\equiv b/2\bmod2$ for $k_0=4$, by the commutators in Subsection~\ref{sec:all-signedq-sub6}. We can omit $w=2$, since the smooth quadric has $p=0$. To enumerate the possibilities, use $l=8-w-m$, hence
\[
 3\le w\le8-m,\qquad
 \max\{3,k_0(l-m)/2\}\le b\le k_0(l+m)/2 .
\]
For each partition of $2m$, retain only the positive integral values $c_0=k_0(2w+\sum b_i^2)/(4b)$ satisfying the dimension and parity conditions above. This gives
\[
\begin{array}{c|c|c|l}
 m&w&(b_i)&(k_0,b,c_0)\\ \hline
 1&3&(1,1)&(2,4,1)\\
 1&3&(2)&(4,10,1)\\
 1&6&(2)&(4,4,4)\\
 2&4&(4)&(2,4,3),\ (4,4,6)\\
 2&4&(3,1)&(4,6,3)\\
 2&4&(2,2)&(2,4,2),\ (4,4,4),\ (4,8,2)
\end{array}
\]
For $m=1$, the first row gives a generated four-dimensional system by interpolation on the elliptic orbit. A simple centre is impossible. In the next two rows the double centre is fixed. Its value and tangential derivative are independent conditions on a five-dimensional space. For $b=10$ interpolate first jets along a four-point elliptic orbit and average. For $c_0=4$ interpolate values at the four projective directions to get full restriction on the fixed elliptic curve.

Let $m=2$. At $(4,4,6)$ a single fixed centre would lower the fixed degree, already four. At $(4,6,3)$ the triple centre is fixed and imposes three conditions by the full restriction on the elliptic curve, leaving at most three sections. At $(4,4,4)$ a fixed double centre is impossible as before. For an exchanged pair of double centres the map of the original five-dimensional invariant system would have rank zero there, excluded by the evaluation calculation for $k_0=4,\ b=4,\ c_0\ge4$ in Subsection~\ref{sec:all-signedq-sub7}.

In the remaining cases $s=2$, so all four units of multiplicity lower the fixed degree. Every centre is on the strict transform of an original fixed curve. At $(2,4,3)$ interpolate value and first derivative at both projective directions. The elliptic jet of length four imposes at least three conditions by Riemann--Roch. The projective derivative is the quadratic coefficient in the normal parameter upstairs. It imposes two further independent conditions by elliptic jet evaluation of length two. This leaves at most three of the eight sections.

For two double centres the dimension before conditions is six. At $(2,4,2)$ the two original fixed curves have degree four each, and positive residual degree must be at least three by normality of $U_0$ and birationality on each uncontracted elliptic curve. Thus both centres are on the same component. Full restriction to the component shows that the length-four condition imposes at least three independent linear conditions, also for an infinitely near centre. At $(4,8,2)$ restriction to the fixed elliptic curve is injective by interpolation, since a projective quadratic vanishing at four directions is zero. Evaluation of the restricted space on any four-point orbit has rank at most three, again by the quadratic degree. Therefore this space cannot contain the whole four-dimensional elliptic space vanishing at the prescribed length-four divisor. After removing the divisor the latter system has degree four, with surjective evaluation on a general four-point orbit by Riemann--Roch. This again gives at least three independent conditions, proving the lemma.
\end{proof}

\begin{proposition}\leavevmode\label{sur:regular}%
\statementmark{3}{Proposition}{Vanishing of the anti-invariant irregularity}
For a signed rank-one frame as above with $\delta\ne0$, one has $q_-=0$ unless $n=3$ and the quotient image is a cone.
\end{proposition}
\begin{proof}
Suppose $q_->0$, excluding cone images for $n=3$. By Lemmas~\ref{sur:minimum} and~\ref{sur:quartic}, the minimal model $S_0$ is abelian. Lemmas~\ref{sur:free} and~\ref{sur:noblow} and Subsection~\ref{sec:all-signedq-sub6} give $m=0$. Put $V_C=\ker(H_1(C,\ZZ)\to H_1(S_0,\ZZ))$, let $J_C$ be the curve intersection, and write $M_0=(1-\tau)V_C$.

For a free sign, the immersion estimates in Lemma~\ref{sur:free} and Subsection~\ref{sec:all-signedq-sub10}, leave only ordinary surface tangencies, each lifting to two exchanged nodes. There is just one discriminant prime, since the monodromy is nontrivial. Scale the rational identification from Lemma~\ref{sur:inc} to send a primitive tangent period to $\eta-\tau\eta$ for one neck $\eta$. The transvection formula gives $\lambda=(s_t/2)J_C$, where $s_t$ is the weight. Van Kampen on a pencil and generation by the primitive periods give $\Lambda=M_0$, also before knowing $m_t=1$.

The form $J_C/2$ on $H_1(C,\ZZ)^-$ is unimodular for an étale double cover. The primitive orthogonal $V_C^-$ of the constant anti-invariant plane has at least $n-1$ unit elementary divisors by unimodular gluing. The index of $M_0$ in $V_C^-$ is at most $2/k_0$ by \eqref{eq:all-signedq-11} of Section~\ref{sec:all-signedq}. Passing to an index-two sublattice loses at most one unit pair modulo two. Thus $J_C/2$ is primitive on $M_0$ and $s_t=1$. All primitive generators are conjugate, so $g_t=1$ by primitivity of $\lambda$, proving $m_t=1$. The horizontal-curve construction in the last two paragraphs of Subsection~\ref{sec:all-signedq-sub10} now contradicts Lemma~\ref{geo:joint}. Its hypotheses are $a\ge4,\ b\ge4$, or $a=3,\ k_0=1,\ b\ge4$, and the index bound just used. In particular it covers $a=b=4,\ k_0=2$ in dimension six. In the construction the nodes are in disjoint balls, hence the axes are fixed by the local group. The half sums of crossing axes on the horizontal components cannot be integral combinations, by the boundary relations on the normalization.

Now suppose the sign has fixed curves. Then
\[
 n+1=(c_0+1)s,\qquad w=2c_0s,\qquad l=2s,\qquad
 g=1+(c_0-1)s,\qquad s=b/k_0.
\]
The quotient and branch immersion estimates of Subsection~\ref{sec:all-signedq-sub7} apply. For $n=3$ the equation $(c_0+1)s=4$ with the commutator parity leaves only $k_0=2,\ b=4,\ c_0=1$. The sections of the quotient are pairs of sections of distinct degree-two elliptic lines on the elliptic base. Each pair with one simple common zero gives a fibre plus a residual section, transverse since the two residual degree-one lines have different zeros. The two ramification sets of the degree-two pencils are disjoint, since their line bundles differ. In particular the map on the quotient is immersive away from finitely many points and has no rank-zero point. Restriction to each fixed elliptic curve gives the complete degree-four system, and the two images are different by separation of base points by the pair of pencils and separation on the ruling. Thus in all dimensions there are just surface and branch tangencies, with degrees $(6c_0-4)s$ and $2b$ respectively, the latter for each branch component.

A surface tangent arc on two coordinates and a branch arc on one of them pair with absolute value $\sqrt{2s_ts_b}$. Here $s_b$ is the branch weight. Their ends are disjoint, so the intersection is divisible by both $g_t$ and $g_b$ by the interior intersection formula of Section~\ref{ch:angular}. Consequently
\[
 r_b=\sqrt{2s_b/s_t}\in\{1,2\},\qquad m_t\mid r_b,\qquad m_b\mid 2/r_b .
\]
As in the free case normalize the ordinary period to $\eta-\tau\eta$. The form is again $(s_t/2)J_C$ and the branch period is $r_b\gamma$ for a branch circle $\gamma$. For $m_b>1$ one has $r_b=1,\ m_b=2$ and $J_C(\gamma,\Lambda)=2\ZZ$. A transported branch arc on the same elliptic component sharing one endpoint pairs oddly with $\gamma$, by the endpoint pairing of Subsection~\ref{sec:all-signedq-sub8}. Such an arc exists since $b\ge3$ and the component is embedded. Hence $m_b=1$.

If $m_t>1$, then $m_t=2$ and all $r_b=2$. For $c_0>1$ the surface tangent prime has degree $(6c_0-4)s>w+1$, contrary to Proposition~\ref{ang:end}. Let $c_0=1$. The two exchanged nodes at the surface tangency give homologous circles up to sign, and all invariant curve homology is constant. Thus $\Lambda=2V_C$ by primitive generation. The restriction of $J_C$ to $V_C$ has volume $H_S^2/2=2s=n+1$ by Lefschetz and unimodular gluing, hence is primitive since $2^n>n+1$. Consequently $2s_t=1$ and, dividing coordinates by two, the polarized variation is $(V_C,J_C)$.

To apply Lemma~\ref{sur:unit} to the subsystem on the abelian surface, we need a hyperbolic plane orthogonal to $H_S$ and the divisorial components. These classes are in the rational span of the two elliptic axes, since a reducible member consists of a vertical elliptic fibre and the residual curve. To find the plane, take the first elliptic axis as $e_1$ in an integral splitting $H^2(S_0,\ZZ)=U_1\perp U^2$, using its primitivity. Write the other as $a_1e_1+k_0 f_1+u$ with $u\in U^2$. In the model of $U^2$ by two-by-two matrices of square twice the determinant, use integral row and column operations of total determinant one to make $u$ diagonal. The off-diagonal matrices give the required plane. Thus $\mu=1$ by the lemma. This contradicts the required integral ruling degree $\mu s_t=1/2$.

We verify the hypotheses of the lattice and simultaneous nodal arguments of Subsections~\ref{sec:all-signedq-sub8}--\ref{sec:all-signedq-sub9}. The primitive weights have gcd one, so either $s_t=1$ with every $r_b=2$, or $s_t=2$ with some $r_b=1$. For $I=\{b:r_b=1\}$, the integral lattice is $M_0$ enlarged by the circles of types in $I$, by generation and the pencil as in \eqref{eq:all-signedq-7} there. The denominator test \eqref{eq:all-signedq-9} there holds by the same argument, since $|\det H|=|\det W_0|/|\det L|$ by Proposition~\ref{per:saturation}, and Lemma~\ref{per:disc} gives the identical parabolic determinant for integral fibres. The split fixed space is $H^2(S_0,\QQ)^-$ since no anti-invariant vertical components occur. The exclusions in Subsection~\ref{sec:all-signedq-sub8} and the nodal constructions in Subsection~\ref{sec:all-signedq-sub9} therefore apply for $n\ge4$, with Lemma~\ref{geo:joint} supplying simultaneous saturation. In each construction the only local variations are commuting twists in disjoint necks, so all axes are fixed by the local monodromy, as required.

For $n=3,\ k_0=2,\ b=4,\ c_0=1$, the case $s_t=1$ gives $M_0=2V_C$ and an imprimitive polarization. If both $r_b=1$, take the fibre and residual section at a general common zero of the two degree-two sections. Each has connected inverse image by branching. The fibre has two endpoints on each branch component. Thus half the sole crossing axis belongs to the lattice by \eqref{eq:all-signedq-7} and \eqref{eq:all-signedq-10} in Section~\ref{sec:all-signedq}, impossible.

In the mixed case on $E_+\times\PP^1$ prescribe the square of a section of a degree-two square root of $N_4$ at one direction of the component with $r_b=2$, and its translate at the other. Translation by the nonzero gluing point preserves the square root and acts by a nontrivial involution on its pencil. In eigencoordinates the two sections are proportional to $A s_0+B t_0$ and $A s_0-B t_0$. For general $A,B$ they have disjoint simple zeros. The resulting graph has two ordinary contacts on the specified component. Each other restriction is a linear combination with both coefficients nonzero of the two squares. This factors into distinct linear forms in $A s_0,B t_0$, each with simple zeros for general $A,B$. If a factor is an eigensection, its invariant divisor is reduced because the translation is free. Thus the normalization upstairs is connected by the remaining branch points. The sum of the two contact circles is in the lattice, its endpoints being complementary to all four points of the other component. This contradicts simultaneous saturation of the two independent doubled axes.
\end{proof}

\subsection{Signed K3 surfaces and ordinary tangencies}

For the rest of this section suppose $\delta\ne0$. When $q_-=0$ the minimal surface is K3 and the hyperplane bundle descends to it by Section~\ref{sec:all-signed}. The argument uses the distinctness of evaluation values after any fixed multiplication. Indeed two labels with equal values after multiplication would have difference of zero parabolic class by continuation on the incidence, contrary to distinctness in $W$. Thus the hyperelliptic exceptions of that argument are excluded also here. In particular
\[
 m=0,\qquad w=n+g-1,\qquad l=2n-w .
\]
Write $S_0$ for the normal K3 model obtained by contracting the $H_S$-null curves, and $T_0=S_0/\tau$. The finite morphism of $T_0$ to its projective image is birational. Put $\Gamma=H_1(C,\ZZ)^-$, $M=(1-\tau)H_1(C,\ZZ)$,
and denote the intersection on the curve by $J_C$.

Suppose $w\ge3$ and the general surface tangency gives one ordinary node downstairs, with two exchanged nodes upstairs acting nontrivially on the anti-invariants. Denote its prime by $D_t$, with degree $d_t$, weight $y=s_t$ and component number $m_t$. In signed coordinates of square $y$ for the positive form, its arcs have the form $e_i\pm e_j$. They generate $D_w$. Indeed the transposition graph on the positions is connected by irreducibility of the incidence and generation by simple tangencies on a general hyperplane section. After changing signs on a spanning tree we have all differences, and some sum occurs since the orbit spans $W$. Scale the rational comparison of Lemma~\ref{sur:inc} to send the primitive surface period to $a_t=\eta-\tau\eta$, where $\eta$ is one neck. We have $\lambda=(y/2)J_C$, $J_C(a_t,\Lambda)=2m_t\ZZ$.
At an ordinary branch tangency the same incident arc pairing as in Proposition~\ref{sur:regular} gives $r_b=\sqrt{2s_b/y}\in\{1,2\}$, $m_t\mid r_b,\ m_b\mid2/r_b$. The corresponding primitive period is $r_b\delta_b$, with $\delta_b$ the branch circle.

\begin{lemma}\leavevmode\label{sur:ruling}%
\statementmark{3}{Lemma}{The tangent component and ruled surfaces}
If $m_t>1$, then $m_t=2$. Either $3\le d_t\le4,\ w\in\{3,4\}$, or the image of $T_0$ is covered by lines.
\end{lemma}
\begin{proof}
By Proposition~\ref{ang:end} the only other case has $d_t=w\ge5$ and the cover of positions is the cover of the punctures in $D_t$. The coordinate system for $D_w$ is unique here up to signed permutation. Fix a general $p_0\in D_t$. The projective space of lines through $p_0$ maps rationally to the hyperplane section of the position surface comprising hyperplanes through $p_0$. This map is nonconstant, since a fixed hyperplane cannot contain a general line through $p_0$. Its graph is dense in the incidence of directions contained in a member of the image curve, by equality of dimensions and irreducibility. Thus a general direction lies in just one such member, by the birational identification of the two covers over line space. The image curve has degree one. These lines cover the position surface as $p_0$ varies, by dominance of the original incidence.
\end{proof}

\subsection{The free K3 involution}\label{sur:enriques}

Assume the minimal K3 involution is free, so $T$ can be taken Enriques and $w=2n$. Every contracted tree splits upstairs. The induced cover of the normal models is étale.

\begin{lemma}\leavevmode\label{sur:Enrimm}%
\statementmark{3}{Lemma}{The linear system on the Enriques quotient}
The differential of $|H_T|$ has rank two outside the contracted curves and a finite set.
\end{lemma}
\begin{proof}
For $n\ge4$ this is the immersion assertion of Section~\ref{sec:all-enriques}. For $n=3$ use the same length-two tangent scheme $Z$ at a very general point of an uncontracted curve and the Serre bundle $F$ with $\det F=H_T-K_T,\ c_2(F)=2$. If $F$ is not stable for the slope there, the destabilizing divisor has $a=H_TE\le3,\ a-2\le E^2\le a^2/6$. Evenness excludes $a=3$ and the degree-one and degree-two arguments there apply verbatim.

Suppose $F$ is stable. Since $\chi(\End F)=2$, duality and stability give $F\simeq F(K_T)$. Rescale this isomorphism to have square one under the canonical identification. It defines a module over $\cO_T\oplus K_T$. Thus $F=\pi_*L$ for a line bundle on the étale K3 cover $\pi:S\to T$. We have $\pi^*F=L\oplus\tau^*L$, and with $D=L-\tau^*L$ one obtains
\[
 H_S=L+\tau^*L,\qquad L\cdot\tau^*L=4,\qquad
 L^2=2,\qquad D^2=-4,\qquad DH_S=0 .
\]
Both components of the pulled-back section are nonzero. If $H_SR=0$ for an irreducible curve $R$, then $LR=0$. Otherwise the component of negative degree vanishes on $R$ and the other has a zero there, contrary to the location of $Z$. If $LR<0$ and $x=H_SR\ge1$, then $R^2=-2$ by effectivity and adjunction. Index gives $x+2\le |DR|\le2\sqrt{2+x^2/12}$, impossible. Thus $L$ is nef and big, with three sections.

By the K3 linear system theorem of Saint-Donat, in the presence of a fixed component one has $|L|=2|E|+R$ with an elliptic pencil and a smooth rational curve $R$ satisfying $ER=1$. Freeness gives $R\ne\tau R$. The equality $L\cdot\tau^*L=4$ gives $E\cdot\tau^*E=0$, since intersection one would give a degree-one pencil on an elliptic curve. Thus $|\tau^* E|=|E|$, $R\cdot\tau R=0$, and $H_SR=2$. The pullback of $\det F$ has negative swap linearization on $L\otimes\tau^*L$, so $H_S=\pi^*(\det F\otimes K_T)$ has positive swap. The symmetric products of sections with their translates belong to the four-dimensional invariant system. They vanish on $R$ and span at least three dimensions, by diagonalizing the involution on the pencil base and squaring the three degree-two monomials after removing the fixed parts. This leaves at most one independent restriction to $R$, impossible by generation and positive degree.

Otherwise $|L|$ gives a double plane $x:S\to\PP^2$. Put $z=x\circ\tau$. There are at least two independent symmetric bilinear relations $x^t A z=x^t B z=0$ by the invariant dimension. If the two points over a general $x$ have distinct images under $z$, then $Ax,Bx$ are everywhere proportional. Two such linear maps are proportional or have a common one-dimensional image, the latter again implying proportionality by symmetry. Hence $z=P(x)$ for a rational plane map. Its coprime triple has degree two by restriction to a general line avoiding the base locus and $L\cdot\tau^*L=4$. The space of linear syzygies has dimension at most two. Indeed independent linear syzygies are generically independent, since otherwise cancellation of common factors gives a constant syzygy, contradicting dominance. Their cross product is a constant multiple of $P$ by degree and coprimality. Cross products with a third syzygy then express it as a constant combination. The symmetric products consequently have rank four and span the invariant system. This makes that system factor generically through $x$, impossible as its general fibres are the orbits of $\tau$ whereas $L\ne\tau^*L$.
\end{proof}

\begin{proposition}\leavevmode\label{sur:Enr}%
\statementmark{3}{Proposition}{Exclusion of a free involution}
The minimal K3 involution is not free.
\end{proposition}
\begin{proof}
By Lemma~\ref{sur:Enrimm}, the local geometry and monodromy calculation of Section~\ref{sec:all-enriques} applies. The ordinary tangent member is integral and so is its pullback. The remaining primes are point hyperplanes, with exchanged node or cusp germs and local surface singularities of type $A_{M_i-1}$, allowing $M_i=1$ at a smooth point. The tangent prime is geometrically integral by Lemma~\ref{sur:ruling} and nonruledness. The point primes are geometrically integral by Lemmas~\ref{sur:reduced} and~\ref{ang:local}. Indeed the translation part at each meridian of their ordinary open vanishes, so transitivity on components and simple connectivity of the hyperplane leave only one.

Now $M=\Gamma$ and $J_C/2$ is unimodular there. We detail the integral input to Section~\ref{sec:all-enriques}. One can first displace a pencil as in Lemma~\ref{sur:point} on $(\Lambda+\Gamma)/\Gamma$, using the entire local moving group at a cusp. At the other point meridians the local spaces are supported in disjoint Milnor balls by reducedness. At ordinary tangencies the shifts on $\Lambda$ are integral multiples of $a_t$. Thus all classes of local moving periods are invariant by the product relation and generation on a general pencil. Each such moving group is the meridian image on $\Lambda$ by integral divisorial saturation, so $\Lambda\subset\Gamma$. Primitivity gives $y=1$. The second displacement, on $\Gamma/\Lambda$, is exactly that of Section~\ref{sec:all-enriques}, giving $\Lambda\cap V_i=(T_i-1)\Gamma$ for the integral local vanishing group $V_i\subset\Gamma$.

Consequently the smooth-locus cover and all local orders are those of Section~\ref{sec:all-enriques}. Its deck group is $\Gamma/\Lambda$ of order $d$, with a free lift of the sign acting by inversion. The kernel computation there gives $k=d$, since all geometric divisorial fibres are integral. By the incidence formula $r=14-\sum_i(M_i-1)$, and by the local weights and determinant we have
\[
 12h=6n+12,\qquad
 12t=6n+12-\sum_i(M_i-1/M_i),\qquad
 |\det H|\le4d^2/\prod_i M_i .
\]
Here the sums run over singular points downstairs. To check the index argument in Section~\ref{sec:all-enriques}, use $D_w\subset W_0\subset J\subset D_w^*$, $x\in D_w^*$. Since $w=2n$, we have $2x\in D_w\subset J^\vee$ and $2x\cdot x\in\ZZ$, with the Euclidean dot product. Indeed the entries of $x$ are either all integral or all half-integral. All geometric component numbers are one, so $L$ is integral by the local pairing of Lemma~\ref{per:disc} and multiplicity two is allowed. Proposition~\ref{per:formula} gives
\[
 P_X\bigl(2h-2x\cdot x+q(v)/2+2\ZZ\bigr)\subset\ZZ
 \qquad\text{for every }v\in H .
\]
Thus the initial point for $v=0$ is integral, the reflected offset changes by an integer and all differences of progressions are unchanged. This suffices throughout the K3 and abelian cover tests of Section~\ref{sec:all-enriques} for $n\ge4$, including the denominator check at $n=4$. In the last grid construction the two independent axes have nonprimitive span by equality of the two local labels. Lemma~\ref{geo:joint} applies since the member has just the specified nodal pairs with disjoint Milnor balls.

For $n=3$ the Euler number of the smooth covering surface is $d(24-2\sum_i(M_i-1/M_i))$. If the covering surface is K3, $2t=3+2/d$. An odd prime dividing $d$ is excluded by the interpolation inequality of Section~\ref{sec:all-ineq} applied to the displayed progression and its reflection, whose difference has valuation $-v_p(d)$. For $a=v_2(d)\ge2$ the same test gives $a\ge2(a-1)$, so $d=1,2,4$. The first two give $120dt^3=1875,1920$ respectively, below $2488-8N$ since $N\le30$. The third gives a noninteger. All contradict Lemma~\ref{gn:RR}.

For an abelian covering surface $t=3/2$. The free-coset argument of Section~\ref{sec:all-enriques} uses only the action on an abelian surface. It leaves $d=2,4,8$, the first two again excluded by the lower bound. At $d=8$ that argument gives $S_0=(E\times E')/\{\pm1\}$, with the pullback of $H_S$ to the product coming from a line bundle of bidegree $(a,b)$ on the two inversion quotients. Both $a,b\ge2$, since otherwise all simultaneous-inversion invariants would factor through the individual quotients. But $8ab=2H_S^2=24$, impossible.
\end{proof}

\subsection{The rational quotient in small degree}\label{sur:smallK3}

Assume the minimal K3 involution has fixed curves. Its smooth quotient is rational. Indeed $p_g=p=0$ on the quotient and the canonical class pairs negatively with an ample class by the double-cover formula. The moving-rank and local character arguments of Section~\ref{sec:all-branch} exclude a non-Gorenstein point of $T_0$ and exclude cones of degree at least three. They use only the rank and character list of Lemma~\ref{per:models}. A cone would have $g=0$ and $w=n-1$, hence degree at least three for $n\ge4$. Thus the remaining quotient image is not a cone.

The surface $T_0$ has rational double points and the double cover is given by a section of $-2K_{T_0}$. Its reduced branch lies in the smooth locus by the local calculation of Section~\ref{sec:all-fixedbranch}. On the crepant resolution, written $T'$, write $H'$ for the hyperplane class, $K'=K_{T'}$, $R\sim-2K'$ for the branch and $z=(K')^2$. Then $l=-K'H'>0$, by Section~\ref{sec:all-branch}. Divisors of degree zero orthogonal to $H'$ and effective are supported on the exceptional trees. For $g=0$ we have a smooth surface of minimal degree by the classification of varieties of minimal degree. For $g>0$ and $l\ge3$ the model $T_0$ is embedded, by normal generation on a general hyperplane curve of degree $2g-2+l$ and lifting with the hyperplane section.

\begin{lemma}\leavevmode\label{sur:smallimm}%
\statementmark{3}{Lemma}{Immersion and the branch divisor}
Suppose $g>0$. Then the hyperplane morphism of $T'$ is immersive away from the exceptional curves and finitely many points. The branch is embedded as a scheme. In dimension six the following additional descriptions hold.
\begin{enumerate}
\item For $w=3$, $H'=-K'$ and $R$ is a quadric section of the normal cubic.
\item For $w=4$, $F=H'+K'$ is a free pencil of rational conics and $z=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
The complete pullback system on the K3 has square $2w\ge6$, is generated and is birational. Indeed the anti-invariant part has dimension $g>0$ by adjunction and separates the two general sheets. Hence it embeds the contracted K3 model by Saint-Donat. Its restriction to the ramification scheme is the invariant restriction. This proves branch embedding, including separation of the two invariant tangent directions at every singular branch point. For $n\ge4$ the remaining immersion assertion is Section~\ref{sec:all-immersion}.

Suppose $n=3$, so $w=3,4,5$. For $w=3$ use the embedding and adjunction. For $w=4$ the adjoint restricts to the complete canonical pencil of a general hyperplane member by rationality. Write the moving and fixed parts as $F_0,Z_0$. Thus $H'Z_0=0,\ H'F_0=2,\ 0\le F_0^2\le1$. At square one, $H'\equiv2F_0$, $K'F_0=-1$. There is one simple base point, with smooth general member. The pencil cannot be composite since then its square would be divisible by the square of a nontrivial degree after taking the moving class on the surface. Hence the general member is elliptic by adjunction, impossible by generic birationality at degree two. At square zero the pencil is free and connected. Otherwise the genus-two hyperplane curve would map with degree one to the rational Stein base. Its general fibre is rational by the degree-two map, so $K'F_0=-2$ and $Z_0F_0=0$. Then $Z_0^2=0$, as $K'Z_0=H'Z_0=0$. Thus $Z_0=0$, and squaring the adjoint gives $z=0$.

For $w=4,5$ apply the tangent scheme calculation of Section~\ref{sec:all-immersion}. In the nonstable case $a=H'E\le3$ there, and
$a-(a-l/2)^2/w+z/4\le (H'-K')E-E^2\le2$.
At $a=3$ the lower bound is two for the quartic and at least $3-25/20-1/2>1$ for the quintic by $z\ge-2$. Both contradict odd parity. At $a=2$ the lower bound is positive, so the equality case and isotropic-pencil argument there apply. For the quartic one uses $E^2\le1$ and $E^2=2ED$ for the only positive component $D$ of coefficient two, giving $E^2\le0$. A stable extension is impossible if $(H'-K')^2\ge6$, since then $\chi(\End)\ge2$ and $K'$ has negative slope. This leaves $w=5,\ z=-2$.

In this last case $R=C_1+C_2$ consists of disjoint smooth rational lines of square $-4$ by the equality case of \eqref{eq:all-immersion-1} in Section~\ref{sec:all-immersion}. Put $D=H'+K'$. The adjoint net has $D^2=1,\ H'D=4$ and is nef. Indeed negative intersection with an integral curve would force negative square and negative canonical intersection, hence an exceptional curve of the first kind, whose $H'$-degree is positive. Write $D=A+B'$ for its moving and fixed parts. Index gives $DA=1,\ DB'=0$. A curve image would make $DA$ divisible by the degree at least two of the system on the Stein curve. For a surface image $1\le A^2\le1$, with equality forcing $A\equiv D$. Thus the net is free and birational to the plane.

In the basis of total transforms of exceptional curves we have $H'=4D-\sum_{i=1}^{11}E_i$. Nefness on each strict exceptional curve allows at most one successor proximate to its centre. Hence the blowups form simple chains without any doubly proximate point. Since $DC_i=3$, the two lines give irreducible rational plane cubics with respective double points $p_i$. By $C_1+C_2\sim-2K'$ the sum of the two strict multiplicities at each centre is two. Thus neither cubic passes through the double point of the other, and their nine common points, including infinitely near ones, are the other centres. If $c_i$ is the cubic equation, the four sections are given by the two pairs $c_i\ell_{p_j}$ for $i\ne j$, with $\ell_{p_j}$ the pencil of lines through $p_j$. These products vanish along the specified cluster and are independent by coprimality.

Away from the cubics and exceptional curves their ratios recover both projections from $p_1,p_2$. These detect both derivatives off the joining line. On that line they detect a transverse derivative and the line map supplies the other one generically if uncontracted. On either cubic its own factor detects the transverse direction while the other pair restricts to the degree-one map. Over $p_i$, after removing the exceptional parameter, the pair containing $c_i$ still vanishes to first order, while the other pair maps the exceptional curve to a line. Over a common point only the last exceptional curve in a chain is uncontracted. At its general point both ratios still give the plane projections, since the two strict cubics separate at the final blowup. The differential of blowdown has generic rank one there, with variable image for one blowup and image the common tangent for a longer chain, by the simple chain description. Neither image is generically lost by both projections. Indeed on the joining line of $p_1,p_2$ the intersections at any common point are simple by Bézout. The degree-one map along the exceptional curve now supplies the other direction. This finishes the immersion proof.
\end{proof}

By Section~\ref{sec:all-fixedbranch}, using Lemma~\ref{sur:smallimm}, the general surface tangent member for $g>0$ is integral and gives two exchanged nodes upstairs with connected exterior normalization. The only additional numerical case in the separating-node argument is $n=3,\ w=4$, with two components of square one and degree two. Such components would vary, since no curve is contained in all tangent hyperplanes by duality. They therefore map birationally to smooth conics. But $H'\equiv2D_i$ for either component by index, and $K'D_i=-1$, giving genus one by adjunction. General branch tangencies give single nodes with connected normalization, including $l=1$ by the base point argument there. For $g=0$ the ordinary surface tangent member is the union of two rational components meeting once, by the ruling or the two lines of a singular plane conic in the Veronese case. Each meets the branch simply at positive degree on a general member. The two exchanged necks give opposite orientations of the same core $\eta$, and $a_t=2\eta$.

All other divisorial degenerations occur over point hyperplanes. For $g>0$, the local description of Section~\ref{sec:all-fixedbranch}, through its separation calculation, applies. We recall the resulting precise list. A fixed singularity has local equation $u^2=v^2-z_1^{M_p}$ over the smooth quotient, and a general section there has a single node of thickness $M_p\ge2$. Unbranched singularities give exchanged pairs of nodes of thickness $M_p\ge2$, or possibly one exchanged cusp type at an $A_2$ pair for $l=1$. These special points have distinct projective images and unbranched ones map outside the branch. Indeed the calculation on an integral singular section $B'$ uses
$I_Z\hookrightarrow\cO_{B'}(K')$
with cokernel of length $2-l$ for a failed length-two scheme $Z$. For $l=2$ noninvertibility suffices to exclude the unbranched cusp and coincidence with a branch point, also for $g=2$. For $l=1$ the partial normalization has positive arithmetic genus also at $n=3$, so the degree-one comparisons in that calculation apply unchanged. A general prescribed-point member is integral on both normal models by Bertini since projection from the point has surface image. At $g=0$ the quotient is embedded and smooth, so the only special points are branch singularities of the indicated nodal type upstairs.

We also use the last line-immersion lemma of Section~\ref{sec:all-fixedbranch}. For a branch line containing two or more special points it applies without change except at the quartic, where $g=2$ still excludes a degree-one ruling and $z=0$ has just been proved. In its degree-two computation $E^2\le1$ suffices, since equality would give $H'\equiv2E$, contrary to a branch line. At $l=1$ at most one special point is on the branch.

\begin{lemma}\leavevmode\label{sur:smoothquad}%
\statementmark{3}{Lemma}{The smooth quadric in dimension six}
The smooth quadric in dimension six is impossible.
\end{lemma}
\begin{proof}
A plane tangent to the smooth quadric in the dual space cuts its two rulings. For a general plane of this type the intersection point is off the branch and the two rulings each meet the branch in four distinct points. Hence upstairs there are two elliptic curves meeting transversely in two nodes, with nonzero anti-invariant vanishing period $2\eta$. The resulting primal discriminant prime is the dual smooth quadric $Q_0$. A general line tangent to $Q_0$ corresponds under annihilators to a line tangent to the position quadric, by restriction of the nondegenerate quadratic form to the underlying two-plane. Its local monodromy exchanges the two positions, a signed transposition. Equivalently two positions coalesce simply on a general transverse arc and the two orientations are unramified at their common position since it is off the branch.

The signed frame on the quadric has rank-one evaluations and equal lengths. The transposition therefore contradicts Corollary~\ref{two:rotate}.
\end{proof}

\subsection{Point hyperplanes and displacements}\label{sur:disc}

We now assume $w\ge3$. For $p$ a special point denote its prime by $D_p$. For a branch line $L'$ let $D_{L'}$ be the locus of hyperplanes containing it.

\begin{lemma}\leavevmode\label{sur:exceptions}%
\statementmark{3}{Lemma}{Crossings of branch lines}
Every ordinary branch tangency prime is geometrically integral. A disconnected point prime can occur only at a crossing of two branch lines. Its cycle then has two components.
\end{lemma}
\begin{proof}
For a component of degree at least three use the endpoint argument of Proposition~\ref{sur:regular}. Namely $m_b>1$ requires $m_b=2,\ r_b=1,\ J_C(\delta_b,\Lambda)=2\ZZ$, impossible by transport sharing just one endpoint. The irreducibility of the incidence of ordered pairs on the component with a hyperplane through both gives transitivity on such pairs.

For a branch conic $D$, its tangent-prime open where the hyperplane does not contain the conic plane is an affine bundle over $D$. The base point of this bundle is the tangency point. The only possible divisors of ramification of the component action are the loci $D_{L'}$ by Lemmas~\ref{sur:reduced} and~\ref{ang:local}. Such a locus is contained in the tangent prime only when $L'$ is a tangent line to $D$ in its plane, by restriction of hyperplanes to the plane. Two distinct such branch lines $L_1,L_2$ have contact length two with $D$ and intersect each other by scheme-theoretic branch embedding. Adjunction gives $D^2\ge0,\ L_i^2\ge-2$, from $A^2=-4+(R-A)A$ for each smooth rational branch component $A$. Hence $(D+L_1+L_2)^2\ge6$, contrary to $6w>16$ by index. Thus one removes at most one base point from the affine bundle over the conic. It remains simply connected. For $m_b=2$ the action on components is by translations, so vanishing on the other meridians excludes transitivity.

For a point prime the same local result leaves only the $D_{L'}$ for branch lines through the given image point. These are hyperplanes in $D_p$, and deleting at most one leaves a simply connected variety. The affine vanishing on all other meridians holds for every choice of path, so their normal closure preserves the chosen origin. This forces at least two branch lines. By branch embedding and the local list their intersection is a transverse crossing. The last assertion follows from Proposition~\ref{ang:linear}.
\end{proof}

At a fixed point $p$ of thickness $M_p$ let $\delta_p$ be the anti-invariant neck and let $\alpha_p\delta_p$ be the primitive period of $\Lambda$ there, with $\alpha_p>0$ rational for the moment. Put $J_C(\delta_p,\Lambda)=d_p\ZZ,\ d_p>0$. For the component number $m_p$ and the divisibility $g_p$, the nodal formula gives $m_p\alpha_p=M_p d_p$, $g_p/y=\alpha_p d_p/2$.
If $m_p=2$, then $M_p=2$, so $d_p=\alpha_p$. By Lemma~\ref{ang:weights} on $D_w$, $g_p/y=1$ or $2$, and the former is impossible by rationality of $\alpha_p$. Thus
$m_p=2\ \Longrightarrow\ \alpha_p=d_p=2$.

\begin{lemma}\leavevmode\label{sur:disp}%
\statementmark{3}{Lemma}{Integral vanishing periods on the quotient}
\begin{enumerate}
\item We have $\Lambda\subset\Gamma$ and $(T_i-1)M\subset\Lambda$ for every meridian. In particular $2/y\in\ZZ$.
\item Every exchanged pair gives nodes of thickness two, with primitive period $2a_p$ for the difference $a_p$ of the two necks.
\item At a fixed singularity $d_p\mid2$ and $\alpha_p\in\{2,4\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first consider a special point $p$ on a branch line containing at least two special points. In Section~\ref{sec:all-fixedbranch}, the displaced crossing calculation gives an ordinary surface tangent difference $a_r$ with $J_C(a_r,\delta_p)=\pm2$. This is a topological calculation before integral comparison. Indeed the residual hyperplanes through the line restrict to a generated system there by line immersion. At a transverse residual crossing $r$, the displaced equation is $xy-t(y-a+xB)=0$, with $a$ the moving zero of the perturbation on the line. The ordinary nodal circle at the nearby critical value of $a$ lifts to two circles. The path from the moving endpoint to the group near $p$ crosses it once and its lifted difference meets the two circles with opposite signs. This works also for a higher contact at $p$. For a ruling line of a scroll the local calculation of Section~\ref{sec:all-scrollA} gives $a_r=2\eta$ with $J_C(\eta,\delta_p)=\pm1$. In either case $a_r\in\Lambda$ and $|J_C(a_r,\delta_p)|=2$. Hence
\[
 2\alpha_p=|J_C(a_r,\alpha_p\delta_p)|\in2m_t\ZZ,\qquad
 (T_p-1)a_r=\pm2M_p\delta_p\in\Lambda .
\]

Apply now the first displacement of Proposition~\ref{sur:Enr} on $(\Lambda+\Gamma)/\Gamma$. The ordinary meridians act trivially by the explicit periods. The same holds at the special points just treated, and at every two-component point by $\alpha_p=2$. For any remaining point, a general hyperplane through it and a second special point has reduced pullback by Lemma~\ref{sur:reduced} since their joining line is not a branch line. Thus the distinct Milnor balls and the product relation on the displaced pencil give invariance of each remaining local moving group modulo $\Gamma$. This includes the possible exchanged cusp plane. Generation by the primitive groups gives triviality on the quotient. All remaining groups are meridian images by geometric integrality, so $\Lambda\subset\Gamma$. The integrality assertion follows from $J_C|_\Lambda=(2/y)\lambda$ and primitivity.

Repeat on $M/(M\cap\Lambda)$. For ordinary surface tangencies the difference of monodromy on $M$ is an integral multiple of $a_t$, and at ordinary branch tangencies it is a multiple of $2\delta_b$. At a shared branch line use $2M_p\delta_p\in\Lambda$ as above, since $J_C(\delta_p,M)\subset2\ZZ$. At any two-component point the primitive period is $2\delta_p$. Fix any special point and transport the differences of its local cycles upstairs along the displaced pencil. Every other special meridian acts either trivially on the whole quotient by the preceding cases, or in disjoint Milnor balls since the joining line is not a branch line. Use the distinguished paths in the proof of Lemma~\ref{sur:point}. All meridians except the selected one thus fix every difference in the selected local group modulo $M\cap\Lambda$. The remaining meridian fixes these classes by the product relation, including when the local group has rank two. All local differences generate $M$ by van Kampen on the resolved K3 pencil, followed by $1-\tau$. Thus the quotient action is trivial.

The possible exchanged cusp has $l=1,\ M=\Gamma$. Its local difference plane $V_p$ is unimodular for $J_C/2$ and splits off from $\Gamma$. Geometric integrality at this prime and the second displacement give
\[
 \Lambda\cap V_p=(T_p-1)\Lambda\subseteq(T_p-1)\Gamma
      =(T_p-1)V_p\subseteq\Lambda\cap V_p .
\]
The index in $V_p$ is three. By Section~\ref{sec:all-fixedbranch}, this gives type $\mathrm{IV}/3$ with invariant moving translation of order three, contrary to Proposition~\ref{gn:fixed}. For an exchanged nodal pair one similarly has $(T_p-1)M=M_p\ZZ a_p$, since a dual circle to either neck can be chosen disjoint from the other and one then takes its difference. By integral saturation and $\Lambda\subset\Gamma$ this is exactly $\Lambda\cap\QQ a_p$. The invariant class of $a_p$ has order $M_p$, hence $M_p=2$ by Proposition~\ref{gn:fixed}.

At a fixed point $p$, $J_C(\delta_p,M)=2\ZZ$ by taking the difference of a dual circle. Thus $m_p=1$ gives $d_p\mid2$. The toric translation $[2\delta_p]$ is invariant, of order $\alpha_p/\gcd(2,\alpha_p)\le2$ by the same proposition. As $\alpha_p=M_p d_p\ge2$, the claim follows, including the two-component case computed above.
\end{proof}

The smooth-locus calculation of Section~\ref{sec:all-fixedbranch} now applies to $A_0=M/(M\cap\Lambda)$. In particular the map from curve homology sending $z$ to the class of $(1-\tau)z$ defines a connected abelian covering of the smooth locus of $S_0$, with local labels $[a_p]$ at the exchanged nodes and $[2\delta_p]$ at the fixed points. The quotient is pointwise invariant in $V/\Lambda$ and generated by these classes, of order at most two. For clarity, the killed relations are the ordinary necks after differencing and the thickness multiples at the special points. They suffice by the pencil presentation of smooth-locus homology, independently of the component numbers in $X$.

We shall use one more consequence. A component with $r_b=1$ has degree at least three. Otherwise the endpoint pair of $\delta_b$ on a conic pairs evenly with every generator, by Lemma~\ref{sur:disp} and the even-subset pairing of Section~\ref{sec:all-signed}. This contradicts $J_C(\delta_b,\Lambda)=\ZZ$ at the integral branch tangency. If all $r_b=2$, including the case of no nonlinear branch, then $\Lambda\subset M$ by generation, so $d_p=2$ at all fixed points.

\subsection{Disconnected surface tangencies in positive genus}\label{sur:w34}

\begin{proposition}\leavevmode\label{sur:positive}%
\statementmark{3}{Proposition}{The tangent component in positive genus}
If $g>0$, then $m_t=1$.
\end{proposition}
\begin{proof}
Otherwise $m_t=2$ and Lemma~\ref{sur:ruling} gives
\[
 3\le d_t\le4,\qquad
 (n,w,g,l)\in\{(4,4,1,4),(3,4,2,2),(3,3,1,3)\}.
\]
Indeed a covering by lines would give a rational ruling and $g=0$. Every nonlinear branch component has $r_b=2$, so $\Lambda\subset M$, as seen above. At all fixed points $d_p=2$. Connected fixed point primes therefore have $M_p=2,\ \alpha_p=4$, and disconnected ones $M_p=2,\ \alpha_p=2$. By Lemma~\ref{sur:disp} all contracted singularities on $T_0$ are nodes. Denote their number by $e$. At a node the resolved pencil contributes two to the Euler defect, one for the node on the contracted member and one for the exceptional component. An ordinary surface tangent contributes one, and all branch degenerations leave the downstairs member smooth.

For $n=4$, the effective adjoint $K'+H'$ is supported on exceptional curves. Its intersection with each is zero, so $H'=-K'$. For the cubic we likewise have $H'=-K'$. In both cases $e(T')=12-w$ and the pencil has $w$ base points and general fibre of genus one. Hence $d_t=12-2e$ and $e=4$. For the quartic with $n=3$, $z=0$ and $g=2$, so $d_t=20-2e$ and $e=8$.

Consider first $n=4$. A branch line $L'$ is a $(-1)$-curve missing every exceptional curve. Its projection $L'+K'/4$ has square $-5/4$, perpendicular to the rank-four exceptional space $A_1^4$ in $(K')^\perp$. But the latter has rank five and determinant of absolute value four by unimodularity and primitivity of $K'$ on the rational surface. The orthogonal line therefore has square class $-1$, a contradiction. Thus all point primes are geometrically integral.

Whenever all point primes in the present proof are geometrically integral, the group $A_0=M/\Lambda$ of order $2^j$ gives a smooth covering surface, K3 or abelian. Indeed all local labels have order two, since $\Lambda\cap\QQ\delta_p=4\ZZ\delta_p$ at a fixed point and $\Lambda\cap\QQ a_p=2\ZZ a_p$ at an exchanged pair. Locally the cover fills by the plane covering of an $A_1$ point. The canonical form extends without zeros. By the symplectic involution counts of Section~\ref{sec:all-Bsingular}, each occurring label appears $16/2^j$ times in the K3 case and $32/2^j$ times in the abelian case. The total numbers of nodes on $S_0$ are $16-16/2^j$ and $16$, respectively.

For $n=4$ apply the embedded repetition test of Section~\ref{sec:all-fixedbranch} with Lemma~\ref{geo:joint}. Its simultaneous degenerations have only the indicated point axes, all with geometric component number one. The remaining input there is absence of anti-invariant algebraic classes on the normal K3. This follows from Lemma~\ref{sur:inc} and the degree-two incidence decomposition, since the general divisorial members of the curve system are integral and the contracted roots account for the vertical terms on the resolution. As there are no branch lines, each label occurs at most twice and two fixed nodes cannot have the same label. The exchanged pairs force the common count to be two. Thus there are no fixed nodes, leaving just eight nodes on $S_0$, whereas a count of two would give fourteen or sixteen. This settles $n=4$.

Next let $n=3,\ w=4$. All exceptional curves are vertical for $F=K'+H'$. The conic pencil of Lemma~\ref{sur:smallimm} comes from a relatively minimal rational ruled surface by eight blowups, so the sum of the numbers of components minus one over the singular fibres is eight. These eight are already accounted for by the disjoint exceptional curves, since each fibre has positive hyperplane degree. There is thus exactly one positive-degree component $P_0$ in each singular fibre. Its square is negative and $K'P_0=-H'P_0$, whence $P_0^2=-1,\ H'P_0=1$ by adjunction. Writing the fibre as $2P_0+\sum n_i E_i$ with disjoint exceptional curves, we get $n_i=P_0E_i,\ \sum n_i^2=2$ by intersecting with the components. There are therefore four such fibres.

Every horizontal branch component has even ramification indices over all four values, since it misses the exceptional curves. In degree $d'$ each of these fibres contributes at least $d'/2$ to the ramification degree, so the normalization has genus at least one by Riemann--Hurwitz. A vertical branch component can only be a smooth conic fibre, of degree two. Since $RF=4$ and the embedded branch has degree four, there is exactly one component, horizontal. Adjunction gives arithmetic genus one, so it is a smooth elliptic quartic. In particular all point primes are integral. The covering surface is abelian, since $S_0$ has sixteen nodes.

Here $j\le3$ by the gluing argument of Section~\ref{sec:all-Bsingular}. To recall it, write the abelian cover as $A$ and its translation subgroup as $K_0$, of order $2^{j-1}$. After choosing an inversion in the deck group we have $S_0=(A/K_0)/\{\pm1\}$. The sign lifts to an involution fixing a point over smooth branch and commuting with the deck group, as it acts by inversion on an elementary two-group. Write it as $Lz+t_0$, where $t_0$ is two-torsion on the negative eigencurve. On $A/K_0$, its image is outside the positive eigencurve by absence of fixed inversion nodes. The two eigencurves there intersect in order two, since the branch is one elliptic curve, by the fixed-curve count $2/|E_+\cap E_-|$ of Section~\ref{sec:all-Bsingular}. If $A$ is nonsplit, the $L$-fixed two-torsion has size at most eight, and contains $K_0$ and $t_0\notin K_0$. If $A$ is split, the projection of $K_0$ to the negative factor avoids $t_0$. Order eight would make $K_0$ the product of the positive two-torsion and a line in the negative two-torsion, giving a split quotient. This proves $j\le3$.

Finally let $n=3,\ w=3$. Each branch line misses the four exceptional roots and has projection $L'-H'/3$ of square $-4/3$ in their orthogonal inside $(H')^\perp$, of dimension two. Distinct such vectors have cosines $1/4$ or $-1/2$ in the negative metric, since two distinct embedded lines have intersection zero or one. The Gram determinant $1+2abc-a^2-b^2-c^2$ for three can vanish only if all three cosines are $-1/2$. There are at most three lines. Thus the branch has a nonlinear component. Since $r_b=2$, its arcs divided by their weight give the classes $e_i/y$ up to sign, killed by $\delta$. By Proposition~\ref{ang:linear} and Lemma~\ref{ang:weights}, a disconnected point prime would give one of these same classes with nonzero character, since $D_3$ has no spin weight of square one. All point primes are therefore integral. Write $f_0$ for the number of fixed nodes. The branch of degree six has at most four components and arithmetic genus four. Hence $f_0\le7$, so the covering is K3 and $8+f_0=16-16/2^j$.

It remains to check the numerical inequalities in dimension six. By the branched double-cover lattice formula of Section~\ref{sec:all-signed}, the volume of $J_C/2$ on $M$ is $2^{l-1}$. Thus $d=2^{l-1+j}y^3$. The ordinary surface weight is $y$, the ordinary branch and exchanged point weights are $2y$, and the fixed point weights are $4y$, by Lemma~\ref{sur:disp}. In the quartic case the branch dual has degree eight by Riemann--Hurwitz. Hence $12t=12/y$ and $D=dt^3=2^{1+j}\le16$. This contradicts $120D\ge2488-14N$ in Lemma~\ref{gn:RR} with $N=20$. In the cubic case the branch tangent count is $18-2f_0$, by summing $2\deg B_i+2g_i-2$ on the normalized components $B_i$, including zero for a line. Therefore
\[
 N=26-f_0,\qquad 12t=(15-3f_0/4)/y,\qquad
 D=2^{2+j}\bigl(5/4-f_0/16\bigr)^3 .
\]
For $j=1,2$ we get $f_0=0,4$ respectively and $D\le16$, again below the bound. For $j=3,4$ we get $f_0=6,7$ and $120D=5145/2,32955/8$, respectively. This proves the assertion.
\end{proof}

\subsection{The local calculation along a branch line}\label{sur:five}

Retain $w\ge3$. For a branch line $L'$ put
\[
 r_{L'}=(R-L')L'=4+(L')^2,\qquad
 k_{L'}=(H'-L')L'=1-(L')^2 .
\]
In particular $r_{L'}+k_{L'}=5$. At a general member $L'+Q$ through $L'$, assume the intersections of $L'$ with the other branch components and with $Q$ are transverse, at distinct points. They are called the branch and residual intersections, respectively.

\begin{lemma}\leavevmode\label{sur:angular}%
\statementmark{3}{Lemma}{The radial product of five meridians}
The transverse discriminant at this member has five smooth branches with distinct tangents. There is a rank-four unimodular symplectic lattice $E\subset\Gamma_{\QQ}$ for $J_C$, with generators $\beta_1,\ldots,\beta_5$ satisfying the hypotheses preceding Lemma~\ref{geo:five}. At the branch intersections $\beta_i=\pm\delta_i$, and at residual intersections $2\beta_i=\pm a_t$ for the transported ordinary differences. Write $\alpha_i\beta_i$ for the primitive period in $\Lambda$, with $\alpha_i>0$. There is an integer $C_0$ such that
\begin{enumerate}
\item $2C_0\in\alpha_i\ZZ$ for every $i$.
\item At any branch of geometric type $I_2$, the angular permutation about $D_{L'}$ is given by the residue of $2C_0/\alpha_i$ modulo two.
\end{enumerate}
\end{lemma}
\begin{proof}
The normal plane is parametrized by restriction to $H^0(L',\cO(1))$. Write a perturbation as $s A_x$, with $A_x|_{L'}$ vanishing at $x\in L'$. Off the residual intersections the quotient member is a graph. In local coordinates $u,t$ with $L'=(u=0)$ its equation and the cover have the form $uQ(t)+sA_x(t)+O(su,u^2)=0$, $v^2=u\,b(t,u)$.
At a branch intersection the point hyperplane has tangent direction $A_x(p_i)=0$. At a residual intersection $q_i$ the ordinary node downstairs has smoothing differential $A_x(q_i)$, so also gives a smooth branch. Its general node after perturbation is off the branch and gives the ordinary surface tangency.

After $s=a^2$, the limiting cover along $L'$ is given by
$(v/a)^2=-A_x(t)b(t,0)/Q(t)$.
It is a genus-two double cover branched at $x$ and the five intersections. At a residual intersection the local smoothing for $x\ne q_i$ is $v^2t=s$ up to units, with $t$ centred there. Normalization after base change gives $vh=a,\ t=h^2$ and the sign sends $(v,h)$ to $(-v,-h)$. Thus the attaching neck is invariant. At a branch intersection the scaled cover is smooth for $x\ne p_i$. These charts identify the rational homology of the genus-two curve isometrically with an anti-invariant subspace in the nearby curve. Indeed take cycles in the complement of the attaching discs and project to the anti-invariants. The boundary classes are invariant and hence killed, and the intersection pairing is unchanged since the genus-two involution acts by minus one on homology. Local triviality with boundary identifies the transport for $x$ in compact subsets away from the five values. The radial action on this subspace is $-1$ by the quadratic base change. It is therefore the whole moving space by Proposition~\ref{geo:movrank}. At each branch intersection the two simple branch contacts can coalesce only at the branch crossing itself. Near a residual intersection use $v^2t+sA_x(v^2,t)=0$ in local coordinates adapted to the branch. For $s\ne0$ the locus $v=0$ gives no critical point near this direction since $\partial_t A_x(0,t)$ is a unit at $x=q_i$. Off $v=0$ the ordinary quotient node gives the unique critical germ by the parametric Morse lemma. Any further discriminant germ would therefore have nonzero monodromy supported away from the genus-two portion, hence with image of monodromy minus identity orthogonal to this nondegenerate moving space. By Proposition~\ref{geo:movrank} its image also lies in this space, a contradiction.

Take arcs from $x$ to the five values, disjoint except at $x$, ordered cyclically. Let $\beta_i$ be their lifted circles and $E$ their integral span. Choose orientations by taking the initial tangents of their lifts in a half-plane. The local coordinate squaring at $x$ gives $J_C(\beta_i,\beta_j)=\epsilon$ for $i<j$, with $\epsilon=\pm1$ independent of $i,j$. Any four have determinant one, and the alternating sum of the five vanishes by their Gram matrix. In a disc around each collision the moving point makes a full twist about the fixed one. Hence the meridian is $T_i z=z+2J_C(\beta_i,z)\beta_i$ in the convention of Section~\ref{ch:periods}. Thus take $J_E=-J_C|_E$ in Lemma~\ref{geo:five}. Comparison with the node of thickness two at $p_i$ and the exchanged Picard--Lefschetz formula at $q_i$ gives precisely $\delta_i=\pm\beta_i$ and $a_t=\pm2\beta_i$, respectively. Distinct tangent directions give the ordinary five-line meridian relation. In fact blowing up the centre separates the strict transforms, and the ordered meridians can be chosen with central product $N=T_1\cdots T_5$ corresponding to the radial loop. Centrality implies $N\beta_i=\pm\beta_i$ for all $i$, with common sign since the pairings are nonzero. Expanding the product gives
\[
 \tr(N|_E)=4-\sum_{a=2}^5\binom5a(2\epsilon)^a.
\]
Indeed a single difference has trace zero. Each product indexed by $i_1<\cdots<i_a$ for $a\ge2$ has trace
\[
 2^aJ_C(\beta_{i_1},\beta_{i_2})\cdots
 J_C(\beta_{i_{a-1}},\beta_{i_a})J_C(\beta_{i_a},\beta_{i_1})
 =-(2\epsilon)^a .
\] The two values for $\epsilon=1,-1$ are $-228,-4$. Hence $\epsilon=-1$ in this ordering and $N|_E=-1$.

Use the torsion cocycle of Section~\ref{ch:angular}. Lift the shifts of the meridians to rational multiples of their respective $\beta_i$, possible by local parabolicity. After changing origin by a rational vector the first four vanish, by nondegeneracy of the first four circles. Write the fifth shift as $C_0\beta_5$. The product has shift $-C_0\beta_5$, since $N\beta_5=-\beta_5$. Write $u_i$ for the chosen meridian shifts and $u_N=-C_0\beta_5$ for the radial shift. The difference of the two affine products is the translation by $(N-1)u_i+(1-T_i)u_N$.
For $i<5$ its first term vanishes and its second is $2C_0J_C(\beta_i,\beta_5)\beta_i$. For $i=5$ the terms are $-2C_0\beta_5$ and zero. This difference is in $\Lambda$ by centrality. It is unchanged by a common translation of the lifts, so killing the individual meridian shift identifies it up to sign with the angular boundary class in $\ZZ\alpha_i\beta_i/(T_i-1)\Lambda$. The radial lift differs from a lift of the angular meridian by a transverse meridian power, which has no effect on this class. There is a residual intersection, since index gives $(L')^2\le1/w<1$ and $k_{L'}=1-(L')^2$. At that intersection $\alpha_i=2$, so $C_0$ is integral. At an $I_2$ branch the sign of the class does not matter. This proves both assertions.
\end{proof}

\subsection{Disconnected tangencies on a scroll}

\begin{lemma}\leavevmode\label{sur:scroll}%
\statementmark{3}{Lemma}{The tangent component on a scroll}
If $g=0$ and $T_0$ is a scroll, then $m_t=1$.
\end{lemma}
\begin{proof}
Write $T_0=\FF_e$ with ruling $F$, section $J_0^2=-e$, and $H'=J_0+uF,\ u\ge e+1$. The only lines are the fibres and, when $u-e=1$, the section $J_0$, since $w=2u-e\ge3$. In particular $RF=4$ forces a nonlinear branch component. Suppose $m_t=2$, so all $r_b=2$ and $\Lambda\subset M=2\Gamma$. Then $d_p=2$ at each point, and Lemma~\ref{sur:disp} gives ordinary branch crossings only. The fixed primitive coefficients are four for $m_p=1$ and two for $m_p=2$.

Take a branch fibre $L'$. A general member through it is the fibre and a residual section meeting it transversely away from the four fixed contacts. Indeed the residual system is $|J_0+(u-1)F|$, generated since $u-1\ge e$. At most one contact on $L'$ is with another branch line. Thus at least three are connected point primes with primitive coefficients four. Lemma~\ref{sur:angular} makes $C_0$ even. Hence the component translation of the ordinary surface tangency is zero at this angular divisor, as is that of any disconnected point prime on this fibre. For such a point prime this leaves at most one other hyperplane with nontrivial component action, impossible by Lemma~\ref{sur:exceptions} and its proof.

The dual of the scroll is the resultant of the two binary forms of degrees $u-e,u$. Its normalization is the incidence of a marked common root, a projective bundle over $\PP^1$ with fibre $\PP^{n-2}$. Indeed the incidence is smooth and generically one-to-one over the resultant and the map is finite, since both forms cannot vanish identically. Every angular divisor over a reduced section has trivial translation by Lemma~\ref{ang:local}. Over a branch fibre the only divisor above the locus of sections containing that fibre marks its root, and we have just computed its translation. The remaining possible branch line is $J_0$ when $u-e=1$. Its containment imposes one hyperplane in each fibre of the incidence bundle, since the linear form already vanishes at the marked root. Removing this hyperplane subbundle leaves affine fibres over $\PP^1$. Thus in either case the remaining space is simply connected. All angular meridians there have trivial component action, since for $m_t=2$ the linear action is trivial. This contradicts transitivity.
\end{proof}

\subsection{Crossings of branch lines}

We prove geometric integrality at the point primes. We may assume $m_t=1$ by Proposition~\ref{sur:positive} and Lemma~\ref{sur:scroll}, since the Veronese contains no line. Suppose $p$ is a crossing of branch lines $L_1,L_2$ with $m_p=2$. The component action over $D_p$ is nontrivial about both $D_{L_i}$. Indeed all other meridians act trivially by Lemma~\ref{ang:local} and the complement of a single hyperplane in $D_p$ is simply connected. The orientation of the vanishing period changes sign about precisely the same two divisors. In local coordinates with branch $uv=0$, the leading term of the section through $p$ is $au+bv$, and the two local branches upstairs are distinguished by a square root of $-a/b$. The zeros of $a,b$ correspond to the two lines. On the two-gon, reversal and exchange of the vertices cancel on the two edges. Thus both nodal strata are preserved individually by angular transport.

\begin{lemma}\leavevmode\label{sur:fixedtest}%
\statementmark{3}{Lemma}{Two strata of a fixed locus}
Suppose $[\delta_p]\in V/\Lambda$ is globally invariant. Assume Lemma~\ref{sur:angular} applies on one of the two lines, all five primitive periods there are $2\beta_i$ up to sign, and
$\dim_{\FF_2}((\Lambda\cap E_{\QQ})/2E)\le1$.
Then $m_p=2$ is impossible.
\end{lemma}
\begin{proof}
The lattice in the numerator is contained in $E$. Indeed at a residual intersection $J_C(\beta_i,\Lambda)=\ZZ$ by $m_t=1$, and at a branch intersection this pairing is integral by Lemma~\ref{sur:disp}. Use unimodularity of $E$. By Lemma~\ref{jac:translation} the class of $\delta_p$ acts by an automorphism, and by Lemma~\ref{geo:five} the closures of the two strata in its fixed locus are smooth disjoint symplectic components over the chosen centre. Globally each is a single fixed component $Z$ with connected Lagrangian general fibre over $D_p$, by the individual angular invariance. Lemma~\ref{gn:bb} gives a compact hyper-K\"ahler manifold. For $Z\to D_p\simeq\PP^{n-1}$, the multiplicities over the generic point of $D_{L_i}\subset D_p$ have gcd one by \cite[Theorem~1.1]{KOS26}. They are all even by Lemma~\ref{geo:five}, a contradiction.
\end{proof}

We first treat positive sectional genus.

\begin{lemma}\leavevmode\label{sur:trans}%
\statementmark{3}{Lemma}{Bounds at a transverse intersection}
Suppose $g>0$. On either line $L'=L_1,L_2$, the hypotheses of Lemma~\ref{sur:angular} hold for a general $L'+Q$ and every $\alpha_i=2$. If $d_Q$ is the number of connected components of $Q$, then $d_Q\le2$ for $r_{L'}=1$ and $d_Q=1$ otherwise.
\end{lemma}
\begin{proof}
We have $1\le r_{L'}\le3$ by index, since $(L')^2=0$ would give a degree-one rational ruling. If a further branch contact on the line is multiple, it is a tacnode $q$ with a nonlinear component $D$. Indeed a triple point is excluded by the local list, and a tangency of two distinct embedded lines is impossible. This uses up all contacts since $r_{L'}\le3$. Then $m_q=1,\ M_q=4,\ d_q=1,\ \alpha_q=4$ by Lemmas~\ref{sur:exceptions} and~\ref{sur:disp}. Some primitive generator must pair oddly with $\delta_q$. All point generators are even and the surface ones are differences. By the endpoint pairing there must be an ordinary component of coefficient $r_b=1$ sharing an endpoint, necessarily $D$. Its degree is at least three. For any other special point involving $D$, a transported ordinary circle sharing one endpoint gives $d_s=1$. Such a point therefore has $M_s\delta_s\in\Lambda$. At $p$ we have $2\delta_p\in\Lambda$. All other point and ordinary branch circles with doubled coefficients pair evenly with $\delta_q$ by disjoint endpoint sets, and the exchanged point periods and ordinary differences give monodromy differences in $\Lambda$ on all of $\Gamma$. Thus $[\delta_q]$ itself is invariant. Its order is four because $\Lambda\cap\QQ\delta_q=4\ZZ\delta_q$. Since the prime at $q$ is geometrically integral, this contradicts Proposition~\ref{gn:fixed}.

If $H'$ embeds the quotient or if $r_{L'}\ge2$, then the residual system is generated along $L'$, by immersion there. Thus all residual contacts are transverse and avoid the branch intersections. We check the remaining possibility $l\le2,\ r_{L'}=1$. Here $(L')^2=-3$ and the only branch contact is $p$. There is no unbranched exceptional image on $L'$. Suppose the map is not immersive at $x\in L'\setminus\{p\}$. Use the transverse tangent scheme $Z$ and the extension calculation in the last lemma of Section~\ref{sec:all-fixedbranch}, with $J'=H'-K'$. Equations \eqref{eq:all-immersion-2}--\eqref{eq:all-immersion-3} of Section~\ref{sec:all-immersion} leave a divisor $E'$ through $Z$ of degree two or four, and the section on $E'$ of $\cO_{E'}(J'-E')$ cuts exactly $Z$. For $n=3$ the numerical verification is the one in Lemma~\ref{sur:smallimm}, with $z\ge1-2l$ by the intersection at $p$.

In degree four, $z\ge1-2l$ leaves $n=4,\ z\le-l$. Then $D=J'-2E'$ has $H'D=0$ and $D^2=l+z=0$ or $-1$. Index gives $|DL'|\le\sqrt{3+1/w}<2$. Since $J'L'=0$, it follows that $E'L'=0$. Thus $L'\subset E'$. Restriction of the section cutting $Z$ to $L'$ gives a nonzero degree-zero section vanishing at $x$, impossible.

In degree two all positive components of $E'$ pass through $x$, since otherwise a degree-one component would contain the failed tangent scheme. Comparison with a hyperplane through the image of $x$ gives $\cO_{E'}(K'+E')=\cO_{E'}$ and $(E')^2=RE'/2\le0$. Again at $w=4$ equality $(E')^2=1$ in the index bound would contradict the line degree. We must have $L'\subset E'$, for otherwise $RE'>0$ by intersection at $x$. Also $E'L'=-K'L'=-1$, so $E'=L'+P+G'$ with $H'P=1$ and $G'$ exceptional. Since $(R-L')E'\ge1$, equality holds and $P(R-L')=0$. The two degree-one curves have the same image, by rank one at $x$. Thus $P$ misses every exceptional curve, and $G'=0$ by negative definiteness and $E'G'=0$. We get $L'P=2,\ P^2=-1$.

The two intersections are distinct. Otherwise the cover of $P$ would split into two exchanged rational curves, meeting once and avoiding the exceptional locus. Their difference would give a nonzero anti-invariant algebraic class on the normal K3, impossible by the incidence argument of Proposition~\ref{sur:positive}. There is at most one such $P$. For a second $P'$, index gives $1+PP'=(L'+P)(L'+P')\le8/w$. If $w=4$, then $n=3$ since $r_{L'}=1$ and $l\le2$. Should $PP'=1$, both curves are in the same fibre of $|H'+K'|$ by their zero intersection with the fibre class. This contradicts $L'(H'+K')=2$, since $L'P=L'P'=2$. Thus $PP'=0$ in every case. The residual $H'-L'-P-P'$ of a general hyperplane through the common image would be disjoint from all three, contrary to connectedness. Here the components occur simply by generic immersion along each. For a single $P$, the residual $H'-L'-P$ misses $P$ by intersection zero. Thus the two fixed intersections with $L'$ are simple. At any other point the residual system on $L'$ is generated by the preceding analysis. This proves the required transversality.

The component count follows from intersection on $T'$. No exceptional curve occurs generally, by separation from the branch. We have $Q^2=w+r_{L'}-6$. When $T_0$ embeds, $Q$ is generated, hence connected at positive square. At square zero the cubic has its connected conic pencil, and the other possibility is $w=5,\ l=3,\ r_{L'}=1$, with $K'Q=-4$ giving two rational fibres. Indeed for a generated square-zero class on a rational surface its connected pencil has rational base and negative canonical degree here. In the nonembedded case every connected component $Q_i$ meets $L'$. A negative-square component has $L'Q_i=H'Q_i-Q_i^2\ge2$. A square-zero component also uses at least two intersections since a degree-one curve of square zero is impossible. At positive total square, one component has positive square and all others have negative square by index. This gives at most two components. Disconnection at $r_{L'}\ge2$ would require a negative degree-one component with two contacts and one other contact. Such a negative curve is fixed in the residual system, hence maps onto the image of $L'$, contrary to immersion at the contacts. For $w=4,\ n=3$ the total degree of $Q$ is three. A positive-square component would already use all three degrees, since degree two would force $H'$ divisible numerically by two. The same bounds therefore apply at nonpositive total square. At $w=5,\ n=3$ only $r_{L'}=1$ can occur. The same argument with the four contacts gives at most two components.

Finally the nonzero angular action at $p$ gives odd $C_0$ in Lemma~\ref{sur:angular}. All primitive coefficients there are two or four, and each divides $2C_0$. Thus each equals two.
\end{proof}

\begin{proposition}\leavevmode\label{sur:pointpositive}%
\statementmark{3}{Proposition}{The point components in positive genus}
For $g>0$ all point primes are geometrically integral.
\end{proposition}
\begin{proof}
Suppose $m_p=2$ as above. We first verify global invariance of $[\delta_p]$. Its endpoints are the unique endpoints on $L_1,L_2$. All fixed point periods involving these lines are twice the corresponding circles by Lemma~\ref{sur:trans}. At every other fixed point and every ordinary branch tangency the endpoint pairing is even, so the monodromy differences of $\delta_p$ lie in $\Lambda$ by Lemma~\ref{sur:disp}. Indeed at a fixed point it suffices to have $2M_s\delta_s\in\Lambda$. The assertion for exchanged nodes and surface tangencies follows directly from their difference formulas.

Use $E$ at $L'=L_1$ in Lemma~\ref{sur:angular}. For a residual contact $q_i$ let $\gamma_i$ be the vanishing circle on the smoothed quotient curve. Modulo two in the full upstairs homology, $2\beta_i$ is the transfer of $\gamma_i$, since the difference and sum of the two lifts coincide modulo two. Transfer is injective modulo two, as projection on fundamental groups is surjective for the branched cover by correcting a sheet change with a small branch loop. Thus if $\sum b_i\beta_i$ is integral upstairs, the sum of $b_i\gamma_i$ over residual contacts is zero modulo two. Here the $\beta_i$ at branch contacts are already integral.

The residual curve $Q$ is reduced by Bertini on the moving part and generic immersion on fixed curves mapping to the line. There is no exceptional image on the line. The space of relations on the residual necks has dimension at most $d_Q$, by cutting along these necks. Indeed there is one piece on the line side and at most $d_Q$ on the other, since smoothing the remaining singularities cannot disconnect a connected component of $Q$. The boundary relations on the pieces have one total relation. Equivalently the bound follows from the relative homology sequence of the cut curve. Hence the allowed classes in $E/2E$ form a subspace of dimension at most $r_{L'}+d_Q-1$, after removing the total relation on the five $\beta_i$. This subspace includes every branch-contact vector.

By Lemma~\ref{sur:trans} this dimension is at most two, except when $r_{L'}=3,\ d_Q=1$. In that case intersect it with $\beta_p^\perp$ modulo two, as required by $d_p=2$. This lowers the dimension by one since another branch-contact vector pairs oddly with $\beta_p$. In all cases the allowed space still contains $\beta_p$, which is absent from $\Lambda$ by primitivity of $2\beta_p$. Thus $\dim_{\FF_2}((\Lambda\cap E_{\QQ})/2E)\le1$. Lemma~\ref{sur:fixedtest} gives the contradiction.
\end{proof}

\begin{proposition}\leavevmode\label{sur:pointzero}%
\statementmark{3}{Proposition}{The point components in genus zero}
For $g=0$ and $w\ge3$ all point primes are geometrically integral.
\end{proposition}
\begin{proof}
There are no lines on the Veronese. On the scroll of Lemma~\ref{sur:scroll}, a crossing of two branch lines requires $u=e+1$, $e\ge1$, with $J_0$ and a fibre both in the branch. Thus $n=e+3$. Suppose such a crossing $p$ has $m_p=2$. Put $v$ equal to the number of branch fibres, and $b_0$ equal to the number of nonlinear branch components. We have $1\le v\le r_{J_0}=4-e\le3$, $1\le b_0\le3$
by intersection with $J_0,F$, respectively.

Since $\Gamma=H_1(C,\ZZ)$ and $a_t=2\eta$ for the core of either of the exchanged necks, $m_t=1$ gives $J_C(\eta,\Lambda)=\ZZ$. Thus some nonlinear branch has $r_b=1$, since otherwise $\Lambda\subset M=2\Gamma$. Its tangent arcs give all $e_i\in W_0$, hence $W_0=J=\ZZ^w$ since $J\ne D_w^*$. The nonzero character is represented by $x\equiv(\tfrac12,\ldots,\tfrac12)\bmod J$, since these are the only nonintegral coordinates permitted by $D_w^*$. A component of coefficient two would give dual arcs $e_i/y$ on which $\delta$ vanishes, a contradiction. Thus every nonlinear component has coefficient one and degree at least three. We have $y=2$ by integrality of the weight $s_b=y/2$ and of $2/y$, so $\lambda=J_C$. For every fixed point involving a nonlinear component, $d_s=1$ by a transported branch circle sharing one endpoint. At line-line crossings $d_s=2$ since the endpoints are on disjoint lines from the ordinary branch endpoints, and all point periods are even.

The other contacts on $J_0$ are simple. Indeed a further multiple contact is a tacnode with a nonlinear component, exhausts the three contacts and gives $v=1$. At every fixed point $s$ the meridian difference of $\Gamma$ is then in $\Lambda$, since $\alpha_s=M_s$ at $p$ and at all points involving nonlinear components. At ordinary tangencies this is true as well by the periods $2\eta,\delta_b$. Thus the tacnode circle itself gives an invariant order-four translation, contrary to Proposition~\ref{gn:fixed}. The residual system along $J_0$ consists of $u$ general fibres and meets the line transversely. Lemma~\ref{sur:angular} now forces odd $C_0$ and coefficient two at every intersection with $J_0$. In particular every line-line crossing has $m_s=2$, since otherwise its coefficient would be four.

It follows that $(T_i-1)\Gamma\subset\Lambda$ at every prime, by the same calculation as above. Hence all fixed singularities are ordinary crossings by Proposition~\ref{gn:fixed}, since at a point involving a nonlinear component the invariant class of the circle has order $M_s$. We have $2\Gamma\subset\Lambda$ by vanishing generation on the resolved K3 pencil. Indeed the cores $\eta$, the ordinary branch circles and the point circles generate $\Gamma$, and their doubles belong to $\Lambda$. In the even-subset model of $\Gamma/2\Gamma$ on the $2n+2$ branch values, the image of $\Lambda$ is exactly the subsets supported on the nonlinear components and even on each. This follows from generation by the indicated periods and transitivity on pairs of endpoints on each nonlinear component.

We claim that two branch nodes $p_1,p_2$ lying on distinct ruling fibres and not both on $J_0$ have distinct labels $[\delta_{p_i}]\in\Gamma/\Lambda$. Their chord is not a line of the scroll. The scroll is cut out by quadrics, namely the two-row minors of the usual matrix for the rational normal scroll of type $(1,e+1)$. Thus the base scheme of the hyperplanes through the chord consists of the two reduced points. By Bertini and separation of tangents at the base points a general such hyperplane cuts a smooth rational curve transverse to the two branch germs at each node, with $2n-2$ remaining simple contacts. The normalization of its double cover is connected, so the two vanishing circles are independent. The only local discriminant branches are the two point hyperplanes, and their twists on disjoint necks fix both axes. Equality of labels would put $\delta_{p_1}+\delta_{p_2}$ in $\Lambda$, contradicting Lemma~\ref{geo:joint} for the primitive periods $2\delta_{p_1},2\delta_{p_2}$.

Write the nonlinear components as $B_i\sim a_iJ_0+(ea_i+c_i)F$, with $a_i\ge1,\ c_i=B_iJ_0\ge0$ and $\sum_i a_i=3$. If $b_0\ge2$, take $a_1=1$. Then
$
 B_1B_2=ea_2+c_1a_2+c_2\ge2,
$
since for $e=a_2=1$ the degree bound gives $c_1,c_2\ge1$. Two of these nodes lie on distinct fibres since $B_1$ is a section. They are off $J_0$, as there are no triple points. Their labels coincide by the endpoint description, a contradiction.

Thus $b_0=1$. For $v=1$, the endpoint pair at $p$ is the complement of all endpoints on $B_1$, so $\delta_p\in\Lambda$, impossible. For $v=2$ denote the branch fibres by $L_1,L_2$. Take $p_1=L_1\cap J_0$ and $p_2\in L_2\cap B_1$. The sum of their two endpoint pairs contains all three line endpoints and one endpoint on $B_1$. Its complement is an even subset on $B_1$, so these labels too coincide.

The remaining possibility $v=3,\ b_0=1$ uses $E$ on $J_0$. All three branch contacts are line-line crossings and all are disconnected. The three corresponding $\beta_i$ are independent modulo two and pair evenly with $\Lambda$ by $d_s=2$. Thus $\Lambda\cap E$ modulo $2E$ has dimension at most one. Again Lemma~\ref{sur:fixedtest} applies, since $[\delta_p]$ is globally invariant. This proves the proposition.
\end{proof}

\begin{corollary}\leavevmode\label{sur:result}%
\statementmark{3}{Corollary}{Reduction to the signed surface models}
Suppose a signed frame with distinct unsigned positions has rank-one evaluations and $\delta\ne0$. Unless $n=3$ and the quotient image is a cone, the following hold.
\begin{enumerate}
\item The minimal model of $S$ is K3. The quotient image is a rational surface which is not a cone, and $w\ge3$, $l>0$.
\item All divisorial fibres are geometrically integral, except possibly at the surface tangency on the Veronese.
\item The integral comparisons and local formulas of Lemma~\ref{sur:disp} hold.
\end{enumerate}
\end{corollary}
\begin{proof}
Combine Propositions~\ref{sur:regular}, \ref{sur:Enr}, \ref{sur:positive}, \ref{sur:pointpositive}, \ref{sur:pointzero} and Lemmas~\ref{sur:smoothquad}, \ref{sur:exceptions}, \ref{sur:scroll}, with the cone and local reductions of Subsection~\ref{sur:smallK3}.
\end{proof}

\section{The signed K3 surfaces}\label{ch:kthree}

We prove the vanishing of the character in the remaining cases of rank-one signed evaluations. We first treat the cones in dimension six. For the K3 surfaces we use the integral comparison of Section~\ref{ch:periods} to pass from the signed incidence construction to the lattice arguments of Sections~\ref{sec:all-signedlattice}--\ref{sec:all-fixednodes}.

We retain the notation of Subsection~\ref{sur:irreg} for the signed incidence surface $S$ and its quotient $T$. We write $H$ for the fixed lattice of Proposition~\ref{per:saturation} and argue by contradiction, assuming $\delta\ne0$.

\subsection{The cone in dimension six}

\begin{lemma}\leavevmode\label{kt:coneirreg}%
\statementmark{3}{Lemma}{Irregularity in the cone case}
Suppose $n=3$ and the quotient image is a cone in $\PP^3$. Then $q_-=0$, $S$ is birational to a K3 surface and $w=2$.
\end{lemma}
\begin{proof}
Let $D$ be the normalization of its plane directrix and $L_D$ the hyperplane bundle there. Then $g=g(D)$. The resolved quotient is birationally ruled over $D$, so $h^{1,0}(S)^+=g$ and $p_g(S)=1$. Hence $q_-+g\le2$ by nonnegativity of the holomorphic Euler characteristic. The ruled model of $\cO_D\oplus L_D$ maps to the cone with Stein factor its normalization. Completeness of the quotient system gives $1+h^0(D,L_D)=4$. Since $g\le2$ and $g\le(w-1)(w-2)/2$ with $w\ge2$, we have $w>2g-2$. Riemann--Roch gives $3=h^0(D,L_D)=w+1-g$, so $w=g+2$. Thus $K_S H_S=2q_-$.

If $q_->0$, the anti-invariant Albanese image is a curve, since wedges of anti-invariant one-forms descend to the ruled quotient. Its Stein base has genus at least $q_-$, and $\tau$ acts nontrivially there. A general fibre is nonrational and maps birationally to its image since it is exchanged with a different fibre. Its $H_S$-degree is at least three. Nefness of the relative canonical class on the relatively minimal model gives $3(q_--1)\le q_-$. Thus $q_-=1$, $g\le1$. Write $S_m$ for the minimal model and $H_m$ for the pushforward of $H_S$. General type contradicts Debarre's inequality $K_{S_m}^2\ge2p_g(S)=2$ and Hodge index since $K_{S_m}H_m\le2$, $H_m^2\ge4$. If $g=0$, Kodaira dimension zero is impossible by the invariants. For Kodaira dimension one the elliptic base has genus one and the sign moves this base, by the elliptic canonical bundle formula with $\chi=1$. Thus $K_{S_m}H_m\ge3$.

It remains to consider $g=1$, $w=3$, $\chi=0$. The elliptic ruling base is a quotient of $S$. The general fibre of this ruling has $H_S$-degree two and is connected, since a splitting would give moving rational components mapping with degree one to the ruling lines. There is a horizontal curve of $H_S$-degree zero above the vertex. Indeed on a resolution of the map to the ruled model some curve dominates the exceptional section, by properness and surjectivity. It has degree zero because the whole section maps to the vertex. It cannot be contracted by the birational morphism to the smooth surface $S$, whose exceptional components are rational, since it dominates an elliptic curve.

For Kodaira dimension one the minimal elliptic fibration has base genus one or two, since at most one form comes from the elliptic fibre. If its base has genus two then the sign moves the base and the canonical degree is at least six. In genus one the extra form makes the linear monodromy trivial. The fibration has only smooth fibres up to multiplicities by $\chi=0$. On the complement of the multiple fibres it is locally a translation family of a fixed elliptic curve. A polarization of fibre degree $a$ reduces the structure group to the translations of order dividing $a$, by taking the origins at which the line has class $a[0]$. The local inertia at a multiple fibre is a translation of its multiplicity order by the cyclic description of a multiple smooth elliptic fibre. The abelian product relation therefore excludes just one multiple fibre. There must be at least two by Kodaira dimension one. Their canonical contribution is at least a full fibre. If the sign moves the elliptic base this gives degree at least three. Otherwise the fibre degree is positive and even, hence at least two. Equality forces every blowup multiplicity of $H_S$ to vanish. The horizontal curve of degree zero then persists on $S_m$. This is impossible by index, since $S_m$ has no negative curves. Indeed the finite translation cover just described extends after normalization to an étale cover of the total space by a product of a curve and an elliptic curve. Locally at the multiple fibres this is the free translation quotient of a disc times the elliptic curve, and on the product every curve moves by translations or is a fibre.

In the abelian case let $A=S_m$ and $F$ be an elliptic fibre of the ruling over $D$. Then $H_m F=2$. The positive blowup multiplicities $b_i$ sum to two by the canonical degree, and $H_m^2=6+\sum b_i^2\ge8$. Write $P\subset A$ for the image of the horizontal degree-zero curve and $d_0=PF>0$. Its multiplicities at the centres are at most $d_0$ by intersection with the elliptic fibres, also for infinitely near points by monotonicity. Thus $H_mP\le2d_0$. Orthogonal projection to the plane of $H_m,F$ gives
$0\le P^2\le d_0 H_mP-H_m^2d_0^2/4\le0$.
Equality implies $H_m^2=8$ and $P$ passes through both simple centres with multiplicity $d_0$. It is a smooth elliptic curve since $P^2=0$, hence $d_0=1$. It is preserved by the involution, since any other such curve would have the same numerical class by equality in index and yet meet it at a centre. It is a fixed section of the invariant ruling. With $P$ as zero the surface is a product and the involution is fibrewise inversion. Its four fixed sections have total $H_m$-degree eight. Both positive centres are on the strict transforms of $P$. Each subtracts one from the fixed degree, since the new exceptional curve has nontrivial induced involution. This gives degree six instead of $2l=8$.

We have proved $q_-=0$. Now $K_SH_S=0$, so the minimal canonical class is numerically trivial by index and $H_S$ descends to the minimal model. The latter is K3. Indeed $p_g(S)=1$, and on an abelian surface the involution would preserve the wedge of its two invariant one-forms. Hence $g=0$ and $w=2$.
\end{proof}

\begin{proposition}\leavevmode\label{kt:cone}%
\statementmark{3}{Proposition}{Exclusion of a cone in dimension six}
The quotient image cannot be a cone when $n=3$.
\end{proposition}
\begin{proof}
By Lemma~\ref{kt:coneirreg} the quotient is the ordinary quadric cone $T_0$. The contracted K3 model $S_0$ has only rational double points. The double cover is flat with branch in $|-2K_{T_0}|$, by the finite duality argument of Section~\ref{sec:all-immersion} identifying the anti summand with $K_{T_0}$. On the crepant resolution $\FF_2$, write $R$ for the exceptional section, $F$ for a ruling and $H_T=R+2F$. The exceptional multiplicity $m$ of the pulled-back branch is at most one. In fact normalizing the double cover over $R$ gives discrepancy $-\lfloor m/2\rfloor$ times the pullback of $R$, impossible for $m\ge2$.

If $m=1$, the strict branch meets $R$ in degree two. A general plane through the vertex cuts $R$ and two rulings on the resolution. On a closed disc of $R$ containing both branch contacts with their multiplicities but neither ruling point, take coordinates $x,s$ with $R=(s=0)$. A transverse deformation has equation $s p(x)=t$ with $p$ nonvanishing on the disc, by the description of $H_T$. The restricted double cover has equation
$v^2=t\,b(x,t/p(x))/p(x)$
up to an invertible square, with $b(x,0)$ vanishing twice on the disc. For small general $t$ it is an annulus with two branch points. At each boundary point the right-hand side has winding number one as $t$ goes around zero, so monodromy interchanges the two boundary lifts. The oriented boundary circles are opposite in the first homology of the annulus. Its core is therefore negated. It remains nonzero on the whole curve, since the complementary disc contains six simple branch points and has connected inverse image. A path between the boundary circles in that inverse image closes a transverse arc of the annulus to a cycle meeting its core once. Thus $-1$ is a monodromy eigenvalue on the varying system, which here is the entire hyperelliptic homology. This is excluded by Lemma~\ref{per:models}. Indeed a nodal operator is unipotent, and the finite-order operators on the additive moving planes have traces $1,0,-1$ and determinant one.

Thus the branch is disjoint from $R$ and there are two exchanged $A_1$ points above the vertex. Its components have classes $a_iH_T$, $a_i>0$, $\sum a_i=4$, so there are no branch lines. The divisorial degenerations are ordinary branch tangencies, the point planes at branch singularities $p$, and the plane $E$ of hyperplanes through the vertex. A general member through $p$ is integral upstairs by Bertini, since projection from a nonvertex point has surface image. The embedded local calculation of Section~\ref{sec:all-fixedbranch} gives a node of thickness $M_p\ge2$. At $E$ two ruling lines lift to elliptic curves with two exchanged nodes of thickness two. Their vanishing circles are homologous up to sign, so the monodromy on $\Gamma=H_1(C,\ZZ)$ is the fourth power of a transvection in a primitive core $\delta_E$. The only nonreduced sections occur at planes cutting a doubled ruling or containing a branch component. These form a smooth conic in $E$ and at most finitely many further points. Thus Lemma~\ref{ang:local} gives trivial angular component action on each point plane of $p$, whose intersection with the conic is finite. Indeed each meridian at a reduced centre fixes the chosen component for every basing path, hence fixes every component by transitivity. On $E$ the action factors through the group of a plane minus a smooth conic, of order two by the ordered-pair cover. Hence $m_p=1$ and $m_E\le2$.

The nonlinear arcs give the two signed coordinate lines, permuted transitively. Their squared lengths are $2s$ for a common $s$. Indeed on either coordinate the dual arc divisibility in Proposition~\ref{per:character} allows ratios $1,4,1/4$ for two weights. Ratio four would give both generators of the dual of the smaller arc lattice by dividing the larger arcs by their weight. Their character vanishes, contrary to $\delta\ne0$. Evaluation of an arc divided by $s$ gives on $\Lambda$ the integral pullback to $\Gamma$ with pairing $4\lambda/s$, by the four-label first moment of Proposition~\ref{jac:moments}. Both ranks are six. Comparing the ordinary branch transvections shows that each primitive moving vector maps to twice its corresponding circle up to sign. Indeed if its coefficient is $u$, the transverse formulas give $u^2=4$. Dividing the map by two identifies the rational spaces so that $2\Lambda\subset\Gamma$, $\lambda=sJ_C$, and the ordinary branch periods are the primitive branch circles. Here $J_C$ is the curve pairing.

For a point plane $P=p,E$ let $\delta_P$ be its core, $d_P$ the positive generator of $J_C(\delta_P,\Lambda)$ and $r_P\delta_P$ its primitive moving vector. Then $r_p=M_pd_p$, $r_E=4d_E/m_E$.
Since $d_P\in\tfrac12\ZZ$, $r_E$ is integral. Apply the displaced-pencil calculation of Section~\ref{sec:all-fixedbranch} first to $\Lambda/(\Lambda\cap\Gamma)$. The ordinary meridians and $E$ act trivially, and the image of each remaining generator is invariant by displacement at its point plane. Thus the action on the quotient is trivial. As $m_p=1$, the whole primitive generator at $p$ belongs to $\Gamma$, giving $\Lambda\subset\Gamma$ by Corollary~\ref{per:generation}.

For the reverse displacement use $\Gamma/\Lambda$. The ordinary differences already lie in $\Lambda$. The calculation applies also to the vertex. Indeed the intersection of two point planes, including $E$ as one of them, has generically reduced members. On a line displaced from a general line in the chosen plane, the vanishing circles in its Milnor balls can be transported along the plane. Near the meridian of every other point plane the corresponding balls are disjoint and the transported circles are fixed. For $E$ these are the two balls over the vertex, and along the intersection with another plane there are generically two distinct rulings. Other meridians are ordinary and trivial on the quotient, so the product relation gives invariance under the chosen meridian as well. The circles generate $\Gamma$ by van Kampen on the resolved K3 pencil, since resolving a thickness-$M$ node inserts rational bridges with the same core at every neck. Thus $M_p\delta_p,4\delta_E\in\Lambda$, giving $d_p=1$, $d_E\mid m_E$.

In the even-subset model of $\Gamma/2\Gamma$ the vertex core represents the four points on one ruling. Indeed the inverse image of the boundary separating the two groups of four consists of two homologous circles up to sign. Cutting along slits pairing the four points on one side identifies the boundary of a lifted sheet with their subset. Each branch component contributes $a_i>0$ points on either side. Ordinary branch circles give all pairs on each component by the symmetric monodromy of general hyperplane sections of an integral curve. Choose a pair with one point on either side. Its intersection parity with the vertex core is one, so $d_E$ is odd. Together with $d_E\mid m_E\le2$ this gives $d_E=1$. Each $[\delta_P]$ is invariant of order $r_P$ by primitivity. The toric order bound over an integral nodal plane of Section~\ref{ch:general} gives $M_p=2$ and excludes $m_E=1$. Thus $m_E=r_E=2$, and $2\Gamma\subset\Lambda$ by vanishing generation.

The vertex class is nonzero in $\Gamma/\Lambda$, so some $a_i$ is odd. Otherwise it would be a sum of the ordinary endpoint pairs. As $\sum a_i=4$, a conic occurs. It meets some other component at two distinct nodes $p,q$, since their intersection number is at least two. Their classes in $\Gamma/\Lambda$ coincide by the endpoint description. They lie on different rulings. A general plane through their chord cuts a smooth conic meeting both branch germs transversely at each point. Indeed the chord meets the cone only at these two simple intersections, and Bertini applies elsewhere. Four remaining simple branch points give connected normalization upstairs. Hence the two vanishing circles are independent and the only degenerations are these two nodes. The primitive axes $2\delta_p,2\delta_q$ have half-sum in $\Lambda$, contrary to Lemma~\ref{geo:joint}.
\end{proof}

\subsection{A disconnected tangent divisor}

We complete Corollary~\ref{sur:result} in the case of the Veronese plane. Use the notation $s_t,s_b,m_t,m_b$ of Section~\ref{ch:surfaces} for the weights and geometric component numbers at a surface tangency and a branch tangency.

\begin{lemma}\leavevmode\label{kt:veronese}%
\statementmark{3}{Lemma}{The Veronese plane}
For the Veronese plane $m_t=1$.
\end{lemma}
\begin{proof}
The branch is a plane sextic. No branch line in the given embedding exists. If $m_t>1$, the incident arc divisibilities of Section~\ref{ch:surfaces} give $m_t=2$, $m_b=1$, $s_b=2s_t$ for every nonlinear branch component. Use the hyperelliptic lattice $\Gamma=H_1(C,\ZZ)$ and normalize the rational comparison so that the primitive moving period at a surface tangency is the core $\eta$ of either of the two exchanged necks, with suitable orientation. The homological monodromy on the pencil is a double transvection there by Section~\ref{sec:all-signed}. Hence $\lambda=g_t J_C$, $g_t=2s_t$, and the ordinary branch periods are exactly the node circles by the simple Picard--Lefschetz formula. Suppose first that the branch is smooth. These vanishing circles and the cores $\eta$ then generate $\Gamma$ by the pencil on the K3. They also generate $\Lambda$ by Corollary~\ref{per:generation}. Thus $\lambda=J_C$ by primitivity and $M_{\mathrm{pol}}=2$, so $2\mid\mu$.

Every class of $V_S=H^2(S,\ZZ)^-$ gives an integral dual parabolic class on this pencil. Indeed the pullback to the blown-up pencil has zero degree on each component of each fibre, since the two pieces at a surface tangency are individually invariant. Thus the class vanishes integrally on the retracting neighbourhoods of the singular fibres. Its Leray class on the open lies in $P$ even though the coinvariants can have torsion. The projection calculation of Section~\ref{sec:all-signedlattice} gives $V_S\subset H$ with its ordinary pairing, since there are no contracted anti classes and $\lambda=J_C$. The invariant rank on the K3 is at most two, by the smooth quotient. Thus $V_S$ has rank at least twenty and discriminant length at most two. The even unimodular part at two contains a hyperbolic plane by nonsingular reduction of the half-norm and lifting. Its primitive isotropic vector with a unit pairing contradicts Lemma~\ref{per:cusp}, by lifting to $\ell^\perp$ and using $2\mid\mu$.

Suppose now that the sextic is singular. Every point hyperplane at a branch singularity has $m_p=1$ by Lemma~\ref{sur:exceptions}. We use the normalization above, dividing the comparison of Lemma~\ref{sur:disp} on curve homology by two. In that lemma $\Lambda\subset M=2\Gamma$, since every ordinary branch period there has coefficient two. Hence $d_p=2$ in its notation. Thus $M_p=2$, $\alpha_p=4$, giving $\Lambda\subset\Gamma$ and primitive period $2\delta_p$ after division. All singularities of the sextic are nodes. The resolved K3 pencil gives full vanishing generation, so $2\Gamma\subset\Lambda$. The ordinary branch periods $\delta_b$ pair with $\Lambda$ with ideal $\ZZ$ by the transvection comparison and $m_b=1$, hence $\lambda=J_C$.

Since $(T_i-1)M\subset\Lambda$ before division by two, the classes $[\delta_p]\in\Gamma/\Lambda$ give invariant torsion points. They have order two by primitivity. The labels of distinct nodes in $\Gamma/\Lambda$ are distinct. Indeed a general conic through the two nodes gives two independent necks, since the eight remaining simple intersections give connected normalization of the lift. Equality would contradict Lemma~\ref{geo:joint} by the half-sum. The endpoint description modulo two makes every self-node label zero and the labels of two intersections of the same components equal, since ordinary branch circles generate all pairs on each component. By Bézout the only singular possibility is six lines.

Take three of the six lines and denote the vertices of their triangle by $p_1,p_2,p_3$. A general conic through them is smooth and meets the other three lines in six distinct points, since the net of conics through three noncollinear points has precisely those reduced base points. At each vertex it meets both lines transversely by Bézout. The six simple branch points give connected normalization upstairs, so the three vanishing circles are independent. The only local discriminant branches are the three point hyperplanes, with twists supported in disjoint necks. Their three endpoint pairs together give both endpoints on each of the three chosen lines. Thus $\delta_{p_1}+\delta_{p_2}+\delta_{p_3}\in\Lambda$, contradicting Lemma~\ref{geo:joint} for the three primitive periods $2\delta_{p_i}$.
\end{proof}

\subsection{The two integral normalizations}

Henceforth suppose $S$ is the minimal K3 model in Corollary~\ref{sur:result}, with quotient image not a cone. Then $w\ge3$, $l>0$, and all geometric divisorial fibres of $f$ are integral by Lemma~\ref{kt:veronese}. Put $S_0,T_0$ for the contracted normal models of $S,T$, respectively. Write $V_S=H^2(S,\ZZ)^-$, $V_0\subset V_S$ for the perpendicular to all contracted classes. We use
\[
 g=n+1-l,\qquad w=2n-l,\qquad
 \Gamma=H_1(C,\ZZ)^-,\qquad M=(1-\tau)H_1(C,\ZZ).
\]
The local descriptions of Sections~\ref{sec:all-branch}--\ref{sec:all-fixedbranch} apply by Section~\ref{ch:surfaces}, including its immersion and separation arguments in dimension six. In particular $T_0$ has rational double points, its branch misses them and is embedded, and the point hyperplanes have the local nodal descriptions of Section~\ref{sec:all-fixedbranch}. On the crepant resolution of $T_0$ the branch belongs to the bi-anticanonical system. It can be singular. Write $B_i$ for its components after normalization, $h_i$ for their hyperplane degrees, $b$ for their number and $G=\sum_i g(B_i)$. The degree-two incidence calculation of Sections~\ref{sec:all-signed} and~\ref{sec:all-signedlattice} identifies $V_{0,\QQ}$ with the transcendental space of $X$ up to rational rescaling of the form. The generic members over discriminant divisors are integral on $S_0$ or have individually invariant components, so no other vertical anti classes occur. In particular $\rk V_0=r-2$ and $V_{0,\QQ}$ contains no rational algebraic class.

Let $y$ be the weight of the ordinary surface tangency. Use signed coordinates on $W$ with $(u,v)=-y\,u\cdot v$, writing $e_i$ for their basis. The surface arcs generate the even-sum sublattice $D_w\subset\ZZ^w$ by Section~\ref{ch:surfaces}. Thus $D_w\subset W_0\subset J\subset D_w^*$ by Proposition~\ref{per:character}, with the star denoting the ordinary Euclidean dual. At a surface tangency the primitive moving period in $\Lambda$ is $\eta-\tau\eta$ for one of the two pinching circles $\eta$. In genus zero this difference is twice a core. By Lemma~\ref{sur:disp} we have
\[
 \Lambda\subset\Gamma,\qquad J_C|_\Lambda=c_0\lambda,\qquad c_0=2/y\in\ZZ .
\]
Thus $y\in\ZZ$ gives precisely $(y,c_0)=(2,1),(1,2)$, called orientations $A,B$, respectively. The weights at an ordinary branch tangency are $1$ or $4$ in $A$, and $2$ in $B$, by the incident arc divisibilities of Section~\ref{ch:surfaces}. The corresponding periods are $\delta_b,2\delta_b$ in $A$ and $2\delta_b$ in $B$, where $\delta_b$ is the branch circle.

In these coordinates the arc at a tangency of the pencil to an ordinary branch prime lies on a coordinate axis, also for $w=4$. Indeed by duality the pencil acquires a base point at a general point of the corresponding branch curve. Its axis meets the quotient transversely there, since the second hyperplane of the pencil can have general differential at the point. A meridian moves just this base point around the branch, reversing one sign and preserving all other signed positions. The arc spans the negative eigenspace of this reflection. In particular the arcs at branch weights $1,4$ in $A$ are $e_i,2e_i$ up to sign, and those of weight $2$ in $B$ are $2e_i$, by their squares. The same description of the sign change holds for an ordinary base point on a branch line.

\begin{lemma}\leavevmode\label{kt:shift}%
\statementmark{3}{Lemma}{The fixed lattice and the shift}
\begin{enumerate}
\item In both orientations $2x\in W_1$, and for every $v\in H$ one has
\[
 P_X\bigl(2h-2y\,x\cdot x+q(v)/2+2\ZZ\bigr)\subset\ZZ .
\]
\item In orientation $A$ one has
\[
 W_0=J=\ZZ^w,\qquad x\equiv(\tfrac12,\ldots,\tfrac12)\bmod J,\qquad \mu=1 .
\]
There is no branch weight four and $V_0^\vee\subset H$ with the ordinary K3 form.
\end{enumerate}
\end{lemma}
\begin{proof}
By Proposition~\ref{per:character}, $x\in D_w^*$ and $J\ne D_w^*$. For even $w$, $2x\in D_w$. For odd $w$ the discriminant group is cyclic of order four, whence $J\subset\ZZ^w$ and $2x$ pairs integrally with $J$. This proves the first assertion. All geometric component numbers are one. Thus the local pairing in Lemma~\ref{per:disc} is integral, so $2x\in P$ and $v\in H\subset P$ give the full integrality condition of Proposition~\ref{per:formula} with $b'=2$. Dividing its square by two gives the progression. In particular the reflected offset relative to its initial point is
$-2t-4h+4y\,x\cdot x\equiv-2t-4h\bmod\ZZ$.
Indeed by Proposition~\ref{jac:bounds} one can reflect each progression by $z'\mapsto-2t-z'$. For any distinct $n+1$ arguments $z_0',\ldots,z_n'$ in the resulting progressions or their $2$-adic closures, Lagrange interpolation of the leading coefficient $d/n!$ gives
\[
 v_2(d)\ge v_2(n!)-\max_i\sum_{j\ne i}v_2(z_i'-z_j').
\]
Thus the tests of Sections~\ref{sec:all-ineq} and~\ref{sec:all-Bsingular} using just differences within the original progressions and nonintegral residues of reflected offsets are unchanged.

In orientation $A$ all point periods lie in $M$ by Lemma~\ref{sur:disp}. The endpoint model of Sections~\ref{sec:all-signed} and~\ref{sec:all-signedlattice} identifies $\Gamma/M$ with even subsets of the $2l$ endpoints modulo the full set, with pairing given by intersection parity. The image of $\Lambda$ is generated by pairs on the branch components of weight one by Corollary~\ref{per:generation}. At least one such component has degree at least three, since otherwise $J_C|_\Lambda$ would be even. A component of degree two cannot itself have weight one, since its circle would pair evenly with every generator. The weight-one arcs give the vectors $e_i$, so $W_0=J=\ZZ^w$ by properness of $J$. Hence $x$ is as stated and $\mu=1$ by Corollary~\ref{per:glue}. A branch weight four would give a dual arc $e_i/2$, contrary to Proposition~\ref{per:character} since $0=\delta(e_i/2)=(x,e_i/2)=-x_i=\tfrac12\pmod\ZZ$. Finally the $e_i/2$ belong to $P$, so the third integral projection of Section~\ref{sec:all-signedlattice} gives $V_0^\vee\subset H$. Indeed one can correct arbitrary fibre degree on the blown-up pencil with a single exceptional section and subtract its signed half-difference in $P$. Since $m_i=1$, $(T_i-1)\Lambda=E_i$ is saturated. The nonzero Smith invariants of $T_i^{-\mathsf t}-1$ agree with those of $T_i-1$. Thus the local dual coinvariants are torsion free, as required for integral parabolicity.
\end{proof}

\subsection{Coverings of the smooth locus}

Consider the group $A_0=M/(M\cap\Lambda)$. By the pencil and smooth-locus calculation of Section~\ref{sec:all-fixedbranch} it gives a connected abelian covering of the smooth locus of $S_0$. This uses $(T_i-1)M\subset\Lambda$ from the displaced pencil. The map on curve homology is the difference $1-\tau$ modulo $\Lambda$. It kills the differences of ordinary vanishing circles and the multiples by the thickness at the special points, precisely the relations required in the smooth locus. Hence $\tau$ acts by inversion on $A_0$. The local images, called labels below, generate $A_0$ by simple connectivity of $S$. By the toric order bound they have order at most two. Write $a=\dim_{\FF_2}A_0$.

Denote by $e$ the number of exchanged pairs of singular points, all of type $A_1$. Let $f_0,j_0,k_0$ count the fixed singularities of types $(M_p,d_p)=(2,1),(4,1),(2,2)$, respectively, in the notation of Lemma~\ref{sur:disp}. These are all the possibilities. Their labels are the classes of $2\delta_p$, and the exchanged labels are represented by a difference at one pair. The only zero labels are those counted by $f_0$. In $B$ all generators belong to $M$ by their coefficients. Thus $d_p=2$ by displacement and $f_0=j_0=0$. If $g=0$, orientation $B$ is impossible since $M=2\Gamma$ and $J_C|_\Lambda/2$ would be even.

Let $z=K_T^2$, with $T=S/\tau$, and $z_0$ the canonical square on the minimal resolution of $T_0$. Blowing up nodes once and tacnodes twice and applying adjunction gives $z=z_0-f_0-2j_0-k_0=G-b$, $r-2=12+z-e-j_0$.
The last formula removes the exchanged exceptional differences, including the two ends at each $A_3$, from the anti-lattice. In particular the discriminant of $V_0$ is a power of two by two-elementarity of $V_S$ and the mutually orthogonal differences of square $-4$.

Suppose $a>0$. Resolve the normalization of $S_0$ in the covering. The surface obtained is K3 or abelian by the canonical bundle formula and the local link calculation of Sections~\ref{sec:all-fixedbranch} and~\ref{sec:all-coverA}. The action of $A_0$ is symplectic. For a K3 covering the fixed-point count gives $2e+2j_0+k_0=16-2^{4-a}$, $1\le a\le4$.
Indeed each nonidentity involution fixes eight points, with stabilizer of order two by the tangent representation. Hence each nonzero label occurs $2^{4-a}$ times, counting each exchanged pair twice and each tacnode twice because the residual $A_1$ has two fixed points on its resolution. For an abelian covering $j_0=f_0=0$, $2e+k_0=16$ and $a\le5$. The translations form a subgroup of two-torsion and the remaining involutions are inversions, each fixing sixteen points. Each inversion label thus occurs $2^{5-a}$ times.

\begin{lemma}\leavevmode\label{kt:split}%
\statementmark{3}{Lemma}{Exclusion of abelian surfaces}
The resolution of the normalization of $S_0$ in the $A_0$-cover is not an abelian surface.
\end{lemma}
\begin{proof}
Suppose the resolution is an abelian surface. Dividing first by the translations, we obtain $S_0=A/\{\pm1\}$ for an abelian surface $A$. The involution $\tau$ lifts since its action on the covering group is inversion and preserves the translation subgroup. Choose a lift fixing a point above a smooth point of the branch away from the singularities. The quotient map is locally an isomorphism there, so this lift acts on the tangent space with eigenvalues $1,-1$. Taking the fixed point as origin, the two connected eigensubgroups are elliptic curves. The anti part of degree two away from the exceptional roots is the tensor product of their first cohomologies, by the isogeny from the product. This space is split of rank four, since tensoring a line in the first factor with the second factor gives a totally isotropic plane. Its intersection with $H$ is a saturated isotropic plane. Extend a basis of this saturated plane to a basis of $H$. Its Gram matrix has the form $\left(\begin{smallmatrix}0&B'\\(B')^t&C'\end{smallmatrix}\right)$ with $B'$ of size two, so $|\det H|=(\det B')^2$. If $v_2(\det H)<0$, some entry of $B'$ has negative valuation. The basis vector of the plane corresponding to its row is isotropic, in contradiction with Lemma~\ref{per:cusp}.

In $A$ the integral $V_0$ has all pairings even. Indeed the perpendicular to the sixteen exceptional curves on the Kummer resolution is the abelian cohomology with its pairing doubled, by the transfer and primitive-closure calculation of Section~\ref{sec:all-coverAlow}, in the paragraph on the odd ruling degree. The perpendicular here is taken inside the anti-space, so $V_0$ lies in that lattice. Lemma~\ref{kt:shift} gives $V_0^\vee\subset H$, whence $v_2(\det H)\le-4$.

For $B$ use the branch graph on the resolution of $T_0$, with one vertex for each irreducible component and one edge at each of its nodes, including intersections of different components. Let $c_1$ count the connected components and $\epsilon_1=1$ if each has even total hyperplane degree, zero otherwise. Thus $c_1+\epsilon_1\ge2$. The determinant calculation of Subsection~\ref{sec:all-Bsingular-sub3} gives
$v_2(\det H)\le e+2a-14-2(c_1+\epsilon_1)$.
Indeed the subgroup of the polarization kernel generated by normalized periods has order $2^{a+2l-c_1-\epsilon_1}$, by the endpoint description on the connected components. There are $4l+2z$ ordinary branch entries of weight two, $e$ exchanged entries of weight two, and $k_0$ fixed entries of weight four. All other entries have weight one. In fact $[D_o:\Lambda]=2^{a+2l-c_1-\epsilon_1}$, so Lemma~\ref{per:disc} gives $v_2(\det L)=4l+2z+e+2k_0-2(a+2l-c_1-\epsilon_1)$. Now use $|\det H|=|\det W_0|/|\det L|$, $|\det W_0|\le4$, $12+z-e=4$ and $2e+k_0=16$. The bound is negative since $e\le8$ and $a\le4$ if $e>0$, by the two occurrences for an exchanged pair. This proves the lemma.
\end{proof}

Put $\epsilon=1$ if every $h_i$ is even and zero otherwise. Write $a_S=v_2(|\det V_S|)$. We use the two-elementary calculation of Section~\ref{sec:all-signedlattice},
\[
 \rk V_S=12+z,\qquad a_S=12-z-2b,\qquad
 \rk V_S-a_S=2G .
\]
Indeed invariant line bundles descend to $T$ after correction by ramification components, with $b-1$ independent choices of sign up to simultaneous reversal. The invariant and anti-invariant lattices are primitive perpendiculars in the unimodular K3 lattice. Their discriminant groups are killed by two by adding and subtracting the involution.

\begin{lemma}\leavevmode\label{kt:isotropic}%
\statementmark{3}{Lemma}{A hyperbolic plane in case A}
In $A$, $V_0$ contains a unimodular hyperbolic plane. In particular $G>0$.
\end{lemma}
\begin{proof}
We use that an indefinite integral lattice of rank at least three and determinant up to sign a power of two is isotropic over $\QQ$. In rank at least five this is Meyer's theorem. At odd primes unimodularity gives isotropy by reduction and lifting. In rank three apply Hilbert reciprocity to the even Clifford quaternion algebra, split precisely at the places of isotropy. In rank four anisotropy at two would require square determinant there, since an anisotropic four-space over $\QQ_2$ is a multiple of the norm of the quaternion division algebra. Then the determinant would be a rational square. In that case isotropy at each odd prime and over $\RR$ gives splitting there, so Hasse reciprocity gives splitting at two. Hasse--Minkowski proves the assertion.

Apply this to $V_0$ of signature $(2,r-4)$. A primitive isotropic $u\in V_0$ has divisibility one in $V_0$. Indeed let $m'=\operatorname{div}(u)$, the positive generator of $(u,V_0)$. Primitivity of $u$ gives a functional taking $u$ to one, represented by $v'\in V_0^\vee$. Thus $u/m'\in V_0^\vee\subset H$ is isotropic and pairs to $1/m'$ with $v'$. If $m'>1$, any prime dividing $m'$ gives a contradiction to Lemma~\ref{per:cusp}. For $v\in V_0$ with $uv=1$, the two classes $u,v-v^2u/2$ span the required plane. It splits also in $V_S$, whence $2G\ge2$.
\end{proof}

In $A$ the endpoint count gives $v_2(d)=n-l-1+b+\epsilon+a$, $d=2^{v_2(d)}$.
Indeed the image of $\Lambda$ in $\Gamma/M$ has dimension $2l-b-\epsilon$ by Lemma~\ref{kt:shift}, and the alternating determinant on $\Gamma$ has Pfaffian $2^g$ by the transfer of the quotient homology. There are $4l+2z$ ordinary branch entries of weight one by Hurwitz. The remaining weights are two except those counted by $e,j_0,k_0$, with weights $4,4,8$, respectively.

\begin{lemma}\leavevmode\label{kt:graph}%
\statementmark{3}{Lemma}{The graph of branch lines}
In orientation $A$ consider the graph on the branch lines with an edge at each node counted by $k_0$. Its first Betti number is at least $a+\epsilon$.
\end{lemma}
\begin{proof}
At such a node $\delta_p$ pairs evenly with every element of $\Lambda$. Both endpoints of its arc must therefore lie on lines. Indeed on any nonlinear component, of degree at least three, ordinary branch circles give all pairs, including a pair with exactly one common endpoint. The two lines are distinct, since a line is smooth.

Let $h_0$ be the dimension of the span of these $k_0$ pairs in $\Gamma/M$. The graph has vertices only on lines, each contributing one endpoint. Since the full endpoint set also contains points on a nonlinear component, passage modulo the full set gives no relation on the edge vectors. Thus $h_0$ is the rank of the graph boundary map over $\FF_2$, and its kernel has dimension $k_0-h_0$, the first Betti number.

In the identification $\lambda=J_C|_\Lambda$, Lemma~\ref{per:disc} gives
\[
 D_o=M/2+\sum_{d_p=2}\ZZ\delta_p/2,\qquad
 \log_2[D_o:\Lambda]=2n-2l+b+\epsilon+a+h_0 .
\]
Indeed $D_o$ is generated by the primitive periods divided by their weights. At a surface tangency or an exchanged pair this gives half a difference, at an ordinary branch tangency a single circle, and at a fixed point $\delta_p/d_p$. Before adjoining the extra halves these generate $M/2$ by applying $(1-\tau)/2$ to the vanishing circles on the K3 pencil. A thickness-$M_p$ node inserts a rational bridge chain with the same circle at each neck, so these circles still generate by van Kampen. Now $2\Gamma\subset M$, $[\Gamma:M]=2^{2l-2}$ and $[\Gamma:\Lambda]=d/2^g$, proving the index.

There are $6n+12-5l-z-e-j_0$ entries other than the ordinary branch entries. Hence $\sum_i v_2(u_i)=6n+12-5l-z+2k_0$ by the weights above. As $|\det W_0|=2^w$, Proposition~\ref{per:saturation} and Lemma~\ref{per:disc} give
$v_2(|\det H|)=-a_S+2(\epsilon+a+h_0-k_0)$.
Each of the $e+j_0$ orthogonal exceptional differences of square $-4$ pairs evenly with $V_S$ by anti-invariance. Therefore the index in $V_S$ of the sum of their span and $V_0$ is at most $2^{e+j_0}$, by orthogonal projection. Thus $v_2(|\det V_0|)\ge a_S$. Since $V_0^\vee\subset H$ by Lemma~\ref{kt:shift}, the result follows.
\end{proof}

\begin{proposition}\leavevmode\label{kt:kcover}%
\statementmark{3}{Proposition}{K3 covers in case A}
There is no nontrivial K3 covering in $A$.
\end{proposition}
\begin{proof}
Choose a simple cycle in the graph of Lemma~\ref{kt:graph}. Distinct lines meet at most once, since the branch is embedded. On the smooth quotient $T$ contract precisely the disjoint exceptional curves of the first kind introduced at the nodes of this cycle. Write $T_1$ for the resulting surface. The branch on $T_1$ still belongs to $|-2K_{T_1}|$. Its components on the cycle form a polygon $D$ of $(-2)$-curves. Indeed each is a $(-4)$-curve on $T$ meeting precisely two of the contracted curves, each once. The other branch components are smooth and mutually disjoint and miss $D$.

By Lemma~\ref{kt:isotropic} there is a further component $C_1$ of positive genus. Then $C_1^2=4g(C_1)-4\ge0$ and $D^2=DC_1=0$. Thus $C_1$ is elliptic and proportional to $D$ by index. Both are nef, and two suitable positive multiples are linearly equivalent by rationality. Take the Stein factorization of the resulting free pencil. Its general fibre is elliptic by adjunction. The curves $D,C_1$ are reduced fibres up to multiplicity, since both supports are connected. The canonical bundle argument of Section~\ref{sec:all-signedlattice} shows that these two fibres exhaust the branch. Indeed on the relatively minimal rational elliptic surface write $K\equiv-\alpha F$, $\alpha=1-\sum_i(1-1/m_i)$ for a general fibre $F$ and the fibre multiplicities $m_i$. The two fibres of multiplicities $m_D,m_C$, allowing one, force
$2\alpha\ge m_D^{-1}+m_C^{-1}$.
In fact $\alpha\le m_D^{-1}+m_C^{-1}-1$. The two inequalities imply $m_D^{-1}+m_C^{-1}\ge2$, so $m_D=m_C=1$ and $\alpha=1$. Thus every multiplicity is one. The two indicated fibres are unchanged by passage to the relatively minimal model, since neither contains a curve of the first kind. Hence no blowup can have occurred. A first blowup preserving an effective bi-anticanonical branch must have centre of multiplicity at least two, thus on $D$, changing this fibre.

We obtain $C_1\equiv D$, $G=1$. There is no other node counted by $k_0$. Its exceptional curve on $T_1$ would meet $D$ twice and $C_1$ not at all. Consequently $b=k_0+1$, and the graph of Lemma~\ref{kt:graph} is a single cycle, giving $a=1$. The fixed-point count implies
\[
 k_0=4,6,8,\qquad e+j_0=4-k_0/2,\qquad
 \rk V_0=8-k_0/2 .
\]
Remove the hyperbolic plane of Lemma~\ref{kt:isotropic} from $V_0$. The perpendicular has all pairings even since $G=1$ and the plane exhausts the unimodular part of $V_S$ at two. It is indefinite with determinant up to sign a power of two. For $k_0=4,6$ it is isotropic by its rank. For $k_0=8$ we have $V_0=V_S$, so the perpendicular has rank two and determinant $-4$, again giving isotropy. A primitive isotropic vector in this summand has even divisibility in $V_0$, contrary to the proof of Lemma~\ref{kt:isotropic}.
\end{proof}

\begin{lemma}\leavevmode\label{kt:cubrep}%
\statementmark{3}{Lemma}{The labels of exchanged pairs}
Let $n=3,w=3$, in orientation $B$. In a K3 covering no other point of $T_0$ can have the same nonzero label as an exchanged pair.
\end{lemma}
\begin{proof}
Here $T_0$ is an embedded cubic with $H_T=-K$ on the crepant resolution. Join the two marked points in $\PP^3$, one being an $A_1$ point $p$ of $T_0$. If the line lies on the cubic, the calculation of Section~\ref{sec:all-fixedbranch} for a line outside the branch applies. We detail it for this degree. Its strict transform $L'$ is a rational curve of square $-1$ by adjunction. If $s$ exceptional curves meet $L'$, the projected square is $-1+s/2\le1/3$ by index, so $s\le2$. If the line contains a fixed marked point, it exhausts the two intersections with the branch. Its lift splits into exchanged rational curves. The projected square of one of them is $-2+(M_p'-1)/M_p'+s/2$, where $M_p'=2$ is the thickness at the fixed point. By the intersection calculation in Section~\ref{sec:all-fixedbranch}, the correction comes from the end of the exceptional chain. It must equal $(-1+s/2)/2$ because there are no anti algebraic classes on $S_0$. This is impossible.

For two exchanged points on the line, $s=2$. Its two intersections with the branch are simple and distinct, since a double contact would likewise give a split lift with negative projected square. A general plane through the line gives an ordinary node downstairs at each of the two indicated singularities. The allowed linear terms form a pencil and cannot all be tangent to the nonsingular projective tangent conic. The residual system on the resolution has class $H_T-L'-E_1-E_2$, where $E_1,E_2$ are the two exceptional curves. It has zero intersection with $L'$. Bertini away from the line therefore leaves only these nodes, including after pullback.

If the joining line is not on the cubic, the intersection scheme has length three. Hence the second point is fixed and the line cuts the cubic with multiplicity two at $p$ and one at the other point. It is outside the tangent cone at $p$ and transverse to the tangent plane at the second point. A general plane containing it thus gives the required ordinary nodes upstairs, with no other singularities by Bertini.

In both cases the two axes are independent by the limiting period calculation of Section~\ref{sec:all-fixedbranch}. The contraction with a hyperplane motion integrates on the pinching neck to a nonzero multiple of evaluation at the node in the limit, also at a thickness-$M$ node by the residue generator $dt\wedge dx/x$ of $xy=t^M$. At an exchanged pair the contributions to the difference add. The two evaluations are independent because the points are distinct. The halves of the primitive axes lie in $M$ and give the two labels. Equality contradicts Lemma~\ref{geo:joint}.
\end{proof}

\begin{proposition}\leavevmode\label{kt:kcoverb}%
\statementmark{3}{Proposition}{K3 covers in case B}
There is no nontrivial K3 covering in $B$.
\end{proposition}
\begin{proof}
In this case $d=2^{l-1+a}$, $2t=(n+g-1)/2+2^{1-a}$.
Indeed $[M:\Lambda]=2^a$, $J_C/2$ on $M$ has Pfaffian $2^{l-1}$, and the weights are those in the proof of Lemma~\ref{kt:split} with the K3 count $2e+k_0=16-2^{4-a}$.

For $n\ge4$ apply Subsections~\ref{sec:all-Bsingular-sub3}--\ref{sec:all-Bsingular-sub5}, with $(z_0,k_0,a)$ here in place of $(z,f,j)$ there. The covering has only nodes, $f_0=j_0=0$, and $\Lambda\subset M$ gives the second projection of Section~\ref{sec:all-signedlattice} with form divided by two. The determinant bound in Subsection~\ref{sec:all-Bsingular-sub3} uses $D_w\subset W_0$, so holds by Proposition~\ref{per:saturation}. The weight count gives $4h=2n+4+z_0+l$. Hence for $a\ge3$ the reflected offset has valuation $1-a$, unchanged by Lemma~\ref{kt:shift}. In the exception $n=4,g=1,a=3$ its residue $3/4$ modulo one is unchanged as well. This gives exactly the denominators of Subsection~\ref{sec:all-Bsingular-sub4}. For $a\le2$ and $l\ge3$ use Lemma~\ref{lem:signed-repetition} with Lemmas~\ref{geo:joint} and~\ref{per:models}. Each label would occur at least four times.

For $a,l\le2$ one has $v_2(d)\le3<n$. By the two-progression estimate \eqref{eq:all-ineq-7} of Section~\ref{sec:all-ineq} with step two, $q(v)\in\ZZ_2$ for every $v\in H$. In particular the projected norms
$u^2/2+\sum_{i=1}^e(u,r_i)^2/8$
are in $\ZZ_2$, where $u\in V_S$ and $r_i$ are the differences of exchanged exceptional curves. Thus the even-set argument of Subsection~\ref{sec:all-Bsingular-sub5} gives $e=4$. Its remaining interpolation tests use only differences within the original progressions and, for $a=2,l=2$, the reflected offset of valuation $-1$. The small determinant test and the four-root calculation there now exclude $a=2,1$, respectively.

It remains to check $n=3$, $g\ge1$. For $a\ge3$ one has $v_2(t)=-a$ and $v_2(d)\le a+2$. This violates $120dt^3\in\ZZ$. For $a=1,2$ the quartic $l=2$ and quintic $l=1$ yield respectively $(d,t)=(4,3/2),(8,5/4)$, $(d,t)=(2,7/4),(4,3/2)$.
The pair $(2,7/4)$ violates the same integrality. For the other two pairs Lemma~\ref{gn:RR} gives $P_X(1)=40/3$ for $(d,t)=(4,3/2)$ and $P_X(1)=177/10$ for $(8,5/4)$. These values are impossible at three and five, respectively. Indeed $H$ is unimodular at every odd prime $p$. The local pairing on $L$ is integral and its determinant is a power of two by Lemma~\ref{per:disc}, since the weights and $d$ are powers of two and $G_o$ lies in the polarization kernel. Also $W_0$ contains $D_w$ of determinant four. Thus over $\ZZ_p$ the summand $W_0$ splits off unimodularly from $L=P$, with perpendicular $H$ by Proposition~\ref{per:saturation}. Its rank is at least three. Over $\FF_p$ the nondegenerate reduction contains a hyperbolic plane, hence its half-norm represents one at a nonsingular vector. Hensel lifting gives a representation over $\ZZ_p$. Taking $b'=0$ in Proposition~\ref{per:formula} gives $P_X(q(v)/2)\in\ZZ$ for all $v\in H$, whence $P_X(1)\in\ZZ_p$ by continuity.

Finally let $w=3$, so $z_0=3$, $l=3$. If $e>0$ then Lemma~\ref{kt:cubrep} contradicts the required $2^{4-a}\ge4$ occurrences. Otherwise the count gives
$8\le k_0\le3+b-G$.
There are at most six components. Thus $a=1$, $k_0=8$, $b\ge5$, and some branch component is a line. It meets the other components in three nodes by adjunction. Their three labels are all the same nonzero element. Their sum must vanish by the product relation on the punctured ramification line, since each intersection gives the nonzero local link class. This is the final contradiction.
\end{proof}

\subsection{Orientation \texorpdfstring{$A$}{A} without a covering}

The remainder concerns $A_0=0$. In $A$ the only singularities are fixed nodes with primitive generator $2\delta_p$. The normal quotient $T_0$ is smooth, and $T\to T_0$ blows up precisely the branch nodes. Use $B=\sum B_i\sim-2K_T$ on $T$, now a disjoint union of smooth curves. On $S$ there are no contracted anti classes, so $V_0=V_S$.

\begin{lemma}\leavevmode\label{kt:unimod}%
\statementmark{3}{Lemma}{The unimodular case}
In $A$ the only possibilities have a single branch component $B_0$ of genus $G>0$, and $k_0'$ rational components, with
$(G,k_0')=(10,1),(6,5),(2,9)$.
\end{lemma}
\begin{proof}
Lemma~\ref{kt:graph} gives $\epsilon=0$, and its determinant computation with $a=k_0=h_0=0$ gives $H=V_S^\vee$. Indeed $V_S^\vee\subset H$, with both discriminants powers of two of valuation $-a_S$.

By Lemma~\ref{kt:isotropic} we have $G>0$. We claim $v_2(d)=n-l-1+b<n$. If two components have positive genus, the genus-one pencil calculation of Section~\ref{sec:all-signedlattice} gives exactly two elliptic components, of degree $l\ge3$ each. In fact they are nef and proportional by index, and on the relatively minimal model the canonical bundle formula forces both to be ordinary fibres and exhaust the branch. No first blowup of a smooth reduced branch preserves effectivity in the bi-anticanonical class. In the remaining case write $B=B_0+\sum_{i=1}^{k_0'} R_i$ with rational $R_i$. Since $\epsilon=0$, $k_0'>0$. By rationality $M'=K_T+B_0$ restricts with its complete system to the canonical system of $B_0$. Thus
\[
 l=H_T M'+\sum_i H_T R_i\ge k_0' .
\]
Equality would make the rational components lines and $M'$ supported on contracted exceptional curves. As $M'R_i=2$, such an effective representative is nonempty. Each exceptional curve in its support has negative intersection with $M'$ since the exceptional curves are disjoint. It therefore misses $B_0$. But a node between lines has endpoint pair orthogonal modulo two to every generator of $\Lambda$, contradicting $d_p=1$. This proves the claim.

If $a_S>0$, the dual of $V_S$ has a non-even norm by polarization and the nontrivial discriminant pairing. If the half-norm has exact denominator four at two, take $\lfloor n/2\rfloor+1$ consecutive terms in one progression of Lemma~\ref{kt:shift} and $\lceil n/2\rceil$ in the other. Every cross difference has valuation $-2$. Among $s$ consecutive terms of step two the sum of the valuations of the differences from any one term is at most $s-1+v_2((s-1)!)$, by the integrality of the binomial coefficients. Thus for $j=\lfloor n/2\rfloor$, interpolation gives
\[
 v_2(d)\ge v_2(n!)-j-v_2(j!)+2\lceil n/2\rceil
          =2\lceil n/2\rceil ,
\]
since $v_2(n!)=j+v_2(j!)$. This is impossible. Otherwise an odd norm in the dual of the scale-two summand gives a half-step offset. The even unimodular summand of rank $2G>0$ supplies both integer parities independently. Thus the four classes $0,\tfrac12,1,\tfrac32$ modulo two all occur as shifts from the same initial value. The corresponding progressions contain a full progression of step $1/2$. The $n$-th difference on it is $d/2^n$, giving $v_2(d)\ge n$. Consequently $a_S=0$, excluding the two elliptic components. Now $G+k_0'=11$ and $z=G-k_0'-1\equiv0\bmod8$ by signature, as asserted.
\end{proof}

\begin{proposition}\leavevmode\label{kt:alpha}%
\statementmark{3}{Proposition}{Case A with trivial cover}
Orientation $A$ without a covering is impossible.
\end{proposition}
\begin{proof}
Here $M\subseteq\Lambda$ since $M/(M\cap\Lambda)=0$. We use the transverse construction of Sections~\ref{sec:all-signedpositive} and~\ref{sec:all-fixednodes}. The quotient is embedded on $T_0$, since $l\ge3$ by Lemma~\ref{kt:unimod} and the degree count for the components. For $(10,1)$ the genus-ten component alone has degree at least six by the plane genus bound. In the other two cases $k_0'\ge5$.

We recall the boundary calculation needed for the construction. A transverse crossing away from $B$ gives two exchanged necks upstairs and the primitive difference of their circles. An exceptional curve of $T\to T_0$ included once and meeting the residual member transversely at one point off $B$ gives after contraction a hyperplane through a branch node. The rational bridge upstairs has two exchanged necks and their difference is twice the core, exactly the primitive generator $2\delta_p$ in $\Lambda$. If all normalized pieces lift connectedly, the anti differences are independent since relations among the necks are boundaries of pieces and are invariant. For a chosen piece, the half-sum of incident differences with boundary orientations is the sum of one lifted circle at each crossing. Its endpoint subset modulo $M$ consists of the simple branch points on that piece. Indeed test against the lifted circle of a path between any two branch points, transverse to the cut circles. Each crossing of the boundary downstairs gives exactly one intersection with the chosen lifts upstairs. Its parity is the number of the two endpoints on the chosen piece modulo two. This determines the subset modulo the full set, by the nondegenerate endpoint pairing of Sections~\ref{sec:all-signed} and~\ref{sec:all-signedlattice}. The counts can be made before contracting the bridges. Thus if the number of these points is even on each $B_i$, this half-sum belongs to $\Lambda$. A nonempty such set of crossings contradicts Lemma~\ref{geo:joint}, since the local discriminant branches are distinct by evaluation at distinct points on the embedded quotient.

For $(10,1)$ the rational quotient has Picard number two and a curve $R_1$ of square $-4$, hence is $\FF_4$. Write $H_T=uR_1+vF$ with $F$ a fibre, $v>4u$. Take a general member of $|R_1+4F|$, which meets $B_0\sim3R_1+12F$ simply in twelve points and misses $R_1$. For $u\ge2$ add a general member of $|(u-1)R_1+(v-4)F|$, and for $u=1$ add $v-4$ general fibres. The systems are generated, the lifts connected, and the half-sum on the first member gives the contradiction.

We include the intersection details for the other two cases. Put $k'=k_0'$. The only negative curves are the $R_i$, of square $-4$, and curves of the first kind. Indeed by adjunction the only additional possibility is a $(-2)$-curve disjoint from $B$, which would give an anti algebraic class by its two exchanged lifts. Every contracted exceptional curve joins two distinct branch components. A self-node would have both endpoints on one component, whence its circle itself would belong to $\Lambda$ by $M\subset\Lambda$ and the endpoint calculation, contradicting primitivity of $2\delta_p$.

The curves of the first kind disjoint from $B_0$ are disjoint from one another by negative definiteness on $B_0^\perp$. Each joins two distinct rational components by the same definiteness. The graph of these joins is a union of paths. In fact the Schur complement after eliminating the joining curves is $-(4I-D-A)$, with $D,A$ the degree and adjacency matrices. A cycle or a trivalent vertex contradicts definiteness, using the all-ones vector on the cycle or the weights $3,1,1,1$ on the star. Each joining curve is fixed in $|M'|$ by intersection $-1$. Subtract each once and denote the result by $M''$. It is nef, since it is effective, has degrees zero on the joins and $2-\deg(i)$ on $R_i$, and no curve meeting $B_0$ can be fixed by the canonical restriction.

If the number of paths is $c'$, then $(M'')^2=G-1-c'$ and $-K_TM''=G-1+c'$. Hence $c'=1$ for $G=2$. For $G=6$ a positive square gives a smooth connected general member of genus $1-c'$ by the rational-surface freeness lemma of Section~\ref{sec:all-grid}. Square zero would give $c'=5$ and a multiple of five rational ruling fibres by adjunction, impossible by intersection two on the rational branch components. Thus $c'=1$ in both cases.

Number the joins $J_i$ in path order. For any numerical class $Y'$, write $y'=Y'B_0$, $h'_i=Y'R_i$ and $u_i=Y'J_i+(h'_i+h'_{i+1})/4$. These data determine the class since $\rho(T)=2k'$. Eliminating the $-4$ entries gives
\[
 (Y')^2=\frac{(y')^2}{4G-4}-\frac14\sum_i(h'_i)^2-4u^t A^{-1}u,\qquad
 (A^{-1})_{ij}=\frac{\min(i,j)(k'-\max(i,j))}{k'} .
\]
Here $A$ is the Cartan matrix of the path on $k'-1$ vertices. For another curve of the first kind $y'$ is one or two. A nonzero joining entry gives last term of absolute value at least $4(k'-1)/k'$, impossible. With zero joining entries $y'=2$ would give positive square. Therefore $y'=1$ and a unique $h'_i=1$. Substitution gives square $-1$ only for $i=2,k'-1$, each determining at most one curve. For the two candidates the nonzero entries of $u$ are $1/4$ at indices $1,2$ and $k'-2,k'-1$, respectively. Their pairing is
\[
 \frac1{4G-4}-\frac14
 \sum_{i=1}^2\sum_{j=k'-2}^{k'-1}(A^{-1})_{ij}
 =\frac1{4G-4}-\frac9{4k'} .
\]
It equals $-2/5$ for $G=6$ and zero for $G=2$. In particular at most one of them occurs for $G=6$.

For $G=6$ at least one such curve exists. The generated system $|M''|$ has dimension five and square four, thus maps birationally onto a surface of minimal degree. This surface has Picard number at most two and is $\QQ$-factorial by the classification of minimal-degree surfaces. Hence at least eight independent classes are contracted from the rank-ten surface. The joins and interior vertices give only seven. Pairing $H_T$ with such a further curve gives $H_TB_0/20\ge1/4+(2+3)/2$, since all $u_i(H_T)\ge1/2$ and the first two row sums of $A^{-1}$ are two and three. For $G=2$, $H_T B_0=\sum H_T R_i+2H_TM'\ge11$, since $|M'|$ moves.

Let $J'$ be the sum of contracted curves meeting $B_0$ once. Then $N=H_T-B_0-J'$ is nonnegative on every negative curve. Indeed there is at most one removed curve through any $R_i$, the removed curves are mutually disjoint and disjoint from the joins, and the uncontracted curves of the first kind have positive degree. Also $-K_TN=l-2(G-1)-\#\{ \text{components of }J'\}\ge3$ by the two bounds just proved. Thus $N$ is nef and generated by the two rational-surface lemmas of Section~\ref{sec:all-grid}. Its general member is smooth connected or a disjoint union of general rational fibres, each meeting $B$ in four points. It misses $J'$. Use it with $J'$ and a general $D'\in|B_0|$. This last system is generated by rationality and its complete restriction of degree $4G-4$ to $B_0$. It is big, meets $B_0$ simply and misses all other branch components. Each removed curve meets $D'$ once off the branch. All crossings can be chosen transverse by Bertini. The other contracted joins miss the member. Every normalized piece lifts connectedly, by the positive simple branch degrees. There is a crossing on $D'$ by connectedness of the big nef divisor of class $H_T$, and the endpoint count on $D'$ gives the required half-sum.
\end{proof}

\subsection{Orientation \texorpdfstring{$B$}{B} without a covering}

In orientation $B$, $A_0=0$ implies $S=S_0$ and $T=T_0$ are smooth, $\Lambda=M$, $g\ge1$ and $d=2^{l-1}$. Write $B=\sum_i B_i$ for the smooth branch. Retain $a_S$ and $\epsilon$ as above.

\begin{lemma}\leavevmode\label{kt:beta}%
\statementmark{3}{Lemma}{The eight branch components in case B}
In $B$ all eight branch components are rational and all their degrees are even.
\end{lemma}
\begin{proof}
The second period inclusion of Section~\ref{sec:all-signedlattice} gives $V_S(1/2)\subset H$. Its proof uses division by two on $M$ of the anti cocycle and the torsion-free local dual coinvariants. The subgroup $G_o^\perp$ is generated by the ordinary branch circles modulo $M$ and has order $2^{2l-b-\epsilon}$ by the endpoint description. The branch tangent count $4l+2z$ gives $v_2(\det L)=2G+2\epsilon$ by Lemma~\ref{per:disc}. If a nonlinear component occurs then its normalized dual arcs are the $e_i$. Thus the character kills $\ZZ^w$. Since $J^\vee\subset D_w^*$, nonvanishing forces $J^\vee=D_w^*$, $W_0=J=D_w$, $x\equiv e_1\bmod J$. Now
$2-2G-2\epsilon=v_2(\det H)\le v_2(\det V_S(1/2))=-2G$.
Hence $\epsilon=1$, with equality of the lattices. If every component is a line then $G=\epsilon=0$ and $L$ is unimodular. The same inclusion and determinant formula force $|\det W_0|\le1$, hence $W_0=J$ unimodular and $H=V_S(1/2)$.

By Lemma~\ref{kt:shift} the occurrence of all four even norm classes modulo eight in $V_S$ would give $v_2(d)\ge n$, impossible since $l-1=n-g$. We recall the local test of Section~\ref{sec:all-signedlattice}. An even unimodular part of rank at least four contains a hyperbolic plane over $\ZZ_2$ by reduction and Hensel lifting. Such a plane represents all these residues. The even anisotropic unimodular plane gives both odd residues of the half-norm modulo four. Its complement is nonempty since $r-2\ge3$, and is twice a unimodular lattice. It supplies the missing half-norm residue two, either directly or by adding an odd residue from the plane. Thus $G=0$ and $V_S=I(2)$ with $I$ integral unimodular, the number in parentheses multiplying its pairing. If $I$ is odd, the indefinite diagonal form represents every residue modulo four using two positive and one negative directions. Hence $I$ is even of rank $4\bmod8$ by signature. As the rank is $12-b$, it equals four, $b=8$, and $I$ is the sum of two hyperbolic planes.

It remains to exclude the case of lines only. Here $l=4$, so $H_T$ embeds $T$. A pencil acquiring a base point on a branch line reverses one coordinate sign and leaves the other positions unchanged. Indeed the base points of the pencil vary étale locally at the transverse intersection with $T$, and one crosses the branch transversely. Of the unimodular extensions of $D_w$ only $\ZZ^w$ is stable under this sign change. Consequently $W_0=J=\ZZ^w$ and $x\equiv(\tfrac12,\ldots,\tfrac12)\bmod J$, since the character kills $D_w$. All weights are one, $w=2n-4$, $h=n/2$. The characteristic functional on the odd summand is $2x$ and $T$ in the fixed lattice notation of Section~\ref{ch:periods} is even unimodular. Proposition~\ref{per:formula} therefore gives an integral class $E$ with $q(E,\ell)=1$, $q(E)=h-w/4=1$.
In the formula the fixed term ranges independently over $H=I$ and the marked degree over $\ZZ$. Hence the plane on $\ell,E$ splits off integrally with Gram matrix $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$. The full form $q$ is odd unimodular and primitive. For every $a',b'\in\ZZ$ and $v\in I$ we have
\[
 q(a'\ell+b'E+v)\equiv b'\equiv q(\ell,a'\ell+b'E+v)\pmod2
\]
by evenness of $I$. Thus $\ell$ is characteristic. This contradicts Lemma~\ref{st:choice}\textup{(a)}.
\end{proof}

\begin{proposition}\leavevmode\label{kt:contacts}%
\statementmark{3}{Proposition}{Case B with trivial cover}
Orientation $B$ without a covering is impossible.
\end{proposition}
\begin{proof}
By Lemma~\ref{kt:beta} we have eight rational branch components of even degrees. In particular $l\ge8$ and $H_T$ is very ample. Put $A=H_T+K_T$. This class is generated by adjunction on smooth hyperplane sections through any point and rationality. It satisfies $AB_i=h_i+2>0$. Moreover $A$ is big. Otherwise its morphism would have a connected general fibre $F$ after Stein factorization, with $K_TF=-H_TF<0$, so $F$ would be rational and $FB=4$ by adjunction. This is impossible since each of the eight components meets the general fibre. Kawamata--Viehweg vanishing gives $H^1(T,H_T-B)=H^1(T,K_T+A)=0$.

Choose a linear splitting of restriction to $B$. Consider the family of sections whose restrictions are arbitrary squares of sections of $\cO_{B_i}(h_i/2)$, with an arbitrary element of the restriction kernel added. The restriction target has dimension $2l+8$, whereas the eight spaces of square roots have total dimension $l+8$. Thus the image has projective dimension $n-l$, since each squaring map has finite fibres. We show that a general member is smooth, with ordinary contacts of order two at $l$ different points of $B$.

For $p\notin B$, singularity of the total incidence at a parameter requires evaluation at $p$ to kill the kernel and the derivatives in all square parameters. If it kills the kernel it gives a nonzero tuple of functionals on $\bigoplus_i H^0(B_i,\cO(h_i))$. The corresponding quadratic form on the square parameters is block diagonal and its derivatives vanish precisely on the radical. Each nonzero block has positive rank by multiplication of binary forms. Total rank one would give just one nonzero block, whose functional is point evaluation on the rational normal curve. Indeed its matrix in monomials has constant antidiagonals, and rank one makes their entries a geometric progression up to scaling, including either endpoint alone. This places the image of $p$ on $B$, impossible. The locus of rank two has dimension at most one, since these points lie in the spans of pairs of branch components, proper linear subspaces by surjectivity of restriction and nondegeneracy of $T$. Thus derivative vanishing has codimension two over a locus of dimension at most one and at least three elsewhere. A general parameter misses the singular locus of the total incidence off $B$. Generic smoothness on its smooth locus proves smoothness of the general member off $B$.

On $B_i$ the square roots have simple zeros for general choices. For fixed $p\in B_i$, on the parameter hyperplane prescribing that zero, the normal derivative is not identically zero. Indeed the allowed squares span all restrictions vanishing to order two at $p$ on $B_i$, and on each other component they span its full space. Together with the kernel these span the subspace imposing value and tangential derivative zero. The normal derivative is independent on this subspace by very ampleness. Thus a singularity at $p$ imposes at least two conditions, proving smoothness along $B$. The member is connected by ampleness.

If the normalized lift were split, each of the two exchanged components would map isomorphically to this smooth member, since the maps are finite of degree one and the target is normal. The difference of their classes is anti-invariant and algebraic, hence zero since $V_S=V_0$ has no nonzero rational algebraic class. Since $\Pic^0(S)=0$ and $H^2(S,\ZZ)$ is torsion free, the components are linearly equivalent. Thus $H_S$ must be divisible by two in $\Pic(S)$ and each component belongs to $|H_S/2|$. This system has dimension $1+w/4$ by K3 Riemann--Roch and vanishing for the ample half-class. The pair is determined by one of its components, while
\[
 n-l-(1+w/4)=\frac{(H_T+K_T)^2+4}{4}>0 .
\]
Therefore a general such member has connected normalized lift.

At a simple zero of a prescribed square root the restriction to the branch has order two. In local coordinates the member is smooth with a nonzero normal derivative. Substitution into the equation of the double cover gives an ordinary node. Its smoothing functional is, up to a unit, evaluation of the varied hyperplane at the contact point. Cutting the nearby curve at all $l$ necks leaves a connected surface because the normalization is connected. Joining opposite boundary circles by paths on the cut surface gives dual cycles, so the $l$ vanishing circles $\delta_i$ are independent. The local branches of the discriminant are distinct by very ampleness, and their primitive axes in $\Lambda=M$ are $2\delta_i$. But $\sum_i\delta_i\in M$ since the corresponding pairs partition the entire endpoint set. This contradicts Lemma~\ref{geo:joint}.
\end{proof}

\section{Proof of the deformation theorem}\label{ch:end}
We show that the obstruction character vanishes, by reducing each possible tangent lattice to one of the two surface constructions. Assume $n\ge3$. Take the very general period in Lemma~\ref{st:choice}, excluding also the loci in the proof of Lemma~\ref{sur:ordinaryimage}. Write $\Gamma$ again for the monodromy on $W$. Suppose $\delta\ne0$.

\begin{lemma}\leavevmode\label{end:signed}%
\statementmark{2}{Lemma}{Exclusion of a signed frame of rank one}
There is no rational basis of $W$ permuted up to sign by $\Gamma$ whose members have evaluation rank one.
\end{lemma}
\begin{proof}
Suppose such a basis exists. The representation is absolutely irreducible by Proposition~\ref{gn:line}. The signed permutation matrices preserve the form in which the chosen vectors are orthonormal. By Schur's lemma the positive form on $W$ is a scalar multiple of this form. Moreover the action is transitive on the axes, since the span of any orbit is invariant. Their signed orbit has $2w$ members, since a selection of one vector on each axis stable under $\Gamma$ would give a nonzero invariant sum.

Distinct axes have distinct positions. For $n=3$ this is Proposition~\ref{bl:signedpositions}. For $n\ge4$ use the rank-one incidence of Section~\ref{ch:blocks}. If a general position carries $l'\ge2$ axes, their span is the space of odd functions on the $2l'$ labels. These spaces give a direct sum decomposition of $W$. Thus the coefficient system on the surface of positions is absolutely simple and the nonzero two-form belongs to its summand. The moving rank at each meridian of $B$ is at most two by Lemma~\ref{per:models}. Lemmas~\ref{lem:coefficient-cone} and~\ref{lem:cubic-position} give a cubic cone, $n=4$, $l'=2$ and coefficient inertia of order three along the exceptional section. This is impossible in the signed permutation group of order eight.

Now apply Corollary~\ref{sur:result}. Proposition~\ref{kt:cone} excludes cones in dimension six. In the Veronese case apply Lemma~\ref{kt:veronese}. Consequently $m_i=1$ for every puncture. As in Section~\ref{ch:kthree}, $(y,c_0)\in\{(2,1),(1,2)\}$. If the group $M/(M\cap\Lambda)$ there is nonzero, the resolution of the associated cover is abelian or K3. These alternatives are excluded by Lemma~\ref{kt:split} and Propositions~\ref{kt:kcover} and~\ref{kt:kcoverb}. For the trivial group, Propositions~\ref{kt:alpha} and~\ref{kt:contacts} exclude the two possibilities.
\end{proof}

\begin{lemma}\leavevmode\label{end:axis}%
\statementmark{2}{Lemma}{The orthogonal and single D cases}
The short tangent lattice of a nonlinear prime is neither $A_1^w$ nor a single $D_w$, where we include $D_3=A_3$.
\end{lemma}
\begin{proof}
In either case there is a stable signed frame. For $A_1^w$ take the roots up to sign, and for $D_w$ take a coordinate frame. For $D_4$ such a frame exists since $J/R$ is proper and invariant and $0\ne x+J$ is fixed. If $J=R$ take the eight shortest vectors in the class of $x$, and otherwise those of the nonzero class in $J/R$. In each case the signed labels form a single orbit by absolute irreducibility.

Suppose $n\ge4$. Scale the frame into $J^\vee$. For a member $v$ let $Y_b$ be its star cover. Lemma~\ref{jac:dual} gives $\nu_v\colon Y_b\to A_b^\vee$ with $\nu_v\circ\iota=-\nu_v$ for sign reversal $\iota$, without choosing a section of $f$. The odd functions on the $2w$ labels form $W$ via $a\mapsto\langle a,\cdot\rangle$. Hence the double incidence and comparison arguments in the proof of Proposition~\ref{bl:high} give at most one nonconstant summand $V(-1)$ in $\mathrm{IH}^3(Y_b,\QQ)^-$. On a resolution, the pairing in that proof gives injectivity of $a\mapsto H_0^j X_v(a)$ for $j=1,2$, since $2\le n-2$. By Proposition~\ref{gn:monodromy} the connected monodromy is $\Sp(V,\lambda)$. The contraction argument in the proof of Proposition~\ref{prop:signed-axis} therefore gives $X_v(a)X_v(a')X_v(a'')=0$ for all $a,a',a''\in V$. Thus $\eta_v^2=0$ on the resolution. By Proposition~\ref{jac:moments}, $F_2(v)=0<F_1(v)$, so every member of the frame has evaluation rank one. This contradicts Lemma~\ref{end:signed}.

Let $n=3$. Every stable signed frame has rank two by Lemma~\ref{end:signed} and the nonzero first moment. Proposition~\ref{geo:sign} excludes nonlinear additive primes. Each nonlinear prime therefore acts at a simple tangency by a reflection. Such an operation in signed coordinates changes one sign or interchanges two coordinates with equal signs. If it changes one sign, its orbit gives the orthogonal tangent lattice $A_1^w$, since the axes are transitive. Proposition~\ref{two:result} gives $w\ge3$ and $m_i=1$ for all $i$. This contradicts Proposition~\ref{num:short}.

This rules out $A_1^w$, since a reflection in any of its roots changes just one sign. For a single $D_w$ all nonlinear tangencies therefore act by signed transpositions.

Use the metric divided by the weight $y$ of this orbit and write $e_i$ for the orthonormal coordinates. The reflections of the orbit generate the Weyl group of $D_w$ by the root argument in Proposition~\ref{ang:end}. The moving line of a signed transposition is $\QQ(e_i\pm e_j)$. Every other nonlinear tangent root therefore has the form $a(e_i\pm e_j)$ for some $a>0$, up to sign, and has weight $a^2y$. Both $a(e_i\pm e_j)$ and $a^{-1}(e_i\pm e_j)$ belong to $D_w^*$, by pairing with the original roots using Proposition~\ref{per:character}. Since $w\ge3$, pair both vectors with $e_i-e_k$ for $k\notin\{i,j\}$. This gives $a,1/a\in\ZZ$, hence $a=1$. Thus every nonlinear prime gives the same root lattice and weight.

At a linear prime with $m_i>1$, Lemma~\ref{ang:weights} gives $m_i=2$ and either $g=2y$, or $w=8,\ g=y$ with a spin lasso. Suppose first that a nonlinear prime has $m_i>1$. By Proposition~\ref{ang:end} and Corollary~\ref{ang:large} it has $m_i=2$, degree three or four, and $w=3,4$. Indeed degree at least five would give rank one. For $w=3$ and degree three the three root supports are distinguished by the Gram rows of Lemma~\ref{ang:gram}. They correspond to the three coordinate pairs of $D_3$. Taking complements identifies the positions equivariantly with the endpoints. Lemma~\ref{ang:positions} gives rank one. For $w=3$ and degree four use Proposition~\ref{geo:d3} and Proposition~\ref{sur:ordinaryresult}. Thus $w=4$. Lemmas~\ref{jac:d3} and~\ref{geo:d4} give $W_0=J=R$, since the alternative is a rank-one frame. We have $x=e_1$ modulo $J$ in the indicated frame. Since $2e_1\in R$, the orbit of $e_1$ is a full signed orbit of section labels. At a disconnected nonlinear prime the weight is $y$. At a disconnected linear prime $g=2y$, so the entries are $y$ and possibly $2y$. This verifies the odd valuation hypothesis of Proposition~\ref{gn:binary}\textup{(c)}. Proposition~\ref{jac:d4e8}\textup{(a)} gives a contradiction.

We may thus assume all nonlinear primes have $m_i=1$. If a spin lasso occurs for $D_8$, it lies in $W_0$ and gives $W_0=J=E_8$ by properness of $J\subset D_8^*$. Take $x=e_1$ modulo $J$. The orbit of $e_1$ is again a full signed orbit of section labels. The spin lasso has $g=y$, giving $y/2$ and possibly $y$. All other disconnected primes have $g=2y$, and $y$ is integral since the nonlinear prime has $m_i=1$. Apply Propositions~\ref{gn:binary}\textup{(c)} and~\ref{jac:d4e8}\textup{(b)}. In every remaining case Proposition~\ref{gn:binary}\textup{(a)} applies. In the signed alternative of Proposition~\ref{num:D} we contradict Lemma~\ref{end:signed}. In its four-letter alternative the Weyl group of $D_3=A_3$ induces the full symmetric group on the four letters. The letter action is therefore primitive and Lemma~\ref{ang:signedA} removes any simultaneous sign. Proposition~\ref{sur:ordinaryresult} now gives the contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{st:main}]%
\leavevmode\proofmark{2}{st:main}{Proof of Theorem 2.1}\leavevmode\phantomsection\label{pr:st:main}
Lemma~\ref{st:low} treats $n\le2$. Suppose $n\ge3$, and use the choices at the beginning of this section. If $\delta\ne0$, choose a nonlinear prime by Proposition~\ref{gn:line}, giving priority to one with $m_i>1$ if any. By Propositions~\ref{per:character} and~\ref{gn:line} its short tangent lattice is an orthogonal sum of isomorphic irreducible simply laced root lattices. For each such orbit separately we have $R\subseteq W_0\subseteq J\subseteq R^*$ and $x\in R^*\setminus J$. This excludes any sum of $E_8$ factors by unimodularity. Lemma~\ref{end:axis} excludes the orthogonal roots and a single $D_w$.

For $n\ge4$, Proposition~\ref{bl:high} gives a single factor. The cases $E_6,E_7$ are excluded by Propositions~\ref{bl:highsix} and~\ref{bl:highseven}. In type $A$ use Proposition~\ref{bl:high} and then Proposition~\ref{sur:ordinaryresult}.

Let $n=3$. Propositions~\ref{bl:highsix}, \ref{bl:highseven} and~\ref{bl:repeatE} exclude exceptional factors. For $A_{p-1}$, $p=3$ or $p\ge5$, a single factor with rank-one weights is ordinary by Lemmas~\ref{bl:rot} and~\ref{ang:signedA}, hence impossible by Proposition~\ref{sur:ordinaryresult}. We are left with the following cases.
\begin{enumerate}
\item If all $m_i=1$, Propositions~\ref{bl:Arepeat} and~\ref{bl:Atwo} reduce $A_{p-1}$, $p=3$ or $p\ge5$, to a single factor. Proposition~\ref{bl:singleA} then gives rank-one weights with ordinary permutation action, excluded by Proposition~\ref{sur:ordinaryresult}. Lemma~\ref{bl:trial} and Propositions~\ref{bl:Dmany} and~\ref{bl:Dtwo} exclude repeated $D_l$, including $D_3$.
\item If some $m_i>1$, the endpoint and linear lasso lists of Proposition~\ref{ang:end} and Lemma~\ref{ang:weights} give precisely the cases of Subsection~\ref{bl:discnumbers}, since the chosen prime has priority as above. For degree at least five use Corollary~\ref{ang:large}. If the chosen nonlinear prime is disconnected, the remaining possibility is $m=3,\ R=A_2^s$ with $s=1,2$. By Lemma~\ref{ang:cross} there is no second disconnected nonlinear prime, and by Lemma~\ref{ang:weights} any disconnected linear prime has $m=3,\ g=3y$. The calculation of Subsection~\ref{bl:discnumbers}, with Lemmas~\ref{bl:an}, \ref{bl:ternary}, \ref{bl:largeletters} and~\ref{bl:Dvec}, excludes all but the two-factor lasso. This is excluded in Subsection~\ref{num:mix}.
\end{enumerate}
Thus $\delta=0$ in every dimension. Proposition~\ref{jac:criterion} gives a projective deformation with a rational section, as required.
\end{proof}

\paperpart{Classification of Lagrangian fibrations with a rational section}

\section{The fourfold case}\label{sec:base4}
In this section, we prove Theorem~\ref{thm:main} for $n=2$ and determine the polarization types needed in Section~\ref{sec:fixed_small}.

\begin{proposition}\label{prop:fourfold-type}
Let $Y$ be a compact hyper-K\"ahler fourfold. Then $Y$ is of
$\mathrm{K3}^{[2]}$-type or $\mathrm{Kum}^{[2]}$-type.
Suppose that $f\colon Y\to\PP^2$ is a Lagrangian fibration.
Let $F$ be a smooth fibre and let $\lambda_F$ be the primitive integral
generator of the ray spanned by the restriction of a K\"ahler class to $F$.
Then exactly one of the following holds.
\begin{enumerate}
\item $Y$ is of $\mathrm{K3}^{[2]}$-type and $\lambda_F$ has type $(1,1)$.
\item $Y$ is of $\mathrm{Kum}^{[2]}$-type and $\lambda_F$ has type $(1,3)$.
\end{enumerate}
\end{proposition}
\begin{proof}
The classification is \cite[Corollary~1.2]{Baj26b}.

By \cite[Proposition~3.1 and Theorem~3.3(i),(v)]{Wie18},
the polarization type is well defined and is principal in the $\mathrm{K3}^{[2]}$ case.
In the $\mathrm{Kum}^{[2]}$ case, let $\delta$ be the positive generator of the ideal
of pairings of $c_1(f^*\cO_{\PP^2}(1))$ with $H^2(Y,\ZZ)$
for the primitive integral Beauville--Bogomolov form. By
\cite[Theorem~1.1]{Wie18},
$\delta^2\mid3$ and the type is $(\delta,3/\delta)$. Hence $\delta=1$.
\end{proof}

\section{The relative action and the regular section}\label{sec:all-action}

In this section, we construct a smooth birational model on which a given rational section is regular.

Let $f\colon X\to B$ be a projective Lagrangian fibration. Suppose that $f$ admits a rational section $s\colon B\dashrightarrow X$.
By \cite[Proposition~2.2]{GL14}, $B$ is projective. Since $f$ is projective, so is $X$.

By \cite[Theorem~1.1]{OAI26}, $B\simeq\PP^n$. Indeed, $B$ is normal and projective, and $f$ is projective and equidimensional with Lagrangian fibre components by Matsushita's theorem. We identify $B$ with $\PP^n$. Miracle flatness gives flatness of $f$.

Let $U\subset B$ be the open subset of smooth values and let $\mathcal G\to B$ be the group scheme of Lemma~\ref{geo:group}.

\begin{proposition}\label{prop:section}
There exist a projective hyper-K\"ahler manifold $Y$, a Lagrangian fibration $g\colon Y\to B$ and a birational map $\varphi\colon X\dashrightarrow Y$ over $B$ such that $\varphi\circ s$ extends to a section of $g$. If $\rho(X)=2$, then $\varphi$ is an isomorphism.
\end{proposition}
\begin{proof}
On the open $B_0$ of regularity of the rational section $s$, the map
\displaybox{\mathcal G|_{B_0}\longrightarrow X|_{B_0},\qquad g\longmapsto g\cdot s}
is an open immersion by Lemma~\ref{geo:group}, since $df\circ ds=1$. In particular this is a birational identification over $B$, carrying the identity to $s$.

Pull back the holomorphic symplectic form by this orbit map. Properness of $f$ and normality of $B$ give $\operatorname{codim}_B(B\setminus B_0)\ge2$ by the valuative criterion. Smoothness of $\mathcal G\to B$ gives the same bound on $\mathcal G\setminus\mathcal G|_{B_0}$. Thus the form extends holomorphically to $\mathcal G$, and its top exterior power has no zeros there. It is closed by density. It also extends to a holomorphic form on a smooth projective compactification, by taking a common resolution with $X$ and using birational invariance of holomorphic forms on smooth projective varieties.

Apply \cite[Theorem 2.3]{Sac24} to $\mathcal G\to B$, with $U=B$ in that theorem. The map is surjective by its identity section and is a proper Lagrangian fibration over the dense open of smooth values where $s$ is regular. The smooth total space is locally factorial and terminal, and the form extends to a smooth compactification as just proved. The theorem gives a projective $\QQ$-factorial terminal symplectic compactification $Y\to B$ containing $\mathcal G$ as an open subset. By \cite[Proposition~2.4]{Sac24}, $Y$ is smooth because $Y$ is birational to the smooth projective irreducible holomorphic symplectic manifold $X$. Simple connectivity and the dimension of the space of two-forms are preserved by this smooth birational comparison. Thus $Y$ is irreducible holomorphic symplectic and is deformation equivalent to $X$ by \cite{Huy99}. The composite of the identity section with $\mathcal G\hookrightarrow Y$ is a regular section inducing $s$ over the generic point. Its image is a Lagrangian plane, since $\PP^n$ has no holomorphic two-forms.

Assume $\rho(X)=2$. The map $\varphi\colon X\dashrightarrow Y$ is an isomorphism in codimension one since $X$ and $Y$ are smooth minimal models. The pullback of a hyperplane from $B$ is nonzero and numerically trivial on contracted curves. Since there is also an ample class on $X$, we have $\rho(X/B)=1$. For an ample divisor $D$ on $Y$, its strict transform $D_X$ restricts to an ample divisor on the generic fibre. Thus $[D_X]$ lies on the relatively ample ray in $N^1(X/B)$. Extension across codimension two identifies the graded algebras
\[
 \bigoplus_{m\ge0}f_*\cO_X(mD_X)\simeq
 \bigoplus_{m\ge0}g_*\cO_Y(mD).
\]
Taking relative $\operatorname{Proj}$ gives $X\simeq Y$ over $B$. The same proof applies to a birational self-map of $X$ over $B$ which is regular and invertible on the generic fibre.
\end{proof}

\section{From a rational section to a model of Picard number two}\label{sec:torsor}

In this section, we deform the pair consisting of the fibration and its section and determine the group of rational sections.
We use the notation of Section~\ref{sec:all-action}.
\subsection{Deformations of the fibration and the section}
Let $Y\to B$ and $P\subset Y$ be the model and the image of the section in Proposition~\ref{prop:section}.
Let $\ell$ be the pullback of the hyperplane class. For a line $C_P\subset P$ put $m(\alpha)=\int_{C_P}\alpha$.
Then $(\ell,\ell)=0$ for the Beauville--Bogomolov form and $m(\ell)=1$.

\begin{proposition}\label{prop:rank2}
After a deformation of the fibration with its section, we may assume $\rho(Y)=2$. The deformation preserves the primitive polarization type of the smooth fibre.
\end{proposition}
\begin{proof}
In the local period domain the two equations are $(\ell,\sigma)=0$, $m(\sigma)=0$.
By \cite[Theorem~1.2 and Corollary~1.3]{Mat16}, on the first locus the line bundle of class $\ell$ continues to define a Lagrangian fibration. Indeed $\cO_B(1)$ is very ample and $h^0(Y_t,\ell_t)=n+1$. Since $\ell_t^n\ne0$, the image has dimension $n$ and hence equals $\PP^n$. By \cite{Voi92}, the plane deforms in the ambient manifold precisely on the locus where the two-form restricts to zero in $H^2(P)$. This is the second equation, since evaluation on $C_P$ identifies $H^2(P,\CC)$ with $\CC$. Let $m^\vee$ be dual to $m$ for the Beauville--Bogomolov pairing. Since $(\ell,\ell)=0$ and $(\ell,m^\vee)=1$, the Gram determinant of $\ell,m^\vee$ is $-1$. Their span is a rational hyperbolic plane. Its orthogonal complement is nondegenerate, so its period quadric is smooth of codimension two in the period domain. For $b_2\ge5$ the period quadric in the complexified orthogonal complement is irreducible and spans it. Each further rational class outside the plane therefore imposes a proper closed condition on the common locus. Local Torelli gives a very general deformation with exactly this rational Néron--Severi space. Since $\ell,m^\vee\in H^{1,1}(Y)\cap H^2(Y,\QQ)$ are independent, $b_2\ge4$. For $b_2=4$ their complex span is $H^{1,1}(Y)$. In either case the positive rational square in the plane implies projectivity by \cite[Erratum, Theorem~2]{Huy99}.

By rigidity, $P_t\simeq\PP^n$, and $\ell_t|_{P_t}=c_1(\cO_{\PP^n}(1))$. Writing $g_t$ for the morphism defined by $\ell_t$, we obtain
\[
\deg(g_t|_{P_t})=\int_{P_t}\ell_t^n=1.
\]
Since $\ell_t|_{P_t}$ is ample, $g_t|_{P_t}$ is finite, hence an isomorphism. In the Stein factorization of $g_t$, the finite map to $\PP^n$ therefore admits a section. Its source is irreducible of dimension $n$, so the section is surjective and $g_t$ has connected fibres. For the polarization, choose a local family of smooth fibres $F_t\subset Y_t$. The maps $H^2(Y_t,\ZZ)\to H^2(F_t,\ZZ)$ are locally constant in flat frames. The images have rank one by the Fujiki calculation of Section~\ref{ch:start}. Their saturations are therefore locally constant. A primitive generator, up to sign, determines all elementary divisors.
\end{proof}

\subsection{Geometric integrality and translations}
Relabel the resulting fibration $f\colon X\to B$ and the new section plane $P$. Thus $X$ has Picard number two.

\begin{lemma}\label{lem:integral}
The geometric fibre over every codimension-one point of $B$ is integral.
\end{lemma}
\begin{proof}
For a prime divisor $D\subset B$, the argument of Lemma~\ref{st:prime}(a) applies since $\rho(X)=2$ and the fibres are equidimensional. Thus the absolute Galois group of $\CC(D)$ acts transitively on the components of the geometric generic fibre over $D$. The section meets the smooth locus, since its differential splits $df$. The unique geometric component through the section is therefore Galois invariant and has multiplicity one. The fibre is a local complete intersection by flatness and smoothness of $B$ and $X$, so it is reduced. Geometric integrality holds over a big open subset of $B$.
\end{proof}

\subsection{Rational sections}
Let $A$ be the generic abelian fibre over $\CC(B)$ with origin given by $P$. Let $\lambda$ be the primitive polarization in the ray of restrictions of ample classes on $X$. We use the same symbol for the homomorphism $A\to A^\vee$ defined by this class. The polarization homomorphism is defined over $\CC(B)$, since a positive multiple is induced by a global ample class and division, when possible geometrically, is unique in the torsion-free group of homomorphisms. Pulling the Poincaré bundle back along its graph gives class $2\lambda$ over $\CC(B)$. The restriction sequence is
\[
 0\longrightarrow\ZZ\ell\longrightarrow\Pic(X)
 \longrightarrow\Pic(A)\longrightarrow0.
\]
Indeed closing a divisor of $A$ in the smooth variety $X$ gives surjectivity. The kernel consists of vertical classes, all pullbacks by equidimensionality and Lemma~\ref{lem:integral}. Since $\Pic(X)\simeq\ZZ^2$ and $m(\ell)=1$, we obtain $\Pic(A)\simeq\ZZ$. The degree map against an ample class is nonzero on this infinite cyclic group and hence injective. Thus no nontrivial algebraically trivial bundle exists over $\CC(B)$. By rigidification at the origin all points of $A^\vee(\CC(B))$ are represented by such bundles, so $A^\vee(\CC(B))=0$.

It follows that all rational points of $A$ belong to $\ker\lambda$. Conversely, each monodromy-invariant element of this finite kernel on the smooth locus is a rational point, by the finite étale correspondence. Their translations and inversion extend to automorphisms by Proposition~\ref{prop:section}. On the rank-two Néron--Severi lattice they fix $\ell$ and preserve the restriction degree, hence act trivially by the Beauville isometry. On the symplectic form they act respectively by $+1$ and $-1$, as seen from the pairing of vertical and base tangents on a smooth fibre. On the rational orthogonal complement of the Néron--Severi lattice, the image of $g^*-\epsilon$ for an automorphism $g$ of either kind and its indicated sign $\epsilon$ is a rational subspace of type $(1,1)$. It is zero by the Lefschetz theorem on $(1,1)$-classes. Thus translations act trivially on $H^2$, and the invariant part of inversion on $H^2$ is exactly the Néron--Severi plane.

The distinct translates of $P$ are disjoint. An intersection would give a fixed point of a nonidentity element at a submersion point of $f$. The differential is the identity on the base tangent and, by the symplectic pairing, on the vertical tangent. A finite-order unipotent differential is trivial, so local linearization would make the element the identity.

\section{The fibre polarization and the monodromy on a line}\label{sec:notation}
In this section, we fix the normalization of the Beauville--Bogomolov form and record the numerical data at a point of the discriminant. We assume $n\ge3$ and use the model of Proposition~\ref{prop:rank2}. Put $r=b_2(X)$.
By Corollary~\ref{geo:purity} the reduced discriminant $\Delta=B\setminus U$ is of pure codimension one. Let $A\to U$ be the resulting abelian scheme with the chosen origin, and $\Lambda=H_1(A_b,\ZZ)$ its integral homology system. By the restriction calculation in Section~\ref{ch:start}, the image of $H^2(X,\QQ)\to H^2(X_b,\QQ)$ has rank one. Let $\lambda$ be the primitive positive alternating form in this ray, with elementary divisors $1=d_1\mid\cdots\mid d_n$. Write $d=\prod_i d_i$. Put
\displaybox{\Lambda^\#=\{x\in\Lambda_\QQ:\lambda(x,\Lambda)\subset\ZZ\},
  \qquad K=\Lambda^\#/\Lambda,\qquad
  G=K^{\pi_1(U)},\qquad k=|G|,\qquad S=G^\perp\subset K ,}

where orthogonality is taken with respect to the alternating pairing
$K\times K\to\QQ/\ZZ$ induced by $\lambda$.
By Section~\ref{sec:torsor}, the $k$ translates of $P$ are disjoint and have the same class of a line in $H_2(X,\QQ)$.
Scale the Beauville form $q$ so that $q(\ell,x)\lambda$ is the restriction of $x$. This fixes a rational scale since the restriction functional is proportional to $q(\ell,-)$ by polarization of the Fujiki formula. Intersecting with $\ell^n$ gives
\[
 \int_X x^{2n}=(2n-1)!!\,d\,q(x)^n.
\]
Write $P_X$ for the Riemann--Roch polynomial in the variable $q(x)/2$. We define $t$ by
\[
 \chi(X,x)=P_X(q(x)/2),\qquad
 P_X(z)=\frac d{n!}\bigl(z^n+ntz^{n-1}+\cdots\bigr).
\]
The first equality holds for integral topological line classes by the index theorem.
Let $b$ be the least positive integer such that some line bundle on $X$ restricts to $b\lambda$.
By the Poincaré construction of Section~\ref{sec:torsor}, $b\mid2$.
Inversion acts trivially on $\Pic(X)=\NS(X)$ by Section~\ref{sec:torsor}. The line bundle is therefore symmetric. After tensoring by a pullback, its class $\theta$ restricts to zero on $P$.
For the $q$-dual $u$ of $m$, put $h=-q(u)$. Then
\[
 q(\ell,u)=1,\qquad \theta=b(u+h\ell),\qquad q(\theta)=b^2h.
\]
Indeed $q(\ell,\theta)=b$, $q(u,\theta)=0$ and $\NS(X)_{\QQ}=\QQ\ell+\QQ u$.
Use a general line in $B$. At each of its punctures let $T_i$ be the local homology monodromy and $V_i=(T_i-1)\Lambda$. We call the invariant factors of $(T_i-1)K$ the \emph{weights} at the puncture, inserting factors $1$ to obtain $\rk V_i$ entries. At a node put $j=1$ and $\lambda(V_i,\Lambda)=g\ZZ$, with $g>0$. At an additive point put $j=\det((T_i-1)|_{V_i})$ and write $jg$ for the elementary divisor of $\lambda|_{V_i}$. We use the transverse models of Lemma~\ref{per:models}.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}llll@{}}\toprule
Transverse type & Moving rank & $j$ & Entries \\
\midrule
$I_1$ & 1 & 1 & $g$ \\
II & 2 & 1 & $g,g$ \\
III/2 & 2 & 2 & $g,2g$ \\
IV/3 & 2 & 3 & $g,3g$ \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip

Here $\mathrm{III}/2$ and $\mathrm{IV}/3$ denote the quotients of the corresponding Kodaira models by the groups of orders two and three, respectively.
Let $s_1,\ldots,s_N$ be the entries of the last column, with multiplicities. Set $M=\operatorname{lcm}_i s_i$.
By Sections~\ref{sec:heights} and~\ref{sec:parabolic},
\[
 \gcd_i s_i=1,\qquad M=\exp S\mid d_n,\qquad
 12h=\sum_i s_i,\qquad 12t=\sum_i \frac1{s_i}.
\]
In particular $h,t>0$. For the intersection calculation at a single puncture, we write $s=jg$ for the largest entry contributed by that puncture.

\section{Intersection numbers over a general line}\label{sec:heights}

In this section, we compute $h$ and $t$ from the local monodromies.
We use the fibration and the notation of Section~\ref{sec:notation}.

Let $C\subset B$ be a general line, $C^\circ=C\cap U$ and $Y=f^{-1}(C)$. By Bertini, $Y$ is smooth. The section gives $Y|_{C^\circ}$ the structure of an abelian scheme. Let $\mathcal N$ denote its Néron model over $C$. The bundle of class $\theta$ is symmetric and rigidified along the section.

\subsection{Singular fibres and the Hodge bundle}\label{sec:heights-sub1}
For a small closed disc $\Delta\subset C$ centred at
$p\in C\setminus C^\circ$, put $Y_\Delta=Y\times_C\Delta$.
Choose a local parameter $\tau$ at $p$. Write $T$ for its local monodromy
on $\Lambda$ and $E=(T-1)\Lambda$.
We use the following description of the degeneration.

\begin{lemma}\label{lem:height-fibre}
The lattice $E$ is primitive in $\Lambda$. The transverse types and $\rk E$ are as in Section~\ref{sec:notation}. The transverse Milnor number $\nu$ is $1$ for $I_1$ and $j+1$ in the additive cases. In the latter cases $j$ is the degree of the étale cover on which the central fibre is a product.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:integral}, every fibre over $C$ is integral. The local comparison of Lemma~\ref{per:models}(a) applies with the given section as origin. Indeed $Y$ is smooth with $K_Y=(n-1)\ell|_Y$ and the $n-1$ Hamiltonians of local equations of $C$ are independent along $Y$. Hence
\[
 Y^{\mathrm{sm}/C}=\mathcal N,\qquad
 \Lie(\mathcal N/C)=\Omega^1_B|_C,\qquad
 \frac{E_{\QQ}\cap\Lambda}{E}\simeq\pi_0(\mathcal N_p)=0 ,
\]
where $Y^{\mathrm{sm}/C}$ is the smooth locus of $Y\to C$. The last equality follows from the irreducibility of $Y_p$. This proves primitivity, and Proposition~\ref{geo:movrank}(a) gives $H_1(\mathcal N_p,\ZZ)=\Lambda^T$.

By \cite[Theorems~5.1.1 and 5.2.1]{Kim26},
in the semistable case $Y_p$ is a $\PP^1$-bundle over an
abelian variety $A_0$ of dimension $n-1$ with its two sections
identified by a translation. In the additive cases, by \cite[Lemma~4.2.1 and Proposition~4.2.4]{Kim26}, after shrinking to a disc
$\Delta$ about $p$, there is a connected finite étale cover
$\widetilde Y_\Delta\to Y_\Delta$ of degree $j$ with connected fibres
over $\Delta$ and central fibre $C_{\rm Kod}\times A_0$. Here
$C_{\rm Kod}$ is the curve of type $\mathrm{II},\mathrm{III}$ or
$\mathrm{IV}$, respectively. The deck group acts on $A_0$ by translations and freely on the components of $C_{\rm Kod}$. Since $Y_p$ is integral, the latter action is transitive. Hence $j=1,2,3$ in the three cases, respectively. The
transverse plane curve singularities are $A_1,A_2,A_3,D_4$,
respectively, with Milnor numbers $1,2,3,4$.

By Proposition~\ref{geo:movrank}(b), the rank is $1$ for affine part $\mathbf G_m$ and $2$ for affine part $\mathbf G_a$.
\end{proof}
\related{For the calculation of the period lattices of nodal and additive fibres in dimension four, see \cite[Lemmas~3.3--3.5]{Baj26a}.}

At a node, $E=\ZZ e$ for a primitive $e$. Define
$s=\operatorname{div}_{\lambda}(e)$, the positive generator of
$\lambda(e,\Lambda)$. Since $T$ is symplectic and $E$ is primitive,
$(T-1)v=\pm\lambda(e,v)e/s$.
In an additive case put $F=\ker(T-1)$. By
\cite[Propositions~6.2.1--6.2.2
and Corollary~6.2.4]{Kim26}, the base change $\tau=z^a$ gives good reduction for $a=6,4,3$, respectively.
The action of $T$ is semisimple with moving eigenvalues
$\exp(\pm2\pi i/a)$. Thus $E_{\QQ}=F_{\QQ}^\perp$ and
$\det((T-1)|_E)=2-2\cos(2\pi/a)=j$. Define $s$ by
$\lambda|_E=sJ$, with $J$ unimodular alternating and $s>0$.
Projection along $F_{\QQ}$ sends $\Lambda$ onto
$(T-1)^{-1}E\subset E_{\QQ}$, an overlattice of index $j$.
Thus $[\Lambda:E+F]=j$ and $j\mid s$, the latter by
$\lambda(E,\Lambda)\subset\ZZ$.

By the upper extension we mean the extension of the Hodge subbundle
inside the Deligne extension with residue eigenvalues in $(-1,0]$,
obtained by intersecting the latter with the direct image of the
Hodge subbundle on $C^\circ$.

\begin{lemma}\label{lem:height-hodge}
Let $\mathcal F$ denote the upper extension of the bundle of invariant differentials. Then $\mathcal F\simeq(\Lie\mathcal N)^\vee\simeq T_B|_C$ and $\deg\det\mathcal F=n+1$. Its local description is as follows.
\begin{enumerate}
\item At a node, $\mathcal F$ is the unipotent extension.
\item At an additive point, let $\pi$ be the good reduction cover of degree $a$, $p'$ the point above $p$ and $\mathcal F'$ the good Hodge bundle. Then $\det(\pi^*\mathcal F)\simeq(\det\mathcal F')(p')$ inside the meromorphic determinant line.
\end{enumerate}
\end{lemma}

\begin{proof}
At a node the torus loop in $\mathcal N_p$ corresponds to $e$
up to sign. Indeed specialization kills $E$, since it factors through
coinvariants in a tube retracting onto $Y_p$. The continuation of a
central period specializes to its loop in $\mathcal N_p\subset Y_p$,
by exponentiating the continued segment. The kernel of
$H_1(\mathcal N_p,\ZZ)\to H_1(Y_p,\ZZ)$ is the torus
loop. To see the latter assertion, factor through the ruled
normalization. Its first homology is $H_1(A_0,\ZZ)$, which
injects into $H_1(Y_p,\ZZ)$ by the gluing sequence since
translation acts trivially on homology. As $E$ is primitive and
the torus loop spans this kernel, the assertion follows.

On $e^\perp/\ZZ e=H_1(A_0,\ZZ)$, the induced form
is a polarization. Indeed a relatively ample line bundle has fibre
class a positive multiple of $\lambda$. Its restriction to the
open central orbit is the pullback of its class on a section of the
ruled normalization, by the projective bundle formula and the fact
that the two disjoint sections differ by a line bundle in
$\Pic^0(A_0)$. Its degrees on continued period tori
are constant. Choose $e$ and lifts of a maximal isotropic direct summand of the
quotient lattice as $A$-periods. They span the central Lie algebra
over $\CC$, hence give a holomorphic frame by continuation.

Complete these cycles to a real symplectic basis for $\lambda$.
In the corresponding normalized period matrix, continuation adds a
real symmetric matrix $R$ of rank one. The single-valued part
$Z_0(\tau)=Z(\tau)-R\log(\tau)/(2\pi i)$ is holomorphic at zero. Indeed,
for every real vector $v$, positivity of $\operatorname{Im} Z$
gives at most polynomial growth for $\exp(i v^t Z_0v)$.
This function has winding number zero, so extends with neither a
zero nor a pole. Taking a local logarithm and polarizing proves the
assertion. The bound $\operatorname{Im} Z>0$ then gives $R\ge0$.
The stationary block of $\operatorname{Im} Z_0(0)$ is positive
definite by the polarization of $A_0$. In the Deligne frame the
matrix of the normalized differentials is $(1,Z_0)$, since changing
to this frame subtracts the logarithmic term. The identity block
gives saturation, proving the assertion about the Hodge extension.

At an additive point the generator $z\mapsto\zeta z$, where
$\zeta=\exp(2\pi i/a)$, acts on the good central Lie algebra
with characters $\zeta,1,\ldots,1$ by \cite[Corollary~6.2.4(2)]{Kim26}.
Choose an equivariant frame $e_1,\ldots,e_n$ by averaging. By
\cite[Theorem~4.2]{Edi92}, the Néron model is the fixed part of the Weil
restriction for this tame cyclic extension. Its Lie sections are
equivariant sections. After pullback the lattice is therefore
generated by $ze_1,e_2,\ldots,e_n$. Dually, the first generator
is $z^{-1}e_1^\vee$. In an equivariant flat frame of the full
cohomology over the good cover, the sections in the upper extension
are precisely the equivariant sections with pole order less than $a$.
Indeed, for a frame vector of character $\zeta^c$, the equivariant monomials $z^d$ have $d\equiv c\bmod a$ and residue $d/a$ in the parameter $\tau$. The condition $-a<d\le0$ selects the generator of the upper extension. The good Hodge subbundle is saturated. Its frame has characters $\zeta^{-1},1,\ldots,1$, giving the exponents $-1,0,\ldots,0$.
The degree follows from $\det T_B=\cO_B(n+1)$.
\end{proof}

The same comparison holds over a general open subset of each
discriminant divisor. In the indicated frames, apply the calculation
to general transverse discs. Negative Laurent coefficients of the
comparison matrix and its inverse are holomorphic in the tangential
parameters. They vanish on general discs and hence identically.

We specify the local hypotheses of this comparison. A section on the
transverse disc through a submersion point suffices. Changing the
origin acts by translation on smooth fibres and preserves their
invariant differentials. For a reduced cycle of $m_0$ ruled components
the gluing sequence still embeds the stationary first homology in the
first homology of the central fibre. Indeed the difference maps for
consecutive sections identify the copies of $H_1(A_0)$ around the
cycle. The torus loop again generates the kernel from the identity
orbit. When this period lattice is $\Lambda^T$, the primitive moving
line is therefore generated by this loop. A transvection of width
$m_0$ multiplies the nonzero entry of $R$ by $m_0$, leaving the
frame argument unchanged. In the reduced additive case the calculation
with the equivariant Lie frame depends only on the inertia characters
and applies also before taking a quotient permuting the components.

\par\smallskip\noindent\emph{Localization on the inverse image of a disc.}

On $Y|_{C^\circ}$, use real Betti coordinates with origin the
section. Since $C^\circ\ne C$, we have $H^2(C^\circ,\RR)=0$.
Indeed a smooth family over $C$ would give a trivial homology
system, hence a constant period map by boundedness of the Siegel
disc, contradicting Lemma~\ref{lem:height-hodge}.
In flat real coordinates $x_1,\ldots,x_{2n}$ on the fibres put
$\beta=b\sum_{i<j}\lambda_{ij}\,dx_i\wedge dx_j$, where $(\lambda_{ij})$ represents $\lambda$. The transitions are locally constant and symplectic. Thus $d\beta=0$, $\beta^{n+1}=0$, and $[\beta]=\theta$ on $Y|_{C^\circ}$. Indeed the restrictions to each fibre
coincide and both classes are multiplied by four under pullback by
$[2]$, by symmetry and rigidification. Since $C^\circ$ has the homotopy type of a graph, the kernel of restriction to a smooth fibre is $H^1(C^\circ,R^1(f|_Y)_*\RR)$, on which $[2]^*$ acts by two.

Choose disjoint small closed discs about the singular values. By
a cut-off of a primitive on the smooth locus, represent $\theta$
by a closed form equal to $\beta$ outside the discs and on their
boundary collars. The pullback of this representative to the section
has integral zero. Indeed $\theta|_P=0$. For the section $\iota\colon C\to Y$ replace the representative $\omega$ by $\omega-(f|_Y)^*\iota^*\omega$. Since $\iota^*\beta=0$ and $\int_C\iota^*\omega=0$, the class and the collar forms are unchanged.

\begin{lemma}\label{lem:height-local}
On $Y_\Delta$, the integral of the $(n+1)$-st power depends
only on the ordinary cohomology class, the form $\beta$ on the
collar and the zero restriction to the section. The same holds after
the degree-$j$ étale cover with a lift of the section.
\end{lemma}
\begin{proof}
If two such representatives differ by $d\alpha$, Stokes' theorem
gives the difference of the integrals as
$(n+1)\int_{\partial Y_\Delta}\alpha\wedge\beta^n$.
On the boundary mapping torus, $\alpha$ is closed. Its class is a
sum of a monodromy-invariant constant vertical form and a multiple
of the angular form of the base, by Leray and the section. The first
wedges to zero with $\beta^n$. The coefficient of the second
vanishes by Stokes' theorem on the section disc. A lift of the
section exists since the disc is simply connected. The same proof
applies to the lifted family.
\end{proof}

\subsection{The quotient by the invariant torus}\label{sec:heights-sub2}

Use the étale cover in Lemma~\ref{lem:height-fibre}, with the identity
cover in the nodal case. In an additive case its smooth-fibre lattice
is $E\oplus F$. Indeed the quotient of $\Lambda$ by the covering sublattice
is the constant deck group, so the sublattice contains
$(T-1)\Lambda=E$. By
\cite[Proposition~4.2.4(2)]{Kim26},
the map on central identity groups is an isomorphism. Continuation
of periods thus lifts $F$, and both indices are $j$.

We record also the translation on $A_0$ for $j>1$. Write a
generator of $\Lambda/(E+F)$ as $x+\delta$, with
$x\in E_{\QQ}$, $\delta\in F_{\QQ}$. The associated
deck translation on $A_0$ is $\delta\bmod F$. Indeed a nearby
straight path in Betti coordinates from the origin to its deck
translate gives, after $j$ successive translates, the loop of class
$j(x+\delta)$. In the tube this has class $j\delta$, since
the tube retracts to $C_{\rm Kod}\times A_0$, the moving lattice
specializes to zero and $F=H_1(A_0,\ZZ)$ by continuation.
Join both endpoints to the central fibre along the section and its
translate. On iteration the added paths cancel. Replacing the
resulting path by one in the central fibre changes the iterated
class by an element of $jF$, since the deck action on $F$ is
trivial. If $\delta'\bmod F$ is the translation on $A_0$, projection of the iterated path to $A_0$ gives $j\delta'\equiv j\delta\bmod jF$. Thus $\delta'\equiv\delta\bmod F$. In particular
the translation by $x$ extends as the deck action followed by the
inverse of the continued translation by $\delta$. It permutes the
central components and fixes their common singular stratum pointwise.

Put $U_0=F$ in an additive case. At a node choose a splitting
$e^\perp=\ZZ e\oplus U_0$. Exponentiate real linear combinations of the continued periods. On the étale cover the infinitesimal action lifts uniquely. Its flows are complete along the compact fibres, and the time-one map of each period is the identity on the smooth fibres, hence everywhere. This defines an action of $\mathbb T=U_{0,\RR}/U_0$ on the covering tube. On smooth fibres these are Betti translations by a
primitive sublattice. At a node the torus maps isomorphically onto
$A_0$, including on the identified sections. In the additive
case it acts by translation on the product factor $A_0$. Indeed
the identity group there is $\mathbf G_a\times A_0$, and every
period of the additive factor is zero. In the nodal case the map to
$A_0$ is an isomorphism of real tori since it induces an isomorphism
of lattices, by the chosen complement to the torus loop.
The action is therefore free. Thus $V=\widetilde Y_\Delta/\mathbb T$ is an oriented smooth real
four-manifold with boundary, fibred over $\Delta$ with a section.
Its smooth fibres are two-tori. Its central fibre is the Kodaira
curve of the given type. Indeed at a node each orbit meets the
ruling over a fixed point of $A_0$, and the two endpoints become
identified. In an additive case the quotient of the central product
is $C_{\rm Kod}$. At a singular point a complex surface transverse
to the abelian orbit is a real slice for the torus action, so the
local intersections are those of the corresponding plane curve.
The central cycle is a fibre of the map to the disc. Its total
class has zero intersection with every component, as one sees by
moving it to a nearby fibre. This determines the component
self-intersections.

Write $m=bs$. On the boundary, orthogonal projection for the
polarization gives
\[
 \beta=\beta_U+m\beta_E,\qquad
 d_U:=\int_{\mathbb T}\frac{\beta_U^{n-1}}{(n-1)!},
 \qquad d_Um=jdb^n .
\]
Here $\beta_E$ comes from the quotient torus and has area one.
At a node the projection to $U_{0,\RR}$ need only be rational. If $\lambda(e,v)=s$, then $\Lambda=\ZZ e\oplus U_0\oplus\ZZ v$. Hence the two quotient generators are $\bar e,\bar v$, and
$\lambda(e,v-\pr_{U_0}v)=s$.
Its monodromy is a primitive transvection. The last equality
follows by integration of $\beta^n/n!$ on a smooth covering fibre.

In this decomposition $\beta_U$ is built from $2n-2$ invariant
covectors, since orthogonal projection to $U_{0,\RR}$ commutes
with monodromy. They extend to closed one-forms on the covering tube. Indeed, for $\tau\ne0$, the restriction
$H^1(Y_\Delta,\RR)\to H^1(Y_\tau,\RR)^T$
is surjective by the local invariant cycle theorem \cite[Theorem~1.7.1(2)]{dCM09} for the original tube. Pullback on the smooth fibre is an isomorphism over $\RR$, since the covering there is an isogeny after the choice of a lifted origin. Hence the assertion holds on the covering tube as well. Subtract pullbacks from the disc to make their
restrictions to the section zero. Each difference from the chosen
boundary covector is now exact on the collar, by Leray and the
section. Correct by a cut-off of a primitive vanishing on the section.
The resulting form $\beta_U^{\rm ext}$ satisfies
\[
 (\beta_U^{\rm ext})^n=0,\qquad
 \int_{\mathbb T\cdot y}(\beta_U^{\rm ext})^{n-1}=(n-1)!\,d_U
\]
for every orbit. Indeed the first equality follows from the number
of covectors, and any path in $V$ joining two points gives a homology
between their oriented torus fibres.

Suppose that $\gamma$ is a closed two-form on $V$ equal to
$m\beta_E$ on the collar, zero on the section and of degree $m/j$
on each central component. We also denote its pullback by $\gamma$.
Then $\beta_U^{\rm ext}+\gamma$ represents the lifted $\theta$.
Indeed, over the punctured disc the classes agree by retraction to
the boundary. Their difference is therefore a linear combination
of the central prime divisors, by the cohomology sequence with
supports. For $j=1$ the entire fibre is principal. For $j>1$
the degrees of the lifted $\theta$ on the curves
$D_i\times\{a_0\}$ are equal by the deck action, where $D_i$
are the components of $C_{\rm Kod}$ and $a_0\in A_0$.
Their sum is $m$. Indeed the class of
$(\beta_U^{\rm ext})^{n-1}/((n-1)!d_U)$ on the central product
is pulled back from the point class on $A_0$, since
$H^1(C_{\rm Kod},\RR)=0$. Its product with $\theta$
has degree $m$ by specialization from the smooth fibre.
The extended covectors have zero class on each $D_i$.
Thus the difference has degree zero on all the transverse component
curves. The kernel of the component intersection matrix is generated
by the entire fibre, proving the claim.

By Lemma~\ref{lem:height-local} and integration along the torus
orbits, the contribution at $p$ to $\int_Y\theta^{n+1}$ is
\begin{equation}\label{eq:height-reduction}
 \frac1j\int_{\widetilde Y_\Delta}(\beta_U^{\rm ext}+\gamma)^{n+1}
 =\binom{n+1}{2}\frac{(n-1)!d_U}{j}\int_V\gamma^2 .
\end{equation}

\subsection{The transverse intersection}

\begin{lemma}\label{lem:height-square}
There exists a form $\gamma$ as in
\eqref{eq:height-reduction}, and it satisfies
$\int_V\gamma^2=m^2\nu/(12j)$.
\end{lemma}
\begin{proof}
First construct a closed form $\gamma_0$ with boundary value
$\beta_E$, of degree one on the component meeting the section and
zero on the others. The section is transverse to the fibres. Its oriented normal plane bundle over the disc is trivial. Choose a framing over the disc and a
tubular chart which, near the boundary, is the linear Betti chart
in that framing. A compactly supported radial area form of mass one
in the normal plane gives a Thom form $u$ in the chart, with
$u^2=0$ and zero pullback to the section.

On the collar the difference $\beta_E-u$ is exact. It has fibre
degree zero, and the kernel of restriction in degree two is
$H^1(S^1,R^1\pi_*\RR)$ for the boundary projection
$\pi\colon\partial V\to S^1$. Inversion acts on this group as
$-1$, whereas both forms are invariant. Choose a primitive
$\alpha$ of the difference and subtract the pullback of its
restriction to the section. For a cut-off $\rho$ supported in
the collar and equal to one near the boundary, put
\[
 \gamma_0=u+d(\rho\alpha),\qquad
 \int_V\gamma_0^2=\int_{\partial V}\alpha\wedge(\beta_E+u).
\]
Consequently the integral depends only on the oriented Betti
mapping torus with its origin and the homotopy class of the
boundary framing. Indeed homotopic frames can be made identical
on the boundary by changing one over the disc. The boundary forms
and primitive can then be chosen identically. Any difference of
primitives is closed and has zero pullback to the section. Its
integral against $\beta_E+u$ vanishes by the boundary calculation
in Lemma~\ref{lem:height-local}, since $[u]=[\beta_E]$ there.
In particular this boundary expression multiplies by the degree
under an oriented cover of the base circle with pulled-back framing.

These data agree with those of a minimal elliptic surface of the
same Kodaira type. At a node the monodromy is a positive primitive
transvection, by the period calculation in
Lemma~\ref{lem:height-hodge} and primitivity. The nonzero continued
torus period supplies the first vector of a framing over the disc
in both models. In an additive case, after $\tau=z^a$, the moving
lattice at the good central fibre of the étale cover is the
homology lattice of the elliptic factor. The generator acts by
$\zeta$ on its Lie line. Thus the oriented integral monodromies
agree. Indeed the elliptic lattices are homothetic to the Gaussian
or Eisenstein lattice according as $a=4$ or $a=3,6$.
In a good equivariant Lie frame the Néron lattice has generators
$ze_1,e_2,\ldots,e_n$, as in Lemma~\ref{lem:height-hodge}.
The continued periods of $U_0$ span the fixed Lie space over
$\RR$ at $z=0$ in good reduction. Hence modulo their real
span the pair $ze_1,ize_1$ gives a framing over the pulled-back
disc in the Néron lattice. In flat Betti coordinates on a circle
$|z|=\varepsilon$ its projection to the moving space is, after a
constant orientation-preserving identification, $(z,iz)+o(|z|)$.
Its winding is one, exactly as for the elliptic degeneration.
Pullback multiplies a difference of winding numbers by $a$, so
the original framings also agree. This comparison uses the
untwisted product model, regardless of the degree of the map from it
to the original family. For a nodal cycle of width $m_0$ the
boundary torus bundle is the pullback of the width-one bundle by the
degree-$m_0$ covering of the circle. Its framing has the same first
vector, the continued torus period, hence the pulled-back homotopy
class. Thus the calculation for $\gamma_0$ below gives $m_0/12$
in this case.

To evaluate the square take a minimal rational elliptic surface
over $\PP^1$ all of whose singular fibres have the given
type. A general Weierstrass equation with coefficients of degrees
four and six gives type $I_1$. For the other three types use,
respectively,
\[
 y^2=x^3+B_6,\qquad y^2=x^3+A_4x,\qquad y^2=x^3+B_3^2 ,
\]
where the subscripts denote degrees and the homogeneous forms
have simple zeros. Take the minimal resolutions. By the Kodaira
classification the respective numbers of singular fibres are
$12,6,4,3$, hence $12/\nu$. The fundamental line bundle of each Weierstrass equation is $\cO_{\PP^1}(1)$, so the normal bundle of the zero section $O$ is $\cO_{\PP^1}(-1)$. For a fibre $F_0$, the class $O+F_0$ restricts trivially to $O$
and has square one, since $O^2=-1$. It is symmetric and has fibre
degree one. Thus it is represented on the smooth locus by the Betti
form by the same Leray argument as above. Glue this form to $\gamma_0$ at every
singular value. The difference from the class $O+F_0$ is vertical
and has degree zero on each component. The component intersection
matrices make it a multiple of the fibre class, and its restriction
to $O$ makes this multiple zero. Since the Betti form has square
zero, the $12/\nu$ equal contributions give
$\int_V\gamma_0^2=\nu/12$.

Write $D_1,\ldots,D_{j-1}$ for the components disjoint from the
section, and use closed representatives of their dual classes
supported away from the section and the boundary. Take
\[
 \gamma=
 \begin{cases}
  m\gamma_0 &\text{in types } I_1,\mathrm{II},\\
  m\gamma_0-\dfrac m4[D_1]&\text{in type }\mathrm{III},\\
  m\gamma_0-\dfrac m3([D_1]+[D_2])&\text{in type }\mathrm{IV}.
 \end{cases}
\]
In type $\mathrm{III}$, $D_1^2=-2$. In type $\mathrm{IV}$,
$D_1^2=D_2^2=-2$ and $D_1D_2=1$. The degrees on all components
are therefore $m/j$. The cross terms vanish since
$\int_{D_i}\gamma_0=0$. The corrections to the square are
$-m^2/8$ and $-2m^2/9$, respectively, giving the formula.
\end{proof}

\subsection{The two intersection numbers}\label{sec:heights-sub4}

\begin{proposition}\label{prop:height-intersections}
For a general line $C$, let $j_p,s_p,\nu_p$ be as above at
$p\in C\setminus C^\circ$. Then
\[
\begin{aligned}
 \int_Y\theta^{n+1}
 &=\frac{(n+1)!}{24}d b^{n+1}
   \sum_{p\in C\setminus C^\circ}\frac{\nu_p s_p}{j_p},\\
 \int_Yc_2(X)\theta^{n-1}
 &=(n-1)!d b^{n-1}
   \sum_{p\in C\setminus C^\circ}\frac{\nu_p}{s_p}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
Substituting Lemma~\ref{lem:height-square} in
\eqref{eq:height-reduction} and using $d_Um=jdb^n$, $m=bs$
gives the first identity.

For the second identity, the symplectic form embeds
$N^*_{Y/X}=\cO_Y(-\ell)^{\oplus(n-1)}$ in $T_Y$,
since pullbacks of functions on the base Poisson commute. Put
$Q=T_Y/N^*_{Y/X}$. This bundle is symplectic of rank two.
Since $\ell^2|_Y=0$, the two exact sequences for $T_Y$ give
$c_2(X)|_Y=c_2(Q)=c_2(Q^\vee\otimes\cO_Y(2\ell))$.
The differential of $Y\to C$ is a section of the last bundle.
The zero scheme is supported on the singular strata of the finitely many singular fibres. They have dimension $n-1$, hence codimension two in $Y$, so this section represents the top Chern class with scheme multiplicities. In local coordinates the
commuting Hamiltonians of the $n-1$ defining equations of $Y$
are independent and preserve the singular stratum of dimension
$n-1$. Straightening them makes the map to $C$ a function of
the two transverse coordinates alone. The multiplicity of its
critical scheme is the colength of the gradient ideal, namely
$\nu$ for the corresponding plane singularity. On the étale
cover the reduced stratum is one $\mathbb T$-orbit, on which
$\theta^{n-1}$ has degree $(n-1)!d_U$. Thus the contribution
downstairs is
\[
 \frac{(n-1)!\nu d_U}{j}=(n-1)!d b^{n-1}\frac{\nu}{s}.
\]
Summing proves the second identity.
\end{proof}
\related{For the critical scheme over a general line in dimension four, see \cite[Lemma~3.2 and Proposition~3.7]{Baj26a}.}

We compare Proposition~\ref{prop:height-intersections} with the global intersection formulas. Since $[Y]=\ell^{n-1}$, $q(\ell)=0$,
$q(\ell,\theta)=b$ and $q(\theta)=b^2h$, polarization of the Fujiki
relation and of the term of degree $2n-2$ in Riemann--Roch gives
\[
 \int_Y\theta^{n+1}=\frac{(n+1)!}{2}d b^{n+1}h,\qquad
 \int_Yc_2(X)\theta^{n-1}=12(n-1)!d b^{n-1}t .
\]
At a node the single weight is $s$. In an additive case the two
weights are $s/j,s$ and $\nu=j+1$. Hence, writing $P_{\rm wt}$
for the multiset of all weights, we obtain
\[
 12h=\sum_{w\in P_{\rm wt}}w,\qquad
 12t=\sum_{w\in P_{\rm wt}}\frac1w .
\]

\section{A section and the square root of the Todd class}\label{sec:all-ineq}

In this section, we bound the number $N$ of local monodromy weights and the order $k$ of the group of sections.
\subsection{The two classes in even cohomology}
Let $X$ be an irreducible holomorphic symplectic manifold of dimension $2n$, with $r=b_2(X)\ge4$. Normalize its Beauville form and its Riemann--Roch polynomial by
\displaybox{\int_X a^{2n}=(2n-1)!!\, d\,q(a)^n,\qquad
 R(s)=P_X(s/2)=\frac{d}{2^n n!}\big(s^n+2nt\,s^{n-1}+\cdots\big),
 \qquad \chi(a)=R(q(a)).}
Here $d,t>0$. Suppose there are $k$ disjoint smooth Lagrangian projective $n$-spaces $P_i$ with a common $q$-dual $u$ to a line, so that $a|_{P_i}=q(u,a)H_i$ with $H_i$ the hyperplane class. Assume $h=-q(u)>0$. Put
\displaybox{x=ht,\quad D=dt^n,\quad
 A_m=\frac{(r)_m}{2^m(r/2)_m}
     =\prod_{j=0}^{m-1}\frac{r+j}{r+2j},\qquad A=A_n ,}
where the Pochhammer symbols are rising.

\begin{proposition}\label{prop:two-vectors}
Put $V=AD/n!$, $W=Ah^n/(d\,n!)$ and
$B(x)=\binom{\sqrt{x}+(n-1)/2}{n}$. Then the following hold.
\begin{enumerate}
\item $V\le n+1$ and $W\le(n+1)/k$.
\item $\bigl(B(x)-A x^{n/2}/n!\bigr)^2\le(n+1-V)\bigl((n+1)/k-W\bigr)$.
\item $|B(x)|\le(n+1)/\sqrt k$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1. The two invariant vectors.}
Use the Mukai pairing on even cohomology, with the sign $(-1)^j$ on the first entry in degree $2j$. Write
\displaybox{v=\sqrt{\mathrm{td}_X},\qquad p=\frac1k\sum_{i=1}^k[P_i].}
Their squares are $n+1$ and $(n+1)/k$. The first follows from $\chi(\cO_X)=n+1$ and the vanishing of the odd Chern classes. For the second use disjointness and $N_{P_i/X}\simeq\Omega^1_{P_i}$. In fact $[P_i]^2=\int_{P_i}c_n(\Omega^1_{P_i})=(-1)^n(n+1)$. The identity $\mathrm{td}(E^\vee)=e^{-c_1(E)}\mathrm{td}(E)$ applied to $E=T_{P_i}$ gives
\begin{equation}\label{eq:all-ineq-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \langle v,e^{L_a}p\rangle
 =\int_{P_i}e^{q(u,a)H_i-(n+1)H_i/2}\,\mathrm{td}_{P_i}
 =\binom{q(u,a)+(n-1)/2}{n}.$}
\end{equation}
Here $L_a$ denotes cup product by $a$. The last equality is the Hilbert polynomial of $\PP^n$, evaluated at $q(u,a)-(n+1)/2$.

We use the Looijenga--Lunts--Verbitsky (LLV) action \cite{LL97,Ver96}. Extend $H^2(X,\RR)$ by two isotropic vectors $\alpha,\beta$ with $(\alpha,\beta)=-1$, orthogonal to $H^2$. Denote the resulting orthogonal space by $E$. In its standard representation cup product $L_a$ acts by $\alpha\mapsto a$, $b\mapsto q(a,b)\beta$ for $b\in H^2$, and kills $\beta$. Write $D_a$ for the operator obtained by interchanging $\alpha,\beta$. For $q(a)\ne0$ the Lefschetz lowering operator is $\Lambda_a=2D_a/q(a)$. The grading $H$ is cohomological degree minus $2n$, with $[L_a,2D_a/q(a)]=H$. The infinitesimal action is skew-adjoint for the Mukai pairing. This follows for $L_a,H$ from the signs and the degrees. Since $-\Lambda_a^*$ completes $L_a,H$ to another Lefschetz triple, uniqueness gives $\Lambda_a^*=-\Lambda_a$.

The degree-preserving orthogonal algebra fixes $v$. Indeed the Chern classes stay of Hodge type on all small deformations. They are annihilated by the infinitesimal Hodge rotations of the period planes, which span $\mathfrak{so}(H^2,q)$ by local Torelli and the identification of this Lie algebra with $\bigwedge^2 H^2$. The contraction identity \cite[Corollary~3.20]{Jia23} for the square root of the Todd class implies
\begin{equation}\label{eq:all-ineq-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle D_a v=(t/2)L_a v.$}
\end{equation}
Indeed Jiang gives proportionality of $\Lambda_a v$ and $L_a v$ for a K\"ahler class $a$. To compute the coefficient with our scale put $v_1=c_2(X)/24$. Riemann--Roch gives
\displaybox{\frac{\int_X v_1 a^{2n-2}}{\int_X a^{2n}}
       =\frac{t}{2(2n-1)q(a)}.}
This is the coefficient of $a^2$ in the Lefschetz decomposition of $v_1$. Project to the Lefschetz string of the unit and use $\Lambda_a a^2=2(2n-1)a$. The coefficient of $a$ gives $\Lambda_a v=tL_a v/q(a)$, proving \eqref{eq:all-ineq-3} for this $a$. The kernel of $a\mapsto D_a v-(t/2)L_a v$ is stable under the degree-preserving orthogonal algebra. Since its standard representation is irreducible, \eqref{eq:all-ineq-3} follows for all $a$.

Thus $v$ is killed by the orthogonal Lie algebra fixing
$\xi=\alpha+(t/2)\beta$, of square $-t$. Indeed the degree-preserving orthogonal algebra and all $D_a-(t/2)L_a$ span this stabilizer. Likewise $p$ is killed by the stabilizer of $u$. It has grading zero and is killed by $L_a$ whenever $a\perp u$. For nonisotropic $a$ of this kind the Lefschetz triple then gives $D_a p=0$, by the weight-zero highest weight condition. Linearity and brackets give the full stabilizer.

Choose a real isometry $G$ in the connected LLV group sending $u$ to $\sqrt{h/t}\,\xi$. One choice is
\displaybox{G=\exp(-\kappa L_u)\exp(\Lambda_u/(2\kappa)),
 \qquad \kappa=\sqrt{t/h}.}
Indeed $\exp(\Lambda_u/(2\kappa))u=u+\alpha/\kappa$ and $\exp(-\kappa L_u)(u+\alpha/\kappa)=\alpha/\kappa+(\kappa h/2)\beta$. The vector $v'=G^{-1}v$ is killed by the stabilizer of $u$, so is in the middle degree. It has type $(n,n)$ because the two operators change the bidegree by equal entries. Take a positive $(1,1)$-class $e\perp u$ in the positive cone component containing the K\"ahler cone. Such an $e$ exists since $q(u)<0$. Both $p$ and $v'$ are primitive for $e$. The Mukai pairing on this real primitive middle Hodge space is positive definite. Hodge--Riemann gives this on the K\"ahler cone, and hard Lefschetz for every positive class, by LLV, keeps the signature constant along the positive cone.

\par\smallskip\emph{Step 2. Matrix coefficients.}
Decompose the stabilizer-invariant vectors into the isotypic spaces for the orthogonal algebra of $E$. Only the spaces of traceless symmetric tensors of degree $m$ can occur. One way to see this is to work over the complex numbers and restrict to the compact real form. The functions on the compact homogeneous sphere $\mathrm{SO}(r+2)/\mathrm{SO}(r+1)$ decompose into spherical harmonics of degree $m$, each once. In particular the fixed line in each irreducible is unique. Let $C_m^\nu$ be the Gegenbauer polynomials defined by $\sum_{m\ge0} C_m^\nu(z)y^m=(1-2zy+y^2)^{-\nu}$. The normalized matrix coefficient of the fixed line is the zonal polynomial
\displaybox{Z_m(z)=\frac{C_m^{\,r/2}(z)}{C_m^{\,r/2}(1)},\quad
 Z_m(1)=1,\quad [z^m]Z_m=1/A_m.}
Indeed the spherical Laplacian on a function of the coordinate $z$ gives $(1-z^2)Z_m''-(r+1)z Z_m'+m(m+r)Z_m=0$. This equation and $Z_m(1)=1$ determine the polynomial. The generating series gives $C_m^{r/2}(1)=(r)_m/m!$ and $[z^m]C_m^{r/2}=2^m(r/2)_m/m!$. The identities extend to the present real form by complexification. The same decomposition holds for the simply connected cover since its central kernel lies in the inverse image of the stabilizer and $\operatorname{Spin}(r+2)/\operatorname{Spin}(r+1)$ is the same sphere. The highest grading in this tensor representation is $2m$, so $m\le n$. For $m=n$ there is one copy, since $H^{4n}$ is one-dimensional and the subrepresentation generated by $1$ reaches it.

Distinct spherical isotypic components are orthogonal for the Mukai pairing by invariance and Schur's lemma. Their projectors on the spherical summands can be expressed by the orthogonal Casimir, which has distinct eigenvalues $m(m+r)$ there. Thus the projected parts of $v'$ and $p$ are still real primitive middle Hodge classes. Indeed the projectors commute with the stabilizer of $u$ and with the infinitesimal Hodge rotation, so they preserve both primitivity and bidegree. Write their squared norms and mutual pairing as $V_m,W_m,B_m$. Consequently
\displaybox{V_m,W_m\ge0,\quad B_m^2\le V_mW_m,\qquad
 \sum V_m=n+1,\quad \sum W_m=(n+1)/k.}
Equality in the component inequality holds for $m=n$, by multiplicity one. Taking matrix coefficients gives the polynomial identities
\begin{equation}\label{eq:all-ineq-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \begin{aligned}
 R(2t(z-1))&=\sum_m V_m Z_m(z),\\
 \binom{\sqrt{x}\,z+(n-1)/2}{n}&=\sum_m B_m Z_m(z).
 \end{aligned}$}
\end{equation}
Indeed $\langle v,e^{L_a}v\rangle=\int_X e^a\mathrm{td}_X=R(q(a))$ and $\langle v,e^{L_a}p\rangle=\langle v',G^{-1}e^{L_a}p\rangle$ is given by \eqref{eq:all-ineq-2}. The respective arguments of the zonal polynomials are
\[((\xi,e^{L_a}\xi)/(\xi,\xi),\; (u,G^{-1}e^{L_a}u)/(u,u))=\left(1+\frac{q(a)}{2t},\frac{q(u,a)}{\sqrt x}\right).\]

In particular
$V_n=V,\quad B_n=A x^{n/2}/n!,\quad W_n=B_n^2/V_n=W$.
Apply Cauchy--Schwarz to the components other than $n$. In fact
\begin{equation}\label{eq:all-ineq-5}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \left(\sum_{m<n}|B_m|\right)^2
      \le (n+1-V)((n+1)/k-W).$}
\end{equation}
Evaluating the second identity of \eqref{eq:all-ineq-4} at $z=1$ proves (b). For (c), apply Cauchy--Schwarz to all components to get
$|B(x)|\le\sum_m\sqrt{V_mW_m}\le(n+1)/\sqrt{k}$.
\end{proof}

\begin{corollary}\label{cor:sym}
For any irreducible holomorphic symplectic manifold with $r\ge4$ and the above normalization with $d,t>0$, the first expansion in \eqref{eq:all-ineq-4} holds with $V_m\ge0$, $\sum_m V_m=n+1$ and $V_n=A_n dt^n/n!$. Put $P(s)=R(2s)$. Then $P(s)=(-1)^nP(-2t-s)$.
\end{corollary}
\begin{proof}
The calculation of $V_m$ uses only $v$ and a negative real $(1,1)$-vector $u$ in the rotation $G$. Such a vector exists because $H^{1,1}_{\RR}$ has signature $(1,r-3)$. In particular the nonnegativity and the leading coefficient calculation apply without any section.

The projection of $v$ to a spherical summand of degree $m$ is a multiple of the traceless projection of $\xi^m$, since this spans the line fixed by the stabilizer of $\xi$. The coefficient of $\alpha^m$ in this projection of $\xi^m$ is one. To see this, the trace correction is divisible in the symmetric algebra by the inverse quadratic tensor, which has no $\alpha^2$ term. Hence a nonzero projection of $v$ would have a nonzero component of grading $-2m$, in cohomological degree $2n-2m$. But $v$ is supported only in degrees divisible by four and the projection commutes with grading. Thus $V_m=0$ unless $m\equiv n\bmod2$, and the symmetry follows from $Z_m(-z)=(-1)^m Z_m(z)$.
\end{proof}

\subsection{Weight consequences}
Suppose the positive integral weights $s_i$ satisfy
\displaybox{12t=\sum_i s_i^{-1},\qquad 12h=\sum_i s_i,\qquad N=\sum_i 1.}
Then
\begin{equation}\label{eq:all-ineq-6}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle N\le12\sqrt{x}\le6(n+3),\qquad
 D\le\frac{(n+1)!}{A}\le
          \frac{6\cdot2^n(n+1)!}{(n+2)(n+3)}.$}
\end{equation}
For the second step in the first bound the binomial in Proposition~\ref{prop:two-vectors}(c) equals $n+1$ at $\sqrt{x}=(n+3)/2$ and increases strictly thereafter. The factors $(r+j)/(r+2j)$ increase with $r$ for $j>0$, so $A\ge A_n(4)=(n+2)(n+3)/(6\cdot2^n)$. Equality $N=6(n+3)$ implies that all weights coincide and $k=1$. If the weights have gcd one and their lcm is the exponent of $G^\perp$ in the polarization kernel of order $d^2$, the common weight must be one, $G$ is the full kernel and $d=1$.

\subsection{A denominator test in arbitrary dimension}
Return to the notation of Section~\ref{sec:notation}, so that $P_X(s)=R(2s)$, $b\mid2$ and $\theta=b(u+h\ell)$. On a general line $C$ let $j_C\colon C\cap U\hookrightarrow C$ be the inclusion. Put $L=H^1(C,j_{C*}\Lambda)/\mathrm{tors}$ with the pairing of Subsection~\ref{sec:parabolic-sub2}. Write $T_{\QQ}\subset L_{\QQ}$ for the subspace fixed under variation of $C$, $W=T_{\QQ}^\perp$ and $H_{\mathrm{fix}}=L^\vee\cap T_{\QQ}$. By Subsection~\ref{sec:parabolic-sub3}, each $a\in H_{\mathrm{fix}}$ lifts to an integral vector of $\ell^\perp$. Normalize the lift $\widetilde a$ by $m(\widetilde a)=0$, subtracting $m(\widetilde a)\ell$ from any lift. Then $q(\widetilde a,u)=q(\widetilde a,\theta)=0$. The indices of $\theta+j\ell$ and $\theta+\widetilde a+j\ell$ for $j\in\ZZ$ give integral values of $P_X$ on the progressions
\displaybox{z_0+b\ZZ,\qquad z_0+s+b\ZZ,\qquad
             z_0=b^2h/2,\quad s=q(a)/2.}
Let $m=\lfloor n/2\rfloor$. If $v_p(s)=-j<0$, then
\begin{equation}\label{eq:all-ineq-7}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle v_p(d)\ \ge\
 v_p(n!)-v_p(m!)-m v_p(b)+\lceil n/2\rceil j .$}
\end{equation}
The estimate uses only the leading coefficient and integrality on two progressions of common step $b$ whose offsets differ by $s$. Take $m+1$ consecutive points on the first progression and $n-m$ consecutive points on the second. The denominator at a point in the first group in the Lagrange interpolation formula has valuation at most
$m v_p(b)+v_p(m!)-(n-m)j$.
In the second group the corresponding bound is $(n-m-1)v_p(b)+v_p((n-m-1)!)-(m+1)j$, no larger than the first. The leading coefficient of $P_X$ is the sum of these interpolation fractions with integer numerators, proving \eqref{eq:all-ineq-7}.

In particular, for $d=1$ the fixed lattice is even integral at every prime. At two use $v_2(n!)=m+v_2(m!)$, and at odd primes use $v_p(b)=0$. More generally, set
\displaybox{b_p=\max\left(0,
     \left\lfloor\frac{v_p(d)-v_p(n!)+v_p(m!)+m v_p(b)}
                        {\lceil n/2\rceil}\right\rfloor\right).}
The form $p^{b_p}q$ on $H_{\mathrm{fix}}$ is integral at $p$, with even norms at two. This follows by polarization.

We apply this bound to the lattices of Section~\ref{sec:parabolic}. Let $W_{\ZZ}=L\cap W$, $T=L\cap W^\perp$, $i=[L:W_{\ZZ}\oplus T]$, and $\Delta_J=|\mathrm{disc}\,J|$. Projection of $L$ to the constant part is $H_{\mathrm{fix}}^\vee$. In particular
\begin{equation}\label{eq:all-ineq-8}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \Delta_{H_{\mathrm{fix}}}
       =\frac{\Delta_{W_{\ZZ}}}{\Delta_L}
       =\frac{i^2}{\Delta_T},\quad i\mid\Delta_T,\qquad
 -b_p(r-2)\le v_p(\Delta_{H_{\mathrm{fix}}})\le v_p(i).$}
\end{equation}
Indeed $\pr_{T_{\QQ}}L/T\simeq L/(W_{\ZZ}\oplus T)\subset T^\vee/T$. Thus $\Delta_{H_{\mathrm{fix}}}^{-1}=\Delta_T/i^2$ and $i\mid\Delta_T$. The lower bound follows by taking the determinant of $p^{b_p}q|_{H_{\mathrm{fix}}}$ in rank $r-2$.

For a single $E_w$ root block of geometric weight $g$, let $R_0$ be the ordinary positive root lattice of determinant $c=3,2,1$ in ranks $6,7,8$ respectively. By Subsection~\ref{sec:parabolic-sub5}, each transported root $v$ satisfies $\|v\|^2=2g$ and $(v,L)\subseteq g\ZZ$ in the positive convention. Hence
\displaybox{\sqrt g\,R_0\ \subseteq\ W_{\ZZ}\ \subseteq\
       \pr_W L\ \subseteq\ \sqrt g\,R_0^\vee .}
Thus $\sigma=[W_{\ZZ}:\sqrt g\,R_0]$ satisfies $i\sigma\mid c$, and $\Delta_{W_{\ZZ}}=c g^w/\sigma^2$. For $E_8$ the splitting is integral in every weight. If all $b_p=0$ and $i=1$, then $H_{\mathrm{fix}}=T^\vee$ is an even integral lattice. Since $T\subseteq T^\vee$ this forces $T=T^\vee$, so its signature implies $r\equiv6\pmod8$. In this situation the complete product identity reads
\displaybox{\prod_j s_j=(d^2/k)^2\,\Delta_{W_{\ZZ}}.}
For $E_6,E_7$ without splitting, if all $b_p=0$ then $\Delta_{H_{\mathrm{fix}}}$ divides $c$. In particular, for $E_6,E_8$ and $\sigma=1$, evenness of $H_{\mathrm{fix}}$ implies evenness of $L$ since the indicated index $i$ is odd. By Subsection~\ref{sec:parabolic-sub4}, the invariant quadratic refinement gives $b=1$, so \eqref{eq:all-ineq-7} applies with this value.

\subsection{The common target of the two evaluations}
For the rest of this section we use the evaluation maps of Sections~\ref{sec:all-linecomparison} and~\ref{sec:all-lift}, the root system of Section~\ref{sec:all-groups} and the Hodge group calculation of Section~\ref{sec:all-radonhigher}. For the divisor estimate we only need the rational Néron--Severi space of a very general fibre to have rank one. This follows also for $n=3$ from Corollary~\ref{cor:hodge}, by identifying divisor classes with Rosati-symmetric endomorphisms up to isogeny. Let $A_b$ be the abelian fibre and $\Lambda=H_1(A_b,\ZZ)$. Denote its primitive polarization by $\lambda$, with $d=\prod d_i$ and $d_1=1$. In $K=\Lambda^\#/\Lambda$ of order $d^2$ write $G$ for the fixed translations, $k=|G|$, $S=G^\perp$, and $\Lambda_S$ for the inverse image of $S$ in $\Lambda^\#$.

Consider the integral tangent roots of square $2g$ in the positive convention. For such a root $a$ there are two maps from its star label cover. The dual label $a/g$ is integral by arc divisibility. Its evaluation $\nu$ has target $A_b^\vee$. The primal label $a$ gives an evaluation $\phi$ to $A_b/G$, since the class of its dual section of the abelian family on the punctured line is in the image of the integral primal parabolic lattice. Indeed the obstruction to lifting under the polarization is the reduction of the section's period cocycle modulo the primal lattice. This follows by lifting local logarithms. The restrictions of the integral parabolic classes give exactly these cocycles. All lifts differ by invariant elements of the kernel, which on the transverse line are precisely $G$ by Lefschetz. Taking the quotient removes the ambiguity, also in the family of lines. Equivalently one first works on the open incidence and then extends to the finite normal star cover by the graph construction and finiteness of the isogeny. These maps satisfy
\displaybox{\bar\lambda\phi=[g]\nu,\qquad
      \bar\lambda:A_b/G\longrightarrow A_b^\vee .}
They therefore combine to a map to one component of the abelian fibre product, using an arbitrary origin on that component.

In $H^1(A_b^\vee,\QQ)=\Lambda_{\QQ}$, the first integral cohomology of this common target is
\begin{equation}\label{eq:all-ineq-10}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle B=\Lambda+g\Lambda_S.$}
\end{equation}
Indeed on the homology of $A_b^\vee$ the connected cover corresponds to the sublattice of $\Lambda^\#$ whose $g$-multiples lie in the inverse image of $G$. Dualizing gives \eqref{eq:all-ineq-10}, using $\Lambda_S$ as the dual of the inverse image of $G$. The positive alternating form for the moments in standard root coordinates on $B$ is $\lambda/g$, since the dual root labels have squared length $2/g$. Write its rational elementary divisors as $\epsilon_1\mid\cdots\mid\epsilon_n$, and those of $\lambda$ on $\Lambda_S$ as $e_1\mid\cdots\mid e_n$. Divisibility of rational numbers means that the quotient is an integer. Then
\begin{equation}\label{eq:all-ineq-11}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \epsilon_i\mid d_i/g,\qquad \epsilon_i\mid g e_i,\qquad
 D_0:=\prod_i\epsilon_i=\frac{d}{g^n|gS|},\qquad
 D_0^2=\frac{k\,|S[g]|}{g^{2n}|gS|}
       \le\frac{k}{g^2|gS|}.$}
\end{equation}
The first two assertions follow from divisibility of invariant factors under restriction to a sublattice, applied to the two summands of \eqref{eq:all-ineq-10}. To see this over a discrete valuation ring, restriction gives a matrix $P^t C P$. For every $j$, the image modulo $p^j$ of this matrix is a subquotient of the image of $C$, so has no more nonzero cyclic factors. Clear common denominators first. For the determinant use $[B:\Lambda]=|gS|$ and $|S|=d^2/k$. Finally $S[g]\subset K[g]$ and $|K[g]|\le g^{2(n-1)}$.

The same construction works when two maps are compatible up to a constant translation. If a standard weight is evaluated at dual scale $a_1/\sqrt g$ and primal scale $a_2\sqrt g$, one uses the sum $a_1\Lambda+a_2g\Lambda_S$ in rational cohomology. This follows by viewing the two maps jointly into the product. Their image lies in a translate of a connected abelian subvariety with the indicated rational graph, and restriction of integral first cohomology from an abelian variety to a connected abelian subvariety is surjective. In particular the elementary divisors now divide both $a_1^2d_i/g$ and $a_2^2g e_i$. These assertions require that both evaluations be defined on the same orbit cover.

\subsection{The divisor estimate}
Let $\cO$ be an orbit of evaluation rank $n-1$. Write $L_j=|\cO|F_j$ for the moments of Subsection~\ref{sec:all-Ecases-sub2} and $D$ for the product of the elementary divisors of the target pairing. By the conormal identity of Section~\ref{sec:all-star}, the direction map is the composite of the evaluation with the Gauss map of its reduced image. The pullbacks of integral one-forms on the common target give the lattice required in Lemma~\ref{bl:gauss}. In the present normalization that lemma gives
\begin{equation}\label{eq:all-ineq-12}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle D\ge\frac{L_{n-2}}{2L_{n-1}^2}.$}
\end{equation}

\section{Integral parabolic cohomology}\label{sec:parabolic}

In this section, we compute the discriminant of the integral parabolic lattice, identify its constant part and determine the divisibilities of cycles at tangencies.
We work in dimension $2n$. Statements using the type $(1,a,c)$ concern $n=3$, and in any dimension $c=d_n$.
Use the notation of Section~\ref{sec:notation}. In this section $L$ denotes an integral parabolic lattice and $\ell$ the divisor from the base. Let $C$ be a general line, $j_C:C^\circ=C\cap U\hookrightarrow C$. Choose ordered positive meridians of product one with monodromies $T_i$ and put $V_i=(T_i-1)\Lambda$.

\subsection{Moving lattices and finite images}\label{sec:parabolic-sub1}

By Lemma~\ref{lem:height-fibre}, $V_i$ is primitive in $\Lambda$. The Smith factors of $T_i^{-t}-1$ are the same as those of $T_i-1$, so the same holds for the dual local system.
The $V_i$ generate $\Lambda$ integrally. The section identifies the fundamental group of the smooth family with the semidirect product of $\Lambda$ and $\pi_1(U)$. The boundary map from the second homotopy group of $U$ vanishes, again by the section. Restoring the divisors kills precisely the normal closure of their meridians. Each meridian can be taken at the section since the generic fibre of each divisor is integral and reduced. Preimages of strata of higher codimension have codimension at least two by equidimensionality. Thus simple connectivity of $X$ says the coinvariants of $\Lambda$ are zero. Lefschetz surjectivity transfers this to the line. Transporting each image by the preceding meridians does not change their sum.

At a node $V_i=\ZZ e$ with $e$ primitive, and, up to the global orientation convention,
\displaybox{T_i x=x+\frac{\lambda(e,x)}{g}e,\qquad g=\operatorname{div}_\lambda(e).}
The formula follows from the symplectic condition and saturation. At an additive point put $j=\det(T_i-1)|_{V_i}=1,2,3$ in types II, III/2, IV/3 respectively. The orthogonal projection of $\Lambda$ onto the moving plane equals $(T_i-1)^{-1}V_i$. This is an overlattice of $V_i$ of index $j$. In an oriented basis of $V_i$ the moving restriction is $sJ$, with $J$ unimodular alternating. Pairing with the projected lattice shows $s=jg$ with $g$ integral. One may choose a cyclic basis $e,T_i e$ of the moving lattice, by the standard order-six, four and three integral matrices, equivalently by principality over the Gaussian or Eisenstein integers. The matrix in this basis is
\displaybox{\begin{pmatrix}0&-1\\1&2-j\end{pmatrix}.}

Write $K=\Lambda^\#/\Lambda$, with $\Lambda^\#$ the dual for $\lambda$. At a node $(T_i-1)K$ is generated by $e/g\bmod\Lambda$. At an additive point the projection of $\Lambda^\#$ to the moving plane is $(1/s)V_i$ since $V_i$ is primitive. Thus the image is
\displaybox{(T_i-1)K=\left((1/s)(T_i-1)V_i+\Lambda\right)/\Lambda
          \simeq \ZZ/g\oplus\ZZ/(jg).}
The sum of the meridian images has exponent $M$. Its annihilator is $\bigcap_i\ker(T_i^{-1}-1)=G$, so it is $S=G^\perp$. Thus $|S|=d^2/k$, $M\mid c$ and $MK\subset S^\perp=G$. Moreover the ideal $\lambda(V_i,\Lambda)$ is generated by the smaller local weight $g$, using the projected lattice at additive points. The $V_i$ generate $\Lambda$ and $\lambda$ is primitive, so the gcd of all weights is one.

For a prime $p$, pass to the nondegenerate quotient of $\Lambda/p\Lambda$ by the radical. The total moving rank there equals the number of weights prime to $p$. Indeed the moving image is the image of $V_i$, and at a node the axis survives exactly when $p\nmid g$. At an additive point the elementary divisors of the restriction pairing $V_i\times\Lambda$ are $g,jg$, by the projected lattice formula. There are no invariant vectors on this quotient since the moving images generate and the quotient is self-dual. Thus the total moving rank is at least twice its dimension. This follows from the parabolic presentation below over $\FF_p$, whose first arrow is injective and last arrow surjective on this system. For $p=2$ and quotient dimension two or four the total moving rank is even. In dimension $2n=6$ with $2\mid c$ this dimension is two or four according as $a$ is even or odd. Indeed the rank-one images are transvections and the rank-two actions have order three, since in rank two $j$ is odd and $T_i$ has polynomial $x^2+x+1$ on its moving space. Transvections are odd permutations in $\Sp_2(2)=S_3$ or $\Sp_4(2)=S_6$, whereas elements of order three are even. The product relation proves the claim. For $n=3$, if all weights are powers of two and $c$ is odd, all weights are one. Then $N=12t$ is even by integrality of $120dt^3=5dN^3/72$.

The same parity test at the top valuation $v_2(c)>0$ follows by duality. Equip $\Lambda^\#$ with $c\lambda$. A nodal weight $g$ becomes $c/g$. At an additive point the moving lattice is now $(1/s)(T_i-1)V_i$, saturated by the Smith assertion for the dual. The moving pairing has elementary divisor $cj/s=c/g$, so the weights become $c/s,c/g$. This top argument does not require generation for the dual lattice, since it uses just the product relation.

\subsection{The parabolic lattice and its discriminant}\label{sec:parabolic-sub2}
Put
\displaybox{L=H^1(C,j_{C*}\Lambda)/\mathrm{tors},\qquad
 L'=H^1(C,j_{C*}\Lambda^\vee),\qquad
 \Lambda^\vee=\Hom(\Lambda,\ZZ).}
Identify $\Lambda^\vee$ with $\Lambda^\#$ by $\lambda$. Evaluation gives a perfect pairing of the free parabolic groups. For instance $j_{C*}\Lambda[1]$ and $j_{C*}\Lambda^\vee[1]$ are integral Verdier duals since the local invariants and coinvariants are dual without torsion terms by saturation. Equivalently use the image of relative in absolute cohomology on a punctured sphere with boundary and Poincaré--Lefschetz duality. The integral parabolic subgroup on the free part is saturated since it is a kernel of restriction into torsion-free boundary coinvariants. The group $L'$ is torsion free as shown below. We use $L'=L^\vee$ and choose the sign of the symmetric form so it agrees with $q$ on the fixed part. In Betti coordinates the form is $-\int_{C^\circ}\lambda(p\wedge p')$, using one compactly supported representative. The minus sign comes from interchanging a base and a vertical differential in the mixed lifts below.

Write $P_i=T_1\cdots T_{i-1}$ and $V'_i=P_iV_i$. Cocycle evaluation on the generators, subject to the local parabolic conditions and their product relation, identifies parabolic cohomology before removing torsion with the middle cohomology of
\begin{equation}\label{eq:parabolic-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \Lambda\xrightarrow{\ \partial\ }\bigoplus_i V'_i
       \xrightarrow{\ \Sigma\ }\Lambda,\qquad
 \partial a=(P_i(T_i-1)a)_i,\quad \Sigma(x_i)=\sum_i x_i.$}
\end{equation}
The map $\Sigma$ is surjective by generation. Also $\ker\partial=\Lambda^{\pi_1(C^\circ)}=0$ by symplectic duality. In particular
$\rk L=\sum_i\rk V_i-2\rk\Lambda=N-4n$.
The saturation index of the coboundaries equals the order of the invariant group of $\Lambda_{\QQ}/\Lambda$, by saturation of each $V_i$ and absence of rational invariants. For a fixed class $a+\Lambda$ one has $\lambda(a,(T_i-1)y)=\lambda((T_i^{-1}-1)a,y)\in\ZZ$ for every $y\in\Lambda$. Thus $a\in\Lambda^\#$ by generation. Conversely every element of $G$ is such a fixed class. Hence this index is $k$. For the dual lattice there are no nonzero invariant torsion characters since they annihilate every $V_i$. This proves the torsion assertion for $L'$.

Up to an overall sign, the pairing on \eqref{eq:parabolic-1} is
\begin{equation}\label{eq:parabolic-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \mathcal B(x,y)=
 \sum_i\lambda(P_i a_i,y_i)-\sum_{j<i}\lambda(x_j,y_i),
 \qquad x_i=P_i(T_i-1)a_i.$}
\end{equation}
The inverse lifts are immaterial since fixed vectors are orthogonal to the corresponding images. For a cochain verification let $\gamma_i$ be the meridians, $h_i=\gamma_1\cdots\gamma_{i-1}$, and denote the two crossed homomorphisms by $u,v$. Cut the punctured sphere along paths to its boundary circles and triangulate the resulting relation polygon from its first vertex. Up to orientation its relative fundamental chain is represented in the normalized bar complex by $\sum_i[h_i\mid\gamma_i]$, with boundary $\sum_i[\gamma_i]$. The cup product on these triangles sums to
\[
 \sum_i\lambda(u(h_i),P_i v(\gamma_i))
 =\sum_{j<i}\lambda(x_j,y_i).
\]
The first cochain is a coboundary on each boundary circle with primitive $a_i$. Passing to relative cohomology subtracts the boundary evaluation $\sum_i\lambda(a_i,v(\gamma_i))$. This gives \eqref{eq:parabolic-2} up to the common sign, also when the local primitives are only rational. In particular, when two equal meridians occur first and an arc has entries $e,-e$, its pairing with a second cocycle is, up to sign,
\[
 \lambda\big((T_1-1)^{-1}e,\,v(\gamma_1)-v(\gamma_2)\big).
\]
Here the term in the strict triangle changes the first primitive to its translate by $T_1$ in the second endpoint pairing. On a coboundary in the first slot \eqref{eq:parabolic-2} telescopes to $\lambda(a,\Sigma y)$. Its skew part is $-\lambda(\Sigma x,\Sigma y)$, using the identity
\displaybox{B_i(v,w)-B_i(w,v)=-\lambda(v,w),\qquad
 B_i(v,w)=\lambda((T_i-1)^{-1}v,w).}
In particular the restriction to the kernel of the sum is symmetric.

Taking the quotient of \eqref{eq:parabolic-1} for $\Lambda^\#$ by that for $\Lambda$ gives the finite complex
\begin{equation}\label{eq:parabolic-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle K\longrightarrow P_{\mathrm{loc}}=\bigoplus_i P_i(T_i-1)K\longrightarrow K.$}
\end{equation}
The middle identification follows from local saturation. The long exact sequence, using surjectivity of $\Sigma$ for $\Lambda$, identifies $L^\vee/L$ with the middle cohomology of \eqref{eq:parabolic-3}. The sum image is $S$, and the coboundary image is $K/G\simeq S^\vee$. Consequently
\begin{equation}\label{eq:parabolic-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle |\operatorname{disc} L|=\frac{k^2}{d^4}\prod_{p\in P_{\mathrm{wt}}}p,
 \qquad M(L^\vee/L)=0.$}
\end{equation}
In particular $(d^2/k)^2$ divides the product of the formal weights.

For a finite abelian $p$-group $A$ write $n_j(A)$ for the number of cyclic factors of order at least $p^j$, and $l_j(A)=\log_p|p^j A|$. Use the $p$-parts of $P_{\mathrm{loc}},S,D_L=L^\vee/L$. For $j\ge1$ in the first line and $j\ge0$ in the second, we have
\displaybox{\begin{aligned}
 n_j(P_{\mathrm{loc}})-2n_1(S)&\le n_j(D_L)\le n_j(P_{\mathrm{loc}}) ,\\
 l_j(D_L)&\le l_j(P_{\mathrm{loc}})-2l_j(S).
 \end{aligned}}
Indeed in $0\to A\to B\to C\to0$ one has $l_j(B)\ge l_j(A)+l_j(C)$. Also passing from $B$ to the subgroup $A$ can lose at most $n_1(C)$ factors counted by $n_j$, as seen by generating $p^{j-1}B$ from $p^{j-1}A$ and lifts of generators. Duality gives the corresponding statement for the quotient. Apply these facts twice to \eqref{eq:parabolic-3}.

\subsection{Integral classes on the fixed part}\label{sec:parabolic-sub3}
For $x,y\in\ell^\perp$, polarized Fujiki gives
\[
 \int_X xy\ell^{n-1}\theta^{n-1}=(n-1)!db^{n-1}q(x,y).
\]
Fibre integration on the line gives the same factor $(n-1)!db^{n-1}$ times the parabolic pairing with the inverse alternating form. Indeed one may use compactly supported representatives of parabolic classes on the punctured line. The Betti trivializations with the section as origin have locally constant linear transition maps. Hence a compactly supported one-form with coefficients in $\Lambda^\vee_{\RR}$ lifts to a two-form by wedging with the corresponding invariant vertical one-forms. Differences with global lifts restrict to zero on the punctured family and are generated by the irreducible fibre divisors, which do not contribute. In particular the restriction on $\ell^\perp/\QQ\ell$ is injective.

Let $W$ be the variable rational part for moving lines, and $T_{\QQ}=W^\perp$ in $L_{\QQ}$. By the fixed-part result in \hyperref[sec:radon]{the Radon section}, $T_{\QQ}$ is the image of the transcendental system of $X$. Its rank is $r-2$. Put $H=L^\vee\cap T_{\QQ}$. We claim that the restriction $\ell^\perp\cap H^2(X,\ZZ)\to H$ is surjective with kernel $\ZZ\ell$.

Indeed take a rational lift on $X$. The integral crossed homomorphism representing the vector on $C^\circ$ descends rationally along $\pi_1(C^\circ)\twoheadrightarrow\pi_1(U)$. It vanishes on the kernel already integrally since a coboundary restricts to zero there and the coefficients are torsion free. Thus it defines a class in $H^1(U,\Lambda^\vee)$. In Leray for $f_U\colon X_U\to U$, the only possible outgoing differential is
$d_2^{1,1}\colon H^1(U,\Lambda^\vee)\to H^3(U,\ZZ)$.
It vanishes since the section splits $f_U^*$. The same splitting in degree two gives
\[
0\longrightarrow H^2(U,\ZZ)\xrightarrow{f_U^*}
F^1_{\rm Ler}H^2(X_U,\ZZ)\longrightarrow H^1(U,\Lambda^\vee)\longrightarrow0 .
\]
Normalize both the rational and the integral lift by subtracting the pullback of their restrictions to the section. The rational normalization extends over $X$ because the section extends over $B$. The two normalized lifts agree rationally on $X_U$ by exactness and injectivity of inflation from $\pi_1(U)$ to $\pi_1(C^\circ)$. The obstruction to extending the integral lift lies in $H^3_{X\setminus X_U}(X,\ZZ)$. This group is torsion free. Delete the singular loci of boundary divisors and all higher-codimension strata. Restriction on supports in degree three is injective since codimension at least two contributes nothing below degree four. Purity identifies the resulting group with a sum of $H^1$ of smooth divisors. The obstruction is rationally zero and therefore zero.

Subtracting $m(\alpha)\ell$ from an integral lift $\alpha$ makes it orthogonal to $u$ and hence to $\theta$. This lift is unique, since the kernel of the rational restriction on $\ell^\perp$ is $\QQ\ell$ and $m(\ell)=1$. Thus $H$ identifies isometrically with $\NS(X)^\perp\cap H^2(X,\ZZ)$ for the normalized $q$. Its signature is $(2,r-4)$. For $n=3$, the index polynomial of Section~\ref{sec:arithmetic} is therefore integral on $H$.

Write $W_{\ZZ}=W\cap L$ and $T=L\cap T_{\QQ}$. For $x\in T_{\QQ}$ we have $(x,\pr_{T_{\QQ}}L)=(x,L)$, whence $(\pr_{T_{\QQ}}L)^\vee=H$ and $\ker(\pr_{T_{\QQ}}|_L)=W_{\ZZ}$. Hence
\displaybox{|\operatorname{disc}H|=\frac{|\operatorname{disc} W_{\ZZ}|}
                              {|\operatorname{disc} L|}.}
When $L=W_{\ZZ}\perp T$ integrally, $H=T^\vee$.

In dimension six, for $\alpha\in H$ put
\displaybox{Y=\frac{q(\alpha)}{2t},\qquad
 \chi(\alpha)=4(1+Y)+\frac D6 Y(Y+1)(Y+2).}
Here $D=dt^3$. If $v_p(Y)=-b'<0$, then $v_p(D/6)-3b'$ must be nonnegative or equal to $v_p(4)-b'$, by integrality. Thus for
\displaybox{B_p=\max\left(0,\left\lfloor\frac{v_p(D/6)}{3}\right\rfloor,
                 \left\lfloor\frac{v_p(D/6)-v_p(4)}{2}\right\rfloor\right)
           -v_p(t)}
the form $p^{B_p}q$ on $H$ is integral at $p$ and has even norms at two. The bilinear assertion follows by polarizing the quadratic one. In the split case $B_p\ge0$ because $T$ is integral and $H=T^\vee\ne0$.

\subsection{Parity}\label{sec:parabolic-sub4}
The lattice $L$ is even if and only if there is a monodromy-invariant quadratic refinement of $\lambda\bmod2$. Start with any refinement $Q_0$. On each transported $V'_i$, the function $B_i(v,v)+Q_0(v)$, with $B_i$ transported as well, is linear modulo two by skew symmetrization. On the kernel of the sum the diagonal parity of \eqref{eq:parabolic-2} is the sum of these functions since the cross terms in $Q_0(\sum x_i)$ give precisely the strict triangle. Since the sum map is onto, evenness is equivalent to all these functions being restrictions of one linear function on $\Lambda$. Correcting $Q_0$ by it gives a refinement $Q'$ satisfying
$Q'((T_i-1)y)=\lambda(y,T_i y)\pmod2$,
in the corresponding transported coordinates. This is exactly invariance under the transported meridians, and they generate the same group. The argument is reversible. For the abelian scheme with section, symmetric bundles of fibre class $\lambda$, rigidified at zero, correspond to these quadratic refinements by the Appell--Humbert description. Explicitly the semicharacter is $(-1)^{Q'}$, since symmetry makes its values signs. This correspondence respects continuation. The choices form a finite étale torsor under the dual two-torsion. Indeed their squares are the prescribed rigidified Poincaré pullback of class $2\lambda$, and two symmetric choices differ by a two-torsion bundle. Thus an invariant choice descends to the generic field, with rigidification removing the scalar automorphisms. Divisor closure on $X$ gives $b=1$. Conversely if $b=1$, the normalized bundle of class $\theta$ is symmetric by inversion and supplies the invariant choice. This proves the equivalence with $b=1$. The equivalence between evenness and an invariant refinement used only the lattice and the surjective sum map.

\subsection{Tangency weights and integral splittings}\label{sec:parabolic-sub5}
Suppose $W$ is simple and definite. At a general tangency to a nonlinear component, let an arc join the two coalescing punctures. We compute the divisibility of the class carried by the arc for each weight of Section~\ref{sec:notation}. Choose $e\in V_i$ with $|B_i(e,e)|=g$, for instance the first cyclic basis vector in the additive case. At an additive point $v=(T_i-1)e$ has $|B_i(v,v)|=jg$, since $T_i-1$ on the moving plane is a similitude of factor $j$ for the symmetric part. Also
\displaybox{\lambda(v,\Lambda)=\lambda(e,V_i)=jg\ZZ,\qquad
 B_i(v,V_i)\subset jg\ZZ.}
For the short vector, use $T_i^2-(2-j)T_i+1=0$ on $V_i$. In the basis $e,T_i e$ we get
\[
 (T_i-1)^{-1}e=\frac{(1-j)e-T_i e}{j},\qquad
 |\lambda(e,T_i e)|=jg .
\]
Since the projection of $\Lambda$ is $(T_i-1)^{-1}V_i$, this gives
\[
 \lambda(e,V_i)=jg\ZZ,\qquad
 \lambda(e,\Lambda)=B_i(e,V_i)=g\ZZ .
\]
At a node choose $w\in\Lambda$ with $(T_i-1)w=e$. Then $|\lambda(w,e)|=g$ by the primitive transvection formula, hence $B_i(e,V_i)=g\ZZ$ also in this case. Putting the merging punctures first in \eqref{eq:parabolic-2}, the arc has transported entries $v,-v$ or $e,-e$, with all other entries zero. Thus an arc of weight $z$ has square of absolute value $2z$ and pairs with all of $L$ in $z\ZZ$. The local half-twist acts on the arc space by $-T_i$ or $-T_i^{-1}$, which has no eigenvalue $1$. Thus the class is orthogonal to the fixed part and its orbit spans $W$ over $\QQ$ by simplicity.

Use the positive sign for the definite form on $W$. If two spanning orbits have these properties at weights $y,z$, choose nonorthogonal vectors from them. Their pairing is divisible by $\operatorname{lcm}(y,z)$, hence
\displaybox{\frac{yz}{\gcd(y,z)^2}\le4.}
This comparison uses only the stated properties of the orbits and also applies to any substitute vectors obtained from linear components.

For weights $y,3y$, divide the positive form by $y$. In this normalization take a long vector $e$ of square six. Some short vector $v$ of square two meets it in three after a sign choice. Put $v'=v-e$. The Gram matrix of $v,v'$ is $A_2$. A short vector outside their plane pairs with $v,v'$ in $\{0,\pm1\}$, and the two pairings agree modulo three by the long divisibility. If both are nonzero its projection already has square two. Thus every remaining short vector is orthogonal to this plane. The projection of $L$ onto the plane lies in its $A_2$ lattice since the two normalized pairings are integral and congruent modulo three. Every long vector projects into $3 A_2^\vee$, whose minimum square is six, so any such vector outside the plane is also orthogonal to it. Repeating this argument gives an integral orthogonal splitting $L=W_{\ZZ}\perp T$, $W_{\ZZ}\cong -y A_2^{\,w/2}$
in the sign convention of the fixed part. The planes are permuted since they are the irreducible root factors.

For weights $y,4y$, any nonzero pairing of a long and short vector is $4y$ in absolute value, forcing the long vector to be twice the short one up to sign. Every short vector therefore pairs with all of $L$ in $2y\ZZ$. The short vectors are mutually orthogonal up to sign, span $W$ and give the integral orthogonal splitting with $W_{\ZZ}\cong -y A_1^{\,w}$.

More generally one orbit of weight $y$ already gives a positive definite integral lattice generated by roots after dividing the form by $y$. The finite set of all its norm-two vectors forms a simply laced root system. Its irreducible factors are permuted transitively by simplicity. This last statement concerns the lattice generated by that orbit and does not assume it is saturated in $L$.

\section{Monodromy and the line transform in arbitrary dimension}\label{sec:all-radonhigher}

In this section, we exclude isotriviality, determine the connected monodromy representation and derive the period estimates used in Section~\ref{sec:allplanes}.
Let $V=\Lambda_{\QQ}$, and let $H$ be the identity component of the Zariski closure of the monodromy on $V_{\CC}$.
\begin{proposition}\label{prop:variation}
Assume $n\ge3$. Then the following hold.
\begin{enumerate}
\item The period map has generic rank $n$.
\item The $H$-module $V_{\CC}$ is irreducible.
\item If $n\ge4$, then $H=\Sp(V_{\CC},\lambda)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1. Exclusion of isotriviality.}
By the global invariant cycle theorem \cite[Théorème~4.1.1(ii)]{Del71} and the restriction calculation in Section~\ref{sec:notation},
$(\bigwedge^2 V^\vee)^{\pi_1(U)}=\QQ\lambda$.

Suppose the variation is isotrivial. The monodromy is finite, being integral and unitary. An orthogonal splitting of its complex tangent representation would give independent invariant alternating forms by taking the imaginary parts of the Hermitian forms on the summands. Since invariants commute with extension of scalars, the representation is irreducible. The meridians generate the group up to conjugacy since $B$ is simply connected. By Lemma~\ref{lem:height-fibre} and the local matrices in Section~\ref{sec:parabolic}, a node gives a nontrivial unipotent, which is impossible in a finite group. Every remaining meridian acts on the tangent space by a complex reflection of order three, four or six. The connected image of $T-1$ for such a reflection is an elliptic curve with Gaussian or Eisenstein multiplication. Its conjugates span, so the full fibre is isogenous to its $n$-th power. Analytic traces of integral endomorphisms are integral in the corresponding imaginary quadratic field since they belong to the field by the isogeny and are algebraic integers by the integral homology action. In particular the Gaussian and Eisenstein cases cannot mix.

Write $R_i=1+(\zeta_i-1)P_i$ for the reflections, with unit vectors spanning the images of the Hermitian projections $P_i$. Use inverses to choose the primitive eigenvalues consistently. For distinct lines and unit generators $e_i,e_j$ put $t_{ij}=|\langle e_i,e_j\rangle|^2$. Then
$\tr((1-R_i)(1-R_j))=(1-\zeta_i)(1-\zeta_j)t_{ij}$
is an algebraic integer. Thus $t_{ij}$ is real in the imaginary quadratic field and hence rational. An order-six direction would be orthogonal to all the others by norms and is impossible. The possible nonzero overlaps are $1/2$ for order four and $1/3,2/3$ for order three. The graph whose edges are the nonorthogonal pairs is connected by irreducibility. For two adjacent lines choose a path leaving their span. The first line outside the span pairs nontrivially with at least one of the two original lines. This gives a connected independent triple containing the prescribed edge. On a triple the Gram determinant is
$1-t_{12}-t_{23}-t_{31}+2\Re M$,
where $M$ is the cyclic product of the three inner products. A Gaussian chain has zero determinant, and in a Gaussian triangle $(1-i)^3 M$ is a unit by the triple trace and its norm, giving $\Re M\le1/4$. In the Eisenstein case an edge of overlap $2/3$ cannot occur in a chain since $1-2/3-1/3=0$. In a triangle with such an edge the norm of $(1-\zeta)^3M$ is two, four or eight. Only four can be an Eisenstein norm, as two is inert. The trace is then twice a unit and $(1-\zeta)^3$ is purely imaginary, so $\Re M\le1/3$, still too small for positive determinant.

Thus only order-three reflections occur, and all edges have overlap $1/3$. For adjacent projections, $P_iP_jP_i=P_i/3$ and $P_jP_iP_j=P_j/3$. With $z=\zeta-1$ this gives
$R_iR_jR_i-R_jR_iR_j=z(1+z+z^2/3)(P_i-P_j)=0$.
Hence adjacent reflections are conjugate. Their two-dimensional integral moving lattices have common weight $g$ and alternating form $3gJ$. Each pairs with the ambient lattice in multiples of $g$. The meridian images generate the integral lattice, hence $g=1$ by primitivity.

Use the Hermitian form normalized so that its imaginary part multiplied by $2/\sqrt3$ gives the alternating form up to sign. Each moving lattice is free of rank one over the Eisenstein ring, and a generator has squared length three. The whole lattice is an Eisenstein module by generation, with scalar multiplication preserving each moving lattice. All its pairings belong to the Eisenstein ring by integrality of the imaginary parts, also after multiplication of the second argument by $\zeta$. Between moving generators the off-diagonal entries have norm zero or three for distinct lines, so are divisible by $\sqrt{-3}$, as are the diagonal entries. Hence \emph{all} pairings are divisible by $\sqrt{-3}$. For any $j$ independent generators the Hermitian determinant is an integer divisible by $3^{\lceil j/2\rceil}$. Indeed it is a rational Eisenstein integer divisible by $(\sqrt{-3})^j$. The determinant is also the absolute Pfaffian for the corresponding pairs of integral vectors, by the real volume formula. In particular the full polarization degree is divisible by $3^{\lceil n/2\rceil}$, by choosing a module basis over this principal ideal domain.

Choose a connected independent sequence of generating directions, adding a vector nonorthogonal to one already chosen each time. Such a choice is possible by taking an edge leaving the span, choosing the preceding endpoint in that span and then observing that some basis vector there is nonorthogonal to the new endpoint. The first two Gram determinants are three and six. Each later ratio is at most two by projection to the preceding adjacent line. Equality would make the projection to the whole preceding span proportional to just that generator. Its inner product with a previously chosen neighbour of that generator would then have absolute value one, impossible. The third determinant is thus strictly less than twelve and divisible by nine, so equals nine. If $n\ge4$, the fourth is strictly less than eighteen and divisible by nine, again nine. A fifth would be strictly less than eighteen and divisible by twenty-seven. Hence $n=3$ or $4$. In both cases the degree $d$ divides nine by the sublattice index formula and is divisible by nine, so $d=9$.

For $n=3$ the Hodge determinant has degree four, and its correction at every singular value is $1/3$, by Section~\ref{sec:heights}.
After a finite cover killing monodromy the good Hodge bundle is flat. Hence there are twelve singular values, $t=4/3$ and $h=4$.
By Corollary~\ref{cor:sym} the polynomial $P_X(z)$ is odd about $-t$.
Writing $u=3z$ and using $P_X(0)=4$ gives
$162(P_X(z)-4)=9u(u+4)(u+8)+162u$.
The classes $\theta+k\ell$ give $z=2b^2+kb$.
Taking $k=0$ gives $z=2b^2$, so $v_3(z)=0$ since $b\mid2$.
Then $v_3(u)=1$ and the right side has valuation three, contradicting integrality of $P_X(z)$.

For $n=4$, all divisorial degenerations have type $\mathrm{IV}/3$. The degree of the discriminant is $3(n+1)$, since the flat determinant has degree zero on a finite killing cover of a general line and each upper correction is $1/3$. Consequently $h=5$ and $t=5/3$. With $z=q/2$, the degree-four index polynomial is even about $-t$, so its expansion is
\displaybox{P(z)=\frac d{24}z^4+\frac{dt}{6}z^3+c_2z^2+c_1z+5,
       \qquad c_1=2t c_2-dt^3/3 .}
Integral base twists give integral values on $b^2h/2+b\ZZ$, dense in $\ZZ_3$. Since $d=9$, the leading two coefficients are 3-integral. Evaluations at $1,-1$ give $c_2,c_1\in\ZZ_3$, contradicting the formula for $c_1$ since $v_3(dt^3/3)=-2$. This excludes the isotrivial case.

\par\smallskip\emph{Step 2. Absolute irreducibility.}
For Steps~2 and~3 we use only nonisotriviality, the symplectic period forms, the uniqueness of the invariant alternating form and the list of rational meridian actions. These hypotheses also hold in Part~I for a nonisotrivial fibration with arbitrary positive nodal widths.

By the variation dichotomy \cite{Bak25} the period map has injective derivative at a general point. Locally on the smooth base the differential of the weight-one period map is the symmetric cubic of the integrable system. Explicitly choose a real symplectic marking and normalize by an invertible half of the period frame. The corresponding period one-forms are closed. Indeed a locally constant homology class can be represented locally by a smooth family of loops, and integration of the pullback of the closed symplectic form over the loop gives the period one-form up to sign. The normalized half of these forms thus gives local coordinates. The remaining closed forms are given by a symmetric period matrix in those coordinates, so its derivatives are fully symmetric. In particular no nonzero direction of the Hodge subspace $F^1$ is killed by all the derivatives, since symmetry would put that direction in the kernel of the period derivative.

Pass to the finite cover killing the component group. The algebra of flat endomorphisms on that cover is a constant sub-Hodge structure by the theorem of the fixed part \cite[Corollaire~4.1.2]{Del71}. An endomorphism of type $(1,-1)$ would take the full flat space into $F^1$, hence its image would be a flat subspace of $F^1$, which the preceding observation excludes. Conjugation excludes $(-1,1)$. Thus each flat endomorphism preserves the Hodge decomposition.

The skew-adjoint part for the symplectic polarization is zero. Indeed for such an endomorphism $D$ the derivative bilinear form $Q_v$ of the period map satisfies
$Q_v(Dx,y)=-Q_v(x,Dy)$
on the Hodge subspace, since $D$ is flat and the polarization is skew-adjoint for $D$. Identifying $v$ with a Hodge vector through the symplectic system, use full symmetry of the cubic to move $D$ around its three slots. Three sign changes show each expression is zero, so $D=0$ on $F^1$ and hence on the other half by the polarization.

All flat endomorphisms are therefore self-adjoint, and commute by taking adjoints of products. Semisimplicity makes their complex algebra a product of copies of $\CC$. Its primitive idempotents split homology into pairwise orthogonal nondegenerate symplectic blocks, permuted by the original monodromy. No allowed meridian permutes them nontrivially. A cycle of length $h$ on blocks of dimension $a\ge2$ moves at least $(h-1)a$ dimensions, and the only possible nontrivial case would be a swap of two planes with trivial product on a plane. This would have the eigenvalue $-1$. The meridians normally generate $\pi_1(U)$, so all blocks are globally invariant. The restrictions of $\lambda$ to distinct blocks, extended by zero, would be independent invariant alternating forms. Hence there is one block, and the semisimple connected representation has scalar endomorphism algebra. It is absolutely irreducible.

\par\smallskip\emph{Step 3. The symplectic group.}
Assume $n\ge4$. Identify the Lie algebra $\mathfrak h$ of the connected group with a subspace of $\Sym^2 V$ for the complexified symplectic vector space $V$. The representation of $\mathfrak h$ is irreducible by Step~2, and each meridian normalizes it.

It suffices that $\mathfrak h$ contain a square $p^2$ of a nonzero vector. Indeed the connected group orbit of $p$ spans $V$. For two points $p',q'$ of this orbit with nonzero symplectic pairing the bracket of their squares gives their symmetric product. Such pairs are dense in the product of the orbit with itself by irreducibility and nondegeneracy. Thus all symmetric products of orbit points, and hence the entire Lie algebra, are obtained. A rank-one unipotent gives a square by taking its logarithm.

Otherwise choose a finite meridian, with nontrivial eigenvalues $\zeta,\zeta^{-1}$ of order three, four or six. Write $p,q$ for corresponding vectors with $\langle p,q\rangle=1$ and $F$ for the symplectic fixed complement, of dimension at least six. Suppose there is no square. The $\zeta$-eigenspace of the adjoint action on $\mathfrak h$ is then
$\{p u+\alpha(u)q^2:u\in U\}$
for a subspace $U\subset F$, with the functional zero unless the order is three. This follows by projection onto $p F$, which is injective under the no-square assumption. Analogously the inverse eigenspace is $\{q v+\beta(v)p^2:v\in W\}$. These are the only spaces mixing the plane with $F$. The invariant part preserves $U,W$ on $F$, by bracketing. Other non-mixing eigenspaces act trivially there. Hence $U+W=F$ by irreducibility. Also $\dim U=\dim W$: the trace pairing on the reductive algebra $\mathfrak h$ is nondegenerate and invariant under the meridian. Equivalently use the Killing form, since the centre is zero by Schur's lemma and the symplectic condition.

If $\alpha\ne0$, bracketing a vector with nonzero $\alpha$ against one in its kernel gives $\ker\alpha\subset W$, by the $q F$ coefficient. Bracketing two kernel vectors gives a multiple of $p^2$, so the kernel is isotropic. With $f=\dim F$ and $a=\dim U=\dim W$ this gives $f\le a+1$ and $a-1\le f/2$, impossible for $f\ge6$. The same applies to $\beta$. Now both are zero and both $U,W$ are isotropic by the bracket argument, hence complementary Lagrangians. For order four a remaining weight $-1$ could act on the moving plane via $A p^2+B q^2$. Bracketing with $pU$ and $qW$ and using $U\cap W=0$ forces $A=B=0$. For the other orders there are no further eigenspaces under the assumption. But $\CC p\oplus W$ is now invariant, a contradiction. This proves full symplectic monodromy.
\end{proof}

\begin{corollary}\label{cor:hodge}
For a very general $b\in U$, $\End(X_b)=\ZZ$.
If $n\ge4$, the Hodge group is $\Sp(V,\lambda)$.
\end{corollary}
\begin{proof}
Consider the integral tensor constructions on $\Lambda$ and $\Lambda^\vee$ of weight zero after a Tate twist. For each construction and each bound on the polarization norm, the space of integral classes of type $(0,0)$ is algebraic and finite over $U$ by \cite[Theorem~1.1]{CDK95}. Outside a countable union of proper closed subsets, each such class therefore extends as a flat Hodge class over a finite étale cover of a dense open. Since the fundamental group of that open surjects onto $\pi_1(U)$, its full monodromy orbit is finite. Clearing denominators shows that $H$ fixes every rational Hodge tensor at a very general point.
Schur's lemma gives $\End(X_b)_{\QQ}=\QQ$. Integral endomorphisms preserve $\Lambda_b$, so they are integral scalars. For $n\ge4$ the assertion follows from Proposition~\ref{prop:variation} and the polarization.
\end{proof}

\subsection{Restriction to a general plane}
Let $P\subset B$ be a general plane and $C\subset P$ a general line. Noncharacteristic restriction and weak Lefschetz give $\mathrm{IH}^1(B,V)\simeq\mathrm{IH}^1(P,V|_P)$, and $\pi_1(P\cap U)\to\pi_1(U)$ is surjective.

Let $f_C\colon X_C=f^{-1}(C)\to C$ be the restriction. By \cite{Mat05}, $R^i f_*\cO_X\simeq\Omega_B^i$. For a hyperplane $D\subset B$, flatness of $f$ gives the exact sequence
$0\to\cO_X(-\ell)\to\cO_X\to\cO_{f^{-1}(D)}\to0$.
Multiplication by the equation of $D$ embeds $\Omega_B^i(-1)$ in $\Omega_B^i$ for every $i$. The long exact sequence therefore gives $R^i(f|_{f^{-1}(D)})_*\cO_{f^{-1}(D)}\simeq\Omega_B^i|_D$. Repeating along a flag ending in $C$ yields
\[
 R^i f_{C*}\cO_{X_C}\simeq\Omega_B^i|_C
 =\bigwedge^i\!\left(\cO_C(-2)\oplus\cO_C(-1)^{\oplus(n-1)}\right).
\]
In particular $H^0(C,\Omega_B^i|_C)=0$ for $i>0$ and $h^1(C,\Omega_B^1|_C)=1$. Leray and Hodge symmetry give $h^{1,0}(X_C)=0$, $h^{2,0}(X_C)=1$. The symplectic pairing of a nonzero tangent vector to $C$ with a vertical vector at a smooth point shows that the restricted form generates $H^{2,0}(X_C)$. The variable part has type $(1,1)$ and is definite by the polarization of intersection cohomology, since the groups in degrees zero and two vanish on the line. Its monodromy is finite by integrality. Subsections~\ref{sec:parabolic-sub2} and~\ref{sec:parabolic-sub3} give $\rk L=N-4n$, $\rk T=r-2$ and $w=N-4n-r+2$.

The pairing on $\ell^\perp/\QQ\ell$ agrees with the parabolic pairing by Subsection~\ref{sec:parabolic-sub3}.

\subsection{Equality of star and line monodromy}
Let $G^o$ be a dense Zariski open of the Grassmannian of lines in $\PP^n$. For a general point $b$, inclusion of the open star $P_b\cap G^o$ induces a surjection on fundamental groups onto $\pi_1(G^o)$. The same holds for the lines in a general projective plane.

Indeed take the full incidence of the parameter (point or plane) with a line in $G^o$. Its projection to $G^o$ has connected fibres and is a locally trivial bundle. After deleting a proper closed subset in the parameter space the other projection is topologically locally trivial, by stratifying the full projective incidence compatibly with the open. The restricted incidence still surjects on fundamental groups onto the original incidence, since deleting a proper complex closed subset of a smooth variety preserves this surjectivity. The image of a general fibre of the other projection is normal, by the homotopy sequence and connectivity of the open fibre. Thus the image of this fibre in $\pi_1(G^o)$ is normal. Let $F$ denote the complete star or the complete plane of lines in question. For each irreducible boundary divisor $D$ we have $D\cap F\ne\varnothing$, since the Picard group of the Grassmannian is generated by the ample Plücker class. By transversality under the projective linear group, for general $F$ the intersection has dimension $\dim F-1$, whereas $F$ meets the singular locus of $D$ and the intersections with the other boundary components in dimension at most $\dim F-2$. A small transverse disc in $F$ thus gives a meridian at a smooth point of $D$. The image therefore contains a representative of each meridian class. These meridians normally generate since the Grassmannian is simply connected. This proves the assertion. In particular one may use the same finite line group on the Grassmannian and on the general star, and also on a general pencil in a general plane by the complement form of the Lefschetz theorem.

\subsection{The ordinary additive period equations}
Write $s=0$ for an ordinary additive divisor, $s=u^k$ for its good cover with $k=6,4,3$, and $a=1/k$. On an ordinary patch split the real symplectic space into the moving elliptic plane and the fixed complement. Use a real symplectic basis adapted to the splitting. The good Hodge limit splits orthogonally, with constant elliptic modulus $\tau_0$. By the upper Hodge lattice comparison the original period coefficients in a downstairs coframe have at most a simple pole in $u$, and the determinant of an A-period coframe has exactly this pole. The fixed A-cycles have regular, single-valued periods. The active leading coefficient is conormal by closedness. Thus the fixed A-periods are independent in the tangent coframe on the divisor. Take their local primitives as coordinates $x_j$, $2\le j\le n$, together with $s$. The moving A-period has the form
\begin{equation}\label{eq:all-radonhigher-A}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \xi=u^{-1}\left(A(u,x)ds+s\sum_{j=2}^n B_j(u,x)dx_j\right),
                  \qquad A(0,x)\ne0.$}
\end{equation}
In fact the $du$ coefficient is $O(u^{k-2})$, so closedness forces all tangential coefficients to have order at least $k-1$ apart from possible constant terms. Those terms vanish because the moving period pair has no trivial character. The leading coefficient transforms by the character $\zeta^{-1}$ under $u\mapsto\zeta u$, $\zeta=\exp(2\pi i/k)$.

Let $\tau$ be the normalized good period matrix. The moving B-period is $\tau_{11}\xi+\sum_{j>1}\tau_{1j}dx_j$, with $\tau_{11}(0,x)=\tau_0$ and $\tau_{1j}(0,x)=0$. Its difference with $\tau_0\xi$ transforms by the other moving character $\zeta$, since this linear combination annihilates the $\zeta^{-1}$ eigenline in the pair of periods. Its $ds$ coefficient is thus $O(u)$, giving
\displaybox{\tau_{11}=\tau_0+c_2(x)u^2+O(u^3),\qquad
       d\tau_{11}\wedge\xi+\sum_{j>1}d\tau_{1j}\wedge dx_j=0 .}
The $du\wedge dx_j$ coefficients give
\begin{equation}\label{eq:all-radonhigher-B}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \partial_u\tau_{1j}
          = k u^{k-2}A\,\partial_{x_j}\tau_{11}
                   -u^{k-1} B_j\,\partial_u\tau_{11}
          =O(u^k),\qquad \tau_{1j}=O(u^{k+1}).$}
\end{equation}
In particular the symmetric period cubic $\sum d\tau_{ij}\xi_i\xi_j$, where $\xi_1=\xi$ and $\xi_j=dx_j$ otherwise, has at most a simple pole. Its polar part is
\begin{equation}\label{eq:all-radonhigher-C}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle (2/k)c_2 A(0,x)^2\,ds^3/s .$}
\end{equation}
Indeed the mixed terms are bounded by \eqref{eq:all-radonhigher-B}, and the fixed block has derivative at worst $O(u^{1-k})$ in the normal coefficient. The cubic is single-valued, hence has integral orders downstairs. This proves \eqref{eq:all-radonhigher-C}, including at order three. With $A_0=A(0,x)$, the inverse power $A_0^{-\ell}$, for $\ell=6,4,6$ respectively, is single-valued along the ordinary additive divisor. Its angular ambiguity comes from the integral symplectic centralizer of the elliptic meridian, of order dividing $\ell$. Under $s\mapsto bs$ for a unit $b$, the leading coefficient changes by $b^{a-1}$ up to this ambiguity. Thus the inverse power belongs to the $\ell(1-a)$-th power of the normal bundle.

\section{Varying the line and evaluating the sections}\label{sec:radon}

In this section, we identify the nonconstant summand of the parabolic cohomology of a line and compute the intersection form of its sections.
\subsection{Notation}\label{sec:radon-sub1}
Let $B=\PP^n$ with $n\ge3$, let $P\subset B$ be a general plane and put $V=\Lambda_{\QQ}$ on $U$. We suppress Tate twists. The fixed-part calculation and \eqref{eq:orbit} use only the restriction to $P$. Write $I$ for the middle extension of this coefficient system, normalized in degree zero on its open set. Restriction to general planes and lines commutes with this operation, by transversality. On a generic line there are no invariant or coinvariant vectors by Lefschetz surjectivity on fundamental groups. Thus only degree-one intersection cohomology occurs there. Write $T_{\QQ}$ for the fixed summand of this group and $W$ for its orthogonal complement with respect to the pairing of Section~\ref{sec:parabolic}.

\subsection{Fixed part and tangency}\label{sec:radon-sub2}
We recall the part of Brylinski's projective Radon theorem \cite{Bry86} needed here. Let $\mathcal R$ be pullback followed by proper pushforward along hyperplane incidence in $\PP^n$, without shifts, and $\mathcal R^t$ the reverse transform. Suppressing Tate twists, one has
\displaybox{\mathcal R^t\mathcal R I\simeq I[-2(n-1)]\oplus
 \bigoplus_{i=0}^{n-2} R\Gamma(\PP^n,I)\otimes \QQ_{\PP^n}[-2i].}
Indeed the point--hyperplane--point correspondence has fibre $\PP^{n-2}$ off the diagonal and $\PP^{n-1}$ on it. The decomposition theorem for its projection to the product, with constant coefficients, gives the indicated constant summands of the kernel and one extra diagonal summand. The formula follows by projection. Both transforms take constants to sums of shifted constants. Any nonconstant simple summand of the first transform must therefore produce a nonconstant summand on applying the second, by the same formula with the spaces interchanged. For a nonconstant simple input there is exactly one such summand including shifts and multiplicities. We apply this for $n=2$. The input here is absolutely simple on the plane, by Lefschetz and absolute simplicity on $B$. The decomposition theorem applies by geometric origin. Consequently if there is a nonconstant constituent on the open dual plane parametrizing transversal lines, there is just one such constituent, absolutely simple with multiplicity one. Its middle extension and the constant summands exhaust the transform, since another nonconstant summand, even supported on the boundary, would contradict simplicity modulo constants. Ordinary degree on the generic fibre shows that all these summands occur in the same perverse degree. In particular $W$ is absolutely simple if nonzero.

The fixed summand is the image of $\mathrm{IH}^1(P,V)$. Indeed by decomposition on the dual plane all generic invariant sections lift to intersection cohomology of the incidence variety, and by projection to $P$ this group in degree one is just $\mathrm{IH}^1(P,V)$ by the projective bundle formula. The latter is $\mathrm{IH}^1(B,V)$ by weak Lefschetz. In the decomposition of $H^2(X)$ it accounts for at most $r-2$ dimensions after the base and fibre classes. Conversely the transcendental subspace maps injectively into parabolic cohomology by the Fujiki pairing calculation in Subsection~\ref{sec:parabolic-sub3}, which uses only the irreducibility of the divisorial fibres. Its classes are fixed, so equality holds. In particular this summand does not change on enlarging the parameter space to the Grassmannian. By \eqref{eq:parabolic-1}, $w=\dim W=N-4n-r+2$.

By the direct image calculation in Section~\ref{sec:all-radonhigher}, $h^{2,0}(X_C)=1$ and $h^{1,0}(X_C)=0$, whence $W$ is definite of type $(1,1)$ and has finite monodromy. A general pencil in $P$ has the same monodromy on $W$ by the Lefschetz theorem for the complement.

By Bertini and biduality, a nonlinear prime cuts out an integral plane curve with ordinary simple tangencies away from the other discriminant components. Order the meridians so that the two coalescing punctures come first, with $T_1=T_2=T$. In the transported coordinates of Subsection~\ref{sec:parabolic-sub2}, the Hurwitz move
$(\gamma_1,\gamma_2)\mapsto(\gamma_1\gamma_2\gamma_1^{-1},\gamma_1)$
acts by
\[
 (x_1,x_2)\longmapsto (x_1+x_2-Tx_1,Tx_1).
\]
Indeed a crossed homomorphism $u$ has $u(\gamma_1)=x_1$, $Tu(\gamma_2)=x_2$. The image of the difference from the identity is contained in the arc space of pairs $(v,-v)$ with $v\in(T-1)\Lambda_{\QQ}$. The move acts there by $-T$. Since $-T$ has no eigenvalue $1$ on the moving space, the arc space is orthogonal to the fixed part. The calculation in Subsection~\ref{sec:parabolic-sub5} gives an arc of square $-2g$ for the least weight $g$ and, at an additive point, one of square $-2jg$. In particular $W\ne0$, and at a node the move is a reflection.

\subsection{The sign of a nodal plane}\label{sec:radon-sub3}
For this subsection take $n=3$ and let $D=(s=0)$ be a plane of type $I_1$. For a primitive vanishing cycle $e$ write $\alpha_e|_{D^\circ}=A\,ds$ on the ordinary locus. By Lemma~\ref{geo:angle}(a), $A^{-2}\in H^0(D,\cO_D(2))$, and its odd vanishing orders determine the sign character of $e$.

Suppose the character is nontrivial. A general line in $D$ meets an odd component transversely. For a meridian around such a point, $P_0e=-e$. The class $v(e)$ of Lemma~\ref{ang:lasso} belongs to $W\cap L$ since $(T-1)\Lambda=\ZZ e$. By \eqref{ang:norm},
\[
\|v(e)\|^2=4\big|\lambda((T-1)^{-1}e,e)\big|=4g .
\]

\subsection{The integral dual of the parabolic lattice}
Let $n\ge3$ and suppose $W\ne0$. By Subsection~\ref{sec:radon-sub2}, $W$ is absolutely simple, with the same monodromy on the lines in a general plane. Use the positive sign convention for its form. We identify $L^\vee=H^1(C,j_{C*}\Lambda^\vee)$ with a lattice in $L_{\QQ}$ by $\lambda$, as in Section~\ref{sec:parabolic}. Let $\cO\subset W\cap L^\vee$ be a monodromy orbit of nonzero labels. It is finite by definiteness and integrality. Section~\ref{sec:all-linecomparison} associates to each label a degree-zero section of the dual abelian fibration over $C^\circ$, compatibly with monodromy. At a general point $b$ in a general plane $P$, denote the curve of labels on the pencil of lines through $b$ inside $P$ by $\Gamma$. Complete and normalize it. Evaluation of the sections gives a morphism
$\nu_b:\Gamma\longrightarrow A_b^\vee$.
\subsection{The intersection form of a finite orbit}\label{sec:radon-sub7}
For $m\in\cO$ put $C=|\cO|\,\|m\|^2/w$. For $a,a'\in H^1(A_b^\vee,\ZZ)=\Lambda_b$, we have
\begin{equation}\label{eq:orbit}
 \int_\Gamma\nu_b^*a\wedge\nu_b^*a'=C\lambda(a,a').
\end{equation}

Write $\pi\colon\widehat P=\operatorname{Bl}_bP\to P$, $g\colon\widehat P\to D\simeq\PP^1$ for the pencil and $E\subset\widehat P$ for the exceptional section. Let $j_D\colon D^o\hookrightarrow D$ be the open of good lines and $I_P$ the unshifted intersection complex on $P$ with coefficients in $V$. We have
\[
 Rg_*\pi^*I_P\simeq j_{D*}L_{\QQ}[-1],
 \qquad
 \mathrm{IH}^2(\widehat P,\pi^*V)\simeq H^1(D,j_{D*}W).
\]
Indeed $\pi^*I_P$ is the unshifted intersection complex since $b\in U$. The incidence over $D\subset P^\vee$ is $\widehat P$. By proper base change the left hand complex is the restriction of the plane transform to this general line in $P^\vee$. The general line is noncharacteristic for that transform. By Subsection~\ref{sec:radon-sub2} every summand has full support, and on the good open the unique nonzero direct image is in degree one. This proves the first isomorphism. The second follows since $H^1(D,T_{\QQ})=0$.

The first isomorphism identifies the duality on the direct image with the middle extension of the parabolic pairing, up to the sign of the degree shift. Indeed after shifting to perverse degree zero the duality is a morphism between middle extensions, determined by its restriction to $D^o$. On $D^o$ it is fibre integration with the coefficient pairing $\lambda$. Let $J_a$ be the image of the Gysin class $E_a$ of $E$ with coefficient $a\in V_b$. The normal bundle of $E$ is $\cO_E(-1)$ and the coefficients are constant near $E$. Hence
\[
 \langle J_a,J_{a'}\rangle_D
  =\pm\langle E_a,E_{a'}\rangle_{\widehat P}
  =\mp\lambda(a,a').
\]
Here the pairings are the intersection pairings with the specified coefficient forms.

By the Gysin calculation of Section~\ref{sec:all-linecomparison},
the restriction of $\nu_b^*a$ to the open curve is the pairing of the transported label with $J_a$, up to the common orientation sign.
For the finite map $p\colon\Gamma\to D$, $p_*\QQ_\Gamma[1]$ is the middle extension of the permutation local system. Indeed near a branch value its stalk in degree $-1$ consists of the vectors constant on each inertia orbit. By duality the pairing extends the sum of the products over the sheets. Also $H^1(\Gamma,\QQ)\to H^1(p^{-1}(D^o),\QQ)$ is injective, so the equality on the open determines the class on $\Gamma$.
By the incidence argument of Section~\ref{sec:all-radonhigher}, a general pencil has the full monodromy on the labels. The morphism
\[
 W\longrightarrow \QQ^{\cO},\qquad
 x\longmapsto \big((x,m)\big)_{m\in\cO}
\]
extends by middle extension. Its composite with its adjoint on $W$ equals
$\sum_{m\in\cO}m\otimes m=C\,\mathrm{id}_W$, by absolute irreducibility and the trace. This gives \eqref{eq:orbit} up to sign. The left side is the pullback of the principal Riemann form under $\nu_b^*\colon A_b=\Pic^0(A_b^\vee)\to\Pic^0(\Gamma)$. As it is semipositive and $C>0$, the sign is positive.
Primitivity of $\lambda$ gives $C\in\ZZ$.
\subsection{Signed weights and the Hodge index}\label{sec:radon-sub8}
We now take $n=3$. For any action by signed permutations on $w$ coordinates preserving a signed axis orbit of integral dual labels, use that orbit of size $2w$. In particular when $w=1$ and $W$ is nonconstant, use a generator of $W\cap L^\vee$ and its negative. In higher rank when using the orbit on all lines, it is taken invariant for the full Grassmannian monodromy. In applications to orthogonal splittings the axes are intrinsic, for instance by the shortest vectors of a sum of equal rank-one root lattices.

Allowing all lines through a general $b\in\PP^3$ gives a projective surface of signed labels $S_b$ with a map $\pi:S_b\to\PP^2_b$ of degree $2w$, where $\PP^2_b$ denotes the plane of lines through $b$. Take the normalization in the label extension, finite over the plane, and use its resolution for intersection theory. We choose the pencil generally, so $\Gamma$ is the inverse image of a general line. It is connected by the generic-pencil monodromy theorem, since the orbit is transitive already on a generic plane. On the smooth resolution, still denoted $S_b$, the rational evaluation $\nu_b\colon S_b\dashrightarrow A_b^\vee$ extends to a morphism by the extension theorem for maps to abelian varieties. Write $H=\pi^*\cO(1)$ and $\eta=\nu_b^*(c\lambda^{-1})$, with $(1,a,c)$ the type of $\lambda$. Then $H^2=2w$, $H\eta=3cC$.
If evaluation has rank two, the class of $(\nu_b)_*[S_b]$ is a positive integral multiple of $c\lambda^{-1}$. Indeed the generic images form a family of cycles after restriction to a dense open subset of the base, so their classes are monodromy invariant. The invariant alternating form is unique over $\QQ$, and $c\lambda^{-1}$ has elementary divisors $1,c/a,c$ on the dual abelian variety. Consequently $\eta^2\ge6c^3/(ac)$, and the Hodge index theorem gives
\displaybox{4w\le 3a C^2.}
For the split orbit $\pm e_i/2$ of Subsection~\ref{sec:radon-sub10} with maximal weight four, $C=1$ and this yields $w\le 3a/4$. Even when equality is possible the degree of the generically finite map to its image times the multiplicity of the divisor class is at most $3a C^2/(4w)$.

At rank two the map to $\PP^2_b$ agrees generically with the Gauss map of the image divisor composed with evaluation. To see this, work on the finite signed cover $Y$ of the Grassmannian of lines. Using the section as origin, compose the dual evaluation on the tautological line family with the isogeny $c\lambda^{-1}\colon A^\vee\to A$ to obtain a rational map to $X$. Fibrewise inversion negates the symplectic form. Indeed it negates the vertical-horizontal pairing, so the sum of the two forms descends by closedness to the base and restricts to zero on the Lagrangian section. Its pullback of the holomorphic symplectic form descends to a holomorphic two-form $\omega$ on a resolution of $Y$, by the projective bundle formula for holomorphic forms. For a variation fixing $b$ on a line, pair its image with motion along that line. The pairing is zero by descent, so the derivative of evaluation in the abelian fibre lies in the annihilator of $T_b\ell$ under the Lagrangian identification. This proves the Gauss assertion. In particular $w=1$ is impossible at rank two. Indeed the involution on the signed double cover is inversion under evaluation. The three independent two-forms on the abelian threefold have independent pullbacks, since the annihilator planes range over the whole dual plane. These forms would be invariant and descend to regular two-forms on a rational plane. For regularity of this descent it suffices to test at generic branch points with the local coordinate $r\mapsto r^2$.

Suppose evaluation has rank one. For a general point of its image, each curve component of the fibre projects onto the line of directions annihilated by the tangent to the image curve, by the same calculation. The projection of the general fibre has total degree one onto that line. Indeed two distinct labels on one general line give distinct dual sections there, since a bundle generically trivial in the family must be vertical and all fibres are integral. On a general point of the line their evaluations are distinct. The locus of collisions in the marked-line incidence therefore has smaller dimension, also over a general $b$. A fibre of degree greater than one would contradict this generic injectivity. No exceptional curve of the resolution is a component of a general evaluation fibre, since there are only finitely many exceptional curves. Thus every component has positive degree over the indicated line. Hence the general fibre maps birationally to the line of directions, which parametrizes a pencil in a uniquely determined plane.

We show that the plane depends only on the label on $\ell$. Write $\PP^3=\PP(V_0)$. In coordinates, if $L\subset V_0$ is the two-space defining $\ell$, the tangent space to the Grassmannian is $L^*\otimes(V_0/L)$. The form $\omega$ vanishes on every two-plane of variations fixing a point of $\ell$, by the isotropic abelian fibre. Thus
\displaybox{\omega\in\bigwedge^2 L\otimes\Sym^2(V_0/L)^*.}
For $b=[u]\in\ell=\PP(L)$, write $u^\perp\subset L^*$ for its annihilator. A variation fixing $b$ is in $u^\perp\otimes(V_0/L)$. Pairing it with an arbitrary variation amounts to pairing its vertical evaluation derivative with the motion of $b$ modulo $T_b\ell$. All such motions occur. Thus the symmetric matrix has rank equal to the evaluation rank. In rank one its kernel $K\subset V_0/L$ is a line, and $H_s\supset\ell$ is the projectivization of the inverse image of $K$ in $V_0$. Its variations along every pencil fixing the evaluated point vanish, since that pencil lies in one fixed plane. The tangent directions to these pencils as $b$ varies span the tangent two-plane of lines contained in $H_s$. Hence the map $Y\dashrightarrow (\PP^3)^\vee$ has rank at most two, and exactly two by the dimension of the set of lines contained in a fixed plane and generic finiteness of the label cover.

Take the surface $S$ in the Stein factorization of this map. A generic surface fibre over $s$ is birational to the plane of lines in $H_s$. Indeed its generically finite projection to that plane pulls back a general line to an irreducible curve by Bertini on a resolution. The pencils just constructed through general points have degree one and supply such a curve. Thus $Y$ is birational to $\{(s,\ell):s\in S,\ \ell\subset H_s\}$. If $H_S$ denotes the pullback of the hyperplane class of $(\PP^3)^\vee$, then $H_S^2=2w$, since the planes through a general line form a general line of $(\PP^3)^\vee$. The sign involution fixes the distinguished plane and induces an involution on $S$, nontrivial since otherwise it would be trivial on the general line-plane incidence. The quotient surface has hyperplane degree $w$. For general $b$, the surface $S_b$ is birational to a ruled surface over the hyperplane section $C_b\subset S$. The map to $A_b^\vee$ factors through this curve, since it is constant on the rational rulings. Moreover $\Gamma\simeq C_b$. Indeed for a general plane $P$ through $b$ the inverse to the projection $\Gamma\dashrightarrow C_b$ is $s\mapsto(s,P\cap H_s)$ on the dense open where $P\ne H_s$ and the line is good. Both complete curves are smooth. By \eqref{eq:orbit} the induced homomorphism $A_b\to J(C_b)$ pulls back the principal polarization to $C\lambda$. Its kernel is finite since $C\lambda$ is ample.

If the image surface is a plane, the curves $C_b$ depend on at most two parameters. For fixed $C_b$ the images of $H_1(A_b,\QQ)$ in $H_1(C_b,\QQ)$ range over countably many rational subspaces. Each determines an isogeny class, with countably many integral lattices and polarizations. Thus the period map is constant along a connected pencil with fixed $C_b$, contrary to its generic rank three. For $w=1$ a plane is forced since the hyperplane degree on the quotient equals one. This proves $w\ge2$ whenever there is a nonlinear prime.

The incidence and contraction arguments apply to any transitive label orbit of nonzero vectors if the evaluation rank is one. In that case replace $2w$ by the cardinality of the orbit and use the actual coefficient in \eqref{eq:orbit}. For later reference we give the cohomology calculation in the signed coordinate case.

\subsection{Cohomology of the incidence surface}\label{sec:radon-sub9}
Let $S$ now denote a smooth equivariant resolution of the surface just obtained, with superscript minus for the involution.

First, $H^1(C_b,\QQ)^-$ has exactly one nonconstant summand, the six-dimensional one from evaluation. To see the multiplicity bound let $p,q$ be the projections from point-line incidence to $B=\PP^3$ and the Grassmannian $G$. Use the complex $I$ of the variation on $B$ in unshifted normalization, identified with the variation in degree zero off the boundary. In $Rq_*p^*I$ the summand $IC_G W[-1]$ is a direct summand by decomposition over the generic-line open followed by middle extension. Applying $Rp_*q^*$ to the entire complex gives a constant complex together with $I[-2](-1)$ and $I[-4](-2)$. Indeed point-line-point incidence is the blowup of $B\times B$ along the diagonal. The generic degree-two part therefore has at most one copy of the varying six-space. On a general plane of lines through $b$, restriction of $IC_G W$ is the corresponding signed coefficient complex, by generic transversality in the homogeneous Grassmannian. The anti-invariant summand of the permutation system on the $2w$ labels is $W$, by $v\mapsto((v,m))_m$. Since a finite map is small, the direct image of the intersection complex of the normal label cover is the middle extension of the permutation system. Hence the degree-one cohomology of the restricted complex is the anti-invariant degree-one intersection cohomology of that cover. To pass to ordinary cohomology we identify the finite model over this plane. In the incidence model the plane of lines through $b$ over the fixed curve $C_b$ is a ruled surface. The map from $S$ to its image factors through a finite surface by Stein factorization. A general hyperplane avoids the images of the exceptional curves on the resolution, so $C_b$ maps finitely to its image. Over a line $\ell$ through $b$ the fibre of the ruled incidence consists of the points of $C_b$ mapping to the dual line $\ell^*$. A positive-dimensional fibre would force the image of $C_b$ to be this line. Bertini gives an integral general plane section of degree at least two, since a plane image would give period rank at most two by the countability argument of Subsection~\ref{sec:radon-sub8}. Thus the projection of that smooth ruled surface is finite, so it is the normalization in the label extension. Its intersection cohomology in degree one is its ordinary first cohomology and equals that of the base curve. These identifications hold in families over a dense open of $B$. Indeed the ruled incidence over the smooth family of $C_b$ is proper and fibrewise finite over the corresponding family of stars, hence finite. Its source is smooth and is birational over the stars to the signed cover, so it is the normalization. Proper base change thus identifies the local systems. The anti-invariant part of $H^1(C_b,\QQ)$ is a direct summand of the sum of a constant system and one copy of $V$, by the point--line--point calculation. The homomorphism $A_b\to J(C_b)$ gives this copy by \eqref{eq:orbit}, since evaluation changes sign under the involution.

By invariant cycles the constant part is the image of $H^1(S,\QQ)^-$, since the universal hyperplane curve over $S$ is a projective bundle. Restriction is injective. Indeed, for every nonzero holomorphic one-form $\alpha$ on $S$,
\[
 \int_{C_b}i\alpha\wedge\bar\alpha=\int_S i\alpha\wedge\bar\alpha\wedge H_S>0,
\]
since $H_S$ is represented by the pullback of a Fubini--Study form under a generically finite morphism. Thus with $q_-=h^{1,0}(S)^-$ we have $\dim H^{1,0}(C_b)^-=3+q_-$.

The anti-invariant two-form $\omega$ of Subsection~\ref{sec:radon-sub8} descends further from the plane bundle to a nonzero two-form $\sigma_S$ on $S$. On $C_b$, the three differentials from $A_b^\vee$ are exactly the image of the variations of the hyperplane equation under contraction with $\sigma_S$. This follows by pairing a tangent vector to $C_b$ with a lift of a tangent direction at $b$ in point-curve incidence. On the one hand the pairing is the symplectic pairing of the vertical derivative of evaluation with the chosen base tangent. On the other it is the contraction of the normal variation of the curve with $\sigma_S$. The variations give a basepoint-free three-space in the normal bundle since the equation is a varying hyperplane and the point lies on the hyperplane. The base locus of the resulting three differentials is therefore exactly the restriction of the zero divisor of $\sigma_S$.

\subsection{The rank-one case for the type \texorpdfstring{$(1,4,8)$}{(1,4,8)}}\label{sec:radon-sub10}
Assume that the polarization has type $(1,4,8)$, $M=4$, and that both weights $1$ and $4$ occur on nonlinear components. Use the signed axis labels $\pm e_i/2$ of the integral splitting in Section~\ref{sec:parabolic} at the weights 1 and 4, so $C=1$ in \eqref{eq:orbit}. Suppose the evaluation rank is one, $w\ge4$ and there is a low nonlinear component whose dual curve has degree four. We prove that the double cover of a general hyperplane curve has fewer than eight branch points.

Write $S\to T$ for the signed double cover and $U\subset(\PP^3)^\vee$ for the image. Resolve isolated fixed points equivariantly by blowup so that $T$ is smooth. Write $H$ for the class on $S$ and $H_T$ for its descent. For a general curve $C=C_b$ let $B=C/\tau$, $g=g(B)$ and $R$ be the number of branch points on $B$. Put $q=q_-$ as in Subsection~\ref{sec:radon-sub9}. By Subsection~\ref{sec:radon-sub9} and adjunction
\begin{equation}\label{eq:radon-10-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle H_T^2=w,\qquad R=8+2q-2g,\qquad K_S H=2(q+2+g-w).$}
\end{equation}
Assume as before the period map has rank three, so a plane image of $S$ is excluded.

\subsubsection*{Accounting for the branch curves}
Call the components with a weight $1$ or $4$ the low or high components, respectively. At a tangency to either kind of component, a node acts on the labels by one sign change and type $\mathrm{III}/2$ acts by a negative two-cycle. Indeed the primitive norm-two axes of the signed representation are permuted, the norm-eight vectors with pairings divisible by four are their doubles, and the order-four rotations interchange two axes with one sign. The type II rotations cannot carry a norm-two axis or its double to one at angle $120^\circ$. Weight three is absent. Thus over the general branch point of each such tangency the local sheet-cycle has length two or four and the sign involution acts on that orbit as its half-turn.

Consequently every nonlinear low or highest component is dual to an image curve of a fixed curve on $S$. One way to see this is to use the incidence description of the signed cover. Simple tangencies to the smooth surface image away from the branch loci exchange two distinct positions, with two lifts exchanged in pairs. The resulting cycles are interchanged, rather than fixed, by sign. Away from these tangencies and lines meeting the image curves of the critical locus, the incidence is unramified at a general line. Restrict to the lines in a general plane of $B$. Lines meeting a given codimension-two stratum in the primal base give only finitely many lines in the dual plane. By contrast, tangencies to a nonlinear prime give the nonlinear dual of its general plane section. Biduality therefore detects each such prime separately. A cycle fixed by sign must have its limiting point fixed by sign, by properness and the action of sign on its local sheets. The planes of lines through a point in the dual space have codimension two in the Grassmannian. Hence a divisorial tangency of the indicated kind comes from a curve, and biduality identifies that curve with the dual of the component. For an image curve $D^*$, all general lines through a general point of that curve are included, so the hyperplane degree consumed by that fixed curve is at least $\deg D^*$. The uniqueness of the nontrivial moving signed orbit at the general point also forces degree one from the fixed curve to its image whenever this image is not a line. Indeed each further general preimage would contribute further ramification, since the map factors through the double quotient.

Thus the fixed curve corresponding to the specified low component has hyperplane degree four. Suppose $R\ge8$. Then $g\le q$, and $q=0$ is impossible since \eqref{eq:radon-10-1} gives $K_S H<0$ whereas $S$ has a nonzero holomorphic two-form.

\subsubsection*{The map defined by the anti-invariant one-forms}
Let $A^-$ be the quotient of the Albanese variety of $S$ by the identity component of its invariant subgroup. Its dimension is $q$, and all fixed curves map to points, since sign acts on this quotient by inversion up to translation. Suppose first the Albanese projection has rank two. The $q$ anti-invariant one-forms restrict to a $q$-space of sections of $\Omega^1_S|_C$ that generically spans the bundle. Injectivity follows, for example, by integrating the wedge with the conjugate against the big basepoint-free hyperplane class. Their wedge products have dimension at least $q-1$. Indeed choose a one-space over the function field of $C$ meeting the space of sections in complex dimension $j>0$. Multiplying that $j$-space with the $(q-j)$-space of projections to the quotient gives dimension at least $q-1$, by ordering vanishing orders at a smooth point. The wedges are invariant, so descend to sections of $K_T$. Thus
$q-1\le h^0(B,K_B-H_T|_B)\le g-w/2\le q-w/2$.
Indeed invariant holomorphic two-forms descend to the smooth quotient even at the branch locus, by the local calculation in a parameter with involution $z\mapsto-z$. Adjunction identifies the restriction of the canonical bundle of the quotient with the displayed line. The middle bound is Clifford (here a nonzero section of that line exists and its complement is effective). As $g\le q$ and $w\ge4$, we obtain a contradiction.

Suppose instead the anti-Albanese projection has rank one. Its Stein factorization gives a fibration $S\to Z$ with $g(Z)\ge q$. Let $e$ be the degree of $H$ on a general fibre. The fixed curve of degree four lies in a fibre, hence $e\ge4$. The general fibre has positive genus because $S$ has a nonzero two-form. For the morphism $\pi\colon S\to Z$, the bundle $\pi_*\omega_{S/Z}$ is nef by \cite{Fuj78}. The evaluation $\pi^*\pi_*\omega_{S/Z}\to\omega_{S/Z}$ is nonzero on a general $C$ since the canonical system of a general fibre is generated. Its image on $C$ is a quotient line bundle of nonnegative degree, so $K_{S/Z}H\ge0$. It follows that
$8(q-1)\le e(2q-2)\le K_S H=2(q+2+g-w)\le 4q+4-2w$.
Consequently $w=4,q=g=1,R=8$ and $K_SH=0$. In minimizing the surface all exceptional curves have degree zero for $H$. Indeed the minimal surface has nef canonical divisor, since it carries a nonzero holomorphic two-form, and all exceptional contributions to the intersection are nonnegative. Thus the hyperplane system descends and the Hodge index theorem on the minimal model gives a numerically trivial canonical class. By classification the minimal surface is abelian, since it has both a nonzero one-form and a nonzero two-form. The involution descends to it and any exceptional fixed curves no longer contribute to the branch count.

\subsubsection*{The abelian surface possibility}
Translate a fixed point to the origin. The eigencurves $E_+,E_-$ for the involution are elliptic, and their intersection has order $k\in\{1,2,4\}$ since it is killed by two. The fixed locus consists of $4/k$ translates of $E_+$. Set $m=H E_+$, $n=H E_-$. The pullback to their product has degrees $m,n$ and no mixed component by invariance. Hence
\displaybox{w=mn/k,\qquad R=4m/k=16-2w,\qquad n=2w/(8-w).}
In particular only $w=4,n=2$ remains. The low curve maps with degree one and gives $m=4$, whence $m=2k=4$, $k=2$. There are exactly two fixed curves, both elliptic of hyperplane degree four. We determine the restrictions of $H$ to these curves.

Since $H$ is nef and $H^2=8$ on the abelian surface, $H$ is ample. Riemann--Roch gives $h^0(H)=4$. Since the image is not a plane, all four sections occur.

Write $S=(E_+\times E_-)/\langle(d_+,d_-)\rangle$ with $0\ne d_\pm\in E_\pm[2]$. The pullback of $H$ is $M\boxtimes N$, with $\deg M=4$ and $\deg N=2$. Choose linearizations for the two translations compatible with descent. The eigenspaces of $H^0(M)$ and $H^0(N)$ have dimensions two and one respectively, by descent to the elliptic quotients. Thus
\[
H^0(H)=\bigoplus_{\epsilon=\pm1}H^0(M)^\epsilon\otimes H^0(N)^\epsilon.
\]
The map defined by $|H|$ factors through the involution on $S$. On a general fibre $\{p\}\times E_-$ both eigenspaces of $H^0(N)$ occur, so $|N|$ is the quotient by inversion. Neither eigensection of $N$ vanishes at a point of $E_-[2]$, since a zero there would be double for the inversion quotient, whereas its nonzero translate must also be a zero. Restriction of $H$ to either fixed elliptic curve therefore uses both complementary eigenspaces of $M$, giving the complete system. The two embedded elliptic curves are distinct. In fact projection to the two eigenspaces gives the two degree-two maps of $E_+/\langle d_+\rangle$ from distinct line bundles. Their product separates general points because the two deck involutions are distinct. A projective transformation scalar on each of the two blocks preserving the embedded elliptic curve must therefore act over this quotient, hence by the identity or by translation by $d_+$. Its scalar ratio is $1$ or $-1$ since the embedded curve spans. But the two values on $E_-[2]$ from different translation orbits give distinct ratios even modulo sign, by the degree-two inversion quotient on $E_-$.

On the elliptic quotient $E=S/E_-$, the rank-two bundle of sections along the fibres is a sum of two distinct degree-two lines, differing by the character of $E_+\to E$. This follows by the same eigenspace descent. A general curve $C$ is a double cover $\pi:C\to E$ branched in the projections of the two sets of four points on the fixed curves.

We next consider the locus where the two coefficient sections on $E$ have a common zero. The curve then contains one fibre $E_-$, and the residual curve meets it transversely in two points for general data on the resultant. Indeed after removing the common zero one has two sections of distinct lines of degree one, with distinct zeros. Varying their nonzero coefficient ratio gives transverse intersections with the four branch values upstairs for general ratio, by generic smoothness on the elliptic base. Their values on the removed fibre are general for general common zero and coefficient ratio. The residual double cover has branch points (four after the removal), hence is connected. The node cycles of the reducible degeneration are thus homologous up to sign.

Put $\Lambda_B=\ker[H_1(C,\ZZ)\to H_1(S,\ZZ)]$. This is the variable lattice for the complete hyperplane system. The complementary fixed lattice has polarization of degree four, by restricting the cup product on the abelian surface against $H$. Its embedding is primitive since weak Lefschetz gives a surjection $H_1(C,\ZZ)\twoheadrightarrow H_1(S,\ZZ)$. Hence $\Lambda_B$ has polarization degree four as well. The fixed lattice fills the fixed part by invariant cycles. The variable system has rank six since $g(C)=5$. Pullback by evaluation, followed by Poincaré duality, maps $\Lambda$ integrally to $H_1(C,\ZZ)$. Its rational image is orthogonal to the constant part by irreducibility and absence of invariants. Since $\Lambda_B$ is saturated, the image lies in $\Lambda_B$. Formula~\eqref{eq:orbit} with coefficient one makes the embedding isometric, of index $32/4=8$ by taking Pfaffians.

Away from a common zero, the equation on each elliptic fibre is the pullback of a linear equation under the degree-two quotient by inversion. A singularity therefore occurs exactly at a multiple zero on one of the fixed elliptic curves. A general tangent section has one double zero and the transverse second derivative is nonzero by the simple ramification of that quotient, giving one ordinary node. In the common-zero case a general parameter has just one common zero, since two such would identify the two distinct degree-two lines. In a coordinate at this zero the equation is the product of that coordinate and the residual equation, with the two transverse intersections described above. The incidence of a common zero is irreducible by the two surjective evaluation maps. In each case the general transverse smoothing parameter has order one since the complete hyperplane system has no base point. Thus all the described degenerations have nonzero unipotent monodromy on the variable part, with no other divisorial degenerations. By the identification of the rational varying systems this is exactly the discriminant of the original family, since no allowed meridian is the identity. All its components are nodal. The component from the specified low curve has weight one. For the two-node degeneration the comparison of transvection coefficients forces weight two. Indeed if the image of the primitive axis is $l$ times a primitive vanishing class, then $l^2=2g_{\mathrm{node}}$, where $g_{\mathrm{node}}$ is its weight, a divisor of four. The remaining elliptic component therefore has weight four by the assumed presence of both extremes.

The low node vectors map to the primitive vanishing cycles, the high node vectors map to twice those cycles and the middle node vectors map to twice the single homology class of the two nodes. These assertions follow by comparing the transvection formula with denominator $g=1,4,2$ respectively and the ordinary Picard--Lefschetz formula, with coefficient two for the homologous pair. Take a general pencil in $|H|$ and blow up its base points to obtain $\widetilde S\to\PP^1$ with a section. For a singular member with one or two nodes, the inverse image of a small disc retracts onto the singular member, obtained by collapsing the corresponding disjoint vanishing circles $\delta_i$. The section kills the base meridians. Van Kampen and abelianization give
\[
H_1(S,\ZZ)=H_1(\widetilde S,\ZZ)
=H_1(C,\ZZ)/\sum_i\ZZ\delta_i .
\]
Thus the vanishing classes generate $\Lambda_B$ integrally, including the two separate circles when both nodes occur in one member. Hence $2\Lambda_B\subset\Lambda$, and index eight would require that the low vanishing classes span at most three dimensions modulo two.

In fact they span at least four. A low node gives the lift of an arc joining two of the four low branch points on $E$. Collision pairs and their transports realize all such endpoint pairs since the four points on the low fixed curve move in its complete degree-four system. Intersection of lifted arcs modulo two is the dot product of their endpoint vectors since crossings in their interiors lift twice and a common endpoint contributes once. Pairing against lifts of arbitrary arcs between the eight points therefore detects a three-space from the even subsets of the four low points. No nonzero such vector is the all-eight vector.

There is in addition a nonzero radical vector among differences of transported arcs with unchanged endpoints. Write the low points as $p_1,p_2,p_3,p_4$, with $p_1,p_2$ the endpoints. Let $p_1$ move on the low fixed elliptic curve, keep $p_2,p_4$ fixed, and put $p_3=s-p_1-p_2-p_4$ for the prescribed sum $s$. Through a general tuple this gives a punctured elliptic curve in the good parameter open. These motions can be made in the smooth configuration open, since the ordered tuples of fixed sum form a product of three elliptic curves and deleting the bad loci still surjects on fundamental groups. Choose the first loop to have nonzero projected homology modulo two in $E$, possible for a degree-two isogeny. After projecting, the difference of the original arc and its transport is a closed mod-two class on $E$ equal to the projected loop. The difference of their full lifts is its transfer to $C$. Smoothing near the common endpoints changes no homology class, as the branch disks have disk preimages. This transfer is nonzero, since $\pi_*$ on integral first homology is surjective (branch monodromy can close a lifted loop), and transfer is dual to pullback. The difference has zero endpoint vector and pairs trivially modulo two with every lifted arc, so it is independent of the preceding three classes. This contradicts index eight.

\section{Integral line classes, sections and evaluation}\label{sec:all-linecomparison}

In this section, we realize a class of $W\cap L^\vee$ by a line bundle and compare its evaluation with a Gysin class. We use $W$ for the orthogonal complement of the constant part of $L_{\QQ}$ for varying lines, as in Subsection~\ref{sec:radon-sub2}.
\subsection{The lattice on a complete line}
Let $f_C:Y\to C=\PP^1$ be the restriction, $j:C^o\to C$ its smooth open, and $\Lambda$ the homology system. Then
$R^1 f_{C*}\ZZ=j_*\Lambda^\vee$.
Indeed the local surjection on fundamental groups from the punctured inverse image to the full tube kills the base loop via the section. By retraction it induces a surjection from $\Lambda/(T-1)\Lambda$ onto the first homology of the central fibre. The source is free by saturation and rational invariant cycles give the opposite rank inequality. Thus it is an isomorphism. Dualization proves the equality and universal coefficients imply that central degree-two cohomology is torsion free.

Put $F^1_{\rm Ler}H^2(Y,\ZZ)=\ker(H^2(Y,\ZZ)\to H^0(C,R^2 f_{C*}\ZZ))$. The Leray filtration gives an exact sequence
\displaybox{0\to H^2(C,\ZZ)\to
 F^1_{\rm Ler}H^2(Y,\ZZ)
 \to H^1(C,j_*\Lambda^\vee)\to0.}
Incoming differentials on the base summand vanish by the section, and the outgoing differential on the last group has target in base degree three. This kernel is equivalently the kernel of restriction to one smooth fibre. Indeed on a curve the unshifted full-support middle extensions are sheaves. By Verdier duality for $Rf_{C*}\QQ_Y[n+1]$, punctual contributions to $R^2 f_{C*}\QQ$ and $R^{2n} f_{C*}\QQ$ are dual up to twist. The latter vanish, since each fibre is irreducible of dimension $n$ and the full-support term in top degree already has rank one. Thus $R^2 f_{C*}\QQ\hookrightarrow j_*j^*R^2 f_{C*}\QQ$. Torsion-freeness on the central fibres gives the integral assertion. In particular the exact sequence is rationally one of Hodge structures, also seen by the decomposition into middle extensions in degree two. Restriction to the section splits off the base.

By the integral duality in Section~\ref{sec:parabolic}, the last group is $L^\vee$ without any torsion quotient.

For $v\in W\cap L^\vee$, the Hodge type is $(1,1)$ by Section~\ref{sec:radon}. Its unique integral lift in the displayed kernel with section degree zero has this same type by the splitting. The exponential sequence and $H^1(Y,\cO)=0$ identify it with a unique line bundle. Write $\mathcal L_v$ for this bundle. As in Lemma~\ref{jac:dual}, we use $\mathcal L_v^{-1}$ on the smooth fibres to define the dual section $\nu_v$. The section degree normalization gives $\mathcal L_{v+v^\prime}\simeq\mathcal L_v\otimes\mathcal L_{v^\prime}$, hence $\nu_{v+v^\prime}=\nu_v+\nu_{v^\prime}$.

On the label cover the lift normalized at the section is flat by uniqueness. For algebraicity we use the Hilbert scheme argument of Lemma~\ref{jac:dual}. The required hypotheses are the integral lift of type $(1,1)$, $H^1(Y,\cO)=0$ and uniqueness of the lift modulo the base, all proved above. In particular, after a fixed ample twist, a component of the relative space of Cartier divisors dominates the label cover. Untwisting over a generically finite multisection gives the same dual section on the two projections of its fibre square, by uniqueness on the fibres. This gives algebraic evaluations on a dense open of the marked incidence.

\subsection{The mixed class}
On the smooth locus of any such family choose a Betti trivialization over contractible base charts. The origin identifies the real torus bundle with $\Lambda_{\RR}/\Lambda$. In the dual bundle a section has local logarithms with differences $c_{ij}\in\Lambda^\vee$. On each chart the rigidified fibrewise degree-zero line bundle is topologically trivial. The changes of trivialization on overlaps have winding characters $x\mapsto\exp(2\pi i c_{ij}(x))$, up to a uniform choice of sign. This follows by pulling back the elementary Poincaré bundle, since changing a logarithm by an integral character changes the trivializing function by that character. Thus the mixed Leray class is the logarithm cocycle of the dual section. With the identification $u\mapsto\lambda(u,\cdot)$ the class of $\mathcal L_v$ has mixed representative $-\sum_{i,j}\lambda_{ij}v^i\wedge dz^j$ in the convention of Section~\ref{ch:periods}. Inversion therefore gives the period $v$ for $\nu_v$. A lift through an isogeny exists along the punctured line precisely when this class comes from the smaller lattice of periods, by reducing the logarithms modulo that lattice. This is the identification used for the primal evaluations.

\subsection{Evaluation at the exceptional section}
Blow up a general plane at a general smooth value $b$. The pencil of lines through $b$ has parameter $D=\PP^1$, and $E$ denotes its exceptional section. Write $D^o$ for the good-line open, and take a finite orbit of dual labels with completed normal curve $\Gamma\to D$. Shrink $D^o$ as needed and pull the family of compact lines back to $\Gamma^o$, obtaining $p:Z\to\Gamma^o$. Use $j$ now for deletion of the discriminant sections on $Z$. Those sections are disjoint and transverse to the line fibres, locally on the good-line open.

With rational coefficients one has
\displaybox{Rp_* j_*\Lambda_{\QQ}=L_{\QQ}[-1],
 \qquad
 Rp_*j_*\Lambda^\vee_{\QQ}=L^\vee_{\QQ}[-1].}
Indeed the outer cohomology groups vanish by the absence of rational invariants and coinvariants on each good line, and the punctures vary locally as disjoint sections. Let $Z^o\subset Z$ be the domain of $j$. Write $v$ for the flat label and let $\partial\nu_v\in H^1(Z^o,\Lambda^\vee_{\QQ})$ denote the logarithm class of its dual section. The low-degree terms of Leray for $j$ give the exact sequence
\[
 0\longrightarrow H^1(Z,j_*\Lambda^\vee_{\QQ})\longrightarrow
 H^1(Z^o,\Lambda^\vee_{\QQ})\longrightarrow H^0(Z,R^1j_*\Lambda^\vee_{\QQ}).
\]
Each local meridian of $Z\setminus Z^o$ may be taken in a line fibre. The image of $\partial\nu_v$ in the last group vanishes, since the class of the section on every line is parabolic. Hence $\partial\nu_v$ has a unique lift $u$. Under $H^1(Z,j_*\Lambda^\vee_{\QQ})\simeq H^0(\Gamma^o,L^\vee_{\QQ})$ it is the label $v$, by restriction to the lines. This comparison requires only the logarithm class on the open incidence and its vanishing boundary classes. It applies also to the dual evaluations of Lemma~\ref{jac:dual} when the original fibration has no section.

For $a\in\Lambda_b$ take the Gysin class $E_a$ of $E$ with constant coefficient $a$ along $E$. Write $J_a\in H^1(\Gamma^o,L_{\QQ})$ for the image of its pullback under the Leray isomorphism. This is the restriction of the pencil class in Subsection~\ref{sec:radon-sub7}, pulled back to $\Gamma^o$ by proper base change. Pair $E_a$ with $u$ and integrate over the compact lines. First, the Gysin formula restricts $u$ to $E$, giving $\nu_b^*a$ by the mixed-class description. Second, Leray pairs the transported class of $E_a$ with the label. There is no correction at a puncture, since the cup product of $j_*\Lambda$ and $j_*\Lambda^\vee$ to the constant sheaf computes the usual parabolic pairing. On each compact line one of the two classes can be represented by a compactly supported class away from the punctures, by the description as the image of relative cohomology. Thus on $\Gamma^o$ we have $\nu_b^*a=\pm\langle J_a,v\rangle$, where $v$ is the transported label. The sign depends only on the convention for the parabolic pairing. This determines the class on $\Gamma$ because $H^1(\Gamma,\QQ)\to H^1(\Gamma^o,\QQ)$ is injective by the sequence with supports in finitely many points.

\section{Numerical bounds for a sixfold with a section}\label{sec:arithmetic}

In this section, we bound the numerical invariants of a sixfold and establish the index congruences for the finite enumeration.
\subsection{Normalization}\label{sec:arithmetic-sub1}
We apply Sections~\ref{sec:torsor}--\ref{sec:parabolic} with $n=3$. In particular $\rho(X)=2$, $r\ge4$ and the fibres in codimension one are geometrically integral. Write $(1,a,c)$ for the elementary divisors of $\lambda$, so $a\mid c$ and $d=ac$. Let $\mu$ generate the ideal $q(\ell,H^2(X,\ZZ))$. By Section~\ref{sec:notation},
\[
 \mu\mid b\mid 2,\qquad \theta=b(u+h\ell),\qquad
 q(\theta)=b^2h,\qquad \int_X\alpha^6=15d\,q(\alpha)^3 .
\]
If $a$ is even, the quotient of $\Lambda/2\Lambda$ by the radical of $\lambda\bmod2$ is a symplectic plane. Its unique odd quadratic refinement is invariant. Pulling it back gives a monodromy-invariant refinement on $\Lambda/2\Lambda$. The parity criterion in Section~\ref{sec:parabolic} yields $b=\mu=1$.

\subsection{Riemann--Roch and the local sums}
Use the normalization of Section~\ref{sec:all-ineq}, with $n=3$, writing $z=q(\alpha)/2$ and $\chi(\alpha)=d(z^3+3tz^2+\cdots)/6$. By Corollary~\ref{cor:sym}, $\chi$ is odd about $z=-t$. Subtracting $dz(z+t)(z+2t)/6$ leaves a multiple of $z+t$, determined by $\chi(0)=4$. Write $v_j=(\sqrt{\mathrm{td}_X})_{2j}$, using complex codimension. For $q(\alpha)\ne0$, let $\rho_j$ be the coefficient of $\alpha^{2j}$ in the Lefschetz decomposition of $v_j$. Projecting \eqref{eq:all-ineq-3} of Section~\ref{sec:all-ineq} to the Lefschetz string of the unit gives
\displaybox{\rho_0=1,\qquad 2j(7-2j)\rho_j=\frac{t}{q(\alpha)}\rho_{j-1},\qquad
              D=dt^3=48\int_X\sqrt{\mathrm{td}_X}.}

For $j=1,2,3$ the factors $2j(7-2j)$ are $10,12,6$. Thus $\int_Xv_3=(t/q(\alpha))^3\int_X\alpha^6/720$, giving the displayed value of $D$. Using $v_1=c_2/24$, we obtain
\begin{equation}\label{eq:arithmetic-1}
\chi(\alpha)=\frac d6(z+t)\left((z+t)^2-t^2+\frac{24}{dt}\right),
 \qquad \int_X c_2\alpha^4=36dt\,q(\alpha)^2.
\end{equation}
The first polynomial takes integral values on integral cohomology classes by the topological index theorem. Polarization gives
\displaybox{\int_X c_2\ell^2\theta^2=24dt b^2,\qquad
 \int_X\ell^2\theta^4=12db^4 h.}

Fix a general line in $B$. For each singular fibre on that line let $j_i,\nu_i,s_i$ be the covering degree, transverse Milnor number and largest local weight of Section~\ref{sec:heights}. Write $P_{\mathrm{wt}}$ for the multiset of all local weights, counted with the degrees of the discriminant components. Put $N=|P_{\mathrm{wt}}|$.
\displaybox{12t=\sum_i\frac{\nu_i}{s_i}=\sum_{p\in P_{\mathrm{wt}}}\frac1p,\qquad
 12h=\sum_i\frac{\nu_i s_i}{j_i}=\sum_{p\in P_{\mathrm{wt}}}p.}
In particular $h>0$. Define $M=\operatorname{lcm}_{p\in P_{\mathrm{wt}}}p$.

\subsection{Fixed translations}
Here $K\simeq(\ZZ/a\oplus\ZZ/c)^2$ and $S=G^\perp$ as in Section~\ref{sec:notation}. Since the meridional images generate $S$, Subsection~\ref{sec:parabolic-sub1} gives
\begin{equation}\label{eq:arithmetic-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \exp S=M,\quad M\mid c,\quad MK\subset G,\quad
 \left(\frac a{\gcd(a,M)}\frac cM\right)^2\mid k.$}
\end{equation}

\subsection{The section inequality}

Put $D=dt^3$, $x=ht$ and $A=(r+1)/(r+4)$.
\begin{lemma}\label{lem:six-bound}
The following inequalities hold.
\begin{enumerate}
\item $DA\le24$, with $3x=r+4$ in case of equality.
\item $kE(r)\le24$, where
\begin{equation}\label{eq:arithmetic-4}
E(r)=\frac{A x^3}{D}+\frac{x(1-3x/(r+4))^2}{24-DA}.
\end{equation}
At $DA=24$ omit the second term.
\end{enumerate}
\end{lemma}
\begin{proof}
In Proposition~\ref{prop:two-vectors}, take $n=3$. Then
\[
 A_3=A,\qquad V=AD/6,\qquad W=Ax^3/(6D),\qquad
 B(x)=\sqrt{x}(x-1)/6.
\]
The bounds on $V,W$ give $AD\le24$ and $kAx^3\le24D$. The second inequality of the proposition gives
\[
 x\left(1-\frac{3x}{r+4}\right)^2
 \le (24-AD)\left(\frac{24}{k}-\frac{Ax^3}{D}\right).
\]
If $AD<24$, divide by $24-AD$. If $AD=24$, the left side vanishes and $x>0$, so $3x=r+4$ and the bound on $W$ suffices.
\end{proof}

For fixed $D,x$ and $AD<24$, the derivative of $E$ in Lemma~\ref{lem:six-bound} with respect to $A$ is
\displaybox{\frac{x(24x+D(1-x))^2}{D(24-DA)^2}.}
Thus the test at $r=4$ is necessary for every $r\ge4$, including the endpoint. Indeed, if $DA_*=24$ and $1-x+A_*x=0$, the numerator of the second term vanishes to order two at $A_*$, whereas its denominator vanishes to order one.

\subsection{The conductor and the lower bound on \texorpdfstring{$D$}{D}}\label{sec:arithmetic-sub5}
Index the perverse degree by the generic fibre degree $i$. In unshifted intersection cohomology degrees, a summand supported in codimension $c'$ contributes $\mathrm{IH}^{j-c'}$ of its support to the perverse number ${}^{p}h^{i,j}$. Indeed its complex in $Rf_*\QQ$ has its local system in generic degree $i+c'$ on that support.

There are no extra summands along divisors. In the additive case the central fibre is a quotient of the product of a reduced Kodaira curve with an abelian surface by translations on the surface and a transitive permutation of components of the curve. Its rational Betti polynomial is $(1+z^2)(1+z)^4$. At a node use the ruled normalization and the conductor exact sequence. The two gluing sections induce the same map on cohomology since the defining quotient lines differ by a topologically trivial line from the semiabelian extension and the gluing is a translation. Thus the polynomial is $(1+z+z^2)(1+z)^4$. On nearby rational $H^1$ split off the fixed four-dimensional summand and take exterior powers. The remaining two-dimensional representation has determinant one and fixed dimension zero in the additive case and one at a node, giving exactly these polynomials. At an ordinary point of a divisor each full-support middle extension in unshifted degrees has only its meridian invariants in degree zero. The full-support terms therefore exhaust the Betti numbers in every degree. The direct sum decomposition leaves no term supported on that divisor.

Let $\mathcal V=R^1 f_*\QQ|_U$. By \cite[Theorem~0.2]{SY22}, ${}^{p}h^{i,j}=h^{i,j}$. Thus $\mathrm{IH}^1(B,\mathcal V)$ has rank $r-2$. Its restriction to a general line is the constant part by the incidence fixed-part argument of \hyperref[sec:radon]{the Radon section}. The restriction of $\mathcal V$ to the smooth open of a general line has no invariants, by ${}^{p}h^{1,0}=0$ and Lefschetz surjectivity on the fundamental groups of the smooth opens. The rank of its parabolic cohomology is $N-12$, so the variable part has rank
\[
 w=(N-12)-(r-2)=N-r-10.\]
Similarly,
$h^{3,1}=\dim \mathrm{IH}^1(B,\wedge^3\mathcal V)\le6N-40$.
The equality again uses absence of divisorial supports, since all higher codimensions give negative intersection degrees. The inequality follows by weak Lefschetz for the middle extension down to a general plane and line. There are no invariants on that line by ${}^{p}h^{3,0}=0$ and Lefschetz surjectivity. The rank-twenty system has local conductors
\[
 20-[z^3](1+z+z^2)(1+z)^4=6,\qquad
 20-[z^3](1+z^2)(1+z)^4=12
\]
at a node and an additive point, respectively. For a rank-$d'$ system on the punctured line with neither invariants nor dual invariants, the middle-extension Euler characteristic is $2d'$ minus the sum of the local conductors. Only degree one contributes. Here the exterior powers are self-dual by the polarization and the total conductors in degrees one and three are $N$ and $6N$, respectively.

Write $\chi^i=\chi(X,\Omega^i_X)$. Hodge symmetries and the holomorphic symplectic form give
$\chi^1=b_3-2(r-2)-h^{3,1}\ge64-8N$,
since $h^{1,1}=h^{1,5}=r-2$, $h^{1,2}=h^{1,4}=b_3/2$, $h^{1,0}=h^{1,6}=0$ and $r\le N-10$. For the integral bound, let $\pm x_i$ be the three pairs of tangent Chern roots. The index generating series is
\displaybox{\sum_i\chi^i y^i=\int_X\prod_{j=1}^3
       \left((1+y)^2\left(\frac{x_j/2}{\sinh(x_j/2)}\right)^2+yx_j^2\right).}
Expand the right side and $D=48\int_X\prod_j(x_j/2)/\sinh(x_j/2)$ in degree six. Write $u_i=x_i^2$. The expansion
\[
 \frac{x_i/2}{\sinh(x_i/2)}
 =1-\frac{u_i}{24}+\frac{7u_i^2}{5760}
     -\frac{31u_i^3}{967680}+O(u_i^4)
\]
reduces the comparison to the three monomials $u_1^3,u_1^2u_2,u_1u_2u_3$ up to permutation. In these coordinates $c_2^3-2c_2c_4+c_6=-\sum_{a+b+c=3}u_1^a u_2^b u_3^c$. For the three monomials, in the indicated order, the coefficients before integration are
\[
\begin{array}{c|rrr}
 &u_1^3&u_1^2u_2&u_1u_2u_3\\ \hline
 D&-31/20160&-7/2880&-1/288\\
 \chi^0&-1/6048&-1/2880&-1/1728\\
 \chi^1&-1/1008&1/480&5/288\\
 \chi^2&-5/2016&11/960&-101/576
\end{array}
\]
Comparing the four rows gives
\displaybox{120D-987\chi^0-19\chi^1-\chi^2=0,\qquad
 120D-606\chi^0-\chi^1=\frac1{12}\int_X(c_2^3-2c_2c_4+c_6)\ge0.}

Write $R$ for the curvature matrix of the Chern connection of the tangent bundle of a hyper-K\"ahler metric, and set $X_R=iR/(2\pi)$.
Since the odd Chern forms vanish, the term of complex degree six is
\[
 \left[\det(1+X_R)^{-1}\right]_6=-c_2^3+2c_2c_4-c_6.
\]
For a standard complex Gaussian vector $z$, set $\alpha_z=z^* X_R z$.
By the Gaussian integral in the proof of Lemma~\ref{lem:positive-contributions}, $\det(1+X_R)^{-1}=\mathbf E\exp(-\alpha_z)$. Since $\alpha_z$ is real and $\mathrm{SU}(2)$-invariant, the pairing of opposite eigenvalues in that proof gives
\[
 c_2^3-2c_2c_4+c_6=-\frac{1}{6!}\mathbf E(\alpha_z^6)\ge0.
\]
The two characteristic-number identities and the curvature inequality apply to every compact hyper-K\"ahler sixfold. Substituting $\chi^0=4$ and using the conductor bound for the fibration gives
\begin{equation}\label{eq:arithmetic-6}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 120D=3948+19\chi^1+\chi^2\in\ZZ,\qquad
 120D\ge2424+\chi^1\ge2488-8N.$}
\end{equation}
\subsection{Finite ranges}
We have $A\ge5/8$ and $D\le192/5$. Hence $kx^3\le(192/5)^2$. By Section~\ref{sec:all-ineq}, \eqref{eq:all-ineq-6}, $N\le36$. Consequently $120D\ge2200$, so $D>18$.

Whenever $w>0$, $N\ge15$. In the mixed case with spanning orbits of weights $y,3y$, the $A_2$ splitting of Section~\ref{sec:parabolic} makes $w$ positive and even, so $N\ge16$. The bound $k\le(192/5)^2(144/N^2)^3$ gives $k\le386$ for $N\ge15$ and $k\le262$ for $N\ge16$. By \eqref{eq:arithmetic-3}, $c/M\le19$ and $c/M\le16$, respectively. Write $t=A'/B'$ in lowest terms. The weight sum gives $B'\mid12M$. By \eqref{eq:arithmetic-6}, $(B')^3\mid120d$ by coprimality, and $(A')^3\le120D\le4608<17^3$. Thus $A'\le16$.

\subsection{Index divisibility}
For each actual multiplicity $b$ the classes $m\theta+j\ell$ give
$z=m^2 b^2 h/2+jmb$.
Their Euler characteristics from \eqref{eq:arithmetic-1} are divisible by
\begin{equation}\label{eq:arithmetic-7}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \frac{d}{\gcd(a,mbM^2)\gcd(c,mbM^2)}.$}
\end{equation}
Indeed every translation preserves the bundle class by triviality on degree-two cohomology and $H^1(X,\cO_X)=0$. Thus $MK\subset G$ acts on the bundle up to scalars, with commutator on each smooth fibre the theta pairing to the power $mb$. Pulling back to $K$ via multiplication by $M$ raises this power to $mbM^2$. Every projective representation with this commutator has dimension divisible by the square root of the order of the quotient by the radical, which is \eqref{eq:arithmetic-7}. Indeed, lifts of a maximal isotropic subgroup commute and can be rescaled on cyclic generators to have the correct finite orders. Its character spaces are permuted by $K$ via the commutator, with stabilizer the isotropic subgroup itself. Each orbit therefore has size the square root of the order of the nondegenerate quotient, and its character spaces have equal dimension. Alternating sums of dimensions satisfy the same divisibility.

For $\alpha\in H^2(X,\ZZ)$ put $m'=q(\ell,\alpha)$, so $\alpha|_F=m'\lambda$ on a smooth fibre $F$. Then
\[
 \frac{d}{\gcd(a,m'M^2)\gcd(c,m'M^2)}\ \bigm|\ \chi(\alpha).
\]
The translations fix the integral class and hence preserve the smooth isomorphism class of its complex line bundle. Average a unitary curvature form over the finite group and adjust the connection by a primitive of the exact difference. For each translation choose a unitary lift. The pulled-back connection differs by a closed imaginary one-form. Since $H^1(X,\RR)=0$, a unitary gauge change gives a connection-preserving lift, unique up to a constant scalar. On a smooth fibre replace the curvature by its translation-invariant representative by subtracting the differential of a finite-group-invariant one-form, obtained by averaging a primitive. The lifts stay connection-preserving, and the commutator is the ordinary pairing by integration over a translation parallelogram. The global lifts form a central circle extension of the finite group. With an invariant metric take the twisted Dolbeault operator plus its adjoint from even to odd forms. On both kernel and cokernel the central circle has weight one. The ordinary index is \eqref{eq:arithmetic-1} by the symbol formula, even when $\alpha$ is not of type $(1,1)$. Thus $m'$ may range over $\mu\ZZ$ in this test.

\section{The classification in dimension six}\label{sec:overview}
In this section, we deduce the classification of sixfolds from the numerical restrictions and the geometric analysis of the possible polarizations.
\begin{theorem}\label{thm:six}
Let $X_0$ be a compact hyper-K\"ahler sixfold admitting a deformation with a projective Lagrangian fibration and a rational section.
On the model of Propositions~\ref{prop:section} and~\ref{prop:rank2}, let $\lambda$ be the primitive fibre polarization. Then exactly one of the following holds.
\begin{enumerate}
\item $\lambda$ has type $(1,1,1)$ and $X_0$ is of $\mathrm{K3}^{[3]}$-type.
\item $\lambda$ has type $(1,1,4)$ and $X_0$ is of $\mathrm{Kum}^{[3]}$-type.
\item $\lambda$ has type $(1,2,2)$ and $X_0$ is of $\mathrm{OG6}$-type.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $(1,a,c)$ for the polarization type, and set $d=ac$. We use the notation of Sections~\ref{sec:notation} and~\ref{sec:arithmetic}.
\emph{Variation and integral cohomology.} The calculation in Section~\ref{sec:all-radonhigher} excludes finite variation and gives maximal variation with simple geometric generic fibre, endomorphism ring $\ZZ$ and absolutely simple rational homology system. For a general line $C$ write $j_C:C\cap U\hookrightarrow C$ for the inclusion and let $L$ be the free quotient of $H^1(C,j_{C*}\Lambda)$. Over the rationals its constant part for varying lines is the restriction of the transcendental space. By Subsections~\ref{sec:radon-sub2} and~\ref{sec:radon-sub7}--\ref{sec:radon-sub8} the orthogonal variable part $W$, when nonzero, is absolutely simple, definite and has finite monodromy. Write $w=\dim W$ and $r=b_2(X)$. We have $w=N-r-10$. A monodromy orbit of nonzero elements of $W\cap L^\vee$ gives sections of the dual abelian scheme along the lines. The intersection formula \eqref{eq:orbit} and its rank-one and rank-two alternatives will be used several times.

By Lemma~\ref{lem:integral} and Proposition~\ref{prop:variation}, Proposition~\ref{prop:nonlinear-prime-six} gives a nonlinear discriminant component. Hence $w>0$ by a tangent arc and $w\ge2$ by Subsection~\ref{sec:radon-sub8}. For each weight on a nonlinear component there is a spanning orbit of vectors of squared length twice that weight, pairing with the parabolic lattice in multiples of the weight. This includes both entries of an additive point. For any two such weights $y,z$, Subsection~\ref{sec:parabolic-sub5} gives $yz/\gcd(y,z)^2\le4$.

\par\smallskip\emph{The weights.} For the additional restrictions at a plane component use the radial invariant-cycle argument of Section~\ref{sec:edges}. Its order-three fixed-locus argument is independent of the subsequent enumeration. Subsection~\ref{sec:edges-sub5} excludes primes at least five. If three divides $M$, the three-primary argument of Section~\ref{sec:angularII}, using Section~\ref{sec:scalar}, Subsections~\ref{sec:edges-sub7}--\ref{sec:edges-sub8} and Lemma~\ref{lem:type113-six}, gives spanning orbits of weights $y,3y$, each represented by at least two entries. Here the orbit may be obtained from a loop on a nearly coincident line instead of a simple tangency. Integral orthogonal splitting gives $W_{\ZZ}=-y A_2^{w/2}$. On each summand use the six signed labels obtained by dividing the long vectors by $3y$. By \eqref{eq:orbit} their coefficient is $2/y$, so $y=1,2$. Evaluation is nonconstant. Lemmas~\ref{lem:triplet-bound-six} and~\ref{lem:triplet-integral-six} together with Section~\ref{sec:mixed} exclude rank two, while Proposition~\ref{prop:rank-one-exclusion-six} excludes rank one. Therefore $M$ is a power of two.

By Subsection~\ref{sec:edges-sub6}, we have $M\le64$. The table in Section~\ref{sec:pure} gives the remaining possibilities.
For $d>4$, the polarization type $(1,a,c)$ satisfies one of the following.
\begin{enumerate}
\item For $a=1$ we have $c\in\{8,32\}$. Sections~\ref{sec:11c}--\ref{sec:scroll} exclude both values, using the character calculation of Section~\ref{sec:order8} for $c=8$ and $M=1$.
\item For $d=8$ and $a>1$ we have $(a,c)=(2,4)$. Sections~\ref{sec:124M4}--\ref{sec:pencil124} exclude this pair.
\item For $d=32$ and $a>1$ we have $(a,c)\in\{(2,16),(4,8)\}$. Sections~\ref{sec:1216small}--\ref{sec:148M8} exclude both pairs.
\item For $d=64$ we have $(a,c)\in\{(2,32),(4,16),(8,8)\}$.
Section~\ref{sec:1216large} excludes $M=32$, Section~\ref{sec:higher4} excludes $M=4$, and Sections~\ref{sec:1232large}--\ref{sec:188large} exclude $M=8,16$.
\item For $d=256$ we have $(a,c)\in\{(4,64),(8,32),(16,16)\}$. Section~\ref{sec:d256} excludes these three pairs.
\end{enumerate}
The first three rows of the table in Section~\ref{sec:pure} remain. The corresponding values of $(a,c,t)$ are $(1,1,3),(1,4,2),(2,2,2)$.
\begin{enumerate}
\item For $(1,1,1)$, Proposition~\ref{prop:six-111} constructs a smooth quartic K3 surface in the dual space and identifies the abelian generic fibre with the Jacobian of its plane section over the function field. The section gives birationality to the degree-zero relative Picard moduli space. This gives $\mathrm{K3}^{[3]}$.

\item For $(1,1,4)$, Proposition~\ref{prop:six-114} reconstructs a cover by a polarized abelian threefold from theta gradients. The resulting three-parameter family of marked bitangents recovers the canonical quartic and its distinguished two-torsion plane. The differential identity for the invariant one-forms fixes the quadratic twist. Dominance of the generalized Kummer systems and specialization give $\mathrm{Kum}^{[3]}$.

\item For $(1,2,2)$, Proposition~\ref{prop:six-122} recovers the six branch evaluations and a plane cubic on the incidence variety. The cubic and the residue comparison determine the covering square class. The parameter space is a projective four-space, dominated by the deformations of O'Grady systems preserving the two classes. Specialization gives $\mathrm{OG6}$.

\end{enumerate}
In both specializations the reconstructed abelian variety over $\CC(B)$ is the Albanese variety of $X_\eta$. The section thus identifies the function field of the special component with $\CC(X)$. Its multiplicity is one by smoothness at its generic point. Together these cases prove the assertion for the original deformation class.
Since their second Betti numbers are $23,7,8$, respectively, the three deformation types are distinct.
\end{proof}

\subsection{Notation for the numerical calculations}
The symbols $U,V,W$ in elementary-divisor coordinates denote symplectic planes. In the calculations with finite groups, $R$ also denotes the fixed translation group $G$.
Index the individual formal weights by $s_j$, so an additive puncture supplies two indices. For $M$ a power of two put $n_i=\#\{j:s_j=2^i\}$. In the numerical calculations let $\Delta=\int_X\sqrt{\operatorname{td}_X}$. Thus
\[
 D=dt^3=48\Delta,\qquad T=12t=\sum_j s_j^{-1},\qquad H=12h=\sum_j s_j.
\]
All divisor counts are taken on a general line and include the degrees of the divisors. An isogeny onto a principally polarized abelian variety is called a principalization if it pulls the principal polarization back to the given one. Vanishing orders after a finite base change are divided by the ramification index unless otherwise specified. For a nonzero product $s$ of theta functions defining a section of a line bundle $\mathcal L$ on a complete smooth curve, we use $\sum_p\ord_p(s)=\deg\mathcal L$. In the tables a local contribution is a lower bound on the corresponding order in the indicated units.

\section{The polarization on a fixed fourfold}\label{sec:fixed_small}

In this section, we determine the possible degrees of the polarization on the generic fibre of a fixed irreducible holomorphic symplectic fourfold.

Let $f\colon X\to\PP^3$ be the sixfold of Section~\ref{sec:arithmetic}.
Let $g\in G\setminus\{1\}$ be a symplectic translation and $Y\subset X^g$ a four-dimensional connected component.
The fixed locus is smooth and symplectic, by linearization and nondegeneracy of the symplectic form on the invariant subspace.
Each component of a fibre of $f|_Y$ is isotropic in $Y$, hence has dimension at most two. The translation has no fixed point over the smooth locus, so $\dim f(Y)\le2$. Since $\dim f(Y)\ge\dim Y-2=2$, the image $f(Y)$ is a component of the discriminant.

\begin{lemma}\label{lem:fixed-stratum-six}
Let $F$ be a general fibre of the Stein contraction and $s$ the largest weight at $f(Y)$. Put $D=\int_F\theta^2/(2b^2)$ locally.
\begin{enumerate}
\item The Stein base of $f|_Y$ is the normalization of $f(Y)$.
\item One has $D=d/s$ and $\int_Y\ell^2\theta^2=2b^2D\deg f(Y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
At a smooth point of $f$ fixed by $g$, the derivative acts trivially on the quotient by the fibre tangent space and, by symplectic duality, on the fibre tangent space. A unipotent transformation of finite order is the identity. Linearization would imply $g=1$.

Over an ordinary point of $f(Y)$, the singular locus is a single abelian surface orbit by Subsection~\ref{sec:heights-sub2}. The translation commutes with the connected group acting on the fibre, since the two actions commute over the smooth locus. Hence $g$ fixes this orbit pointwise. The orbit is connected, so as soon as it meets $Y$ it is contained in $Y$. There are no other possible fixed points in that fibre by the preceding paragraph. By generic smoothness over $f(Y)$ the general fibre of $Y\to f(Y)$ is reduced. It is therefore the singular stratum. The finite map from the normal Stein base has generic degree one in characteristic zero, so it is the normalization. By the computation on the cover of degree $j$ in Subsections~\ref{sec:heights-sub2} and~\ref{sec:heights-sub4}, $\int_F\theta^2=2d_U/j=2db^2/s$. The projection formula gives the second equality.
\end{proof}

\begin{corollary}\label{cor:fixed-type-six}
Suppose $Y$ is irreducible holomorphic symplectic and keep $D=d/s$ as in Lemma~\ref{lem:fixed-stratum-six}. Then $\deg f(Y)$ is a square and, for some $u\in\QQ_{>0}$, exactly one of the following holds.
\begin{enumerate}
\item $Y$ is of $\mathrm{K3}^{[2]}$-type and $D=u^2$.
\item $Y$ is of $\mathrm{Kum}^{[2]}$-type and $D=3u^2$.
\end{enumerate}
\end{corollary}
\begin{proof}
The Stein contraction is Lagrangian, since its connected general fibre is isotropic of half the dimension. Its base is $\PP^2$ by the base theorem in Section~\ref{sec:all-action}.
The pullback of $\cO_{\PP^3}(1)$ to it is $\cO_{\PP^2}(l)$, so $\deg f(Y)=l^2$ by birationality.
Write $\theta|_F=bu\lambda_F$ with $\lambda_F$ primitive integral. Indeed if $P$ is ample on $X$, Picard rank two gives $P=c_1\theta+c_2\ell$ over $\QQ$ with $c_1>0$ by restriction to a smooth fibre of $f$. Thus $P|_F=c_1\theta|_F$ and $bu$ is a positive integer. By Proposition~\ref{prop:fourfold-type}, $\int_F\lambda_F^2/2$ is $1$ or $3$ according to the deformation type. Multiplication by $u^2$ gives $D$ in Lemma~\ref{lem:fixed-stratum-six}.
\end{proof}

\section{Fixed fourfolds under the translation group}\label{sec:fixed4}

In this section, we study the Stein bases of fixed fourfolds and exclude a product of K3 surfaces in the presence of a translation of order four.

Let $G$ be the finite abelian group of translations of Section~\ref{sec:torsor}. For $g\in G$, write $b(g)=\chi_g(X,\Omega_X^1)$ for the alternating trace on $H^\bullet(X,\Omega_X^1)$.
\subsection{Constancy of the equivariant index}
\begin{lemma}\label{lem:constant-index-six}
For every $g\in G$, one has $g^*|_{H^{1,q}(X)}=1$ for all $q$. In particular $b(g)=b(1)$.
\end{lemma}
\begin{proof}
Choose an open subset $B'\subset\PP^3$ containing the smooth locus and the ordinary points of each discriminant component, with $\operatorname{codim}(\PP^3\setminus B')\ge2$.
Over $B'$ the section and its translate lie in the same connected orbit by Section~\ref{sec:heights}. The orbit map at the section is étale, so the translated section lifts locally analytically to the smooth group. The lift acts by $g$ on the dense smooth family and hence on the whole local family. The action on each fibre is homotopic to the identity. Proper base change gives $g^*=1$ on every $R^if_*\QQ|_{B'}$. It acts trivially on the $E_2$-page of Leray and hence on the associated graded. On $H^\bullet(f^{-1}(B'),\QQ)$ it is both unipotent and of finite order, hence trivial.

Put $Z=X\setminus f^{-1}(B')$. Then $\dim Z\le4$ by equidimensionality, and
\displaybox{(g^*-1)H^m(X,\CC)\subset
\im\big(H_Z^m(X,\CC)\longrightarrow H^m(X,\CC)\big).}
By duality the latter image comes from $H_{12-m}(Z,\CC)$.
Its pairing with $H^{5,7-m}(X)$ vanishes, since a form of holomorphic degree five restricts to zero on every smooth stratum of $Z$. This can be tested on a triangulation adapted to the strata. The Hodge decomposition is $g$-invariant, so duality proves the assertion.
\end{proof}

\subsection{Fixed components}
By Lemma~\ref{lem:fixed-stratum-six}, every element of $G$ stabilizing a fourfold component $Y$ acts trivially on its Stein base. Indeed the finite map from the Stein base is birational and the translation preserves $f$. Since $s\mid c\mid d$, $d/s$ is a power of two whenever $d$ is. In that case its three-adic valuation is zero, excluding $3u^2$ in Corollary~\ref{cor:fixed-type-six}. Every irreducible holomorphic symplectic $Y$ then has $\mathrm{K3}^{[2]}$-type.
\subsection{Possible bases and the torus factor}
\begin{lemma}\label{lem:stein-fixed-six}
Let $Y$ be a fourfold component as in Lemma~\ref{lem:fixed-stratum-six}, with Stein base $B_Y$.
\begin{enumerate}
\item If a finite étale Beauville--Bogomolov cover of $Y$ has a positive-dimensional torus factor, $B_Y$ is smooth and admits a nonconstant morphism to an abelian variety. In this case $\deg f(Y)\ge4$.
\item If $f(Y)$ is a plane, $Y$ is irreducible holomorphic symplectic. If $f(Y)$ is a quadric, it is smooth and $Y$ is a product of two K3 surfaces.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a $G$-invariant K\"ahler class and its Ricci-flat representative. By uniqueness, $G$ preserves the hyper-K\"ahler structure. Thus $Y$ is totally geodesic and complex for each induced complex structure, hence trianalytic. The parallel normal splitting and the eigenspace splitting of the fixing isometry restrict the ambient curvature to the normal bundle and its eigenbundles. The resulting connections have curvature of type $(1,1)$ for each induced structure, hence are hyperholomorphic.

By Beauville--Bogomolov take a finite étale Galois cover $Y'\to Y$ with deck group $\Gamma$, where $Y'$ is irreducible holomorphic symplectic or has the form $S_1\times S_2,S\times T$ or $T'$ with $S_i,S$ K3 surfaces and $T,T'$ abelian varieties. Indeed the pulled-back symplectic form splits over the factors, and passage to a Galois closure just replaces a torus by an isogenous one. The pulled-back metric is a product by the splitting of the K\"ahler class and uniqueness. Thus the K3 factors are trianalytic. In the irreducible case every symplectic automorphism has a fixed point by $\chi_g(\cO_{Y'})=3$. On $S_1\times S_2$ an isometry preserves or exchanges the factors by the parallel splitting. In the first case each symplectic factor map has a fixed point by $\chi_g(\cO_{S_i})=2$. In the second case a fixed point of the composition on $S_1$ yields a fixed point on the product. Thus $\Gamma=1$ in both cases.
Write $B'$ for the Stein base of $Y'\to f(Y)$. Then $B_Y=B'/\Gamma$ by taking invariants in the direct image of $\cO_{Y'}$. On $S_1\times S_2$ or $S\times T$, the pullback of the hyperplane class splits. Its restrictions are semiample of numerical dimension one, since the numerical dimensions sum to two and a whole factor cannot be contained in a Lagrangian fibre. The line bundle itself splits because a K3 surface has trivial Picard variety. The complete systems of sufficiently divisible powers therefore give the product of the two contractions. Thus $B'=\PP^1\times\PP^1$ or $\PP^1\times E$ with $E$ an elliptic quotient of $T$. On $S\times T$ each deck transformation preserves the splitting and is symplectic on each factor. Its action on $T$ is a translation. Indeed a nonidentity finite-order matrix in $\SL_2(\CC)$ has no eigenvalue one. Subtracting the identity from such a linear part gives an isogeny of $T$, so the affine map would have a fixed point on $T$ and the deck transformation a fixed point on $Y'$. Thus a finite translation quotient of $E$ is a quotient of $B_Y$. Moreover $B_Y$ is smooth, since one can divide first by the subgroup acting trivially on $E$ and then by a free action.

If $Y'=T'$, then $B'$ is an abelian surface by the description of semiample bundles on an abelian variety. After choosing origins the contraction is the quotient by the connected kernel of the homomorphism associated with the pulled-back hyperplane class. Write $\rho$ for the linear part of the induced action on $B'$. Each $\rho(\gamma)$ has eigenvalue one. Otherwise Lagrangian duality gives the reciprocal eigenvalues on the fibre tangent, so $\gamma$ has a fixed point on $T'$. Consequently $\tr\rho=1+\det\rho$ and $\rho\simeq\mathbf 1\oplus\det\rho$ by character theory. At a fixed point, linearization identifies the effective stabilizer with a cyclic group acting on the second coordinate alone. Its quotient has local coordinates given by the first coordinate and a power of the second, so is smooth. The quotient $B'/\sum_{\gamma\in\Gamma}\im(\rho(\gamma)-1)$ has positive dimension. Dividing out the remaining finite translations gives an abelian quotient of $B_Y$.

In either case with a torus, the pullback to $Y$ of a suitable one-form on this abelian quotient is nonzero, hence nowhere zero by Bochner, and invariant under every automorphism over $B_Y$. We have $\deg f(Y)\ge4$. Indeed planes and integral quadrics are rational, and a smooth cubic has irregularity zero. An integral cubic with a point of multiplicity two is rational by projection from that point, since the residual point on a general line through it is unique. A point of multiplicity three makes it a cone. A cone over a smooth plane cubic is normal and singular, and a cone over a singular cubic is rational. The alternatives in part~\textup{(b)} now follow since planes and integral quadrics are normal and the remaining bases are $\PP^2$ by Corollary~\ref{cor:fixed-type-six} and $\PP^1\times\PP^1$.
\end{proof}

At a node the class of $\theta|_F/b$ is integral. Indeed the two-tori from continued cycles in $e^\perp$ give on the abelian quotient the form induced by $\lambda$ on $e^\perp/\ZZ e$, by the proof of Lemma~\ref{lem:height-hodge}. If this nodal component is a smooth quadric, the restrictions of $\theta$ to the elliptic fibres therefore have degrees $b\lambda_1,b\lambda_2$ with $\lambda_i\in\ZZ_{>0}$ and $\lambda_1\lambda_2=d/s$ by splitting and Lemma~\ref{lem:fixed-stratum-six}. A stabilizing translation preserves each pencil over its base and acts symplectically on each K3 factor. It therefore acts by translations on the smooth elliptic fibres. Since it preserves $\theta$, the exponent of its action on the $i$-th factor divides $b\lambda_i$.
\subsection{Positivity and flatness}
For a fourfold component $Y$, put
\displaybox{N=N_{Y/X},\quad\eta=c_2(N),\quad A=\int_Y\eta c_2(Y),\quad B=\int_Y\eta^2,\quad e=\int_Yc_4(Y),\quad\chi=\chi(Y,\cO_Y).}
We have $B\ge0$. Indeed Chern--Weil theory expresses $\eta$ as a fixed multiple of a sum of squares of real $\mathrm{SU}(2)$-invariant two-forms, the curvature components in an orthonormal basis of the compact Lie algebra. The square of this sum is a positive multiple of the spherical average of fourth powers of their linear combinations. These powers are nonnegative since the Hermitian eigenvalues occur in opposite pairs. On a trianalytic surface the forms are anti-self-dual, so a symplectic normal bundle has nonnegative second Chern number, with equality precisely for a flat connection.
\begin{lemma}\label{lem:flat-normal-six}
A trianalytic K3 surface or a trianalytic irreducible holomorphic symplectic fourfold in $X$ has nonflat normal bundle.
\end{lemma}
\begin{proof}
Let $Y$ be such a submanifold. If $N_{Y/X}$ is flat, simple connectedness gives $N_{Y/X}\simeq\cO_Y^{\oplus c}$, where $c=\operatorname{codim}_X Y$. Since $H^1(Y,N_{Y/X})=0$, Kodaira's deformation theorem gives a smooth local family of dimension $c$. Its evaluation is locally biholomorphic along $Y$, since $H^0(Y,N_{Y/X})\to N_{Y/X,y}$ is an isomorphism. After shrinking the parameter ball, evaluation is injective there. Otherwise two distinct preimages with parameters tending to the central value would, by properness of the family, have limits on the central member. The limits coincide, contradicting local injectivity. Every nearby member is trianalytic by equality in the Wirtinger inequality for each induced complex structure, since its homology class and volume are constant. The resulting local holomorphic foliation has metric orthogonal complement equal to its symplectic orthogonal, so both summands are holomorphic and the Chern connection preserves them. In particular all covariant derivatives of curvature at a point of this open set preserve the two subspaces. Real analyticity of the Ricci-flat metric and the infinitesimal holonomy theorem would make the restricted holonomy reducible, contrary to $\operatorname{Hol}(X)=\Sp(3)$.
\end{proof}

For $Y=S_1\times S_2$, put $n_i=\int_{S_i}\eta$. The restriction of $N$ to $S_i$ is polystable of slope zero since its curvature on this trianalytic factor is anti-self-dual. Any nonzero section would be parallel and would trivialize this symplectic rank-two bundle. Since $N_{S_i/X}\simeq\cO_{S_i}^{\oplus2}\oplus N|_{S_i}$ by parallel splitting, this contradicts Lemma~\ref{lem:flat-normal-six}. Hence $4-n_i=\chi(S_i,N|_{S_i})\le0$ by duality and Riemann--Roch. For the component $\Gamma$ of $\eta$ in $H^2(S_1)\otimes H^2(S_2)$, we have $A=24(n_1+n_2)$, $B=2n_1n_2+\Gamma^2\ge32$.
Indeed, write $H^2(S_i,\RR)=P_i\oplus P_i^\perp$ for the positive three-plane of the metric and its orthogonal. By $\mathrm{SU}(2)$-invariance, $\Gamma\in(P_1\otimes P_2)\oplus(P_1^\perp\otimes P_2^\perp)$, where the product form is positive definite.

If $Y$ is of $\mathrm{K3}^{[2]}$-type, identify $H^4(Y)=\Sym^2 H^2(Y)$ over $\QQ$ and let $R$ denote the endomorphism associated to $\eta$ by $q_Y$. Write $\tau=\tr R$. By $\mathrm{SU}(2)$-invariance, $R$ acts as a scalar $a$ on the positive three-plane and preserves its negative definite orthogonal. For the K\"ahler class $\omega$, the Fujiki relations give
\displaybox{A=30\tau,\qquad B=\tau^2+2\tr(R^2),\qquad
\int_Y\eta\omega^2=(\tau+2a)q_Y(\omega)\ge0.}
The inequality follows from the Hermitian--Einstein property and $c_1(N)=0$. If $\tau<0$, then $a\ge-\tau/2$. By Cauchy--Schwarz on the orthogonal of dimension twenty,
\displaybox{B\ge\tau^2+2\left(3a^2+\frac{(\tau-3a)^2}{20}\right)\ge\frac{25\tau^2}8=\frac{A^2}{288}.}
If the cover has a torus factor, $A\ge0$ by restriction to that factor for $S\times T$ and by $c_2(Y)=0$ for an abelian cover.
\subsection{Intersections along a K3}
Let $Y,Y'$ be fourfolds fixed by distinct involutions in $G$, with $Y$ a product of two K3 surfaces. Suppose $Y\cap Y'\ne\varnothing$. Each connected component $Z$ of the intersection is symplectic of dimension two by simultaneous linearization. Indeed the two fixed tangent spaces intersect in dimension at least two, and equality of those spaces would imply equality of the involutions by symplecticity and linearization. On $Y$ the other involution preserves the two factors since it acts over the Stein base. A nonidentity symplectic involution on a K3 surface has only isolated fixed points, since its fixed tangent space is symplectic and full dimension would imply identity. To obtain dimension two here, precisely one factor map must be the identity. Thus $Z$ is a K3 factor, with $N_{Z/Y}$ trivial.

If $Y'$ is a K3 product, then $N_{Z/Y'}$ is trivial by the same argument. If its cover has a torus factor, lift $Z$ by simple connectedness. Its projection to every torus is constant, so the cover is $S\times T$ and the lift a K3 factor. Again $N_{Z/Y'}$ is trivial. In both cases $N_{Z/X}\simeq N_{Z/Y}\oplus N_{Z/Y'}$ by transversality, so $\int_Z c_2(N_{Z/X})=0$. Anti-self-duality then gives flatness, contradicting Lemma~\ref{lem:flat-normal-six}. Thus $Y'$ is irreducible holomorphic symplectic.

If an involution acts nontrivially on just one K3 factor, it fixes eight K3 surfaces in $Y$ by holomorphic Lefschetz on that factor. For each of these $Z$, $\int_Zc_2(N_{Z/X})\ge4$ by the preceding restriction calculation. If all eight are components of its fixed locus in $X$, their total contribution to $\chi_g(\cO_X)$ is at least $8(8+4)/64=3/2$ by the formula below.
\subsection{Lefschetz for the involution}
\begin{proposition}\label{prop:fixed-product-six}
Assume that every irreducible holomorphic symplectic fourfold component fixed by a nonidentity element of $G$ is of $\mathrm{K3}^{[2]}$-type. If $G$ contains an element of order four, no involution in $G$ fixes a product of two K3 surfaces pointwise.
\end{proposition}
\begin{proof}
Let $L$ and $b$ be the contributions of one component to the indices of $\cO_X$ and $\Omega_X^1$, respectively. We use holomorphic Lefschetz with the factor $(1-\zeta e^x)^{-1}$ for each conormal root $x$ of eigenvalue $\zeta$. Since $H^{0,2i}(X)$ is generated by a power of the conjugate symplectic form and $H^{0,2i+1}(X)=0$, we have $\sum L=4$. For a fourfold fixed by an involution the conormal eigenvalues are $-1,-1$, giving
\displaybox{L=\frac\chi4+\frac A{192}+\frac B{96},\qquad
 b=2L+\frac{B-A-e}{24},\qquad b-6L=-\chi-\frac A{16}-\frac e{24}.}
Indeed for conormal roots $x,-x$ the denominator contributes $(1-x^2/4+x^4/24)/4$ through degree eight, and $\operatorname{ch}_g(\Omega_X^1)=2+\eta-c_2(Y)+(c_2(Y)^2-2c_4(Y)-\eta^2)/12$. In expanding the index one uses $\int_Y(3c_2(Y)^2-c_4(Y))=720\chi$. At an isolated point $L=1/64,\ b=-6L$. At a fixed surface $Z$, put $k=\int_Zc_2(N_{Z/X})$ and $\delta=\chi(\cO_Z)/2$. Thus $\delta=1$ for a K3 surface and $\delta=0$ for an abelian surface. Then
\displaybox{L=\frac{8\delta+k}{64},\qquad b=2L-2\delta.}
All the $L$ are nonnegative. Indeed $k\ge0$ by anti-self-duality, and when $A<0$ on a fourfold of $\mathrm{K3}^{[2]}$-type,
$L\ge3/4+A/192+A^2/(96\cdot288)>0$. At a K3 product,
\displaybox{L\ge\frac73,\qquad b-6L=-28-\frac32(n_1+n_2)\le-40.}
Thus there is at most one such product. If one occurs, every component of $\mathrm{K3}^{[2]}$-type has $L\le5/3$, so $A>-264$ by the quadratic estimate, giving $b-6L\le0$ since $\chi=3,\ e=324$. All other components also have $b-6L\le0$. Thus $b(g)\le6\cdot4-40=-16$ for an involution $g$ fixing a K3 product.

\smallskip\noindent\emph{The order-four case.}
Let $h$ have order four. We prove $b(h)>-16$.

At an isolated point the three eigenvalue pairs are $(-1,-1)$ or $(i,-i)$, with at least one of the latter by faithfulness of the derivative. Thus $b\ge-4L$, with equality only for two negative pairs and one imaginary pair, when $L=1/32$.

At a fixed surface $Z$ with two imaginary pairs, let $E$ denote the rank-two conormal $i$-eigenbundle and put $u=-\int_Zc_1(E)^2\ge0$. Since the reciprocal denominator for an imaginary pair with root $x$ is $(1+ix-x^2)/2$ through degree four, we obtain
\displaybox{L=\frac{2\delta+k/2+u/2}4,\qquad b=2L-6\delta+u/2.}
On a K3 surface, $E$ is polystable of slope zero. If stable, then $\int_Z c_2(E)\ge4-u/2$ by Riemann--Roch, so $k=2\int_Z c_2(E)+u\ge8$. Otherwise $E$ splits into degree-zero line bundles. Each nontrivial summand has square at most $-4$ by Riemann--Roch. Hence $k\ge8$ if both are nontrivial, and $k=u\ge4$ if just one is nontrivial. The trivial bundle is excluded by Lemma~\ref{lem:flat-normal-six}. These bounds give $L\ge3/2$ on a K3 surface, whereas $\delta=0$ on a torus. Thus $b\ge-2L$, and $b>-4L$ whenever $L>0$.

At a fixed surface with one negative and one imaginary pair put $w=\int_Z c_2(N_-)$ for the negative eigenbundle and $u=-\int_Z x^2$ for the imaginary eigenline. Then
\displaybox{L=\frac{2\delta+w/4+u}{8},\qquad b=\frac{-24\delta+w+2u}{8}.}
Suppose $Z$ is a K3 surface. The component $Y'$ of $X^{h^2}$ containing $Z$ is a fourfold, and $w=\int_Z c_2(N_{Z/Y'})$. On a K3 product $Z$ is a factor, since $h$ acts trivially on the Stein base. The same holds after lifting $Z$ to a product cover with a torus factor. Thus $w=0$ in both cases, and $u\ge4$ by Riemann--Roch and Lemma~\ref{lem:flat-normal-six}. If $Y'$ is of $\mathrm{K3}^{[2]}$-type, \cite[Theorem~4.1]{Mon12} gives one K3 surface and 28 isolated points for the symplectic involution on $Y'$. The structure sheaf index on $Y'$ gives $48=8+28+w$, hence $w=12$. In these cases $8(b+4L)=-16\delta+2w+6u>0$. On an abelian surface $w,u\ge0$ by anti-self-duality, so the same expression is nonnegative and is positive whenever $L>0$.

On an $h$-fixed fourfold the conormal roots $x,-x$ have eigenvalues $i,-i$. The even part of the reciprocal denominator is $(1-x^2+2x^4/3)/2$. The normal contribution to the cotangent character is $i(e^x-e^{-x})$, equal to two minus the Lefschetz denominator. Multiplying by its reciprocal and using the fourfold Todd formula gives
\displaybox{L=\frac\chi2+\frac A{24}+\frac B3,\qquad b=6L-\chi-\frac A2-\frac e{12}.}
On a K3 product write $x=x_1+x_2$ in the two factors. Then $A=24(k_1+k_2)$, $B=6k_1k_2$ and $L=2+k_1+k_2+2k_1k_2$, with $k_i=-\int_{S_i}x^2\ge4$ by the restriction calculation. A component of $\mathrm{K3}^{[2]}$-type gives $\chi=3,\ A=-30q_Y(x),\ B=3q_Y(x)^2$. Here $q_Y(x)\le-2$ by negativity and evenness, since $x=0$ would imply flatness, contrary to Lemma~\ref{lem:flat-normal-six}. Both contributions exceed four. All other terms are nonnegative, excluding both cases. On an abelian cover $\chi=e=A=0$ and $b=6L$. For a cover $S\times T$ of degree $l$, put $k=-\int_S x^2,\ t=-\int_T x^2$ after pullback. Then $lA=24t,\ lB=6kt$. Each K3 fibre embeds in $Y$ because no nonidentity deck transformation preserves it. Thus $k\ge4$ by Lemma~\ref{lem:flat-normal-six} and Riemann--Roch, and $lb=6t(2k-1)\ge0$.

It follows that $b(h)\ge-16$. Equality would require $128$ isolated $h$-fixed points with two negative pairs and one imaginary pair. Every such point lies on a fourfold of $X^{h^2}$. A fourfold covered by a product with a torus cannot have such a point, by the nowhere vanishing invariant one-form constructed in Lemma~\ref{lem:stein-fixed-six}. On a component of $\mathrm{K3}^{[2]}$-type through such a point, $h$ restricts to a nontrivial symplectic involution. Its fixed K3 surface gives strict inequality by the mixed-pair calculation, since $h^2$ acts by $-1$ on the two remaining normal directions. At most one K3 product occurs, and an involution over its Stein base has at most $8^2=64$ isolated fixed points. This proves $b(h)>-16$, contradicting Lemma~\ref{lem:constant-index-six} in the presence of a product component.
\end{proof}

\section{A character obstruction to an order-eight translation kernel}\label{sec:order8}

In this section, we use the characters on $\Omega_X^1$ and $\Omega_X^2$ to exclude the full kernel in type $(1,1,8)$ when $M=1$.

\begin{proposition}\label{prop:character-eight-six}
Let $X$ be a compact irreducible holomorphic symplectic sixfold. Put $b=\chi(X,\Omega_X^1)$ and $\Delta=\int_X\sqrt{\operatorname{td}_X}$. The following conditions cannot hold simultaneously.
\begin{enumerate}
\item $G=(\mathbb Z/8)^2$ acts faithfully on $X$ by symplectic automorphisms. Every nonidentity element has fixed locus of dimension at most two.
\item There exists a $G$-invariant line bundle whose commutator pairing has image $\mu_4$.
\item The character $\chi_g(X,\Omega_X^1)$ is constant on $G$.
\item $48\Delta=27$.
\end{enumerate}
\end{proposition}
\begin{proof}
Choose a basis of $G$ and a primitive fourth root $\zeta$ so that the commutator of $g=(u,v)$ and $g'=(u',v')$ equals $\zeta^{uv'-vu'}$.
First, for every $g\in G$ of order eight, each connected component of $X^g$ has a $G$-orbit of at least four components, with cardinality divisible by four. Indeed a lift of $g$ to the invariant line bundle acts on that component by a constant scalar, so its commutator with any lift of the component stabilizer vanishes. The component stabilizer is therefore contained in the kernel of pairing with $g$. Pairing with $g$ maps $G$ onto the fourth roots of unity. For an element of order four the image of the pairing is $\mu_2$, so each orbit has even size.

Average a K\"ahler class and take its Ricci-flat representative. Uniqueness gives a $G$-invariant hyper-K\"ahler metric. Fixed surfaces are trianalytic and totally geodesic, hence K3 surfaces or complex tori. The normal connection and its eigenbundles for the fixing element are hyperholomorphic. Thus first Chern classes of eigenbundles are anti-self-dual and their squares are nonpositive. The normal bundle has $c_1=0$ and the integral of its second Chern class is nonnegative, with equality exactly in the flat case, by the anti-self-dual curvature formula.

If $S$ is a K3 surface, its normal bundle is nonflat by Lemma~\ref{lem:flat-normal-six}, whose proof applies to any irreducible holomorphic symplectic sixfold.
We use holomorphic Lefschetz for $\cO_X,\Omega_X^1,\Omega_X^2$ in that order. For an element $g$ of order eight all normal eigenvalues along a fixed surface are primitive eighth roots, since $g^4$ cannot fix a fourfold. Put $D_\alpha=2-2\cos\alpha$. For a pair of conormal roots $x,-x$ with eigenvalues $\exp(i\alpha),\exp(-i\alpha)$ the reciprocal denominator through degree four is
\displaybox{D_\alpha^{-1}\left(1+i\cot(\alpha/2)x
       -\big(D_\alpha^{-1}+\tfrac12\cot^2(\alpha/2)\big)x^2\right).}
Average the local $\cO_X$ contributions of $g$ and $g^3$. When the two symplectic eigenvalue pairs coincide, let $E$ denote the rank-two eigenbundle for the chosen angle $\alpha$. Write $k=\int_S c_2(N)$ and $u=-\int_S c_1(E)^2$. The contribution before averaging is
\displaybox{D_\alpha^{-2}\big(\chi(\cO_S)+k/D_\alpha+
             \tfrac12\cot^2(\alpha/2)u\big).}
The average coefficient of $k$ is $5/2$, since the two values of $D_\alpha$ are $2\pm\sqrt2$. When the pairs differ, let $x,y$ be the line roots belonging to angles $\pi/4,3\pi/4$. Put $u=-\int_Sx^2$, $v=-\int_S y^2$, $w=-\int_S xy$. The averaged contribution is
\displaybox{\tfrac12\big(\chi(\cO_S)+\tfrac52(u+v)+w\big).}
Indeed the averages of $D_\alpha^{-1}$ and $\cot^2(\alpha/2)/2$ are $1$ and $3/2$ respectively. Here $u,v$ are nonnegative even integers and $|w|\le\sqrt{uv}$. In particular $\tfrac52(u+v)+w\ge2(u+v)$. For coincident pairs $k$ is a nonnegative integer and contributes $5k/2$. Thus for either kind of pair the average exceeds one unless the surface is a torus with flat normal bundle, which contributes zero to all three indices. All isolated point contributions to $\cO_X$ are positive. All components in a $G$-orbit have the same local contribution, since $G$ is abelian. The averaged total for $\cO_X$ is $4$, and every orbit has at least four members. Hence the only possible surfaces are tori with flat normal bundle, whose contributions to all three indices vanish.

At an isolated $g$-fixed point encode the three symplectic eigenvalue pairs by their exponents $a\in\{1,2,3,4\}$ modulo eight up to sign. At least two exponents are odd since $g^4$ has no fixed fourfold. With $C_a=2\cos(a\pi/4)$, the contribution from four points of the same type is
\displaybox{\frac4{\prod_j(2-C_{a_j})}
 \left(1,\ \sum_j C_{a_j},\ 3+\sum_{i<j} C_{a_i} C_{a_j}\right).}
The averaged first entry for $111$ or $333$ is ten. For $112$ or $332$ it is three with unaveraged values $3\pm2\sqrt2$. The remaining contribution of one cannot cancel this irrational part, since only types $132,134$ have average at most one and both are rational. The surviving table is
\displaybox{\begin{array}{c|rrr}
 &\cO_X&\Omega_X^1&\Omega_X^2\\ \hline
114,334&3/2\pm\sqrt2&1\pm\sqrt2&-1/2\mp\sqrt2\\
113,133&2\pm\sqrt2&2\pm2\sqrt2&2\pm\sqrt2\\
132&1&0&1\\
134&1/2&-1&1/2
\end{array}}
If the differences of multiplicities in the two paired rows are $d_1,d_2$, the coefficients of $\sqrt2$ in the first two indices are $d_1+d_2$ and $d_1+2d_2$. Since the first two columns have rational sums, $d_1+d_2=d_1+2d_2=0$ and the two types in each paired row occur equally often.

The number of points with an exponent four is divisible by sixteen. Each lies on a $g^2$-fixed surface on which $g$ induces a nonidentity symplectic involution. Conversely, every isolated fixed point of such a restriction has an exponent four. On a K3 surface the involution has eight fixed points. On a complex torus of dimension two it is either a free translation or has linear part $-I$, in which case it has sixteen fixed points. The $g^2$-fixed surfaces occur in $G$-orbits of even size. The subcollection stabilized by $g$ is $G$-invariant because $G$ is abelian. The number of isolated fixed points of the restriction is constant on each such orbit.

Counting in units of four points, write $a_1,a_2$ for the common multiplicities in the two paired rows and $a_3,a_4$ for the multiplicities in the last two rows. With $F(g)=\chi_g(X,\Omega_X^2)/2$, we obtain $3a_1+4a_2+a_3+a_4/2=4$, $2a_1+a_4\equiv0\pmod4$.
Thus $(a_1,a_2)$ equals $(0,1),(1,0)$ or $(0,0)$. In the second case $a_4=2$, and in the third $a_4\in\{0,4,8\}$. Hence for every $g$ of order eight,
\displaybox{b=2a_1+4a_2-a_4\in\{-8,-4,0,4\},\qquad 2F(g)=-a_1+4a_2+a_3+a_4/2\in\{0,4\}.}
Next let $h$ be an involution. Write $m$ for its number of fixed K3 surfaces, $n$ for its number of isolated fixed points, and $K$ for the sum of the second Chern numbers of the normal bundles of all fixed surfaces. The three local contributions are $(1,-6,15)/64$ at a point. On a surface, writing $a=(4\chi(\cO_S)+\int_S c_2(N))/64$, they are
\displaybox{\left(a,\ -2a+\frac{\int_S(c_2(N)-c_2(S))}{16},
                 \ -a+\frac{\int_Sc_2(S)}4\right).}
Indeed the exterior square character is obtained by subtracting the second Adams operation from the square of the character and dividing by two. Summation gives
\displaybox{256=n+8m+K,\qquad b=-24+K/8-m,\qquad
 F(h)=6+m-b,\qquad n=64-8b-16m.}
For elements of order four $F$ is rational and constant on generators of a cyclic subgroup. More explicitly, isolated points of an element of order four have at least two pairs of eigenvalues $i,-i$, and the exterior square numerator is three in both possible cases. On a fixed surface the two normal pairs have eigenvalues $i,-i$ and the exterior square contribution is $3a-(\int_S c_2(N)+3\int_S c_1(E)^2)/2$, with $a$ the contribution for $\cO_X$ and $E$ the $i$-eigenbundle. This expression is unchanged on replacing $E$ by $E^\vee$. For order eight the preceding table likewise shows equality on generators.

For $F_1=F(1)$, the Chern root computation of Section~\ref{sec:arithmetic}, \eqref{eq:arithmetic-6}, gives $120\cdot48\Delta=3948+19b+2F_1$. Hence $F_1=-354-19b/2$.
To finish, take a primitive character $\alpha$ of $G$, meaning one of order eight. Its kernel is cyclic of order eight. Write $C\subset D\subset E$ for the subgroups of orders two, four and eight in this kernel. Let $D'$ be the other cyclic order-four subgroup over $C$ and $E'$ the other cyclic order-eight subgroup over $D$. Use a cyclic subgroup as argument of $F$ to indicate any generator. As $2F$ is a virtual character, integrality of its $\alpha$ multiplicity gives
\displaybox{F_1-\sum_{|A|=2} F(A)+2F(C)
      +2(F(D)-F(D'))+4(F(E)-F(E'))\equiv0\pmod {32}.}
Indeed the sum of $\bar\alpha$ on the generators of a cyclic $2$-group is its totient when $\alpha$ is trivial there, the negative totient when its restriction has order two, and zero otherwise. Every cyclic subgroup of order eight is generated by a primitive vector, hence occurs as such a kernel. All values of $F$ lie in $\tfrac12\ZZ$, and congruences here mean differences in $32\ZZ$. For example, among the order-four subgroups only the two over $C$ have restriction of order at most two. At order eight the analogous condition is to lie over $D$. Indeed, for either order the squares must lie in $\ker\alpha$. Each cyclic group of order two or four has exactly two cyclic overgroups of twice its order, since a generator has four halves and two halves generate each overgroup. Exchanging $E,E'$ gives $8(F(E)-F(E'))\equiv0\pmod{32}$, so their values coincide since $F(E),F(E')\in\{0,2\}$. Taking kernels over $D,D'$ in turn then gives $4(F(D)-F(D'))\equiv0\pmod{32}$. We conclude that for all three involutions
\displaybox{F_1-\sum_{|A|=2}F(A)+2F(C)\equiv0\pmod{16}.}
In particular the involution values agree modulo eight. Since $0\le m\le (8-b)/2$, the possibilities are
\displaybox{\begin{array}{c|c|c}
 b & F_1\bmod 16 & F(C)\\ \hline
 -8&10&14,\ldots,22\\
 -4&4&10,\ldots,16\\
 0&14&6,\ldots,10\\
 4&8&2,\ldots,4
\end{array}}
If the three values coincide, the congruence gives $F_1\equiv F(C)\pmod{16}$, impossible in each row. Otherwise $b=-8$ and each of the three values is either fourteen or twenty-two. This would give $F_1\equiv14$ or $6\pmod{16}$, again impossible.
\end{proof}

\section{Radial monodromy and the bounds for linear discriminant components}\label{sec:edges}

In this section, we bound the valuations of the weights of plane components by means of the radial monodromy and the parabolic intersection pairing.

We retain the notation for $f\colon X\to B=\PP^3$ and the formal weights of Section~\ref{sec:arithmetic}. On the smooth base let $\Lambda=H_1(A,\ZZ)$ be the homology local system with primitive polarization $\lambda$, and put $K=\Lambda^\vee/\Lambda$, where the dual is taken with respect to $\lambda$. Recall that a node contributes $g$ and an additive component contributes $g,\delta g$, where $\delta=1,2,3$ in types II, III/2, IV/3, respectively. Call a weight nonlinear if it occurs on a component other than a plane. Write $v_p$ for the $p$-adic valuation.

When nonlinear weights occur, let $a_0,a_1$ be the least and greatest of their $2$-adic valuations. In Subsections~\ref{sec:edges-sub5}--\ref{sec:edges-sub6} we prove, for each formal weight $w$,
\displaybox{v_p(w)=0\quad\text{for all primes }p\ge5,\qquad a_0-3\le v_2(w)\le a_1+3.}
For the prime three the corresponding restrictions require the local calculations of Subsections~\ref{sec:edges-sub7}--\ref{sec:edges-sub8} and Sections~\ref{sec:scalar} and~\ref{sec:angularII}. We use the Hodge extension of Section~\ref{sec:heights}, the integral parabolic pairing of Section~\ref{sec:parabolic} and the spanning and definiteness assertions of Section~\ref{sec:radon}.
\subsection{Radial invariants and linear arrangements}\label{sec:edges-sub1}
Let $C$ be a codimension-two stratum of the discriminant and $U$ the complement of the discriminant in a small analytic neighbourhood of a general point of $C$. Let $M$ be the monodromy along a positive circle in a general transverse line through that point. Equivalently it is a meridian of the exceptional divisor of the blowup of $C$. In the local calculations $M$ denotes this operator and $M_{\mathrm{wt}}$ the least common multiple of the weights.

Write $\Gamma$ for the local monodromy group, $\alpha_v$ for the period one-form of a flat cycle $v$, $V=(M-1)\Lambda_{\QQ}$ and $R=V\cap V^\perp$. For a curve or a point $C\subset\PP^3$ of codimension $c$, Proposition~\ref{geo:movrank} gives
\[
 \Lambda^M=\Lambda^\Gamma,\qquad V=\sum_{T\in\Gamma}(T-1)\Lambda_{\QQ},\qquad
 \dim V+\dim R\le 2c .
\]
In particular $\rk\Lambda^M\ge2$ for $c=2$. The group $\Gamma$ acts trivially on $R$ and on $\Lambda_{\QQ}/V$, and $M-1$ is invertible on $V/R$.
At either centre write $H$ for the rational sum of the primary parts of $M$ other than the one for eigenvalue one. Thus $V=R\oplus H$, and any lift commuting with $M$ preserves $H$. On every primary part the nilpotent logarithm squares to zero.
\subsubsection*{The nodal tangency test}
Let $D=(s=0)$ be a nodal plane in an affine chart. Write $e$ for the primitive pinched cycle. On the ordinary locus of $D$ the ambient covector $\alpha_e$ is $A\,ds$ with $A\ne0$. Indeed in a rational symplectic basis adapted to the monodromy and starting with $e$, the three $A$-periods are a holomorphic coframe by Section~\ref{sec:heights}. The dual period is a nonzero multiple of $\log(s)\alpha_e$ plus a holomorphic form. The residue of its exterior derivative gives $ds\wedge\alpha_e=0$ on $D$.
By Lemma~\ref{geo:angle}(a), $A^{-2}\in H^0(D,\cO_D(2))$ is nonzero, and its odd multiplicity components form the branch divisor of the sign character.
If this sign is trivial, $A^{-2}$ is a square and $\alpha_e|_D=ds/l$ up to scale for a linear form $l$ on $D$. At a general point of $C=(l=0)$ some other discriminant branch has tangent direction $D$ in a general normal plane. Otherwise near $q=s/l=0$ the only strict transform is $D$. Both meridians of the normal crossings $r=q=0$, with $r=l$, fix $e$ by the trivial sign and the nodal monodromy. For $r\ne0$ the period extends across $q=0$ by the invariant-cycle comparison. Its coefficient of $ds$ is $r^{-1}\alpha_e(\partial_q)$. At general $q$ this is $O(|r|^{-1+\epsilon}L_r^N)$ by \eqref{eq:all-radonhigher-R}. The negative Laurent coefficients in $r$ vanish there, hence also at $q=0$ by holomorphy in $q$. This contradicts the pole $1/r$ at $q=0$. In particular $e\notin R$ at this line, since $R$ is pointwise fixed.
\subsubsection*{Jordan layers and duality}
In the local transvection and lasso formulas we put the vanishing vector in the second argument of the alternating form. Equivalently, in these formulas $\lambda$ is the transpose of the form in Lemma~\ref{per:models}, so $\lambda$ is negative on a positively oriented period basis. This sign convention preserves the dual lattice and all divisibilities.

For a prime $p$, put
\displaybox{F_k=\im\big(\Lambda\cap p^k\Lambda^\vee \longrightarrow\Lambda/p\Lambda\big),\qquad
G_k=F_k/F_{k+1}.}
The form $p^{-k}\lambda\bmod p$ on $G_k$ is nondegenerate by the elementary divisor decomposition. More explicitly, if a symplectic pair has elementary divisor of valuation $d'$, its two basis vectors occur in $F_k$ exactly for $d'\ge k$. Only pairs with $d'=k$ survive in $G_k$. In computing the form one takes representatives in $\Lambda\cap p^k\Lambda^\vee$. A change by $p\Lambda$ pairs with such representatives in $p^{k+1}\ZZ$. A node of valuation $k=v_p(g)$ acts trivially on all other quotients and on $G_k$ acts by a transvection if the projection of its axis $e$ is nonzero. For $k=0$, this projection is nonzero by exact divisibility. Indeed write $g=p^k g_0$ with $p\nmid g_0$. On a layer $G_i$ with $i<k$ the output direction lies in $F_{i+1}$, and for $i>k$ the transvection coefficient lies in $p\ZZ_p$. On $G_k$ the coefficient is $g_0^{-1}$ times the reduced pairing with the axis. At the largest moving valuation $k>0$, a zero projection gives $\lambda(e,e')\in p^{k+1}\ZZ$ for all nodal axes $e'$ of valuation $k$. The corresponding transvections fix $e/p\bmod\Lambda$ and those of lower valuation do so by divisibility. At an additive point take $f=(T-1)e$ with $e,f$ of divisibilities $g,s=\delta g$. We have
\displaybox{Te=e+f,\qquad Tf=-\delta e+(1-\delta)f,\qquad\lambda(e,f)=\delta g.}
At a node positive monodromy sends $x$ to $x+\lambda(x,e)e/g$, since the period ratio increases by one. At an additive component with meridian of order $h$, write $z(a)$ for the coefficient of $t^{-1/h}dt$ in a moving period. By the limiting elliptic polarization,
\displaybox{\lambda(a,b)=-\kappa\operatorname{Im}(\overline{z(a)}z(b)),\qquad
z(Ta)=\exp(-2\pi i/h)z(a),\qquad \kappa>0.}
Thus $\lambda(e,Te)>0$. For $v=e,f$ put $U_v(x)=x+\lambda(x,v)v/\operatorname{div}_{\lambda}(v)$. Then $T=U_f U_e$, since the two sides agree on $e,f$ and fix $E^\perp$ pointwise. If $p\nmid\delta$, the moving plane splits over $\ZZ_p$, hence acts only on the layer of its valuation. For $p\mid\delta$ the two adjacent layers have at most transvections with the corresponding projected axes. On $K$ the image of $T-1$ is generated by $e/g,f/s$, with the second generator omitted at a node. Thus $v_p(s)\le k_0$ implies trivial action on $p^{k_0}K_p$ for the $p$-primary part $K_p$.

For the lower bounds on valuations replace $\Lambda$ by $\Lambda^\vee\subset\Lambda_{\QQ}$, endowed with $c\lambda$ of type $(1,c/a,c)$. The moving images are saturated since $T^{-t}-1=-T^{-t}(T-1)^t$ has the same Smith factors as $T-1$. The primitive nodal vector is now $e/g$ of weight $c/g$. In the additive case the projected original lattice is $(T-1)^{-1}E$, where $E=(T-1)\Lambda$. Its dual in the plane is $(T-1)E/(\delta g)$ by symplectic adjunction and $T$-stability. It has shortest vector $f/(\delta g)$ with adjacent vector $-Te/g$ by $(T-1)^2=-\delta T$. Thus the weights become $c/(\delta g),c/g$. All period and angular arguments apply to these rational cycles by clearing denominators. The Hodge metric changes only by a constant and the parabolic form retains its definiteness. There is no nonzero fixed torsion in $\Lambda_{\QQ}/\Lambda^\vee$, since a fixed character annihilates the moving images, which generate $\Lambda$.
\subsubsection*{Radial torsion and lifts of the angular action}
Use $V=R\oplus H$ as above. Every lift commuting with $M$ preserves $H$. Set $\Lambda_H=\Lambda\cap H$ and
\displaybox{A=\ker\big(M-1\colon H/\Lambda_H\longrightarrow H/\Lambda_H\big).}
Then $|A|=|\det(1-M|_H)|$. At a line $\dim H\le4$, with $\dim H\le2$ if $R\ne0$. Since $\Phi_{p^a}(1)=p$ and $\Phi_n(1)=1$ for $n>1$ not a prime power, the orders of $A_2,A_3$ are at most $16,9$, respectively, and at most $4,3$ if $\dim H=2$. At a point $|A_2|\le64$. Equality at $16$ or $64$ in dimensions four or six requires all eigenvalues $-1$. Then $(M+1)^2=0$ by weight-one monodromy. On $A$, $M$ acts as the identity, so this gives $4A=0$.

For $u\in V$ fixed by $M$ modulo $\Lambda$, write $u_H$ for its projection along $R$. Then $(M-1)u_H\in\Lambda_H$, so $u_H\bmod\Lambda_H\in A$. For each angular lift $P$ commuting with $M$ we have $(P-1)u=(P-1)u_H$, since $R$ is fixed pointwise. If the difference is $p$-primary modulo $\Lambda$, all other primary parts of $u_H\bmod\Lambda_H$ are fixed under $P$, by the injection $H/\Lambda_H\hookrightarrow\Lambda_{\QQ}/\Lambda$.

Suppose a representation on an integral quotient, torsion subgroup or layer is trivial on the meridians of all components except certain planes. It factors through the complement of those planes by killing the other meridians and their conjugates. At a line or point the resulting arrangement is central. Its angular generators admit lifts commuting with $M$ on the full integral local system. Indeed the oriented fibre of the boundary circle bundle of the exceptional divisor off the full tangent cone is central. Take compact angular paths there, using a general affine line in the exceptional plane at a point. A loop around a generic direction of the tangent cone may enclose a cluster of several punctures. In the representation under consideration its action is a single plane meridian or the identity, since at most one plane has any specified direction. For the product relation, restrict the tautological line bundle on the exceptional divisor to a general projective line of directions. Its degree is $-1$, so positive affine lifts of the meridians of the omitted directions have product the positive radial loop. Equivalently one can take a small parallel displacement of a transverse line and encircle all its clusters. On the representation factoring through the planes these lifts generate the local image, by the general line theorem for the linear arrangement. No generation assertion on the original local system is needed when other branches are present.

For a plane $D$, move the paths into its cluster and near $D$ itself. The radial action on the detected moving vectors is the normal meridian times angular transport with zero normal winding, by comparing a constant normal displacement to one proportional to the radius. This comparison takes place in the linear complement, so permits a discarded nonlinear branch tangent to $D$. At a point the angular transport is around a general radial circle in $D$.

To test global fixedness, displace a general line in $D$ to a nearby general line. Besides its new intersection with $D$, the punctures cluster near the original intersections. Paths to these clusters can be taken near $D$ and carry the designated vector to its local axis up to angular transport. More precisely, outside disjoint discs about the finitely many intersection points, the displaced paths retract into a punctured normal tube of the ordinary locus of $D$. Inside each disc, generators may be chosen in the corresponding local complement. Thus if every such local group and the meridian of $D$ fix the vector, so does the full monodromy group by the general line theorem.
\subsection{Fixed fourfolds over a plane}
By Lemma~\ref{lem:stein-fixed-six}, every fourfold component over a plane is irreducible holomorphic symplectic.

\begin{lemma}\label{lem:order-fixed-six}
Let $\tau\ne1$ be a finite symplectic automorphism of a projective irreducible holomorphic symplectic sixfold $X$. If $X^\tau$ has an irreducible holomorphic symplectic fourfold component $F$, then $\tau$ has order two.
\end{lemma}
\begin{proof}
Suppose $n=\ord(\tau)\ge3$. The derivative on the normal bundle is faithful by finite linearization, with eigenvalues $\zeta,\zeta^{-1}$ primitive of order $n$. Replacing $\tau$ by a generator of the same group, take $\zeta=\exp(2\pi i/n)$ and put $A=2-\zeta-\zeta^{-1}\le3$. Write $N_{F/X}=M\oplus M^{-1}$, with $M$ an eigenline, and $m=c_1(M)$.

Take an invariant ample class $\omega$ and its Ricci-flat representative. The normal connection is hyperholomorphic, and preserves the eigenlines since $\tau$ is an isometry fixing $F$ pointwise. They have slope zero. If $m=0$, their Hermitian--Einstein connections would be flat, contradicting Lemma~\ref{lem:flat-normal-six}. Thus $m\ne0$, $q_F(m,\omega|_F)=0$ and $q_F(m)<0$ by the signature of $q_F$.
Put
\displaybox{x=\frac13\int_F m^4,\qquad y=-\frac1{12}\int_F c_2(F)m^2.}
By Section~\ref{sec:base4}, $F$ has $\mathrm{K3}^{[2]}$-type or $\mathrm{Kum}^{[2]}$-type. In both deformation types $q_F$ in the standard normalization is integral and even. Write $q_F(m)=-2a$ for $a\in\ZZ_{>0}$. The standard Riemann--Roch polynomials in the variable $q_F/2$ are $\binom{z+3}{2}$ and $3\binom{z+2}{2}$ for the Hilbert square and generalized Kummer fourfold, respectively. Comparing $\chi(M^j)=3+j^4 x/8-j^2 y/2$ at $z=-aj^2$, using the term $j^2\int_Fc_2(F)m^2/24$ in Riemann--Roch, gives
\displaybox{(x,y)=(4a^2,5a)\quad\text{or}\quad (x,y)=(12a^2,9a),}
respectively.

The holomorphic Lefschetz number for $\cO_X$ is four. To compute the contribution of $F$, write
$h(m)=(2-\zeta e^m-\zeta^{-1}e^{-m})^{-1}$.
Then $h(0)=1/A$, $h''(0)=A^{-1}-6A^{-2}$, and $h^{(4)}(0)=A^{-1}-30A^{-2}+120A^{-3}$. All other components have nonnegative contributions by Lemma~\ref{lem:positive-contributions}. The coefficients of $1,y,x$ below decrease for $0<A\le3$. Thus
\displaybox{4\ge\int_F\operatorname{td}_F h(m)
=\frac1A\left[3+\left(\frac6A-1\right)\frac y2+
\left(1-\frac{30}A+\frac{120}{A^2}\right)\frac x8\right]
\ge 1+\frac y6+\frac{13x}{72}.}
The second pair already gives $1+9/6+13\cdot12/72>4$. In the first pair $a\ge2$ gives $1+10/6+13\cdot16/72>4$. Hence $F$ has Hilbert square type and $q_F(m)=-2$. This contradicts $q_F(m,\omega|_F)=0$, since $\omega|_F$ is ample. See \cite[Theorem~5.1]{DM19}.
\end{proof}

\subsubsection*{Stabilizers at a node and at type IV/3}
At a node the primitive moving cycle $e$ continues the loop of the torus $\CC^*$ in the smooth central group by Lemma~\ref{lem:height-hodge}. For $m>1$ its fraction $e/m$ therefore specializes to a root of unity in that torus. The torus fixes both sections of the ruled normalization pointwise. If $e/m\bmod\Lambda$ is globally invariant and the component is a plane, the fixed locus contains the family of singular strata, of dimension $2+2=4$. It is proper and symplectic, hence has a fourfold component over the plane. Lemmas~\ref{lem:stein-fixed-six} and~\ref{lem:order-fixed-six} give $m=2$.

At a plane of type $\mathrm{IV}/3$, take $E=(T-1)\Lambda$ and $f=(T-1)e$ as in Subsection~\ref{sec:edges-sub1}. Since $(T-1)^2=-3T$ on $E$, the class $f/3$ generates $(T-1)^{-1}E/E$. Indeed $(T-1)f/3=-Te$ and $f$ is primitive, so its class has order three, equal to $|\det(T-1)|$. This is exactly the moving projection of the cyclic deck group of the degree-three cover in Subsection~\ref{sec:heights-sub2}. The specialization there shows that translation by $f/3$ fixes the singular stratum pointwise. Thus $f/3\bmod\Lambda$ cannot be globally invariant. Otherwise its translation fixes a fourfold over the plane, contradicting Lemma~\ref{lem:order-fixed-six}.
\subsection{Angular Hodge metrics}\label{sec:edges-sub3}
First suppose that the radial monodromy $M$ has finite order $m$. Work at a general point of the exceptional divisor over a point or a line, suppressing the tangent direction of the line. For the coordinates normal to the centre write $x=r(1,q)$, where $q$ has one or two coordinates. Fix a flat marking on a small angular open. By \eqref{eq:all-radonhigher-R}, the pulled-back period forms extend holomorphically on the cover $u^m=r$. Indeed their coefficients along $du$ are $o(|u|^{-1})$, and the other coefficients have at most logarithmic growth. The extension is joint in the angular and tangential parameters. Indeed the negative Laurent coefficients in $u$ are holomorphic in these parameters and vanish on general radial discs. At fixed tangential coordinates the primitives have constant value on $u=0$, by the estimate in the angular directions. Subtract this value. The normalized primitives are equivariant under the cyclic cover, since a difference with zero derivative and zero initial value vanishes. Thus the first possible terms in each $M$-eigenspace have expansion $r^\alpha(F_\alpha(q)+O(r))$ with $\alpha\in\{1/m,\ldots,1\}$, where $\alpha=1$ corresponds to eigenvalue one. Set
\displaybox{J_\alpha(q)=d_x\big(r^\alpha F_\alpha(q)\big)|_{r=1}.}
The derivatives of the primitive, evaluated on base tangent vectors, belong to the holomorphic Hodge subspace of the flat complex dual. This subspace has a polarized limit on the cover. In bounded Siegel coordinates the period map extends holomorphically, and a supporting linear functional at a putative boundary value would contradict the maximum principle. Continuation around an angular loop acts by the product of meridians having that direction, and commutes with $M$.
\subsubsection*{A lower metric bound and the first derivatives}
Write $\|\cdot\|$ for the Hodge norm on the tangent bundle of the smooth base and $\|\cdot\|_*$ for its dual. For a holomorphic section $\xi$ of any exterior power of the cotangent bundle, $\log\|\xi\|_*^2$ is plurisubharmonic. Indeed in normalized $A$-period coordinates the tangent metric is, up to a constant, $Y=\Im\tau$ for the holomorphic period matrix $\tau$. For a constant coordinate vector $v$,
\[
 -\partial_{\bar v}(Y^{-1}\partial_vY)
 =Y^{-1}(\partial_vY)^*Y^{-1}\partial_vY
\]
is semipositive for $Y$. Griffiths semipositivity passes to exterior powers by the induced curvature formula, giving the assertion for their duals. We use the upper extension comparison of Lemma~\ref{lem:height-hodge} at general divisorial points. The logarithm is locally bounded above at generic divisorial points. Indeed on the good reduction cover at a finite-order meridian the dual frame of Lemma~\ref{lem:height-hodge} is obtained from a smooth frame by multiplying its first member by the cover parameter. Its norm is therefore bounded. At a nodal point the imaginary part of the normalized period matrix is bounded below, since the pinched entry tends to positive infinity and the nonpinched block is positive definite. The same bounds hold on exterior powers. By removability for locally bounded above plurisubharmonic functions the logarithm extends across the ordinary divisors. Near the remaining analytic set of codimension at least two, take a small disc through the point meeting that set only at its centre. General parallel translates miss the set and have uniformly bounded boundary values. The maximum principle and the submean inequality give local upper bounds, hence extension there as well. This gives a uniform lower metric bound on each relatively compact subchart. Explicitly, if $\|dx_i\|_*\le C$ on a chart of dimension three, then $\sum_i|dx_i(w)|^2\le3C^2\|w\|^2$ on the smooth locus.

Let $L_\alpha(q)$ be the $\alpha$-eigenspace of the limiting holomorphic Hodge subspace on the cover of degree $m$, and choose constant projections $P_\alpha$ from the respective ambient eigenspaces, restricting to isomorphisms on $L_\alpha$ at a general angle. Together they give uniformly nonsingular coordinates on the nearby Hodge subspaces. At a point the projected derivative has row blocks $r^{\alpha-1}(P_\alpha J_\alpha+O(r))$, by differentiating the expansions using $x=r(1,q)$. The matrix with row blocks $P_\alpha J_\alpha$ is invertible. Indeed along a common kernel vector every projected period block would be $O(|r|^\alpha)$, since the next exponent in that block is at least $\alpha+1$. This contradicts the lower metric bound. In increasing order of exponents we obtain
\displaybox{J_\alpha\left(\bigcap_{\gamma<\alpha}\ker J_\gamma\right)=L_\alpha.}
For a vector killed by the earlier $J_\gamma$, divide the derivative by $r^{\alpha-1}$. The earlier blocks are then $O(|r|^{1+\gamma-\alpha})$, the later ones tend to zero, and the limit belongs to $L_\alpha$. Since $P_\alpha$ is injective there, imposing $P_\alpha J_\alpha=0$ on this kernel is equivalent to imposing $J_\alpha=0$. Induction and invertibility of the stacked projected rows give surjectivity at each step, including when $L_\alpha=0$.

At a line with a nontrivial rank-four block, use the two transverse directions. The invariant tangent direction maps isomorphically to the limiting fixed holomorphic line by the period rank argument. In each moving row, after extracting $r^{\alpha-1}$, the tangent column is $O(r)$ by differentiating the primitive along the line. After the moving row factors are removed, the leading full matrix is block triangular with nonzero fixed diagonal entry. Its transverse block is invertible by the same common kernel argument, applied to the full matrix. Thus the inverse column dual to the fixed row projects to $O(r)$ in the normal plane and does not affect the estimates for exterior covectors in normal coordinates.

Let $\beta$ be the largest exponent in the limiting holomorphic subspace under consideration, of multiplicity $k$. The inverse matrix has columns of scales $r^{1-\alpha}$. After division by $r^{1-\beta}$, the $k$ columns dual to the $\beta$-rows survive, spanning the holomorphic $k$-plane
\displaybox{V(q)=\bigcap_{\alpha<\beta}\ker J_\alpha(q).}
The limiting metric on the projected target is nonsingular and orthogonal between distinct eigenspaces.
\subsubsection*{Angular bounds and a constancy test}
Let $\xi$ be a constant exterior covector of degree $k$. At $x=r(1,q)$ consider the function
$\log\|\xi\|_*^2-k(1-\beta)\log|r|^2$.
For each fixed $r\ne0$ this function is plurisubharmonic in $q$. Its limit is the logarithm of the squared norm of $\xi|_{V(q)}$ in the induced metric. The convergence of the normalized squared norms is locally uniform at ordinary angles. Writing $h_r=|r|^{-2k(1-\beta)}\|\xi\|_*^2$, the functions $\log(h_r+\epsilon)$ are plurisubharmonic and converge locally uniformly for each $\epsilon>0$. Decreasing $\epsilon$ to zero gives the limiting plurisubharmonic logarithm, allowing the value $-\infty$. For a transverse disc through a general omitted direction the boundary gives a uniform upper bound by compactness, hence also the interior by the maximum principle. Thus the logarithm extends across divisors and then across higher codimension. Changing the homogeneous representative of an angle by a factor $b$ multiplies the limiting squared norm by $|b|^{2k(1-\beta)}$, since the radial parameter changes by $b^{-1}$. Put $d_0=k(1-\beta)$ and denote the limiting logarithm in the homogeneous chart $x$ by $u_x$. On a projective line of directions where it is not identically $-\infty$, $u_x-d_0\log|x|^2$ is a global distribution. With $dd^c=(i/2\pi)\partial\bar\partial$ we obtain
\[
 dd^c u_x\ge0,\qquad \int_{\PP^1}dd^c u_x=d_0\int_{\PP^1}\omega_{\rm FS}=d_0.
\]
Here $dd^c\log|z|^2$ is unit mass at zero on a disc.

Consequently $V(q)$ is constant if $k(1-\beta)<1$. Indeed, if the plane varied, one could choose $\xi$ annihilating the Plücker line at an ordinary point but not identically. On a general projective line through that point the logarithm would have order at least one, exceeding its total curvature degree.

If the largest block is constant in flat coordinates with finite angular action, the corresponding inverse columns $K(q)$ are intrinsic. In fact
\[
 K(q)\colon L_\beta\longrightarrow V(q),\qquad
 K(q)=\big(J_\beta(q)|_{V(q)}\big)^{-1}.
\]
Thus they are holomorphic with finite monodromy, of homogeneous degree $1-\beta$. They are bounded in a flat unitary frame by the same maximum principle in degree one. Every nonzero maximal minor has scalar finite monodromy and homogeneous degree $k(1-\beta)$, with no poles after finite cover. To count its zeros, raise it to a common power clearing the determinant character and the denominator of the degree. The result on a general projective line is a holomorphic section of that integral degree, and division by the power recovers the fractional orders. At an angular divisor with nontrivial action reducing to a transvection modulo the ramified Eisenstein prime, the order of each such minor is at least $1/3$ when the eigenvalues have order dividing three. A constant unitary diagonalization gives order at least $1/3$ for each nontrivial column, and at least one column is nontrivial. Reduction preserves the order of any root of unity of order prime to three. In dimensions two or three the eigenvalues of a finite matrix over $\QQ(\zeta_3)$ reducing to a unipotent have $3$-power order. In dimension two this implies the stated hypothesis. In dimension three primitive ninth roots can occur but their three conjugates over $\QQ(\zeta_3)$ give total fractional order at least $(1+4+7)/9>1$, including for the inverse action. Restricting to a general projective line bounds the sum of these orders by $k(1-\beta)$.
\subsubsection*{Logarithmic coordinates}
Choose $m$ such that $M^m$ is unipotent, put $u^m=r$ and $N=\log(M^m)$. Since $N^2=0$, $\im N$ is isotropic and $\ker N=(\im N)^\perp$. Choose a rational symplectic basis whose first $b=\rk N$ cycles in the $A$-half span $\im N$. Thus continuation around $u=0$ adds a real symmetric matrix $\diag(Q,0)$ to the normalized period matrix $\tau$, with $Q$ nonsingular. We have
\[
 \tau=\frac{\log u}{2\pi i}\diag(Q,0)+\tau_0(u,q),
 \qquad Q>0,\qquad \Im(\tau_0)_{22}(0,q)>0 ,
\]
where the second block corresponds to $\ker N/\im N$ and $\tau_0$ is holomorphic. Indeed, on each radial disc the untwisted filtration extends by \cite[Theorem~4.9]{Sch73}. Its limit lies in the chart of graphs over the $A$-coordinates since a sufficiently large imaginary nilpotent translate is polarized and translation preserves the $A$-projection. Positivity on those translates gives both inequalities. The negative Laurent coefficients of the single-valued matrix $\tau_0$ vanish fibrewise, hence the extension is joint in the parameters.

Put $\ell_r=\log(1/|r|)$ and $D_r=\diag(\sqrt{\ell_r}\,I_b,I_{3-b})$. Then
\[
 D_r^{-1}(\Im\tau)D_r^{-1}
 \longrightarrow \diag\big(Q/(2\pi m),\Im(\tau_0)_{22}(0,q)\big)
\]
locally uniformly at ordinary angles. The first block is independent of $q$. The action on $\im N$ of the integral angular lifts commuting with $M$ is finite, since it preserves a lattice and the definite monodromy pairing induced by $\lambda$ and $N$.

Choose a basis of eigenvectors of $M$ on $\im N$ and complete it by eigenvectors in $\ker N$ whose periods give coordinates on the limiting pure Hodge subspace. Such lifts exist since $M^m=1$ on $\ker N$. Locally the change from the $A$-periods to these retained periods has the form
\[
 C(u,q)=\begin{pmatrix}C_{11}&0\\ C_{21}(u,q)&C_{22}(u,q)\end{pmatrix}.
\]
Indeed the pure cycles involve only $A$-cycles and the last $3-b$ members of the $B$-half. Thus $C$ extends holomorphically, $C_{11}$ is constant and $C_{22}(0,q)$ is invertible after shrinking the angular open. Since $D_r C D_r^{-1}\to\diag(C_{11},C_{22}(0,q))$, the metric $G_r$ in the scaled retained coordinates again has a positive block diagonal limit, constant on the toric block.

At a point write $a_i\in(0,1]$ for the exponents of the retained periods and $t_i=1$ on the toric rows, $t_i=0$ otherwise. As these periods have finite radial monodromy, \eqref{eq:all-radonhigher-R} and the same expansion of their primitives give the derivative matrix $\diag(r^{a_i-1})(J(q)+O(r))$. A vector in $\ker J$ has norm $O(|r|^{\min a_i}\sqrt{\ell_r})$ and hence vanishes. For a constant covector $\xi$ put
\[
 P_r(\xi)=\xi(J(q)+O(r))^{-1}
 \diag\big(r^{1-a_i}\ell_r^{-t_i/2}\big),
 \qquad
 \|\xi\|_*^2=P_r(\xi)G_r^{-1}P_r(\xi)^* .
\]
At a line with four moving dimensions the same formula applies with the fixed row of exponent one. Its inverse column has normal projection $O(r)$ as above.

In decreasing order of $a_i$, a pure column precedes a toric column in a tie. If the largest scale occurs in $k$ columns of common exponent $a$ and common $t_i=t$, normalize the squared exterior norm by $|r|^{-2k(1-a)}\ell_r^{kt}$. Its limit is the squared norm on their leading exterior product. The maximum principle and the degree bound above apply unchanged since $\ell_r$ is constant on each angular disc and $\ell_{cr}/\ell_r\to1$ for each $c\ne0$.

If the first column is alone at its scale, its line is constant by $1-a_1<1$. For constant covectors annihilating it the contribution of this column to $P_r(\xi)$ divided by the next scale is
$O(|r|^{1-a_1+a_2}\ell_r^{(t_2-t_1)/2})=o(1)$.
Thus the same limits and bounds apply to the next columns modulo that line, also when $a_1=a_2$. They follow from the intrinsic dual norms, so the limiting subspaces are independent of the local choice of pure coordinates.

\subsection{The additive angular divisor and the lasso pairing}\label{sec:edges-sub4}
Let $D=(t=0)$ be an additive plane with moving plane $E$ and meridian $T$ of order $h=6,4,3$, respectively. The angular monodromy on $E$ centralizes $T$, so its order divides $m=6,4,6$, respectively. Write $c(z)t^{-1/h}dt$ for the leading term of a nonzero moving period, with $z$ the tangential coordinates. By Lemma~\ref{geo:angle}(b),
\[
c^{-m}\in H^0(D,\cO_D(m(1-1/h))),\qquad
m(1-1/h)=5,3,4
\]
in the three respective cases. A meridian about a curve of vanishing order $j$ acts by $P_0^j$, where $P_0$ has character $\exp(-2\pi i/m)$ on the period. Thus $P_0=T$ in types II and III/2, and $P_0=-T^{-1}$ in type IV/3, with $P_0^2=T$ in the last case. In type IV/3 the sign on either nonzero residue axis is $(-1)^j$.

In a general plane slice displace the line cut out by $D$, keeping the new intersection $z$ with $D$ fixed at an ordinary point. Loops around the clusters of remaining punctures based near $z$ act on $E$ by angular transports $P$ with zero additional normal winding. Their product is $T^{-1}$ by the relation on the punctured line. In particular one is nontrivial.

Let $P$ denote the monodromy of a loop from $z$ around one cluster and back. For a coefficient $e\in E$, Lemma~\ref{ang:lasso} gives a class $v(e)\in W\cap L$. Indeed $(P^{-1}-1)e\in E=(T-1)\Lambda$, so the cap is integral.
For the signed intersection pairing, order the punctures of the selected cluster first and place $D$ next. We use the sign of the triangular formula for which a tangent arc has positive square. Put $P_i=T_1\cdots T_{i-1}$, so that $P$ is the product over the cluster. In the presentation of Section~\ref{sec:parabolic}, the entries of the loop based at $z$ with coefficient $e$ are $x_i=P_i(T_i-1)e$, $x_D=(1-P)e$,
and zero elsewhere. In fact the first entries sum to $(P-1)e$, and $P$ preserves $E$ and commutes on it with $T$, the meridian of $D$. The cap at $D$ is integral since $(P^{-1}-1)e\in E=(T-1)\Lambda$. As $\sum_{j<i}x_j=(P_i-1)e$ on the cluster, its contribution to the triangular formula \eqref{eq:parabolic-2} telescopes to $\lambda(e,Pe)$. The strict triangle at $D$ vanishes. Thus the square is
\displaybox{\lambda(e,Pe)+B_D\big((P^{-1}-1)e,(P^{-1}-1)e\big),\qquad B_D(v,w)=\lambda\big((T-1)^{-1}v,w\big).}
For a shortest $e$, write the square as $Cg$. On $E$ we have $(T-1)^{-1}=(T^{-1}-1)/\delta$, so $B_D(v,v)=\lambda(v,Tv)/\delta$. Write $\phi=2\pi j/m$. Since $P=P_0^j$ acts on the period by $\exp(-i\phi)$, the two summands divided by $g$ are $\delta\sin(\phi)/\sin(2\pi/h)$ and $2-2\cos(\phi)$. This gives
\displaybox{\begin{array}{c|rrrrrr}
j&0&1&2&3&4&5\\ \hline
\mathrm{II}&0&2&4&4&2&0\\
\mathrm{III}/2&0&4&4&0& &\\
\mathrm{IV}/3&0&4&6&4&0&-2
\end{array}}
Here $\lambda(e,Te)=\delta g$ and $B_D(e,e)=g$ by the sign convention of Subsection~\ref{sec:edges-sub1}. For the lasso comparisons assume that a nonlinear component occurs. The same pairing on a nonlinear tangent arc of weight $y$ gives $2y>0$, so definiteness of $W$ excludes the negative entry of the table. Replacing $e$ by $f=(T-1)e$ gives square $C\delta g$, since $T-1$ multiplies the invariant quadratic form by $\delta$. The resulting lasso of weight $b=g$ or $\delta g$ pairs with every transported nonlinear tangent arc of weight $y$ in $\operatorname{lcm}(b,y)\ZZ$. Their endpoints are disjoint, so one counts interior crossings and uses the two divisibilities of the transported coefficients. For $C>0$, Cauchy--Schwarz and the spanning property of each nonlinear orbit give
\displaybox{\operatorname{lcm}(b,y)^2\le 2Cby,\qquad
\rho(b,y)=\frac{by}{\gcd(b,y)^2}\le2C}
and the same bound with $C=4$ holds at a nodal plane with nontrivial sign by Section~\ref{sec:radon}. If equality holds, divide the lassos by $\sqrt{Cb}$ and multiply the nonlinear arcs by $\sqrt{Cb}/\operatorname{lcm}(b,y)$. Both families consist of unit vectors with integral pairings between families. Since the arcs span, each lasso agrees up to sign with some arc, so the lassos pair integrally with one another as well.

For $C>0$ let $v(a)$ denote the lasso carrying $a\in E$. Then
\[
 (v(e),v(e))=(v(Te),v(Te))=Cg,\qquad
 (v(e),v(Te))=Cg\cos(2\pi/h).
\] In fact both summands of the square are invariant under $T$, so their sum is a scalar multiple of the Euclidean norm squared for the period coordinate. The same holds for $f,Tf$. At type II the lasso carrying $e$ pairs in $g\ZZ$ with the entire parabolic lattice. In the triangular formula the inverse lifts on the cluster are transports of $e$ and the lift at $D$ belongs to $E$, since $T-1$ is unimodular there. All lifts and entries therefore have the required divisibility.
\subsection{No weight has a prime factor at least five}\label{sec:edges-sub5}
Assume some nonlinear component occurs. Fix a prime $p\ge5$. By the nonlinear ratio bound $\rho\le4$ of Section~\ref{sec:parabolic}, all nonlinear formal weights have a common $p$-adic valuation $k_0$. On the Jordan layer $G_k$ with $k\ne k_0$, every active meridian belongs to a plane. Here active means acting nontrivially on $G_k$.
\subsubsection*{Additive planes}
Suppose a plane $D$ of additive type is active. Its moving lattice splits over $\ZZ_p$ and projects to a nondegenerate plane in $G_k$. None of its angular transports $P_i$ from Subsection~\ref{sec:edges-sub4} can equal $T^{-1}$. Indeed at the corresponding intersection line the radial meridian $M$ acts on this plane by $TP_i$, by comparison in the active arrangement as in Subsection~\ref{sec:edges-sub1}. Thus $P_i=T^{-1}$ would make $M$ fix the plane, while an angular lift commuting with $M$ acts there by $T$. Every simple constituent of this plane for these two operators is nonconstant since $T-1$ is invertible on it modulo $p$. By Proposition~\ref{geo:movrank} and the filtration obtained by intersecting $R\subset V$ with $\Lambda$, the constituents occur modulo $p$ in
$\Lambda'=(V\cap\Lambda)/(R\cap\Lambda)$. Indeed both outer quotients of the saturated flag are trivial representations, and reduction preserves the flag. The two commuting operators here are $M$ and the angular lift of the meridian of $D$. The Jordan layer is a subquotient of the same reduction, so the assertion follows from Jordan--Hölder.
The eigenvalue one must therefore occur on the reduction of $M|_H$, although it is absent over $\QQ$. By the values of the cyclotomic polynomials at one, $M|_H$ has a factor $\Phi_{p^j}$ with $j\ge1$. Since $\dim H\le4$, necessarily $p=5$ and the characteristic polynomial is $\Phi_5$. A lattice-preserving symplectic operator on $H$ commuting with $M$ acts by an integral unit of $\QQ(\zeta_5)$ of relative norm one, as the symplectic adjoint acts by conjugation. By Kronecker it has order dividing ten. Its reduction cannot have the required eigenvalue of order three, four or six.

Since $\prod P_i=T^{-1}$, the table in Subsection~\ref{sec:edges-sub4} now gives a positive lasso. For III/2 and IV/3 both $\rho(g,y)$ and $\rho(\delta g,y)$ are divisible by $p$ for any nonlinear weight $y$, and their ratio is $\delta$ or $1/\delta$. Their maximum is at least $p\delta>2C$, impossible. At II, $C=2$ gives $\rho(g,y)\le4$, impossible. For $C=4$ we have $\rho(g,y)\le8$, leaving only $5,7$.

Divide the parabolic form by $y$. The transported arcs of weight $y$ have square two and pair integrally by endpoint divisibility, hence generate an orthogonal sum of simply laced root lattices. In its dual the two lassos carrying $e,Te$, multiplied by $\gcd(g,y)/g$, have square $4/\rho(g,y)$ and mutual angle $\pi/3$. The normalization follows from $(4g/y)(\gcd(g,y)/g)^2=4/\rho(g,y)$ and the crossing divisibility. By the inverse Cartan matrices the only possibility is $4/5$ on an $A_4$ factor. Indeed the minimum on $A_n^\vee$ is $n/(n+1)$, and each nonzero vector of square below one is a signed first fundamental weight up to the Weyl group. For types $D,E$ the minimum is at least one. Two such $A_4$ weights pair to $0,\pm1/5,\pm4/5$, never $2/5$.
\subsubsection*{Two sign lines and a point}
Only nodal planes remain active. Suppose the projected vanishing vector $e$ of one such plane $D$ has nontrivial sign. The sign around any curve on $D$ outside the other active planes is trivial, since in the active complement the local loop is a power of the meridian of $D$ and the two signs are distinct modulo $p$. Thus the branch of the quadratic of Subsection~\ref{sec:edges-sub1} consists of two distinct lines $C_1,C_2$.

At $o=C_1\cap C_2$ the radial element $M$ fixes $e$ on $G_k$. Indeed the angular scaling on $D$ winds once around both sign lines and the normal winding fixes $e$. Some local transvection moves $e$, since a loop on $D$ around $C_1$ near $o$ changes its sign. By Subsection~\ref{sec:edges-sub1} take the angular lifts of this transvection and that of $D$ commuting with $M$. Their axes pair nontrivially, so the two transvections act irreducibly and do not commute on the span of the axes. Since $M$ fixes $e$ and commutes with both, it fixes that span.

As above, this simple constituent occurs in $\Lambda'/p\Lambda'$, now of dimension at most six. The generalized eigenvalue-one part comes from the factors $\Phi_{p^j}$. For $p\ge5$ at most one such factor occurs and its multiplicity is one. The corresponding summand splits over $\ZZ_p$ since the remaining factors reduce to polynomials prime to it. Its rational centralizer on that summand is the field $\QQ_p[M]$ by irreducibility of $\Phi_{p^j}$ over $\QQ_p$. Consequently the two integral lifts commute there before reduction, hence also on the indicated constituent. This contradicts the two transvections.
\subsubsection*{Trivial signs and the extremal valuations}
At every intersection line of $D$ the radial element fixes its axis vector $e$ by triviality of sign. If an angular transvection moved $e$, its axis and $e$ would again give a noncommuting pair on a nonconstant simple constituent fixed by $M$. The same centralizer argument applies since $\dim H\le4$. Thus each active axis is fixed globally by Subsection~\ref{sec:edges-sub1}.

If $k_0>0$, take $k=0$. Primitivity makes $G_0\ne0$. Since the moving images generate $\Lambda$, their projections generate $G_0$, which therefore has no nonzero global fixed vector by nondegeneracy. This contradicts the existence of a fixed axis. Hence $k_0=0$. If any valuation is positive take the largest such $k$. All corresponding components are nodal planes, since an additive one would split and act nontrivially. For a primitive vanishing vector $e$ at this valuation, the pairing with every other top axis lies in $p^{k+1}\ZZ$. Indeed its projection on $G_k$ is either zero or fixed by every top transvection, and the normalized form tests this divisibility. Lower meridians fix $e/p\bmod\Lambda$ by the divisibility $p^k\mid\lambda(e,\Lambda)$, using the transvection factorization in Subsection~\ref{sec:edges-sub1}. Thus this class is globally fixed. This translation of order $p$ fixes a fourfold above a plane, contradicting Lemma~\ref{lem:order-fixed-six}. Thus $p$ divides no formal weight.
\subsection{Binary bounds, including intermediate valuations}\label{sec:edges-sub6}
Suppose a nonlinear component occurs. Put $k_0=\max_y v_2(y)$ over nonlinear formal weights $y$, and $\Delta_2=v_2(s)-k_0$ for each plane, with $s=g$ at a node and $s=\delta g$ otherwise. On $2^{k_0}K_2$ only planes with $\Delta_2>0$ can act nontrivially, including those with zero axis projection on their Jordan layer. The argument applies also to the dual lattice of Subsection~\ref{sec:edges-sub1}.
\subsubsection*{Trivial-sign nodes}
Let $D$ be a nodal plane of trivial sign with $\Delta_2\ge3$. Then $u=e/2^{\Delta_2}$ belongs to $2^{k_0}K_2$. At each intersection line $e$ belongs to $V$, since it is in the actual image of the local nodal meridian, and Proposition~\ref{geo:movrank} identifies $V$ with the full local moving span. The sign comparison of Subsection~\ref{sec:edges-sub1} gives $Mu=u$ modulo $\Lambda$ at each such line. A cluster lift $P$ acts on this subgroup through a single linear meridian or trivially. For a node $(P-1)^2u=0$. For additive meridians of orders six, four and three the difference $(P-1)u$ is killed by $P^2-P+1,\ P^2+1,\ P^2+P+1$, respectively. By Subsection~\ref{sec:edges-sub1} the same equations hold on the differences with $u_H$ modulo $\Lambda_H$.

If $R=0$, then $u_H=u$ and its order modulo $\Lambda_H$ is $2^{\Delta_2}$ by primitivity of $e$ in $\Lambda$. The bounds on $A_2$ in Subsection~\ref{sec:edges-sub1} force $\Delta_2=3$ and $A_2\simeq\ZZ/8$, since order sixteen implies exponent at most four. Write $P$ as multiplication by an odd unit $b$. For a node, $8\mid(b-1)^2$ implies $b\equiv1\pmod4$. In the additive case $b^2\pm b+1$ is odd and $v_2(b^2+1)=1$. Thus $2(P-1)u_H=0$. If $R\ne0$, then $|A_2|\le4$, and again the difference between any class and its image under an automorphism is killed by two. In either case the difference $(P-1)u$ is killed by two modulo $\Lambda$, since its other primary components vanish. As $\Delta_2\ge3$, multiplication by $2^{\Delta_2-2}$ shows that each angular cluster fixes $e/4$.

By Subsection~\ref{sec:edges-sub1} this gives a global fixed class $e/4$. In the original lattice this contradicts Lemma~\ref{lem:order-fixed-six}, and in the dual lattice it contradicts vanishing of the fixed torsion.
\subsubsection*{Additive planes without a positive lasso}
Suppose $D$ is additive and $\Delta_2\ge3$. If no angular transport gives a positive lasso, the table of Subsection~\ref{sec:edges-sub4} and the relation $\prod_iP_i=T^{-1}$ imply $P_i=T^{-1}$ for some $i$. At this line $M$ acts trivially on
\displaybox{G=\big\langle e/2^{\Delta_2-\epsilon},(T-1)e/2^{\Delta_2}\big\rangle\subset 2^{k_0}K_2,\qquad\epsilon=v_2(\delta).}
Indeed each of the displayed generators is represented on the moving plane, where the radial action in the active linear arrangement is $TP_i=1$. We have $|G|=2^{2\Delta_2-\epsilon}$ by the saturated moving basis and $|(T-1)G|=2^{2\Delta_2-2\epsilon}$ by $(T-1)^2=-\delta T$ on $E$. If $R=0$, then $G\hookrightarrow A_2$, impossible since $|G|\ge32>16$. Otherwise choose a cluster lift acting as $T$ on $G$ and use the projection in Subsection~\ref{sec:edges-sub1}. Choose representatives in the moving plane, which is contained in $V$. For each such representative $u$ we have $(P-1)u=(P-1)u_H$, since $R$ is fixed. Modulo $\Lambda$ the difference is two-primary, hence is the image of $(P-1)$ applied to the two-primary part of $u_H\bmod\Lambda_H$ in $A$. This bounds the set of all differences without requiring a projection of $G$ to $A$. This gives $|(T-1)G|\le|A_2|\le4$, impossible since $\epsilon\le1$.
\subsubsection*{The extremal gap and its pairing}
Any weight with $v_2(b)\ge k_0+3$ therefore has a positive lasso. Since $2C\le12$, necessarily $v_2(b)=k_0+3$. Type IV/3 is excluded since the ratios for $g,3g$ against a nonlinear weight would both be multiples of eight and differ by a factor of three. At II the ratio must be eight and $C=4$, but the two lassos carrying $e,Te$ make angle $\pi/3$, contradicting the equality calculation of Subsection~\ref{sec:edges-sub4}.
There remain only a node with nontrivial sign or the larger weight of a III/2 plane. Write $b$ for this extremal weight. In each case $C=4$. Thus for every nonlinear weight $y$,
\displaybox{\rho(b,y)=8,\qquad b=8y.}
Indeed the difference of valuations is at least three so the ratio bound eight is attained and all odd parts coincide. The lasso $v$ has square $4b$ and pairs with $L$ in $b\ZZ$. At a III/2 component with $P=T^j$ an inverse lift of the cap is a signed sum of $T$-translates of $f$, of divisibility a multiple of $b$. The cluster inverse lifts are transports of the same coefficient. For a nodal sign change the cap has entry twice the nodal vector, so its local diagonal term pairs into $2b\ZZ$. All remaining inverse lifts are transports of the initial coefficient, and the strict triangle has the required divisibility as well.

Apply the same argument to the dual lattice in Subsection~\ref{sec:edges-sub1}. We obtain $v_2(b)\ge a_0-3$ for every weight $b$, with equality forcing all nonlinear weights $y=8b$. In the original lattice the plane is then a sign-changing node or a III/2 plane of lower weight $b$, since the adjacent weights exchange. The original lasso carries the primitive nodal vector or the shorter III/2 vector $e$. It has square $4b$ and pairs into $b\ZZ$ by the preceding calculation on the original lattice.
\subsubsection*{Numerical consequences}
In the case $3\mid M_{\mathrm{wt}}$, Proposition~\ref{prop:three-extreme-six} below supplies weights $y,3y$ with spanning orbits of vectors of square twice the weight and pairing into its multiples. Every nonlinear weight belongs to this pair, so $a_0=a_1$. At either equality in the bounds by three, the exceptional lasso would satisfy $\rho\le8$ against both weights by Cauchy--Schwarz and divisibility. Indeed the orbit at either weight spans, so it contains a vector pairing nontrivially with the exceptional lasso. Both ratios are multiples of eight differing by a factor of three. Hence $a_0-2\le v_2(b)\le a_1+2$ for each weight $b$. The integral evaluation in Subsection~\ref{sec:mixed-sub1} gives $y\in\{1,2\}$ using only the two spanning orbits and their integral splitting. Thus $M_{\mathrm{wt}}\mid24$.

Suppose now that all weights are powers of two. If $b=8y$ as above, take a nonlinear arc $u$ of weight $y$. Both its orbit and that of the lasso $v$ span the rational variable space $W$. By equality in Cauchy--Schwarz, after transport and a choice of sign $v=4u$. Transporting this identity and applying the same equality criterion gives mutually orthogonal representatives $u_i$ of the lines in this orbit. We have $u_i^2=2y$ and $(u_i,L)\subset 2y\ZZ$ since $(4u_i,L)\subset8y\ZZ$. For the signed labels $\pm u_i/(2y)\in L^\vee$, the sum of their rank-one tensors is $y^{-1}\operatorname{id}_W$. Equation \eqref{eq:orbit} in Section~\ref{sec:radon} makes $1/y$ integral by primitivity of $\lambda$. Both sign orbits are included if distinct. Thus $y=1$, and the largest weight is eight.

If $y=8b$, the same argument gives $u=2v$, with $v^2=4b$ and $(v,L)\subset4b\ZZ$. Here the stronger divisibility follows from $(u,L)\subset8b\ZZ$ and $u=2v$. The signed labels $\pm v_i/(4b)$ give the scalar $1/(2b)$, impossible. Consequently $a_0\le2$ since the gcd of all weights is one. Also $a_1-a_0\le2$ by the nonlinear ratio bound. The nonlinear weights are at most sixteen, with equality requiring both four and sixteen. We obtain $M_{\mathrm{wt}}\le64$, and $M_{\mathrm{wt}}\le4\cdot2^{a_1}$ whenever $M_{\mathrm{wt}}>8$.
\subsection{Transvection edges at three}\label{sec:edges-sub7}
\begin{lemma}\label{lem:transvections-three-six}
At a general point of a codimension-two stratum $C$, suppose two angular lifts commuting with the radial meridian $M$ act by noncommuting transvections on a simple two-dimensional subquotient modulo three fixed pointwise by $M$. Then the following hold.
\begin{enumerate}
\item $R=0$, $V=H$ has rank four and $M|_H$ is semisimple with characteristic polynomial $\Phi_3^2$.
\item The two moving holomorphic forms in the limiting Hodge structure have the same eigenvalue.
\end{enumerate}
\end{lemma}
\begin{proof}
By Proposition~\ref{geo:movrank} the nonconstant simple constituent occurs modulo three in the lattice $(V\cap\Lambda)/(R\cap\Lambda)$. The primary factor reducing to eigenvalue one must include $\Phi_3$. A single copy would have commutative centralizer, also after reduction since the other factors are separated integrally at three. The same holds for two copies with minimal polynomial $\Phi_3^2$, since the rational operator would be cyclic and both angular lifts would act through its commutative rational algebra. Hence there are two semisimple copies. The dimension bound gives $H=V$ and the invariant orthogonal complement has rank two. Since $R=0$, $M$ acts trivially on $V^\perp$ and $M^3=1$ on the whole space. The radial monodromy is therefore trivial after the cubic base change.

In the coordinates $r,q,z$ of Subsection~\ref{sec:edges-sub1} pass to $u^3=r$ and fix a local marking off the finitely many omitted directions. The period one-forms extend holomorphically by Subsection~\ref{sec:edges-sub3}. The period map extends to a pure polarized Hodge structure, by removability in bounded Siegel coordinates and the maximum principle. Write $\Phi$ for the vector of primitives, normalized on $H$ to vanish at $u=0$. This is possible since the constant term on $H$ is independent of $z$ by equivariance. Write
$\Phi_H=u^jF(q,z)+O(u^{j+1})$
with $F$ not identically zero. Then $j=1$ or $2$. Indeed $3\nmid j$ by equivariance. If $j>3$, differentiation with $dq=(ds-q\,dt)/r$ makes all moving coefficients tend to zero in the original frame along a general radius. This contradicts local injectivity of the Hamiltonian exponential at zero for any nonzero integral moving cycle. The same observation excludes $\Phi_H\equiv0$.

The fixed projection of $\Phi$ has only powers of $u^3$, with constant term independent of $q$ by the tangential estimate. Dividing $\partial_u\Phi$ by $u^{j-1}$ and $\partial_q\Phi$ by $u^j$, then passing to the limit, shows that $F,\partial_qF$ belong to the same eigenspace of the limiting holomorphic Hodge subspace in $\Lambda_{\CC}^*$. If the two moving characters were distinct, that eigenspace would be a line. Then $F\wedge\partial_qF=0$ and $\CC F$ would be locally constant in $q$. This projective constancy extends through the isolated zeros of $F$ by the identity theorem. Angular continuation preserves the line, since a change of radial parameter multiplies the leading coefficient by a scalar. The line is nonisotropic for the Hermitian form on the two-dimensional complex $M$-eigenspace by Hodge positivity. Thus the angular lifts also preserve its orthogonal. They commute on the eigenspace and its conjugate, a contradiction.
\end{proof}

The transverse block has multiplicity two with common exponent $\alpha=1/3$ or $2/3$. It is constant in flat coordinates by definiteness. Its angular action is finite by integrality and preservation of a positive Hermitian form. Suppose every nonidentity angular meridian on the constituent is a transvection. The lattice on $H$ is a free rank-two Eisenstein module for the action of $M$. The two successive quotients of its reduction modulo three by the ramified prime are isomorphic, and each must realize the simple constituent of dimension two. Thus every such angular action is nontrivial and unipotent on the reduction modulo that prime. Each contributes order at least $1/3$ to the inverse determinant by Subsection~\ref{sec:edges-sub3}, so there are at most four. Their product is the action of the radial meridian on the constituent, hence the identity. At most three transvections with product one cannot include a noncommuting pair, since two with different axes have product of trace different from two. Writing $l$ for the number of such meridians, we have $4/3\le l/3\le 2(1-\alpha)\le4/3$.
Thus $l=4$, $\alpha=1/3$, and equality forces exactly one nontrivial column of fractional order $1/3$ at each of these directions. The four actions on the holomorphic block are complex reflections and all other angular meridians act trivially there.
\subsection{Sign changes at three}\label{sec:edges-sub8}
\begin{lemma}\label{lem:three-sign-six}
Suppose every nonidentity meridian action on a Jordan layer modulo three is a transvection arising from a plane of type $I_1$ or IV/3. A nontrivial sign on any active axis forces polarization type $(1,1,3)$ or $(1,3,3)$.
\end{lemma}
\begin{proof}
For a node the sign is that of the primitive axis. For IV/3 use the lower and upper projections of $e,f=(T-1)e$, respectively. On either nonzero axis $T$ acts trivially and $-T^{-1}$ acts by $-1$. The sign is therefore the parity of the divisor of degree four in Subsection~\ref{sec:edges-sub4}. All odd components of either sign divisor must lie on lines cut by other active planes, since the linear complement gives trivial sign elsewhere. Thus a nontrivial sign on a plane $D$ has two or four distinct branch lines. Choose $o\in D$ where a positive even number meet. For four lines with exactly three concurrent take an intersection with the fourth away from the triple point. By Subsection~\ref{sec:edges-sub1} the radial element $M$ at $o$ acts trivially on the $D$-axis, and its angular lifts commute with $M$.

\smallskip\noindent\emph{The relevant transvections.}
Take the span of the orbit of the $D$-axis under the local group and divide by its radical for the symplectic layer form. The resulting representation $U$ is simple and nonzero. Indeed a sign-changing loop moves the axis vector, so some transvection pairs nontrivially with it. The orbit span is generated by the connected component of the axis in the graph joining nonorthogonal transvection axes. Applying a nonorthogonal transvection generates its direction, and orthogonal ones do not enlarge the span. For a nonzero class in a submodule of the quotient, some generating axis pairs nontrivially with it. Subtracting the class from its transform under that transvection puts the projected axis in the submodule. Following the edges then puts all the projected axes in the submodule. In particular the representation remains simple after extending scalars.

We have $M|_U=1$. As in Lemma~\ref{lem:transvections-three-six}, $U$ occurs in the reduction of a primary block for a power of three. A single $\Phi_3$ or $\Phi_9$ has commutative centralizer. Thus the $\Phi_3$-block has rank four or six. It is semisimple. Indeed, over the Eisenstein field the nilpotent logarithm $N$ satisfies $N^2=0$. If $N\ne0$, its Jordan sizes are $2$ or $2+1$, and its centralizer preserves a full flag, using $\im N\subset\ker N$ in the latter case. After extension of scalars to a local splitting field at three, take this flag on each eigenspace of the semisimple part. Intersections with the extended integral lattice give a saturated invariant flag. Reducing the flag therefore gives only one-dimensional simple constituents. This contradicts absolute simplicity of $U$.

Write $\zeta=\exp(2\pi i/3),\ \pi=\zeta-\bar\zeta$, so $3=-\pi^2$. On the $\Phi_3$-block regard $M$ as multiplication by $\zeta$. The two successive quotients of the $\pi$-filtration of the Eisenstein lattice modulo three are isomorphic by multiplication by $\pi$. Thus $U$ occurs modulo $\pi$ on a space of dimension two or three. Since $U$ is nondegenerate alternating, $\dim U=2$.

Call a plane relevant if its meridian acts nontrivially on $U$. Let $C_1,C_2$ be two sign lines through $o$. On each $C_i$ at least two other relevant planes occur. Indeed a radial loop at $C_i$ centralizes the incident generators and acts by $-1$ on the $D$-axis. If all incident transvections commuted, they would fix this vector. Two noncommuting ones have only scalars in their common centralizer on $U$, since they have distinct axes. Their product cannot itself be scalar, since then they would commute. The additional planes at the two lines are distinct, since only $D$ contains both lines. Thus there are at least five relevant planes through $o$.

\smallskip\noindent\emph{The first exponent alternatives.}
When the highest exponent has multiplicity one, Subsection~\ref{sec:edges-sub3} gives a fixed line $v$ in the tangent space on which all lower leading derivatives vanish. The corresponding homogeneous period primitives are constant along $v$. Every hyperplane with nontrivial angular action on their continuations must therefore contain $v$. Indeed a germ depending only on the two quotient coordinates extends across a general point of any transverse hyperplane by continuation along the parallel line. If every relevant plane contained $v$, both intersections $C_i$ of $D$ with other relevant planes would contain the same tangent line $\CC v$ at $o$, contrary to $C_1\ne C_2$.

Suppose first the $\Phi_3$-block has rank four and is definite. Write $\alpha=1/3$ or $2/3$ for the common exponent. The remaining rank-two block has a single holomorphic exponent $\gamma\ne\alpha$. If $\gamma<\alpha$, the two leading inverse columns in a constant block have total degree $2(1-\alpha)\le4/3$, contradicting five contributions of at least $1/3$. If $\gamma>\alpha$, the leading derivatives in the order-three block span it by invertibility in Subsection~\ref{sec:edges-sub3}. Thus all relevant planes contain $v$, again impossible.

For a mixed rank-four block the exponent $1/3$ is below the largest, which is simple. The leading vector is nonzero by Subsection~\ref{sec:edges-sub3}. Its continuations span the entire two-dimensional eigenspace since the angular action there is irreducible. Indeed an invariant line would exist over an algebraic extension of the Eisenstein field by algebraicity of the invariant-line equations. Intersecting its flag with a stable lattice over a local extension at three would give only one-dimensional simple residual constituents. The same argument with $v$ now applies.

These conclusions include a complementary Jordan pair at $+1$ or $-1$. Retain only its eigenvector period and the four $\Phi_3$-coordinates. The retained periods have finite radial monodromy, and the limiting mixed entries vanish by the disjoint characters. The toric exponent is $1$ or $1/2$. The argument of Subsection~\ref{sec:edges-sub3} applies with the additional factor $\log(1/|r|)$ in the squared inverse norm precisely when that exponent is largest.

Suppose next that the $\Phi_3$-block has rank six and both exponents occur. If the multiplicity of $1/3$ is one, its leading derivatives span a constant positive line, as in Subsection~\ref{sec:edges-sub7} using both angular derivatives. The Hermitian orthogonal in that eigenspace is definite. Thus the conjugate highest block is constant of dimension two, and the angular group is finite since it preserves a lattice and a definite splitting. The two-dimensional summand is irreducible, since a flag of lines gives only one-dimensional simple residual constituents. It is defined over the Eisenstein field, being the unique irreducible summand of dimension two and hence fixed by Galois conjugation over that field. Intersecting with the integral lattice supplies a stable lattice whose reduction modulo $\pi$ realizes $U$, as the complementary line cannot account for $U$. The two-column degree bound gives a contradiction.

If the multiplicity of $1/3$ is two, the leading derivatives span a positive two-plane at each ordinary angle. Their total span under continuation is either the full three-space or a constant definite two-plane. In the latter case the orthogonal complement is an invariant line, and $U$ again comes from the two-plane by the preceding argument. Thus every relevant meridian acts on the continued leading vectors. The highest exponent is simple, so the argument with $v$ applies.

\smallskip\noindent\emph{The scalar rank-six case.}
Only a definite rank-six $\Phi_3$-block remains. Its angular action is finite. Every relevant direction contributes at least $1/3$ to the determinant order by Subsection~\ref{sec:edges-sub3}, with one qualification. The reduction modulo $\pi$ can have a complementary character $-1$ at that meridian. The corresponding single eigenvalue is then rational over the local Eisenstein field, and in fact belongs to $\QQ(\zeta)$. To see this, observe that the eigenvalues whose reductions are one have $3$-power order and all their global conjugates also reduce to one. The remaining eigenvalue must consequently be fixed by every Galois automorphism over $\QQ(\zeta)$, since its order is not a power of three. It is a sixth root and contributes at least $1/6$. At least one of the first two eigenvalues must be a nontrivial cube root, since otherwise coprime primary decomposition at $\pi$ and semisimplicity make that two-dimensional reduction trivial. Thus the same lower bound holds. As the total degree is $3(1-\alpha)$, five relevant planes force $\alpha=1/3$, and at most six planes are relevant.

At $C_i$ the radial loop acts by $-I$ on $U$, since it centralizes incident transvections with distinct axes. Thus each incident relevant plane has negative sign there. The full radial action at $o$ on $U$ is trivial, so each such plane has a positive even number of sign lines through $o$. Four would require at least nine relevant planes, two additional planes per sign line. Hence there are two. The sign propagates to every relevant plane incident to any of these lines, by the same centralizer argument. Form the graph with these sign lines as vertices and the relevant planes joining them as edges, starting with the component containing $D$. It is simple, since two distinct lines through $o$ determine a unique plane. The minimum degree is three with at most six edges. If there are $n$ vertices and $m$ edges, then $n\ge4$ and $3n\le2m\le12$. Thus there are four vertices, all pairwise joined, and all six planes occur.

The six fractional orders sum to at least $6/3=2$, equal to the degree bound. No other angular action on the full constant Hodge block can be nontrivial, since that would contribute positive order. Each of the six lifts is a complex reflection of the same nonidentity eigenvalue of order three, since equality permits exactly one column of order $1/3$. A primitive ninth root would contribute more than one. The representation is irreducible. Otherwise, after unitary splitting, a noncommutative irreducible summand of dimension two would be required for $U$, and would account for it by the lattice argument above. Each relevant reflection would act on this summand and trivially on the remaining line, contradicting that their product is the nonidentity scalar $M$.

The six transvections lie in one conjugacy class of $\SL_2(\FF_3)$. At each sign line the three local transvections have product $-I$, so a pair has product of trace $-2$. Indeed the pair product is the negative inverse of the remaining transvection in cyclic order. For transvections $x\mapsto x+c_i\langle x,e_i\rangle e_i$ this trace is $2-c_ic_j\langle e_i,e_j\rangle^2$, forcing equal square classes of $c_i,c_j$. This propagates through the graph and holds for conjugates.

Put $\cO=\ZZ[\zeta]$. Since this ring is principal, $\Lambda$ is free of rank three over $\cO$. The Hermitian form
$B(x,y)=\lambda(x,My)-\zeta\lambda(x,y)$
is linear in the first variable, integral and definite. Its absolute determinant in an $\cO$-basis is the Pfaffian degree $d=ac$. Indeed this holds on a diagonal basis over $\QQ(\zeta)$, using each vector and its $M$-translate on the rational side, and both sides transform by the norm of the determinant. Choose the sign of $B$ positive and let $v_i$ be primitive Eisenstein eigenvectors of conjugates of these reflections. Set
\displaybox{b_{ij}=\frac{|B(v_i,v_j)|^2}{B(v_i,v_i)B(v_j,v_j)}.}
Let $\xi$ be the common nontrivial eigenvalue. The reflection in $v_i$ is $I+(\xi-1)P_i$, where $P_i$ is Hermitian projection onto $\CC v_i$. Since $\tr(P_iP_j)=b_{ij}$ and $(\xi-1)^2=-3\xi$, the trace of their product is $1+2\xi-3\xi b_{ij}$, so $3b_{ij}\in\ZZ$. Indeed $3b_{ij}$ is rational, and the trace identity makes it an algebraic integer since $\xi$ is a unit. On $U$ the trace is $2$ for parallel axes and $1$ for independent axes. The complementary character modulo $\pi$ contributes one since the reflections have order three. Comparing traces and using $0\le3b_{ij}<3$ for distinct lines gives $b_{ij}=0$ if the residual axes coincide and $b_{ij}=1/3$ otherwise.

Take two noncommuting reflections with lines in a plane $Q$. Under the first reflection the second line has an orbit of size three, since the lines are neither equal nor orthogonal. Together with the first line these give four lines in $Q$ with all four residual directions, since a transvection on $U$ cycles the other three axes. By irreducibility a conjugate reflection line lies outside $Q$. It is orthogonal to the line in $Q$ with the same residual axis, and pairs nontrivially with the other three. Hence we can choose three independent lines with the outer pair orthogonal and each adjacent pair nonorthogonal.

Whenever $b_{ij}=1/3$, the reflection coefficient $(\xi-1)B(v_j,v_i)/B(v_i,v_i)$ is integral by primitivity. Its norm is $B(v_j,v_j)/B(v_i,v_i)$, whose reciprocal is also integral by interchanging the indices. Thus the three squared lengths are equal, say $l$. Since $l^2/3=|B(v_i,v_j)|^2\in\ZZ$ on adjacent pairs, $l=3r$ for an integer $r>0$, and the integral reflection coefficient has norm one, hence is a unit. As $\xi-1$ is associated to $\pi$ and $3=-\pi^2$, this gives $B(v_i,v_j)\in r\pi\cO^\times$. Their Gram matrix is $r$ times a tridiagonal matrix with diagonals three, adjacent entries $\pi$ up to units, and determinant nine before scaling.

Write $\Lambda_0=\sum_i\cO v_i$. Put $\varphi_i=(\xi-1)B(-,v_i)/(3r)$. Since $(\xi-1)P_i\Lambda\subset\Lambda$ and $v_i$ is primitive, $\varphi_i(\Lambda)\subset\cO$. On $\Lambda_0$ the determinant of $\varphi=(\varphi_i)$ has Eisenstein norm three. In fact the absolute norm is $(3/(3r)^2)^3(9r^3)^2=3$, so the image of $\Lambda_0$ has index three in $\cO^3$ and is contained in the image of $\Lambda$. Hence $[\Lambda:\Lambda_0]$ is one or three. In the latter case an extra generator can be taken as $(v_1\pm v_3)/\pi$ after multiplication by units. Indeed $\pi\Lambda\subset\Lambda_0$, and the coefficient conditions place the numerator modulo $\pi$ in the radical of the Gram matrix divided by $r\pi$. The resulting alternating tridiagonal matrix has rank two and radical generated by this outer pair. Orthogonality of the outer pair gives squared length $(3r+3r)/3=2r$ for this generator, and $B(\Lambda_0,\Lambda_0)\subset r\pi\cO$ gives pairings in $r\cO$ with the three vectors. Thus $B(\Lambda,\Lambda)\subset r\cO$. The coefficient of $\zeta$ in $B(x,y)$ is $\pm\lambda(x,y)$, according to the chosen sign. Primitivity of $\lambda$ forces $r=1$, giving $d=9$ or $3$.

When $d=9$, the tridiagonal matrix is divisible by $\pi$, so $B(\pi\Lambda,\Lambda)\subset3\cO$. Thus $\pi\Lambda/3\Lambda\subset\operatorname{rad}(\lambda\bmod3)$, so $\rk(\lambda\bmod3)\le3$ and evenness gives rank at most two. Primitivity forces rank two. This gives the type $(1,3,3)$. For $d=3$ the type is $(1,1,3)$.
\end{proof}

\section{Existence of a nonlinear discriminant component}\label{sec:allplanes}

In this section, we exclude hyperplane arrangements as discriminants of nonisotrivial fibrations in both parts of the proof.

\begin{proposition}\label{prop:nonlinear-prime-six}
Let $f\colon X\to B=\PP^n$ be a projective Lagrangian fibration on a compact hyper-K\"ahler manifold, with $n\ge3$. Suppose the geometric fibres over the generic points of divisors are reduced and the period map on the smooth locus is nonconstant. Then the discriminant has an irreducible component of degree at least two.
\end{proposition}

\begin{proof}
Suppose the discriminant is a union of hyperplanes. We use the primitive fibre polarization $\lambda$ on the homology local system $\Lambda$. At a general point of a discriminant component, reducedness gives a local section through a submersion point. Thus the transverse description in Lemma~\ref{per:models}(a)--(c) and the period calculation in Lemma~\ref{geo:angle} apply. Both calculations use only the transverse germ with a local origin. A change of origin preserves the periods, and for a cycle of $m$ components the logarithmic coefficient is multiplied by $m$.

\smallskip\noindent\emph{The radial characters.}
For each hyperplane $D$ in the discriminant, call the distinct intersections of $D$ with the other hyperplanes its edges. They are hyperplanes in $D$. In a normal slice to an edge or to an intersection of edges the arrangement is central. The radial loop commutes with all the incident meridians since it is a fibre of the circle bundle over the complement of the projectivized arrangement.

Suppose first that $D=(s=0)$ is nodal. Let $e$ be the primitive vanishing period and $\xi_e|_D=A\,ds$ on the ordinary locus. By Lemma~\ref{geo:angle}, $A^{-2}\in H^0(D,\cO_D(2))$. Away from the edges the local monodromy fixes $e$, so Proposition~\ref{geo:movrank}(a) extends $\xi_e$ as a holomorphic covector. Hence the zero divisor of $A^{-2}$ is either twice one edge or the sum of two distinct edges. In the first case take the radial loop at a general point of the edge, and in the second at a general point of the intersection of the two edges. This intersection is nonempty since $n\ge3$. Taking the radial direction close to $D$ gives one turn about every incident edge in $D$, together with a normal turn fixing $e$. The sign on $e$ is therefore $(-1)^2=1$. Proposition~\ref{geo:movrank}(a) again extends $\xi_e$, contradicting the pole of $A$.

All components are now additive. Fix $D=(s=0)$, let $k$ be its meridian order and put $a=1/k$. Write $l=6,4,6$ for $k=6,4,3$, respectively. Let $E$ be the moving plane of the meridian. In the transported frame of Lemma~\ref{geo:angle} the leading moving period is $s^{-a}A\,ds$. Lemma~\ref{geo:angle} gives $A^{-l}\in H^0(D,\cO_D(l(1-a)))$. A zero divisor away from the edges would have order divisible by $l$ by trivial angular continuation there, whereas $l(1-a)<l$. Thus, setting $\beta_C=\ord_C(A^{-l})/l$ for each edge $C$, we have
\[
 a+\sum_C\beta_C=1,\qquad
 \gamma_o:=a+\sum_{C\ni o}\beta_C<1
\]
for $o$ general on any edge or intersection of edges. Indeed the radial loop acts on the leading period by $\exp(-2\pi i\gamma_o)$, by the normal turn of $s^{-a}$ and the angular continuation of $A$. It preserves $E$ and centralizes its elliptic meridian. If $\gamma_o=1$, the radial monodromy $M_o$ would fix $E$ pointwise. But $E\subset (M_o-1)\Lambda_\QQ$ by Proposition~\ref{geo:movrank}(b), and $\ker(M_o-1)=((M_o-1)\Lambda_\QQ)^\perp$, contradicting nondegeneracy on $E$.

\smallskip\noindent\emph{The cubic differential.}
For an $A$-period coframe $\xi=(\xi_i)$ and normalized period matrix $\tau$, closedness of $\xi$ and $\tau\xi$ makes $\xi^t d\tau\,\xi$ a symmetric cubic. It is independent of the symplectic frame since a symplectic change of basis with blocks $A_1,B_1,C_1,D_1$ gives $\tau'=(A_1\tau+B_1)(C_1\tau+D_1)^{-1}$, $\xi'=P\xi$ and $d\tau'=P^{-t}d\tau\,P^{-1}$ for $P=C_1\tau+D_1$. By \eqref{eq:all-radonhigher-A}--\eqref{eq:all-radonhigher-C} of Section~\ref{sec:all-radonhigher} its polar term along $D$ is
\[
 R_D\,\frac{ds^3}{s},\qquad R_D=\frac{2}{k}A^2[s^{2/k}](\tau_{11}-\tau_0),
\]
where $\tau_0$ is the constant limiting elliptic modulus and the first symplectic pair belongs to $E$. Since the constant term is $\tau_0$ and the coefficient of $s^{1/k}$ vanishes, the coefficient of $s^{2/k}$ is unchanged if the tangential parameters are replaced by other coordinates on the base, keeping $s$ fixed. Multiplication by the product of the local reduced equations and Hartogs extension give a meromorphic cubic on $B$ with at most simple poles. Since $ds^3/s$ changes by $b^2$ modulo regular terms under $s\mapsto bs$, $R_D$ is a meromorphic section of $\cO_D(-2)$ with poles only on edges. Some $R_D\ne0$, since otherwise the cubic would lie in $H^0(B,\Sym^3\Omega_B^1)=0$, forcing $d\tau=0$.

Fix such a $D$. In a transverse slice to an edge $C=(s=t=0)$, the sector $0<|s|<c|t|$ meets no other component for $c>0$ small. On $s=u^k$ the function $\tau_{11}$ takes values in the upper half-plane with value $\tau_0$ at $u=0$. Cauchy's estimate for its Cayley transform gives $|[u^2]\tau_{11}|\le c'|t|^{-2a}$. Thus the pole order of $R_D$ is at most $2\gamma_C<2$, where $\gamma_C=a+\beta_C$. Every pole is simple and satisfies $\gamma_C\ge1/2$. There are at least two polar edges since $\deg\operatorname{div}(R_D)=-2$. If all had $\gamma_C>1/2$, their lower bounds for $k=6,4,3$ would be $2/3,3/4,2/3$, respectively, since $l\beta_C\in\ZZ$. At an intersection of two polar edges this gives $\gamma_o\ge\gamma_C+\gamma_{C'}-a\ge1$, a contradiction.

\smallskip\noindent\emph{The limiting variation.}
Choose a polar edge $C$ with $\gamma_C=1/2$, another polar edge $C'$ and a general $o\in C\cap C'$. Take a general point $b$ of $C$ near $o$ and let $M$ be its radial monodromy. With paths in the arrangement complement near $o$, $M_o$ commutes with $M$ and with every meridian through $C$. On $E$, $M=-1$ and $M_o$ has nonreal eigenvalues $\rho,\bar\rho$ since $1/2<\gamma_o<1$.

Put $V_b=(M-1)\Lambda_\QQ$. The moving planes $E_i$ of the incident meridians $T_i$ span $V_b$ by Proposition~\ref{geo:movrank}. Indeed the meridians of the lines in the transverse plane generate the local group, and $\sum_i(T_i-1)\Lambda_\QQ$ is invariant under each generator. The restriction $M|_{E_i}$ lies in the finite group centralizing $T_i|_{E_i}$ in the integral symplectic group of $E_i\cap\Lambda$. It cannot be the identity since $E_i\subset V_b$ is nondegenerate. Thus $M|_{V_b}$ has finite order without eigenvalue one. Consequently $V_b\cap V_b^\perp=0$, $M|_{V_b^\perp}=1$ and $\dim V_b\le4$.

On blowing up $C$ write $s=tq$, choosing $t=0$ distinct from all the incident hyperplanes. Over the affine line of directions $q$ minus the incident directions, take the limit at $t=0$ after a finite cover in $t$ killing $M$. The period map extends in bounded Siegel coordinates by removability and the maximum principle. The same holds near $q=0$ after the additional cover $q=v^k$, since the two meridians commute. The limiting Hodge structures are preserved by $M$, so $H=\ker(M+1)$ is a polarized subvariation, of dimension two or four. Choose the period frame respecting $E\subset H$. The coefficient of $q^{2/k}$ in $\tau_{11}$ is
\[
 t^{2/k}[s^{2/k}]\tau_{11}
   =\frac{k}{2}t^{2/k} R_D(t) A(t)^{-2}.
\]
Its order in $t$ is $2a-1+2\beta_C=0$ and its leading coefficient is nonzero at $b$. By simultaneous extension this is a nonzero coefficient of the limiting period map on $H$. In particular that map is nonconstant.

Let $\Gamma$ be the angular monodromy group on $H$. Its generators are the restrictions of the $T_i$. Each $E_i$ lies in $H$ or in $H^\perp$, since $M|_{E_i}$ is a rotation. Those in $H$ span $H$. The restriction homomorphism
\[
 \End_\Gamma(H_\RR)\longrightarrow
 \prod_{E_i\subset H}\End_{T_i}(E_{i,\RR})\simeq\prod_{E_i\subset H}\CC
\]
is injective, since a commuting endomorphism preserves each image of $T_i-1$. Thus the commutant is a finite-dimensional reduced commutative real algebra, with finite automorphism group. By the fixed part theorem \cite[Theorem~7.22]{Sch73} for the endomorphism variation on the punctured line, it is a Hodge substructure. The Hodge circle acts by algebra automorphisms and is connected, so every element has type $(0,0)$. In particular $M_o|_H$ preserves the Hodge filtration.

Put $H'=\ker(M_o^2-(\rho+\bar\rho)M_o+1)\cap H$. This is a rational subvariation containing $E$, since $\rho+\bar\rho=\tr(M_o|_E)\in\ZZ$. The coefficient calculation above in a frame adapted to $E\subset H'\subset H$ shows that $H'$ has nonconstant period map. If $\dim H'=2$, its integral monodromy centralizes a nonreal rotation and hence is finite. The period map would be constant by boundedness on a compactification of a finite cover. Thus $H'=H=V_b$ has dimension four.

Use the polarization to identify periods on $H$ with vectors in $H_\CC$. As $M|_H=-1$, \eqref{eq:all-radonhigher-R} and the odd powers on the double cover give orders at least $-1/2,1/2,1/2$ in the $dt,dq,dz$ coefficients of the period forms, respectively, where $z$ denotes the parameters along $C$. Integrating the $dt$ coefficient and using closedness gives a primitive
\[
 t^{1/2}F(q,z)+O(t^{3/2}).
\]
The integration constants for the tangential derivatives vanish by the odd character. Both $F$ and $\partial_qF$ belong to the limiting holomorphic subspace, by taking limits of the radial and angular derivatives multiplied respectively by $2t^{1/2}$ and $t^{-1/2}$. If $F$ were identically zero in $q$ at $b$, the period of a nonzero integral cycle of $H$ would tend to zero even in the original coframe, since $dq=(ds-q\,dt)/t$. This contradicts local injectivity at zero of the relative exponential in Lemma~\ref{geo:group}.

The two eigenspaces of $M_o$ on $H_\CC$ are constant in a flat frame and pair perfectly with each other. If the holomorphic subspace is one of them it is constant. Otherwise its intersections with them are lines. Project $F$ to an eigenspace where the projection is not identically zero. Since the derivative belongs to the same line, its projectivization is constant. The other line is its annihilator for the symplectic pairing and is constant as well. This contradicts nonconstancy on $H'$.
\end{proof}

\section{Exclusion of an edge with four order-three reflections}\label{sec:scalar}

In this section, we exclude nontrivial motion of a residue axis at a line of intersection of planes when all signs are trivial.

\begin{proposition}\label{prop:four-reflections-six}
Assume that, on a fixed Jordan layer modulo three, every nontrivial meridian is a transvection of a linear $I_1$ or $\mathrm{IV}/3$ component and the character of each such axis is trivial. Then every local monodromy group at a general point of an intersection line fixes the axes of the incident planes pointwise.
\end{proposition}
\begin{proof}
Use the notation of Subsections~\ref{sec:edges-sub1}, \ref{sec:edges-sub3}, \ref{sec:edges-sub7} and~\ref{sec:edges-sub8}. Suppose an axis of a plane $D$ is moved by a local meridian at an intersection line $C$ in $D$.
The span of the orbit of this axis, modulo its radical, gives a simple nonconstant symplectic constituent $U$ by Subsection~\ref{sec:edges-sub8}. The radial meridian $M$ fixes the entire span by centrality and the trivial sign on $D$. Thus $U$ occurs in the reduction of the moving primary part $H$ with cyclotomic factor $\Phi_3$. Noncommuting transvections exclude both a single such factor and the cyclic nonsemisimple case, by the commutative centralizer in either case. Hence $\dim H=4$ and $M|_H$ is semisimple of order three. The two-step filtration on $(\Lambda\cap H)/3(\Lambda\cap H)$ by the Eisenstein uniformizer has quotients of dimension two. Thus $\dim U=2$.

By Lemma~\ref{lem:transvections-three-six} and its proof there are four planes $D_i$ through $C$ giving nontrivial angular transvections on $U$. The limiting Hodge structure on $H$ is definite and the leading period primitive has exponent $1/3$. Each of the four angular actions on the holomorphic eigenspace is a complex reflection. The total degree $4/3$ of the determinant of the inverse transverse derivative is attained, with order $1/3$ at each of the four directions. All other angular actions are trivial on $H$.

\smallskip\noindent\emph{Separation along $C$.}
Use affine coordinates $s,t,z$ with $C=(s=t=0)$, choosing $t=0$ away from the four planes, and put $q=s/t$. For a local flat marking write $t^{1/3}F(q,z)$ for the leading primitive in the two-dimensional holomorphic eigenspace, constant as a subspace by definiteness. Put
\displaybox{J(q,z)=\big[F_q,\ F/3-qF_q\big],\qquad K(q,z)=J(q,z)^{-1}.}
The matrix $J$ represents transverse differentiation after removing the factor $t^{-2/3}$. By Subsection~\ref{sec:edges-sub3} it is generically invertible and $K$ is bounded near every finite direction on a finite angular cover. At a reflection direction $q_i$, choose a constant eigenbasis. Each nonzero entry in the nontrivial column has fractional order $1/3$ modulo integers, hence is divisible by $(q-q_i)^{1/3}$ on the cubic cover. The exact determinant order gives
\displaybox{K(q,z)=B(q,z)\diag\big(1,(q-q_i)^{1/3}\big)}
with $B$ holomorphic and invertible. For nearby general $z,z_0$, the matrix
$J(q,z_0)^{-1}J(q,z)=B(q,z_0)B(q,z)^{-1}$
therefore extends at $q_i$. The common angular monodromy cancels in this product. At directions outside the four reflection directions the determinant has order zero and the inverse columns are bounded in a local homogeneous chart. The scalar transition under a change of chart cancels as well. Thus the product is holomorphic on $\PP^1$ and constant in $q$. Here the monodromies at $z$ and $z_0$ are identified by transport along a short path in the ordinary locus of $C$ and the four $q_i$ are independent of $z$ because the corresponding components are planes. Each $(1,-q_i)$ is a left eigenvector. In fact the row of $J$ of order $-1/3$ has leading coefficient proportional to $(1,-q_i)$, since $F$ is bounded by integration of $F_q$. Taking the coefficient of order $-1/3$ in $J(q,z)=J(q,z_0)\big(J(q,z_0)^{-1}J(q,z)\big)$ gives the asserted left eigenline. A nonscalar two-by-two matrix has at most two eigenlines, so the matrix is scalar. We obtain
$F(q,z)=a(z)F(q,z_0)$ for a local holomorphic scalar $a$.

In an affine coordinate trivialization a loop along $C$ centralizes $M$ and the four reflections on $H$. Indeed, the four directions are constant, and one can transport compact angular loops and a small radial circle along the chosen loop. Deforming these paths past other directions leaves their action on $H$ unchanged, since the other angular monodromies are trivial there. The angular representation on the holomorphic eigenspace is irreducible, since an invariant line and its Hermitian orthogonal would give commuting actions. Its centralizer is scalar. On the conjugate eigenspace the action is conjugate. Rationality and preservation of $\Lambda\cap H$ put the scalar in the Eisenstein units $\mu_6$.

In fact the scalar belongs to $\mu_3$. On the given Jordan layer the comparison can be made in the complement of a linear arrangement, since the other meridians act trivially. Move the angular base point towards $D$ and into its cluster. Any change by cluster meridians acts by a power of the transvection at $D$, fixing the axis vector. Transport over $D$ fixes this vector by the trivial sign, also for type IV/3 by the even angular exponent. Its integral representative is in $\Lambda\cap H$ since the full moving span at $C$ is $H$. But a negative Eisenstein unit acts as $-M^j$ there. As $M$ fixes the nonzero axis vector, such a unit negates it, impossible modulo three.

The function $a^{-3}$ defines a section of $\cO_C(1)$ over the ordinary locus. Indeed two fixed projective equations for $C$, divided by a common affine denominator, give transverse coordinates whose change along $C$ is a scalar $b(z)$. The equality $t^{1/3}F(q,z)=(bt)^{1/3}b^{-1/3}F(q,z)$ shows that $a$ changes by $b(z)^{-1/3}$ up to $\mu_3$. Hence $a^{-3}$ changes by $b$, the transition factor of the local equation of a hyperplane. To extend this section at an omitted point take a general angle $q$ and a small circle about the point in the $z$-coordinate. On the circle the projected period matrix has the form
\displaybox{\begin{pmatrix}
t^{-2/3}(J+O(t)) & O(t^{1/3})\\
O(1)&D_0+O(t)
\end{pmatrix}}
with $D_0\ne0$ by the invariant period rank. The top rows of the inverse have transverse block $t^{2/3}(K+O(t))$ and final column $O(t)$. Thus the dual Hodge norms of $ds,dt$ divided by $|t|^{2/3}$ converge uniformly on the circle to the row norms of $K$ for a fixed positive metric. Plurisubharmonicity and the maximum principle at fixed $t$ bound these rescaled norms inside. Taking limits at ordinary $z$ bounds $|a|^{-1}$ as well. By removability $a^{-3}$ extends to $C\simeq\PP^1$. It has a unique simple zero $o$.

\smallskip\noindent\emph{The estimate at $o$.}
Center $z$ at $o$, so $|a(z)|\asymp|z|^{-1/3}$. Fix general $q$ and evaluate the ambient dual Hodge norm of $\xi=ds$ or $dt$ along $s=qt$. We claim that for some integer $p>1$, if $0<|t|\le|z|^p$, then
$\|\xi\|_*\le c|t|^{2/3}|z|^{1/3}$.
Choose $p_0$ so that under $t=uz^{p_0}$ the variation is smooth for $uz\ne0$ in a small bidisc. It suffices to take $p_0$ larger than the order at $z=0$ of the coefficient of the least power of $t$ in the restricted discriminant equation. In fact after factoring off this power of $t$ and the vanishing power of $z$ of its coefficient, the substituted equation has nonzero constant term.

Mark on a sector of the punctured $z$-disc and extend over $u=0$ after a cubic cover. The projection $P$ to the two leading flat $H$-coordinates, zero on the complementary summand, has uniformly bounded norm for the limiting Hodge metric, since the holomorphic $H$-eigenspace is constant and orthogonal to the complement. This persists for small $|u|$, uniformly in $z$. Indeed for each $z$ a real symplectic normalization takes the central period point to the origin of the bounded Siegel domain. On a fixed smaller disc the image then lies in a uniform compact subset by Schwarz's lemma, so the Hodge metrics are uniformly comparable to the central metric.

Let $\Psi$ be the period matrix of the three coordinate vector fields, and write $J(q)=J(q,z_0)$. For some $B$ one has
\displaybox{P\Psi=t^{-2/3}\big[a(z)J(q)\ \ 0\big]+O\big(|t|^{1/3}|z|^{-B}\big).}
Indeed $t^{2/3}P\Psi$ is single-valued around $u=0$ and has finite monodromy around $z=0$ by the scalar calculation. The symplectic contraction periods are pairings of algebraic Gauss--Manin sections with flat cycles, and the coordinate fields are algebraic. Thus regular singularity gives moderate growth along both axes, also after the monomial substitution. After a finite cover in $z$ the entries are meromorphic with no pole along $u=0$ by the expansion at $C$. A fixed power of the covered $z$-coordinate removes their poles. Subtract the value at $u=0$ and divide by $u$, then use $u=tz^{-p_0}$ to obtain the bound.

Choose $p>p_0$ with $p/3>B$. Then the error is bounded. For every tangent vector $w$, its Euclidean norm is bounded by a constant times its Hodge norm by Subsection~\ref{sec:edges-sub3}. Since $J(q)$ is invertible and $\|P\Psi w\|\le c'\|w\|$, we obtain
$|w_s|+|w_t|\le c''|t|^{2/3}|z|^{1/3}\|w\|$,
as asserted. Finitely many sectors suffice. Apply the maximum principle to the extended plurisubharmonic function $\log\|\xi\|_*$ on the disc $|z|\le|t|^{1/p}$ at fixed $t\ne0$. Its boundary estimate gives
$\|\xi\|_*\le c|t|^{2/3+1/(3p)}$.
In particular this holds along a general radial line through $o$, on which $z=O(t)$ and therefore $|z|\le|t|^{1/p}$ for sufficiently small $t$.

\smallskip\noindent\emph{Comparison with the radial spectrum.}
Near the direction of $C$ on the exceptional plane at $o$, the four meridians admit angular lifts commuting with the radial element $M_o$. On the given layer only the linear arrangement matters, and near that direction only planes through $C$ occur. The trivial sign fixes the chosen axis vector under $M_o$ by the comparison in Subsection~\ref{sec:edges-sub1}. Thus $M_o$ fixes its entire orbit span and acts trivially on $U$. The moving filtration at $o$ now forces a $\Phi_3$-primary block of rank at least four. A $\Phi_9$-block of rank six or a single $\Phi_3$-block has commutative centralizer on the only moving part contributing to $U$, impossible.

Along a general radius through $o$, untwist the periods in a nilpotent orbit frame after finite base change. On the $\Phi_3$-part their entries are $O(|t|^{-2/3}(1+|\log|t||)^B)$ for some $B$, by \eqref{eq:all-radonhigher-R} and the fractional expansion. Indeed untwisting by the unipotent factor multiplies the bounds in \eqref{eq:all-radonhigher-R} by at most a power of $1+|\log|t||$. The resulting finite-monodromy coefficients have Laurent expansions on a finite cover. The estimates exclude every exponent at most $-1$, and the remaining exponents in this primary part are congruent to $\pm1/3$ modulo one, including the angular derivatives divided by $t$. The nilpotent orbit theorem bounds both metric comparison factors and the untwisting by powers of $1+|\log|t||$. The limiting Hodge filtration splits under the semisimple part of the monodromy. On a complementary pair the limiting holomorphic subspace has dimension one. In fact its projection is isotropic in that symplectic two-space, and the third cyclotomic four-space can accommodate at most two isotropic dimensions. Hence projection retaining the full $\Phi_3$-part and, if there is a complementary rank-two part, one fixed coordinate nonzero on its limiting holomorphic line, is injective on the limiting holomorphic subspace and uniformly bounded below on nearby untwisted subspaces.

If the complementary pair occurs, impose vanishing of its selected coordinate on the untwisted periods. This is at most one linear condition on the tangent $(s,t)$-plane. In either case choose a Euclidean unit vector $w$ in that plane satisfying the imposed conditions. By the preceding projection estimate $\|w\|\le c'|t|^{-2/3}(1+|\log|t||)^{B'}$, whereas
$1/\sqrt2\le\max(|ds(w)|,|dt(w)|)\le c|t|^{2/3+1/(3p)}\|w\|$.
This is impossible as $t\to0$.
\end{proof}

\section{Linear additive components and the extremal weights at three}\label{sec:angularII}

In this section, we determine the possible weights of nonlinear components when some weight is divisible by three.

For the sixfold of Section~\ref{sec:arithmetic} we apply Sections~\ref{sec:edges} and~\ref{sec:scalar} to the parabolic lattice of Section~\ref{sec:parabolic}. The variable rational summand $W$ on a general line is simple and definite, and the rational parabolic classes orthogonal to the symplectic period belong to $W$, as in Section~\ref{sec:radon}. Use the positive sign for its pairing. Write $L$ for the integral parabolic lattice.

As in Section~\ref{sec:edges}, $M_{\mathrm{wt}}$ denotes the least common multiple of the formal weights.
\begin{proposition}\label{prop:three-extreme-six}
Assume $3\mid M_{\mathrm{wt}}$ and that some discriminant component is nonlinear. Then $v_3(M_{\mathrm{wt}})=1$. There exists a power of two $y$ such that the following hold.
\begin{enumerate}
\item Every nonlinear weight belongs to $\{y,3y\}$, and each of $y,3y$ occurs at least twice among all formal entries.
\item For each $b\in\{y,3y\}$, there exists $v\in W\cap L$ with $(v,v)=2b$ and $(v,L)\subset b\ZZ$.
\end{enumerate}
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:prop:three-extreme-six}.}}\par

\subsection{Angular products and the symplectic quotient}\label{subsec:37-1}
For the integral homology lattice $\Lambda$ and its primitive polarization $\lambda$, put
\displaybox{\Lambda_k=\{x\in\Lambda:\lambda(x,\Lambda)\subset 3^k\ZZ\},
 \quad F_k=\im(\Lambda_k\longrightarrow\Lambda/3\Lambda),
 \quad G=F_k/F_{k+1}.}
The form $3^{-k}\lambda\bmod 3$ makes this Jordan layer symplectic. A prime divisor of the discriminant is active on $G$ if its meridian acts nontrivially there. Throughout Subsections~\ref{subsec:37-1}--\ref{subsec:37-5} suppose all active primes are planes. The representation on $G$ factors through the complement of these planes, since the other meridians act trivially.

The possible actions are as follows.

\begin{enumerate}
\item Nodes and IV/3 give transvections when active, by the factorization $T=U_fU_e$ in Subsection~\ref{sec:edges-sub1} and the nodal transvection formula.
\item II and III/2 have nondegenerate moving two-plane $E$ on their own layer $k=v_3(g)$. Indeed the integral moving plane splits off over $\ZZ_3$, since the determinant of $T-1$ on it is one or two for the corresponding meridian $T$. Their actions on other layers are trivial. For II the reduction on $E$ is a negative of a nontrivial transvection, of order six. A scalar $-I$ would force $9\mid\det(T+1)=3$ on the integral plane. For III/2 the reduction has order four with irreducible polynomial $X^2+1$.\end{enumerate}
Take an active II or III/2 plane $D$, of meridian order $m=6$ or $4$. In a normal coordinate $s$, the leading conormal period has the form $s^{-1/m}A\,ds$. As in Section~\ref{sec:edges}, $A^{-m}$ is a nonzero regular section of $\cO_D(m-1)$. For a zero of multiplicity $j$, continuation with zero normal winding acts on $E$ by $T^j$. Indeed the angular transport centralizes $T$ on its moving lattice, and its action on the leading conormal coefficient is the $j$-th power of the normal character. This character is faithful on the elliptic rotation centralizer. Since $1\le j<m$ and the reduction of $T$ still has order $m$, the zero must be on a line cut out by another active plane.

Suppose the zeros are supported on just one or two lines. In the first case use a general point of the line as a codimension-two centre, called an edge. In the second use the intersection point of the lines. Write $M$ for the radial monodromy at this centre. On $G$ it is central in the local group and acts by $T^{1+\sum j}=I$ on $E$. Around each individual line the product of the meridians of the other incident planes, excluding $D$, acts on $E$ by $T^j$. To see both formulas work in the active linear complement and take the normal displacement much smaller than the tangential displacement. Around the line the normal coordinate is held fixed, whereas the radial product winds it once as well. At the chosen centre the multiplicities sum to $m-1$ because all supporting lines pass through it. Base paths can be taken near $D$ preserving $E$. For the full lattice take the angular lifts $P_i$ on the boundary of the normal circle bundle of the exceptional divisor as in Section~\ref{sec:edges}. They commute with $M$, and on $G$ each angular meridian acts by one actual meridian of an active plane or by the identity. This comparison permits arbitrary contacts of inactive components with the same directions.

Let $L_E$ be the span in $G$ of the local orbit of $E$, and put
$U=L_E/(L_E\cap L_E^\perp)$.
It is a symplectic quotient containing the nondegenerate image of $E$, and $M$ acts trivially on it. Put $V=\im(M-1)$ over $\QQ$, $R=V\cap V^\perp$, $H=V/R$, with lattice from the saturated intersections. By the radial lemma $V$ is the full local moving span and $R$ is pointwise fixed. The action of $M$ on $H$ has no eigenvalue one, and $\dim H\le4$ at an edge or $\le6$ at a point.

The representation $U$ is a subquotient of the reduction mod three of the $H$ lattice. Indeed put $\bar V=(V\cap\Lambda)\otimes\FF_3$ and $\bar R=(R\cap\Lambda)\otimes\FF_3$. Saturation gives injections $\bar R\subset\bar V\subset\Lambda/3\Lambda$. For the induced filtrations we have
\[
  \operatorname{gr}_k(\bar V/\bar R)
    =\operatorname{gr}_k\bar V/\operatorname{gr}_k\bar R,
  \qquad
  \operatorname{gr}_k\bar R\subset\operatorname{gr}_k\bar V\subset G.
\] The grade from $V$ contains $E$ by the moving-span assertion and hence contains $L_E$. The grade of $R$ is fixed pointwise and therefore orthogonal to $E$ and all its translates, since $T-1$ surjects onto $E$ in this grade. Thus
\[
 L_E\cap\operatorname{gr}_k\bar R\subset L_E\cap L_E^\perp,
 \qquad
 \im\big(L_E\longrightarrow\operatorname{gr}_k(\bar V/\bar R)\big)
 \twoheadrightarrow U .
\]
This gives the required subquotient for the joint action of $M$ and the angular lifts, even if $U$ is reducible.

Consequently
$\dim_{\FF_3} U\le v_3\det(M-1\mid H)$.
For a subspace stable under $M$ use the injection of kernels of $M-1$. For a quotient use the surjection of cokernels and equality of kernel and cokernel dimensions. If the Smith factors of $M-1$ on the lattice in $H$ are $d_i$, its kernel modulo three has dimension $\#\{i:3\mid d_i\}\le\sum_i v_3(d_i)$. In rank at most six the cyclotomic factors contributing to this valuation can only be $\Phi_3,\Phi_9$, each contributing one per copy. The ninth cyclotomic factor uses six dimensions by itself. Since $U$ has even dimension at least two, it follows that
\displaybox{\dim U=2,\qquad E\xrightarrow{\sim}U,\qquad
       \operatorname{char}(M|H_3)=\Phi_3^n,\quad n=2\ \text{or}\ 3,}
where $H_3$ denotes the third cyclotomic primary part. All remaining factors are relatively prime to $\Phi_3$ modulo three, so the projector to $H_3$ in $H$ is integral at three and acts as the identity on $U$. This primary space is also a rational summand in the full radial space, being disjoint from the radial eigenvalue-one part.

Call a plane relevant when its action on $U$ is nontrivial. A relevant II or III/2 action retains its full two-dimensional primary block. Indeed the nonidentity eigenvalues of an order-four action form an irreducible pair, and a single eigenvalue $-1$ with one $+1$ cannot occur on the symplectic quotient. For II the full negative primary space before passage to $U$ has dimension two. If it survives, both dimensions must survive. The primary projector is a polynomial in the meridian, so the negative primary space passes isomorphically to $U$ and its Jordan block is unchanged. Thus a relevant II acts by a negative transvection even if $U$ is reducible.

We prove the following local exclusions in Subsections~\ref{subsec:37-2}--\ref{subsec:37-3}. They apply whenever $U$ just constructed has a relevant II or III/2 plane.

\begin{enumerate}
\item At an edge the configuration is impossible.
\item At a point suppose the relevant planes do not all contain a common line. Either of the following counts suffices for exclusion.
\begin{enumerate}
\item There are at least four relevant planes.
\item There are at least three relevant planes, including two of type II or III/2.
\end{enumerate}
\end{enumerate}
\subsection{The semisimple third cyclotomic part}\label{subsec:37-2}
Assume $M$ is semisimple on $H_3$. Write $K_3=\QQ(\zeta_3)$, with $M$ acting by $\zeta_3$ and the angular lifts $K_3$-linear. Their integral lattices are Eisenstein lattices. We will use the following consequences of the angular estimates in Section~\ref{sec:edges}.

\subsubsection*{Inverse derivatives and their orders}
In base coordinates normal to the centre write $x=r(1,q)$. A projected period potential of exponent $a$ has first possible term $r^a F_a(q)$, $0<a\le1$. Denote its derivative in the base coordinates at $r=1$ by $J_a$. The projected leading derivative obtained by stacking the rows at the different exponents is invertible at general angles. On the common kernel of preceding lower-exponent derivatives, the current derivative has image the corresponding limiting holomorphic subspace. The largest exponent $\beta$ of multiplicity $k'$ gives the tangent plane
\displaybox{V_0(q)=\bigcap_{a<\beta}\ker J_a(q).}
Its Plücker line in the inverse Hodge metric has degree bound $k'(1-\beta)$. In particular the plane is constant if this bound is less than one. At an edge use just the two transverse coordinates, suppressing the invariant tangential row. In rank four at a point a complementary logarithmic pair of eigenvalue $\pm1$ is allowed, by the logarithmic normalization in Section~\ref{sec:edges}.

When the largest holomorphic block is constant in flat coordinates with finite angular action, the inverse columns are holomorphic with finite monodromy, bounded across every angular divisor after finite cover. Diagonalize the angular action along a hyperplane $h=0$ and write $0\le\mu_i<1$ for the fractional exponents on the inverse columns. Each nonzero exterior minor has order at least $\sum\mu_i$, and any excess is integral. The sum of these lower bounds over angular divisors, counting degrees, is at most $k'(1-\beta)$. If the degree remaining after the mandatory orders is less than one, the tangent plane is constant. Otherwise a Plücker linear combination vanishing at one ordinary angle and nonzero elsewhere would impose an extra order at least one on a general projective line of angles.

There is a strengthening at a hyperplane transverse to a constant $V_0$, meaning $V_0\not\subset\ker h$. If at least two $\mu_i$ are nonzero, the determinant has order at least
\displaybox{1+\sum_i\mu_i .}
Indeed in fixed coordinates on $V_0$ the inverse columns are $B_0(x)\diag(h^{\mu_i})$, with $B_0$ holomorphic at a general point of the hyperplane. Equality at the basic lower bound would make $B_0$ invertible there. The inverse matrix gives precisely the derivatives of the leading projected potentials restricted along translates of $V_0$, since all earlier rows vanish on that plane. Each row with $\mu_i>0$ then has the form $h^{-\mu_i}$ times a regular covector. Its closedness makes the leading covector proportional to $dh|_{V_0}$, by the coefficient of $h^{-1-\mu_i}$ in the exterior derivative. Two such leading covectors contradict invertibility.

We also use the following consequence of a constant common kernel. Potentials whose derivatives kill $V_0$ depend locally on the quotient coordinates. Near any hyperplane transverse to $V_0$ they extend across a general point by continuation parallel to $V_0$. Thus the meridian acts trivially on the span of their continued leading vectors and derivatives. This statement can be checked on each branch in a small ball by replacing a path through the missing hyperplane by a parallel path avoiding it with the same projected coordinates.

\subsubsection*{Orders forced on a definite block}
Suppose the full $K_3$-space is definite, so its angular group preserves a definite form and a lattice and is finite. The following bounds hold in either complex embedding and for either convention for continuation.

\begin{enumerate}
\item An order-four action on $U$ gives at least two nontrivial columns and total fractional order at least $2/3$. The eigenvalues reducing to roots of $X^2+1$ have prime-to-three part of order four. Since the $K_3$-degree is at most three they are $\pm i\zeta_3^j$, a conjugate pair over $K_3$. Their two fractional orders, the fractional parts of $1/4+j/3$ and $3/4+j/3$, sum to $1,2/3,4/3$ for $j=0,1,2$, respectively.
\item A negative transvection gives at least two nontrivial columns and total fractional order at least $2/3$. The separated primary projector to eigenvalues reducing to $-1$ is integral at three and acts as the identity on $U$. If all these eigenvalues were a single $-\zeta_3^j$, then by finite semisimplicity the action there would be $-M^j$, which gives the scalar $-I$ on $U$, impossible. Thus there are at least two distinct eigenvalues among $-1,-\zeta_3,-\zeta_3^2$, of minimum total order $1/6+1/2$, or the three conjugates of a primitive eighteenth root, of total order at least $(1+7+13)/18$.
\item A transvection has total order at least $1/3$. A nonidentity eigenvalue of three-power order must occur in the primary part reducing to eigenvalue one. Otherwise the same separated projector gives the identity on $U$. A third root gives the stated bound and a primitive ninth root gives three conjugates of total order at least $(1+4+7)/9$.\end{enumerate}
One fact also holds without definiteness. An order-four or negative-transvection action on $U$ requires at least two eigenvalues different from one counted with multiplicity in the angular $K_3$-matrix. For order four, the roots of $X^2+1$ already require two dimensions in the reduction at $\pi=1-\zeta_3$, since the two successive factors of the $\pi$-filtration modulo three are identical. For a negative transvection, if only one eigenvalue reduced to $-1$, the associated $K_3$-primary line over the local field would have scalar action $a+b\zeta_3$, $a,b\in\ZZ_3$. The negative primary projector preserves the subquotient by coprime factorization over $\ZZ_3$. On its image the action is $a+bM$, which would be scalar on $U$. In particular on a $K_3$-space of dimension two each of these two kinds of meridians has no fixed vector. In these projector arguments one can work over $\ZZ_3$ on the underlying rational representation. The two coprime primary factors modulo three lift by Hensel factorization. Bézout gives a projector polynomial in the angular lift with integral coefficients, so it preserves the subspaces defining $U$ after reduction, even when $U$ is reducible.

\subsubsection*{Edge and point exclusions}
The two possible holomorphic exponents on the third cyclotomic part are $1/3,2/3$. At an edge this part uses the four real moving dimensions. If definite its determinant degree is at most $4/3$. The highest tangent plane is then the whole transverse space, so a II or III/2 direction uses at least $5/3$ by the strengthened estimate. If mixed, the highest common kernel is a constant line. The lower leading potential depends on just the one quotient coordinate. Its span is a constant positive line, and the orthogonal line is definite as well, so the angular group is finite. The distinguished II or III/2 direction acts on both lines, hence contains the common kernel. Any relevant direction transverse to that kernel would act trivially on the lower line. It could then only be an ordinary transvection on $U$ and would use at least $1/3$ on the higher line, whose degree is $1/3$ and on which the distinguished direction already has positive order. Thus every relevant direction coincides with the distinguished one, contradicting their product being the identity on $U$.

At a point first suppose $n=2$. Write $\gamma$ for the complementary exponent, different from $1/3,2/3$.

\begin{enumerate}
\item If $H_3$ is definite and its exponent is larger than $\gamma$, the two-column degree bound is at most $4/3$. The distinguished direction requires at least $2/3$, so the tangent plane is constant. Only the single hyperplane equal to this plane could carry a II or III/2 action, since any other such hyperplane requires at least $5/3$. With just one such plane, at least three other relevant planes contribute $1/3$ each, again impossible.
\item If $H_3$ is definite and $\gamma$ largest, its derivatives span the entire definite block and kill the constant highest tangent line. Every relevant plane would contain that line, contrary to hypothesis.
\item If $H_3$ is mixed, the highest exponent has multiplicity one. The continuations of the lower $1/3$ derivatives in $H_3$ span either the whole two-dimensional space or a constant positive line. Positivity in the second case follows by restricting to the kernel of any preceding rows. In the first case all relevant planes contain the highest tangent line. In the second case the two Hodge lines in $H_3$ are constant, by orthogonality and conjugation, so angular action is finite there. If $\gamma>2/3$ both lines' derivatives kill the highest tangent line. If $\gamma<2/3$, the higher $H_3$ inverse column has degree $1/3$ with a positive order already required by the II or III/2 plane. As at an edge, no relevant plane transverse to the highest tangent line can then occur.\end{enumerate}
Now let $n=3$. If definite, the degree is at most two. One distinguished plane contributes at least $5/3$ and the prescribed counts of the other relevant planes make the total larger than two. If the lower multiplicity is one, the lower positive line is constant since both the leading vector and its derivatives belong to that line by radial homogeneity and the leading derivative test. Its orthogonal complement is definite. Thus the angular group is finite and the highest holomorphic plane constant. Its tangent plane is constant by the degree $2/3$. All hyperplanes other than this plane act trivially on the lower line. On any of them a II or III/2 action would have two nontrivial columns on the higher block, impossible by the strengthened bound. If just the distinguished plane carries one of these actions, at least three further relevant directions would require at least one in degree on the higher block.

Finally suppose the lower multiplicity is two. The highest tangent line $v$ is constant. The lower derivatives span a positive plane at general angles. If their total continued span is the whole three-space, every relevant plane contains $v$. Otherwise their span is a constant positive plane $Q$, with definite complementary line, and angular action is finite. A II or III/2 plane acts nontrivially on $Q$, so contains $v$. There must also be a relevant plane transverse to $v$. Its action fixes $Q$ pointwise and induces a transvection on $U$. It contributes at least $1/3$ on the complementary line, attaining the degree bound. In particular the distinguished meridian acts trivially on that complementary line. For this meridian the separated projector to eigenvalues reducing to $-1$ or to roots of $X^2+1$, respectively, is therefore precisely the projector to $Q$ in this embedding. The projector is integral at three and induces the identity on $U$. Since the transverse meridian acts trivially on its image, it acts trivially on $U$, a contradiction. This completes the semisimple case without any simplicity assumption on $U$.

\subsection{Nonsemisimple radial action on the third cyclotomic part}\label{subsec:37-3}
Write $M=M_s\exp N$ on $H_3$, $N\ne0$. The weight-one monodromy theorem gives $N^2=0$. The semisimple part gives a $K_3$-structure and $N$ has $K_3$-rank one. Put $B_0=\im N$, a rational isotropic two-plane. The angular group commutes with $M_s,N$. Its action on $B_0$ is a character $\delta$ in the Eisenstein units, since it preserves a lattice and commutes with the field action. By $N$ it acts by the same character on $H_3/\ker N$. The remaining $K_3$-line $\ker N/B_0$, when present, likewise has a unit character. All these eigenvalues reduce to $+1$ or $-1$ at the ramified prime. A III/2 action on $U$ is therefore impossible.

For the distinguished II plane we claim that $\delta$ reduces to $-1$. Otherwise its negative primary spectrum could only come from the residual $K_3$-line. If this line contributes, the corresponding negative primary subspace has rational rank two and $M$ is semisimple on it. The angular lift acts there by $-M^a$ for some $a$, since its character is a negative Eisenstein unit. The projector to this subspace is integral at three since both toric quotients reduce to $+1$. It would induce $-I$ for the meridian on $U$, impossible. This proves the claim. The product of angular meridians on a general projective line of angles is the radial element up to convention, with the degrees of the divisors counted. Since $M_s|_{B_0}$ reduces to $+1$, there is a second distinct angular divisor where $\delta$ reduces to $-1$. Here the distinguished plane has degree one. Both toric characters $\delta,\bar\delta$ are nontrivial at these two divisors.

Use the toric $A$-periods on $B_0$, dropping their logarithmic partners. They have exponents $\alpha=1/3$, $\beta=2/3$. At a point retain one further holomorphic coordinate with exponent $\gamma$.

\begin{enumerate}
\item If $n=3$, use an $M_s$-eigenlift in $\ker N$ of a nonzero residual elliptic eigenperiod. Here $\gamma=\alpha$ or $\beta$. Its angular continuation is the residual character up to adding a multiple of the toric row with the same exponent.
\item If $n=2$, use the separate complementary elliptic coordinate, or the eigenperiod of that pair in the logarithmic case. For a scalar semisimple complement take a projection nonzero at a general limiting elliptic line.\end{enumerate}
At an edge the two transverse toric rows suffice, since the invariant tangential row can be suppressed as in Section~\ref{sec:edges}.

Order the inverse columns by decreasing exponent, placing the pure column first in a tie. Their scales $r^{1-a_i}\ell_r^{-t_i/2}$ from Subsection~\ref{sec:edges-sub3} have strictly decreasing absolute values for $|r|$ small, since a separate logarithmic pair has exponent $1$ or $1/2$. Thus the first inverse column spans a constant line $v$ and the second spans a constant line modulo $v$, by the two degree bounds $1-a_i<1$. In particular at a point these columns span a constant plane.

Adding a multiple of a toric row to a tied pure row leaves the pure inverse column unchanged and changes the toric inverse column only by a multiple of that pure column. For an untied toric column the corresponding normalized squared norm on covectors annihilating the preceding columns is a constant positive multiple of the squared modulus of their evaluation on the column, by the definite monodromy pairing. Its projected entries with finite scalar monodromy are therefore bounded and have orders at least the fractional inverse character.

At an edge the $\alpha$-potential depends on just one base coordinate since its derivative kills $v$. At a point with $\gamma\ge\alpha$, the $\alpha$-toric row is the last in the inverse ordering even in a tie. Its derivative kills the constant plane spanned by the first two columns. Again the potential depends on just one coordinate. By homogeneity it is a nonzero multiple of a $1/3$-power of a linear form. Its only possible divisorial monodromy is along the zero hyperplane of that form. Thus it cannot have nontrivial character at the two distinct divisors found above.

If $\gamma<\alpha$, the first two inverse columns are the $\beta$- and $\alpha$-toric columns. The first and the second projected modulo $v$ are bounded with finite scalar characters, of homogeneous degrees $1/3,2/3$. At any angular divisor with $\delta$ negative on reduction their fractional inverse orders add to one, since the characters are conjugate. Restricting to a general projective line of angles therefore gives total order at least two, greater than the combined degree one. This completes the local exclusions.

\subsection{Order four and the two-cluster lasso calculation}\label{subsec:37-4}
Suppose a III/2 plane $D$ is active on a layer with only linear active components and some nonlinear weight $y_0$ has a different three-adic valuation. Its angular divisor has degree three. A triple line is impossible by the edge result. For a double and a single line, take the point of intersection. The product of the other incident meridians at the double line acts by $T^2=-I$ on $U$, requiring at least two other relevant planes there since no single meridian acts by this scalar. At least one further relevant plane meets the single line. Thus at least four relevant planes occur, and they cannot all contain one line. This is excluded by Subsections~\ref{subsec:37-2}--\ref{subsec:37-3}.

It remains to exclude three simple lines. We use the integral parabolic pairing. Take an oriented basis $e,Te$ of the moving plane with $|\lambda(e,Te)|=2g$. For $b=g,2g$ use respectively $u=e,(T-1)e$. Then
\displaybox{\lambda(u,\Lambda)\subset b\ZZ,\qquad
             |\lambda(u,Tu)|=2b.}
Take a generic plane slice and a line approaching its intersection with $D$, keeping the intersection point $z$ with $D$ fixed at an ordinary point. The other punctures form clusters. At two chosen simple zeros the zero-normal-winding cluster products act by $T$ on $E$ over the integers. Indeed their contours may be taken sufficiently close to $D$ and have the same character on the leading period as the normal meridian. The centralizer is the order-four rotation group. The products and the meridian at $z$ preserve the moving plane and commute there, so the same comparison holds in the preceding-product coordinates of the parabolic presentation.

Make two lasso cycles at each of the two clusters by carrying $u,Tu$ from $z$ around the cluster back to $z$, with integral caps at $z$. Their classes lie in $W\cap L$ by Lemma~\ref{ang:lasso}, since each cluster acts on $E$ by $T$ and $E=(T-1)\Lambda$.

For the intersection calculation one may collapse a whole cluster to one puncture. An entry at the collapsed puncture is expanded into the transported coboundary entries of the same lifting vector. The triangular formula of Section~\ref{sec:parabolic} is unchanged by this operation since a coboundary pairs against a cluster tuple by pairing its lift with the sum of the entries. In collapsed coordinates each lasso has just two nonzero entries $x,-x$ at $z$ and its cluster, with $x=(T-1)u$ or $Tx$, up to powers of $T$ absorbed in the initial vector. Write $B_T(x,y)=\lambda((T-1)^{-1}x,y)$. One has
$|B_T(x,x)|=|B_T(x,Tx)|=2b$.
Order the collapsed punctures with $z$ first. For two lassos at the same cluster the pairing is $2B_T(x,y)+\lambda(x,y)$ up to the overall sign. For distinct clusters the only common diagonal term is $B_T(x,y)$ at $z$. The strict triangle contributes zero if the first lasso closes before the second one, and $\lambda(x,y)$ in the reverse order, giving $B_T(y,x)$ in the latter case. Thus all four classes have square $4b$. The two classes at either cluster are orthogonal and all four cross pairings are $\pm2b$. Indeed $B_T(x,Tx)=-\lambda(u,Tu)$ and $\lambda(x,Tx)=2\lambda(u,Tu)$, since $T^2=-1$ on $E$.

Every such lasso pairs with all $L$ in multiples of $b$, since in the expanded presentation the inverse lifts are transports of $u$ or $Tu$ up to signs. The same divisibility holds in the strict triangle. A transported nonlinear arc of weight $y_0$ pairs with all $L$ in multiples of $y_0$. Put
\displaybox{c_0=\frac{b y_0}{\gcd(b,y_0)^2}.}
Divide the four lassos by $\sqrt{4b}$ and multiply the arc by $\sqrt{4b}/\operatorname{lcm}(b,y_0)$. The resulting unit lassos meet the rescaled arc integrally and the arc has square $8/c_0$. If $c_0\ge6$, this square is at most $4/3$. A nonzero pairing must be $\pm1$. Subtracting the corresponding signed unit lasso then leaves square at most $1/3$, yet the remainder has nonintegral half-integer pairings with both members of the opposite orthonormal pair. Bessel's inequality forces square at least $(1/2)^2+(1/2)^2=1/2$, impossible. Some nonzero pairing occurs by rational simplicity and the spanning orbit of the nonlinear arc.

Both values of $c_0$ for $b=g,2g$ are divisible by three under the assumed valuation difference. One is even, so one is at least six, a contradiction. Thus no III/2 meridian is active on such a layer.

\subsection{Order six and a lasso of square \texorpdfstring{$2g$}{2g}}\label{subsec:37-5}
Let $D$ be an active II plane on a layer with only linear active components and with a nonlinear weight on another layer. We have just excluded III/2. Its angular divisor has degree five. A single line of order five contradicts the edge result. For two lines the orders are $1+4$ or $2+3$. At their intersection each line needs at least one further relevant plane since the product of the other meridians there acts as $T^j$ on $U$. These planes together with $D$ cannot all belong to one pencil. If at least one other II plane is relevant, the count with two II planes suffices in the point result. Otherwise the odd line needs at least two further relevant planes since a single ordinary transvection cannot give $T^j$ for odd $j$. The even line needs at least one more, giving the other point exclusion.

Thus there are at least three lines in the support, and one has multiplicity one since the total degree is five. At such a line take the lasso $v(e)$ carrying a shortest vector of $E$. The row $\mathrm{II}$ with $j=1$ and the divisibility calculation of Subsection~\ref{sec:edges-sub4} give
\[
v(e)\in W\cap L,\qquad (v(e),v(e))=2g,\qquad (v(e),L)\subset g\ZZ .
\]
This plane contributes two entries of weight $g$.

\subsection{The two extremal valuations}\label{sec:angularII-sub6}
\begin{proof}[Proof of Proposition~\ref{prop:three-extreme-six}]\leavevmode\phantomsection\label{pr:prop:three-extreme-six}
The gcd of all formal weights is one by moving generation and primitivity. Put $m_0=v_3(M_{\mathrm{wt}})>0$. Consider either $k=0$ or $k=m_0$. If a nonlinear prime contributes a weight $b$ of valuation $k$, its degree is at least two and the tangent arc of that weight gives the required vector by Section~\ref{sec:parabolic}. Otherwise all the formal entries of that valuation belong to linear primes. A different valuation occurs on a nonlinear prime by hypothesis. In this case Subsections~\ref{subsec:37-4}--\ref{subsec:37-5} supply the desired conclusion if an additive II or III/2 type occurs. We must rule out the case of only $I_1$ and IV/3 entries on the selected extreme.

\smallskip\noindent\emph{Nonzero projections and signs.}
At the bottom a nodal axis is nonzero by its divisibility. At $\mathrm{IV}/3$ use $f=(T-1)e$ and $\lambda(e,f)=3g$ as in Subsection~\ref{sec:edges-sub1}. The formula from orthogonal projection to the moving plane is
\displaybox{(T-1)x=-\lambda(e,x)e/g-
        \big[\lambda(f,x)/(3g)+\lambda(e,x)/g\big]f .}
On the bottom layer only the short IV weight $g$ can occur and its residue axis $e$ is nonzero. On the highest moving layer only the long IV weight $3g$ can occur, giving the residue axis $f$.

At $k=m_0$ write $v$ for the primitive node or long IV vector. The class $v/3$ is nonzero in the polarization kernel. Every strictly lower weight fixes it by divisibility, using the displayed formula in the IV case. At highest weights only the normalized pairing on $G$ enters. For example, for an upper IV axis $f'$ of weight $3g'$ with $v_3(3g')=m_0$, the coefficient of $e'$ and the term involving $\lambda(e',v)/g'$ vanish modulo three. The only remaining coefficient is $-\lambda(f',v)/(3g')$, which vanishes exactly when the two projections are orthogonal. Thus if the top projection were zero, or if it were fixed by all active transvections, then $v/3$ would be globally fixed. Its specialization would fix the fourfold over that plane, impossible by the fixed-fourfold and specialization arguments of Section~\ref{sec:edges}. This also treats the possibility that the alternating elementary divisors have valuations above $m_0$.

A nontrivial sign of a node is detected on its nonzero axis. For IV/3 the generator $-T^{-1}$ of the moving centralizer acts by $-1$ on either residue axis. Thus the odd components of the degree-two or degree-four sign divisor lie on lines of the active arrangement. Lemma~\ref{lem:three-sign-six}, including the case of type $\mathrm{IV}/3$, then gives polarization type $(1,1,3)$ or $(1,3,3)$. Both are excluded below independently of the proposition.

We may therefore suppose all signs trivial. For the chosen layer, Proposition~\ref{prop:four-reflections-six} applies, since its only nonidentity meridians are now transvections of linear $I_1$ or IV/3 components. It asserts that the local group at a general point of any intersection line fixes the incident axis vectors pointwise.

For IV/3 the comparison in that proposition uses the residue axis, so the even sign suffices. In the complement of the active planes any change of the path inside the cluster at the chosen plane adds at most powers of its own transvection, which fixes that axis.

It follows that every local edge group fixes the designated vector. A general line displaced slightly from a general line of the plane yields generating meridians in clusters around these edges, with transport near the plane preserving the vector. Hence the entire monodromy group fixes it. At the bottom this contradicts vanishing generation and nondegeneracy. At the top it gives the order-three specialization contradiction just proved.

\smallskip\noindent\emph{The small degrees from the sign-change result.}
Lemma~\ref{lem:type113-six} excludes type $(1,1,3)$. Suppose the type is $(1,3,3)$. Let $n_i$ count the entries of weight $i$. We have
\displaybox{A_0=36t=3n_1+n_3,\qquad H_0=12h=n_1+3n_3=3A_0-8n_1.}
Since $480D=5A_0^3/54\in\ZZ$, we have $6\mid A_0$. The bounds $18<D=9t^3\le192/5$ give $A_0\in\{48,54\}$. For the line bundle of fibre multiplicity two and its twist by $\ell$, Riemann--Roch gives $P(z),P(z+2)\in\ZZ$ for $z=H_0/6$, where
$P(z)=d z^3/6+d t z^2/2+(d t^2/3+4/t)z+4$.
Here $3z$ is integral. For $t=4/3$ the difference is $9z^2+42z+158/3$, and for $t=3/2$ it is $9z^2+45z+347/6$. Since $3z$ is integral, all the terms of positive degree in $z$ are integral in both expressions, while neither constant term is integral.

\smallskip\noindent\emph{Comparison of the weights.}
We have supplied vectors for the two extremal valuations. By simplicity move them so their pairing is nonzero. For their weights $y,z$ in increasing order of three-valuation, its absolute value is at least $\operatorname{lcm}(y,z)$. Cauchy--Schwarz therefore gives
\displaybox{\frac{yz}{\gcd(y,z)^2}\le4 .}
After dividing by the gcd the remaining positive coprime factors have product at most four and the second is divisible by three. They are therefore one and three, forcing $m_0=1$ and $z=3y$. Comparing any nonlinear weight with the supplied opposite weight shows that every nonlinear weight belongs to this pair. The formal multiplicities were established separately for each vector. By the prime-$\ge5$ exclusion in Section~\ref{sec:edges}, $y$ is a power of two.
\end{proof}

The integral splitting argument of Section~\ref{sec:parabolic} uses only the squares, divisibilities and spanning orbits. It gives $L=(W\cap L)\perp T$ and $W\cap L\simeq yA_2^s$ with the positive sign for the form on $W$. It does not require a reflection at a linear lasso. Monodromy permutes the factors transitively by rational simplicity. The stabilizer of a factor acts rationally irreducibly, since any preserved rational line would give an invariant proper sum of transported lines. Such a subgroup of $\Aut(A_2)$ contains a rotation of order three, since otherwise it is an elementary abelian two-group. Thus the labels of either length in Section~\ref{sec:triples} are transitive up to sign.

\section{\texorpdfstring{Excluding type $(1,1,3)$}{Excluding type (1,1,3)}}\label{sec:113}

In this section, we exclude the remaining degree-three polarization by a product of odd theta values.

\begin{lemma}\label{lem:type113-six}
The primitive polarization of a sixfold as in Section~\ref{sec:arithmetic} does not have type $(1,1,3)$.
\end{lemma}
\begin{proof}
Suppose the type is $(1,1,3)$. Since $M\mid3$, the weights belong to $\{1,3\}$. Let $n_i$ count the entries of weight $i$. Put
\displaybox{A_0=36t=3n_1+n_3,\qquad H_0=12h=n_1+3n_3=3A_0-8n_1.}
Since $480D=5A_0^3/162\in\ZZ$, we have $18\mid A_0$. Thus $18<D=3t^3\le192/5$ gives $A_0=72$ and $t=2$. The Riemann--Roch polynomial is $P(z)=(z+2)^3/2$. If $n_3=0$, then $N=24$, $h=2$ and $M=1$. For the line bundle of fibre multiplicity two twisted once by $\ell$, \eqref{eq:arithmetic-7} of Section~\ref{sec:arithmetic} gives $3\mid P(6)=256$, a contradiction.

For $z=H_0/6$, the condition $P(z)\in\ZZ$ implies $z+2\in2\ZZ$. Thus $12\mid H_0$ and $8\mid H_0$. As $n_3>0$, we have $H_0>A_0/3=24$. The section inequality gives $x^3\le(192/5)^2<(57/5)^3$, whence $H_0=6x<342/5$. It follows that $H_0=48$. If $b=1$, then $q(\theta+\ell)/2=h/2+1=3$, contradicting $P(3)=125/2$. We obtain
\displaybox{12t=24,\qquad N=30,\qquad n_1=21,\qquad n_3=9,\qquad b=2.}

\smallskip\noindent\emph{Odd theta values.}
Let $A$ be the simple geometric generic fibre, with primitive polarization $\lambda$ and $K=\ker\lambda$. For each line $H\subset K\simeq\FF_3^2$, write $J=A/H$ with its descended principal polarization. Let $\eta$ generate $K/H\subset J[3]$, corresponding to a nontrivial character of $A\to J$. Consider the product of the values at $\eta$ of the $28$ odd theta functions on $J$, with the exponential normalization giving theta constants with rational characteristics. The sign of $\eta$ is immaterial up to the theta multipliers, since each odd section changes sign under inversion and there are $28$ of them. We multiply over the four $H$ and divide degrees and orders by four. At a branch point take a common base change separating the four choices and divide each order by the ramification index. A sufficiently divisible power removes the finite multipliers by the theta transformation law. Each theta constant has Hodge weight $1/2$. On a common cover fixing $H$ the isogeny identifies the rational variations and hence the unipotent or good Hodge extensions. We count orders in the pullback of the original upper extension. At a finite meridian of order $h_0$, Lemma~\ref{lem:height-hodge} adds $14/h_0$ to the order in the good determinant frame. At a node the two extensions coincide. Thus the normalized degree is
\[
  \frac{1}{4}\sum_{H\subset K,\ |H|=3}\frac{28}{2}\deg\cO_{\PP^1}(4)=56.
\]

We claim generic nonvanishing. Work over an algebraic closure of the generic field, or at a very general complex fibre after spreading out the finite choices of torsion points and theta divisors. Suppose $\Theta_\kappa$ is an odd theta divisor containing $\eta$. Then $0,\pm\eta\in\Theta_\kappa$. Thus all three sections of its pullback to $A$ vanish at the origin by the character decomposition of the étale pushforward. Consider the intersection $Z=\Theta_\kappa\cap(\Theta_\kappa+\eta)\cap(\Theta_\kappa-\eta)$. The theta divisor is irreducible since the principally polarized variety is simple. Its stabilizer is trivial by principality, so the first two divisors intersect properly. If $Z$ contained a curve, the reduced union of its curve components would be invariant by translation by $\eta$, of degree at most $\Theta_\kappa^3=6$. Its image in $J/\langle\eta\rangle$ would have degree at most six for the polarization of type $(1,3,3)$ pulling back to $3[\Theta_\kappa]$, by the projection formula. Indeed, if $\pi'$ is this quotient and $Z_1$ the invariant reduced curve, then $\pi'_*[Z_1]=3[\pi'(Z_1)]$ and $\pi'^*L=3[\Theta_\kappa]$ numerically. This type follows by adjoining a third of the first basis vector in a symplectic basis adapted to $\eta$.

In fact every integral curve $C$ on a simple polarized abelian threefold $(B,L)$ with $d'=L^3/6$ satisfies $L\cdot C\ge3(d')^{1/3}$. The alternating form $Q(u,v)=\int_Cu\wedge v$ on $H^1(B,\ZZ)$ is positive in the Hodge sense and nondegenerate, since $C$ generates $B$. Take a real coframe $x_i,y_i$ adapted to the complex structure, with $c_1(L)=\sum_i x_i\wedge y_i$, diagonalizing $Q$ with $Q(x_i,y_j)=\alpha_i\delta_{ij}$ and $\alpha_i>0$. The determinant of this coframe in integral coordinates is $d'$ by taking the third exterior power of $c_1(L)$. Thus
\displaybox{L\cdot C=\sum_i\alpha_i\ge3\bigg(\prod_i\alpha_i\bigg)^{1/3}
=3\big(d'|\Pf(Q)|\big)^{1/3}\ge3(d')^{1/3}.}
For $d'=9$ this exceeds six.

Hence $Z$ is zero-dimensional. Its three local equations are a regular sequence in the smooth threefold, so its length is the intersection number $\Theta_\kappa^3=6$. The local length at zero is at least two. Indeed the two translated gradients there are dependent by symmetry, so the three local equations cannot generate the maximal ideal of the smooth threefold. By translation invariance, the same holds at $\pm\eta$. A second odd theta divisor containing $\eta$ would therefore give another orbit in $Z$, translated by a nonzero element of $J[2]$, which is impossible. More explicitly, if the second divisor is $\Theta_\kappa+\epsilon$, then $\epsilon+\langle\eta\rangle\subset Z$ and $\epsilon\notin\langle\eta\rangle$.

Each set of symmetric representatives is a torsor for the two-torsion of the corresponding dual abelian variety. Pullback by the odd-degree isogeny induces an isomorphism on these two-torsion groups and hence a bijection on the torsors. Normalized inversion pulls back to normalized inversion, preserving the quadratic refinements. The condition that all sections vanish at zero is equivalent to $0,\pm\eta\in\Theta_\kappa$ by the three character summands. Thus for one fixed $H$ there is at most one odd bundle representing $\lambda$ on $A$ with this base point. Since every symmetric representative on $A$ occurs for this fixed $H$, uniqueness concerns the bundle on $A$ itself. This base point condition is intrinsic on the geometric generic fibre. The unique odd representative satisfying it is fixed by the generic Galois group, even when the group permutes the choices of $H$. Rigidification at the origin gives descent and divisor closure gives a line bundle of primitive fibre multiplicity on $X$, contradicting $b=2$.

\smallskip\noindent\emph{Divisorial orders.}
At a node let $e$ be the primitive vanishing vector, of divisibility $s\in\{1,3\}$. If the primitive vector on $J$ is $e'=e/r$, the transvection formula gives width $r^2/s$, and the transverse shift of $\eta$ is its pairing with $e'$ modulo one. Width is computed after a meridian power preserving $H$, divided by that power. A theta constant with total shift $\epsilon$ in this coordinate contributes at least $\tfrac{r^2}{2s}\min_{m\in\ZZ}(m+\epsilon)^2$ by Fourier expansion. Of the $28$ odd characteristics, $16$ have half-shift in this coordinate, since for each of the $16$ complementary characteristics there is exactly one compatible second bit. The other $12$ have zero shift, with an odd complementary characteristic and either second bit.

The lattice of $J$ is the inverse image of $H$ in $\Lambda^\#$, so $r=3$ precisely when $e/3\bmod\Lambda$ belongs to $H$. If $s=1$, then $r=1$ and the shift of $\eta$ is zero by integrality of its pairing with $e$. The total order is at least $16/8=2$. If $s=3$ and $H=\langle e/3\rangle$, then $r=3$ and the shift of $\eta$ is $\pm1/3$. Indeed the nonzero pairing of $K/H$ with $H$ has order three. The two distances to an integer are $1/3$ and $1/6$, so the order is at least $\tfrac32(12/9+16/36)=8/3$. Otherwise $s=3,\ r=1,\ \eta=\pm e/3$ on $J$. The $16$ half-shifted terms contribute at least $16/24$. For the other twelve the central Fourier coefficient vanishes, since the complementary genus-two characteristic is odd at zero. Hence each contributes at least $1/6$, giving again $8/3$.

At a divisor of type II the Hodge correction is $14/6$. The moving lattice splits off integrally since $T-1$ is unimodular there. At the stable limit this is a splitting of Hodge structures by the distinct characters. As the full kernel $K$ is on just one factor, each principalization preserves the product at the limit. For weight one, $\eta$ lies on the complementary surface, so the ten terms odd on the elliptic factor and even on the surface vanish at the split limit. For weight three, $\eta$ lies on the elliptic factor, so the eighteen terms even on that factor and odd on the surface vanish there. Each contributes at least $5/6$ by \eqref{eq:all-radonhigher-B} with $k=6$, since the normalized rational characteristics are constant in a flat frame on the stable cover. Both lower bounds exceed the sum of the two corresponding nodal bounds. At type IV/3 the Hodge correction alone is $14/3=2+8/3$. Type III/2 is excluded by $M\mid3$. The Fourier expansions at nodes and holomorphy on the good covers show that no point contributes a negative order.
Consequently $56\ge 2\cdot21+\tfrac83\cdot9=66$, a contradiction.
\end{proof}

\section{Mixed weights}\label{sec:mixed}

In this section, we bound the weights and the elementary divisors when $3\mid M$ using the two orbits of Proposition~\ref{prop:three-extreme-six}.

\subsection{Integral labels and the polarization pairing}
We first give a consequence of \eqref{eq:orbit} independent of the weights. Let $L$ be the integral parabolic lattice and $W$ its variable rational summand of rank $w>0$, with the positive definite form obtained by changing the sign. Put $K=\ker\lambda$, let $G\subset K$ be the fixed translations and set $S=G^\perp$ for the Weil pairing.
\begin{lemma}\label{lem:six-integral-labels}
Let $\cO\subset L\cap W$ be a finite monodromy orbit, $m\in\cO$ and $C=|\cO|\,\|m\|^2/w$. Then
\begin{enumerate}
\item $C\in\ZZ$.
\item The dual section associated to $m$ on a general punctured line lifts canonically to $A/G$ in the family of labelled lines.
\item $CS\subset G$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{eq:orbit}, evaluation on the normalized complete curve of labels induces $C\lambda$ on $H^1(A_b^\vee,\ZZ)=\Lambda_b$. Primitivity of $\lambda$ gives $C\in\ZZ$.

On a general punctured line $C^\circ$, differences of local logarithms represent the mixed Leray class of the section. The obstruction to lifting through $\lambda\colon A\to A^\vee$ is its image under
\[
 H^1(C^\circ,\Lambda^\vee)\longrightarrow H^1(C^\circ,K),
 \qquad K=\Lambda^\vee/\lambda\Lambda .
\]
Indeed one lifts the logarithms through the differential of $\lambda$ and takes differences on overlaps. The class lies in the image of $H^1(C^\circ,\Lambda)$ by Section~\ref{sec:all-linecomparison} and integrality of $m$, since the dual parabolic group is torsion free by Section~\ref{sec:parabolic}. Hence the obstruction vanishes. The lifts differ by fixed translations, which form the same group $G$ on every general line by the Lefschetz theorem.

For the family assertion, pull the isogeny back by the dual section on the tautological punctured line over the label cover. The result is finite étale. Its fibre over each general parameter is a finite cover of the punctured line, and the lifts are exactly the components of degree one. After shrinking the parameter open the punctured lines form a topological fibre bundle, so the finite sets of such components form a finite covering of the parameter space. It is algebraic by Riemann existence. The chosen component over this cover gives a degree-one finite étale map to the tautological punctured line, hence an algebraic lift. Any two lifts differ by a section of the kernel on the line, thus by an element of $G$. Passing to $A/G$ gives descent.

Identify $\Lambda^\vee$ with the $\lambda$-dual lattice in $\Lambda_\QQ$ and write $\Lambda_G$ for the inverse image of $G$ in $\Lambda^\vee$. The descended evaluation extends over the complete normalized curve of labels by properness. Its pairing on $H^1(A_b/G,\ZZ)=\Lambda_G^\vee$ restricts to $C\lambda$ on the finite-index sublattice $\Lambda$, by composition with $A_b/G\to A_b^\vee$. Thus $C\lambda$ is integral on $\Lambda_G^\vee$. Since $\Lambda_G^\vee/\Lambda=G^\perp=S$, this gives $CS\subset S^\perp=G$.
\end{proof}

\subsection{The two orbits and a bound on \texorpdfstring{$M$}{M}}\label{sec:mixed-sub1}
Assume $3\mid M$. By Propositions~\ref{prop:nonlinear-prime-six} and \ref{prop:three-extreme-six}, there are two spanning orbits of integral vectors in the moving lattice $W$ with weights $y,3y$. This means that, with the positive sign, the vectors have squares $2y,6y$ and pair with the entire integral parabolic lattice $L$ in multiples of $y,3y$ respectively. We use the orbits supplied by tangencies or by the linear-component argument, with each weight contributing at least two formal entries on a general line. A single linear type II prime of the corresponding weight also supplies two entries.

The \hyperref[sec:parabolic]{parabolic splitting} gives $L=W_{\ZZ}\perp T$ with $W_{\ZZ}=-y A_2^{\,s}$, $w=\rk W=2s$. Every nonlinear formal weight is either $y$ or $3y$, by the reduced-ratio bound against both.

Use the \hyperref[sec:radon]{integral evaluation formula} \eqref{eq:orbit} on all six long vectors per block divided by $3y$, including both sign orbits if the set is disconnected. Their square in the positive metric is $2/(3y)$, so the coefficient is
\displaybox{C=\frac{6s}{2s}\frac{2}{3y}=\frac{2}{y}.}
On a block the sum of the six tensors is self-adjoint and commutes with rotation through $2\pi/3$, hence is scalar. The scalar is the same on all blocks. Since the original polarization $\lambda$ is primitive, $C$ is integral and $y=1$ or $2$.

The $6s$ short roots form a union of monodromy orbits in $L$. Summing the coefficients of Lemma~\ref{lem:six-integral-labels} gives $(6s)(2y)/(2s)=6y$. Hence
\begin{equation}\label{eq:mixed-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 6y S\subset G,\qquad c\mid 6yk,\qquad k=|G|.$}
\end{equation}
For the second assertion, the inverse image of $S$ has index $k$ in $\Lambda^\vee$. Its intersection with the last elementary two-plane has index $k'$ dividing $k$, and the absolute pairing of a basis of this intersection equals $k'/c$. Hence $6yk'/c$ is integral and $c\mid6yk$.

In particular
\begin{equation}\label{eq:mixed-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 3y\mid M\mid12y.$}
\end{equation}
The first divisibility holds since $3y$ is itself a weight. For the second, $S$ is the sum of the meridional images on $K$. A nonlinear component already has exponent dividing $3y$. Over a linear node every element of its meridional image is toric. By \eqref{eq:mixed-1} its $6y$-multiple is fixed. It has order at most two by Lemmas~\ref{lem:stein-fixed-six} and~\ref{lem:order-fixed-six}, since a toric translation fixes the entire singular stratum and hence a fourfold over the plane.

At an additive component, the meridional image is contained in $E_{\QQ}/E$, where $E$ is the moving lattice. Its $6y$-multiple lies in $(T_i-1)^{-1}E/E$, of order $j=1,2,3$. For $j=3$ a nonzero element of this cyclic group fixes the singular stratum by Subsection~\ref{sec:heights-sub2}. At a plane this contradicts Lemma~\ref{lem:order-fixed-six}. Thus $12y$ annihilates every meridional image, proving \eqref{eq:mixed-2}.
\subsection{The equations for the multiplicities}\label{sec:six-counts}
We need numerical restrictions in the mixed case only for $y=1$. Indeed Lemma~\ref{lem:triplet-bound-six} treats rank-two evaluation for $y=2$, and the argument of Section~\ref{sec:mixedrank1} for this value of $y$ is independent of $w$. Assume $y=1$, so $M=3,6,12$. We also give the calculation used for the powers of two in Section~\ref{sec:pure}.

Write $n_i$ for the multiplicity of the weight $i\mid M$ in this subsection. Put
\[
 N=\sum_{i\mid M} n_i,\qquad U=12Mt=\sum_{i\mid M}(M/i)n_i,\qquad H=12h=\sum_{i\mid M}i n_i.
\]
By Section~\ref{sec:arithmetic}, take $16\le N\le36$, $c=M c_0$ with $1\le c_0\le16$, and $a\mid c$. Put
\[
 k_0=\left(\frac{a c_0}{\gcd(a,M)}\right)^2,\qquad
 d=ac,\qquad t=\frac{A'}{B'},\qquad \gcd(A',B')=1.
\]
We require $k_0\le262$, $B'\mid12M$, $(B')^3\mid120d$, $18<D=dt^3\le192/5$ and $16\le U\le36M$. In fact $A'\in\{1,2,3,4,6,8,12,16\}$.
Indeed $(A')^3\le120D\le4608$. If $A'=9$, then $B'$ is a power of two since $B'\mid12M$. Thus the integer $120d/(B')^3$ is divisible by $15$, giving $120D\ge15\cdot9^3>4608$. The integers at most $16$ with prime divisors in $\{2,3\}$ and different from nine are exactly the listed values. If a prime $p\ge5$ divides $A'$, subtract the indices at $z=H/6$ and $z=H/6+2$ in \eqref{eq:arithmetic-1} of Section~\ref{sec:arithmetic}. The contribution from $4(1+z/t)$ is $8/t$, whereas the difference of the cubic terms is $p$-integral, a contradiction.

Let $\nu_i$ be the lower bounds on $n_i$ used in the calculation. In the mixed case take $\nu_1=\nu_3=2$ and all other $\nu_i=0$. Only in the mixed case impose $B_2,B_3\ge0$, since the lattice denoted by $H$ in Section~\ref{sec:parabolic} is then $T^\vee$ by the integral splitting. In these tests we use
\[
 B_p=\max\left(0,\left\lfloor\frac{v_p(D/6)}{3}\right\rfloor,
 \left\lfloor\frac{v_p(D/6)-v_p(4)}{2}\right\rfloor\right)-v_p(t).
\] For the binary case the lower bounds are given in Section~\ref{sec:pure}. Subtract the indicated entries and put
\[
 N_0=\sum_i\nu_i,\qquad H_0=\sum_i i\nu_i,\qquad
 u=U-\sum_i(M/i)\nu_i.
\]
The residual number of entries lies between $l=\max(16-N_0,\lceil u/M\rceil)$ and $\min(36-N_0,u)$. Hence we require
\[
 16-N_0\le u\le M(36-N_0),\qquad
 \max\{u/M,Ml^2/u\}\le H-H_0\le Mu.
\]
For the residual multiplicities $f_i=n_i-\nu_i$ we have $u(H-H_0)=M(\sum f_i/i)(\sum if_i)\ge M(\sum f_i)^2\ge Ml^2$. The other bounds follow from $1\le i\le M$. Here $N_0\le10<16$, so $u>0$. For the integer $H$ we also use
\[
 \max\{16,12t,256/(12t)\}\le H<684/(5t),\qquad k_0 E(4)\le24,
\]
where $x=tH/12$ in \eqref{eq:arithmetic-4} of Section~\ref{sec:arithmetic}. Indeed $x^3\le(192/5)^2<(57/5)^3$.

For a line bundle of fibre class $b'\lambda$, normalized to be trivial on the section, apply \eqref{eq:arithmetic-7} of Section~\ref{sec:arithmetic} to the bundle and its twist by $\ell$. More explicitly, put $V=\gcd(a,b'M^2)\gcd(c,b'M^2)$ and require
\begin{equation}\label{eq:six-index-short}
 \frac V6 (z+t)\left(z^2+2tz+\frac{24}{dt}\right)\in\ZZ,\qquad
 z=\frac{(b')^2H}{24}+jb',\qquad j=0,1.
\end{equation}
For $y=1$ take $b'=1$ when $a$ is even. For odd $a$ take $b'=2$ and also $b'=1$ if $B_2=0$. Indeed $B_2=0$ makes $T^\vee$ even at two, so $T$ and $L$ are even and the parity criterion of Section~\ref{sec:parabolic} applies. For the binary case take $b'=2$, and also $b'=1$ if $a$ is even.

For each $M$ first range over $c_0=1,\ldots,16$ and $a\mid Mc_0$. For each surviving pair take the listed numerators $A'$ and the positive divisors $B'$ of $12M$, retaining only coprime pairs. This counts each triple once since $U=12MA'/B'$ is then determined. For each triple range over the integers in the intersection of the two displayed intervals for $H$, respecting the strict upper endpoint. For the section test, including the boundary case, use the following three polynomial inequalities with $A=(r+1)/(r+4)$ and $k=k_0$, $r=4$.
\[
 AD\le24,\qquad kAx^3\le24D,\qquad
 kDx(1-x+Ax)^2\le(24-AD)(24D-kAx^3).
\]
The first column after $M$ counts triples $(a,c,t)$ through the bounds on $u$. The next counts the extensions by $H$ through $k_0E(4)\le24$. The last two columns count these extensions after \eqref{eq:six-index-short} at $j=0$ and then also at $j=1$.
\[
\begin{array}{c|rrrr}
 M & (a,c,t)& (a,c,t,H)& j=0& j=0,1\\ \hline
3&25&227&10&6\\
6&45&800&39&28\\
12&67&1515&107&76\\ \hline
1&14&13&6&4\\
2&20&169&10&10\\
4&25&398&39&35\\
8&33&511&71&68\\
16&17&445&72&71\\
32&19&226&40&40\\
64&8&38&6&6
\end{array}
\]
For the divisions in this table write $Z=(b')^2H+24jb'$. After multiplication by $6\cdot24^3(B')^2d A'$, the expression in \eqref{eq:six-index-short} has numerator
\[
 V(B'Z+24A')\bigl(d A' Z(B'Z+48A')+24^3(B')^2\bigr).
\]
Thus the two columns follow by taking remainders of cubics in $H$. Equivalently, for each cubic $P$ start with $P,\Delta P,\Delta^2P,\Delta^3P$ at the lower endpoint, where $\Delta P(H)=P(H+1)-P(H)$. At each successive integer replace $(a_0,a_1,a_2,a_3)$ simultaneously by $(a_0+a_1,a_1+a_2,a_2+a_3,a_3)$ modulo the displayed denominator. The first coordinate must be zero for every prescribed $b'$ and $j$.

We give the count for fixed $M,U,H$. Introduce variables $X_i$ for $i\mid M$. For $I$ a subset of the divisors of $M$, put
\[
 F_I(u,v,l')=\sum_{\substack{\sum_{i\in I}(M/i)f_i=u,\ \sum_{i\in I}i f_i=v\\
                              f_i\ge0,\ \sum_{i\in I}f_i=l'}}
                  \prod_{i\in I}X_i^{f_i}.
\]
The polynomial is zero for a negative argument and $F_\varnothing$ is one at $(0,0,0)$ and zero elsewhere. Separating the multiplicity of $j=\max I$ gives
\begin{equation}\label{eq:six-mult-rec}
 F_I(u,v,l')=\sum_{b=0}^{\min(l',\lfloor uj/M\rfloor,\lfloor v/j\rfloor)}
 X_j^b F_{I\setminus\{j\}}(u-bM/j,v-bj,l'-b).
\end{equation}
In particular for $I=\{1,j\}$ with $j>1$ the only possible exponents are
\[
 f_j=\frac{Mv-u}{Mj-M/j},\qquad f_1=v-j f_j.
\]
They must be nonnegative integers of sum $l'$. This also gives $F_{\{1\}}$ directly by imposing $v=l'$, $u=Ml'$. For the full divisor set take the sum of \eqref{eq:six-mult-rec} at $v=H-H_0$ over $l\le l'\le\min(36-N_0,u)$, multiply by $\prod_i X_i^{\nu_i}$, and keep the monomials for which $\operatorname{lcm}\{i:n_i>0\}=M$. Here and in the binary table the index $i$ of $X_i$ is the weight itself. Every multiplicity vector occurs once, since its exponents determine every term chosen in the recurrence.

\subsection{The discriminant in the case \texorpdfstring{$y=1$}{y=1}}
For each such monomial, put $e_p=\sum_i n_i v_p(i)$, $s_p=v_p(d^2/k)$ and
\[
 k_1=k_0\prod_{p=2,3}p^{\max\{0,2v_p(d)-v_p(k_0)-\lfloor e_p/2\rfloor\}}.
\]
Indeed \eqref{eq:parabolic-4} of Section~\ref{sec:parabolic} gives $v_p(|\operatorname{disc}L|)=e_p-2s_p\ge0$. Thus $v_p(k)\ge2v_p(d)-\lfloor e_p/2\rfloor$ in addition to $k_0\mid k$, proving $k_1\mid k$. The exponent of $S$ is $M$, so $M\mid d^2/k$. Take the multiples of $k_1$ dividing $d^2/M$ with $c\mid6k$ and $k E(4)\le24$. For each even $2\le w\le N-14$, put $r=N-10-w$ and impose the same three polynomial inequalities with this $r$ and the chosen $k$.

Since $L=W_{\ZZ}\perp T$ and $W_{\ZZ}\cong-A_2^{w/2}$, the absolute discriminant of $T$ is $2^{m_2}3^{m_3}$, where $m_2=e_2-2s_2$, $m_3=e_3-2s_3-w/2$.
Since $T$ is an orthogonal direct summand of $L$, its discriminant group is killed by $M$, so for $h_0=r-2$ the denominator bounds of Section~\ref{sec:parabolic} give, for $p=2,3$,
\[
 0\le m_p\le h_0\min\{v_p(M),B_p\}.
\]
Apply the following parity conditions.
\begin{enumerate}
\item If $B_2=1$, then $m_2$ is even. In fact it equals the rank modulo two of twice the inverse Gram matrix of $T$, which is alternating modulo two. In Smith coordinates each elementary divisor of valuation one contributes one to this rank, and all other divisors have valuation zero.
\item If $B_2=2$ and $m_2=2h_0$, then $h_0$ is even, by the same argument with four times the inverse Gram matrix.
\item If $m_2=0$ and either $B_2=0$ or $a$ is even, then $h_0$ is even and $3^{m_3}\equiv(-1)^{h_0/2}\pmod4$. Indeed $T$ is then even and unimodular at two. Successively splitting off two basis vectors pairing to a unit gives binary blocks of determinant $-1\bmod4$. The determinant sign is positive since the signature is $(2,r-4)$.
\end{enumerate}

The following table gives the sums in \eqref{eq:six-mult-rec} and the subsequent divisibility calculation. In the column for $H$, the notation $i,j,\ldots,l$ denotes an arithmetic progression of difference $j-i$. The column $C$ counts monomials before imposing $k$. The columns $C_1,C_2,C_3$ count extensions by $(k,w)$ after the section inequality, the bounds on $m_p$, and the parity conditions, respectively.
\[
\begin{array}{c|rrc|l|rrrr}
 M&a&c&t&H&C&C_1&C_2&C_3\\\hline
3&3&9&1&24,32,\ldots,48&0&0&0&0\\
 &3&12&1&24&0&0&0&0\\
 &6&6&1&24&0&0&0&0\\ \hline
6&1&24&1&24&0&0&0&0\\
 &1&36&1&24&0&0&0&0\\
 &2&12&1&24,48&5&33&0&0\\
 &2&18&1&24,48&5&3&0&0\\
 &3&12&1&24,48&5&8&0&0\\
 &3&36&2/3&40,48,56&6&6&0&0\\
 &6&6&1&24,48,72&13&29&0&0\\
 &6&18&2/3&40,48,\ldots,80&12&42&8&8\\
 &6&36&1/2&52,56,\ldots,72&4&3&0&0\\
 &6&48&1/2&60&1&1&0&0\\
 &12&24&1/2&60&1&1&0&0\\ \hline
12&1&24&1&24,48&8&33&0&0\\
 &1&36&1&24,48&8&0&0&0\\
 &2&12&1&24,48,\ldots,96&186&254&0&0\\
 &3&12&1&24,48,72&58&13&0&0\\
 &3&36&2/3&40,48,\ldots,80&118&53&4&0\\
 &3&72&1/2&52,53,\ldots,73&109&72&7&3\\
 &3&96&1/2&54,57,\ldots,66&20&6&0&0\\
 &4&48&1/2&60,72,84&27&30&0&0\\
 &4&72&1/2&60,72&15&7&0&0\\
 &6&36&1/2&52,56,\ldots,108&136&97&16&8\\
 &6&48&1/2&60,72,84&27&32&1&1\\
 &8&24&1/2&60,72,84&27&30&0&0\\
 &12&24&1/2&60,72,\ldots,120&62&120&8&5
\end{array}
\]

The table gives the nonzero contributions to $C_3$ by $H$ and $w$. Each entry in the last two columns records $k$, with repetitions for distinct monomials. A superscript $[j]$ indicates $j$ occurrences.
\[
\begin{array}{c|rr|r|l|l}
 M&a&c&H&w=2&w=4\\\hline
6&6&18&40&54&\\
 &&&48&18,27&18\\
 &&&56&9,27&9\\
 &&&64&&9\\ \hline
12&3&72&54,64,66&36\text{ at each }H&\\
 &6&36&56&18,54&\\
 &&&64&36&\\
 &&&68&18&\\
 &&&72&18^{[2]}&\\
 &&&80,84&18\text{ at each }H&\\
 &6&48&72&16&\\
 &12&24&60&24&\\
 &&&72&12,16&\\
 &&&84&8&\\
 &&&96&4&
\end{array}
\]
For example, at $(M,a,c,t,H)=(6,6,18,2/3,40)$ the equations are $6n_1+3n_2+2n_3+n_6=48$, $n_1+2n_2+3n_3+6n_6=40$.
The monomial $(3,5,7,1)$ has $(e_2,e_3)=(6,8)$ and $N=16$. Thus $w=2$, $r=4$, $B_2=0$ and $m_2=0$, giving $s_2=3$. At three $0\le7-2s_3\le2$ gives $s_3=3$, whence $k=d^2/(2^3\cdot3^3)=54$. In increasing order of $M$ the column sums for $C$ are $0,52,801$ and those for $C_3$ are $0,8,17$.

We obtain the following restrictions for $y=1$.
\begin{enumerate}
\item $v_2(k)<v_2(d)$.
\item Either $v_3(k)<v_3(d)$ or $n_6>0$. Indeed for $(a,c)=(6,18)$ and $k\in\{27,54\}$ the multiplicities in increasing weight order are $(3,5,7,1)$, $(4,4,4,4)$ and $(3,4,7,4)$. The only other case requiring this check is $(a,c,k)=(6,36,54)$, with multiplicities $(2,1,6,4,3,0)$.
\item When $w=4$, one has $v_2(a)=v_2(c)=1$ and $v_2(k)\le1$.
\end{enumerate}
\section{Ordered triplets and integral intersections for the mixed case}\label{sec:triples}

In this section, we derive the intersection inequalities used to exclude rank-two evaluation.

Use Subsections~\ref{sec:radon-sub7} and~\ref{sec:radon-sub8} and the splitting $W\cap L\simeq yA_2^s$ in the positive sign convention. The six long vectors in a factor, divided by $3y$, give labels $\pm x,\pm u,\pm v\in L^\vee$ with $x+u+v=0$. Each has square $2/(3y)$, and $y(x-u)\in L$ is a short root. We use all $6s$ labels, with coefficient $C=2/y$ by Subsection~\ref{sec:mixed-sub1}.

Fix a very general $b$ and identify $\Lambda=H^1(A_b^\vee,\ZZ)$. The alternating form $\lambda$ on $\Lambda$ has elementary divisors $1,a,c$. Write $\eta$ for the primitive dual polarization on $A_b^\vee$, with coefficients $c,c/a,1$ in the dual symplectic basis. The Hodge group is $\Sp_6$ by Section~\ref{sec:all-radonhigher} and \cite[Theorem~0.1(iv)]{MZ99}, since $\dim A_b=3$ and $\End(A_b)=\ZZ$. We shall use the symplectic invariant theorem on $\Lambda_{\QQ}^{\otimes4}$.

Let $\Sigma$ be a resolution of the finite cover of the plane of lines through $b$ parametrizing an ordered pair $(x,u)$ of distinct members of the same triple. Write $H$ for the pullback of the line class. Denote the evaluation maps by $x,u,v$ and put $D_x=x^*\eta$, with analogous notation for $u,v$. We integrate over all components of $\Sigma$. The evaluations extend to this resolution by the extension theorem for rational maps to abelian varieties. Each single label has two choices for the second label. Thus the cover has degree $12s$, and $x_*[\Sigma]=2m\eta$, where $m\in\ZZ_{\ge0}$ is the coefficient of the single-label image cycle, counted with its mapping degree. The integrality of $m$ follows from primitivity of $\eta$ and $\rk\NS(A_b^\vee)=1$. By \eqref{eq:orbit} of Section~\ref{sec:radon},
\displaybox{H^2=12s,\qquad HD_x=6cC,\qquad D_x^2=12mc^2/a.} In fact $\eta^3=6c^2/a$, while contracting the alternating form in \eqref{eq:orbit} with the three coefficients $c,c/a,1$ gives $3cC$ on the single-label curve. The ordered cover doubles this number.

\begin{lemma}\label{lem:triplet-bound-six}
If evaluation has rank two, then $m>0$ and there is an integer $j>0$ such that
\displaybox{a\mid3j,\qquad j\ge 2m/7,\qquad 8m+14j\le 3a C^2/s.}
In particular $y=1$.
\end{lemma}
\begin{proof}
Positivity of the image cycle gives $m>0$. For $\alpha,\beta,\gamma,\delta\in\Lambda$, write $I=\int_\Sigma x^*\alpha\wedge x^*\beta\wedge u^*\gamma\wedge u^*\delta$. This is a Hodge tensor, being obtained by integration of the product of four pullbacks of degree-one classes. By symplectic invariance and alternation in each pair,
\displaybox{a I=p\lambda(\alpha,\beta)\lambda(\gamma,\delta)
+q\big[\lambda(\alpha,\delta)\lambda(\beta,\gamma)-\lambda(\alpha,\gamma)\lambda(\beta,\delta)\big].}
For four $x$'s the coefficients are $2m,2m$ since $x_*[\Sigma]=2m\eta$. For three $x$'s and one $u$ they are $-m,-m$, by $x+u+v=0$ and symmetry. Expand on four entries $x+u=-v$. In the coefficient of $\lambda(\alpha,\beta)\lambda(\gamma,\delta)$ the two pure terms give $4m$, the eight terms with three equal labels give $-8m$, and the six terms with two of each give $2p+4q$. Thus $2m=4m-8m+2p+4q$ and $p+2q=3m$. For symplectic pairs $e_i,f_i$ in elementary-divisor coordinates, evaluation on $(e_1,f_1,e_2,f_2)$ gives $I=p$, while $(e_1,e_2,f_2,f_1)$ gives $I=q$. Hence $p,q\in\ZZ$. Testing twice on the first pair gives $a\mid p-q$. Putting $j=m-q$ gives $p=m+2j$, $q=m-j$ and $a\mid3j$.
Contracting with $\eta$ in both pairs yields
$D_xD_u=(9p-3q)c^2/a=(6m+21j)c^2/a$.

The $H$-degrees of $D_x,D_u,D_v$ agree on every component. Indeed a general pencil has the full label monodromy by Subsection~\ref{sec:radon-sub7}. The labels form one orbit up to sign by the rotation argument in Section~\ref{sec:angularII}. Opposite labels have equal pullbacks of $\eta$. Each projection from a connected ordered-pair cover to the corresponding single-label orbit has constant fibre cardinality. Consequently the $H$-degrees per sheet are the same on all components. On each component $H^2>0$ and $H(D_x-D_u)=0$. Applying the Hodge index theorem there and summing gives
\[
 0\ge (D_x-D_u)^2=(12m-42j)c^2/a,
 \qquad j\ge 2m/7>0 .
\]
For $D'=(D_x+D_u+D_v)/3$, the ratio $(HD')/H^2$ is constant over the components since $H^2$ on each is the number of its sheets. Subtracting this common multiple of $H$ from $D'$ and summing the componentwise Hodge inequalities therefore gives
$(8m+14j)c^2/a=(D')^2\le (HD')^2/H^2=3c^2 C^2/s$.
If $y=2$, then $C=1$ and $j\ge a/3$, contradicting $14j\le 3a/s$.
\end{proof}

\begin{lemma}\label{lem:triplet-integral-six}
Assume evaluation has rank two and take $j$ as defined in the proof of Lemma~\ref{lem:triplet-bound-six}. If the induced pairing on $S=G^\perp\subset K$ takes a value of order divisible by a prime $p_0$, then $v_{p_0}(5m+2j)\ge1+v_{p_0}(a)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:triplet-bound-six} we have $y=1$, so $x-u$ itself is a short root. Its evaluation lifts to $A_b/G$ by Lemma~\ref{lem:six-integral-labels}. The lift over the open incidence variety extends to $\Sigma$ by the extension theorem for rational maps to abelian varieties. Thus in the tensor with two $x$ and two $x-u$ entries we may take $\gamma,\delta$ in the inverse image of $S$ in $\Lambda^\vee$, identified via $\lambda$ with $H^1(A_b/G,\ZZ)$. Indeed the equality of lifts is needed only after composing with the isogeny, where the value is $x-u$ by additivity of evaluation. Expanding gives coefficients $4m+p=5m+2j$ and $4m+q=5m-j$. Choose $\gamma,\delta$ supported in the last two blocks with $v_{p_0}(\lambda(\gamma,\delta))<0$. This is possible since the first block is unimodular. Taking $\alpha,\beta$ to be the first symplectic pair gives
$\frac{5m+2j}{a}\lambda(\gamma,\delta)\in\ZZ$, as required.
\end{proof}

\subsection{Exclusion of rank-two evaluation}
For rank-two evaluation $y=2$ is excluded by Lemma~\ref{lem:triplet-bound-six}. Suppose $y=1$. Whenever $v_p(k)<v_p(d)$, the $p$-part of $S$ has order larger than that of $G=S^\perp$, so its pairing has a denominator divisible by $p$. At three this conclusion also holds when there is a weight six. Indeed if the three-primary pairing were trivial we would have $S_3\subset S_3^\perp=G_3$, taking orthogonality in $K_3$. This is impossible at type II or III with $3\mid g$, since $T_i-1$ is invertible on the moving plane over $\ZZ_3$ and its image on $K$ contains a nondegenerate pair. At a node the toric point of order three would be fixed. In type IV/3 the weight six would necessarily equal $3g$ since $9\nmid M$, and the nonzero fixed point of order three would be the class of $f/3$. Both are excluded over a plane by Subsection~\ref{sec:mixed-sub1}. Such a component is linear since the only nonlinear weights are one and three.

By the valuation bounds at the end of Section~\ref{sec:mixed}, both two and three therefore divide denominators of pairings on $S$. Every prime divisor of $a$ belongs to $\{2,3\}$. Indeed if $p\ge5$ divides $a$ it divides $c$ and is prime to $M$ by \eqref{eq:mixed-2}. Hence $p^4\mid k$, contrary to $k\le262$. Applying Lemma~\ref{lem:triplet-integral-six} at both primes gives $6a\mid5m+2j$. But $8m+14j\le12a$, $a\mid3j$, and $j>0$, so
\displaybox{0<5m+2j\le \frac{15a}{2}-\frac{27j}{4}
             \le\frac{21a}{4}<6a.}
This contradiction excludes rank-two evaluation. Since \eqref{eq:orbit} of Section~\ref{sec:radon} gives a nonzero form, evaluation has positive rank. The labels are conjugate up to sign by the last paragraph of Section~\ref{sec:angularII}, so their ranks agree.

\section{Rank-one evaluation for the triplet labels}\label{sec:mixedrank1}

In this section, we exclude rank-one evaluation of the labels in Section~\ref{sec:triples} by studying the hyperplane sections of their image in the dual projective space.

We use Section~\ref{sec:radon} and Section~\ref{sec:mixed}. The variable space has dimension $w=2s$ with $s$ orthogonal factors of type $A_2$. The six labels on each factor are $\pm x,\pm u,\pm v$, with $x+u+v=0$. Their combined coefficient in the integral evaluation formula is $2/y$, where $y=1$ or $2$. For $y=1$ we shall use the implication $w=4\ \Longrightarrow\ v_2(a)=v_2(c)=1$, $v_2(k)\le1$
of Section~\ref{sec:mixed}. For $y=2$ the proof uses no numerical restriction on $w$.

\begin{proposition}\label{prop:rank-one-exclusion-six}
If the period map has rank three, the evaluation maps of the long labels cannot have rank one.
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:prop:rank-one-exclusion-six}.}}\par
Suppose otherwise. We first determine the image in the dual projective space.
\subsection{Incidence with a surface in the dual space}\label{subsec:41-1}
The evaluated sections satisfy the linear relations among the labels by uniqueness of the line bundle representatives up to base bundles. The monodromy acts transitively on the labels up to sign by Section~\ref{sec:angularII}. We include both sign orbits if necessary.

For a fixed general base point $b$, use the surface of labels over the plane of line directions at $b$. Apply Subsection~\ref{sec:radon-sub8} separately to each label orbit. Its rank-one incidence argument is independent of the value of the positive evaluation coefficient. A general contracted curve maps onto the line of directions annihilated by the image tangent. Its degree over this line is one since otherwise two distinct labels on a general line through $b$ would have the same evaluation at $b$. This is impossible for a general incident pair, by finiteness of the labels on the line and distinctness of their sections. Consequently the Grassmannian label cover is birational to the family of planes of lines $\ell\subset H_z$, where $z$ ranges over a surface $Z$, possibly with two components, mapping generically finitely to its image in the dual space. Here $H_z$ is the distinguished plane intrinsic to a label on $\ell$, independently of the point at which one evaluates.

All six labels on one factor determine the same plane. Take a common cover carrying $x,u,v$. The simultaneous map $(x,u)$ to the two image curves at $b$ has rank one. Otherwise the sum of the two curves in the abelian variety would stay in a curve by $x+u=-v$, so both curves would be translates of a common elliptic curve. Their constant tangent would annihilate every general line direction, impossible. The image of the simultaneous map is therefore a curve and each of the three projections to its own image curve is generically finite. Thus the three maps have the same kernel at a general point, yielding the same contracted pencil and the same plane. To see that this grouping descends to the surface, note that above a general image plane each sheet is accompanied by the entire plane of lines that it contains, with trivial monodromy on the open set of generic lines. The grouping into factors and triplets is locally constant on that open set.

The surface image is irreducible because monodromy is transitive up to sign and inversion leaves the distinguished plane unchanged. Write $U$ for this image and $\delta$ for its degree. A general dual line meets $U$ in $\delta$ points, each carrying $s/\delta$ factors. In particular $\delta\mid s$. The image cannot be a plane. Indeed for a general $b$ the incidence over $b$ is ruled over the completed label curve cut out on $Z$ by $b^\perp$. The evaluation factors through that curve, since its target contains no rational curves. By \eqref{eq:orbit} its Jacobian receives $A_b$ with finite kernel and pullback polarization $(2/y)\lambda$. If $U$ were a plane, these curves would depend on at most two parameters. The polarized abelian varieties obtained as isogenous subvarieties of any one Jacobian have countably many possibilities, contrary to period rank three.

We will use the following tangency test. If $U$ is nondevelopable, the general tangent line exchanges two points of $U$. Choose the contact point away from the branch locus of the finite cover of the smooth part of $U$. The local involution on $W$ interchanges the two corresponding spaces by mutually inverse maps. Its $(-1)$-eigenspace therefore has dimension at least two. By duality the relevant divisor of lines is the tangency divisor for the nonlinear dual surface. This is impossible since an ordinary nonlinear tangency acts on $W$ either by a reflection or with moving rank two and no eigenvalue $-1$, by the action $-T_i$ on the moving space. Hence $U$ is developable. Likewise, for a nonlinear curve in $U$ the divisor of dual lines meeting that curve corresponds to the tangency divisor of its dual surface. This description applies also to a curve in the singular locus of $U$, since it uses only the curve and its general tangent. Any nontrivial inertia on $W$ along this divisor must satisfy the same test. To verify that such a nontrivial branch comes from an actual discriminant prime, restrict to the lines of a general primal plane. Lines meeting codimension-two strata give finitely many dual lines. The tangent lines to a nonlinear prime give instead the nonlinear dual of its irreducible plane section. A nontrivial branch along such a curve must therefore coincide with the dual of a discriminant section, and biduality identifies the prime. These identifications also follow from the incidence correspondence. The plane defining a smooth point of the dual is tangent precisely along its contact locus. For a curve the general line meeting it gives the pair of a contact point and a hyperplane containing the curve tangent there. For a surface the corresponding condition is ordinary tangency at its smooth point.

On a dense smooth open in $U$, define $\mathcal V$ as the orthogonal summand in functions on the labels given by oddness under sign and zero sum on each triplet. On each factor the three values on one triplet determine those on its negatives and satisfy one linear relation, leaving two independent coordinates. Its rank is $R=2s/\delta$. This finite local system is irreducible over $\QQ$, since a proper subsystem would induce a proper subsystem of $W$ by taking the direct sum over the points of a general line section.

\subsection{Holomorphic forms and the hyperplane system}\label{sec:mixedrank1-sub2}
For a general $b$, let $B_b$ be the normalization of the plane section $b^\perp\cap U$, and $C_b$ its completed normalized label cover. The $\mathcal V$-part of $H^1(C_b)$ is the parabolic $H^1$ of $\mathcal V$ on $B_b$. Use the orthogonal projector onto the indicated functions on the labels. It acts on holomorphic forms and $H^1$ of smooth models of $Z$ as well. For example, pass to a common smooth Galois cover and apply the corresponding equivariant projector on the functions before taking invariants. This commutes with restriction to the general section.

The ruled surface over $C_b$ has a finite map to the plane of directions at $b$, because the integral plane section of $U$ has degree at least two. Its $\mathcal V$-summand is the restriction of the middle extension of $W$, by smallness of the finite projection and general transversality. In fact on general lines the sum of these function spaces over the intersection points is $W$ by the triplet relations, and finite pushforward extends this identification by the uniqueness of middle extension. The point--line--point blowup calculation of Subsection~\ref{sec:radon-sub9} gives exactly one varying rank-six system, supplied by evaluation. Invariant cycles come from the surface, since the universal family of hyperplane sections is a projective bundle over it. The restriction on $H^1$ is injective by positivity of the integral of $i\alpha\wedge\bar\alpha$ against the big basepoint-free hyperplane class for every nonzero holomorphic one-form $\alpha$. Consequently
\begin{equation}\label{eq:mixedrank1-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle h^{1,0}(C_b)_{\mathcal V}=3+q,\qquad q=h^{1,0}(Z)_{\mathcal V}.$}
\end{equation}
It follows that the normal Morse multiplicity of $IC_U\mathcal V$ at any point is at most two. This is the point case of characteristic-cycle transfer under projective Radon. Compare Beilinson's formula in \cite[Corollary~7.5]{Sai17}. For the computation over $\CC$ we argue as follows. Let $p,q$ be the projections from point--hyperplane incidence in $(\PP^3)^\vee\times\PP^3$. For the unshifted $I=IC_U\mathcal V$ the perverse normalization of its transform is $Rq_*p^*I[4]$, since $\dim U=2$ and $p$ has relative dimension two. Projective Radon equivalence modulo constants leaves a single nonconstant simple perverse summand in degree zero. The rank-six system above already supplies it, so by decomposition every other summand is a shifted constant. Indeed degree $-3$ of this transform gives degree one of hyperplane-section cohomology. At a general point of the dual plane of a chosen point $p\in U$, the varying system is either smooth or has the ordinary middle-extension stalk along a smooth divisor, equal to the meridian invariants in that same degree. Thus the Euler characteristic of the special hyperplane section with IC coefficients minus that of a nearby general one is the rank of $T-1$ on this system, at most two. Constants have unchanged Euler characteristic. On the other hand a general hyperplane through $p$ is transverse away from $p$ to every stratum in an adapted Whitney stratification, by Bertini with that point as base locus. In a transverse pencil of hyperplanes the Euler difference is therefore localized at $p$ by proper base change for vanishing cycles. Near $p$ the moving equation is a generic linear equation minus the pencil parameter in an affine chart. The Euler difference is exactly the stalk Euler characteristic minus the nearby-cycle Euler characteristic used below.

The two-form of the incidence construction descends to a nonzero holomorphic two-form $\Omega$ on a smooth model of $Z$. Indeed the resolved label variety is birational to a projective plane bundle over that model. Holomorphic two-forms are birationally invariant on smooth projective varieties and pull back isomorphically under a projective bundle. Nonvanishing follows by pairing the nonzero vertical differential of evaluation with a base direction. It belongs to the $\mathcal V$ summand by the relations among the labels and additivity of the symplectic form in the smooth Lagrangian abelian fibration. This additivity follows locally in cotangent coordinates with the Lagrangian origin as zero section.

Let $H$ be the pullback of hyperplanes on a resolution of the normalization of $U$. We claim
\begin{equation}\label{eq:mixedrank1-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle h^0(H)\le4.$}
\end{equation}
Pull the complete system up to a common smooth model of $Z$. Normal deformations of $C_b$ in this system contracted with $\Omega$ give $h^0(H)-1$ independent holomorphic differentials in the $\mathcal V$-summand. The coefficient of the deformation is the same on all sheets at a normalized point of $U$. Contraction is injective generically where $\Omega$ is nonzero, and a section vanishing on the general divisor downstairs is proportional to its equation. These differentials are orthogonal to the restrictions of all $\eta\in H^{1,0}(Z)$. Indeed integrate $\Omega\wedge\overline\eta$ along fibres of the universal family over $|H|$. The total space is smooth, being a projective bundle over the chosen smooth model of $Z$. The proper pushforward is a closed current of type $(1,0)$, hence a holomorphic one-form on projective space and therefore zero. On the smooth locus this is exactly the pairing with the contractions. The space in \eqref{eq:mixedrank1-1} has dimension $3+q$, and the restrictions already span a $q$-space. Their orthogonal complement therefore has dimension three, so $h^0(H)-1\le3$.

\subsection{The developable image and its vertex}\label{sec:mixedrank1-sub3}
We first show that $U$ is a cone. We use the focal curve argument of Lemma~\ref{lem:coefficient-cone}. The argument uses the tangency test in Subsection~\ref{subsec:41-1} and the inequality $R\ge2$. Indeed the general Gauss fibre is the ruling cut out by the varying tangent plane $h(t)$ and its derivative $h'(t)$. The equations $h(t)=h'(t)=h''(t)=0$ give its focal point, since the dual curve is not a line. If this point varies, its derivative lies along the ruling. The focal curve is then nonlinear, since a fixed tangent line cannot sweep out a surface. At a general focal point the ruled parametrization is finite and has differential of rank one. Thus the incidence of lines through a point of the ruled surface ramifies over the divisor of lines meeting the focal curve. This follows by taking a general line through the focal point, transverse to the ruling, and observing that the differential kernel of the parametrization gives a nonzero tangent vector of the incidence with the line fixed. For a general such line the intersection with $U$ is finite and avoids exceptional images of the ruled parametrization other than the focal point, where this parametrization is finite as well. Near the chosen flag the incidence source is smooth, being a projective bundle over the smooth ruled model. Its generically finite projection thus has ramification index greater than one along this divisor in characteristic zero. Inertia permutes distinct positions in a nearby general line section. Such a permutation has moving rank at least $R$, with equality at rank two only for an exchange with two negative eigenvalues. The tangency test for a nonlinear curve excludes this. Hence the focal point is constant.

If the normalized base of the cone is rational, the hyperplane bundle on the ruled resolution has relative degree one and square $\delta$. Its direct image on the base has rank two and degree $\delta$ by the projective bundle relation. The higher direct image vanishes because the restriction to each fibre is $\cO_{\PP^1}(1)$. Thus $h^0(H)\ge\delta+2$ by Riemann--Roch on $\PP^1$. By \eqref{eq:mixedrank1-2} this gives $\delta=2$.

Take the resolution $Y$ of a cone over the normalized base curve of genus $g$, with section $E$ contracting to the vertex and $E^2=-\delta$. The map may also normalize along rulings. We exclude $g\ge1$. In the next computation use $IC_Y\mathcal V$ in unshifted degrees $0,1$. Let $r_0$ be the dimension of invariants around a general point of $E$. At the finitely many special points $x\in E$, denote by $\chi_x$ the stalk Euler characteristic and by $b_x$ the sum of conductor ranks of the other ramification curves times their local intersection numbers with $E$. Then
$\chi_x-r_0+b_x\ge0$.
Indeed the nearby-cycle Euler characteristic of a local equation of $E$ is $R-b_x$ from a generic nearby disc. The perverse vanishing cycles of the shifted intersection complex have generic rank $R-r_0$ along $E$. On a curve their stalk cohomology occurs only in degrees $-1,0$, with $H^{-1}$ injecting into generic nearby cycles. Their stalk Euler characteristic is therefore at least $-(R-r_0)$. Thus $\chi_x-(R-b_x)\ge-(R-r_0)$.

At the vertex the Euler characteristic of the unshifted intersection complex of $U$ is
\displaybox{r_0(2-2g)+\sum_x(\chi_x-r_0)-h,\qquad 0\le h\le r_0.}
Indeed $Y\to U$ is finite off the vertex, so the direct image there is the middle extension. On $E$ the degree-one cohomology sheaf of the unshifted complex is supported at finitely many points. Thus the hypercohomology of the restriction to $E$ vanishes above degree two, and its degree-two group comes from the top cohomology of the degree-zero sheaf, of generic rank $r_0$. This top group has dimension at most $r_0$, by compactly supported cohomology on the punctured curve and duality. The stalk bound and its dual costalk bound show that the direct image shifted by two is perverse. By decomposition the only extra summand is supported at the vertex and has rank $h$ given by this degree-two group, since the middle extension has zero stalk in that degree. A nearby generic affine hyperplane has local Euler characteristic
\displaybox{R(2-2g-\delta)-\sum_x b_x .}
On the resolution it is a graph over the base minus $\delta$ discs around general ruling positions, meeting the ramification curves with the indicated intersection numbers. The stalk Euler characteristic minus this nearby one is the Morse rank. Subtracting gives
\[
 R\delta+(2g-2)(R-r_0)-h+\sum_x(\chi_x-r_0+b_x).
\]
Using $h\le r_0$ and the preceding pointwise inequalities gives the lower bound
$(\delta-1)r_0+(\delta+2g-2)(R-r_0)$.
For $g\ge1$ we have $\delta\ge3$, so this lower bound is at least $2R\ge4$, a contradiction. Thus $U$ is a quadric cone, and $R=w/2$ is even.

\subsection{Rulings of the quadric cone}
On the resolution let $F$ be a ruling. We have $E^2=-2,\ H=E+2F$. Write $B_i$ for the ramification curves different from $E$, $r_i$ their moving ranks and $r_E$ the moving rank at $E$, possibly zero. Put $L_0=\sum r_i F\cdot B_i$. Choose a connected finite Galois cover realizing the monodromy of $\mathcal V$. A general $H$ pulls back to an irreducible curve by Bertini, since the hyperplane system is basepoint free on the cover and its image is a surface. Thus its punctured part has the full monodromy, which has no invariants by irreducibility and $R\ge2$. Thus \eqref{eq:mixedrank1-1} and the parabolic Euler formula give
\begin{equation}\label{eq:mixedrank1-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \sum_i r_i H\cdot B_i=2R+6+2q.$}
\end{equation}
A general punctured $F$ also has no invariants. Its fundamental group has normal image after restricting to a base open where the punctured rulings form a topological bundle. This open still surjects on the total fundamental group. By irreducibility, a nonzero invariant subspace would force the fibre group to act trivially. The system would then come from the base and the parabolic cohomologies of general hyperplane sections would be constant, since those sections are isomorphic to the base.

The fixed $q$-space injects into the $\mathcal V$-part of the holomorphic differentials on the completed label cover of $F$. Indeed restriction of a global closed one-form gives a flat cohomology class over the open of smooth fibres. If its class is zero on one fibre, it is zero on each of them, and the restricted holomorphic form itself vanishes by Hodge decomposition. A holomorphic one-form vanishing on general fibres is horizontal, with coefficients constant along connected fibres because it is closed. Its coefficients in the label system would thus give invariants along the punctured ruling. Contraction of $\Omega$ with motion of $F$ gives a nonzero form orthogonal to this $q$-space by the same fibre integration argument as in Subsection~\ref{sec:mixedrank1-sub2}. Hence the $\mathcal V$-part has at least $q+1$ holomorphic differentials. The full degree-one dimension is twice this holomorphic dimension, since the projector is rational. Its conductor on $F$ is $L_0+r_E$. Also $\sum_i r_i E\cdot B_i\ge0$. The parabolic Euler formula on $F$ and \eqref{eq:mixedrank1-3} now give
\begin{equation}\label{eq:mixedrank1-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 2R+2q+2\le L_0+r_E,\qquad 2L_0\le2R+6+2q.$}
\end{equation}
Consider the cover of the open stratum of $U$ parametrizing one of the $R/2$ factors over the given point. It is connected by irreducibility of $\mathcal V$ and remains connected over a general $H$ by Bertini. Away from the vertex it can ramify only along rulings. Indeed a cycle of length $j$ on factors contributes at least $2(j-1)$ to the moving rank, since its invariant space on the sum of these factors has dimension at most two. Thus on a nonlinear curve the tangency test of Subsection~\ref{subsec:41-1} permits at most an exchange of two factors with mutually inverse maps, and even this is excluded by its two negative eigenvalues.

Riemann--Hurwitz for the completed factor cover of $H\simeq\PP^1$ gives total ramification at least $R-2$. A permutation with cycle lengths $j_i$ contributes $\sum_i(j_i-1)$ to ramification and at least twice that amount to the conductor by the preceding estimate. Each ramifying ruling meets $H$ once, so the vertical contribution to \eqref{eq:mixedrank1-3} is at least $2(R-2)$. Since $H=E+2F$, we get $2L_0\le2R+6+2q-2(R-2)=10+2q$. Combining this with \eqref{eq:mixedrank1-4} and $r_E\le R$ gives $R+q\le3$. Since $R$ is positive and even, $R=2$, $w=4$ and $6+2q\le L_0+r_E\le7+q$.

\subsection{The central sign and the integral Prym}\label{sec:mixedrank1-sub5}
\begin{proof}[Proof of Proposition~\ref{prop:rank-one-exclusion-six}]\leavevmode\phantomsection\label{pr:prop:rank-one-exclusion-six}
Now $\mathcal V$ is the standard plane of $S_3$ tensored with a sign character, with group contained in $\{\pm1\}\times S_3$. Over a general $H\simeq\PP^1$ let $C_3$ be the unsigned triple cover and $C_2$ the sign double cover, possibly split. The completed label curve $C_b$ is their normalized fibre product, since on the ordinary locus the six labels are indexed by one of the three positions and a sign. The cubic cover is connected by irreducibility and generic section monodromy.

Let $z$ count the central $-I$ branch points of $\mathcal V$ on $H$. Every such branch is vertical by the tangency test. If $z\ge1$, then $2L_0\le10+2q-2z$ and $6+2q\le L_0+r_E\le7+q-z$ give $q=0,z=1,L_0=4,r_E=2$. Equality forces every horizontal branch to avoid $E$, with exactly one vertical branch of monodromy $-I$. The meridian relation in a punctured tubular neighbourhood of $E$ gives $T_E^2=-I$, since the normal circle bundle has degree $-2$ and there is one excluded ruling. Reversing the orientation gives the same equation. No element of $\{\pm1\}\times S_3$ has this square. Therefore $z=0$.

The ramification contribution of $C_3$ equals the conductor $10+2q$ in \eqref{eq:mixedrank1-3}, since a signed transposition has rank one, a signed three-cycle has rank two, and $-I$ is absent. Riemann--Hurwitz gives $2g(C_3)-2=-6+(10+2q)$, so $g(C_3)=3+q$. Let $P\subset J(C_b)$ be the connected abelian subvariety for the rational $\mathcal V$-summand, with its induced polarization. This polarization is twice unimodular over $\ZZ_2$.

Indeed if the sign splits, $P$ is the anti-diagonal copy of $J(C_3)$. Otherwise the cover $C_b\to C_3$ is ramified since a branch of the sign cover has at least one point of odd multiplicity in the degree-three base change. The ordinary Prym has exactly $g(C_3)$ elementary blocks of scale two and all others of scale one. Indeed the norm composed with pullback is multiplication by two. A nonzero element of the pullback kernel would define a connected étale double cover of $C_3$ through which the ramified degree-two map factors, impossible. Thus pullback embeds $J(C_3)$ with twice its principal polarization. Its homology lattice is primitive, since the quotient by the embedded abelian subvariety is an abelian variety. Its orthogonal complement in the unimodular Jacobian has the same discriminant group, namely $(\ZZ/2)^{2g(C_3)}$, by the lattice projection argument given below. In the Prym, pullback from $J(C_2)$ has polarization three times principal and therefore splits off unimodularly at two. The orthogonal complement of this pullback inside the Prym is precisely $P$ on rational homology, by the odd and zero-sum conditions on label functions. Taking the connected subvariety gives the saturated lattice in that rational subspace. Removing a unimodular summand over $\ZZ_2$ leaves the same two-primary discriminant group. Its dimension is $3+q=g(C_3)$, as required.

By the evaluation formula the induced homomorphism $A_b\to P$ from the original abelian fibre pulls back this polarization to $(2/y)\lambda$. This excludes $y=2$ immediately by primitivity of $\lambda$. For $y=1$ use the half form over $\ZZ_2$, which is unimodular and pulls back to $\lambda$. The homology map is injective over $\ZZ_2$ because its pulled-back alternating form is nondegenerate. The saturated image lattice is an integral overlattice of the $\lambda$-lattice. It corresponds to a monodromy-invariant isotropic subgroup $H_0\subset K_2=\FF_2^4$, with discriminant group $H_0^\perp/H_0$. The image accounts for the full varying system in \eqref{eq:mixedrank1-1}, since its pullback form is nondegenerate and it has rank six. Its rational orthogonal complement is therefore constant. Write $D_1,D_2$ for the saturated image and its orthogonal complement in the unimodular half form over $\ZZ_2$. Projection of the ambient lattice onto $D_i^\vee$ is surjective by primitivity. Modulo $D_1\oplus D_2$ the two projections identify the quotient with each discriminant group, since an element whose first projection lies in $D_1$ has second projection in $D_2$, and conversely. The resulting identification is monodromy equivariant. Thus monodromy is trivial on $D_1^\vee/D_1=H_0^\perp/H_0$.

In this $y=1,w=4$ case the scale-two Jordan layer of the fibre polarization is exactly $K_2$. Its active meridians are transvections or order-three rotations on a nondegenerate plane. This follows from the nodal and III/2 formulas on the top binary quotient in \hyperref[sec:parabolic]{the parabolic section}, while II and IV/3 split at two into the moving plane and the identity. For an active rotation $T$ the moving plane is irreducible over $\FF_2$. If the projection of $H_0$ onto this plane were nonzero, then $(T-1)H_0$ would equal the whole plane, contradicting isotropy. Thus the plane lies in $H_0^\perp$ and injects into $H_0^\perp/H_0$, contradicting triviality of its action. For a transvection the axis must lie in $H_0$. Indeed if the axis $v$ were outside $H_0$, stability would force $H_0\subset v^\perp$. Since $(H_0^\perp)^\perp=H_0$, some element of $H_0^\perp$ pairs nontrivially with $v$, so its class in $H_0^\perp/H_0$ would be moved by the transvection. Thus $S_2$, the sum of all meridional images on $K_2$, is contained in $H_0$. But $|S_2|=16/|G_2|\ge8$ and an isotropic subgroup has order at most four. This is a contradiction.
\end{proof}

\section{The binary list}\label{sec:pure}

In this section, we determine the possible polarizations when all formal weights are powers of two.

By Subsection~\ref{sec:edges-sub6} and Proposition~\ref{prop:nonlinear-prime-six}, the largest formal weight is $M=2^m$ with $0\le m\le6$. By Subsection~\ref{sec:radon-sub8}, $w\ge2$, so $N\ge16$. Return to the notation $n_j$ for the multiplicity of $2^j$. Then
\[
 \sum_{j=0}^m2^{-j}n_j=12t,\qquad \sum_{j=0}^m2^jn_j=H,\qquad
 16\le\sum_{j=0}^m n_j\le36.
\]
By Subsection~\ref{sec:parabolic-sub1}, $n_0$ is even and at least $4$ if $a$ is even, at least $8$ otherwise. In \eqref{eq:six-mult-rec} we therefore prescribe $\nu_1=4$ or $8$, respectively. For $M>1$ prescribe $\nu_M=2$ if $M=c$, and $\nu_M=1$ otherwise. All other lower bounds are zero. Indeed $n_m>0$ and $n_m$ is even if $M=c$. Retain these parity conditions after the recurrence.

The following table gives the multiplicities of the triples $(a,c,t)$ for each $M$. Each entry counts distinct vectors $(n_0,\ldots,n_m)$. The first row of totals counts the values of $(a,c,t,H)$ in \eqref{eq:six-index-short} before the multiplicity equations. The second sums the numbers of vectors, which give $666$ possibilities in all.
\[
\begin{array}{cc|rrrrrrr}
 (a,c)&t&M=1&2&4&8&16&32&64\\\hline
 (1,1)&3&1&0&0&0&0&0&0\\
 (1,4)&2&1&1&6&0&0&0&0\\
 (2,2)&2&1&1&0&0&0&0&0\\
 (1,8)&3/2&1&2&6&29&0&0&0\\
 (2,4)&3/2&0&2&17&0&0&0&0\\
 (1,32)&1&0&0&2&6&3&0&0\\
 (2,16)&1&0&1&6&11&24&0&0\\
 (4,8)&1&0&1&9&42&0&0&0\\
 (2,32)&3/4&0&0&1&11&22&36&0\\
 (4,16)&3/4&0&0&8&40&142&0&0\\
 (8,8)&3/4&0&0&8&89&0&0&0\\
 (4,64)&1/2&0&0&0&0&1&2&0\\
 (8,32)&1/2&0&0&0&3&18&54&0\\
 (16,16)&1/2&0&0&0&3&55&0&0\\ \hline
 \multicolumn{2}{c|}{(a,c,t,H)}&4&10&35&68&71&40&6\\
 \multicolumn{2}{c|}{(a,c,t,(n_j))}&4&8&63&234&265&92&0
\end{array}
\]

For $m=0$ the equations give $n_0=12t=H$ directly. For $m\ge1$ one may also compute each column by fixing $n_0$ and $n_m$ first. Subtract these two contributions from $U$ and $H$ as in Subsection~\ref{sec:six-counts}. If the remaining weights are $2$ and $4$, the two residual sums $u,v$ give
\[
 n_2=\frac{Mv-4u}{3M},\qquad n_1=\frac{v-4n_2}{2}.
\]
Indeed $u=Mn_1/2+Mn_2/4$ and $v=2n_1+4n_2$. For $m\ge4$ first subtract the terms of weights $8,\ldots,2^{m-1}$ using the upper bounds in \eqref{eq:six-mult-rec}. For example, at $(a,c,M,t)=(2,4,2,3/2)$ the index and section inequalities give $H=24,36$. Since $2n_0+n_1=36$, this gives $(n_0,n_1)=(16,4),(12,12)$, respectively.
For $M=64$ the only $(a,c,t,H)$ are $(2,128,1/2,H)$ with $H=132,138$ and $(4,64,1/2,H)$ with $H=186,192,198,204$. In both cases $64n_0+32n_1+16n_2+8n_3+4n_4+2n_5+n_6=384$. Since $n_0$ is even and at least four and $n_6>0$, necessarily $n_0=4$. Hence $n_6$ is positive and even. Since $H\le204$, we obtain $n_6=2$, and reduction modulo four gives $n_5$ odd. After removing the four unit entries, the two of weight $64$ and one of weight $32$, there remain at least nine entries. Their sum is at most $40$ and their reciprocal sum is $2-1/32-2/64=31/16$, contrary to Cauchy--Schwarz since $40\cdot31/16<9^2$.

\section{\texorpdfstring{The even pencil on a simple polarized threefold of type $(1,1,2)$}{The even pencil on a simple polarized threefold of type (1,1,2)}}\label{sec:124jets}

In this section, we determine the vanishing orders at the origin in the symmetric pencil of type $(1,1,2)$.

\begin{lemma}\label{lem:even-pencil-six}
Let $L$ be a symmetric ample line bundle of type $(1,1,2)$ on a simple abelian threefold $P$. Let $K(L)$ be the kernel of its polarization. Suppose the quadratic refinement of the Weil pairing on $P[2]$ defined by the normalized symmetric structure vanishes on $K(L)$ and has Arf invariant zero on $P[2]/K(L)$. Then the following hold.
\begin{enumerate}
\item The evaluation $\operatorname{ev}_0\colon H^0(P,L)\to L_0$ has rank one.
\item Every nonzero section in its kernel vanishes to order exactly two.
\item Among the six theta sections obtained by descent to the three quotients by order-two subgroups of $K(L)$ and pullback, at most one vanishes at the origin.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a subgroup of order two in $K(L)$, with quotient $\pi\colon P\to J$. Its two linearizations on $L$ commute with normalized inversion. Indeed conjugating a lift of the nonzero translation by inversion changes it by a scalar. Evaluation on the fibre at zero identifies this scalar with the sign of normalized inversion at that two-torsion point, which is positive by hypothesis. The two linearizations give symmetric principal theta divisors $\Theta,\Theta+\eta$ on $J$, where $\eta\in J[2]$ corresponds to the nontrivial character of the covering under the principal polarization. The image of $P[2]$ in $J[2]$ is $\eta^\perp$ and the image of $K(L)$ is $\langle\eta\rangle$. Indeed in a symplectic basis with $\eta$ represented by the first vector modulo two, the lattice of $P$ is obtained by doubling its symplectic partner. By compatibility of normalized inversion with pullback the two refinements vanish on $\eta$ and induce the given refinement on $\eta^\perp/\langle\eta\rangle$. Both refinements are therefore even. Indeed the first symplectic pair contributes zero to either Arf invariant, since one member is $\eta$ and has refinement zero. The other pairs give exactly the stipulated quotient refinement. The two pullbacks of the theta sections, denoted $s,t$, form a basis of $H^0(P,L)$ by the projection formula.

Since $J$ is simple it is the Jacobian of a smooth genus-three curve $C$. By the Riemann singularity theorem and Clifford's theorem, a vanishing even theta null has order two and corresponds to the unique hyperelliptic pencil. The two theta divisors are distinct since the principal polarization has trivial translation stabilizer and $\eta\ne0$. Thus at most one of $s(0),t(0)$ vanishes. This gives part~\textup{(a)} and proves part~\textup{(b)} whenever $s(0)t(0)=0$. The two sections span the eigenlines for a lift of the nonzero element of the chosen subgroup to the theta group. Lifts of distinct nonzero elements of $K(L)\simeq(\ZZ/2)^2$ anticommute by nondegeneracy of the commutator pairing. Thus the six eigenlines are distinct and part~\textup{(c)} follows from part~\textup{(a)}.

Put $\Gamma_{00}=H^0(J,\cO_J(2\Theta)\otimes\mathfrak m_0^4)$. By \cite[Proposition~2.1 and the subsequent remark]{vGvG86}, every section in $\Gamma_{00}$ vanishes on $C-C$.

All eight sections of $2\Theta$ are even, by the basis of second order theta functions. The products of two theta sections translated by opposite points are sections of $2\Theta$ by the theorem of the square. One such product is nonzero at zero. For a smooth point of $\Theta$ the corresponding product vanishes at the origin to order two, with quadratic term a nonzero multiple of the square of the conormal. These conormal lines are dense in the projective cotangent plane. Indeed, under the Abel map a pair of points imposing independent conditions on the canonical system gives a smooth theta point, and the conormal is the unique differential up to scale vanishing on the pair. A general canonical divisor contains such a pair, also in the hyperelliptic case by choosing points in different fibres. Thus the quadratic terms span all six dimensions, giving $\dim\Gamma_{00}=8-1-6=1$. In the nonhyperelliptic case the difference map $C\times C\to C-C$ is birational, by the absence of a pencil of degree two, and $[C-C]=2[\Theta]$ by Poincaré's formula. The divisor of a generator contains $C-C$ and has the same numerical class. Any nonzero effective residual divisor would have positive intersection with $\Theta^2$, so the divisor is $C-C$. In the hyperelliptic case the square of the vanishing even theta section generates $\Gamma_{00}$, and its reduced divisor is $C-C$ by hyperelliptic conjugation.

Suppose $s(0)t(0)\ne0$ and put $\alpha=s(0)/t(0)$. Since $s,t$ are even, failure of the assertion would imply $\ord_0(s-\alpha t)\ge4$. The product $(s-\alpha t)(s+\alpha t)$ descends to a nonzero section of $\Gamma_{00}$, since $s,t$ have opposite covering characters and $L^{\otimes2}=\pi^*\cO_J(2\Theta)$ with the squared linearization. The covering is étale, so descent preserves the order at zero. But $\pi^{-1}(C-C)_{\mathrm{red}}$ is irreducible. Indeed, the pullback of $\pi$ by the difference map is connected, since the map on fundamental groups is surjective already on one factor. This connected étale cover is smooth, hence irreducible, and maps onto the inverse image of $C-C$. Thus both factors have the same prime support and the same multiplicity by numerical equivalence. They are proportional, contrary to linear independence of $s,t$.
\end{proof}

\section{\texorpdfstring{Endpoint labels for $M=4$}{Endpoint labels for M=4}}\label{sec:endpoints}

In this section, we recover the dual curves of certain nonlinear discriminant components from the two extreme weights.

Suppose $M=4$, with nonlinear components of weights $1$ and $4$. Call these the lower and upper weights, respectively. By Subsection~\ref{sec:parabolic-sub5}, every arc of weight one has square two, and every arc of weight four is twice a vector of square two. Distinct primitive axes are orthogonal, so two arcs of the same weight have absolute pairing either zero or their common squared length. Neither component can have type II since its two tangent generators would have inner product of absolute value half their squared length. We allow type III/2 and arbitrary plane components elsewhere. We associate a residue class to each collision of two punctures, in the dual lattice modulo two at weight one and in the enlarged homology lattice modulo two at weight four.
\subsection{Low labels}
Let $D$ be a nonlinear discriminant component of weight one and let $b$ be a smooth value on a simple tangent line to $D$, distinct from the contact point. Deform this line through $b$. In a small disc containing the two colliding punctures, choose the arc with a shortest moving coefficient $e$. Apply $\lambda\colon\Lambda\to\Lambda^\vee$ to the arc cocycle in the punctured line, taking its representative supported in the disc. Denote the resulting integral dual cocycle by $z$. Since the arc belongs to the orthogonal summand of type $A_1^w$, it pairs with $L$ in $2\ZZ$. As the dual parabolic group is torsion free and equals $L^\vee$, its class is twice an integral dual class. Subtracting twice a representative gives an integral coboundary, so there exists
\displaybox{\alpha\in\Hom(\Lambda_b,\FF_2),\qquad
 z(\gamma)\equiv(T_\gamma-1)\alpha\pmod2.}
Two choices would differ by an invariant functional on $\Lambda_b/2\Lambda_b$, which annihilates every moving image. These images generate $\Lambda_b$, proving uniqueness. The cocycle vanishes outside the disc and has two equal nonzero entries in a compatible local frame. At a node the sign of $e$ is immaterial. At type III/2 the shortest vectors are $\pm e,\pm Te$, with $\lambda(Te,-)\equiv\lambda(e,-)\pmod2$ since $Te-e$ has divisibility two. Thus the common functional is invariant under disc monodromy in both cases. The braid exchanging the two punctures therefore preserves the cocycle modulo two. In fact the restriction of the cocycle to the disc complement of the two punctures is a homomorphism into the invariant line in the dual coefficients, with the same value on both positive meridians. The braid preserves this homomorphism and is the identity outside the disc. In a local trivialization of that incidence family the supported cocycle is therefore independent of the smoothing path modulo two. Changing the identification of the disc along a path outside it conjugates the two meridians by a loop on which the cocycle vanishes, transporting the coefficient by the same loop. By uniqueness, $\alpha$ is locally constant on the incidence variety of simple tangencies with marked smooth value $b$.

\begin{lemma}\label{lem:low-labels-six}
For a nonlinear component $D$ of weight one the following hold.
\begin{enumerate}
\item $C=D^\vee$ is an integral curve. If $m=\deg C$ and $g$ is the genus of its normalization, then $\deg D\le 2m-2+2g$.
\item If $a,c$ are even, then $m\in\{3,4\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
If the dual has dimension two, simple tangencies through a general $b$ form a connected family. Indeed the polar system on the normalization of $D$ has two-dimensional image, so its general member off the base locus is irreducible by Bertini. A general contact point determines the tangent line through $b$. After restricting $b$ to a dense open, the incidence projection is a locally trivial topological fibration by stratified local triviality. Connectedness of its fibres gives surjectivity on fundamental groups, and the open still surjects on $\pi_1(U)$. Thus $\alpha$ would be a nonzero invariant character. This contradicts moving generation. Since $D$ is nonlinear, $C$ is a curve. Its general contact loci are lines by biduality. Thus the components of the tangency family through $b$ are indexed by $C\cap b^\perp$. A general pencil of planes cuts a degree $m$ morphism from the normalization of $C$ to $\PP^1$. Here the pencil corresponds to a general primal line, which meets $D=C^\vee$ transversely in $\deg D$ ordinary contact values. Each gives one simple ramification point of the pencil map. The full ramification degree is $2m-2+2g$ by Riemann--Hurwitz, proving the bound even if singular branches give additional ramification.

The incidence of two distinct smooth points of $C$ in a common plane is irreducible, being a projective-line bundle over their ordered-pair space. Thus plane-section monodromy is doubly transitive. A simple tangent plane contributes a transposition, whose conjugates give all transpositions, so the group is $\mathfrak S_m$. The assignment of classes is equivariant. A constant assignment would give a nonzero invariant character, excluded by generation. Double transitivity therefore implies injectivity. The sum of the $m$ classes is invariant, hence zero. Every relation with nonconstant coefficients, subtracted from its transform under a suitable transposition, would identify two classes. Consequently the span of the classes is the permutation module modulo its constant line. The pairwise sums come from the even-coordinate-sum hyperplane of the permutation module. Its intersection with the constant line is zero for odd $m$ and the whole line for even $m$. Their span therefore has dimension $m-1$ for odd $m$ and $m-2$ for even $m$.

At a perturbed puncture, a meridian $\gamma$ of $D$ induces a transposition of the labels, and $(T_\gamma-1)\alpha=\lambda(e,-)\bmod2\ne0$. Its exchanged pair therefore sums to this element. By conjugation and double transitivity, all pair sums belong to $\im(\lambda\bmod2)$. When $a,c$ are even this image has dimension two. Thus $m\le4$, and $m=2$ is impossible because the sum would vanish.
\end{proof}

If a branch of the normalization map to $C$ has zero differential, the planes through its image give a branch hyperplane of the plane-section cover. Since the labels are distinct, this hyperplane belongs to the discriminant. For $m=4$ and $a,c$ even, the four labels span a three-space and the pair sums span the whole image of $\lambda\bmod2$. Their restrictions to the radical are equal since their differences belong to its annihilator. They are nonzero because otherwise the three-dimensional span would lie in that two-dimensional annihilator. Every meridian fixing the four labels has moving image in their common annihilator modulo two. At a III/2 point of $D$, the vector $(T-1)e$ also belongs to this annihilator since the change of each label is zero or $\lambda(e,-)$, which vanishes on $e$.
\subsection{High labels}
Now let $D$ be a nonlinear component of weight four and put
\displaybox{\Lambda^s=\{x\in\Lambda_{\QQ}:(T-1)x\in\Lambda\text{ for every monodromy operator }T\}.}
We have $\Lambda^s/\Lambda=G$. If $z$ is a cocycle representing the arc of weight four, then
\displaybox{z(\gamma)\equiv(T_\gamma-1)\beta\pmod {2\Lambda},\qquad \beta\in\Lambda^s/2\Lambda^s.}
Indeed the free class of the arc is divisible by two in $L$. Subtracting twice an integral representative gives a rational coboundary with integral entries, hence the coboundary of a vector in $\Lambda^s$. A representative $b'\in\Lambda^s$ is in the kernel of the displayed coboundary map modulo $2\Lambda$ precisely when $(T_i-1)(b'/2)\in\Lambda$ for all chosen generators. By surjectivity of general-line monodromy this is equivalent to $b'/2\in\Lambda^s$. Hence the kernel is $2\Lambda^s$. This proves uniqueness. For the upper weight at III/2, the moving vector $v=(T-1)e$ is primitive and $Tv-v=(T-1)^2e=-2Te$. Changing $e$ to $\pm e$ or $\pm Te$ therefore leaves $v\bmod2\Lambda$ unchanged. At a node the sign of the primitive axis again disappears. The supported cocycle is braid invariant modulo $2\Lambda$ by the same disc argument, and uniqueness makes $\beta$ locally constant on the marked tangency incidence.

\begin{lemma}\label{lem:high-labels-six}
For a nonlinear component $D$ of weight four the following hold.
\begin{enumerate}
\item If $\beta$ is monodromy invariant, then $D$ is a quadric. This applies in particular if $v/2\bmod\Lambda$ is globally fixed for a primitive moving vector $v$ of weight four.
\item If $\beta$ is not monodromy invariant, then $C=D^\vee$ is a curve and $\deg D\le 2\deg C-2+2g$, where $g$ is the genus of its normalization.
\end{enumerate}
\end{lemma}
\begin{proof}
For invariant $\beta$ choose a representative $b'\in\Lambda^s$. Then $(T-1)b'\in2\Lambda^s$. Replacing $b'$ by $b'+2u$ with $u\in\Lambda^s$ changes $(T-1)b'/2$ by $(T-1)u\in\Lambda$. Thus $T\mapsto(T-1)b'/2\bmod\Lambda$ is well defined. It is a homomorphism since it is a crossed homomorphism with values in the trivial module $\Lambda^s/\Lambda$. The cocycle has nonzero values precisely at the two colliding punctures among the chosen generators, by primitivity of the moving vector. All meridians of $D$ are conjugate in $\pi_1(U)$, hence give the same nonzero value under this homomorphism. The cocycle vanishes at all punctures outside the disc. There are exactly two punctures of $D$ inside and $\deg D$ in all, so $\deg D=2$. If $v/2\bmod\Lambda$ is fixed, then both nonzero entries of $z$ lie in $2\Lambda^s$, whence every generator fixes $\beta$. For noninvariant $\beta$, connectedness of simple tangencies through general $b$ would again force invariance, now in the local system $\Lambda^s/2\Lambda^s$. The polar system argument of Lemma~\ref{lem:low-labels-six} gives a dual curve, and Riemann--Hurwitz gives the asserted bound.
\end{proof}

\section{Principal polarization}\label{sec:principal}

We identify the generic fibre with the Jacobian of a plane section of a fixed smooth quartic K3 surface.

\begin{proposition}\label{prop:six-111}
Let $f:X\to B=\PP^3$ be as in Section~\ref{sec:arithmetic}, with primitive polarization of type $(1,1,1)$. Then $X$ is of $\mathrm{K3}^{[3]}$-type.
\end{proposition}
\begin{proof}

By Section~\ref{sec:pure}, $t=3$ and $M=1$. Let $a$ and $b$ denote the numbers of singular fibres of types $I_1$ and II over a general line. By Section~\ref{sec:heights}, $a+2b=36$.
\par\smallskip\noindent\emph{Step 1. The period matrix at a divisor of type II.}
The Hodge bundle is $T_B$ in the Néron extension by Section~\ref{sec:heights}. At an $I_1$ fibre the monodromy is a primitive transvection by Subsection~\ref{sec:parabolic-sub1}. By Section~\ref{sec:all-radonhigher}, the geometric generic fibre is simple, hence is the Jacobian of a smooth curve of genus three by the solution of the Schottky problem in genus three.
Take local coordinates $t,z_2,z_3$ near a type II divisor $t=0$. After $t=u^6$ the good limit splits integrally as $E_0\times A_0$, since $\Phi_6(1)=1$ and the moving and fixed sublattices are orthogonal in the principal symplectic lattice. Put $\zeta=\exp(2\pi i/6)$. The generator $u\mapsto\zeta u$ acts by $\zeta$ on the elliptic Lie summand and trivially on the others, by Section~\ref{sec:heights}. Choose an equivariant good Lie frame $e_1,e_2,e_3$ by averaging. Let $\alpha_1,\alpha_2,\alpha_3$ be the dual frame. By Section~\ref{sec:heights}, the pulled-back Lie and differential lattices have respective frames $(ue_1,e_2,e_3)$ and $(u^{-1}\alpha_1,\alpha_2,\alpha_3)$. For a scalar modular form of weight $w$ the order downstairs is $(w+\ord_u\Phi_{\mathrm{good}})/6$.

Write $\omega_i,\eta_i$ for the closed period one-forms obtained from an adapted symplectic basis by integrating the symplectic pairing, with $\eta_i=\sum\tau_{ij}\omega_j$. Closedness follows from $d\sigma=0$ by fibre integration along a flat family of cycles. The moving forms $\omega_1,\eta_1$ have downstairs coefficients $O(u^{-1})$ and hence $du$-coefficient $O(u^4)$ upstairs. Closedness shows their tangential coefficients are constant in $u$ modulo $O(u^5)$, and the constant vanishes by equivariance of the moving cycle pair with no fixed vector. The fixed $\omega_j$, $j>1$, have bounded downstairs coefficients and hence $du$-coefficient $O(u^5)$. The leading term of $u\omega_1$ is nonzero along $dt$ by the nonzero limiting elliptic period. The fixed $\omega_j$ have invertible tangential coefficient matrix, since together with $u\omega_1$ their limiting periods are a basis of the original Lie lattice. Indeed the good period matrix at zero is block diagonal with invertible diagonal A-period blocks, and the original frame change scales just its first row by $u^{-1}$. For the fixed cycles the first coordinate in the good frame vanishes at $u=0$, so the corresponding coordinate in the original frame is bounded. In particular the determinant after multiplying the moving column by $u$ is the determinant in the good frame, a unit.

Let $\tau_0$ denote the period of $E_0$ in this marking. We have $\tau_{11}-\tau_0=O(u^2)$ since the elliptic factor has fixed modulus and the tangent action on its period coordinate has character $\zeta^{\pm2}$. Also $\tau_{1j}=O(u)$. Write $\omega_i=A_i\,du+\sum_{k=2}^3 B_{ik}\,dz_k$. The $du\wedge dz_k$ coefficient of $\sum_i d\tau_{1i}\wedge\omega_i=0$ gives
\[
 \sum_{j>1} B_{jk}\partial_u\tau_{1j}
 = A_1\partial_{z_k}\tau_{11}-B_{1k}\partial_u\tau_{11}
   +\sum_{j>1}A_j\partial_{z_k}\tau_{1j}.
\]
The three terms on the right have orders at least $4+2,\ 5+1,\ 5+1$, respectively. Invertibility of the tangential block gives $\partial_u\tau_{1j}=O(u^6)$, and therefore $\tau_{1j}=O(u^7)$.

\par\smallskip\noindent\emph{Step 2. Exclusion of the hyperelliptic case.}
If generically hyperelliptic, ordinary Torelli gives descent over the function field since the involution lifts. Spread the curve over an open of $B$ and take stable reduction over a finite cover of a general line. Deligne--Mumford's criterion that a curve has stable reduction exactly when its Jacobian has semistable reduction gives local degrees one at $I_1$ and good points, six at II (extra ramification simply rescales all orders). At $I_1$ torus rank one and the primitive transvection imply one nonseparating node of thickness one. Indeed all edges of the unique graph cycle contribute the same primitive transvection with exponent their thicknesses. Thus no pair of conjugate nodes separates two components of genus one. At II the curve has compact type. By uniqueness of the decomposition as a principally polarized product the distinguished elliptic factor comes from an elliptic component. Choose the marking of Step~1 by lifting symplectic bases of the components. Specialization identifies their direct sum with the full integral homology, since every node is separating. Let $\gamma$ be the path to a nearest other positive-genus component. Any intermediate vertex is rational by minimality and has valency at least three by stability. Each branch off the path contains a positive-genus component, since a terminal unmarked rational component would be unstable. The genus bound of three therefore allows at most one intermediate vertex, of valency three. Let $s_e$ be the smoothing parameters of the edges of this path in the local deformation of the compact-type curve. The corresponding off-diagonal period block vanishes whenever any $s_e=0$, since that node separates the endpoints. It is therefore divisible by $\prod_e s_e$. By \cite[Proposition~3.4]{HN20}, integrating the leading differential over the dual cycles gives as coefficient of $\prod_e s_e$ the tensor of the endpoint evaluations, times a nonzero constant and, for a path of length two, the normalized bidifferential on the rational component at the two attaching points. This coefficient is nonzero by base point freeness at the endpoints and the formula $dx\,dy/(x-y)^2$ on a rational curve. Thus the order along the family is exactly $\sum_e\ord_u(s_e)$. With $H_i$ the sum of all separating thicknesses in the degree-six model at the $i$th point of type II, we obtain
\[
 H_i\ge\sum_{e\in\gamma}\ord_u(s_e)\ge 7 .
\]

Let $\lambda_{\mathrm{st}}$ be the degree of the stable Hodge determinant. Denote by $\xi_0,\xi_1,\delta_1$ the degrees of the three hyperelliptic boundary classes, corresponding respectively to a nonseparating node, a conjugate pair separating two components of genus one, and a separating node. Normalize all degrees by the degree of the covering curve. The preceding calculation gives
\displaybox{\lambda_{\mathrm{st}}=4-b/6,\qquad \xi_0=a,\qquad \xi_1=0,\qquad
\delta_1=c+\tfrac16\sum_{i=1}^b H_i,}
where $c\in\ZZ_{\ge0}$ counts the separating nodes with their thicknesses away from type II. Separating nodes at compact-type fibres away from II are included in $c$, also at points of good Jacobian reduction. Their unnormalized thicknesses on the original line are integral by stable reduction over that line. By the Cornalba--Harris relation (see \cite[Theorem~1.2]{EG03}), $28\lambda_{\mathrm{st}}=3\xi_0+8\xi_1+8\delta_1$. Hence
\displaybox{3=6c+\sum_{i=1}^b(H_i-1).}
For $b>0$ the right side is at least six, and for $b=0$ it is a multiple of six. Both alternatives are impossible.
\par\smallskip\noindent\emph{Step 3. Reconstruction of the quartic surface.}
Let $\chi_{18}$ be the product of the $36$ even theta constants of genus three. It is a nonzero section of $(\det T_B)^{18}$ at the generic point by Step 2. At $I_1$, sixteen characteristics have nonzero upper coordinate in the vanishing direction. Each contributes at least $1/8$ by the Fourier expansion. At II the six characteristics odd on both factors vanish on the product. Step 1 and the change of Hodge lattice give
\displaybox{\ord_{I_1}\chi_{18}\ge16/8=2,\qquad
\ord_{\mathrm{II}}\chi_{18}\ge(18+6\cdot7)/6=10.} From $72\ge2a+10b=72+6b$ we get $b=0$ and $\operatorname{div}(\chi_{18})=2\Delta$, where $\Delta$ is the reduced discriminant of $f$ and $\deg\Delta=36$. Since $\Pic(B)=\ZZ[\cO_B(1)]$ and $\CC^\times=(\CC^\times)^2$, there is $\eta\in H^0(B,\cO_B(36))$ with $\eta^2=\chi_{18}$. This removes the quadratic twist by \cite[Theorem~1.3.3(iii)]{LRZ10}. Indeed, descend the polarized variety, a Hodge frame, the modular form and its square root to a finitely generated subfield of $\CC(B)$, adjoining also a square root of the constant in the criterion. Such a root belongs to $\CC$. Choose an embedding of the subfield into $\CC$. The criterion gives a Jacobian over the subfield itself. Base change along the original inclusion into $\CC(B)$ gives the required Jacobian.

The vector-valued cusp form $\chi_{4,0,8}$ vanishes along the semistable boundary, and its quotient by $\eta$ gives the canonical quartic by \cite[Proposition~10.1]{CFG20}. Indeed the width is one, so the cusp condition removes the Fourier term of order zero in an adapted frame. The positive integral Fourier orders cancel the simple zero of $\eta$. The quotient has determinant weight $8-9=-1$ and thus extends globally by reflexivity in $\Sym^4T_{\PP^3}(-4)$. Write $B=\PP(V)$, parameterizing lines in $V$. The Euler sequence gives
\displaybox{0\longrightarrow\Sym^3 V\otimes\cO_B(-1)
\longrightarrow\Sym^4 V\otimes\cO_B
\longrightarrow\Sym^4 T_B(-4)\longrightarrow0.}
As $H^i(B,\cO_B(-1))=0$ for $i=0,1$, the resulting section is a fixed quartic in $\PP(V^\vee)$. Write $S$ for its zero locus.

For $\mathcal Q=V\otimes\cO_B/\cO_B(-1)$, the plane equation is a section of $\Sym^4\mathcal Q$. The discriminant has degree $3(4-1)^2=27$ in its coefficients, so its determinant weight is $4\cdot27/3=36$, as one sees on scalar matrices. It gives a nonzero section of $(\det\mathcal Q)^{36}\simeq\cO_B(36)$. It vanishes on $\Delta$ because a smooth plane section would give good Jacobian reduction. Its divisor is therefore $\Delta$ with multiplicity one. Any singular point of $S$ forces the plane of hyperplanes through that point into the discriminant with order at least two. Indeed the derivative of the discriminant at an ordinary one-nodal curve is node evaluation, which vanishes on all variations of the plane because the ambient gradient vanishes there. At a smooth point of the plane discriminant the unique singular point is an ordinary node. In fact the projective gradient of the discriminant gives the fourth Veronese image of the singular point on the dense one-node locus, hence extends the singular-point map on the entire smooth locus. Every incident singular point is obtained as a limit from that dense locus, since the incidence of a quartic with a marked singular point is a projective bundle over the plane. This proves uniqueness. The differential of the incidence projection is then injective there, since the extended singular-point map gives an inverse. Its kernel is the kernel of the Hessian at the singular point, proving the assertion. Consequently every non-nodal singular section or section with several singular points has zero discriminant differential. In all cases the plane through an ambient singular point would occur with multiplicity at least two, a contradiction. Thus $S$ is smooth.

The section identifies the generic fibre with the Jacobian of the generic plane section over the base field. It follows that the sixfold is birational to the moduli space of stable pure one-dimensional sheaves on $S$ with Mukai vector $(0,H,-2)$, for a generic polarization, where $H=\cO_S(1)$. Indeed the degree-zero line bundles on the smooth sections form a dense open part of that moduli space. The quartic is a K3 surface and $H$ is primitive since its square is four in an even lattice. The primitive Mukai vector has square four, so \cite[Theorem~8.1]{Yos01} gives deformation type $\mathrm{K3}^{[3]}$. The same is true of $X$ by Huybrechts' birational deformation theorem, recalled in \cite[Theorem~1.1]{KLSV18}.
\end{proof}
\related{For the reconstruction of a K3 surface from a family of integral plane quartics, see \cite[proof of Theorem~6]{Saw15}.}

\section{\texorpdfstring{The polarization type $(1,1,4)$}{The polarization type (1,1,4)}}\label{sec:114}

We reconstruct the canonical quartic and a subgroup of its Jacobian from the theta gradients. We then compare the resulting family with the Albanese fibres of moduli spaces on abelian surfaces.

\begin{proposition}\label{prop:six-114}
Let $f:X\to B=\PP^3$ be as in Section~\ref{sec:arithmetic}, with primitive polarization of type $(1,1,4)$. Then $X$ is of $\mathrm{Kum}^{[3]}$-type.
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:prop:six-114}.}}\par
By Section~\ref{sec:pure}, $t=2$.
We use the local period and numerical results of Section~\ref{sec:heights}, Section~\ref{sec:arithmetic} and Section~\ref{sec:parabolic}, and the simplicity of the very general fibre. The integer $b$ with $b\lambda$ induced by the primitive global line bundle may be one or two. All divisor counts are on a general line of the base $B=\PP^3$, including each prime with its degree. In particular the proof allows linear components.

\subsection{The principal quotient and the six characteristics}\label{sec:114-sub1}
On the smooth base let $A$ be the abelian scheme with the given origin and primitive polarization $\lambda$, and put $K=\ker\lambda$, $J=A/K[2]$.
Write $\Lambda=H_1(A,\ZZ)$ and use an elementary-divisor basis of blocks $1,1,4$. The lattice $\Gamma$ of $J$ is obtained by halving both vectors of the last block, so $\lambda$ is unimodular on $\Gamma$. The decomposition
\displaybox{\Gamma/2\Gamma=W\perp U,\qquad
  W=K/K[2]\subset J[2],\qquad U=\im(\Lambda\longrightarrow\Gamma/2\Gamma)}
is intrinsic and monodromy stable. We use the identification $J[2]\simeq\Gamma/2\Gamma$ given by doubling representatives. The first two elementary-divisor blocks give $U$ and the last gives $W$, which has dimension two. The isogeny does not alter the rational periods or the Hodge bundle, whose upper extension is $T_B$. Integration of the symplectic form over a flat cycle gives a closed one-form on the base, including for the rational cycles of $J$.

The principally polarized threefold $J$ is generically simple, hence geometrically the Jacobian of a smooth genus-three curve by the solution of the Schottky problem in genus three. The six characteristics $\alpha_i$ odd on both $W$ and $U$ are even. They are the sums of the unique odd refinement of $W$ with the six odd refinements of $U$. Let
$\theta_i=\theta[\alpha_i](0)$.
At most one of the six vanishes identically. Indeed an effective even characteristic on a smooth genus-three curve gives a degree-two pencil, necessarily the unique hyperelliptic pencil. Use the product of the non-identically-zero factors, of number $\ell=6$ or $5$. This set is permuted by monodromy. The theta transformation formula makes its product a form of weight $\ell/2$ up to finite multipliers. One may raise to a common power and divide all orders by that power. In the upper Hodge extension its degree is $2\ell$, since $\deg\det T_B|_{\PP^1}=4$. At additive points of order $m$ we count the order in the good-reduction frame divided by the base-change degree, plus the Hodge correction $\ell/(2m)$.

If a theta constant vanishes identically, then $b=1$. The effective even theta characteristic is unique. Equivalently, the even symmetric theta divisor containing the origin is unique and hence intrinsic on the principally polarized Jacobian with its origin. It descends over the generic field because that effective divisor itself is invariant under descent. Its pullback to $A$ gives the primitive polarization and its closure on the smooth total space is Cartier.

\subsection{Divisorial estimates}\label{sec:114-orders}
Count the formal weights $1,2,4$ by $n_0,n_1,n_2$. A node contributes one weight and the additive types contribute the two weights $g,\delta g$, with $\delta=1,2,3$ for II, III/2, IV/3. The largest local weight divides four, so IV/3 is absent. We have
\displaybox{n_0+\frac{n_1}{2}+\frac{n_2}{4}=24,\qquad
 12h=n_0+2n_1+4n_2 .}
We compare orders with $\ell/(12s)$ per formal entry of weight $s$. Their sum is $2\ell$.

At a node with primitive vector $v$ of divisibility $s$, the monodromy on $\Lambda$ is a transvection with coefficient $1/s$ relative to $\lambda$. At $s=1$ the vector remains primitive in $\Gamma$. At $s=2,4$ the primitive vector in $\Gamma$ is $x=v/2$, since the low coordinates of $v$ are multiples of $s$ and at least one last-block coordinate is odd. For $s=2$ at least one low coordinate is twice an odd number. The resulting widths on $\Gamma$ are $1,2,1$, respectively. In a symplectic basis with the primitive vector first, a theta characteristic with quadratic refinement taking value one there has first upper coordinate one. Its Fourier series gives order at least the width divided by eight. Other characteristics have nonnegative order. Four of the six odd refinements on $U$ take value one on a prescribed nonzero vector. More generally, split off the plane of a symplectic pair $x,y$ in a symplectic four-space. Each assignment of $q(x),q(y)$ has plane parity $q(x)q(y)$. On the complementary plane there are three even and one odd choices. Thus the multiplicities of the ordered pairs of values are
\[
\begin{array}{c|rrrr}
(q(x),q(y))&(0,0)&(0,1)&(1,0)&(1,1)\\ \hline
\operatorname{Arf}(q)=1&1&1&1&3\\
\operatorname{Arf}(q)=0&3&3&3&1
\end{array}
\]
We use these counts also for the other polarization types. The odd refinement on $W$ takes value one on every nonzero vector. The order estimates are therefore

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllll@{}}\toprule
$s$ & Primitive vector mod two & Width & Six factors & Five factors \\ \midrule
$1$ & nonzero in $U$ & $1$ & $1/2$ & $3/8$ \\
$2$ & nonzero in both summands & $2$ & $1/2$ & $1/4$ \\
$4$ & nonzero in $W$ & $1$ & $3/4$ & $5/8$ \\
\bottomrule\end{tabular}\end{adjustbox}}

For additive monodromy $T$ of order $m$ put $E=(T-1)\Lambda$, a saturated sublattice of rank two. Once its rational plane splits off unimodularly in $\Gamma$, the stable Hodge limit is the product of an elliptic curve and a surface. The fixed and active eigenvalues are disjoint. For a local parameter $t_0$ write $t_0=u^m$ on the good cover. In a symplectic basis of $\Gamma$ adapted to the splitting, \eqref{eq:all-radonhigher-B} gives $\tau_{12},\tau_{13}=O(u^{m+1})$. The theta constant of a characteristic odd on both factors vanishes identically when $\tau_{12}=\tau_{13}=0$. Its order in $t_0$ is therefore at least $(m+1)/m$, and we use only the lower bound $(m-1)/m$.

For II, $(T-1)|_E$ has determinant one, so $E$ is an orthogonal integral summand of $\Lambda$.

\begin{enumerate}
\item If $g=1$, the active plane lies in $U$ mod two. Three of the six characteristics are odd on both factors. Even the five-factor product therefore has order at least $5/12+2\cdot5/6$.
\item The case $g=2$ would give a direct summand $(\ZZ/2)^2$ of $(\ZZ/4)^2$, impossible.
\item If $g=4$, halving both generators gives the unimodular active lattice of $\Gamma$, with reduction $W$. All $\ell$ characteristics are odd on both factors.\end{enumerate}
For III/2 the orthogonal projection of $\Lambda$ to $E_{\QQ}$ is $(T-1)^{-1}E$, by saturation of the moving image.

\begin{enumerate}
\item For weights $1,2$, this index-two enlargement of $E$ is unimodular, is contained in $\Lambda^\vee$ by the projection formula, and hence lies in $\Gamma$ since it is contained in $\tfrac12\Lambda$. On its reduction $T$ acts by a nontrivial transvection, as $\det(T-1)|_E=2$. Its direction $z$ is in $U$ since $T$ acts trivially on $W$ at this prime. Indeed the local image $(T-1)K$ is generated by the classes of the two formal entries divided by their divisibilities, hence lies in $K[2]$. The image of $T-1$ modulo two on $\Gamma$ is consequently orthogonal to $W$. If the enlarged plane reduces inside $U$, three characteristics are odd on both factors. Otherwise write its basis as $z,u_0+w_0$, with $w_0\ne0$ in $W$, $u_0\in U$, $\langle z,u_0\rangle=1$. Exactly one odd refinement of $U$ has values $1,0$ on $z,u_0$, by specifying the even restriction to their plane and the unique odd one on its complement. This gives an odd restriction to the active plane. Thus for six factors there is a strict excess over the assigned order $\ell/8$, already attained by the Hodge correction. For five factors that correction suffices.
\item For weights $2,4$, take $e,v=(T-1)e$ of divisibilities $2,4$ with pairing of magnitude four. Both $e/2,v/2$ belong to $\Gamma$ and give a unimodular basis of the active plane. The first reduces nontrivially in both summands and the second in $W$ alone. Exactly two refinements are odd on this plane, those vanishing on the $U$-projection of $e/2$ in their $U$-part. At least one is retained, giving order at least $\ell/8+1/4$ even using only the first possible stable vanishing. This exceeds the assignment $\ell/16$ by at least $5\ell/48$.\end{enumerate}
It follows that each weight-four entry gives a surplus at least $5\ell/48$, including when paired at an additive prime. For $\ell=6$ all other comparisons are nonnegative. For $\ell=5$ the only possible deficit is $1/24$ at each weight-one node. If $n_2>0$, the degree identity gives $n_2\ge2$, and the surplus of at least $50/48$ exceeds even $24/24$. Thus $n_2=0$.

If $n_1>0$, the six-factor estimates give strict excess at a node of weight two or a III/2 point, and the other possibilities for weight two have been excluded. In the five-factor case $b=1$, and the Riemann--Roch polynomial $4\binom{z+3}{3}$ is integral at $z=h/2=1+n_1/16$. Here $h/2=(n_0+2n_1)/24$ and $n_0=24-n_1/2$. Indeed, if $v_2(z)<0$, then $v_2(4\binom{z+3}3)=1+3v_2(z)<0$. Thus $16\mid n_1$, so $n_1>0$ implies $h\ge4$. Since $n_2=0$, we have $M=2$ and $2K\subset K^{\rm mon}$, whence $k\ge4$. With $r=b_2\ge4$, $t=2$, $D=4t^3=32$, the first term of the section inequality in Section~\ref{sec:arithmetic} would give
\displaybox{24\ \ge\ k\,\frac{(ht)^3}{D}\frac{r+1}{r+4}
       \ \ge\ \frac{4\cdot 8^3\cdot5}{32\cdot8}=40.}
Consequently $n_1=n_2=0$ and $n_0=24$. The only types are low nodes and low II. Write their respective counts as $a,c$, so $a+2c=24$. Every such meridian acts trivially on $K$. As divisorial meridians normally generate the fundamental group of the open in $\PP^3$, $K$ is constant and $W$ is fixed pointwise.

\subsection{Excluding a hyperelliptic Jacobian}
Suppose $J$ is generically hyperelliptic. Hyperelliptic Torelli identifies the automorphisms of the curve and of its principally polarized Jacobian, so the generic curve descends. Its eight branch labels identify $J[2]$ with the space of even subsets modulo complements, with pairing given by intersection parity.

The action of the permutations on this space is faithful. An involution with $j<4$ disjoint transpositions has rank $j$ after subtracting the identity, and one with four has rank two. Thus a low nodal meridian is a transposition. The reduction modulo two of a type II meridian has order three and moving rank two, so gives a single three-cycle. A good meridian acts trivially. Choose even-subset representatives $S,T$ of a basis of $W$. The four cells indexed by the two indicator functions have odd sizes by the odd intersection and even cardinalities of $S,T$. Their sizes are $5,1,1,1$ or $3,3,1,1$. A permutation fixing $W$ pointwise can only translate all pairs of indicators by the same element of $\FF_2^2$. Each meridian fixes some label and therefore preserves each cell. The translation of the indicators defines a homomorphism to $\FF_2^2$, since $S,T$ are fixed modulo complements. It vanishes on every meridian, hence is trivial by normal generation. In particular the singleton labels are globally fixed.

Restrict to a general line and pass to a finite cover for labelling and admissible reduction, dividing all degrees by the cover degree. On the stable rational eight-pointed curve call the order of a nodal smoothing parameter its length. An odd cut of length $l$ gives a ramified node of length $l/2$ on the double cover. An even cut has two unramified nodes of length $l$ with homologous vanishing cycles, giving total width $2l$, also after contraction of a rational bridge.

At a node of the abelian degeneration there is a single even cut. Indeed the positive semistable monodromy logarithm has rank one, so the primitive cycles of all nonseparating nodes coincide up to sign. The class of each lifted loop modulo two is represented by the cut, as one sees by intersecting with lifts of arcs between marked points. Distinct even cuts therefore give distinct nonzero classes. The unique class is the transvection vector, hence represents the two swapped marks, and the cut has length $1/2$. There are no even cuts at good or II places. If $D_3$ is the sum of three-mark lengths, the Cornalba--Harris relation \cite[Theorem~1.2]{EG03} gives $28(4-c/6)=3a+4D_3$, $D_3=10+c/3$.
At a II place the stable double cover has compact type with positive-genus components. Indeed all cuts downstairs are odd, so every component downstairs has at least four branch flags counting nodes. The inertia spectrum on first homology has four ones and the two primitive sixth roots. There is no permutation of component summands, since interchanging a pair produces opposite eigenvalues and cycling a triple produces three eigenvalues differing by cube roots of unity. Only one component can have nontrivial action on first homology. A genus-three component with order-six action and genus-two quotient violates Riemann--Hurwitz. A genus-two component with elliptic quotient is impossible as each ramified orbit contributes at least three against a total of two. An elliptic component with order-six action has only one fixed point. It is therefore terminal and carries the three cycled labels. Every other component is fixed pointwise, since an elliptic translation fixing an attachment is trivial. At the terminal attachment the product of tangent multipliers is a primitive sixth root. In the local equation $xy=u^m$ after a base change of degree $r$, the action $u\mapsto e^{2\pi i/r}u$ gives this product as $e^{2\pi im/r}$. Thus the length upstairs is $m/r\ge1/6$. The node is ramified, so its length downstairs is $2m/r\ge1/3$. These cuts lie entirely within mobile cells and consume at least $c/3$ of $D_3$.

For any fixed mark $i$, evaluating a holomorphic differential at its Weierstrass point defines a rational line in $\Omega^1_B$, by dualizing the Hodge identification. Write its saturation as $\cO(-k_i)$. The Euler sequence gives $k_i\ge2$. On a general line the evaluation from the upper extension has no poles at this mark. At good and semistable places this is stable evaluation. The fixed mark lies outside any two-mark bridge that is contracted. At II the point lies on an inactive component with trivial derivative of inertia. In a nonvanishing invariant cotangent frame and a pulled-back frame of $T_B$, each entry on a local cover of degree $r$ is invariant under rotation and has pole of order at most $r/6$, hence no pole. The evaluation is generically nonzero and factors through the dual of the saturated line. Indeed on the general line the saturated inclusion is a subbundle, so regularity of the evaluation implies regularity of the induced map from its dual. The cotangent degree upstairs at a Weierstrass point is $\psi_i/2$ by ramification. It follows that
$\psi_i\ \ge\ 2k_i\ \ge\ 4$.
For three fixed labels their cotangent sum equals the total length of cuts separating one of the three from the other two, by using the other two as anchors. No even or mobile-only cut contributes. The sum is at most ten but at least twelve.

For two fixed labels $p,q$, denote the mobile triples by $A_0,B_0$. Group the three-mark lengths by the smaller side of the cut.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}ll@{}}\toprule
Total & Three labels on that side \\ \midrule
$u$ & One entire mobile triple \\
$v$ & Two from one mobile triple, one from the other \\
$w$ & Two from one mobile triple, one fixed label \\
$y$ & One from each mobile triple, one fixed label \\
$z$ & Both fixed labels, one mobile label \\
\bottomrule\end{tabular}\end{adjustbox}}

Then $u\ge c/3$ and $v+w+y+z\le10$. The formula for $\psi_p+\psi_q$, obtained using each as an anchor for the other and the same third label, counts all cuts separating $p,q$. Thus $w+y\ge8$ and $v+z\le2$. For every $a_0\in A_0,b_0\in B_0$ forget to $p,q,a_0,b_0$. The three boundary divisors on $\overline M_{0,4}$ have equal degree. Sum over all nine choices, comparing twice the $pq\mid a_0b_0$ degree with the sum of the other two. A $v$-cut gives two such $pq$ separations and a $z$-cut six. A $w$-cut gives six separations in the other two partitions combined and a $y$-cut four. The remaining cuts give none. Hence $2(2v+6z)=6w+4y$, $12\ge 2v+6z=3w+2y\ge16$.
This excludes the hyperelliptic case.

\subsection{The signed frames}\label{sec:114-frames}
All six theta constants are nonzero at the generic point. The strict surplus at II in \S~\ref{sec:114-orders} gives $c=0$, so $a=24$. The product $P=\prod_i\theta_i$ has order exactly $1/2$ at each node, exhausting its degree. In fact a transvection in $x$ acts on a refinement $q$ by adding $(1+q(x))\langle -,x\rangle$. For a low node the four refinements with $q(x)=1$ are fixed and the other two are exchanged. The equality of total orders thus forces order $1/8$ on each fixed factor and zero on each exchanged factor. No further zeros occur in codimension one.

Order the three nonzero elements $w_a$ of the fixed plane $W$. On period charts set
\displaybox{p_{ai}=\frac{\nabla_z\theta[\alpha_i+w_a](0)}{\theta_i},
  \qquad P_i=(p_{1i},p_{2i},p_{3i}).}
The gradients are covectors on the Lie space. Dividing by the theta constant gives Hodge vectors and hence tangent vectors of $B$, up to finite scalar factors. The three odd numerator characteristics together with the five $\alpha_j$, $j\ne i$, form a special fundamental system. Indeed the azygetic parity test for each triple follows from the sum of three distinct genus-two odd characteristics being even and $\sum w_a=0$. The genus-three Jacobi derivative formula gives
\displaybox{\det P_i=\epsilon_i\pi^3\frac{P}{\theta_i^4},
            \qquad\epsilon_i=\pm1 .}
See \cite[Proposition~5.1]{DFS17}.

We show that the columns are permuted up to signs, with the order $a$ unchanged, and that the determinant has no ambiguity on a label stabilizer. First the sections
$s_i(z)=\theta[\alpha_i](z)^2/\theta_i^2$
of the common rigidified $2\Theta$ are intrinsic and simply permuted. Indeed changing the symmetric theta line tensors it by rigidified two-torsion, and the scale is fixed by evaluation at zero. For $w=(\tau q+p)/2$ supported on the $W$ handle an order-two lift of translation is
\displaybox{(R_w s)(z)=
 e^{\pi i q^\top\tau q/2+2\pi i q^\top z+\pi i q^\top p/2}s(z+w).}
Quasi-periodicity gives $R_w^2=1$. Applied to $\theta[a,b'](z)^2$ this gives $\theta[a+q,b'+p](z)^2$ times $\exp(-\pi i(q^\top b'+q^\top p/2))$. This constant is independent of $i$ on our six characteristics. Reducing characteristics modulo two does not affect squares. The quadratic term of $R_{w_a}s_i$ at zero is thus a common nonzero multiple of $p_{ai}^2$. An order-two lift is unique up to sign, so continuation of these squares has at most one common sign per row.

At a node take a symplectic basis with the pinched vector first and $W$ in the complementary handles mod two. This is possible by choosing a partner orthogonal to $W$ mod two and completing the resulting pair. Numerator and denominator of each $p_{ai}$ then have identical characteristic coordinates in the vanishing handle. For a fixed label their first upper coordinate is one. Under $\tau_{11}\mapsto\tau_{11}+1$ each Fourier term has the same multiplier $\exp(\pi i/4)$, since $n(n+1)$ is even. Thus each fixed-label column is single-valued and nonzero generically by Jacobi, proving the common sign on squares is positive there. Good meridians contribute none. Since the possible sign on the squares is common to the row, it defines a character of the fundamental group. Normal generation makes this character trivial. The original columns are thus permuted up to individual signs.

To check orientation we use the unique linear relation among the six $s_i$. Its coefficients in a local frame are
$c_i=\epsilon'_i\theta_i^4/P$
for nonzero constants $\epsilon'_i$. Write the vector of second-order theta constants as $\Omega=e_0\otimes r_0+e_1\otimes r_1\in\CC^2\otimes\CC^4$. By Riemann addition the functionals giving the six theta squares on the second-order theta vector at $z$ are represented up to signs by $(J_0\otimes D_i)\Omega$, where
\displaybox{J_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 X_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z_0=\diag(1,-1).}
The $D_i$ are the tensor products of $J_0$ with $I,X_0,Z_0$ in either order. They form a basis of the alternating matrices of order four. They are pairwise orthogonal for the wedge pairing, since $D_i^2=-I$, $\tr(D_iD_j)=0$ for $i\ne j$, and the derivative of the Pfaffian at $D_i$ is $\Pf(D_i)\tr(D_i^{-1}\,\cdot\,)/2$. The values $D_i(r_0,r_1)$ are constant multiples of $\theta_i^2$, so $r_0,r_1$ are independent. The unique alternating form up to scale annihilating both rows is contraction of a volume form by $r_0\wedge r_1$. Its coefficients in this basis are constant multiples of $\theta_i^2$ by wedge orthogonality. Normalizing the sections gives precisely the claimed relation.

By uniqueness, continuation of the $c_i$ gives a permutation times a common scalar in the inverse determinant Hodge line. Write $c_i=d_i/\det P_i$ with $d_i$ constant and nonzero by the Jacobi identity. If a loop induces a permutation $\pi$ and column signs of product $\delta_i$ at label $i$, its common scalar is $\delta_i d_i/d_{\pi(i)}$. For successive loops the intermediate constants $d_{\pi(i)}$ cancel. Hence the scalars multiply, and a power fixing every label has scalar $\pm1$. Thus they define a finite character. It is one on every node meridian by a fixed label and the Fourier calculation, and also on good meridians. Therefore each label stabilizer acts on its frame by determinant-one sign changes, a subgroup of order at most four.

\subsection{Extension and the abelian frame cover}\label{sec:114-extension}
Let $k_0$ be the cardinality of an orbit of the six labels. Let $d_0$ be the order of the sign group over one label. The connected cover corresponding to one label and its ordered signed frame has degree $k_0d_0$. It is algebraic by Riemann existence. Let $\varphi:Y\to B$ be the finite map from the normalization in its function field.

At a general node a fixed label has trivial frame monodromy. For a permuted label the first upper coordinate is zero. Its Fourier series is unchanged by $\tau_{11}\mapsto\tau_{11}+2$, so the doubled meridian fixes the frame. Thus in codimension one the cover is unramified on fixed sheets and locally $t_0=s^2$ on permuted sheets. For a fixed sheet the columns are regular and their determinant is a unit by \S~\ref{sec:114-frames}. On a permuted sheet the entries are regular and the determinant has order one in $s$. Indeed their denominators are units, and $P/\theta_i^4$ has order $2(1/2)=1$ in $s$. For fixed labels the order of the denominator in each ratio is cancelled by the shifted Fourier order of the numerator.

The leading columns on a permuted sheet are tangent to the discriminant. The first gradient component is $O(s)$, since the shift-zero series has constant term independent of the first abelian coordinate. This component is evaluation of the invariant differential on the vanishing cycle. Under the Hodge identification the corresponding period $\xi_1$ is conormal on $t_0=0$. Indeed the unipotent $A$-periods form a basis up to that divisor, and closedness of the dual period gives
\displaybox{\sum_j d\tau_{1j}\wedge\xi_j=0 .}
The only polar term is $(2\pi i)^{-1}dt_0/t_0\wedge\xi_1$, so $\xi_1$ is a nonzero multiple of $dt_0$ there.

It follows that the columns lift by $(d\varphi)^{-1}$ to regular vector fields, since division of the normal coefficient by $2s$ introduces no pole. The lifted determinant is a unit. The nonvanishing in \S~\ref{sec:114-frames} handles all good divisors as well. The signed frame and its inverse are consequently holomorphic off a subset of codimension at least two. Reflexive extension and GAGA give
$\cO_Y^3\simeq T_Y$. Here both sheaves are reflexive, the tangent sheaf being the dual of $\Omega_Y^1$, and the inverse frame extends by the same argument.
The connected automorphism group $G=\Aut^0(Y)$ has Lie algebra $H^0(Y,T_Y)$, of dimension three. Evaluation of the three global fields is an isomorphism at every smooth point. Each such orbit is open with finite stabilizer, so irreducibility gives a single orbit, with complement of codimension at least two. By \cite[Theorem~3]{Bri10}, the Albanese morphism is equivariant over $G/H$, with $H$ affine containing $G_{\mathrm{aff}}$ with finite index, and the fibres are normal. Each fibre meets the open orbit in an affine open, a quotient of $H$ by a finite stabilizer. By transitivity on the base the complement in that fibre has codimension at least two. A positive-dimensional affine open of this kind in a normal projective fibre would have nonconstant functions extending to the projective fibre, impossible. Thus $H$ is finite, $G$ is abelian and the open orbit is complete. In particular $Y$ is an abelian threefold.

For $L=\varphi^*\cO_B(1)$ the four pulled-back sections are independent and $L$ is ample. Riemann--Roch gives
$4\le h^0(Y,L)=L^3/6=k_0d_0/6\le6\cdot4/6=4$.
Consequently $k_0=6$, $d_0=4$, and $\varphi$ is the complete polarization map. Over the label cover the frame monodromy is the full group of determinant-one diagonal signs, acting simply transitively on the four choices. Right multiplication by these signs therefore gives the deck transformations over that cover. They act regularly on $Y$ by normalization. Their derivatives in the lifted global frame are the whole determinant-one diagonal sign group. The three tangent axes therefore give elliptic subtori $E_i\subset Y$, obtained by the images of one plus the linear part of each nonidentity sign transformation. Their addition map is an isogeny.

\subsection{The three-parameter family of covers}\label{sec:114-triples}
The full deck group of $\varphi$ is exactly this sign group. Indeed the 24 letters of the general fibre form six blocks of four. Each conjugate of a node meridian fixes every letter in a fixed block or moves all letters of that block to another block. The transitive action on the six blocks is generated by transpositions and is therefore $S_6$. Any two blocks are separated by a conjugate meridian fixing just one of the pair pointwise. Thus belonging to a common block is intrinsic to the permutation action, by comparison of the sets of such meridians fixing a letter. A deck transformation commutes with monodromy and preserves this partition. Its action on the blocks is trivial since the centralizer of $S_6$ in $S_6$ is trivial. Its value on one letter determines it, so at most four deck transformations occur.

Put $\rho:\prod E_i\to Y$ for addition, with kernel $D_0$. The sign changes preserve $D_0$. Adding the transform positive only in the $i$-th coordinate to a point of $D_0$ gives $2k_i\in D_0\cap E_i=0$. Thus $D_0\subset\prod E_i[2]$, and its projection onto any two factors is injective. In particular $|D_0|\le16$.

The line bundle $\rho^*L$ splits as an exterior product $M_1\boxtimes M_2\boxtimes M_3$. Indeed the polarization has no cross terms by invariance under the linear sign changes, and a degree-zero twist splits by product duality. For $d_i=\deg M_i$ we have
\displaybox{\prod_i d_i=4|D_0|.}
These are powers of two. No $d_i=1$ by base point freeness. If $d_i=2$, the involution of the degree-two system on $E_i$ acts by a scalar on sections and commutes with $D_0$ since its translations have order dividing two. It would descend to a deck transformation of determinant $-1$, impossible. Thus $d_i\ge4$, forcing $d_i=4$ and $|D_0|=16$. All projections onto pairs are isomorphisms. After symplectic level-two identifications with one plane $V$, this says
$D_0=\{(k_1,k_2,k_3)\in V^3\mid k_1+k_2+k_3=0\}$. Indeed the third coordinate is a linear function of the first two, and both partial maps are isomorphisms by injectivity of the other projections. Every linear isomorphism of two-dimensional symplectic spaces over $\FF_2$ preserves the pairing.
Translate the factors to take $M_i=[2]^*\cO_{E_i}(0)$, with the natural $V$-linearizations. On each factor the four eigencharacters have one-dimensional spaces of sections, by descent through multiplication by two. The given $D_0$-linearization of the product differs from the restricted product one by a character. Characters of $D_0$ extend to $V^3$. Translating the factors by four-torsion allows all such character shifts by the perfect degree-four commutator pairing. Thus the four sections are products $\theta_{1a}\theta_{2a}\theta_{3a}$, $a\in V^\vee$
of matched eigenvectors. Rescaling them only changes projective coordinates. For the linearization of inversion normalized at the origin, the trivial character is odd and the three others are even. This follows from the decomposition into degree-one theta lines on the quotient elliptic curve, where the divisor of the trivial-character section contains the origin, and the other three divisors miss it. Therefore the linear two-factor sign changes preserve the four products projectively. Since they exhaust the deck group, they give precisely the six-column partition.

The three Legendre parameters vary in the irreducible threefold $\mathcal T=(\PP^1\setminus\{0,1,\infty\})^3$. The quotients, eigenlines and derivative directions are algebraic over this space after local choices of frames, which only change the base by projectivities. The four products have no common zero since in each factor at most one of the four eigenvectors can vanish at a given point. They define finite maps by ampleness. At a regular base point, pushing forward the three axes on $Y$ gives an ordered triple of projective vectors at each of six labels. For a triple obtained from a fibration, \S~\ref{sec:114-frames} identifies these directions at a general $b$ with the 18 odd theta gradients, hence with 18 bitangents of the canonical quartic in $\PP(\Omega^1_{B,b})$. The same six columns are used in all three rows.

\subsection{Reconstruction of the fibration with its section}\label{sec:114-lines}
Write $(a,i)$ for the odd characteristic indexed by one of the three even genus-one characteristics on $W$ and one of the six odd characteristics on $U$. Choose the seven entries
$(1,1),(2,1),(3,2),(3,3),(3,4),(3,5),(3,6)$.
Any three have even sum. On $W$ the sum is odd exactly for three distinct rows. On $U$ it is odd exactly when a column repeats. For this list these conditions coincide. The six differences from the first characteristic have pairing one for every pair of distinct vectors by the triple parity. Their Gram matrix is the sum of the identity and the all-ones matrix of size six. Its square is the identity over $\FF_2$, hence it has rank six. The seven form an affine basis and hence an Aronhold system.

A smooth plane quartic is determined by its bitangents \cite{Leh05}. For the chosen Aronhold system, the seven bitangents suffice by Riemann's formula \cite[Corollary~4.2 and Proposition~4.3]{Fio19}.

The recovery is algebraic on the full open of configurations arising this way. In fact the parameter space of smooth embedded quartics with an ordered Aronhold system is finite étale over the smooth quartic open in $\PP^{14}$. Its map to the space of seven ordered lines is separated and quasi-finite with at most one geometric point in each fibre. Both spaces are smooth of dimension 14, so every nonempty connected component dominates the irreducible target. In characteristic zero the uniqueness of fibres gives one component and degree one. The quasi-finite form of Zariski's main theorem makes the map an open immersion. Equivariance gives the same recovery in a varying plane. At a generic base point it is independent of the allowed simultaneous permutations, since each choice recovers the given quartic.

The differences of three row labels in any one column span $W$ on the recovered Jacobian. This is invariant under row and simultaneous column permutations. If $C$ is the recovered canonical curve, the original abelian variety is geometrically
$A_C=(J_C/W)^\vee$.
Indeed in the lattice of \S~\ref{sec:114-sub1} the kernel of the dual of $A\to J$, using the principal identification of $J$ with $J^\vee$, is exactly $W$.

There is at most one isomorphism class of forms of $A_C$ carrying the required projective Hodge identification and the differential condition of a Lagrangian fibration. Locally Torelli supplies the marked identification. All identifications here preserve the origin and the polarization. Indeed the recovered principally polarized Jacobian and the subgroup $W$ specify the marked cover, whose polarization is the pullback of the principal one. A polarized automorphism of $A$ preserves $K[2]$ and descends to a polarized automorphism of $J$ by injectivity of isogeny pullback on the Néron--Severi group. This descent is faithful, since any difference with zero composite to $J$ takes values in a finite kernel. After imposing the prescribed projectivity the only automorphisms left are $\pm1$ by Torelli, since a nonhyperelliptic curve automorphism trivial on its canonical plane is trivial. For two systems giving these data, the scheme of polarized isomorphisms respecting the projectivity has a geometric point over the generic field by the reconstruction. Its geometric points form a simply transitive $\{\pm1\}$-set. After shrinking the base this gives a finite étale double cover, on which we compare the two systems. Each symplectic form gives a Hodge isomorphism
\displaybox{\eta:T_B\longrightarrow F^1\mathcal H,\qquad d_\nabla\eta=0}
on a dense base open, where $\mathcal H$ denotes relative first de Rham cohomology. The differential identity follows by integrating over flat cycles. The projective identification means that after comparison the maps differ by a nowhere vanishing scalar function $h_0$. By functoriality of the Gauss--Manin connection,
\[
 0=d_\nabla(h_0\eta)(v,w)=v(h_0)\eta(w)-w(h_0)\eta(v).
\]
Taking independent tangent vectors $v,w$ gives $dh_0=0$. But the scalar changes sign under the deck involution and cannot be a nonzero constant on a connected double cover. Thus the torsor splits. Only the Hodge isomorphisms and the identities $d_\nabla\eta=0$ enter this comparison. Because both systems have an origin, this identifies their generic abelian fibres over the base field, hence gives birational total spaces.

\subsection{Dominance by Kummer systems}\label{sec:114-kummer}
Let $S$ be an abelian surface with $\NS(S)=\ZZ H$, where $H$ is an ample class of type $(1,4)$. The Mukai vector $v=(0,H,-4)$ is positive and primitive, with $v^2=H^2=8$. Since $\NS(S)=\ZZ H$, every effective divisor of class $H$ is integral. A pure sheaf of vector $v$ has generic rank one on its support, so every proper nonzero subsheaf has finite positive colength. Thus every ample class is $v$-generic. The Albanese fibre of the moduli space of stable sheaves of vector $v$ is a generalized Kummer sixfold in deformation type by \cite[Theorem~0.2]{Yos01}. Its support map is to $|H|=\PP^3$ after choosing the Albanese value, and the sheaves $\cO_C$ give a section. Indeed the Albanese image of this family is constant since the parameter space is projective space. Over a smooth $C\in|H|$ its fibre is $\ker(J(C)\to S)$, which is connected by the Lefschetz hyperplane theorem. The Mukai description gives Picard number two, since the algebraic Mukai space has rank three and $v^2=8$. We verify the divisorial hypotheses of the frame directly.

The system $|H|$ has no fixed curve, and a finite nonempty base locus would have at least sixteen points by invariance under $K(H)$, whereas two general members intersect in eight points. Thus the universal divisor is a smooth projective-plane bundle over $S$.

A divisorial family of singular members in $|H|$ gains two parameters on translating by $S$, since the polarization homomorphism to the dual is an isogeny. Spread the normalization of the generic curve over a smooth open after generically étale base change. For a general normalized map $u:C_0\to S$ of genus $g$, write $R$ for the zero divisor of its differential. The characteristic map of the translated family injects into $H^0(K_{C_0}(-R))$. In fact contract $du$ against the infinitesimal variation of $u$ by the translation-invariant symplectic form of $S$. The resulting one-form is independent of local choices of lifts since the tangent line is isotropic, and it vanishes along $R$. If it vanishes identically the embedded variation is zero on the smooth locus of the image, hence everywhere since the curve is integral. The parameter map to the Hilbert scheme is generically finite and separable onto its image. Thus
$4\le h^0(K_{C_0}(-R))\le g\le4$.
We get $g=4$ and $R=0$ by base point freeness of the canonical bundle. The sole singularity, of delta invariant one, is a node. Locally a deformation of the node has equation $xy=a$ with $a$ a function of the base coordinates. Smoothness of the universal family forces $da\ne0$ at the node, so a general line smooths the node with order one.

On the normalization of this nodal curve the map $H_1(C_0,\ZZ)\to H_1(S,\ZZ)$ is surjective. It has full rank by ampleness of the image. Index $j>1$ would give a birational lift to the corresponding isogenous surface with self-intersection $8/j$, by the projection formula and the action of translations on cohomology. The lifted curve would have arithmetic genus $1+4/j<4$, impossible. Surjectivity for smooth $C$ follows from Lefschetz. The kernel of $H_1(C,\ZZ)\to H_1(S,\ZZ)$ has polarization type $(1,1,4)$, by unimodular complementation of $H^1(S,\ZZ)$ with its cup product against $H$, of type $(1,4)$. One may adjust a dual of the vanishing vector by subtracting a class in its orthogonal to put the dual in this kernel, since the orthogonal contains lifts of the normalization cycles and maps onto $H_1(S,\ZZ)$. Thus the nodes have divisibility one on the Albanese fibre. Blowing up a general pencil at its eight base points gives Euler number eight, with smooth genus-five fibres of Euler number $-8$, hence 24 nodes.

The upper Hodge identification also follows directly here. Let $p$ denote the projection of the universal divisor onto $|H|$. In its defining exact sequence the quotient of $R^1p_*\cO$ by the constant $H^1(S,\cO)$ is $\Omega^1_{|H|}$, from the kernel of the evaluation $H^2(S,\cO(-H))\otimes\cO(-1)\to H^2(S,\cO)$. This quotient equals the Lie bundle of the connected Albanese kernel also at a general irreducible nodal fibre. Indeed the Albanese map on degree-zero bundles on a curve is the sum of the points of a representing divisor in $S$, by taking the determinant of its Fourier transform and using the exact sequence for adding one smooth point. The image of the constant Picard variety maps isogenously onto $S$ through the polarization, so its differential splits off that summand. Along the structure-sheaf section the line bundles form the open relative Picard locus and the relative tangent of the Albanese fibre is this kernel. The symplectic pairing thus identifies its dual with the tangent of the base also at the section over a general node. The simple general-fibre assertion follows from the same irreducibility and variation results as for the given system. Thus the Albanese fibrations yield the data of \S\S~\ref{sec:114-frames}--\ref{sec:114-lines}.

The moduli of polarized abelian surfaces of type $(1,4)$ have dimension three. Here we parametrize polarization classes and may choose symmetric rigidified representatives after a finite level cover. A fixed triple in $\mathcal T$ can match at most countably many such surfaces up to isomorphism. Indeed \S\S~\ref{sec:114-triples}--\ref{sec:114-lines} make their systems birational after a base projectivity, hence their integral second Hodge structures are isomorphic. By the Mukai description, orthogonal projection of the middle Mukai summand into $v^\perp$ gives an injective rational Hodge map from $H^2(S)$ since $v^2=8$ and $v$ has nonzero last coordinate. There are countably many rational injections of marked cohomology into one fixed marking. Each determines the holomorphic two-form line by inverse image. This line in $\wedge^2 H^1(S)$ determines the holomorphic plane by the Plücker embedding. Thus there are only countably many marked periods, and only countably many polarized abelian surfaces.

For precision, the matching condition is a countable union of constructible incidences. Use level covers for the polarized surfaces and elliptic triples and adjoin a projectivity of their bases. Restrict the surface parameter space to the open where all members of $|H|$ are geometrically integral. This is open by properness of the relative linear system and openness of geometric integrality. It contains the Picard-number-one locus, and all pure sheaves of the stated Mukai vector with determinant $H$ are stable there since their supports are integral and they have generic rank one on them. The projective Hodge identification in the Kummer family is algebraic, since it is induced by the line of symplectic forms. Over the resulting parameter space times $B$ impose the following conditions on a smooth fibre.
\begin{enumerate}
\item Its principal quotient is identified as a polarized variety with the Jacobian of a smooth quartic in the indicated canonical plane, compatibly with the projective Hodge identification.
\item After ordering the three nonzero elements of $W$ and the six labels, the bitangents at the eighteen specified characteristics coincide with the directions from the triple of elliptic curves.
\end{enumerate}
These are algebraic incidences. One adjoins a plane equation, a polarized isomorphism, the finite choices of characteristics and an ordering of the six sheets. The polarized isomorphisms are parametrized by graphs. For embeddings by fixed multiples of the polarizations the graph Hilbert polynomial is fixed, since the two classes agree on the graph. The theta characteristics and the bitangent map are algebraic on the smooth quartic locus. By Chevalley the locus of existence is constructible. Its fibre over a pair of parameters and a projectivity contains a dense open of $B$ exactly when its dimension is three. This gives the required constructible conditions, allowing a finite stratification for the families and the finitely many row permutations. On passing to the geometric generic point of $B$, equality of the configurations suffices for the uniqueness argument in \S~\ref{sec:114-lines}. In particular countability over a fixed triple holds independently of the Picard rank.

The Picard-number-one locus is the complement of countably many proper closed loci on a level cover. Since it is covered by the constructible images above, uncountability of $\CC$ forces one incidence component to dominate the three-dimensional moduli of polarized surfaces. Write $Z$ for its constructible image in the product of the two parameter spaces. All fibres of $Z\to\mathcal T$ are zero-dimensional by countability. Hence
\[
 3\le\dim Z=\dim\operatorname{pr}_{\mathcal T}Z\le3 .
\]
The image of the incidence contains a dense open of $\mathcal T$. Over any field-valued point of this open a nonempty finite-type fibre has a closed point over a finite extension. In particular one can realize the projectivity and the Kummer family after finite extension at the generic point of any curve meeting this open.

\subsection{Specialization}
\begin{lemma}\label{lem:six-specialization}
Let $0\in T$ be a point of a smooth connected curve, $u$ a local parameter at $0$, and $\mathcal X^*\to T\setminus\{0\}$ a smooth projective family of hyper-K\"ahler manifolds. Let $v$ be a divisorial valuation of $\CC(\mathcal X^*)$ over $0$ with $v(u)=1$. Suppose that $\kappa(v)\simeq_{\CC}\CC(Z)$ for a non-uniruled projective variety $Z$. Then $Z$ is birational to a projective hyper-K\"ahler manifold deformation equivalent to a general fibre. If $Z$ is itself hyper-K\"ahler, it is deformation equivalent to a general fibre.
\end{lemma}
\begin{proof}
Choose a projective compactification $\mathcal X\to T$ with smooth total space by taking a projective closure and resolving over $0$. The morphism is flat since the local rings are torsion free over the local rings of $T$. Choose a normal projective model over $T$ on which $v$ is a prime divisor. Resolve the map from $\mathcal X$ to this model by blowups with smooth centres. The strict transform of the prime divisor is birational to $Z$ by normality at its generic point. It cannot be exceptional over $\mathcal X$, since each exceptional divisor is birational to a projective bundle of positive relative dimension. Thus its centre $D$ on $\mathcal X$ is a divisor and
\[
 \operatorname{mult}_D\mathcal X_0=v(u)=1,\qquad
 \CC(D)=\kappa(v)\simeq_{\CC}\CC(Z).
\]
In particular $\mathcal X\to T$ is smooth at a general point of $D$.

Apply \cite[Theorem~1.3]{KLSV18} over a disc about $0$. After finite base change there is a bimeromorphic smooth proper family with projective hyper-K\"ahler fibres. Smoothness at a general point of $D$ gives a component birational to $D$ on the normalized base change. By the argument of \cite[proof of Theorem~1.2, pp.~2854--2855]{KLSV18}, this component is birational to the central fibre of the smooth family. Indeed, on resolving the map from the smooth family, its strict transform cannot be exceptional by non-uniruledness. The general fibres of the two families are birational, hence deformation equivalent by \cite{Huy99}. The same result applies to $Z$ if it is hyper-K\"ahler.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:six-114}]\leavevmode\phantomsection\label{pr:prop:six-114}
Let $\tau_0\in\mathcal T$ correspond to the given system. Choose a smooth pointed curve $0\in T$ through $\tau_0$ with generic point in the dense open of Kummer systems. Take finite covers of the curve as needed to realize the generic Kummer family and the projective base identification, and work on its product with $B$ near the generic point of the central $B$. Write $u$ for a local parameter on the curve.

The four complete sections defining the frame map vary in a vector bundle on the parameter curve. Trivialize this bundle near the special parameter, using the given projectivity there. Above the generic point of the special base the frame map has finite fibres and its relative differential is invertible by generic étaleness of the specialized map. Since source and target are smooth over $T$, the relative Jacobian criterion gives étaleness there. Properness gives finiteness after shrinking the target. The sign group acts freely there and its quotient gives the étale label cover of degree six. The six triples of projective directions are distinct by the distinct bitangents of the special quartic. On numbering the columns the Aronhold open immersion gives a smooth relative quartic there. On the finite étale cover of orderings, every component over the chosen open dominates it. The equations agree projectively under renumbering at the generic points by the Kummer data and hence everywhere by separatedness. The quartic therefore descends. The odd-theta scheme of the smooth nonhyperelliptic family is finite étale, and its relative bitangent map is a closed immersion since the 28 lines are distinct on each fibre. Thus the remaining marked lines likewise identify their characteristics, including at hyperflexes. Their differences give $W$ as a finite étale subgroup and hence a relative abelian scheme $A_C$. The projective Hodge identification extends since it is the canonical plane of this smooth quartic.

On the generic base function field the realized system is a quadratic twist of $A_C$, since the isomorphisms respecting the given projective identification form a torsor under $\{\pm1\}$. Let $\xi$ be the generic point of the central $B$ and $R=\cO_{T\times B,\xi}$. Write the square class as $u^j a_0$ with $a_0\in R^\times$. If $j$ is odd, adjoin $\sqrt u$ on the parameter curve and normalize. After this change rename the local parameter $u$ and the local ring $R$. The class has a representative in $R^\times$ and hence defines a finite étale double cover after shrinking about $\xi$. Twisting the abelian scheme by this étale square root and inversion gives a smooth abelian scheme on the open, with unchanged projective Hodge identification. By the section, its generic function field is that of the Kummer total space.

The Kummer symplectic Hodge isomorphism $\eta$ is rational on this family. Over $R$ the projective identification lifts to an isomorphism $E$ of the two bundles, since $\Pic(R)=0$. Thus
\[
 \eta=cE,\qquad c\in\operatorname{Frac}(R)^\times,\qquad
 \eta_0=u^{-\ord_u c}\eta\in\operatorname{Isom}_R(T_B,F^1\mathcal H).
\]
The relative Gauss--Manin connection in the $B$ directions is regular on the abelian scheme and kills powers of the parameter $u$. Consequently $d_\nabla\eta_0=0$ in those directions, first over the fraction field and then over $R$ by torsion freeness. The reduction of $\eta_0$ is an isomorphism with the same differential identity. The uniqueness in \S~\ref{sec:114-lines} thus identifies the special abelian scheme over the base field with the given one.

Write $\eta_B$ for the image of $\xi$ under $T\times B\to B$ and $\mathcal A$ for the resulting abelian scheme over $R$, and let $z$ be the generic point of its special fibre. The ring $\cO_{\mathcal A,z}$ is a discrete valuation ring with maximal ideal $(u)$ by smoothness and geometric integrality. Its fraction field is the function field of the Kummer family constructed in \S~\ref{sec:114-kummer}. By the preceding identification over $\CC(B)$ and the section of $X$,
\[
 \kappa(z)=\CC(B)(\mathcal A_{\kappa(\xi)})\simeq_{\CC(B)}\CC(B)(X_{\eta_B})=\CC(X).
\]
Lemma~\ref{lem:six-specialization} applies.
\end{proof}

\section{\texorpdfstring{Polarization type $(1,2,2)$}{Polarization type (1,2,2)}}\label{sec:bielliptic}

We recover a double cover of a plane cubic from the dual polarized abelian variety and determine its square class over $\CC(B)$.

\begin{proposition}\label{prop:six-122}
Let $f:X\to B=\PP^3$ be as in Section~\ref{sec:arithmetic}, with primitive polarization of type $(1,2,2)$. Then $X$ is of $\mathrm{OG6}$-type.
\end{proposition}
\nopagebreak[4]\noindent{\small\emph{Proof on page~\pageref{pr:prop:six-122}.}}\par

We use the following consequences of Section~\ref{sec:arithmetic}, Section~\ref{sec:heights}, Section~\ref{sec:all-radonhigher} and Section~\ref{sec:pure}.
\begin{enumerate}
\item The period map has maximal variation, and restriction of $H^2(X,\QQ)$ to a general fibre has rank one.
\item In codimension one, geometric integrality and the transversal classification give $I_1$, II, or III with stabilizer of order two. The order-three stabilizer is excluded by the exponent of the polarization kernel. The weight $W_D$ is $1/d$ at a node of primitive divisibility $d$, $2/d$ at II of elliptic degree $d$, and $3/2$ at III. Here $d=1,2$, and III has elliptic degree two. The numerical calculation gives $W=\sum_D W_D\deg D=24$.
\item The upper extension of the Hodge bundle of invariant one-forms is $T_B$. Denote the Hodge loss along a prime $D$ by $a_D$. At a node or a place of good reduction $a_D=0$. After semistable base change at II or III the pullback of the upper extension enlarges the ordinary Hodge lattice in the single moving direction by normalized pole order $a_D=1/6$ or $1/4$, respectively.\end{enumerate}

Write $A$ for the generic abelian variety and $P=A^\vee$, of dual type $(1,1,2)$. The section identifies the original generic fibre with $A$ over $\CC(B)$. This identification will matter in the specialization argument.

\subsection{The two possible inverse constructions}
Any geometric generic endomorphism spreads over a finite cover of a dense open. Since $P$ is isogenous to $A$, Corollary~\ref{cor:hodge} gives $\End(P_{\overline{\CC(B)}})\otimes\QQ=\QQ$. Hence $\End(P_{\overline{\CC(B)}})=\ZZ$ and $P$ is geometrically simple by complete reducibility. In particular, $\Aut(P_{\overline{\CC(B)}},\lambda_P)=\{\pm1\}$, where $\lambda_P$ is the dual polarization.

Let $\mathcal R_{1,6}$ denote the moduli space of double covers of smooth genus-one curves branched at six distinct points. For $\pi:D\to E$ in this space, put $\operatorname{Prym}(D/E)=\ker(\operatorname{Nm}_\pi:J(D)\to J(E))^0$ with the restricted principal polarization of $J(D)$. By \cite[Theorem~1.1]{NO22}, the Prym map
$\mathcal R_{1,6}\longrightarrow \mathcal A_{3,(1,1,2)}$
is injective on geometric points. Since both irreducible moduli spaces have dimension six, its image contains a dense open subset. Work first over the algebraic closure of the generic field. If $P$ belongs to the image, the smooth cover is unique up to isomorphism. Otherwise pass to a level cover of the target and choose a trait through the given point with generic point in the image. After finite extension we have a double cover at the generic point and a polarized isomorphism of its Prym with the generic fibre of the abelian scheme on the trait. Take admissible reduction after a further finite extension. The anti-invariant part of the Jacobian has good reduction with special fibre $P$. For a nodal curve the character lattice of the torus of its generalized Jacobian is the first homology of the dual graph, by the normalization sequence. The anti-invariant part of this lattice must therefore vanish, since the connected kernel of the norm has no toric part at good reduction.

We detail the simple compact limits. A separating node cutting off a rational tail with $k$ branch marks is ramified precisely when $k$ is odd. A proper even cut has connected covers on both sides, giving an anti-invariant cycle through the two lifted edges. If all six marks lie on the tail and the complement has connected preimage, the same difference of lifted edges gives an anti-invariant cycle. Thus an even cut with all six marks requires a split complement. If the complement splits, the two genus-one copies are exchanged. Their difference gives a separate elliptic factor when the core is smooth and an anti-invariant toric direction when it is a cycle. An odd cut has size $k=3$ or 5. On normalizing at the single separating edge upstairs, the two subcovers contribute anti-invariant dimensions
\[
 \frac{k-1}{2},\qquad \frac{7-k}{2}.
\]
These follow by smoothing the internal edges and counting the attachment as a branch point on each side. In compact Prym reduction both dimensions come from abelian parts, giving a decomposition up to isogeny into positive-dimensional factors. This leaves the case of a cycle of rational vertices without tails. Each carries a branch mark by stability and has connected preimage. Every edge must then be ramified, since for an unramified edge the difference of its two lifts would be a nonzero anti-invariant graph cycle. Each vertex carries a positive even number of marks, giving positive genus upstairs. Simplicity forces just one rational component with one ramified self-node.

Its normalization upstairs is a genus-three hyperelliptic curve $C$ with two distinguished Weierstrass points $p,q$ over the flags of the node. In this case
\displaybox{\eta_0=[p-q],\qquad P\longrightarrow J(C)\ \text{is the double cover of character }\eta_0,\qquad
 A=J(C)/\langle\eta_0\rangle .}
Indeed the generalized Jacobian of the nodal cover is the multiplicative extension classified by $p-q$. The norm on the multiplicative subgroup is squaring, as can be checked on the gluing scalar at the ramified node. On the extension classified by $\eta_0$ its kernel is the torsor of square roots of the chosen trivialization of $\eta_0^{\otimes2}$. This is a connected double cover of $J(C)$ because $\eta_0$ is nontrivial. To see that the limiting Prym maps to this kernel with degree one, extend the inclusion of the good Prym to the identity Néron model of the Jacobian. The primitive neck cycle $\delta$ is invariant under the covering involution. The lattice $\delta^\perp/\ZZ\delta=H_1(C,\ZZ)$ has its principal pairing. The anti-invariant lattice $L^-$ is orthogonal to $\delta$ and has zero intersection with $\ZZ\delta$. The restriction of the pairing has elementary divisors $(1,1,2)$. Thus
\[
 [\delta^\perp/\ZZ\delta:L^-]^2=\det(\lambda|_{L^-})=4 .
\]
This quotient map is specialization followed by projection to the abelian part, by the normalization description of the nodal Jacobian. The projection of the limiting Prym to $J(C)$ thus has degree two, and the map onto the connected norm kernel has degree one. The limiting polarization is the pullback of the principal one.

This description is intrinsic. For a suitable translate of the theta divisor, the base locus of its pullback on $P$ is the preimage of
$\Theta\cap(\Theta+\eta_0)=(p+C)\cup(q+C)$.
Indeed $2p\sim2q$, so subtracting $p-q$ from a class on either translate gives a class on the other. The theta divisor is irreducible with trivial translation stabilizer by principality. The intersection is therefore proper, and its class $\Theta^2=2[C]$ leaves no other components or multiplicities, by intersection with an ample class. The two translates lift connectedly because the covering character is nontrivial on the Abel curve. The polarization kernel $K(P)$ interchanges the two components via any lift of $\eta_0$, and the subgroup preserving each is the deck group. This recovers $J(C)$, its principal polarization and the character. Torelli recovers the curve, and distinct unordered pairs of Weierstrass points give distinct differences.

Each inverse description descends over a dense open. In the smooth Prym case the deck involution lifts $-1$, and an automorphism acting trivially on the anti-invariant forms induces the identity on $E$ by its complete degree-three linear system. An automorphism over $E$ is either the identity or the deck involution, and only the identity acts trivially on the anti-invariant forms. Thus the automorphism map is injective and its image contains both polarized automorphisms of $P$. Given an identification of the polarized Prym with $P$ over an algebraic closure, the isomorphisms lifting its descent data consequently exist and are unique. In the hyperelliptic case the subgroup preserving each component is independent of the translate of the theta line, since translations commute. It is therefore defined over the generic field. The quotient, its principal polarization and the character of the double isogeny descend. Torelli and the hyperelliptic involution give descent of $C$, and the character specifies the unordered pair. Dualizing the descended isogeny yields $A=J(C)/\langle\eta_0\rangle$ over the same field.

In the smooth Prym case the six branch labels describe
$K(A)=P[2]/\pi^*J(E)[2]$
as the even subsets of six letters modulo complement. In fact to an even subset assign the sum of the corresponding ramification points minus the pullback of a square root of the branch sum of this subset. The double of this divisor class is zero and its norm is trivial. The norm kernel is connected because loops on $E$ lift to closed loops after correcting the sheet by a small loop about a branch point, so the map on integral homology is surjective. The ambiguity is exactly $\pi^*J(E)[2]$. Adding subsets corresponds to symmetric difference since twice a ramification point is a pullback. The full ramification divisor is itself a pullback by the defining equation of the cover. A ramification divisor can be a pullback only when the signs of its natural linearization at the six ramification points are all equal. This proves the assertion by counting. In the hyperelliptic case use $\eta_0^\perp/\langle\eta_0\rangle$ on the eight Weierstrass labels. The six ordinary labels give the same faithful symplectic permutation action. In either presentation an even subset of six labels modulo complements is determined, when nonzero, by its unique two-element representative. An involution exchanging $j=1,2,3$ disjoint pairs has moving rank $1,2,2$, respectively, on this space. For $j=3$ the coefficients of the three pair vectors in the image sum to zero, and for $j<3$ a fixed label allows arbitrary coefficients. A three-cycle contributes moving rank two and two disjoint three-cycles contribute four. A transvection is a transposition, and an element of order three with a two-dimensional fixed space is a single three-cycle.

\subsection{Cotangent degrees}
Work on a general line of $B$ and take a finite Galois cover for ordering the marks and admissible reduction. All degrees are divided by the degree of this cover. At an individual point divide orders by the ramification index. Thus a node with local smoothing equation $xy=s^b$ over $t=s^r$ has width $b/r$. In local sums we count each prime $D$ with its degree. We include all boundary points of the inverse construction, even over good reduction of $A$.

Let $h$ be the degree of the determinant of the semistable anti-invariant Hodge bundle, or of the Hodge bundle of $C$ in the hyperelliptic case. Isogeny identifies the rational Hodge bundles, and the canonical extension at unipotent reduction is given by dualizing differentials on the limiting curves. Hence
\displaybox{h=4-\sum_D a_D.}
For an ordinary branch label $i$, let $\psi_i$ denote the degree of its branch cotangent line. It is twice the degree of the cotangent line upstairs by the local squaring map. Put $\psi=\sum_{i=1}^6\psi_i$.

Evaluation at the ramification points is a map from the pullback of $T_B$ to these upstairs cotangent lines. At a place of loss $a_D$ write $p_{D,i}$ for the nonnegative pole order of the evaluation, normalized as above. It is at most $a_D$. The product of the six evaluation lines descends to a line of $\Sym^6\Omega^1_B$. Its saturation is $\cO_B(-k)$ with $k\ge12$ by restriction to a general line. Indeed a nonzero symmetric form evaluates nontrivially on a general tangent direction, giving a nonzero map $\cO_{\PP^1}(-k)\to\Sym^6\Omega^1_{\PP^1}=\cO_{\PP^1}(-12)$. Let $g:C'\to C$ be the covering of a general line $C\subset B$, $L_i$ the cotangent line upstairs at the $i$-th ramification mark and $P_i$ the polar divisor of its evaluation. The product of the six evaluations is a nonzero section of
\displaybox{g^*\cO_C(-k)\otimes\bigotimes_{i=1}^6 L_i(P_i).}
Taking degrees and dividing by $\deg g$ gives
\begin{equation}\label{eq:bielliptic-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \psi\ \ge\ 24-2\sum_{D,i}p_{D,i}.$}
\end{equation}
Equality forces $k=12$ and makes the product section nowhere zero. The saturated inclusion restricts to a subbundle on a general line. Thus each evaluation after removal of its poles is nonzero at every point of the covered line. If the labels are globally ordered, write the six saturated lines as $\cO_B(-k_i)$. Their product is saturated in codimension one, since the product of nonzero linear forms over a residue field is nonzero. Hence
\[
 k_i\ge2,\qquad \sum_i k_i=k=12,\qquad k_i=2 .
\]

Suppose first that the inverse cover has genus-one base. Put $e=\deg\lambda_E$, let $\tau_k$ sum the widths of separating nodes with $k$ marks on the rational side, and let $U$ sum the widths of unramified nonseparating nodes. Evaluation of the invariant differential from the genus-one core vanishes at a mark to order equal to the sum of the widths of the tails containing it. Indeed in a smoothing $xy=s^b$ the differential $dx$ on the core becomes $-s^b\,dy/y^2$ on a rational tail. After removing $s^b$ the leading differential has just one double pole and no zeros on that component, by the degree of its canonical divisor. Iterating along the path gives the asserted sum. Equivalently this is the cotangent comparison under successive contractions of rational tails. Thus
\displaybox{\psi=6e+\sum k\tau_k,\qquad \delta_E=12e+\sum\tau_k .}
The node equations give $\delta_D=2\delta_E-\tfrac32\delta_{E,\mathrm{ram}}$, and relative Riemann--Hurwitz and adjunction at the six sections give $\kappa_D=2\kappa_E+\tfrac32\psi$. In the latter formula each ramification section has self-intersection $-\psi_i/2$. The identities also hold on semistable models since contraction of unmarked two-pointed rational bridges preserves the dualizing line and adds widths. Here $\delta$ denotes total nodal width and $\kappa$ the relative dualizing square. Subtracting the two Mumford formulas using $\deg\lambda_D=e+h$ gives $8h=8e+\psi-\delta_{E,\mathrm{ram}}$. Since $\delta_{E,\mathrm{ram}}=12e-U+\sum_{k\ \mathrm{odd}}\tau_k$, this yields
\displaybox{\begin{aligned}
 8h&=2e+\sum (k-[k\text{ odd}])\tau_k+U,\\
 24h&=\psi+3U+\sum(2k-3[k\text{ odd}])\tau_k .
 \end{aligned}}
Write $c_D$ for the local contribution of the boundary terms after $\psi$ in the second equation. We prove
\begin{equation}\label{eq:bielliptic-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle c_D\ \ge\ 3W_D-24a_D+2\sum_i p_{D,i}.$}
\end{equation}
\subsection{Semistable places}
Let $\Lambda=H_1(P,\ZZ)$, the primitive anti-invariant lattice in $H_1(D,\ZZ)$. The lattice of $A$ is $\Lambda^\vee$ under the alternating form, with pairing doubled. At an unramified node of width $l$ let $\delta_1,\delta_2$ be the lifts of its oriented vanishing cycle and put $w=\delta_1-\delta_2$. Orthogonal projection onto the anti-invariant part gives $\pm w/2$, and $w/2\in\Lambda^\vee$. The contribution to the logarithm on $A$ is
$l\,\langle -,w/2\rangle_A\,w/2$.
Ramified nodes do not contribute. Positivity and rank at most one imply that all nonzero $w/2$ are multiples of the same primitive vector. For $w/2=jv$ the contribution to $W_D$ is $j^2l$, by comparison with the coefficient of $\langle -,v\rangle_A v$. Here and below $W_D=0$ at good reduction.

For a nonseparating edge the complement of the base vanishing loop is connected with all six branch points, so its double cover is connected. The two lifted loops therefore generate a primitive free rank-two subgroup. In particular $w$ is primitive in $\Lambda$, and $\langle w/2,\Lambda^\vee\rangle_A=\ZZ$ by duality. Thus $w/2$ is primitive of divisibility one on $A$. For a separating edge $w=2\delta$ with $\delta$ primitive when nonzero. If $\delta/2\in\Lambda^\vee$, the primitivity of $\delta$ in $\Lambda$ gives $\langle\delta/2,\Lambda^\vee\rangle_A=\ZZ$, so its contribution is $4l$ with divisibility one. This is possible only for $k=6$, since with marks on both sides the lift of an arc joining opposite marks is anti-invariant and intersects $\delta$ once. Otherwise its contribution is $l$ with divisibility two. For clarity, the coefficient of $l$ in $c_D$ is $3$ for an unramified nonseparating edge and is $4,3,8,7,12$ for tails with $k=2,3,4,5,6$, respectively. The odd tails have zero logarithm. On a proper even tail the coefficient in $3W_D$ is at most three, and on a six-tail it is at most twelve. This proves \eqref{eq:bielliptic-3}, strictly at divisibility two, at any proper separating tail, or at a six-tail making zero contribution. Equality allows only nonseparating nodes and six-tails contributing $4l$. This includes good reduction with $W_D=0$.

\subsection{Additive places}
There is one moving anti-invariant Hodge direction of primitive order six or four. Compact reduction of the Prym excludes anti-invariant graph cohomology. Thus proper even cuts are impossible and a six-tail requires a split smooth genus-one core. A rational cycle without a six-tail must have every edge ramified. All its component covers are hyperelliptic or rational. Positive-dimensional anti-invariant summands on components cannot be permuted. In fact a cycle of length at least three on nonzero Hodge summands moves at least two dimensions. A transposition moving only one dimension must exchange two lines and have a fixed vector on their sum, so its second eigenvalue is $-1$. Neither is compatible with the stated spectrum.

For the action on the six labels use the discriminant group of $\Lambda_A=H_1(A,\ZZ)=\Lambda^\vee$ with the doubled pairing. At II the active lattice splits integrally since the determinant of $M-1$ on it is one. For degree one the action on the six labels is trivial. For degree two it is a single three-cycle, as seen on the active discriminant plane modulo two. At III the active lattice has degree two and is glued to its perpendicular in order two. Indeed, writing $E=(M-1)\Lambda_A$ and $\pi_E$ for the rational orthogonal projection, one has $\pi_E\Lambda_A=((M-1)|_{E_{\QQ}})^{-1}E$. Thus $[\pi_E\Lambda_A:E]=|\det((M-1)|_E)|=2$ by Subsection~\ref{sec:parabolic-sub1}. The action of the rotation on its active discriminant is a transvection, and this survives in $R^\perp/R$ for the graph $R$ of the gluing. The projection of $R^\perp$ onto the active discriminant is surjective and $R$ contains no nonzero pure active element. Thus III induces a transposition.

We record the pole estimate on inactive components. At each mark on an inactive positive component there is an inertia-invariant differential in the anti-invariant space nonzero at the mark. This follows from base point freeness on hyperelliptic components and on a genus-one quotient with branch line of degree at least two. A branch line of degree one cannot vanish at a branch mark, since its square would force the two branch points to coincide. Lift the differential to an invariant section of the ordinary Hodge lattice by averaging over inertia. Divide upper evaluations by this unit evaluation. On a label orbit of length $l$ these meromorphic ratios are invariant by the subgroup of index $l$, so a positive pole has order at least $1/l$. But $l\le3$ at II and $l\le2$ at III, whereas the possible poles are at most $1/6$ and $1/4$. There is therefore no pole on such a component.

A rational lift carrying a mark has just two branch flags, so stability downstairs requires an unramified incidence. A cycle with all edges ramified has no such incidence unless a separating edge is unramified, which the preceding list excludes for a cyclic core. The only unramified separating edge available is the attachment of a six-tail to a split core. On the rational vertex next to that edge the two branch flags must then consist of one ordinary mark and the attachment of a five-tail. Indeed two ordinary marks would account for only two of the six labels. If the split core is active, inertia fixes the three special points of this first rational component, and the unramified attachment has width at least $a_D$. Indeed the elliptic differential on the split core is acted on by the moving character up to possible interchange of the two copies, so the base tangent character has order six or three at II, or four at III. The active form has no pole at the mark after scaling. In local plumbing it crosses the node with at least the smoothing order. More explicitly one can choose a lift of the active form vanishing on the tail side modulo the smoothing parameter by restriction along the separating boundary, then average over inertia. If the split core is inactive, its base action is the identity or inversion as its difference differential is fixed. The six-tail attachment has width at least $1/2$. Its contribution alone is at least six, strictly more than required even allowing poles on every label.

At II of degree one a rational quotient component cannot be active. Its marked tree is fixed, with at most interchange of the two flags of a cycle, and the lift has order dividing four. The elliptic core must carry the moving character. Its automorphism has a fixed flag and its lift has order divisible by six. Since the kernel of passage to the quotient has order at most two, the induced automorphism on the core has order three or six. The number of fixed points is then three or one respectively, by the norm of one minus the multiplier. Each flag on the core accounts for one, three, five or six marks. The only partitions of six into at most three such parts are a split six-tail, a five-tail and one core mark, or two three-tails. In the last two cases the core double cover has two branch points, and its anti-invariant form is nonzero at both by the degree-one observation above. The tail lifts are fixed. At a ramified attachment the active differential is nonzero, so the tangent multiplier on the core cover has order six. Its product with the trivial multiplier on the other branch acts on the smoothing parameter. Thus the upstairs smoothing order is at least $1/6$ and the downstairs order at least $1/3$. For a split six-tail the unramified width is at least $1/6$. We obtain
\displaybox{\begin{array}{c|ccc}
 &6&5+1&3+3\\ \hline
 c_D\text{ at least}&2&7/3&2\\
 2\sum p_{D,i}\text{ at most}&0&1/3&0 .
\end{array}}
Since $3W_D-24a_D=2$, this proves \eqref{eq:bielliptic-3}. Nested tails contribute strictly more.

At II of degree two and at III, an active rational quotient has at most three ordinary labels on its active component. To see this, on a rational tree the induced automorphism has order dividing three or two, respectively, by the permutation of labels. On a cycle one also allows reversal, but an automorphism interchanging $0,\infty$ has order two and cannot implement an order-three motion. At II the quotient action on an active component cannot have order one or two, since a lift would have order dividing four. At III the quotient action cannot be trivial. The cube at II or the square at III of the active lift is therefore over the identity and is nontrivial on the moving differential, so it is the deck involution. Hence all anti-invariant forms on that component move and its genus is one. It then has four branch flags, including at least one attachment, or two on a cycle without tails. On a smooth elliptic core with no tails inertia would fix at least three or four branch labels respectively. Its cube or square would fix all six points, hence would be the identity on the core, since a nonidentity elliptic automorphism fixes at most four points. The corresponding power on the cover acts by $-1$ on the moving differential, hence is the deck involution. This would move all three anti-invariant forms. With tails the core has at most three ordinary marks.

The total doubled pole loss is therefore at most one at II of degree two and at most $3/2$ at III. These bounds are strict without tails. Since $3W_D-24a_D$ is respectively $-1$ and $-3/2$, and tails have strictly positive contribution, \eqref{eq:bielliptic-3} is strict in both cases.

Set $p=\sum_{D,i}p_{D,i}$. By \eqref{eq:bielliptic-1}--\eqref{eq:bielliptic-3},
\displaybox{96-24\sum_D a_D=\psi+\sum_D c_D
\ge24-2p+3W-24\sum_D a_D+2p=96-24\sum_D a_D.} Consequently \eqref{eq:bielliptic-1} is an equality and \eqref{eq:bielliptic-3} is an equality separately at every place, since the differences are nonnegative. In particular the remaining additive configurations have exactly the minimum widths in the table and the maximum pole losses allowed there. All remaining semistable nodes have divisibility one, so the transvection acts trivially on the polarization kernel. Every divisorial meridian fixes the six labels, including at good reduction. The labels are consequently ordered globally, since $\PP^3$ is simply connected and the meridians normally generate.

\subsection{The six evaluation lines}
Suppose that the six labels are ordered and that equality holds in \eqref{eq:bielliptic-1}. Write $B=\PP(V)$ and let $p_i\in H^0(B,\Omega_B^1(2))$ define the saturated evaluation lines. We use either a generator $\eta$ of the elliptic Hodge line or a logarithmic differential with opposite residues at the two distinguished marks of the rational quotient. In the latter case $\eta$ is determined up to sign after fixing the residues $1,-1$. Let $\tau_{D,i}$ denote its evaluation order at mark $i$, using a local generating differential.

\begin{lemma}\label{lem:six-residue-contact}
Suppose the six saturated lines span $\Omega_B^1$ in codimension one, and $\tau_{D,i}+2p_{D,i}$ is independent of $i$ at each place $D$. Define $w_i\in\bigwedge^2 V^*$ by $p_i(b)=w_i(b,-)$. Then
\begin{enumerate}
\item $\sum_i p_i^2=0$ after rescaling the $p_i$ by nonzero constants.
\item The $w_i$ form an orthogonal basis for the Pfaffian pairing and $w_i\wedge w_i\ne0$.
\item For $i\ne j$, the locus $p_i(b)\sim p_j(b)$ has codimension two in $B$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\pi$ denote the double cover of curves. For an anti-invariant differential $v$, the differential $v^2/\pi^*\eta$ descends and has at most simple poles at the six ordinary marks. At the two distinguished points in the rational case the poles of $\eta$ cancel the possible branch poles. Write the upstairs evaluation as $c_i p_i$, where $c_i$ is a meromorphic section of the ramification cotangent line tensored with $\cO_B(-2)$. Equality in \eqref{eq:bielliptic-1} gives $\ord_D c_i=-p_{D,i}$. In coordinates $x=s^2$ at a branch point, the residue downstairs is the square of the upstairs evaluation divided by four times the downstairs evaluation of $\eta$. The coefficient of $p_i^2$ in the residue relation is therefore proportional to $c_i^2/\eta(i)$, of order $-2p_{D,i}-\tau_{D,i}$. Ratios of these coefficients are rational functions on $B$, since the square of each ramification cotangent line is the branch cotangent line and any change of $\eta$ scales all coefficients equally. On the complete covered general line the ratios have no zeros or poles, hence they are constant on $B$. Rescaling gives $\sum_i p_i^2=0$ by the residue theorem.

Since the relation vanishes on decomposable bivectors,
\displaybox{\sum_i w_i^2=c\,\mathrm{Pl},}
where $\mathrm{Pl}$ is the Plücker quadratic form. If $c=0$ the map into the six-dimensional space with its sum-of-squares form has totally isotropic image, of dimension at most three. The span of the $w_i$ would therefore have dimension exactly three, since the evaluations have rank three in codimension one. The wedge of a basis of this span would give a section of $\det(\Omega_B^1(2))=\cO_B(2)$ without divisorial zeros, an impossibility. Let $U$ be the matrix with rows $w_i$ and $P_0$ the matrix of $\mathrm{Pl}$. Then $U^tU=cP_0$ with $c\ne0$, whence $UP_0^{-1}U^t=c\,\mathrm{Id}_6$. Thus the six skew forms are an orthogonal basis for the Pfaffian pairing. In particular all six are contact forms, since $w_i\wedge w_i\ne0$. Thus $b\mapsto[p_i(b)]$ defines a morphism $B\to B^\vee$. For $i\ne j$, the restriction of the Pfaffian to $\langle w_i,w_j\rangle$ is nondegenerate with two isotropic directions. The locus $p_i(b)\sim p_j(b)$ is the union of the two projectivized kernels of these rank-two forms, hence has codimension two. All the configurations are projectively equivalent by $\mathrm{SL}_4\to\mathrm{SO}_6$, allowing rescaling and signs of individual forms.
\end{proof}

\subsection{The hyperelliptic alternative}
We now establish the degree comparison and exclude the alternative $A=J(C)/\langle\eta_0\rangle$. Use the stable eight-pointed rational quotient with distinguished marks $p,q$, writing the same letters for their images. Let $z$ sum the widths of splits $\{p,q\}\mid6$, $c_k$ the widths of cuts with $k=2,3,4,5$ ordinary marks on a side containing neither distinguished mark, and $b_j$ the widths of cuts separating $p,q$ with smaller side of size $j=2,3,4$. The differential $d\log((x-p)/(x-q))$ on the path between $p,q$ has opposite simple residues at its two ends and no zeros on the smooth part of each path component. The same contraction calculation as for the genus-one core gives $\psi=6z+\sum k c_k$. Also $\psi_p+\psi_q=\sum b_j$. For the latter identity fix one ordinary mark in the three-point stabilization formula for the two cotangent lines, using $q$ and the chosen mark as the two reference marks for $p$, and conversely for $q$. Each edge of the path is then counted once. For the rational eight-pointed quotient the dualizing square is minus the sum of all the lengths. In passing to the double cover each odd node contributes half its length, and each even node twice its length, to the nodal term. Consequently
$8h=\psi+\psi_p+\psi_q-(b_3+c_3+c_5)$.
Substitution yields
$8h=\psi+b_2+b_4-c_3-c_5$.
An even split yields two homologous vanishing loops on $C$, with primitive class modulo two the split subset. In the quotient by $\eta_0$ the lattice enlarges by index two and the polarization doubles. The logarithmic coefficient is $l$ for width $l$, except for a $z$-split where the class halves and gives $4l$. Odd splits contribute zero. Indeed if $\delta$ is a primitive vanishing cycle before the quotient, the monodromy term $2l\langle-,\delta\rangle\delta$ becomes $l\langle-,\delta\rangle_A\delta$ after doubling the polarization. The only direction that becomes divisible by two is the one congruent to $\eta_0$ modulo two. Write $W_{\mathrm{ss}}$ for the sum of the weights $W_D$ at semistable places. Hence
\begin{equation}\label{eq:bielliptic-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle W_{\mathrm{ss}}=4z+c_2+c_4+b_2+b_4,\qquad
 24h-3W_{\mathrm{ss}}=\psi+c_2+3c_3+5c_4+7c_5.$}
\end{equation}
At an additive place all cuts are odd by compactness. Every component upstairs has positive genus since its rational quotient has at least three flags, all branched, hence at least four. Inertia preserves each component. Indeed, permuting three positive-genus summands of the space of differentials moves at least two dimensions. Exchanging two while moving just one dimension requires eigenvalue $-1$, whereas the only nontrivial eigenvalue has order four or six. A smooth genus-three component cannot be active. A cyclic action of order four or six with two invariant differentials would have quotient genus two, contradicting Riemann--Hurwitz. Nor can a genus-two component be active. Its quotient would have genus one, and total ramification two is impossible in degree six. In degree four it would require just one branch point of inertia two, impossible by the product relation for an abelian cover. These orders are exact on the active component by faithfulness on differentials in genus at least two.

The active elliptic component is therefore terminal with three marked branch points, or central in a three-elliptic chain with two. At II the terminal marks must cycle since the attachment is fixed and the quotient action has order three. None can be distinguished, so this is degree two and contributes $c_3>0$. A central component cannot implement that order-three action with two fixed attachments among the four branch flags. At III there are at most three active ordinary marks, and when there are three a positive $c_3$ is present. The inactive pole estimate above applies here as well. Thus the additive comparison against $3W_D-24a_D+2\sum_i p_{D,i}$ is strict. Indeed at II this expression is at most $-1+3/3=0$ while $c_3>0$. At III it is at most $-3/2+3/2=0$, with equality requiring three active ordinary marks and hence a positive $c_3$. Use \eqref{eq:bielliptic-1} in \eqref{eq:bielliptic-4} and sum the additive comparisons for the $c_k$ terms. Since $24h=96-24\sum a_D$ and $W=24$, equality is necessary as in the genus-one case. Thus there are no additive places and all $c_k=0$. We obtain $\psi=24$ and then $z=4$ from $\psi=6z$. At a semistable place the monodromy on $J(C)$ is a power of a primitive transvection, possibly the identity. Indeed it is unipotent of moving rank at most one by the rational isogeny, and the principal pairing makes its coefficient integral on a primitive axis. On the eight labels it is therefore trivial or a transposition. It preserves the distinguished pair setwise. The only possible motion of ordinary labels is a transposition of two ordinary marks. We next show why such a motion is impossible.

A transposition at a rank-one unipotent place has vanishing vector modulo two equal to the two interchanged letters in $J(C)[2]$. Every even split contributing to that same logarithm has this primitive class modulo two, by positivity and rank one. A $z$-split represents the distinguished pair, a $b_j$-split separates it, and there is no $c_2$-split. Consequently none represents an ordinary pair. This also treats widths that became integral only on the labelling cover. Hence the six ordinary labels are ordered.

The evaluations of limiting anti-invariant dualizing forms have rank three in codimension one. Without a six-tail the base is a path between $p,q$. A vertex with $r$ ordinary marks has two further flags, counting a distinguished endpoint as a branch flag. Stability gives $r\ge1$. With $a'$ ramified and $u'$ unramified flags among the two, the anti-invariant dualizing system on that rational vertex has degree
$(r+a')/2-2+u'\ \le\ r/2$.
Thus a section vanishing at the $r$ marks vanishes on the vertex. With a six-tail there are no other cuts. On its genus-two cover one allows opposite residues at the two attachments and they extend across the other component. This gives the complete system of degree two on the quotient tail. This again gives rank three.

The evaluation orders of $\eta=d\log((x-p)/(x-q))$ at the six ordinary marks are equal to the width of the six-tail, or zero in its absence. All pole corrections vanish. Thus Lemma~\ref{lem:six-residue-contact} gives $w_i\wedge w_i\ne0$ for each $i$, so each $p_i$ is a contact form.

This contradicts closedness of the symplectic form. Work on a smooth open with a Lagrangian origin and map $C\to A$ by
$w\longmapsto [\,4w-K_C\,]\pmod{\langle\eta_0\rangle}$.
The hyperelliptic involution acts by negation. The pullback $\alpha$ of the symplectic form changes sign and its square is invariant. Since the base has dimension three, $\alpha^2$ is a base three-form times an invariant relative one-form on $C$, hence vanishes. At a Weierstrass mark $w$ the section is zero, since $K_C\sim 2g^1_2\sim4w$. Its first vertical derivative induces the evaluation used above up to the nonzero factor four, by the differential of the Abel map. Choose a relative coordinate $s$ centred at this mark, with $\iota^*s=-s$ for the hyperelliptic involution $\iota$. After a local trivialization and rescaling $p_i$ by a unit, the identities $\iota^*\alpha=-\alpha$ and $d\alpha=0$ give
\displaybox{\alpha=ds\wedge p_i+s\,d_Bp_i+O(s^2),\qquad
\alpha^2=2s\,ds\wedge p_i\wedge d_Bp_i+O(s^2).}
Thus $p_i\wedge d_Bp_i=0$, contrary to the contact condition. This excludes the hyperelliptic alternative.

\subsection{Evaluations in the smooth Prym case}
Let $N$ be the branch line on $E$, so that $N^2$ cuts the six marks. Put $I=\PP(\Omega_B^1)\subset B\times B^\vee$, with projectivization parameterizing lines. We write $\cO_I(a,b)$ for the restriction of $\cO_B(a)\boxtimes\cO_{B^\vee}(b)$ and $\cO_I(H)=\cO_I(1,1)$. The anti-invariant Hodge forms $H^0(E,K_E\otimes N)$ embed the generic $E$ as a plane cubic in the generic fibre of $I\to B$. The six marked points are the projective evaluations.

We check that the six corrected evaluations span the full three-dimensional space in codimension one.

\begin{enumerate}
\item For a smooth core with no tails this follows from degree three. In a cycle with no tails the six marks guarantee a connected lift of each vertex, since stability puts a mark on every vertex. On a rational cycle without tails, a vertex with $r>0$ marks and $a'=0,1,2$ ramified flags has anti-invariant dualizing system contained in the complete system of degree $(r-a')/2$. This follows by allowing simple poles precisely at the $2-a'$ unramified flags. A section vanishing on all the marks vanishes on every vertex, hence is zero.
\item With a six-tail in the semistable case the preimage of its complement is connected, or its cut would make zero contribution. On the genus-two tail the system is $H^0(K_C(x+y))$ at the two conjugate attachments. An opposite pair of residues extends over a connected complement by the residue criterion for dualizing forms, and the extension can be antisymmetrized. This gives the complete degree-two system downstairs.
\item At equality for type II the active core form is nonzero at each attachment, and the upstairs widths are $1/6$. After a common cover of ramification index $r$, write $s=t^{r/6}$ in a local uniformizer $t$. The upstairs smoothing parameters are units times $s$, and the upper Hodge lattice allows division of the moving generator by $s$. Choose the form supported on the core modulo $s$. Over this quotient of the local ring all nodes are still unsmoothed, so regular differentials on the core, extended by zero, are dualizing forms. Lift by Hodge base change and project to the required inertia character by averaging. After dividing by the smoothing parameter on the tail side, its restriction to each adjacent tail is a differential of the second kind with nonzero double-pole coefficient. Indeed $xy=s$ gives $dx=-s\,dy/y^2$ modulo base differentials. Changing an extension changes the resulting term only by regular tail forms. For a split six-tail the two unramified attachments $x,y$ on the genus-two cover are conjugate. The anti-invariant part of $H^0(K_C(2x+2y))$ descends to the four-dimensional cubic system on the rational quotient. The two regular forms vanish to order two at the attaching point in that system, and the additional second-kind form is nonzero there. With affine parameter $z=0$ at the attachment this three-space gives
$[\,1+\alpha z:z^2:z^3\,]$
after changing its basis. The image is a cuspidal cubic since the system has degree three, separates points away from $z=0$ and has local orders $0,2,3$ there. The system is base point free and immersive away from the attachment, including at infinity, and its six marked evaluations span the plane. For a five-tail the two regular forms and the form with a double pole span $H^0(K_C(2x))$ with $x$ a Weierstrass attachment, again the complete degree-two system downstairs. In the case of two three-tails one obtains $H^0(K_C(2x))$ on each elliptic component. Each triple spans a line, and the lines are distinct since the two regular elliptic forms have disjoint support.

\end{enumerate}
Here $\tau_{D,i}$ is the sum of the separating widths containing the mark. Evaluation of the elliptic Hodge line at the mark has order $\tau_{D,i}$. The six numbers $\tau_{D,i}+2p_{D,i}$ agree. At a six-tail all marks lie on that tail. At two three-tails the widths agree. At a five-tail the remaining core mark has $2p_{D,i}=1/3$, equal to the tail width. All other corrections vanish. Lemma~\ref{lem:six-residue-contact} therefore applies.

\subsection{The cubic class and the square class}
Take the primitive closure of the generic cubic. Its class in $I$ is $3H+a_0 B$, writing $B$ also for the first hyperplane class. It is flat over a big open since the equation has no common vertical factor. We verify the comparison of dualizing differentials at the generic point of every base divisor.

First consider a cycle without tails. Its anti-invariant toric rank is the number of unramified edges, by counting the edges and vertices in the covering graph. There is at most one such edge. If a vertex has two ramified flags and two marks, the two evaluations coincide by the degree formula, which is impossible in codimension one. If it has two ramified flags and four marks, the four evaluations lie on a line. This too is impossible. Four covectors restrict to rank at most two at $b$ exactly when there is a line through $b$ annihilated by the four skew forms. The complementary orthogonal two-plane contains just two isotropic directions, hence just two such lines in $\PP^3$. By stability a cycle of at least two vertices has positive mark count at every vertex. A vertex not incident to an unramified edge has even count and would have two or four marks. Thus in a cycle with at least two vertices all are incident to the unique unramified edge. This leaves a single vertex or two vertices with sizes $(1,5)$ or $(3,3)$. In the latter cases each has one unramified flag and one ramified flag. The residue description gives the complete system of degree $(r-1)/2$ on each. Indeed there is one free opposite residue on the unramified edge in addition to the regular differentials on each component. The images include a conic through five marks or two distinct lines through triples. With one vertex and an unramified self-node the branch line is invertible on the nodal base. Its degree-three system embeds that base as a nodal cubic. Indeed the inclusion of anti-invariant forms in this system is an equality by dimension, and a degree-three line on an integral Gorenstein genus-one curve separates every length-two scheme by duality. With a ramified self-node the system instead has degree two on the normalization and gives the complete conic.

We claim that at each place there is a mark $i$ with $p_{D,i}=0$ where the quotient component is immersed and its image is a smooth point of the flat cubic. For a smooth core without tails the complete system embeds the core, and the same holds for the integral nodal cubic above. In the split additive six-tail case the limiting flat cubic contains the cuspidal cubic just obtained and hence equals it. All six marks are away from the cusp. For the conic cases the cubic contains the entire conic by the complete system on the indicated component. The residual line misses some of its five or six marks. For the two-line cases at least one line occurs with multiplicity one and some mark of its triple misses the other lines. Indeed the three marks are distinct and the residual conic meets this line in length two. In the additive cases with a five-tail or two three-tails these choices use only tail marks and therefore require no pole correction. The evaluation maps extend near the chosen mark because the limiting sections there have no common zero. Their images satisfy the cubic equation by density of the generic fibre. A smooth point of the special cubic is a point of relative smoothness by flatness. At that mark the inverse function theorem identifies the two relative dualizing lines, as the maps are isomorphisms generically and immersions on the special fibre.

As $I\subset B\times B^\vee$ has bidegree $(1,1)$, we have $\omega_{I/B}=\cO_I(1,-3)$. The cubic has bidegree $(3+a_0,3)$. Adjunction gives $\omega_{\mathrm{flat}/B}=\cO(4+a_0,0)$ on it. Let $\lambda_E$ denote the elliptic Hodge line. On the covered general line, the generic identification induces a rational isomorphism $\rho:\lambda_E\dashrightarrow\cO_B(4+a_0)$, with pullbacks understood. At a smooth uncorrected mark $i$, the differential of the extended plane map is a unit. Thus for every $j$ the normalized orders satisfy $\ord_D\rho=\tau_{D,i}=\tau_{D,j}+2p_{D,j}$.
Indeed a local generator of $\lambda_E$ evaluates at the chosen mark to order $\tau_{D,i}$, while a generator of the flat dualizing sheaf evaluates to a unit there. The second equality is the equality of the six orders obtained from the residue calculation. Hence for any fixed $j$,
\[
 4+a_0=e+\sum_D\ord_D\rho
 =e+\sum_D\tau_{D,j}+2\sum_Dp_{D,j}
 =\psi_j+2\sum_Dp_{D,j}=4 ,
\]
the last equality following from the primitive $\cO_B(-2)$ line. This works even if the chosen smooth mark varies with the place. We conclude $a_0=0$.

Let $K=\CC(B)$. Over $K$ the branch line is $\cO_E(1)$, since the embedding is by $K_E\otimes N$ and $K_E$ is trivial. The six points cut out a unique conic $Q$ on the generic plane, by the restriction isomorphism for quadrics on a plane cubic. The covering equation is $y^2=uQ$ for $u\in K^\times$ determined up to squares. To recover the class, choose an adjunction differential $\eta_{\mathrm{flat}}$ using a rational frame $\epsilon$ of $\cO_B(4)$. Under the projective Hodge identification the anti-invariant form attached to a base tangent vector $v$ is
$c\,\ell_v\,\pi^*\eta_{\mathrm{flat}}/y$,
where $\ell_v$ is its corresponding linear form on the plane and $c\in K^\times$ is independent of $v$. The residue downstairs of its square divided by $\pi^*\eta_{\mathrm{flat}}$ is
$(c^2/u)\operatorname{res}_{p_i}(\ell_v^2\eta_{\mathrm{flat}}/Q)$.
By the preceding divisorial comparison the same residue is a nonzero constant times $p_i(v)^2$ divided by the chosen frame of $\cO_B(4)$. Indeed, after division by $p_i(v)^2/\epsilon$, the order of the resulting rational function on $B$ at each prime $D$ is $\ord_D\rho-\tau_{D,i}-2p_{D,i}=0$. Since $\CC^\times=(\CC^\times)^2$, for every $v$ with $p_i(v)\ne0$ we obtain
\[
 u\equiv\frac{\epsilon}{p_i(v)^2}
 \operatorname{res}_{p_i}\!\left(\frac{\ell_v^2\eta_{\mathrm{flat}}}{Q}\right)
 \pmod{K^{\times2}} .
\]
For instance, after trivialization write the cubic equation as $F=0$ in affine plane coordinates $z_1,z_2$ chosen so that $F_{z_2}(p_i)\ne0$. For the adjunction differential $dz_1/F_{z_2}$, the residue appearing here is
\[
 \left.\frac{\ell_v^2}{Q_{z_1}F_{z_2}-Q_{z_2}F_{z_1}}\right|_{p_i}.
\]
The denominator is a unit by transversality, since the conic cuts six distinct points on the smooth cubic. The factor converting this adjunction differential to $\eta_{\mathrm{flat}}$ is fixed by the chosen frames. Thus the formula is rational in the cubic coefficients and is regular and nonzero near the generic point of $B$ after choosing $p_i(v)\ne0$. This gives an algebraic family of double covers and of their dual Pryms locally on the cubic parameter space. In particular $Q\mapsto aQ$ multiplies $u$ by $a^{-1}$, and $\epsilon\mapsto b\epsilon$ multiplies $u$ by $b^2$. A change of representative of the cubic on a parameter chart rescales the adjunction isomorphism by a scalar from the parameter field. This is a square on every complex parameter fibre. We use a fixed mark $i$ for the charts. Varying $v$ does not change the residue quotient, since the residue and $p_i(v)^2$ both scale by the square of the value of the linear form at the mark. The generic covers on overlaps are therefore isomorphic over $\CC(B)$ on each complex parameter fibre.

\subsection{Dimension of the cubic family}
Fix a volume form on $V$ and put $W=\bigwedge^2 V$, with the symmetric pairing given by exterior product. Use the six forms $w_i$, rescaled and identified with elements of $W$ by this pairing, as an orthonormal basis. We identify the incidence variety $I$ with the variety of totally isotropic planes in $W$ by sending $(b,y)$ to $b\wedge\ker y$. Indeed, two independent orthogonal isotropic bivectors are decomposable, and their two planes in $V$ meet in a line $b$ and span a hyperplane $\ker y$. The graph of $w_i$ is the locus of planes in $w_i^\perp$. In fact $w_i(b,-)$ is nonzero, so its kernel must equal $\ker y$ if it contains that hyperplane.

The Plücker coordinates of the plane are linear combinations of the products $b_i y_j$, and conversely. To see this, for $x,z\in W$ consider the alternating map to $\End(V)$ sending $x\wedge z$ to
\[
 v\longmapsto \iota_{\alpha_z(v)}x-\iota_{\alpha_x(v)}z,
 \qquad \alpha_z(v)(u)=\mathrm{vol}(z\wedge v\wedge u).
\]
Here $\iota$ denotes contraction. For $x=b\wedge c$, $z=b\wedge d$ the image is a nonzero scalar multiple of $b\otimes y$, where $y=\mathrm{vol}(b\wedge c\wedge d\wedge -)$. The rank-one matrices with trace zero span the traceless endomorphisms, of dimension $15=\dim\bigwedge^2 W$. This proves the assertion. Every section of $\cO_I(3,3)$ comes from a bihomogeneous form since $H^1(\PP^3\times\PP^3,\cO(2,2))=0$. Its pullback to a frame $(x,z)$ of the plane is therefore an $\SL_2$-invariant polynomial of degree six in the six columns $(x_i,z_i)$, modulo the three equations
\[
 \sum_i x_i^2=\sum_i x_i z_i=\sum_i z_i^2=0.
\]

We claim that a class of degree six vanishing on all six graphs is represented uniquely by a multilinear polynomial in the six columns. For a subset $J\subset\{1,\ldots,6\}$ put $S_J=\CC[x_i,z_i\mid i\notin J]$, and denote by $K_q(J)$ the degree-six part of the Koszul complex of the three quadrics in $S_J$, with the columns in $J$ set equal to zero. Thus $K_q(J)=(S_J)_{6-2q}\otimes\bigwedge^q\CC^3$.

If $m=6-|J|\ge3$, the three quadrics form a regular sequence. Indeed the nonzero isotropic $x$ have dimension $m-1$, and for each such $x$ the isotropic vectors in $x^\perp$ have dimension $m-2$. The locus $x=0$ has dimension $m-1$. This gives codimension three. For $m\ge5$ the complete intersection is reduced, since the dependent pairs have dimension at most $m<2m-3$ and the three differentials are independent at every independent pair. Thus for $|J|=0,1$ the zeroth Koszul homology in this degree gives precisely the polynomials on the corresponding isotropic pairs.

Form the double complex
\[
 K^{p,-q}=\bigoplus_{|J|=p}K_q(J)
\]
with the alternating restriction maps horizontally and the Koszul differential vertically, with the usual sign. Taking horizontal cohomology first, each monomial gives the augmented simplex complex on the set of its missing columns. When this set is nonempty, adjoining a chosen vertex gives a contracting homotopy on chains and dually on cochains. Hence only monomials using all six columns survive, in bidegree $(0,0)$, and they are multilinear. Taking vertical cohomology first, the term of bidegree $(0,0)$ on the second page is the kernel of the six restrictions on the quotient by the quadrics. No higher differential enters it. The possible targets have bidegrees $(2,-1),(3,-2),(4,-3)$. The first two vanish by regularity, and in the third the top Koszul differential is injective since the quadrics in two columns are nonzero. All other terms of total degree zero vanish by regularity. Thus the edge map from the multilinear polynomials to this kernel is an isomorphism, as claimed.

Taking $\SL_2$-invariants gives dimension $\binom63-\binom62=5$ by subtracting the weight-two multiplicity from the weight-zero multiplicity in $(\CC^2)^{\otimes6}$. All five dimensions occur for cubics. Indeed, write $[ij]=x_i z_j-x_j z_i$. The products of three brackets for the pairings
\[
 (12)(34)(56),\quad (12)(36)(45),\quad (14)(23)(56),\quad
 (16)(23)(45),\quad (16)(25)(34)
\]
are cubics in Plücker coordinates and vanish on all six graphs. They have distinct leading monomials for lexicographic order $x_1>\cdots>x_6>z_1>\cdots>z_6$. Their independence in the quotient follows from the claim.

Thus the cubic parameter space is a projective four-space. Over $\CC(B)$ the relation $\sum_i p_i^2=0$ makes the six linear conditions on conics dependent. On any smooth cubic $E$ containing these distinct points, restriction identifies the kernel with
\[
 H^0\bigl(E,\cO_E(2)(-\textstyle\sum_i p_i)\bigr).
\]
The line has degree zero, hence this nonzero space has dimension one. The same conic therefore works in every cubic chart. On the open where the generic cubic is smooth with the six distinct marks, the reference conic and the residue prescription give, locally on this space and on a dense open of $B$, a smooth family of double covers and hence abelian schemes $A(c)$. One may choose a fixed affine normalization of the cubic coefficients and a nonzero coordinate of the conic to obtain these local charts. Their generic fibres agree over $\CC(B)$ for every complex parameter in an overlap. For each reconstructed system the section and the square-class computation give birationality of the total space with this family at its parameter.

\subsection{Dominance by sixfolds of O'Grady type}
Start with a principally polarized abelian surface $(S,\Theta)$ of Picard number one, with $\Theta$ symmetric. The resolved Albanese fibre of the sheaf moduli space with Mukai vector
$v=(0,2\Theta,-4)=2(0,\Theta,-2)$
is of O'Grady sixfold type by \cite[Definition~1.5 and Theorem~1.6]{PR13}. Indeed $w=(0,\Theta,-2)$ is primitive of square two and $\Theta$ is $v$-generic. By Picard number one any proper Jordan--Hölder cycle at this reduced slope has class $\Theta$ and Euler characteristic $-2$. Use its support map to $|2\Theta|=\PP^3$. All structure sheaves $\cO_C$ in this linear system are stable. Indeed a subsheaf of the same generic multiplicity and proper finite colength has smaller reduced Hilbert polynomial. A subsheaf of smaller positive generic cycle must be supported on a theta summand in $C=C_1+C_2$ and is contained in $\cO_{C_1}(-C_2)$, also for a doubled summand by the local ideal of the reduced curve. Its reduced slope is at most $-3/2$, against $-1$ for $\cO_C$. The universal divisor therefore supplies a regular section of the smooth locus of the moduli space, lifting to the resolution. Its Albanese value is constant as the parameter space is projective space. Choose that Albanese fibre.

The generic translation variety has type $(1,2,2)$. The morphism given by $|2\Theta|$ factors through the Kummer quotient and $|2\Theta|$ has no base points. Therefore a general member $C$ is smooth of genus five, invariant under inversion and disjoint from $S[2]$. The quotient $C'=C/\{\pm1\}$ has genus three by Riemann--Hurwitz. Pullback from $J(C')$ has image the connected kernel of $J(C)\to S$ by the involution and dimension. Its kernel is generated by the étale covering character. The restricted Jacobian polarization pulls back to twice the principal polarization of $J(C')$. Enlarging the lattice by the corresponding half-vector therefore gives precisely the elementary divisors $1,2,2$. The determinant line of the sheaf family, defined using an auxiliary bundle of Euler pairing zero, restricts to a nonzero multiple of this class. Indeed on $\Pic^0(C)$ the determinant of cohomology for an auxiliary bundle of rank $m$ has class $\pm m[\Theta_C]$ by Riemann--Roch for the Poincaré bundle. Here one can take $\cO_S(\Theta)$ since $\deg_C\Theta=4=g(C)-1$. The Euler characteristic after tensoring with this line is zero for every stable factor, so the determinant line descends and pulls back to the resolution.

The deformation space of this sixfold has dimension $b_2-2=6$ by local Torelli. The Matsushita locus preserving the fibration and the Voisin locus preserving the Lagrangian plane of the section have transverse period equations. Indeed the line functional of the section takes value one on the isotropic fibration class, whereas the dual functional of that class takes value zero. Their common locus has dimension four. The rank-reduction argument of Section~\ref{sec:torsor} gives projective rank-two members with a regular section and an open neighborhood of any such member in this slice carrying a fixed ample polarization. Near a smooth value of the original fibration, restriction to the fibres is a morphism of integral local systems. The saturation of its rank-one image is therefore locally constant. The elementary divisors of a primitive generator remain $1,2,2$. The numerical inputs above apply to very general members of this four-dimensional slice. In particular the calculation gives $W=24$, and the reconstruction places all of them in the cubic family.

We give the dimension argument explicitly. Embed the nearby polarized smooth sixfolds by a sufficiently high power of the ample bundle and use the open of the corresponding Hilbert scheme of smooth fibres, in components containing the given deformations. One may use smooth locally closed strata. Each connected component under consideration gives smooth deformations of the chosen O'Grady models. To check that the smooth projective members remain hyper-K\"ahler, transport the Fujiki identity in the underlying differentiable family. Simple connectivity, $c_1(K)=0$ and $h^{2,0}=1$ persist. For an ample class $l$ and a nonzero holomorphic two-form $\sigma$, the identities for $\int\sigma^6$ and $\int l^5\sigma$ imply $q(\sigma)=q(l,\sigma)=0$. Since $\int l^4\sigma\bar\sigma\ne0$, polarization gives $q(\sigma,\bar\sigma)\ne0$. Thus $\int\sigma^3\bar\sigma^3\ne0$, and the nonzero section $\sigma^3$ has no zeros by numerical triviality of the canonical class.

Let $c_0$ denote the parameter reconstructed from $X$. Use a finite open cover of the smooth-generic-cubic locus by charts of the residue construction, including a chart through $c_0$. Initially the incidences must range over all these charts, since the reconstructed parameters of the period slice need not lie in any specified one. On each chart compactify the abelian open projectively. After stratification the compactification can be taken flat with geometrically integral fibres. Indeed on each irreducible parameter stratum take the closure of the generic abelian open, shrink by generic flatness and openness of geometric integrality, and repeat on the complement. The abelian open has geometrically integral fibres over the chart, since it is an abelian scheme over a fibrewise dense open in $B$.

Use the relative Hilbert schemes of graphs in the product with the Hilbert family of sixfolds. Require a geometrically integral graph of dimension six. For each projection require that the sixth power on the graph of the hyperplane class from the corresponding target equal the positive degree of that target. By the projection formula this is equivalent to dominance of degree one. These numbers are locally constant in flat families by the Hilbert polynomial. The resulting incidences are a countable union of constructible sets of finite type. On an irreducible stratum of any such incidence, each fibre over a fixed cubic has at most countably many marked periods on the sixfold side. This follows from the birational identification of $H^2$ as an integral Hodge structure and countability of markings. Locally on the incidence the period map is holomorphic. Its restriction to a connected smooth part of a fibre is constant, since the image is countable.

If no stratum dominated the cubic four-space, all these period maps would have image dimension at most three. To see the bound, stratify further so the map to the cubic space has constant rank and use the preceding constancy in the fibre directions. Local period charts and all changes of marking still form a countable collection. Stratify the holomorphic period maps by rank, using the open locus of maximal rank on each smooth analytic piece and induction on dimension on its complement. This gives countably many constant-rank charts whose images have real Hausdorff dimension at most six. Their intersection with the four-dimensional complex period slice therefore has measure zero in it. This cannot cover the very general points of the slice, since the exceptional Hodge loci also have measure zero. This proves dominance. On a nonempty Zariski open of the cubic space the incidence therefore realizes smooth projective O'Grady sixfolds birational to $A(c)$, after finite extension of the parameter function field if necessary. In particular this applies on a nonempty open in the chart through $c_0$. To justify the change of chart, intersect it with the dominant open just found. On every complex point of the intersection the two residue prescriptions give birational total spaces. The graph incidences for the chart through $c_0$ thus cover this intersection. Their images are countably many constructible sets, so one is dense and contains a nonempty open, by uncountability of $\CC$. Use this incidence for specialization.

\subsection{Specialization}
\begin{proof}[Proof of Proposition~\ref{prop:six-122}]\leavevmode\phantomsection\label{pr:prop:six-122}
In the chart through $c_0$ take a smooth pointed algebraic curve through $c_0$ with general point in the dominant open. A finite cover of the curve, normalized at a point over $c_0$, supplies the smooth projective O'Grady models and a birational identification at the generic point. Indeed the chosen open lies in the image of the incidence. Its fibre at the generic point of the curve is therefore nonempty and has a point over a finite extension of the curve field. Shrink the punctured curve as needed. Near the generic point of the central copy of $B$ the relative double cover and its dual Prym are smooth by the construction of the chart. This remains true after the finite cover. Let $t$ be a uniformizer on the new curve $T$, $\eta_B$ the generic point of $B$, and $R=\cO_{T\times B,(0,\eta_B)}$. Write $\mathcal A/R$ for the dual Prym and $z$ for the generic point of its special fibre. By smoothness and geometric integrality, $\cO_{\mathcal A,z}$ is a discrete valuation ring with maximal ideal $(t)$. Its fraction field is the function field of the O'Grady family by the generic birational identification. The square class determined by the adjunction differential identifies the special dual Prym over $\CC(B)$ with the Albanese variety of $X_{\eta_B}$. The section gives $\kappa(z)\simeq_{\CC(B)}\CC(B)(X_{\eta_B})=\CC(X)$.

Lemma~\ref{lem:six-specialization} applies to this valuation. Hence $X$ is of $\mathrm{OG6}$-type.
\end{proof}

\section{\texorpdfstring{Type $(1,1,c)$ for $c$ equal to 8 or 32}{Type (1,1,c) for c equal to 8 or 32}}\label{sec:11c}

We exclude $c=32$ and reduce $c=8$ to the case of a unique quartic component of weight two.

In this section the dual lattice $\Lambda^\vee$ is identified with $\{x\in\Lambda_{\QQ}:\lambda(x,\Lambda)\subset\ZZ\}$ using the alternating form. We use Section~\ref{sec:pure} and the local models of Section~\ref{sec:heights}. Write $\Lambda=U\oplus W$ with elementary divisors $(1,1)$ on $U$ and $c$ on $W$. For a formal entry $v_s$ of weight $s$, its $U$-component belongs to $sU$. Thus $\gcd(st,c)\mid\lambda(v_s,v_t)$. Write $M$ for the largest weight and $n_j$ for the number of formal entries of weight $2^j$ on a general line. With $K=(\ZZ/c)^2$ and $S\subset K$ generated by the classes $v_s/s$, put $k=|S^\perp|$. Then
\displaybox{k=c^2/|S|\ge(c/M)^2,\qquad T=\sum_j2^{-j}n_j,\qquad H=\sum_j2^jn_j.}
We have $(D,T)=(27,18)$ for $c=8$ and $(D,T)=(32,12)$ for $c=32$. We apply Section~\ref{sec:arithmetic}, \eqref{eq:arithmetic-4}, with $x=TH/144$.
\subsection{Fixed fourfold test}
\begin{lemma}\label{lem:six-11c}
Suppose $1<M<c$. Let $D$ be a prime with an entry of weight $M$.
\begin{enumerate}
\item The translation $h=v_M/2$ is invariant and fixes a fourfold over $D$ whose general abelian stratum has primitive polarization of type $(1,c/M)$.
\item We have $\deg D\ge2$, and $\deg D\ge4$ if $k>4$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $s\le M$ we have $2s\mid\gcd(Ms,c)$, so $\lambda(v_M/2,v_s/s)\in\ZZ$ and $h\in S^\perp$. For types $(1,1,c)$ there are no II points of weight strictly intermediate between 1 and $c$, by splitting. A III/2 with entries $s,2s$ requires pairing $2s$. For $1<s<2s<c$ both $2s^2$ and $c$ are divisible by $4s$, so this is impossible. Hence the top entries just considered are nodal except possibly at $M=2$. At a node the class $h$ belongs to the toric stabilizer $\langle v_M/M\rangle$. It fixes the singular stratum pointwise. Its lattice is $v_M^\perp/\ZZ v_M$. Write $v_M$ first in a basis of $\Lambda$ and adjoin a partner of pairing $M$. Complete $v_M$ to a basis of $v_M^\perp$ before adjoining the partner. Expanding the Pfaffian along the first row gives degree $c/M$ on the remaining block. Its rank modulo two is at least two, since the row of $v_M$ is zero modulo two and deleting the partner costs at most two ranks.

At III/2 with $M=2$ let $E$ be the active integral plane, $T_{0}$ its order-four rotation and $B_{0}=E^{\perp }\cap \Lambda$. With short vector $e$ and $v=(T_{0}-1)e$ the active lattice has pairing $2J$, and its projection $E^{+}=(T_{0}-1)^{-1}E$ is obtained by adding $v/2$. Let $B^{+}$ be the projection of $\Lambda$ to the complementary space. Then $\Lambda /(E\oplus B_{0})$ is the graph gluing $E^{+}/E$ to $B^{+}/B_{0}$, both cyclic of order two. The central fibre is a diagonal quotient of the type III Kodaira curve times the abelian surface with lattice $B_{0}$. On the central product the nonidentity deck element acts by specialization of the two gluing translations, by Subsection~\ref{sec:heights-sub2}. On the abelian factor it is translation by the nonzero class in $B^{+}/B_{0}$. The elliptic translation interchanges the two components of the III fibre and fixes its unique intersection. Thus $h$ fixes the singular stratum, whose lattice is $B^{+}$. The form on $E^{+}$ is unimodular, so the projected form on $B^{+}$ is integral by subtraction from the original form. Since $\Lambda$ has index two in $E^{+}\oplus B^{+}$, the latter form has degree $c/2$. Its rank modulo two is at least two because the form on $\Lambda$ has rank four and the $E^{+}$ summand has rank two. In both cases the degree is a power of two greater than one, so the polarization ratio excludes an IHS component by Section~\ref{sec:fixed_small} and Section~\ref{sec:fixed4}.

By Lemma~\ref{lem:stein-fixed-six} the prime cannot be a plane. For $k>4=|K[2]|$ the group $S^\perp$ contains an element of order four, excluding a K3 product by Section~\ref{sec:fixed4}. Thus a finite étale cover has a torus factor, and the same lemma gives the degree bound.
\end{proof}

On each prime the class $v_M/2$ is constant. At a node this follows by conjugacy of the axes up to sign and invariance of the half-class. At III changing the moving basis by the quarter-turn replaces $v$ by $-2e-v$, with the same half-class. If all such classes coincide, the image of $S\subset K[M]$ under $M/2$ has order two. Consequently $|S|\le2(M/2)^2=M^2/2$ and $k\ge2(c/M)^2$.
\subsection{\texorpdfstring{$c=32$}{c=32}}
The binary list has $M=4,8,16$ only. For these three maxima, $n_0\in\{8,10\}$ by the lower bound and parity of $n_0$ and the strict inequality $n_0<12$. Clearing denominators in the reciprocal sum makes the highest count even. Eliminating $n_1$ gives $H=48-3n_0+3n_2+\tfrac{15}{2}n_3+\tfrac{63}{4}n_4$. Here $x=H/12$, $D=32$ and $E(4)=5x^3/256+x(1-3x/8)^2/4$. Both summands increase for $x\ge8/3$. At $M=4$ the bound $k\ge64$ excludes $H\ge36$ since $E(4)=69/128$ at $H=36$. Hence $n_2\le4$, with equality only at $n_0=10,H=30$. At $M=8$ we have $k\ge16$ and $E(4)=3/2$ at $H=48$, so $H\le48$. Thus $n_3\le4$, with equality only at $n_0=10,n_2=0,H=48$. At $M=16$ the bound $k\ge4$ excludes $H\ge72$, since there $E(4)\ge105/16$. This leaves only $n_4=2$. Thus for $M=4$ or $8$ the highest count is two or four. The count two is excluded immediately by Lemma~\ref{lem:six-11c} since $k\ge 16$. For count four there must be a single irreducible prime. The common half-class bound now gives $k\ge 128$ at $M=4,H=30$ and $k\ge 32$ at $M=8,H=48$, contradicting the respective upper bounds $k\le78$ and $k\le16$. For $M=16$ the top count is two. Excluding planes leaves a single quadric, implying $k\ge 8$ and thus excluding this quadric as well. This excludes all three maxima.

\subsection{\texorpdfstring{$c=8$}{c=8}, the constant kernel case}
If $M=1$ the binary list gives $dt^{3}=27$ and $b=2$. Indeed $H=18$ gives $q(\theta)=3/2$ if $b=1$, so the index would be $\binom{11/2}{3}=231/16$. Since $b\mid2$, this forces $b=2$. The group is the full $(\ZZ /8)^{2}$. Its commutator on $\theta$ has order four by the primitive Weil pairing raised to the second power. Every nonidentity fixed locus has dimension at most two, since a fixed fourfold would occupy the generic singular stratum of a weight-one divisor and such a stratum has trivial finite polarization-kernel stabilizer. At a node the torus intersection has order the divisibility one, and at II the active plane is unimodular and the kernel translates the abelian factor faithfully. The equivariant $\Omega^1$ index is constant by Lemma~\ref{lem:constant-index-six}. Since $48\Delta=27$, Proposition~\ref{prop:character-eight-six} excludes this case.

\subsection{\texorpdfstring{$c=8$}{c=8}, three principalizations}
Set $\Pi =\Lambda +W/2$ with its type-(1,1,2) form. For each of the three lines $r$ in $W/2W$ choose $e$ lifting the line, $f$ a partner, and $\Gamma _{r}=\Lambda +\ZZ (e/4)+\ZZ (f/2)$. Monodromy may permute the three principalizations $J_r$. In $\Gamma _{r}$ mod 2 the image of $\Lambda$ is the nondegenerate $U$ with complementary plane $W_{r}$. Both are natural under transport between principalizations. On $J_{r}$ take the product $P_{r}$ of the six even theta constants given by odd refinements on both $U$ and $W_{r}$. The degree bound is twelve per product, summed or averaged when permuted, by the upper Hodge extension calculation. These constructions are intrinsic because monodromy preserves the lattice obtained by adjoining half the radical mod two, namely $\Pi$. The three further enlargements correspond to the three lines of $K(\Pi )$.

At most one product $P_r$ vanishes identically. Indeed, suppose $P_r=0$ at the generic point. Then $J_r=J(C)$ for a hyperelliptic curve $C$ of genus three. Let $\eta$ be the nonzero character of the étale double cover $\Pi\to J_r$, identified by the principal polarization with an element of $W_r$. The effective even characteristic has quadratic refinement odd on $W_r$, so $q(\eta)=1$. Indeed $q$ takes value one on each nonzero vector of $W_r$. For the effective even genus-three hyperelliptic refinement the 28 vectors with value one are the differences of pairs of Weierstrass points, as follows by translating the hyperelliptic pencil. Thus $\eta=[p-q']$ for two distinct Weierstrass points $p,q'$. The argument of Section~\ref{sec:bielliptic} identifies the subgroup $\ker(\Pi\to J_r)$ with the stabilizer in $K(\Pi)$ of either irreducible component of the base locus of the pulled-back theta pencil. This subgroup depends only on the polarization of $\Pi$, since two representatives of a polarization differ by translation. Thus $r$ is unique and fixed by monodromy. The unique effective even theta divisor descends, hence $b=1$ by Subsection~\ref{sec:114-sub1}. We retain the other five factors on $J_r$, of total Hodge degree ten.
For nodes the following table gives the contributions per product, with a lower bound for the five-factor case. An entry $s>1$ matches $r$ when its $W$ direction modulo two is $r$.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllllll@{}}\toprule
s & match & primitive vector in $\Gamma _{r}$ & mod 2 & width & six & five \\ \midrule
1 &  & $v$ & $U$ & 1 & $1/2$ & $3/8$ \\
2 & yes & $v/2$ & $U$ & 2 & 1 & $3/4$ \\
2 & no & $v/2$ & mixed & 2 & $1/2$ & $1/4$ \\
4 & yes & $v/4$ & mixed & 4 & 1 & $1/2$ \\
4 & no & $v/2$ & $W_{r}$ & 1 & $3/4$ & $5/8$ \\
8 & yes & $v/4$ & $W_{r}$ & 2 & $3/2$ & $5/4$ \\
8 & no & $v/2$ & $W_{r}$ & $1/2$ & $3/8$ & --- \\
\bottomrule\end{tabular}\end{adjustbox}}

For the last row take a doubled meridian and divide orders by two. The table uses the exact 2-adic valuation of the low coordinates for $1<s<8$. Four of the odd refinements on $U$ have value one on any prescribed nonzero vector, and the odd refinement on $W_{r}$ has value one on every nonzero vector. Each shifted characteristic contributes $1/8$ of the width by Fourier expansion.

Additive points contribute at least their two formal entries. For the finite monodromy places, the upper Hodge loss per constant is $1/(2m)$ at order $m=6,4$, and the off-block period contact contributes at least $(m-1)/m$ per elliptic-odd characteristic by the closed-period estimate. At II low, three are elliptic-odd. At III low the active plane in $\Gamma _{r}$ has basis the short vector $e$ and half the long vector $v$. Indeed the pairing is one and both vectors belong to $\Gamma _{r}$. The first reduces into $U$, the second to $u+w$ with $u\in U$ pairing to one with $e$, and $w\in W_{r}$ nonzero exactly for the unmatched choices. Oddness on the active plane requires $q(e)=q(u+w)=1$. In the matched case this selects the odd refinement on the active plane and any one of the three even refinements on the other low plane. In the unmatched case it requires $q(e)=1$ and $q(u)=0$, leaving one choice on the remaining plane. Thus three are elliptic-odd for matching $r$ and one otherwise. In the five-factor calculation at unmatched III one must check the case that the one elliptic-odd characteristic was removed. The remaining loss is then $5/8$, exactly the sum $3/8+1/4$ in the table. At II of weight eight the active elliptic plane is the $W_{r}$ plane mod two after principalization, by integral splitting of $\Lambda$ and $\lambda |E=8J$. All six are elliptic-odd, more than sufficient, and the three choices $r$ cycle. At III/2 of weights 4,8 let $e,v$ have divisibilities 4,8 with $\lambda (e,v)=8$. Their $W$ projections are independent mod two. In the principalization matching $v$ the active plane has basis $e/2,v/4$, reducing to $W_{r}$. In either unmatched principalization use $(e+jv)/4,v/2$ with $j$ chosen 0 or 1 for the given line. These are integral unimodular bases of the active planes and give split stable limits. In the unmatched case the first vector has nonzero $U$ part and nonzero $W_{r}$ component pairing one with the second. Exactly two refinements are elliptic-odd. Thus the contributions for six are at least $21/4$ and $9/4$ respectively, exceeding the table even charging the higher weight-four contribution in both unmatched principalizations. For a fixed hyperelliptic label at such III one must use the matched $v$ principalization, and the five-factor estimate is immediate as well. All these estimates count degrees of discriminant components and include linear primes.

If all three products are generically nonzero, the sum of their degree bounds is $36$. The rows for weights $1,2,4,8$ contribute at least $3/2,2,5/2,9/4$, respectively, summed over the three choices. Subtracting $(3/2)T=27$ leaves coefficients $0,5/4,17/8,33/16$ in increasing order of weight. Multiplying by sixteen gives
$20n_1+34n_2+33n_3\le144$.
If one product vanishes, write $m_{j}$ for the matched counts of its $r$ for $j=1,2$. All top entries of weight eight match $r$ since their meridian acts as a transvection on $W$ modulo two. For III high count the weight-four formal entry as unmatched. Applying the two other six-products and the single five-product gives the weaker necessary inequalities
\displaybox{\frac{n_0+n_1}{2}+\frac{3n_2}4+\frac{3n_3}8\le12,\qquad\frac{3n_0}8+\frac{n_1}4+\frac{n_2}2+\frac{5n_3}4+\frac{m_1}2\le10.}

Equality in the first requires all $n_{1}$ and $n_{2}$ to match $r$, since one of the other products contributes strictly more for any different direction, and III high has strict excess.

\subsection{Applying the inequalities}
Here $a=1$, $c=8$ and $t=3/2$. Write $n_0=18-2s$ and $n_3=2e$, allowing zero entries above the maximal weight. Then $1\le s\le5$ and the two sums of Section~\ref{sec:pure} give $n_2=8s-2n_1-e$, $H=18+30s-6n_1+12e$.
If all three products are nonzero, their bound is $3n_1\ge17s+2e-9$. Since $n_1\le4s-\lceil e/2\rceil$, we get $5s+2e+3\lceil e/2\rceil\le9$. Hence $s=1$, $e=0$ and $n_1=3$ or $4$.

If a product vanishes, we have $b=1$. For $m=1$ and $j=0$, take $y=4(t+H/24)=9+5s-n_1+2e$ in \eqref{eq:arithmetic-1} of Section~\ref{sec:arithmetic}. The index of $\theta$ is $y(y^2-4)/48$, so $n_1\equiv1+s\pmod2$. The two weaker bounds with $m_1=0$ give $n_1\ge5s-3$, $3n_1\ge13s+8e-13$.
Combining the first inequality with $n_1\le4s-\lceil e/2\rceil$ gives $s+\lceil e/2\rceil\le3$. For $s=3$ we would have $n_1=12$, $e=0$, $M=2$, $H=36$. This contradicts $k\ge16$ since \eqref{eq:arithmetic-4} of Section~\ref{sec:arithmetic} gives $k\le9$. For $s=1,2$ use
\[
 \max\left\{5s-3,\left\lceil\frac{13s+8e-13}3\right\rceil\right\}
 \le n_1\le4s-\lceil e/2\rceil,\qquad n_1\equiv 1+s\pmod2 .
\]
This gives $(n_1,e)=(2,0),(4,0)$ for $s=1$ and $(7,0),(7,1)$ for $s=2$.

For $M=8$ only the case of a vanishing product remains, with tuple $(14,7,1,2)$. Equality in the first bound requires $m_1=7$, while the second bound gives $m_1=0$.

For $M=4$ the all-nonzero bound leaves only $(16,3,2)$, which is impossible. Indeed Lemma~\ref{lem:six-11c} first forces a single prime of degree two, whence $k\ge 2(c/M)^2=8$, and then forces degree at least four. The hyperelliptic bounds and $b=1$ leave only $(14,7,2)$ and $(16,2,4)$, both with equality in the first weaker bound, so all directions match $r$. Hence $k\ge 8$ and every prime of weight four has degree at least four. This eliminates $(14,7,2)$. In $(16,2,4)$ there is just one highest prime. All its $v/4$ classes are invariant since any two weight-four vectors with coincident directions have pairing divisible by sixteen, and lower vectors pose no obstruction. They agree up to sign by conjugacy. The two weight-two entries have the same direction, so $S$ is cyclic of order four. Thus $k=16$, whereas Section~\ref{sec:arithmetic}, \eqref{eq:arithmetic-4}, gives $k\le9$ at $H=36$.

For $M=2$ the only remaining row is $(16,4)$, and $k\ge 16$. The fixed-fourfold test gives just one high prime, an irregular quartic, and one common direction $r$. The marked hyperelliptic test in Section~\ref{sec:118theta} shows that all places are nodal and the matched six-product is generically nonzero with all its available degree accounted for. The argument in Section~\ref{sec:scroll} then excludes both remaining types of fixed fourfold.

\section{\texorpdfstring{The marked hyperelliptic test and the last $(1,1,8)$ profile}{The marked hyperelliptic test and the last (1,1,8) profile}}\label{sec:118theta}

We bound the cotangent degrees of invariant subsets of Weierstrass points and apply the bound to the type $(1,1,8)$.

\subsection{Boundary formulas for a genus-three hyperelliptic quotient}
Let $J$ be a principally polarized quotient whose geometric generic fibre is a hyperelliptic Jacobian of genus three. The associated curve descends by Torelli, since the hyperelliptic involution induces inversion. Suppose the upper Hodge extension is $T_{\PP^3}$. On a general line take a finite cover ordering the eight Weierstrass points and giving admissible reduction. For a place of ramification index $e$ and local equation $xy=u^m$, the normalized length is $m/e$. We divide global degrees by the covering degree. Let $D_j$ be the sum of the lengths of the cuts of type $j\mid8-j$ in the pointed rational quotient for $2\le j\le4$.
An even cut lifts to two unramified nodes, with homologous cycles and total semistable width twice the length of the cut. This still holds after contracting a two-mark rational bridge. An odd cut lifts to a ramified separating node of half the length. In the even-subset presentation of $J[2]$, modulo complements, a nonseparating cycle from an even cut is the class of that side of the cut. Indeed the lift of a separating loop in the rational quotient has intersection parity with any lifted arc between marks equal to the parity of the endpoints on that side. At a rank-one unipotent degeneration there is just one even cut. Positivity of the sum of transvection tensors puts all nonseparating cycles on one line. They are primitive, so agree mod two, and distinct cuts cannot give the same class. Thus the class of the cut is the mod-two reduction of the primitive axis even when the monodromy width is even.

Let $\lambda _{\mathrm{st}}$ denote the degree of the stable Hodge determinant and $T_{J}$ the total unipotent width at the nodal divisors. When the only other possibilities are good or potentially good places we have
\displaybox{T_J=2(D_2+D_4),\qquad28\lambda_{\rm st}=6D_2+8D_4+4D_3.}

The second equality is the Cornalba--Harris relation \cite[Theorem~1.2]{EG03} with $\xi_0=2D_2$, $\xi_1=D_4$ and $\delta_1=D_3/2$. Write $\psi_i$ for the normalized cotangent degree of the $i$th section on the pointed rational curve. If $a_2$ and $a_3$ count the places of type II and III/2, respectively, then $\lambda_{\rm st}=4-a_2/6-a_3/4$. Hence
$D_3=28-\tfrac34 T_J-\tfrac12 D_4-\tfrac76 a_2-\tfrac74 a_3$.
\subsection{Cotangents for an unordered set of marks}
For a label $i$, let $p_i$ be the normalized degree of the polar divisor of the evaluation of the upper Hodge bundle at the corresponding ramification section.
\begin{lemma}\label{lem:six-marked-cotangent}
Let $I$ be a monodromy invariant set of $m$ labels.
\begin{enumerate}
\item The cotangent degrees satisfy
\displaybox{\sum_{i\in I}\psi_i\ge4m-2\sum_{i\in I}p_i.}
\item If $m\ge3$, a cut of length $l$ separating $k$ of the $m$ labels from the others contributes $lk(m-k)/(m-1)$ to $\sum_{i\in I}\psi_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
The product of the evaluations defines a rational line in $\Sym^m\Omega^1_B$, since the unordered product descends. Its saturation has double dual $\cO_B(-a)$ with $a\ge2m$. Indeed projection to $\Sym^m\Omega^1_{\PP^1}$ on a general line is nonzero, since a symmetric form vanishing on every tangent direction is zero. As in Section~\ref{sec:bielliptic}, \eqref{eq:bielliptic-1}, the upstairs cotangent degrees are $\psi_i/2$, so $a\le\sum_{i\in I}(\psi_i/2+p_i)$.
For the second assertion average the two-anchor formula over the $\binom{m-1}2$ choices of the two other labels. The coefficient is
$\bigl(k\binom{m-k}2+(m-k)\binom{k}2\bigr)/\binom{m-1}2=k(m-k)/(m-1)$.
\end{proof}

At good and unipotent places there is no pole by stable Hodge extension. At II and III/2 the local bound is $1/6$ and $1/4$, respectively. At an inactive mark fixed on a component with trivial inertia, average a nonvanishing local cotangent frame over inertia. In this frame the coefficients of the pulled-back evaluations are invariant, hence their downstairs pole orders are integers less than one. Thus the pole order is zero.

\subsection{The active elliptic component at potential good reduction}
At II or III/2 the stable curve is of compact type. Every component has positive genus. Indeed there are only odd cuts, and every stable rational component downstairs has at least four branch flags, including incident nodes. Inertia has one active pair of primitive sixth or fourth roots and four eigenvalues one. It cannot permute positive-genus components, since a permutation cycle would supply all corresponding roots of an eigenvalue with multiplicity coming from at least a two-dimensional summand. For a two-cycle in the order-four case, the only permitted opposite eigenvalues are $i$ and $-i$, which could not each occur twice. Hence the active pair occurs on one component.

For a genus-three active component the quotient would have genus two, impossible by Riemann--Hurwitz. For a genus-two active component the quotient would have genus one. At order six the minimum ramification contribution is three, exceeding the bound of two. At order four the only possibility is a single branch orbit with inertia of order two, impossible for an abelian cover by the product relation for local monodromies. These orders follow from the faithful action on differentials in genus at least two. Thus the active component is elliptic. All other components are pointwise fixed, since a translation of an elliptic curve fixing an attachment is trivial.

At II the active elliptic has a single fixed point and is terminal, with three mobile marks. At III/2 it has two fixed points, hence is terminal or has two nodes. The induced involution on the four branch flags interchanges two and fixes the other two by the action on elliptic two-torsion. In the central case it therefore interchanges the two actual marks. At each attachment the smoothing parameter has the active derivative as character, giving length at least $1/6$ or $1/4$ upstairs and at least $1/3$ or $1/2$ downstairs. The classes on the active plane mod two are represented by pairs of its branch flags, replacing each nodal flag by the group of marks beyond it. These groups all have odd cardinality. In particular the replacement preserves parity of intersections, and the sum of all four flags becomes the full set of eight labels. This follows by restricting the even-subset presentation to that component, or by projecting arcs across separating nodes.

\subsection{Application to the matched \texorpdfstring{$(1,1,8)$}{(1,1,8)} product}
Here there are sixteen formal low entries and four high entries, all four high entries on a single quartic with one common direction $r$. Use the principal quotient $\Gamma _{r}$ as in the three principalizations calculation. In the matched product the six characteristics would contribute $16/2+4=12$, its entire available degree. If one vanished generically, the remaining five would contribute at least $16\cdot 3/8+4\cdot 3/4=9$ out of ten. In the five-product, a III/2 place would contribute at least $5/8+2\cdot 3/4$, exceeding $3/8+3/4$ by one, and would occur with degree four. A low type II fibre contributes at least $5/12+2\cdot 5/6$, exceeding $2\cdot 3/8$ by more than one. Thus neither occurs. In the six-product these same comparisons with six retained factors are also strict, excluding additive places. We are left with nodes only.

Suppose a characteristic vanishes generically. In the hyperelliptic description the effective even refinement on an even subset is half its cardinality modulo two. Equivalently the unique effective even theta line is the hyperelliptic pencil, and translation by a difference of two Weierstrass marks gives the effective odd divisor formed by those marks. Thus the three nonzero vectors of $W_{r}$ are two-mark classes (their values for this refinement are one). Two with pairing one share exactly one endpoint, so these classes are the three edges on a distinguished triple of marks. This triple is invariant. Every primitive axis reduces into $U=W_{r}^{\perp }$. Hence every even cut has all three distinguished marks on the same side. Their $\psi$ sum is at most $D_{3}$, which is at most $28-(3/4)(16+2\cdot 4)=10$. But the invariant-set estimate gives at least twelve. This contradiction proves that the matched six-product is generically nonzero. Each individual leading coefficient at each nodal divisor must be nonzero at its generic point, since otherwise the exact degree twelve is exceeded.

\section{\texorpdfstring{The irregular quartic in type $(1,1,8)$}{The irregular quartic in type (1,1,8)}}\label{sec:scroll}

We compare the two local branches of the quartic discriminant with the elliptic pencils of a fixed fourfold.

We treat the remaining row of the type $(1,1,8)$ calculation. The high prime is a quartic $D$ of type $I_1$ with primitive axis of divisibility two. The low nodal degrees sum to sixteen. All high axes $v$ give a common class $h=v/2$ in $\Lambda _{\QQ }/\Lambda$. The matching six-product of theta constants is generically nonzero and attains its degree bound. The invariant translation group $R$ is the orthogonal of $h$ in $K(\lambda )$, hence of order 32. Let $Y$ be the symplectic fixed fourfold of $h$ over $D$ with connected general fibres the abelian singular strata. Write $T$ for the normalization of $D$ and $j:T\to \PP ^{3}$, $H=j^*\cO(1)$. The relatively ample restriction of $\theta$ to a smooth abelian stratum $B$ has polarization $b\lambda_B$ with $b\le 2$. Lemma~\ref{lem:six-11c} and its proof leave two possible étale product covers of $Y$, a K3 surface times an abelian surface, or an abelian fourfold. We exclude both.

\subsection{The base and its two double lines}
First suppose the cover is a K3 surface $S$ times an abelian surface $A$. By the fixed-fourfold argument, the deck action splits as symplectic automorphisms on $S$ and translations on $A$. It is faithful on $A$ since every symplectic finite order automorphism of $S$ has a fixed point, so the deck group is abelian. The Stein base before quotient is $P\times E$ with $P=\PP ^{1}$ the base of a genus-one pencil on $S$ and $E$ an elliptic quotient of $A$. Its deck action is by automorphisms on $P$ and translations on $E$. Taking invariants of the pushforward of the structure sheaf identifies $T$ with the quotient. Divide first by the subgroup acting trivially on $E$. Its image on $P$ is denoted $G_{0}$ and $P_{0}=P/G_{0}\cong \PP ^{1}$. Thus $T=(P_{0}\times E)/\Gamma$ for a group $\Gamma$ acting faithfully by translations on $E$. We allow $G_{0}$ to be nontrivial. Write $G$ for the full image on $P$.

We next describe the base in the abelian-fourfold case. Divide out first all deck transformations acting on the covering abelian fourfold by pure translations, so the linear action is faithful. The base before the remaining quotient is an abelian surface $T'$ and the connected fibre is an abelian surface $B$, by the description of semiample lines on an abelian variety. An element acting with identity derivative on $T'$ acts trivially on the fibre tangent by symplectic duality, hence has identity derivative everywhere by finite order. Thus the action on $T'$ has faithful linear part, in particular $B$ is also the general fibre over $T$. Each nontrivial linear part on the base has eigenvalue one, since otherwise the deck action would have a fixed point upstairs. The trace identity $\tr=1+\operatorname{det}$ implies a common fixed direction by character theory. The linear part on $T'$ is therefore a trivial character plus a faithful character, so the group is cyclic. On $B$ the representation is dual. The elliptic curve $F$ fixed pointwise by the linear action and its $\lambda_B$-orthogonal complement $C$ are defined by these two characters. Here the linear action preserves $\lambda _{B}$ because $\theta$ is pulled back from $Y$. The trivial group, or a free quotient of $T'$, is impossible since then $h^{0}(H)=H^{2}/2=2$ by étale pullback, whereas four independent sections are required.

In fact the cyclic derivative must have order two, as we prove in the level calculation below, which is independent of the following description of the double lines. After choosing a fixed point on $T'$ as origin, the involution acts by $(-1,+1)$ on the product $P\times E$ of its two eigencurves. The addition isogeny to $T'$ has kernel a graph of translations between subgroups of $P[2]$ and $E[2]$, since the two embedded elliptic curves meet in two-torsion. Denote that graph by $\Gamma$. Then $T=(P_{0}\times E)/\Gamma$ with $P_{0}=P/\pm 1$ a projective line. The residual action is faithful by translations on $E$ and projectively faithful on $P_{0}$.

In either case $T=(P_0\times E)/\Gamma$. Let $p:P_0\times E\to T$ be the quotient, $\pi:T\to E/\Gamma$ the projection and $p^*H=\cO_{P_0}(a)\boxtimes A_E$ with $\deg A_E=d$. Since $p$ is étale and $a,d>0$,
\displaybox{2ad=4|\Gamma|,\qquad 4\le h^0(T,H)=\chi(T,H)=\frac{(a+1)d}{|\Gamma|}=2+\frac2a.}
Thus $a=1,\ d=2|\Gamma|$ and $h^0(T,H)=4$. The vector bundle $\pi_*H$ pulls back to $A_E^{\oplus2}$ on $E$. Choose $M_0$ of degree two on $E/\Gamma$ pulling back to $A_E$, using surjectivity on $\Pic^0$. Then $(\pi_*H)\otimes M_0^{-1}$ descends from a trivial bundle by a constant representation of the abelian group $\Gamma$. It splits into characters. Hence $\pi_*H=M\oplus N$ with $\deg M=\deg N=2$, and fibrewise evaluation identifies $T$ with the bundle of one-dimensional quotients of $M\oplus N$, with tautological line $H$. We have $M\not\simeq N$, since otherwise $j$ factors through a degree-two map on the elliptic base. Thus the projective image of $\Gamma$ on $P_0$ is nontrivial cyclic with two fixed points $u_1,u_2$.
Let $m_1,m_2$ and $n_1,n_2$ be bases of sections of $M,N$. In local frames the normalization map is
$j(w,[s:t])=[s m_1(w):s m_2(w):t n_1(w):t n_2(w)]$.
The deck involutions of the two elliptic pencils are $w\mapsto a_M-w$ and $w\mapsto a_N-w$, with $a_M\ne a_N$ under $\Pic^2(E/\Gamma)\simeq E/\Gamma$. Hence the pair of pencils separates points and tangent vectors. Thus $j$ is injective and immersive off $st=0$. Each of the two sections maps two-to-one to a line. At a general point of each line the other pencil separates the two preimages, so the two tangent planes are distinct. Both preimages have the same fixed $P_0$ parameter, $u_1$ or $u_2$.

\subsection{The stationary polarization and the matched principal quotient}
Write $\Lambda$ for the first integral homology of a nearby smooth fibre and $\lambda$ for its primitive Riemann form. At the chosen high prime the stationary lattice is $\Lambda _{B}=(v^{\perp }\cap \Lambda )/\ZZ v$ with induced form $\lambda _{B}$ of type $(1,4)$. Indeed adjoining a partner pairing to two gives Pfaffian 4 on the remaining block. The original mod-two rank four forces rank at least two on that block. Each element of $R$ has a representative in $v^{\perp }\cap \Lambda ^{\vee }$ since its pairing with $v$ is even. To obtain this representative subtract an integral multiple of a partner pairing to two with $v$. Projection to the stationary space then gives a homomorphism to $K(\lambda_B)$. Its kernel consists of classes representable by a rational multiple of $v$, hence is exactly $\langle h\rangle$ by divisibility two. Thus the image has order sixteen and labels the entire kernel pointwise. This calculation is invariant under $v\mapsto -v$ and all transports along the high prime.

Use the matched principal quotient $\Gamma _{0}$ from the theta calculation. Its axis $x=v/2$ is primitive with reduction in the low four-space $U$ of $\Gamma _{0}/2\Gamma_0$ and has width two. The stationary principal lattice $\Gamma _{B}=x^{\perp }/\ZZ x$ in $\Gamma _{0}$ is
$\Gamma_B=\Lambda_B+\tfrac12\operatorname{rad}(\lambda_B\bmod 2)$,
where the right side uses inverse images of the radical. In $\Gamma _{B}/2$ write $U'$ for the image of $\Lambda _{B}$ and $W$ for its symplectic complement. In particular $U'$ is the stationary reduction of $U$ and $W$ that of the last principal plane. To verify this, use a $2$-adic basis in which $v=2u+e$, the first two planes are unimodular, $u$ has partner $y$ with $\lambda (u,y)=1$ and $\lambda (e,f)=8$ on the last plane. This uses the exact valuation of the low coordinates from $\operatorname{div}(v)=2$. In $\Gamma _{0}$ take $x=u+e/2$, $y$, retain the other low plane, and use $a=e/4$ and $b_{0}=f/2-2y$. Then $\Gamma _{B}$ is the other low plane plus $a,b_{0}$, and $\Lambda _{B}$ the other low plane plus $2a,2b_{0}$. Everything agrees away from two. The plane $W$ is fixed pointwise since $\Gamma _{B}/\Lambda _{B}=K(\lambda _{B})[2]$. We use the same notation $\Gamma _{B}$ for the principally polarized abelian surface.

The matching six-product has no additional zeros at the generic point of $D$. Of its characteristics odd on $U$ and $W$, the two with $q(x)=0$ have unshifted leading term on $\Gamma _{B}$ of characteristic odd on $U'$ and on $W$. Indeed choose a partner of $x$ in $U$ mod two and split off that plane. For $q(x)=0$ the split plane has even refinement and the remaining low plane has odd refinement. In the theta series the unshifted coordinate has just its central term at order zero. Neither leading coefficient can vanish identically.

\subsection{Complementary elliptic curves and their levels}
In the K3 case the fibres on the product cover have factors an elliptic curve from $S$ and a constant elliptic curve from $A$. We use Jacobians for all torsors. Denote their images in $B$ by $C,F$ and their images in $\Gamma _{B}$ by $C',F'$ respectively. $C$ is the actual Jacobian of the fibre on $S$, since the kernel of the product isogeny is the translation action of the subgroup fixing the two base parameters and no nonidentity deck map acts trivially on $A$. On a general $S$ fibre such an action is a translation by symplecticity. The factors are orthogonal because pullback of $\theta$ to $S\times A$ splits. $F'$ is constant, with trivial linear action even under the deck group. These lattice assertions, including the marked $K(\lambda _{B})$, hold also on the quotient parameter $P/G$ outside a finite set. Indeed over $P\times E$ all the isogenies to $B$ are determined on Jacobians by the translation graph of the base kernel, independent of $E$. Deck transformations intertwine them, and any such transformation on $P$ can be accompanied by a path in $E$. Equivalently the monodromy on the $C$ summand is the linear action of the deck transformation on $S$ fibres and on $F$ it is the identity. Paths can be chosen away from the exceptional sets of the open where the stationary description holds. The descended $C$ is the Jacobian of the generic fibre on the resolution of the symplectic quotient of $S$ by the deck action, up to isogeny, because elements acting over the identity of $P$ act by translation on general fibres.

In the abelian-fourfold case use instead the splitting up to isogeny $B=C+F$ above, including the full cyclic deck action. Its action on the stationary kernel is trivial because the kernel is labelled on the generic open of $T$. The preimage in $T'$ of any nonempty Zariski open of $T$ is connected, so the whole deck group occurs in this monodromy. In both cases $F'$ is the constant image of $F$ in $\Gamma _{B}$.

On the principally polarized $\Gamma _{B}$ the complementary elliptics $C',F'$ have common degree $m$, with product map kernel the graph of an anti-isometry on their full m-torsion. Indeed the kernel is isotropic, projects injectively to both factors, and has order the product of the two degrees, forcing equality of the degrees and surjectivity onto the two polarization kernels. Since $F'$ is constant with trivial linear monodromy, invariance of the graph forces every point of $C'[m]$ to be fixed. Thus $C'$ has full level $m$, with respect to the entire deck action in the abelian case and over $P/G$ in the K3 case. If $m=2$, the graph description shows that the two factor lattices have the same image in $\Gamma_B/2\Gamma_B$. It is a Lagrangian plane because each factor pairing is twice a unimodular pairing. Choose a fixed vector of $W$ outside that plane, represented by $(c/2,f/2)$ in the rational product lattice. The graph description makes $c$ primitive modulo two, since otherwise the vector would lie in the common factor image. As $F'$ is constant, for every monodromy $M$ of $C'$,
\[
 \bigl((M-1)c/2,0\bigr)\in 2\Gamma_B\cap H_1(C',\QQ)=2\Lambda_C',
 \qquad (M-1)c\in4\Lambda_C'.
\]
This supplies a primitive point of order four as well as full two-level.

Consequently $m\ge 2$ forces semistable elliptic monodromy. Here $M$ denotes a local meridian of the elliptic system over $P/G$ in the K3 case, or a generator of the finite cyclic action in the abelian case. For $m\ge3$, write $M=1+mA$. Since $\det M=1$, one has $\tr M=2-m^2\det A$. Quasi-unipotence gives $|\tr M|\le2$, hence $\tr M=2$. With full two-level the only non-unipotent possibility is trace $-2$, and $-I$ times a unipotent with even width cannot fix a primitive mod-four vector, since in a triangular integral basis the lower coordinate must be even, hence the first also even. In fact, writing the action as $-\left(\begin{smallmatrix}1&2k\\0&1\end{smallmatrix}\right)$, the congruences for a fixed pair $(x,y)$ are $2y\equiv2x+2ky\equiv0\pmod4$, proving the assertion. Thus in the abelian case the nontrivial finite-order action on $C'$ is already impossible. In the K3 case the same semistability holds for isogenous elliptic pencils, by rational monodromy. But the resolution of a finite symplectic quotient of a K3 is again a K3, so its elliptic Jacobian has $\chi =2$. The pullback along $P\to P/G$ has semistable Euler number $24|G|$ by multiplicative base change. It is isogenous to the Jacobian upstairs, another semistable K3 of Euler number 24. Here isogenous semistable elliptic pencils over the same curve have equal Hodge degree since the isogeny identifies the rational variation of Hodge structure and the unipotent canonical extension. This is impossible for $|G|>1$.

Thus $m=1$ and $\Gamma _{B}=C'\times F'$. If $W$ equals a factor modulo two, each corresponding unshifted leading coefficient factors as the product of two odd elliptic theta constants and vanishes, contradicting the equality of orders above. For any other $W$, its projections to the two factor planes have ranks two and one in some order because the determinants sum to one mod two by the symplectic pairing. If $W$ projects onto the $C'$ plane, $\Lambda _{B}\cap H_{1}(C',\QQ )=2\Lambda _{C}'$ since the mod-two image of $\Lambda _{B}$ is $W^{\perp }$. For each lift $w$ of a vector in $W$, $w/2$ lies in $\Lambda _{B}^{\vee }$, and invariance of $K(\lambda _{B})$ gives $(M-1)w/2\in \Lambda _{B}$. Hence $M$ acts trivially modulo four on $C'$, excluded as above.

In the remaining mixed case choose symplectic bases $c,d_{1}$ and $e,f$ of the two factor lattices so that mod two
\displaybox{W=\langle c+e,f\rangle,\qquad U^\prime=\langle c,d_1+f\rangle.}
Then $\Lambda _{C}=\langle c,2d_{1}\rangle$, $\Lambda _{F}=\langle 2e,2f\rangle$, and the degree on $C$ is two. Invariance of $W$ gives $M(c)\equiv c$ mod two, and $(M-1)(c+e)/2\in \Lambda _{B}$ gives the coefficient of $d_{1}$ in $M(c)$ divisible by four. If $M$ has matrix $\left(\begin{smallmatrix}a&b\\4k&d\end{smallmatrix}\right)$ on $c,d_1$, then $a,d$ are odd by the determinant condition. Its matrix on $c,2d_1$ is $\left(\begin{smallmatrix}a&2b\\2k&d\end{smallmatrix}\right)$. Thus in the actual $C$ lattice the monodromy fixes full two-torsion, including the descent through $P/G$ in the K3 case. In the abelian case the faithful cyclic derivative is consequently of order two, since a finite-order elliptic automorphism fixing all two-torsion is $\pm 1$. This proves the assertion used in the base description.

\subsection{The two special fibres}
In the abelian case $\Gamma$ is nontrivial by the two-pencil description, and any nonzero element projects to translation by some $\alpha \ne 0$ in $P[2]$. Both fixed parameters on $P_{0}$ have representatives $p$ satisfying $2p=\alpha$. Neither is a branch point of $P\to P_{0}$. Consequently over both parameters the $Y$ fibration is smooth, since locally it pulls back étale to the abelian fibration before quotient. We will exclude smoothness at a double line below.

In the K3 case, the elliptic curve $C$ with its actual integral lattice descends to $P/G$ by the deck linear actions on fibre Jacobians (the kernel on $P$ consists of translations). Its minimal elliptic surface has $\chi =2$ even when the Jacobian of the symplectic quotient is only isogenous to it. Indeed an isogeny and a reverse isogeny extend to Néron models over a smooth curve, and their composite is multiplication by an integer, an isomorphism on Lie algebras in characteristic zero. The Hodge lines therefore have identical degrees. Upstairs $C$ is the Jacobian of the genus-one K3 pencil and also has $\chi =2$. We use the standard elliptic-surface facts that a genus-one K3 pencil has no multiple fibres and its Jacobian is again an elliptic K3, retaining the Kodaira fibre types. Equivalently the primitive pencil gives reduced multiplicity-one components and local sections.

Since the descended $C$ has full level two, its singular fibres are $I_n$ or $I_n^*$ with $n$ even, allowing $n=0$ for $I_n^*$. For $P\to P/G$ write $l_p$ for the ramification index at $p$. The type $I_n$ pulls back to $I_{l_pn}$, with no loss in the minimal discriminant. For $I_n^*$ the pullback has type $I_{l_pn}^*$ for odd $l_p$ and $I_{l_pn}$ for even $l_p$, by the Kodaira classification and quadratic twisting. Thus the loss is $6(l_p-1)$ or $6l_p$, respectively. In either case it is at most $12(l_p-1)$. By Riemann--Hurwitz the total loss is
\displaybox{24|G|-24=12\sum_{p\in P}(l_p-1).}
Equality is necessary in every local estimate. At a ramified point the nonstarred case has zero loss, while the odd-index starred case gives only $6(l_p-1)$. In the even-index starred case equality is $6l_p=12(l_p-1)$. Thus each ramified point has $l_p=2$ and lies over a starred fibre. At $u_1,u_2$ the map $P_0\to P/G$ is already ramified. Therefore $P\to P_0$ is unramified above those points, and the upstairs fibres of $C$ there have type $I_{2n}$ with $n$ even.

We use the fibrewise identity component of the smooth group constructed in Lemma~\ref{geo:group}. Its Lie algebra at a base point $b_{0}$ is the cotangent space, acting by Hamiltonian flows, and its action commutes with $h$ by the dense open. Write $L$ for its connected fibre at a general point $b_{0}$ of either double line. Its dimension is three. The two sheets correspond to parameters upstairs with the same Kodaira type. At any smooth point of either $Y$ fibre the tangent map on $Y$ has rank two and its image is the tangent plane to the selected sheet. The involution $h$ fixes $Y$ and acts by $-1$ on its normal plane. Since $f\circ h=f$, the differential vanishes on that plane. The rank on $X$ is therefore also two. The Lie stabilizer is exactly the sheet conormal. The two such lines are different by transversality. On each of the two fibres the group acts with open orbits on the smooth pieces.

If both $Y$ fibres are smooth, they are abelian surfaces up to isogeny and the action is by translations. The combined action homomorphism to the two translation groups has finite kernel by the distinct stabilizer lines. Thus $L$ is an abelian variety, as its connected affine subgroup maps trivially to abelian varieties. This is impossible. The $L$-orbit of the regular section in the fibre is then compact. It is open, since the section lies in the smooth locus and the orbit map there has rank three. As the fibre is connected the orbit is the whole fibre, contradicting the rank-two points on the two sheets. This excludes the abelian-fourfold case altogether. In the K3 case $n\ge 2$ is even. On $S$ the pullback of $\theta$ has degree $2b\le 4$ on a general fibre since $C$ embeds and has primitive degree two. It has strictly positive integral degree on every irreducible component of the $I_{2n}$ fibre by relative ampleness and finiteness of the product cover. Hence $2n=4$ and $b=2$.

\subsection{Local argument on a double line}
Each smooth piece of the $Y$ fibre on either sheet is a torsor for a semiabelian surface, isogenous to $\CC^*\times F$. Indeed $P\to P_{0}$ is unramified there, so we have the quotient of the corresponding $I_{4}\times F$ by the base kernel. Its stabilizer of a chosen component acts on the open $\CC^*$ factor by multiplication since it preserves the relative differential (the dlog form on that component), and it acts by translations on $F$. A connected algebraic group acting on the piece acts by translations because after choosing an origin a map to the abelian quotient has rigid linear part, and in a connected family the fibre character on $\CC^*$ is fixed. In this case one can also use that the surface is a degree-zero torsion $\CC^*$-bundle on an elliptic curve. An automorphism over the identity, in the identity component, is multiplication by an invertible function on that curve, hence by a scalar.

The action of $L$ on the two pieces again has finite common kernel. Thus $L$ has no nonzero unipotent subgroup, and each of the two one-dimensional connected stabilizers is semiabelian. Choose a nonzero integral period $p_{i}$ in each stabilizer, viewed as a covector at $b_{0}$. These periods exist on a torus or an elliptic group. By the implicit function theorem for the exponential of the smooth group scheme each $p_{i}$ extends uniquely as a holomorphic period one-form on a small ball about $b_{0}$. They are closed on the smooth abelian open by the Lagrangian period calculation, hence closed on this ball. Choose potentials $P_{i}$ and use their pulled-back Hamiltonian flows. Time one is the identity and the flows commute. They define a local action of a real two-torus preserving the complex symplectic form, possibly with finite kernel. Its infinitesimal action is faithful on nearby regular points by independence of the two conormals.

Fix a singular elliptic orbit point $y$ on the first $Y$ fibre, at a node of $I_{4}$ on the cover. There the image of $df$ is the tangent line to the double line by the local product description on $Y$ and invariance under $h$. Hence both circle actions fix $y$. The first circle acts trivially on the tangent of $Y$ there. Indeed, at a nearby smooth point of the same central fibre of $Y$, this circle fixes the point by the conormal condition. Its derivative on $Y$ acts trivially on the quotient by the Lagrangian vertical tangent, since the sheet map has rank two and the base is fixed. By symplectic duality it also acts trivially on the vertical tangent. Thus it is unipotent, hence the identity by compactness. Local linearization makes the circle trivial on an open subset of $Y$, hence near $y$ by continuation along the fibre. On the normal symplectic plane at $y$ it has nonzero weight, since otherwise it acts trivially near $y$ on $X$ and contradicts infinitesimal faithfulness.

The two circles linearize simultaneously in holomorphic symplectic coordinates. Average a chart over the compact torus to linearize at $y$ and use equivariant holomorphic Darboux (radial homotopy and Moser) to make the form constant. The tangent to the elliptic orbit belongs to the zero-weight space, which therefore has dimension at least two by symplecticity. Infinitesimal faithfulness gives two independent nonzero weight pairs. In particular the zero-weight plane has dimension exactly two. The involution $h$ preserves these weight spaces and is $-1$ on the pair normal to $Y$ and $+1$ on the other pairs. One may include $h$ in the linearization.

In these coordinates the two Hamiltonians $P_{i}$, up to constants, are invertible linear combinations of $x_{1}y_{1}$ and $x_{2}y_{2}$ for the two nonzero pairs, by their defining infinitesimal actions. A third base coordinate has nonzero derivative on the zero-weight plane because $df$ has rank one at $y$ and annihilates the nonzero weight spaces. By the inverse function theorem its pullback can replace one coordinate of the zero-weight plane, leaving the two products unchanged. Thus locally the base map has two transverse critical-value sheets, and the first is the image of the stratum with the normal pair zero, namely the selected sheet of $D$. The other sheet in this chart has general critical points with nonzero normal pair, moved by $h$. It must be a low prime because on every high sheet the whole critical stratum at general points is fixed by $h$. This second local sheet is therefore different from the other high sheet through $b_{0}$.

Both high axes are invariant under the local monodromy. Apply the same local model also at a point on the second $Y$ fibre. On the respective selected sheet the corresponding circle has Hamiltonian a nonzero multiple of just the product of its normal pair, since it acts trivially on $Y$. Its potential therefore cuts out that sheet near $b_{0}$. The periodic Hamiltonian vector represents a nonzero multiple of the primitive nodal axis on nearby smooth fibres because the orbit in the local model rotates the two normal coordinates oppositely, so is an integral multiple of the vanishing circle. Equivalently it is a period annihilating the abelian stratum, hence is in the rank-one toric kernel. The single-valued period extension then fixes that primitive axis. Denote the transported high axes $v_{1},v_{2}$. Their period covectors at $b_{0}$ are independent by the distinct conormals, so the axes are linearly independent. They are orthogonal since each meridian fixes the other axis.

We claim that the period lattice of $L$ has rank at least four. Since $L$ is commutative and connected, its exponential is a covering with simply connected source, so its period lattice identifies with $\pi_1(L)$. The orbit of $y$ is the elliptic singular stratum, up to isogeny, since the action has rank one there, preserves the singular curve and is transitive by translations. Its orbit map induces an image of finite index in the elliptic fundamental group by the homotopy sequence for the homogeneous fibration (the stabilizer has finitely many components). Its kernel on fundamental groups contains the two independent circle periods just constructed. All periods of $L$ extend as above. They remain independent over $\ZZ$ as nearby periods. Indeed, an integral relation holding at any nearby regular point gives a holomorphic period section coinciding there with the zero section. By local uniqueness for the exponential, the two sections agree near that point, hence on the connected ball. Specializing gives the same relation at $b_0$. Thus the local monodromy has fixed subspace of dimension at least four. The common fixed space is the orthogonal complement of the span of the local transvection axes. Hence this span has dimension at most two. It already contains the independent orthogonal axes $v_1,v_2$, so it equals their isotropic span. All the local transvections commute. The low axis supplied by the chart at $y$ is independent of $v_{1}$. Indeed the torus weights are integral and independent, so a rational linear combination of the two Hamiltonians isolates the other product $x_{2}y_{2}$ up to a nonzero scalar. Clearing denominators supplies a periodic rotation about the second sheet, hence a nonzero multiple of its vanishing circle independent of the first.

\subsection{Width contradiction}
On the first sheet of $D$ circle once around the double line, with a small normal displacement. On the stationary lattice $B$ this gives the product of all the local transvections other than the first, with multiplicities given by their intersections with the selected sheet in a transverse plane. This follows by perturbing the circle and using commutativity, since the first high meridian acts trivially on its stationary lattice. The other high sheet has intersection multiplicity one. Write $m_w$ for the intersection multiplicity of a projected axis $w$, and $g_w\in\{1,2\}$ for its weight. Since $\lambda_B(w,w')=0$ for all these axes, the projected monodromy is $z\mapsto z+\sum_w m_w\lambda_B(z,w)w/g_w$. The stationary lattice and its monodromy are those of the $Y$ fibre family on the punctured sheet. Indeed the continued periods of the smooth group of the nodal model identify the invariant lattice integrally as in the local height calculation. Dividing by its primitive torus period identifies the quotient with $H_{1}$ of the abelian stratum. These identifications commute with transport along the sheet, since the possible change of origin on that stratum is a translation. The image of the nilpotent part of this action is the vanishing direction of $C$ in $B$, the other elliptic factor $F$ being constant. Indeed after identifying the source with the dual by $\lambda_B$, the image of $\sum_w(m_w/g_w)w\otimes w$ is the real span of the projected vectors. Its kernel consists of the functionals vanishing on all of them, since $m_w/g_w>0$. Thus every projected vector lies on that same line.

The other high vector projects to a nonzero even vector, since $v_{2}\equiv v_{1}$ mod $2\Lambda$ by the common $h$, and $(v_{2}-v_{1})/2$ is integral and orthogonal to $v_{1}$. The additional low axis has nonzero projection as well. The lattice of $C$ is saturated in $B$ since $C$ embeds. Let $u$ generate the primitive vanishing line of $C$, and write the two projections as $a u,b_0u$ respectively. Then $a\in2\ZZ\setminus\{0\}$ and $b_0\in\ZZ\setminus\{0\}$. The intersection multiplicity of the other high branch is one and that of the additional low branch is at least one. Evaluating the projected logarithm on a symplectic partner of $u$ in $C$, every coefficient has the same sign. Since $\lambda_B|_C$ is twice the principal elliptic form, writing $w=a_wu$ gives the following contradiction to the $I_4$ width.
\[
 4=2\sum_w\frac{m_w a_w^2}{g_w}
 \ge a^2+2b_0^2\ge6 .
\]
Thus neither type of torus cover is possible.

\section{\texorpdfstring{Two theta inequalities for type $(1,2,4)$}{Two theta inequalities for type (1,2,4)}}\label{sec:124M4}

We bound the vanishing orders of even theta constants and of determinants of odd theta gradients. These bounds exclude $M=4$ and restrict the case $M=2$.

Write $\Lambda=U\oplus V\oplus W$ with elementary divisors $1,2,4$, and put $P=A/(2K)$, with lattice $\Pi=U\oplus V\oplus\tfrac12W$. The induced type on $P$ is $(1,1,2)$. The primitive polarization of $A$ is induced by $\theta$ by Subsection~\ref{sec:arithmetic-sub1}. Write $n_0,n_1,n_2$ for the numbers of entries of weights $1,2,4$, respectively. For $M=2$ or $4$, the local formula gives
$n_0+\tfrac12n_1+\tfrac14n_2=18$.
A weight-two vector has coordinates $(2u,b,c)$. Let $B_{0}$ count the weight-two entries for which $b=0$ modulo two. If the two entries of a II have weight two, the active plane splits integrally, and projection modulo two to $V$ is an isomorphism on it (pairing two divided by two). Thus neither counts in $B_{0}$. The simplicity of $P$ follows from Section~\ref{sec:all-radonhigher}. We use the Hodge comparison of Section~\ref{sec:heights}.

\subsection{Quotients and the gradient tensor}
The quotient of $\Pi/2\Pi$ by the radical is the orthogonal sum of the two planes $U$ and $W_0=(\tfrac12W)/W$. They are invariant, but either may carry its own permutation action now. Use the symmetric pencil $L_0$ whose quadratic refinement is zero on the radical and odd on both $U$ and $W_0$. Its quotient refinement is even by additivity of the Arf invariant, so Lemma~\ref{lem:even-pencil-six} applies. For each $0\ne w\in W_0$ also use the odd pencil with refinement $q_0+\langle w,-\rangle$, where $q_0$ denotes the refinement of $L_0$. For $0\ne b\in V/2V$ choose a lift, also denoted $b$, in $V$. The principal quotient $J_b=P/\langle b/2\rangle$ has lattice $\Gamma_b=\Pi+\ZZ b/2$. Write $\eta$ for the generator of the image of $V$ in $\Gamma_b/2\Gamma_b$. A basis of each pencil consists of the pullbacks of two theta functions on $J_b$. Their characteristics have value zero on $\eta$ and induce the given refinement on $\eta^\perp$ modulo $\eta$. For the odd pencils the gradients are independent generically since the two odd characteristics give distinct bitangents or distinct chords of the canonical hyperelliptic conic.

For each odd pencil let $G_{w}$ be the wedge of its two gradients. This is a section, up to a finite multiplier, of
\displaybox{\bigwedge^2T_B\otimes\det T_B\simeq\Omega_B^1(8).}
Indeed each gradient carries the Hodge weight one half, with its vector component an invariant differential, identified with $T_{B}$. The projective wedge and its normalization up to a constant are independent of the chosen principal quotient. For clarity, choose an adapted principal period matrix $\tau$ and coordinates $z$ with the second handle for $V$, so $\Pi$ has real periods $D=\diag(1,2,1)$ and imaginary generators given by $\tau$. The two theta series for the first quotient have top half-characteristic on the second handle 0 or $1/2$ and lower characteristic zero, in the usual Fourier notation. For the other two use coordinates $D^{-1}z$ and periods $D^{-1}\tau D^{-1}$, or $D^{-1}\tau D^{-1}+E_{22}/2$. Their two series, with the second Fourier index now unrestricted in the rescaled coordinate, are the sums and differences of the original series by separating even and odd values of this index, with an extra factor $i$ on the odd series in the last case. Thus all basis changes are constant. The determinant of either comparison matrix has absolute value two. Since $\det D=2$, comparison of the two Hodge determinant frames cancels this factor, leaving a root of unity. Equivalently one can work on a cover labelling all quotients, with any fixed choice of quotient, and use these constant comparisons locally. Permutation and half-integral theta multipliers are harmless after a power.

The symmetric product over the three $w$ is nonzero and takes values in $\Sym^{3}\Omega ^{1}_{B}(24)$ up to finite character. It has total upper vanishing order at most 18 on a general line. Indeed, choose $d>0$ killing the character and take the $d$-th power in the symmetric algebra. If the divisorial zeros have degree $dZ$, removing them leaves a nonzero section twisted by $24d-dZ$. Restriction to tangent directions of general lines gives $H^{0}(\Sym^{3d}\Omega ^{1}_{B}(k))=0$ for $k<6d$, hence $Z\le18$. This argument uses that the product of nonzero initial terms as symmetric tensors is nonzero. Extension on the complement of codimension two follows from the expansions below, then everywhere by reflexivity. For the product of all six even constants, when nonzero, the corresponding upper bound is 12 as before.

\subsection{Local orders}
We give the lower bounds for the two products, in units of one quarter. At a node of weight 1 the pinching direction in $\Gamma _{b}$ has reduction a nonzero $U$ vector plus a possible $\eta$ term, and the width is one. At a node of weight 4 the vector $v_{4}$ has coordinates $(4u,2b,c)$, $c$ nonzero modulo two, and $v_{4}/2$ in $\Gamma _{b}$ has reduction a nonzero $W_{0}$ vector plus a possible $\eta$ term, again width one. At a node of weight 2 with $b\ne 0$ use $J_{b}$ and the primitive vector $v_{2}/2$ of width two. At such a node with $b=0$ use any quotient, with the same width. The latter vector has both $U$ and $W_{0}$ projections nonzero. Thus all even characteristics are shifted at weights 1 and 4. In the odd pencils at weight 1 both members are shifted for all $w$, and at weight 4 both are shifted for one $w$. At weight 2 with $b\ne 0$ exactly one member of each pencil is shifted on $J_{b}$, since the two refinements differ by $\langle\eta,-\rangle$ and $\langle\eta,v_2/2\rangle=1$ modulo two. Its width two contributes $1/4$ to the sum for the six even constants, for which the other two quotients can be discarded in this lower bound. At weight 2 with $b=0$ the even pair is unshifted, and both members in two of the three odd pencils are shifted.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lll@{}}\toprule
Entry & Six even constants & Three gradient wedges \\ \midrule
1 & 3 & 3 \\
2 with $b\ne 0$ & 1 & 3 \\
2 with $b=0$ & 0 & 4 \\
4 & 3 & 1 \\
\bottomrule\end{tabular}\end{adjustbox}}

At additive places these lower bounds add for the two formal entries. All estimates can be taken on a common finite cover labelling the quotients, with orders divided by the ramification degree. In stable period coordinates $t=s^{m}$, $m=4,6$, the off-diagonal terms between active elliptic and fixed surface factors vanish to order at least $m-1$ in $s$ by Section~\ref{sec:114}. The upper Hodge determinant contributes $3/m$ to each product in ordinary units. An even characteristic odd on the active factor adds at least $(m-1)/m$ to the first product. Work first in a good Hodge frame normalized by the $A$-periods of the split marking. A gradient with odd active and even surface characteristics has bounded elliptic coefficient and surface coefficients $O(s^{m-1})$, since the latter vanish identically on the split locus. The inclusion of the good lattice into the pulled-back upper lattice sends the elliptic basis vector to $O(s)$ and the other vectors to bounded sections. Indeed its reduction kills the moving line. The wedge of two such gradients in the good frame has elliptic--surface coefficients $O(s^{m-1})$ and surface--surface coefficients $O(s^{2m-2})$. Applying the exterior square of the inclusion gives $O(s^m)$, hence order at least one downstairs. Pairing just one such gradient with an unrestricted one gives order at least $1/m$ downstairs.

At II of weight 1 or 4 the active plane splits integrally in $\Lambda$. For weight 4 pass to its half lattice in $\Pi$. Its reduction is respectively $U$ or $W_{0}$ modulo radical. Hence every even constant is odd there. For the gradient wedges all three pairs, respectively one pair, have both active characteristics odd. At II of weight two, the orbit on $K(P)$ is a three-cycle. The Hodge contribution alone on the even product is $1/2$, as required. Here $\Pi$ splits into an active elliptic block of degree two and a principal surface, so on any quotient the two odd sections of each pencil have even elliptic characteristics, identical odd surface characteristic. The two gradients on the split locus are proportional, so each wedge has stable order at least $5/6$. These claims about $\Pi$ follow by splitting off the active lattice before passing from $\Lambda$ to $\Pi$, since $2K$ is intrinsic.

At III let $e$ be the first adjacent vector and $v=(T-1)e$ the second. For weights 1,2 put $z=e$ and $y=v/2$. For weights 2,4 put $z=v/2$ and $y=e/2$. Then $z$ has mod-two reduction in $U$ or $W_{0}$ respectively, up to $\eta$. Use the quotient determined by the middle vector if $b\ne 0$, otherwise any quotient. The vectors $z,y$ give a unimodular active plane and $T$ acts integrally there, reducing to the transvection in $z$ modulo two. This follows from $T^{2}=-1$ and $|\lambda (e,v)|$ equal to 2 or 4 respectively. If $b\ne 0$ the even pair on the chosen quotient has $q(z)=1$ and just one with $q(y)=1$. If $b=0$ both have $q(y)=0$. For the odd pencils when $z$ is low, all three pairs have $q_{w}(z)=1$, so there is one active-odd gradient in each pair for $b\ne 0$ and both in two pairs for $b=0$. When $z$ is top only one pair has $q_{w}(z)=1$, namely the one indexed by the $W_{0}$ projection of $z$. That pair has one active-odd gradient for $b\ne 0$, and both for $b=0$ since $\lambda (z,y)=1$ modulo two. The wedge bounds in quarter units are therefore 6 or 11 in the low case, 4 or 7 in the top case, according as $b\ne 0$ or $b=0$. The even bound in either case is 6 or 3. All entries dominate the table, with strict wedge excess for $b=0$. In these assertions a gradient with even active and odd surface characteristic is simply assigned nonnegative order.

Consequently for every system under consideration
\begin{equation}\label{eq:124M4-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 3N-2n_2+B_0\le72,\qquad N=n_0+n_1+n_2.$}
\end{equation}
This already gives $B_{0}=0$ for the $M=2$ row $n_{0}=n_{1}=12$ and excludes II of either weight by strictness. If the product of six even constants is nonzero, then
\begin{equation}\label{eq:124M4-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 3(n_0+n_2)+n_1-B_0\le48.$}
\end{equation}
For $M=4$, addition gives $6n_0+4n_1+4n_2\le120$. Eliminating $n_0$ gives $n_{1}+(5/2)n_{2}\le 12$.

\subsection{The identically vanishing even characteristic}
By Lemma~\ref{lem:even-pencil-six}, at most one of the six theta constants vanishes identically. In that case one quotient $J_{b}$ is globally defined, and generically it is a smooth hyperelliptic Jacobian with theta-null the distinguished characteristic. There is no middle II since that would act by a three-cycle on the three quotients. Any nonzero middle projection agrees with this $b$, since the nontrivial middle transvection on the three quotient lines has that projection as its unique fixed line. The quadratic refinement on even subsets of the eight marks modulo complements is the cardinality divided by two modulo two. The character $\eta$ is isotropic for this refinement, hence gives a partition into two blocks of four. These are individually preserved by the meridians, which are identity, transpositions, or single three-cycles on the marks. The two planes in $\eta^\perp$ modulo $\eta$ identify with the nondegenerate classes of even subsets on the two blocks. They are exactly $U$ and $W_{0}$ up to order, since for the sum of two odd plane refinements the six vectors of value one form exactly the two planes minus their origins. Name the corresponding four marks $U$ and $W$.

Use the lengths on the rational stable marked curve as in Section~\ref{sec:114}. At low and top nodes the even cut has length $1/2$ and is a pair in $U$ and $W$ respectively. At middle nodes with nonzero $b$ it has length one. Since $\lambda (\eta ,v_{2}/2)=1$ modulo two, it is a mixed pair if $q(v_{2}/2)=1$, or a four-mark cut containing one or three $W$ marks if $q(v_{2}/2)=0$. In either case it splits the $W$ marks one against three and contributes at most one to their cotangent sum. At a middle node with $b=0$ the cut has length one with two marks in each block, by the mixed projection and $q(v_{2}/2)=0$.

The sum $\psi _{W}$ of cotangent degrees of the four $W$ marks is at least 16 minus twice the sum of their possible evaluation pole orders. This follows from Lemma~\ref{lem:six-marked-cotangent} with $m=4$. A cut with $k$ points of $W$ on one side contributes $k(4-k)/3$ times its length to $\psi _{W}$, by averaging the two-anchor formula. If all places were nodal the total $D_{3}$ of three-mark lengths would satisfy
$D_3\le28-\tfrac34(n_0+n_2+2n_1)-\tfrac12B_0$
by the hyperelliptic relation, since a four-cut increases the contribution by $1/2$ relative to a two-cut of equal width. Thus
$\psi_W\le\tfrac23n_2+n_1+\tfrac13B_0+\tfrac43D_3$.
The same final upper bound holds for $\psi _{W}$ plus the pole corrections when additive entries are treated formally as their two nodal entries. At compact-type reduction with rank-two moving part, the active elliptic component is terminal at II, and terminal or central at III by the argument of Section~\ref{sec:118theta}. The remaining positive components are pointwise fixed. The elliptic inertia has primitive order six or four on the tangent at its attachments, so each adjacent three-mark cut has downstairs width at least $1/3$ or $1/2$, respectively. Only marks on the active component need pole corrections, at most $1/3$ and $1/2$ per mark for the downstairs degrees. A three-mark cut with $k=0$ or 4 $W$ marks on its chosen side saves $4/3$ times its width from the rough bound, and one with $k=1$ or 3 saves $1/3$ times its width.

At II the increase in $D_{3}$ over the formal formula is $1/3$. With a low pair the active triple lies in $U$, so the saving of $4/3$ times $1/3$ offsets the increase. With a top pair it lies in $W$. The excess in the rough bound is at most $4/9+1-4/3=1/9$, offset by the $1/3$ times $1/3$ saving. At III with $b\ne 0$ the increase in $D_{3}$ is $1/2$. A low transposition interchanges two $U$ marks. If there is no active $W$ mark the increase of $2/3$ in the rough bound is covered by the formal contribution one for the middle entry. If one $W$ mark is active there is an attaching cut with one $W$ mark, saving at least $1/6$ to cover the additional pole correction $1/2$. For a top transposition at most two $W$ marks can be active. Indeed if three were active the whole active plane would be generated by pair classes in $W$, impossible since $\lambda (y,\eta )=1$. Thus the increase $2/3$ plus the pole correction at most one is covered by the top and middle contributions $2/3+1$.

At III with $b=0$ the increase in $D_{3}$ is one. The component must be central, since $q(y)=0$ whereas on a terminal elliptic all three nonzero classes are two-mark classes. For a low transposition both active marks belong to $U$, so no further correction is required after using the formal middle contribution $4/3$. For a top transposition both belong to $W$. The additional pole contribution of one is covered by the formal top contribution $2/3$ and a saving of at least $1/3$. Indeed the remaining two $W$ marks lie either one on each tail or both on one tail. The adjacent widths are each at least $1/2$, giving the required saving in either case.

The formal estimate, including all pole corrections, is consequently
\[
 16\le \tfrac23n_2+n_1+\tfrac13B_0+
 \tfrac43\bigl(28-\tfrac34(n_0+n_2+2n_1)-\tfrac12B_0\bigr).
\]
Rearranging gives $3N-2n_{2}+B_{0}\le 64$, so $(3/2)n_{1}+n_{2}/4\le 10$. In addition $n_{0}+n_{2}\le 16$, by applying the even theta product to the five nonvanishing constants. Each weight-one and weight-four node contributes $1/8$ per constant, III uses $1/8$ in Hodge loss for its single such entry, and at II of either extreme weight all constants have the active-odd vanishing. Thus $n_{1}\ge 4+(3/2)n_{2}$ by the reciprocal sum. These inequalities imply $n_{2}\le 8/5$.

\subsection{Conclusion for \texorpdfstring{$M=4$}{M=4}}
Since $4n_{0}+2n_{1}+n_{2}=72$, the positive $n_{2}$ is even. In the identically vanishing case the bound $n_{2}\le 8/5$ already contradicts this. Otherwise \eqref{eq:124M4-1} and \eqref{eq:124M4-2} give $n_{1}+(5/2)n_{2}\le 12$ and $n_{0}\ge 12+n_{2}$. Also \eqref{eq:124M4-2} alone gives $n_{0}+n_{2}\le 16$. Thus $n_{2}=2$, $n_{0}=14$, $n_{1}=7$. Equality holds in both degree bounds and $B_{0}=7$. No II occurs by strictness, and no III occurs by strictness of the $b=0$ comparison. The system is nodal.

The two weight-four entries have the same nonzero projection $c$ in $W$ modulo two. Indeed on the $W_{0}$ plane they are the only two nontrivial meridians, both transvections, and their product on a general line is one. By the generic-line theorem the whole image is the group generated by this single transvection. Hence $h=v_{4}/2$ is a globally fixed order-two translation, the same for both entries. This also follows by pairing with all generators $v_{j}/j$ of $S=(K^{\mathrm{mon}})^\perp$. At a node of weight $j$ the toric stabilizer in $K$ is $\langle v_j/j\rangle$, by $\operatorname{div}(v_j)=j$. Its only possible involution is $v_j/2$ for $j$ even. At weight two this class lies in $W_0$ since $b=0$, so if fixed by monodromy it equals $h$. Every four-dimensional fixed component dominates a discriminant prime by isotropy of the fibres. Thus no involution other than $h$ can have such a component.

By Lemma~\ref{lem:fixed-stratum-six}, $h$ fixes a symplectic fourfold $Y$ over a component of weight four. The degree of the polarization on its general abelian stratum is $d/4=2$. Since $2\notin\QQ^{\times2}\cup3\QQ^{\times2}$, Corollary~\ref{cor:fixed-type-six} excludes the irreducible holomorphic symplectic case. By Lemma~\ref{lem:stein-fixed-six} the component cannot be a plane. Since $n_2=2$, it is a smooth quadric and $Y$ is a product of K3 surfaces. The two elliptic pencils have degrees $1,2$ with respect to $\theta$, since these degrees multiply to two.

The invariant translation group $R$ has order at least four. Indeed in the finite parabolic presentation the middle generators of $S$ lie in $W/2$, and there are only two remaining generators $v_{4}/4$, both of order dividing two modulo $W/2$. Thus $|S|\le 16$. Since $|K|=64$, the bound $|S|\le16$ gives $|R|\ge4$. The group $R$ contains no element of order four by Section~\ref{sec:fixed4}. Take $g\notin \langle h\rangle$ in $R$. Its action on $Y$ is nontrivial since the toric stabilizer in $K$ is the cyclic group $\langle v_{4}/4\rangle$ and its intersection with $R$ consists of $1,h$. The action preserves both elliptic pencils, is a translation on each smooth fibre, and preserves the two restricted line bundles. The degree-one factor therefore has trivial action. On the other factor there is a nonidentity symplectic involution with eight fixed points. On each of the resulting K3 surfaces of $Y$, $g$ acts on the symplectic normal pair of $Y$ in $X$ by $\pm 1$ and $h$ by $-1$. Thus one of $g$ and $gh$ fixes another fourfold, since the tangent space along that K3 has an additional fixed two-plane. This contradicts the preceding toric test.

This proves the exclusion for $M=4$. For $M=2$ the list in Section~\ref{sec:pure} leaves precisely the pairs
$(n_0,n_1)=(16,4),\quad (12,12)$.
We treat them separately below.

\section{\texorpdfstring{Sixteen entries of weight one for type $(1,2,4)$}{Sixteen entries of weight one for type (1,2,4)}}\label{sec:124_16}

We use the local multipliers of the odd theta gradients to construct a second isotropic divisor and exclude $(n_0,n_1)=(16,4)$.

Use the rank-two model, local comparison and generic simplicity already established. In this section $M=2$, $n_{0}=16$, $n_{1}=4$. The origin-normalized polarization is denoted $\theta$. Its multiplicity is one. In the phase calculation $b$ will denote a direction in the middle plane.

\subsection{Local orders of the even theta constants}
We retain $\Lambda,U,V,W,\Pi$ and $P=A/(2K)$ from Section~\ref{sec:124M4}. For each nonzero $b$ in $V/2V$ use the unimodular lattice $\Gamma _{b}=\Pi +\ZZ b/2$ and the principal quotient $J_{b}$ of $P$. Here $b$ denotes a lift of the direction. The image of $V$ in $\Gamma _{b}$ modulo two is a line generated by $\eta$, the covering character for $P\to J_{b}$.

Use the symmetric even pencil of Section~\ref{sec:124jets} on $P$ with quadratic refinement odd on each $U$ and $W/2$ and zero on the radical modulo two. This prescription is invariant. On $\Pi$ modulo its radical the summands $U$ and $W/2$ are preserved individually ($U$ is the image of $\Lambda$ and the other is its orthogonal). For the three $J_{b}$ we obtain the six even theta constants, in pairs with $q(\eta )=0$, odd on each of $U,W/2$. These conditions are independent of adding $\eta$ to lifts of either of those summands. By Lemma~\ref{lem:even-pencil-six}, at most one of these six constants vanishes identically. Take the product over the remaining $m\ge 5$ constants. Its local orders are measured in stable frames, adding $m/2$ times the local Hodge loss for the upper comparison. On a general line its total degree bound is $2m$. The product is a modular section up to a finite character, since the six data are permuted, and all the Hodge spaces are identified by the isogenies.

A low node or the low vector $e$ in a III pair has reduction in $U$ nonzero. In $\Gamma _{b}$ it has the additional possible $\eta$ component, with no $W/2$ component. In particular $q(e)=1$ for all six labels. A high nodal vector or the high vector $v=(T-1)e$ in a III pair has coordinates $(2u,b,c)$. Use $b,c$ also for their reductions modulo two. At a high node the action on $K(P)=V/2V$ is the transvection along $b$ if $b\ne 0$, identity if $b=0$. For $b\ne 0$ the fixed $J_{b}$ has primitive pinching vector $x=v/2$ and transvection width two. The two refinements differ by $\eta$, which pairs nontrivially with $x$. For $b=0$ all three quotients are fixed, $x=v/2$ primitive in each, and $q(x)=0$ since $u,c$ are both nonzero modulo two. The III case has precisely the same rule for a fixed quotient and $x$. Indeed $\lambda (e,v)=\pm 2$ and the saturated moving plane $E=\langle e,v\rangle$ has unimodular enlargement $E^{+}=\langle e,x\rangle$ inside each specified $\Gamma$. This verifies stability of $\Gamma$, since $E^{+}$ splits off and $T$ acts integrally on it. In the basis $e,x$, up to conventions $T(e)=e+2x$, $T(x)=-e-x$, and its mod-two action is the transvection along $e$. The action on $K(P)$ is the transvection along $b$ if $b\ne 0$, and trivial if $b=0$. Indeed write $(T-1)y$ using the orthogonal projection onto $e,x$ and reduce, for $y$ in $\Pi^\vee=U\oplus (V/2)\oplus (W/2)$, modulo $\Pi$. Only $\lambda (y,v)x$ can remain, and $\lambda (y,v)$ reduces to pairing with $b$.

A low node contributes $m/8$ by Fourier expansion. Low II has a unimodular moving elliptic plane in every $\Gamma$ and $\Pi$, and the six refinements are all odd there by projection to $U$. By the off-diagonal estimate of Section~\ref{sec:114} all corresponding nonzero constants vanish to order $\ge 5/6$ on the stable comparison. This contributes strictly more than $2m/8$. High II has positive Hodge loss with no formal contribution from a low entry. A III contributes at least $m/8$ from Hodge loss alone. For $b\ne 0$ at a III place the one characteristic with $q(x)=1$ is odd on $E^{+}$, hence odd on the complementary factor, and has positive contribution if not identically zero. Likewise at a high node with $b\ne 0$ its shifted constant has order at least $1/4$ if not identically zero. All other stable orders are nonnegative, also on the permuted sheets by finite base change.

The sixteen formal low entries already require $16m/8=2m$, the entire degree. In particular at every low node each retained constant has exact order $1/8$, and at a III point its order after removing the Hodge correction is zero. Thus there are no II, and no excess or interior zeros of any remaining label in codimension one. Any occurrence $b\ne 0$ in a high entry forces the unique identically zero label to belong to $J_{b}$, and all such $b$ must agree. In particular that quotient is globally defined. If no such high entry occurs all three quotients are defined.

\subsection{Phase test}
Fix this $J_{b}$ in the former case, or any one $J$ in the latter case. Let $\alpha$ be a nonvanishing member of its pair and choose the lift $W_{0}=W/2$ modulo two in $\Gamma$. The three nonzero elements of $W_{0}$ and their translates by $\eta$ are fixed individually by all meridians, as the only possible mod-two transvections are along low $e$. For any of these six elements $w$ use the normalized odd gradient
$p_w=\nabla\theta[\alpha+w](0)/\theta[\alpha](0)$.
It is a tangent vector on the base up to a finite character. At low nodes the two shifts coincide, so the character is trivial and the normalized order is nonnegative. At a high node the denominator has $q(x)=0$, and the numerator has shift $\lambda (w,x)$ modulo two. The character is 1 or $i$ accordingly, with order at least 0 or $1/4$. When the shift is zero, the leading term is tangent to the discriminant by the log-residue calculation in Section~\ref{sec:114}.

At III the identical rule holds, with tangency in the unshifted case. For precision, $t=s^{4}$, and the off-diagonal entries between $E^{+}$ and the surface are $O(s^{3})$ by the Section~\ref{sec:114} period proof with 4 in place of 6. The denominator has even elliptic and even surface characteristics and nonzero limiting value by the degree bound. For shift zero the numerator has the same elliptic characteristic, odd surface, and the normalized gradient specializes to a fixed-part vector. For shift one the numerator has odd elliptic and even surface, so its stable gradient specializes into the active line. Passing to the upper frame multiplies this direction by $s$. These orders and tangencies follow directly in adapted equivariant frames, and the character in the shifted case is $i$. One can compute the character with no assumption that the limiting surface theta value is nonzero. The multiplier in the transformation of the ratio is a finite scalar depending only on the symplectic matrix and characteristics. On an exactly split period matrix with elliptic modulus fixed by $T$ and otherwise general surface the shifted stable ratio has nonzero active coefficient, hence in the upper frame transforms by $s\mapsto is$. The unshifted ratio has a nonzero fixed-part coefficient in such a test. The fixed Hodge space maps to the tangent plane of the divisor by the tangential period estimate in Section~\ref{sec:114}.

For fixed $w$ let $j_w$ be the number of high entries with $\lambda (w,x)=1$ on a general line, counted with degree. The meridian product acts on $p_w$ by $i^{j_w}$ and is the identity, so $4\mid j_w$. Hence for each $w$ the shift is constant across all four high entries. This applies both to $w$ and $w+\eta$, so $\lambda (\eta ,x)$ is constant as well. The case with $b\ne 0$ would therefore have this same $b$ at every high entry, and the projections $c$ are constant. Since $\lambda(\eta,x)=1$ for every such $x$, put $W'=\{w+\lambda(w,x)\eta:w\in W_0\}$.
This plane is independent of the entry and is isometric to $W_0$, since $\eta\perp W_0$. Then all low vectors $e$ and all $x$ lie in ${W'}^\perp$ modulo two. The vanishing characteristic is odd on $W'$ since it takes value zero on $\eta$.

This last case is impossible by the hyperelliptic test in Section~\ref{sec:118theta}. $J_{b}$ is generically a smooth hyperelliptic Jacobian by the vanishing even theta constant. The three nonzero vectors of $W'$ give the triangle on three distinguished Weierstrass marks. These three labels are individually fixed. By Lemma~\ref{lem:six-marked-cotangent} and the absence of poles at the inactive marks proved after that lemma, their cotangent sum downstairs is at least $12$. All nonseparating vanishing classes lie in the orthogonal complement, so no even cut separates the three distinguished labels. If there are $j$ type III places counted with degree, the total width of three-mark cuts is at most
$28-\tfrac34(16+2\cdot4-3j)-\tfrac74j=10+\tfrac12j$.
This follows from the hyperelliptic boundary formula and Hodge loss $1/4$ per III. At such a place the active elliptic plane lies in ${W'}^\perp$ modulo two. If terminal, its three marks are all ordinary. If central it has two ordinary marks and two incident nodes, with the three distinguished marks wholly beyond one of the nodes. Indeed the classes of the pairs of branch flags of that elliptic component lie in ${W'}^\perp$, representing each node by the triple beyond it. In the central case the inertia swaps the two ordinary marks while fixing the nodes and hence acts with derivative of order four at each node upstairs. The terminal case has the same derivative at its attachment. Thus at least one cut not separating distinguished marks has downstairs width $\ge 1/2$ at each III place. The stable-fibre facts and absence of pole at the distinguished evaluations are as in Section~\ref{sec:118theta}. The cotangent sum is at most 10, contradiction.

We conclude that all high $b$ vanish and all high $c$ coincide in one nonzero $c$. The local action on $K$ then has image of $T-1$ the same subgroup $S=\langle c/2\rangle$ of order two at all four high entries. Thus the fixed translations form $R=S^\perp$, of order 32. Their radical for the primitive theta commutator is $S$, and $R/S\cong (\ZZ /2)^{4}$. Squaring $R$ maps onto $S$. Indeed, in a basis of the scale-four plane lifting $c$ and a partner $d$, the subgroup of $K_W$ perpendicular to $c/2$ is generated by $c/4,d/2$. The scale-two kernel $K_V$ contributes the other two binary generators of $R/S$.

For $w=c$ in $W_{0}$ the two gradients, obtained by using $c$ and $c+\eta$, are global vector fields tangent to every high divisor. Indeed the two scalar characters are trivial at every meridian by the unshifted transformation formula, hence trivial by normal generation on the simply connected base. The gradients are generically independent since they correspond to two distinct odd theta characteristics on $J$. For a smooth plane quartic these give distinct bitangents, and on a smooth hyperelliptic curve they give distinct chords of the canonical conic. Their wedge is a nonzero section of $\Omega ^{1}(4)$. Since $H^0(\Omega^1(1))=0$, the wedge cannot vanish along a component of degree at least three. On such a component the two vector fields therefore give an open orbit of the identity component of its projective stabilizer, a rational linear algebraic group. Thus every high surface has unirational normalization, since a plane and an integral quadric are rational.

\subsection{Fixed fourfold and restriction of the second system}
Let $Y$ be the component fixed by $S$ over one high divisor. Over a general point the fixed locus in the fibre is its singular abelian surface $B_{0}$, and $R/S$ acts on $B_{0}$ by sixteen distinct translations. The primitive rigidified line $\theta$ restricts to a polarization of Euler characteristic four on $B_{0}$.

At a node this follows directly from torus rank one. Here $S$ is the toric order-two subgroup, acting by sign on the ruling, with the two endpoints identified in the singular stratum. Its rank-four stratum polarization has Euler characteristic $d/2=4$. The toric intersection of $R$ is exactly $S$ by the divisibility of the primitive toric direction. At III use the degree-two étale cover of Section~\ref{sec:heights} with central fibre $C_{\mathrm{III}}\times B_{1}$. The lattice upstairs is $E\oplus F$ with $F$ the fixed orthogonal lattice, and $\Lambda$ adds a glue vector $x+\delta$ with $x=v/2$ modulo $E$ and $\delta$ a nonzero two-torsion translation on $B_{1}$. The torsion $S$ is represented by $x$ on the moving elliptic lattice. As proved in Subsection~\ref{sec:heights-sub2}, the deck action translates the central abelian factor by $\delta$ and interchanges the two rational components. Subtracting the extended fixed-period translation by $\delta$ gives the action of $x$. It still exchanges the two components and acts trivially on $B_{1}$, hence fixes the singular stratum pointwise. The quotient has singular stratum $B_{0}=B_{1}/\langle \delta \rangle$ and this is exactly its $S$-fixed locus. For the translation action one can see the kernel directly from the lattice. Project $r\in R$ to the fixed rational lattice modulo $F+\ZZ \delta$. Its specialization on the singular stratum is this translation. Indeed after choosing a lift and subtracting the fixed component, its moving part is a multiple of $x$ modulo $E$ by invariance of $r$. In fact for its moving projection $r_{E}$ we have $(T-1)r_{E}\in \Lambda \cap E_{\QQ }=E$, hence $r_{E}\in E^{+}=(T-1)^{-1}E$. If the projection is zero, subtract a glue vector and an integral fixed vector to represent $r$ entirely in $E^{+}$, leaving only $S$ modulo $E$. The stratum Euler characteristic is $8/2=4$, using Section~\ref{sec:heights} on $B_{1}$ and this quotient.

In both cases the sixteen translations preserve the line. Thus its kernel is the full $B_{0}[2]$, and the polarization is twice a principal one. These descriptions apply over conjugate meridians as well. These are all four-dimensional fixed components. Indeed, such a component is symplectic, hence has image of dimension at least two by isotropy of the fibres, and over a low node the toric intersection with $K$ is trivial. In particular $Y$ is invariant under $R$, and the Stein base of the restricted fibration on $Y$ is the normalization of the high surface.

Put $\ell=f^*\cO_B(1)$ and $E_0=f_*\theta$. It is locally free with base change by relative vanishing and duality, since $\theta$ is relatively ample and the map is flat and Gorenstein. More explicitly relative vanishing for $\theta$ gives a single sheaf in degree zero, and its derived dual is the derived image of $-\theta$ twisted by the relative dualizing line and shifted by three, with no positive cohomology. This gives local freeness and the base change assertion. The theta commutator on $R$ has radical $S$, so the irreducible representations of the theta group of central weight one are indexed, after choosing a splitting over $S$, by its two characters. They have dimension $\sqrt{|R/S|}=4$. Indeed the global lifts exist since translations fix Pic, and their commutator is the primitive polarization pairing on smooth fibres. A nonidentity translation acts without fixed points on a smooth fibre. By holomorphic Lefschetz its trace on theta functions is zero, since the higher cohomology of an ample line on a smooth abelian fibre vanishes. Hence each $S$-eigenbundle has rank four. The corresponding multiplicity spaces form line bundles on $B$, by applying the projectors of the finite theta group. The degree-24 height gives $q(\theta )=2$ in normalized coordinates, so
\displaybox{\chi(E_0(t))=\binom{2t+6}3.}
Write $E_0\simeq\cO_B(a_1)^{\oplus4}\oplus\cO_B(a_2)^{\oplus4}$, with $a_1\le a_2$. Using $\chi(E_0(t))=4\sum_{i=1}^2\binom{t+a_i+3}{3}$ and comparing the coefficients of $t^2$ and $t$ gives $a_1+a_2=a_1^2+a_2^2=1$. Thus $(a_1,a_2)=(0,1)$. For $D=\theta-\ell$ we obtain
\displaybox{q(D)=2-2=0,\qquad h^0(X,D)=4,\qquad h^0(X,D-\ell)=0.}
The four sections restrict to independent sections on the general fibre by base change. If $D$ had a horizontal fixed divisor, its restriction and the moving part would both be positive integral multiples of the primitive class $\lambda$, whereas $D|_A=\lambda$ numerically. Indeed, both classes lie on this ray by the rank-one restriction theorem. There is no vertical fixed divisor since fibres over generic divisors are irreducible and reduced, $f$ is equidimensional, and $h^0(X,D-\ell)=0$. Thus $D$ is movable.

The four sections restrict to the full system $H^{0}(B_{0},\theta )$ at the high stratum. The values in $H^{0}(f^{-1}(b),\theta )$ span the $\cO(1)$-character summand of $E_{0}$ at $b$. This subspace vanishes at the original section since $\theta$ is trivial there and $D$ restricts to $\cO_B(-1)$. In both models the restriction to $B_{0}$ is surjective and its kernel has some member nonzero at that section. For a node normalize the fibre to the bundle of projective lines over $B_{0}$. Its $\theta$ has ruling degree two and splits on pushdown as three degree-zero twists of the same $(2,2)$ polarization. The two extreme coefficients prescribe boundary values, subject after gluing only to equality under the gluing translation. This gives surjectivity. The middle coefficient is free and its line is base point free on $B_{0}$, proving the kernel assertion.

For III the pulled-back $\theta$ on the central fibre of the cover is an exterior product of a multidegree-(1,1) line on $C_{\mathrm{III}}$ with a line on $B_{1}$. Indeed $\Pic^{0}(C_{\mathrm{III}})$ is additive so there is no cross term (a morphism from an abelian variety to the additive group is constant). On the Kodaira curve evaluation at the doubled intersection point is an isomorphism from the two-dimensional space of sections. A section of $\cO(1)$ on either component is determined by that length-two evaluation. Its kernel under further evaluation at the reduced point is a line generated by a section nonzero on the entire smooth locus. Evaluation at the reduced point after tensoring on $B_{1}$ remains surjective upon taking deck invariants, and the invariant kernel identifies with the sections of a descended line on $B_{0}$ differing by at most the covering character from the stratum line. This is again a base point free $(2,2)$ polarization. Since $R$ acts on the target and $S$ acts by a scalar there, the kernel in both cases is precisely one of the two irreducible rank-four summands. Its member nonvanishing at the section identifies it as the $\cO$-character summand in the notation $\cO^{4}\oplus \cO(1)^{4}$. This proves the assertion.

\subsection{Classification of \texorpdfstring{$Y$}{Y} and contradiction}
The normalization of the surface $f(Y)$ is unirational. Every morphism from it to an abelian variety is constant. Thus Lemma~\ref{lem:stein-fixed-six} excludes a torus factor on a finite étale cover of $Y$. The same lemma and its proof leave the product of two K3 surfaces and the irreducible holomorphic symplectic case.

The K3 product is excluded by Proposition~\ref{prop:fixed-product-six}. Indeed $R$ contains an element of order four by the square map above, and every irreducible holomorphic symplectic fixed fourfold is of $\mathrm{K3}^{[2]}$-type by Corollary~\ref{cor:fixed-type-six}, since $d=8$ and all the stratum degrees are powers of two.

Finally suppose $Y$ is IHS. The generic principally polarized surface underlying $(B_{0},\theta )$ is indecomposable. Otherwise its two elliptic factors cannot be exchanged by monodromy since the full two-torsion is labelled by $R/S$. Their two independent divisor classes on the fibre would extend cohomologically by global invariant cycles. This contradicts the rank-one restriction of $H^{2}$ for an IHS Lagrangian fibration. In particular $|D|$ on each general $B_{0}$ maps it onto a Kummer quartic surface.

To see that the image of $Y$ is just one such surface, use \cite[Theorem~1.2]{MZ13}, for the effective movable divisor $D$. By that theorem and its proof one obtains a smooth projective IHS model $X'$ on which $D'$ is nef, via small $D$-flops. At each step the exceptional locus has codimension at least two. Every component of codimension two is uniruled by the contraction theorem, whereas $K_Y\simeq\cO_Y$. Thus the strict transform $Y'$ is birational to $Y$. At every step the same reasoning applies to the preceding transform, which remains non-uniruled by birationality. The conjugate of the generator of $S$ acts trivially on $H^2(X',\ZZ)$ by the identification of second cohomology under the flops. It preserves an ample linear system, hence is regular. On the common open set its fixed component has dimension four. Its closure $Y'$ is consequently a smooth symplectic component of the fixed locus. By local Torelli the involution acts trivially on the Kuranishi space. Its relative fixed locus is smooth over that space, by equivariant local coordinates for the finite group, so $[Y']$ remains Hodge under every small deformation. Generalized Fujiki therefore gives
\displaybox{\int_{Y'}(D')^3H=C\,q(D')q(D',H)=0}
for a constant $C$ and any ample $H$ on $X'$. The nef restriction $D'|Y'$ thus has numerical dimension at most two. Indeed, $\kappa(Y',D'|_{Y'})\le\nu(Y',D'|_{Y'})\le2$. The rational maps on $Y$ and $Y'$ defined by the restricted global sections agree on their common dense open. The image contains the preceding Kummer quartic and is irreducible, so equals that surface. Composing with the inverse of the minimal resolution yields a dominant rational map $Y\dashrightarrow Z$ to a K3 surface. If $0\ne\omega\in H^0(Z,\Omega_Z^2)$, its pullback extends across codimension two, is nonzero by generic smoothness and squares to zero. This contradicts $H^0(Y,\Omega_Y^2)=\CC\sigma_Y$ and $\sigma_Y^2\ne0$.

\section{\texorpdfstring{Odd theta pencils for type $(1,2,4)$}{Odd theta pencils for type (1,2,4)}}\label{sec:pencil124}

We exclude $(n_0,n_1)=(12,12)$ by computing the intersection of two divisors in a pencil of odd theta functions.

Here $M=2,\ n_0=n_1=12$, so $h=3$. With the notation of Section~\ref{sec:124_16}, the line bundle $\theta$ satisfies $q(\theta)=3,\ q(\theta,\ell)=1$. By \eqref{eq:124M4-1} of Section~\ref{sec:124M4}, all weight-two entries have nonzero middle projection modulo two and no fibre has type II. Let $G=2K$ and $P=A/G$.
\subsection{Numerical splitting of the four pencils}
The translation-invariant Picard-class argument, relative vanishing and duality as in Section~\ref{sec:124_16} give a vector bundle $F=f_*\theta$ of rank eight, compatible with base change. The theta commutator is trivial on $G$, and a splitting into order-two lifts can be chosen over the whole base (the lifts as automorphisms of the line exist by Picard invariance and scalars are constant). The four eigensheaves $F_{i}$ have rank two. On $P$ they are the four symmetric primitive descents of $\theta$. By Subsection~\ref{sec:arithmetic-sub1}, the refinement of $\theta$ is the pullback of the unique odd refinement on the nondegenerate quotient of $\Lambda/2\Lambda$. On the four descents to $P$ the quadratic refinement on $U$ remains odd and the one on $W$ takes all four values. This follows in an elementary-divisor basis from halving the two generators of the last block. The four possible signs on the halves give the four refinements on that plane. Inversion is therefore even on the one rank-two summand $F_{0}$ with odd refinement on $W$ and odd on each remaining $F_{i}$. For instance the signs follow by summing the refinements over $P[2]$ in holomorphic Lefschetz, or by descent to a principal quotient through any order-two subgroup in $K(P)$.

For the odd summands, first gradients at zero have generic rank two. Indeed descend the pencil to two different odd principal theta translates along any order-two subgroup of $K(P)$. Their gradients give distinct bitangents in the nonhyperelliptic case and distinct chords through pairs of Weierstrass images on a smooth conic in the hyperelliptic case. The descending ppav is simple, so one of these cases applies. Thus $\det F_i$ injects into $\wedge ^{2}T_{B}=\Omega ^{1}_{B}(4)$, and $c_{1}(F_{i})\le 2$. For $F_{0}$, evaluation has rank one generically, with a line kernel injecting by its quadratic term in $\Sym^2T_B$. The rank and nonvanishing are shown in Section~\ref{sec:124jets}. The kernel is saturated and reflexive, since it is the kernel of a map from a vector bundle to a torsion-free sheaf. It is therefore a line bundle. The second jet is well defined on it because the sections are even and vanish at the origin. The Euler sequence gives $H^0(\Sym^2T_B(-3))=0$, so the kernel has degree at most two. The evaluation image is a subsheaf of $\cO_B$, whence $c_1(F_0)\le2$. Here Chern classes in degree two are identified with their coefficients in the hyperplane class.

Riemann--Roch gives $\chi(F(t))=\binom{2t+7}{3}$. Write $H=c_1(\cO_B(1))$. Comparing the coefficients of $t^2,t$ with the degree-three part of $\operatorname{ch}(F)e^{tH}(1+2H+\tfrac{11}6H^2+H^3)$ gives $\operatorname{ch}(F)=8+8H+5H^2+\operatorname{ch}_3(F)$. Thus $c_1(F_i)=2H$ for $0\le i\le3$, and the image of $F_0\to\cO_B$ has no divisorial zero. Each odd $F_{i}$ is slope semistable since a rank-one destabilizer would give a section of $T_{B}(-2)$. By the Bogomolov inequality, $\operatorname{ch}_2(F_i)\cdot H\le c_1(F_i)^2\cdot H/4=1$ for $i>0$. We have $0\to\cO_B(2)\to F_0\to\mathcal I_Z\to0$ with $\operatorname{codim}Z\ge2$, so $\operatorname{ch}_2(F_0)\cdot H=2-\deg[Z]_2\le2$, where $[Z]_2$ is the cycle of codimension two. Since $5=2+3$, equality holds throughout. The scheme $Z$ is the zero locus of the corresponding section of $F_0^\vee$. Since its cycle of codimension two is zero, any nonempty component would have codimension at least three, impossible for an ideal locally generated by two elements. Thus $F_0\simeq\cO_B\oplus\cO_B(2)$ since $H^1(B,\cO_B(2))=0$. For each odd summand the wedge of gradients is a skew form in $H^{0}(\Omega ^{1}_{B}(2))$. If nondegenerate, the kernel of $T_{B}\to\cO_B(2)$ is a rank-two bundle with first coefficient 2 and second Chern character zero. The injection of $F_{i}$ into this kernel has determinant a nonzero constant, impossible since $\operatorname{ch}_{2}(F_{i})=H^2$. Hence the skew form has rank two. In coordinates with form $x_0\,dx_1-x_1\,dx_0$, its kernel on $\cO_B(1)^{\oplus4}$ is generated in the first two coordinates by $(x_0,x_1)$ and in the last two by $\cO_B(1)^{\oplus2}$. Dividing by the Euler subbundle gives kernel $\cO_B(1)^{\oplus2}$ on $T_B$. Once again the determinant is a nonzero constant, so $F_{i}=\cO_B(1)^{\oplus2}$. Its two gradients have generic rank two off a line. In particular the two global sections of each odd $F_{i}(-1)$ remain independent as sections on every fibre by base change. This prevents any common vertical divisor in their global intersection. Indeed such a divisor would dominate a base divisor by equidimensionality and contain the whole integral fibre over its general point. Then both specialized sections would be zero by reducedness, contrary to base change.

At the geometric generic point $P$ is a simple polarized threefold of type $(1,1,2)$. Use the inverse Prym description at the beginning of Section~\ref{sec:bielliptic}. We include its hyperelliptic boundary case. Over the generic fibre the intersection of two generating sections of any one odd pencil is proper. This follows from simplicity, or from the description below.

\subsection{Base locus of a type \texorpdfstring{$(1,1,2)$}{(1,1,2)} pencil}
For a smooth double cover $\rho :D\to E$ of genus four to an elliptic curve write $\rho _{*}\cO_{D}=\cO_{E}\oplus N^{-1}$, $\deg N=3$, and let $P$ be its Prym with polarization $\Xi$ of type $(1,1,2)$. Work in the torsor $P_{N}\subset\Pic^3(D)$ of bundles with norm $N$. All translates of the theta divisor by $\rho^*\Pic^0(E)$ restrict to members of the same pencil on $P_{N}$ because the elliptic subvariety is complementary to $P$ under the principal polarization. Their sections span it. They do not all vanish identically since the addition isogeny is surjective, and their span is stable under the theta group of $\rho^*E[2]=K(\Xi )$, whose two-space of sections is irreducible.

The common zero locus consists of the bundles $L$ with $h^{0}(E,\rho _{*}L\otimes y)>0$ for all $y\in\Pic^0(E)$. Since $\rho _{*}L$ has rank two and degree zero this is equivalent to instability. Indeed in the semistable case any nonzero section after twisting defines a line subobject of degree zero, restricted to the finitely many Jordan--Hölder factors. A destabilizing line gives sections after every degree-zero twist. By adjunction and $\deg L=3$ the destabilizing line must have degree one. Thus for some $R_0\in\Pic^1 E$ and $p\in D$ one has
\displaybox{L=\rho^*R_0\otimes\cO_D(p),\qquad R_0^{\otimes2}=N(-\rho(p)).}
This parametrizes an étale degree-four cover $Z\to D$. Under $P\to P^{\vee }=J_{D}/\rho^*E$ its image is the Abel--Prym curve $a(D)$, up to translation. To see that $a$ is an embedding, first observe that an identity $\cO(p-q)=\rho^*\eta$ implies $p+\iota q\sim q+\iota p$, where $\iota$ is the deck involution. If $D$ were hyperelliptic, its two degree-two maps onto curves of genera zero and one would give a birational map to a curve in their product, since they have degree two and do not factor through one another. The Castelnuovo--Severi bound would give $g(D)\le2\cdot0+2\cdot1+(2-1)^2=3$, contrary to $g(D)=4$. Thus distinct $p,q$ would have to be two branch points, which is impossible by the distinct linearization signs of $\cO(p-q)$ at these points and at other ramification points. The differential of $a$ is nonzero because the anti-invariant canonical system comes from the base point free $|N|$. The four possible roots $R_{0}$ give distinct $L$ since $\rho^*$ is injective. It follows that $Z$ is a smooth embedded curve (connectedness is not needed).

This is also the scheme-theoretic pencil intersection. For the dual primitive $\Xi ^{\vee }$ one has $\lambda_\Xi^*\Xi^\vee=2\Xi$. The pullback of $\Xi ^{\vee }$ along $J_{D}\to P^{\vee }$ corresponds under the principal identification to $1-\iota$. Indeed this operator vanishes on the elliptic factor and acts as twice the identity on $P$. Its degree on the Abel curve is its Hodge trace, six. For the trace calculation, the Abel curve in $J_D$ has class $\Theta_D^3/3!$. Hence the degree is the coefficient of $t$ in $\det(1+t(1-\iota))$ on the tangent space, by the polarization degree formula. The eigenvalues of $1-\iota$ are $0,2,2,2$. Thus $\Xi \cdot Z=4\cdot 6/2=12=\Xi ^{3}$. The two sections form a regular sequence, since the support just found has codimension two in the smooth threefold. The intersection is therefore Cohen--Macaulay with no embedded components. The degree equality forces multiplicity one on every component, proving equality of schemes.

For a symmetric odd translate of $\Xi$ on a group $P$ with zero as base point, the corresponding Abel--Prym curve is centered at a ramification point. With any initial choice of ramification origin, $a(\iota p)=-a(p)$. Indeed inversion on $P$ descends to inversion on $P^\vee$ and preserves the image of the base curve. Changing its translation changes this to an affine inversion. To justify the possible translation, any affine inversion preserving $a(D)$ gives an involution on $D$ acting as minus on the three-dimensional anti space, and hence is the deck involution. Indeed compose with $\iota$ to get a translation preserving $a(D)$. Any such translation induces an automorphism acting identically on its anti-invariant canonical system, hence over $E$ by the embedding $|N|$. The deck transformation acts by minus, so only the identity is possible. Therefore the origin lying on the curve corresponds to a fixed point of $\iota$.

The pencil on a smooth fibre $A$ is the pullback along $A\to P$ of the indicated translated pencil. Its common zero set is exactly the preimage of this Abel--Prym curve through $A\to P\to P^{\vee }$.

\subsection{Vanishing of the symplectic square on a horizontal component}
Shrink the smooth base to a simply connected analytic open on which the family of covers is defined, and write $\rho_{D/B}$ for the family of curves $D$ there. The symplectic form descends under every fibrewise isogeny over this open. Indeed a translation preserves its pairing of a vertical vector with a lift of a base vector, since this pairing is a translation-invariant differential on each abelian fibre. The difference of the forms thus comes from the base, by properness and connectedness of the fibres. For a torsion translation, iteration gives a positive multiple of this difference equal to zero. The distinguished origin is Lagrangian. Inversion takes the form to its negative (check the mixed terms and then restrict to the zero section for the basic term). Thus on the family of Abel--Prym curves its pullback $\alpha$ is anti-invariant. In particular $\alpha ^{2}$ gives an invariant section of $K_{B}\otimes \rho _{D/B,*}\omega _{D/B}$, hence fibrewise a multiple of the elliptic differential pulled back from $E$.

At the distinguished branch section with relative parameter $z$, the involution acts as $-z$. Since the section maps to zero one has locally
$\alpha=dz\wedge\beta+z\,d_B\beta+O(z^2)$.
Here $\beta$ is the cotangent direction on $B$ of the vertical tangent to the Abel curve, by the symplectic identification. It is the common annihilator of the first gradients of the two pencil sections at zero by smoothness of the base curve. Those gradients are the two sections of $T_{B}(-1)$ supplied by the pencil splitting. They are images of fixed vectors in the four-space defining $B$, by Euler. Choose coordinates with these vectors $e_2,e_3$. Their annihilator is generated by $x_0\,dx_1-x_1\,dx_0$. Thus $\beta\wedge d_B\beta=0$, and $\alpha^2=2z\,dz\wedge\beta\wedge d_B\beta+O(z^2)=O(z^2)$. A nonzero differential from $E$ has exactly a simple zero at that ramification point after pullback. It follows that $\alpha ^{2}$ is identically zero. Pullback along the isogeny gives the same vanishing on all horizontal components.

In the boundary type $(1,1,2)$ alternative $P\to J(C)$ with $C$ hyperelliptic and character a Weierstrass difference $p-q$, the pencil base is the inverse image of $(C+p)\cup (C+q)$ in the Jacobian, up to translation. Inversion preserves the base locus of the symmetric pencil. The gradient rank makes zero a smooth point of the intersection, so inversion preserves the unique component through zero and hence also the other component. Any affine inversion preserving an Abel curve induces the hyperelliptic involution by action on differentials, so the origin corresponds to a Weierstrass point. The other component differs by $p-q$ of order two. The invariant differential space of $C$ is zero and again $\alpha ^{2}$ vanishes.

\subsection{The vertical integral}
Choose a basis of one of the odd pencils. Its sections intersect properly by the preceding argument and base change. The intersection class is $(\theta-\ell)^2$. Since $q(\ell)=0,\ q(\theta)=3,\ q(\theta,\ell)=1$, the polarized Fujiki relation gives
\displaybox{\int_X(\theta-\ell)^2\sigma^2\overline\sigma^{\,2}
=\frac{q(\theta-\ell)}{q(\theta,\ell)}\int_X\theta\ell\sigma^2\overline\sigma^{\,2}
=\int_X\theta\ell\sigma^2\overline\sigma^{\,2}>0.} On a four-dimensional component over a curve or point the vertical tangent has dimension at least three at a general smooth point. It is isotropic, so a four-form obtained by squaring the symplectic form vanishes there. A component over a divisor inside the smooth locus is excluded as follows. If a symmetric pencil of type $(1,1,2)$ acquires a fixed divisor, there is a principal factor. To see this, split the polarization into the fixed effective class and the moving one. Both are nef on an abelian variety. A big moving part would already consume the full positive top self-intersection by $h^{0}\ge 2$, so it descends to a proper quotient.

Let $\pi :P\to Q$ be the connected quotient for the moving line, which descends to an ample line $L_{Q}$ with $\chi (L_{Q})=2$. Let $L_{\mathrm{fix}}$ denote the fixed part of the pencil. Its restriction to the kernel $K_0$ is ample. In the expansion of the ample top intersection divided by 3!, the term containing $\dim$ $Q$ powers of the moving part already contributes $2\chi(L_{\mathrm{fix}}|_{K_0})\ge2$. Equality forces $\chi(L_{\mathrm{fix}}|_{K_0})=1$ and all remaining terms zero. A principally polarized subvariety splits off as a polarized direct factor. This splitting depends on the polarization class and hence applies to all four descents, which differ by degree-zero twists. The summand $F_0\to\cO_B$ is surjective everywhere by the splitting calculation, so on this factor the even pencil has nonzero evaluation, so its principal factor has even refinement. If the principal factor of an odd pencil were odd, the two gradients would be proportional. Hence all four refinements are even there. Their differences from the even one run through the two symplectic $W$ directions. Here all projections are on $P[2]/K(P)$ at a general point of the divisor, where the odd gradients retain full rank. Let $q$ be the even refinement and $p$ the orthogonal projection onto the nondegenerate plane or space of the principal factor. The parity formula for the three translates by $w\in W\setminus\{0\}$ gives $q(pw)=0$. Therefore $\langle pw,pw'\rangle=0$ for all $w,w'\in W$. The complementary projection $1-p$ is symplectic on $W$, and $q((1-p)w)=q(w)$. The complementary abelian variety has dimension at most two and one elementary divisor two. Its nondegenerate quotient modulo two therefore has dimension at most two. The symplectic image of $W$ exhausts that quotient and has odd refinement. Since the principal factor has even refinement, additivity of the Arf invariant contradicts the even parity of the full pencil. This uses the fixed-pencil parity identification with $q_{U}$ odd and the four choices on $W$.

Over a singular divisor use the normalization of the family of rulings after a finite local cover. Its relative rational curves are the ruling lines at a node, or the rational components of the Kodaira curve on the cover at III/2. Their tangent is killed by the restriction of the two-form. Indeed, on the smooth covering family over an open of the parameter space of rulings, contraction in the relative tangent direction gives a section of $\Omega^1_{\rm rel}\otimes p^*\Omega^1_{\rm par}$, where $p$ denotes the projection to the parameters. This bundle restricts to a sum of copies of $\cO_{\PP^1}(-2)$ on every ruling. Thus a four-dimensional component whose projection to the space of rulings has rank at most three has a tangent direction in the kernel of the restricted form, and its symplectic square vanishes. Any component over the divisor with nonzero integral must dominate the four-dimensional space of rulings. This includes a possible contribution on a double section, using either branch locally. We exclude a common zero over a generic ruling in both cases.

The group $G=2K$ of order four acts freely on every generic divisorial fibre under consideration. At a low node the toric stabilizer in $K$ is trivial. At a high node it is generated by $v/2$, whose middle projection is nonzero by $B_0=0$, whereas $G$ has zero middle projection. At a III/2 point an element fixing the singular abelian stratum is generated by the middle vector divided by two, as in Section~\ref{sec:124_16}, and does not lie in $G$. Thus again the action on the stratum is free.

At a high node the ruling degree is two. On the normalization a section of $\theta$ has coefficients of degrees 0,1,2 in the ruling coordinate with endpoint coefficients identified by gluing. The endpoint and middle coefficient spaces each have dimension four by Riemann--Roch on the abelian surface (the induced lines differ only by translations). Each space carries the regular representation up to character twist by holomorphic Lefschetz and freeness of nonidentity translations. The endpoint evaluation sequence splits as a sequence of $G$-modules by averaging. For each character the middle coefficient may therefore be removed from a lift of the endpoint term. A basis on the general ruling is then $u+u'x^{2}$ and $vx$, with $u,u',v$ nonzero at its generic base point. These have no common root, including the endpoints.

At III/2 use the étale cover with central curve of multidegree $(1,1)$. The restriction of the two-dimensional space of curve sections to either rational component is an isomorphism, by evaluation on the doubled intersection. The deck involution exchanges components, and acts on that two-space with two different eigencharacters (value and first jet on the double point). Indeed the deck transformation preserves the restriction of a generator of the relative dualizing sheaf by étale pullback, and acts by translation on the abelian part. Its action on the curve therefore preserves the dualizing generator. At the tacnode $y^{2}=x^{4}$ the two branches carry opposite forms $\pm dx/(2x^{2})$. If the common tangent multiplier is $s$, exchange of the branches acts on the leading coefficient by $-1/s$, so $s=-1$. This gives the required opposite jet eigencharacters. The two deck eigenspaces for the abelian factor descend to lines on the quotient abelian surface, differing by the cover character, each of polarization degree four. On their sections $G$ acts regularly up to twist, since all its nonidentity elements translate freely. Therefore on either general ruling each odd pencil restricts to the two independent eigenvectors of the curve system with nonzero coefficients. To see this without choosing a splitting of the lifted $G$-action, take lifts in the connected group on the cover. These lifts can be taken in the identity component. Indeed the connected group acts through its connected finite covering obtained by lifting paths of automorphisms from the identity to the étale cover. Its kernel is contained in the finite deck group, so a lift of a torsion point is torsion. On the product each lifted automorphism in this component acts on the abelian factor by translation. Its action on the Kodaira curve is independent of the abelian coordinate since the connected automorphism group of the curve is affine, as seen on the two normalized components with their attaching points. The smooth group at this place is an extension of an abelian variety by the additive group. Thus the connected lifted group has no multiplicative character, and its image on each normalized component fixing the attachment consists of additive translations. A finite-order lift acts trivially on these components. Choose linearizations on the two eigenspaces via the given linearization downstairs. Both coefficient representations then have trace zero for nonidentity elements of $G$. There is no common zero on either component, including its singular point.

It remains to treat a low node. Pass to the quotient by $G$. In its normalization we have a bundle of projective lines over the abelian surface $B_{0}$, the quotient of the original singular stratum by the free translations $G$. The two boundary sections are glued by a translation $\tau$. The smooth group is a multiplicative extension of $B_{0}$ by a torus of rank one. Each of the four descended polarizations restricts to degree one on a ruling and on the singular stratum to a line $N$ of degree two (Euler characteristic two, type (1,2)). The four $N$ are distinct because the quotient of singular strata is an étale $G$-isogeny and their differences are its four character lines. Inversion fixes the origin and acts by inversion on the smooth group.

The space of sections of a descent is identified with $H^{0}(B_{0},N)$ by evaluation at the first endpoint. The second coefficient is obtained by translation by $\tau$ and the gluing isomorphism, since restriction of a degree-one polynomial to its two endpoints is an isomorphism. A common zero on a generic ruling for the two members of the pencil implies that the rational ratio of the two sections of $N$ is invariant by $\tau$. This statement is unchanged under the finite quotient since the action on the ruling bases is free.

If the pencil $|N|$ has no fixed divisor, invariance of the ratio implies $\tau =0$. Indeed each divisor of the pencil is preserved (the polar and zero divisors of a ratio have no common components), so $\tau$ belongs to $K(N)$ and acts projectively trivially. The theta commutator on $K(N)$ is nondegenerate. If $|N|$ has a fixed divisor then $B_{0}$ is a polarized product of two elliptic curves of degrees one and two, by the moving-quotient argument above. The ratio on the moving degree-two elliptic factor again has no translation stabilizer. Thus the projection of $\tau$ to that factor is zero.

In the latter case the whole compactified multiplicative extension splits off the moving elliptic factor, with an exterior product polarization. For this, the extension line in $\Pic^{0}(B_{0})$ is the difference between the two endpoint lines up to sign, by the projective bundle formula, and consequently is trivial on the moving elliptic factor. The gluing translation has zero projection there. Any scalar gluing discrepancy in the polarization is constant on that elliptic curve and is absorbed in the remaining factor. Inversion also splits, since a group map from an abelian variety to the multiplicative group is trivial. The pencil consists of the sections on the degree-two elliptic factor times one section on the rest. Since inversion acts by a scalar on the entire pencil, it acts by a scalar on the degree-two factor, necessarily plus for the linearization normalized at the origin because that system is base point free. For an odd pencil the other factor must vanish at zero. Both gradients are proportional, a contradiction.

Finally if $\tau =0$, the same splitting argument gives the product of the nodal curve and $B_{0}$. All four lines are exterior products, and the four abelian factors differ by the distinct character lines. For each odd pencil the unique section on the nodal factor must be nonzero at its smooth origin, since otherwise the two gradients would be proportional. Therefore each of the three corresponding abelian lines has its full two-space of sections odd under inversion normalized at zero. This is impossible. On an abelian surface with a fixed polarization of type $(1,2)$ exactly one symmetric line has all sections odd. Indeed, by holomorphic Lefschetz the trace equals one fourth of the sum of the signs of its quadratic refinement on the sixteen two-torsion points. Trace $-2$ requires the refinement to vanish on the radical and to be the unique odd refinement of the quotient plane. Symmetric lines with the specified Chern class have distinct refinements.

Thus $\sigma^2$ vanishes generically on every irreducible component of the intersection. Integrating on resolutions and summing with the scheme multiplicities gives
\[
 \int_X(\theta-\ell)^2\sigma^2\overline\sigma^{\,2}=0 ,
\]
contrary to the positive integral above.

\section{\texorpdfstring{Type $(1,2,16)$ with maximal weight two or four}{Type (1,2,16) with maximal weight two or four}}\label{sec:1216small}

We exclude $(1,2,16)$ for $M\in\{2,4\}$ by the integral evaluation pairing and the vanishing orders on principal quotients.

We work in the model of Proposition~\ref{prop:rank2}. We use the reciprocal sum and height, section inequality, integral parabolic lattice, Radon evaluation formula, fixed-fourfold results and local Hodge estimates of the general argument. Plane components are allowed at every weight. Here
\displaybox{\Lambda=U\oplus V\oplus W,\qquad
 \lambda=J\oplus2J\oplus16J,\qquad d=32,\quad T=12,\quad 48\Delta=32.}
Each letter in the decomposition denotes a rank-two lattice, and $J$ is the standard alternating form. The invariant translations form $R=S^\perp$ of order $k$ in $K=\Lambda^\vee/\Lambda$. The subgroup $S$ is generated by the transported classes $v/g$ for the formal entries $v$ of weight $g$. Denote by $n_j$ the count at weight $2^j$, including degrees of the underlying primes. A node contributes one entry, II contributes two of the same weight, and III contributes two of successive weights $g,2g$. The latter vectors are $e,v=(M_{\mathrm{loc}}-1)e$ with $|\lambda(e,v)|=2g$.

By Lemma~\ref{lem:stein-fixed-six}, if a finite étale cover of a fixed fourfold $Y$ has a torus factor, then $\deg f(Y)\ge4$.

We use this bound with Corollary~\ref{cor:fixed-type-six} and Section~\ref{sec:fixed4}. A translation group containing an element of order four rules out a product of two K3 surfaces fixed by an involution. An irreducible holomorphic symplectic fixed fourfold in the binary cases requires the two elementary divisors on its general abelian stratum to be equal. A nodal stratum for $v$ has lattice $v^\perp/\ZZ v$ and polarization degree $d/g$. At III with upper vector $v$ the projected stratum has degree $d/(2g)$, and $v/2$, when fixed, acts trivially there.

By Section~\ref{sec:allplanes}, there is a nonlinear discriminant component. Thus the variable rational summand $\mathcal W$ of the parabolic lattice $L$ is nonzero. By Subsection~\ref{sec:radon-sub8}, its dimension $w$ satisfies $w=N-10-r\ge2$, $N\ge r+12\ge16$.

\subsection{Numerical list}
Here $b=\mu=1$ by the invariant quadratic refinement on the lowest grade. The Riemann--Roch polynomial is $4\binom{q+3}{3}$, and $q(\theta)=h=H/12$. If $q(\theta)$ has negative valuation at two or three, all three numerator factors in $4\binom{q(\theta)+3}{3}$ have that valuation. The index would have valuation $v_p(4/6)+3v_p(q(\theta))<0$, which is impossible. Hence $12\mid H$. The section bound at $r=4$ and $k\ge |MK|$ gives $H\le24$ for $M=2$ and $H\le48$ for $M=4$. The lowest grade has $n_0\ge4$ even by the image bound and the permutation sign. Substituting in
\displaybox{n_0+n_1/2+n_2/4=12,\qquad H=n_0+2n_1+4n_2,\qquad N\ge16}
gives the full list. Indeed elimination gives $n_2=(H-48+3n_0)/3$ and $n_1=24-2n_0-n_2/2$, so only the even values $4\le n_0\le10$ need be tested.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lll@{}}\toprule
$M$ & $H$ & $(n_0,n_1,n_2)$ \\ \midrule
2 & 24 & $(8,8,0)$ \\
4 & 36 & $(6,11,2),(8,6,4),(10,1,6)$ \\
4 & 48 & $(4,14,4),(6,9,6),(8,4,8)$ \\
\bottomrule\end{tabular}\end{adjustbox}}

\subsection{Maximal weight two}
The section inequality gives $k\le128$, and $2K\subset R$ gives $k\ge64$. Since $k\mid2^{10}$, we have $k=64$ or $128$. Suppose first that $k=128$. Then $S\subset K[2]$ has order eight.

If the pairing on $S$ is nontrivial, $S$ projects surjectively onto $K_V$ since the two-torsion of $K_W$ is isotropic. The projection of $R$ to $K_W$ is then injective. Its image contains $2K_W$ of order 64 and has size 128. Some element of $R$ with primitive projection therefore has commutator of order eight against an element of $2K_W$ on $\theta+\ell$. The commutator therefore permutes the character spaces of either cyclic lift in orbits of length eight on each cohomology group. The index is divisible by eight. But $q(\theta+\ell)=4$ and $\chi(\theta+\ell)=4\binom73=140$, a contradiction.

If the pairing on $S$ is trivial, every highest $v/2$ is fixed. High II is impossible since its two classes would pair nontrivially. Each remaining high prime gives one constant class and there must be at least three such primes to generate $S$. The stratum has degree sixteen and never type $(4,4)$. For a node with odd $V$ projection, correct a basis of $U$ by $V$ vectors over $\ZZ_2$ to lie in $v^\perp$, retaining the odd pairing. For an even $V$ projection the $U$ component of $v$ is twice a primitive vector and one can correct a basis of $V$ by even $U$ vectors, retaining a pairing of valuation one. At III of weights $1,2$, project orthogonally off $e,v$. If $v_V$ is even the correction to the pairing of a $V$ basis is divisible by four. Otherwise one can pair an element of $U$ meeting $e$ oddly with an element of $V$ meeting $v$ to twice a unit. The projected pairing is odd since the correction divides their cross determinant by two. Thus the fixed-fourfold tests and the order-four elements of $2K$ force each such prime to have degree at least four, impossible with $n_1=8$.

For $k=64$ one has $R=2K_W,\ S=K[2]$, and the parabolic determinant formula gives $|\operatorname{disc}L|=1$. The lattice is even by $b=1$. A nonlinear high entry would give a norm-four arc $a$ pairing evenly with $L$. Then $a/2\in L^\vee=L$ would have odd norm. Thus the nonlinear entries are of weight one. Now $2\le w=6-r\le2$, so $w=2$ and $r=4$, and the lattice they span in the variable part is $A_1^2$ or $A_2$ by the integral pairings of the norm-two roots. Neither admits a proper even overlattice. Unimodularity implies that monodromy is trivial on the variable discriminant, by gluing to the fixed part. Thus the two $A_1$ summands could not be exchanged, contrary to simplicity. In the $A_2$ case the discriminant-trivial isometries are the permutations in the sum-zero coordinate model. They are transitive on the three permutations of $(2,-1,-1)$ since otherwise there would be a fixed rational line. These three vectors lie in the integral $A_2$ lattice and each has squared norm six. The resulting $C=3\cdot6/2=9$ cannot annihilate the nontrivial pairing on $K_V\subset S$. This excludes $M=2$.

\subsection{Maximal weight four}
The highest entries are nodal or the upper entries of III with weights two and four. Indeed pairings of highest vectors lie in $8\ZZ$, so II is impossible there. Write a highest vector as $v=(4u,2b',c)$. Its half-class is fixed by testing the pairings against $S$. The stratum degree is eight, excluding irreducible holomorphic symplectic fourfolds, and $4K\subset R$ excludes K3 products. Thus every highest prime has degree at least four. Likewise each middle vector with zero $V$ projection modulo two has fixed half-class, and the degree-sixteen stratum test just proved applies. A middle II has independent $V$ projections. At III of weights two and four the lower $V$ projection must be nonzero for the pairing to be four.

Let $z$ count weight-two entries with zero $V$ projection and $w'$ count highest entries with $b'\equiv0\pmod2$. These are intrinsic tests on primes. For the middle vector use the weight-two Jordan grade, and for the highest vector note that changes of basis $W\to V$ are divisible by eight. At III with weights two and four, $e_V$ and $v_V/2$ are independent modulo two by the pairing. Rotating the moving basis therefore preserves nonvanishing of both entries. In particular each of $z,w'$ is zero or at least four. The $V$ grade gives $n_1-z$ even by its permutation sign.

\subsubsection*{Principal quotients and theta constants}
Use the stable lattice $\Pi=U+V+W/4$ of type $(1,1,2)$, and the three principalizations $\Gamma_r=\Pi+\ZZ r/2$ for nonzero $r\in V/2V$, using primitive representatives. The image of $V$ modulo two in each $\Gamma_r$ is a line generated by $\eta$. The plane $W/4$ is fixed pointwise modulo two. Indeed $\lambda(W/4,v)$ is divisible by four, so the correction under a formal transvection is even at weights one and two. At weight four $v$ itself vanishes modulo two in each $\Gamma_r$. Write $B_0$ for the four-dimensional orthogonal complement of this plane.

Take the following products over all three principalizations.

\begin{enumerate}
\item $C_0$ uses the six even constants odd on $W/4$ and on $B_0$, with $q_{B_0}(\eta)=0$.
\item $F$ uses the twelve with the same oddness and $q_{B_0}(\eta)=1$.
\item For each even refinement $q$ on $W/4$, $F_q$ uses that refinement and the twelve corresponding even refinements on $B_0$ with $q_{B_0}(\eta)=1$.\end{enumerate}
At most one factor of $C_0$ vanishes identically. Among the factors of $F$ and the $F_q$ at most one principalization can have an identically vanishing factor. The first assertion follows from Lemma~\ref{lem:even-pencil-six}. For the second, $q(\eta)=1$ at an effective even characteristic makes $\eta$ a Weierstrass difference. The stabilizer in $K(\Pi)$ of a component of the base curve then determines the quotient uniquely, by Section~\ref{sec:bielliptic}. In particular all products are nonzero if the three lines are permuted transitively.

The following table gives the formal nodal contributions in quarter-units, summed over the three principalizations. The degree bounds are 48 for $C_0$ and 96 for each of $F,F_q$. In the last column $\epsilon=q(c\bmod2)$ in the weight-four rows.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllll@{}}\toprule
Weight & Condition & $C_0$ & $F$ & $F_q$ \\ \midrule
1 & all & 3 & 3 & 3 \\
2 & $V$ projection odd & 1 & 5 & 3 \\
2 & $V$ projection even & 6 & 6 & 6 \\
4 & $b'$ odd & 2 & 6 & $6+4\epsilon$ \\
4 & $b'$ even & 0 & 12 & 12 \\
\bottomrule\end{tabular}\end{adjustbox}}

A shifted characteristic contributes the width divided by eight in ordinary units. A low vector has nonzero $U$ component and possible $\eta$ component, shifting both $C_0$ factors and two of each four other factors per quotient. At weight two with odd $V$ projection, the matching quotient has primitive $x=v/2$ pairing oddly with $\eta$ at width two. Thus one $C_0$, three $F$ and one $F_q$ shift. In the other quotients $x=v$ reduces to $\eta$ at width $1/2$, shifting the four $F,F_q$ factors. The half-width is read on a double cover and normalized by two. For even $V$ projection the primitive $x=v/2$ has nonzero $U$ component and a possible $\eta$, at width two.

At weight four with $b'$ odd, on the matching quotient $x=v/4$ has nonzero $W/4$ projection $c$ and pairs oddly with $\eta$, at width four. Hence one $C_0$, one $F$ and $1+2\epsilon$ of $F_q$ shift. In the others $x=v/2$ reduces to $\eta$ at width one. With $b'$ even, $x=v/4$ reduces to nonzero $U,W/4$ components and a possible $\eta$, at width four. Exactly two of each $F,F_q$ shift per quotient.

\subsubsection*{Phase and additive estimates}
The full product $C_0$ has integral weight three. Its theta multiplier after removing the determinant Hodge factor is a character, computed on Siegel space even when a factor vanishes on the given family. For a transvection of integral width the multiplier is the exponential of $2\pi i$ times the sum of shifted widths divided by eight, by choosing the primitive vector as the first $A$-cycle. For the two exchanged quotients the multiplier is the one after a double circuit on one quotient. The same rule therefore uses the two half-widths. For types $\mathrm{II}$ and $\mathrm{III}$, use the convention of Subsection~\ref{sec:edges-sub1} with $j=1$ and $j=2$, respectively. The local action factors as $T_v T_e$, where
\displaybox{T_x(y)=y+\lambda(y,x)x/\operatorname{div}(x),\qquad
 \lambda(e,v)=jg.} This follows on the moving plane from $M_{\mathrm{loc}}e=e+v$ and $M_{\mathrm{loc}}v=-je+(1-j)v$. Each formal transvection preserves the product. The meridian product relation yields
\begin{equation}\label{eq:1216small-5}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 3n_0+n_1+5z+2(n_2-w')\equiv0\pmod4 .$}
\end{equation}
For the actual estimates each retained $C_0$ factor, counted on a labelling cover, contributes at least $1/8$ per low entry and $1/4$ per middle entry counted by $z$. At low II the active plane reduces onto $U$ modulo $\eta$ and all these factors are elliptic-odd. At low III the Hodge loss alone covers the low contribution. If its upper vector is counted by $z$, the unimodular plane $e,v/2$ again reduces onto $U$ modulo $\eta$ and closed periods give an additional $3/4$.

The bounds on $F,F_q$ hold also for additive points. We may choose symplectic coordinates separately on each quotient, as the rational isogenies identify the Hodge lattices over the common stable cover. The Hodge loss per factor is $1/12$ at II and $1/8$ at III. An active-odd factor contributes at least another $5/6$ or $3/4$, respectively, by the closed-period estimate.

\begin{enumerate}
\item At low II there is one active-odd factor per quotient in each $F,F_q$. In $B_0$ the active plane is orthogonal to $\eta$. For each refinement on that plane there is a unique choice of refinement on the complementary plane with the required parity and value one at $\eta$. At middle II the split active plane contains $\eta$ on each principalization, giving three $F$ and one $F_q$ active-odd per quotient.
\item At III of weights one and two with odd $V$ projection of the upper vector, take the matching quotient. The pair $e,v/2$ is unimodular, and $\eta$ has nonzero projections to both the active and complementary planes in $B_0$. Thus two of the four $F$ factors are active-odd there. For $F_q$ the Hodge loss $12/8$ alone accounts for both formal entries. With even $V$ projection one factor per quotient is active-odd in each product.
\item At III of weights two and four write $e=(2u,b_1,c_1)$, $v=(4u',2b_2,c_2)$. The vectors $b_1,b_2$ are independent modulo two. On the quotient matching $b_1$ the split active basis $e/2,v/2$ has the latter vector equal to $\eta$ modulo two. Three $F$ and one $F_q$ factors are active-odd. Together with the Hodge loss $12/8$ this covers $F$ and at least nine quarter-units of $F_q$. For the possible thirteen quarter-units when $\epsilon=1$, use also the quotient matching $b_2$. Here $e,v/4$ give a split basis with $e$ reducing to $\eta$, and $v/4$ has $W/4$ projection $c_2$. Of the four $F_q$ factors one takes value one on the $B_0$ component of $v/4$. The $W/4$ shift interchanges zeros and ones, giving three more active-odd factors when $\epsilon=1$.\end{enumerate}
Unimodular pairs on a principalization split off the moving rational plane. The computation is made after a common stable cover even when the original meridian exchanges two principalizations.

\subsubsection*{Elimination of the rows}
The degree bound rules out $n_2=2$. At $H=48$ we have $x=4$ and $E(4)=3/2$ in Lemma~\ref{lem:six-bound}. Thus $16=|4K|\le k\le16$, so $S=K[4]$. The highest half-classes span $2S$ of rank two and are constant on each prime. We need at least two primes of degree at least four. Only $(8,4,8)$ remains, with two quartics of independent highest directions.

The action on the three $V$ lines is transitive. Otherwise all middle projections are on one line or zero. The two highest representatives form a basis modulo $K[2]$ in $K[4]$. Transport on a given prime changes their $V$ projections only by the common middle line. Indeed a middle transvection changes the projection by its own direction, a highest transvection adds an even multiple of its class, and low transvections act trivially on $K$. At an upper III the change under rotating the chosen basis is again of this form. Thus $S\cap K[2]$ projects into that one line in $K_V$, contradicting $S=K[4]$. Transitivity gives all products nonzero. The $F$ inequality reads $92+z+6w'\le96$. Transitivity precludes $z=4$, so $z=0$ by the degree bound, and $w'=0$. Choose an even $q$ taking value one on one of the two highest directions. The $F_q$ contribution is at least $24+12+48+16=100>96$.

At $H=36$ the row $(10,1,6)$ requires its sole middle entry to have zero projection by the $V$ permutation sign. This contradicts the degree bound. In the remaining row $(8,6,4)$ the single highest prime gives $w'=0$ or four. Equation \eqref{eq:1216small-5} requires $z\equiv2\pmod4$, so $z=6$ by the degree bound. Each retained $C_0$ factor would contribute at least $(8+12)/8>2$, again impossible. This finishes the exclusion.

\section{\texorpdfstring{Type $(1,2,16)$ for $M=8,16$ and type $(1,2,32)$ for $M=32$}{Type (1,2,16) for M=8,16 and type (1,2,32) for M=32}}\label{sec:1216large}

We exclude the remaining cases of type $(1,2,16)$ and the case $M=32$ of type $(1,2,32)$.

We use the binary numerical constraints of Section~\ref{sec:pure}, the local models of Section~\ref{sec:148M8} and the fixed-locus arguments of Section~\ref{sec:fixed4}. Use $U,V,W$ of scales 1,2,16. At a node let $v$ denote the moving vector. In each III use the lower and upper entries $e,v$. For weight $2^{j}$ let $n_{j}$ count these formal entries, including two for a II.

\subsection{\texorpdfstring{$M=8$}{M=8}}
Here $n_{3}\le 4$. Indeed the subgroup $8K$ has order four. The section inequality in Section~\ref{sec:arithmetic} with $r\ge 4$, $D=32$ excludes $H\ge 72$ by substitution since $E(4)=105/16>6$ at $H=72$ and both terms increase thereafter. Since $12\mid H$ by the Riemann--Roch polynomial, $H\le 60$. Now $H=12+(3/2)n_{1}+(15/4)n_{2}+(63/8)n_{3}$, with $n_{3}$ even, gives $n_{3}\le 4$ since $n_{3}=6$ would force $n_{1}=n_{2}=0$ and violate the reciprocal sum.

Every highest $v=(8u,4b,c)$ has $v/2$ fixed, by pairing with all generators of $S$. In particular top II is impossible, since any two top vectors pair in $16\ZZ$. A III with weights 4,8 would pair to eight, impossible as weight-four vectors have components $(4u',2b',c')$. Thus the top entries are nodal.

The action on $W/4W$ of $16U\oplus 8V\oplus W$ modulo its intersection with $4\Lambda$ is nontrivial only at the top entries, acting by $1+2N_{c}$, with $N_{c}$ the transvection operator in the direction $c$ mod two. The three $N_{c}$ are linearly independent over $\FF_2$ by direct two-by-two matrices. Hence each top direction occurs evenly often. Suppose first that all top directions agree. Every $v/4$ is then fixed, since top mutual pairings are divisible by 32 and pairings with weight $g\le4$ by $4g$. This order-four translation fixes the nodal stratum, which requires an irregular base by Section~\ref{sec:fixed4}. Its degree is at least four. Under the present assumption this gives $n_3=4$ with a single quartic prime. The $C$ estimate below gives $n_{0}+2n_{3}\le 16$ even without a parity assumption on $b$, since $v/4$ on each principal quotient has pure nonzero $W/4$ projection modulo $\eta$. Thus the same list of $(n_{0},n_{1},n_{2})$ obtained below applies. The transported $v/4$ agree up to sign. Therefore the $W$ projection of $S$ inside $W/8$ has size at most 32, since all top $W$ coordinates are collinear modulo four and lower entries have even coordinates there. The $V$ projection has size at most four. This gives $k\ge 8$. The case $(8,7,0)$ has $H=54$, contrary to $12\mid H$. In the other cases $H=60$, so $x=5$ and Lemma~\ref{lem:six-bound} gives $24\ge kE(4)\ge 8\cdot435/128>24$.

We have proved that $n_{3}=4$ and two independent directions occur twice each.

First we claim $b$ is even for every highest $v$. If $b$ is odd, $v^{\perp }/\ZZ v$ has an odd pairing, since the basis vectors in $U$ can each be corrected by $V$ vectors over $\ZZ _{2}$ to be perpendicular to $v$. Thus $h=v/2$ fixes a K3 product (its abelian stratum has type $(1,4)$, excluding IHS). The other highest half-vector $g$ acts trivially on the degree-one elliptic factor by the line bundle argument at the end of Section~\ref{sec:148M8}. Its involution fixes eight whole K3 surfaces on the product. Along each such K3 one of $g$ and $gh$ fixes a second fourfold, necessarily IHS by the complementary normal bundle argument in Section~\ref{sec:148M8}. A symplectic involution on a fourfold of $\mathrm{K3}^{[2]}$ type fixes at most one K3, by Mongardi's theorem used in Section~\ref{sec:fixed4}. Here $h$ acts nontrivially on each such second fourfold, since the common tangent space fixed by $g,h$ has dimension two along the K3. But only the two remaining highest entries can carry an IHS fourfold. A weight-four stratum has degree eight. A weight-two stratum has degree sixteen and never has type $(4,4)$. For a node with $V$ component odd, correct $U$ by $V$ as above to obtain an odd pairing. For a node with $V$ component even, the $U$ component is twice a primitive vector, and the $V$ basis can be corrected by even $U$ vectors, retaining a pairing of valuation one. At a III with weights 1,2 use the projected form of Section~\ref{sec:148M8} on the $V$ basis. If the upper vector has even $V$ component, the correction is divisible by four. If it has odd $V$ component take an element of $U$ pairing oddly with the lower vector and an element of $V$ pairing to twice a unit with the higher one. The projected pairing is odd. Thus at most two IHS fixed components are possible, contradicting the eight K3 surfaces.

To exclude all $b$ even use $\Pi =U+V+W/4$ and the principalizations as in Section~\ref{sec:1216small}. The products of Section~\ref{sec:148M8} apply after relabelling the planes, since $W/4$ is preserved modulo two in the principalizations by elementary divisibility. No transitivity is needed. There are six $C$ factors odd on $U$ and $W/4$ and zero on the covering character $\eta$, and twelve $F$ factors odd on $W/4$ and on its orthogonal $R$, with $q_{R}(\eta )=1$. For each product at most one factor vanishes identically, by the pencil arguments there. Use only the nonvanishing factors. At all low nodes and additive low entries each $C$ factor contributes at least $1/8$, by the same argument as in Section~\ref{sec:1216small}. At a top entry, $v/4$ is primitive of width two, reducing to the $W/4$ plane alone modulo $\eta$ even if $b$ is odd, so each $C$ factor contributes $2/8$. Thus $n_{0}+2n_{3}\le 16$, or $n_{0}\le 8$. The reciprocal sum and $H\le 60$ with $n_{3}=4$ give $n_{2}\le n_{0}-6$. Thus $(n_{0},n_{1},n_{2})$ is one of (6,11,0),(8,7,0),(8,6,2).

We bound $8F$ from below. For twelve retained factors the degree bound is 192 and for eleven it is 176.

\begin{enumerate}
\item At low nodes the contribution is six, or at least five if one is missing. The vector is nonzero in $U$ with a possible $\eta$ shift, so exactly two per quotient are shifted.
\item At a middle node $v$ with $V$ component odd, on the matching principalization $v/2$ has width two and pairs oddly with $\eta$. Its $W/4$ component vanishes, so on $R$ three of the four refinements with $q_{R}(\eta )=1$ take value one there. Elsewhere $v$ has width $1/2$ and reduces to $\eta$, shifting all four. The total is ten, or at least eight if one factor is missing. With $V$ component even, $v/2$ has width two and nonzero $U$ component with a possible $\eta$ term, contributing twelve or at least ten.
\item At a top entry all shift at width two. Thus the contribution is 24 or 22. A weight-four node has positive contribution. Indeed for $v=(4u,2d,c)$ with $d$ odd, the two nonmatching quotients have $v/2$ reducing to $\eta$ at width one. With $d$ even, $v/4$ has width four, with both $U$ and $W/4$ projections nonzero by exact divisibility. In this case two factors per quotient shift.
\item At II of weight one the split elliptic plane projects onto $U$ and is orthogonal to $\eta$, so one $R$-odd factor per quotient is odd on it. At II of weight two the elliptic plane in $\Pi$ has degree two and reduces to the radical. On each principalization after base change it contains $\eta$, hence three factors per quotient are active-odd. With the Hodge loss these contributions dominate the formal low and middle entries, also after removing one factor. There is no II of weight four by the elementary divisors.
\item At a III with weights 1,2, the Hodge loss alone gives twelve or eleven. Additionally the active pair $e,v/2$ is unimodular on the matching quotient for $v_{V}$ odd, and $\eta$ projects nontrivially to both the active plane and its perpendicular in $R$. Thus two of the four factors there are active-odd. If $v_{V}$ is even then $e,v/2$ span $U$ modulo $\eta$ in each quotient, so three factors are active-odd in total. Each retained active-odd factor adds at least six in these units. At a III with weights 2,4 the Hodge loss alone strictly exceeds the middle contribution.\end{enumerate}
In the three rows in the stated order, the sums $6n_0+10n_1+24n_3$ are $242,214,204$, all greater than $192$. With eleven factors the sums $5n_0+8n_1+22n_3$ are $206,184,176$. In the last row the two weight-four entries give strict excess. This contradiction finishes $M=8$.

\subsection{\texorpdfstring{$M=16$}{M=16}}
We prove this case together with $(1,2,32)$, $M=32$. At $M=32$ every highest entry is linear, since the minimum nonlinear weight is $\le 4$ (bottom gap) and the ratio of nonlinear weights is $\le 4$. At $M=16$ a nonlinear highest would require the precise ratio 4, i.e. a nonlinear weight 4 and another 16. Then the variable space splits into orthogonal lines of squared length eight with integral generator $e$ satisfying $(e,L)\subset 8\ZZ$ by the scaled ratio-four argument in Section~\ref{sec:parabolic}. The orbit of $e/8\in L^\vee$ has at most $2w$ elements. Its positive coefficient in \eqref{eq:orbit} is at most $2w\cdot(8/64)/w=1/4$, contrary to integrality by primitivity of $\lambda$.

Now suppose $a=2$, $M=c\in\{16,32\}$. All highest entries are linear. Their number is even by the reciprocal sum. For $c=32$ the section inequality at $r=4$ gives $H\le144$, since $x=H/16$, $E(4)=24$ at $H=144$ and $E(4)$ increases thereafter. If $n_5\ge4$, then $H\ge32n_5+2(N-n_0-n_5)+n_0\ge152-n_0\ge144$. Equality requires $n_0=8,n_1=4,n_5=4$, contrary to $T=9$. Thus $n_5=2$. For $c=16$ the index gives $12\mid H$ by Section~\ref{sec:1216small}. At $x=9$ the section bound gives $E(4)=3447/128>24$, and both terms increase thereafter. Thus $H\le96$, excluding $n_4\ge6$ by $H\ge16n_4+n_0$. This leaves $n_4=2$ or $4$. On the top plane modulo two the corresponding meridians act by transvections (order three with two formal entries for II). At III of weights $c/2,c$, use the primitive higher vector $v$. On the reversed lowest plane this gives a transvection in its projected direction. If there are just two entries the meridian product forces two transvections with the same direction. Each $v/2$ is then fixed by testing against $S$, since every pairing with a lower entry is already a multiple of twice its weight. The gluing involution at III or the toric involution at a node fixes the stratum. A fixed IHS fourfold over this plane is impossible by the stratum degree two. The same applies to four entries with trivial or cyclic order-two image.

For $c=16$ with four highest entries, write $n_0=12-2s$, $n_3=2e$. These parities follow from the weight identity and the lowest grade. Here $t=1$, so $n_2=8s-2n_1-e-1$, $H=72+30s-6n_1+12e$.
In this formula $12\mid H$ gives $n_1\equiv s\pmod2$. We obtain $5s+2e-4\le n_1\le 4s-\lceil(e+1)/2\rceil$. This leaves $e=0$ with $1\le s\le3$, or $(s,e)=(1,1)$. Substitution gives
\displaybox{(10,3,1,0,4),\quad (6,11,1,0,4),\quad (8,6,3,0,4),\quad (10,1,5,0,4),\quad (10,3,0,2,4).}
If there are two II planes at the top, the $C$ product below contributes at least $2\cdot 11/12+6/8$ per retained characteristic on the average, exceeding two. Hence the projected group is $S_{3}$. There are three or four actual top planes, all through a common line by the argument below (three planes with independent linear equations give abelian monodromy). The reversed lowest projection modulo four below is defined, with only adjacent entries of weight eight contributing in addition to the top planes, by squares of transvections. The radial $M$ at the common line centralizes a full $S_{3}$ modulo two as there. Hence its mod-four projection is $\pm I$. It is $I$ because there are at most two adjacent formal entries. Indeed perturb a general transverse line and multiply all contributions outside the cluster. A product of two transvection squares cannot be $-I$ since the three distinct mod-two nilpotents are independent with sum I. Even a III at a top plane is counted correctly, as both its entries are in the same cluster.

For the theta estimate just used, take $\Pi =U+V+W/4$ at $c=16$. Its nondegenerate reduction is the orthogonal sum of $U$ and $W/4$ modulo the radical, with both planes invariant by elementary divisibility. The six $C$ factors of Section~\ref{sec:148M8} are odd on these two planes and zero on the radical. At most one vanishes identically. Each retained factor has bound of two and contributes at least $1/8$ per low entry. Indeed a node gives a pure nonzero vector in $U$ modulo $\eta$. A low III has Hodge loss $1/8$, and a low II gives an active-odd factor since the active plane projects onto $U$ modulo $\eta$. Similarly each top II gives a split active plane after dividing by four, projecting onto $W/4$ modulo $\eta$, so the Hodge loss and closed-period estimates give at least $1/12+5/6=11/12$.

We include the details of the four-plane and mod-four arguments. In the four-plane case, with no triple line the linear forms have rank three or four. In rank four the complement is a torus. In rank three it projects with affine fibres to the complement of four lines in general position in a plane, which has abelian fundamental group by van Kampen. With a unique triple line, a general plane section has three lines through a point and the fourth line at infinity. Its loop is central by the pencil product relation. This cannot be a transposition in $S_{3}$. With three planes their forms would be independent unless they share a line. The corresponding complement for three independent equations also has abelian fundamental group.

The reversed lowest representation for $c=16$ is on $W$ modulo four of $L=16U\oplus8V\oplus W$, $L/(L\cap4\Lambda)$.
Corrections to $x\in L$ from an entry of weight $g$ have coefficient divisible by $16/g$, by the transvection factorization in Section~\ref{sec:148M8}. Hence lower entries through weight four act trivially and weight eight acts by squared transvections. The three possible squared transvections are $I+2N_{d}$ for the three nonzero mod-two $W$ directions. The three $N_{d}$ are independent over $\FF_2$ and sum to I. The radial projection is scalar since it centralizes $S_{3}$ modulo two, then after subtracting I and dividing by two the remaining matrix centralizes $S_{3}$ modulo two again. Its value is I by the argument above. In the local group choose two transported highest moving vectors $x,y$ of different $W$ directions. Such vectors exist even if one plane is type II, by including both formal entries. Both have divisibility sixteen and their pairing is sixteen times a 2-adic unit.

In the integral quotient $Z$ of the moving lattice $\im(M-1)_{\QQ}\cap\Lambda$ by its radical the images of $x,y$ are independent mod two. Indeed if a combination belongs to twice that lattice plus its radical, pair with $x,y$ and divide by 16, using divisibility sixteen on $\Lambda$ and vanishing of the pairing on the radical. Indeed $x,y$ belong to the images of local meridians minus the identity over $\QQ$. By Proposition~\ref{geo:movrank} these images lie in the radial moving span, of dimension at most four. On its quotient by the radical no eigenvalue is one. Indeed on the generalized one-eigenspace the nilpotent part has square zero, so its image under $M-1$ lies in the invariant subspace, the orthogonal of the moving span.

From $L$-stability and the action modulo four,
\displaybox{Mx=x+4z,\qquad My=y+4z',\qquad z,z'\in4U\oplus2V\oplus W.}
By saturation $z,z'$ are in the integral moving lattice. Extend the images of $x,y$ to a basis of $Z$ over $\ZZ_2$. Two columns of $M-1$ in this basis are divisible by four, so $16\mid\det((M-1)|_Z)$. For a root of unity $\xi\ne1$, $v_2(1-\xi)\le1$, with equality only for $-1$, by the values of the cyclotomic polynomials at one. The rank bound four thus forces four eigenvalues equal to $-1$. There is no radical. By the weight-one monodromy theorem $N=M+1$ has square zero on the moving space. Its image is isotropic by symplecticity. But
\displaybox{\lambda(Nx,Ny)=4\lambda(x,y)+8\lambda(x,z')+8\lambda(z,y)+16\lambda(z,z')\equiv64\pmod{128},}
since $\lambda (z,z')$ lies in $8\ZZ$. This contradiction finishes $M=16$.

\section{\texorpdfstring{Type $(1,4,8)$ with $M=2$ or 4}{Type (1,4,8) with M=2 or 4}}\label{sec:148M4}

We exclude $M\in\{2,4\}$ for the type $(1,4,8)$ by combining the theta inequalities with the restrictions on fixed fourfolds and the monodromy of the two extreme weights.

We work in the sixfold of Picard number two with a section, allowing plane components at every weight. We use the numerical results of Section~\ref{sec:arithmetic}, Section~\ref{sec:parabolic}, Section~\ref{sec:pure}, the fixed-component results of Section~\ref{sec:fixed4}, Section~\ref{sec:fixed_small}, and the conventions and local calculations of Section~\ref{sec:148M8}. In particular a torus-covered fourfold has image degree at least four. The primitive polarization is induced by a line bundle since the second elementary divisor is even.

Write $\Lambda =U\oplus V\oplus W$ with rank-two blocks of scales 1,4,8. Write $K$ for the kernel, $S$ for the sum of the meridian images on $K$, $R=S^{\perp }$ for the fixed subgroup, $k=|R|$. For a formal entry $v$ of weight $g$ write $b,c$ for its $V,W$ components, calling a vector odd if nonzero modulo two. The entry contributes $v/g$ to $S$. By Section~\ref{sec:148M8}, each additive meridian factors into its two formal transvections. Upper entries at III have the form $v=(T-1)e$. In particular the tests for the parity of $b$ used here are intrinsic. A change of moving basis by the quarter-turn at III adds a multiple of the higher vector to the lower one, and the only occurrence of this ambiguity with lower weight two and higher weight four has both $V$ projections odd and independent.

\subsection{Fixed components}
We use a consequence of the theta commutator. If an involution $h$ in $R$ fixes an IHS fourfold $Y$ then for any $x$ in $R$ with $2x=h$, the commutator of $x$ against $R$ on the polarization line is trivial. Indeed $Y$ is preserved by $R$ since it dominates a particular discriminant prime with just one singular stratum. The order-four element $x$ cannot fix it pointwise, by Section~\ref{sec:fixed4}. It induces a symplectic involution of the fourfold of K3 Hilbert-square type. That involution has a unique K3 fixed surface by \cite[Theorem~4.1]{Mon12}. Every element of $R$ preserves this surface. A lift of $x$ acts by a constant scalar on the line fibres along it. Comparing with a lift of any element of $R$ proves the claim. The commutator can be computed on a smooth fibre by the Weil pairing.

Thus whenever $R$ contains $W/4$, a nonzero $h$ in $W/2$ cannot fix an IHS fourfold. For any such $h$ use a square root in $W/4$ and a second element of $W/4$ with odd coordinate pairing. Their commutator is $-1$, since $8/16=1/2$. In particular if a weight-two entry has $b$ even then $v/2$ is in $W/2$, and its stratum must have irregular base whenever $R$ contains $W/4$. A K3 product is excluded by the order-four element in $R$. The relevant prime is a node or the lower type of III with upper entry of weight two. A middle II is impossible by the pairing, and a III of weights two and four requires both $V$ projections odd.

For $b$ odd the stratum at a weight-two node or at a III with upper weight two has polarization degree sixteen but has a pairing of valuation one, as shown at the end of Section~\ref{sec:148M8}. This excludes an IHS fourfold there.

\subsection{\texorpdfstring{$M=2$}{M=2}}
Let $n_{i}$ count weight $2^{i}$ with degrees and formal multiplicities. We have $2n_{0}+n_{1}=24$, $H=n_{0}+2n_{1}$, and the group $R$ contains $2K$, hence $W/4$ and $k\ge 64$. The $U$ action modulo two is transitive by vanishing generation. Its permutation sign gives $2\mid n_0$, and the product relation excludes $n_0=2$, since two equal transpositions cannot act transitively and a single three-cycle has nontrivial product. At $n_{0}=4$ we have $H=36$, so the first term of the section inequality is at least $64\cdot (5/8)\cdot 27/32>24$. At $n_{0}=6$ we have $12\nmid H$, and $n_{0}\ge 10$ would give $N<16$. Thus $n_{0}=n_{1}=8$, $H=24$. All the weight-two half-vectors are invariant since the pairing of two weight-two vectors lies in $4\ZZ$. They fix the corresponding singular strata. By the preceding paragraph every such prime has degree at least four. Hence there are at most two primes, and each contributes just one class of order two to $S$, by conjugacy and invariance. Thus $|S|\le 4$ and $k\ge 256$. This contradicts the section bound at $x=2$ and $D=32$, which gives $k\le 128$.

\subsection{\texorpdfstring{$M=4$}{M=4} and the numerical conditions}
Here
\displaybox{4n_0+2n_1+n_2=48,\qquad H=n_0+2n_1+4n_2,\qquad N=n_0+n_1+n_2\ge16.}
The last bound uses Subsection~\ref{sec:radon-sub8}. Since $R$ contains $4K=W/2$, the section bound at $D=32$ gives $H<72$, and the Riemann--Roch test gives $12\mid H$. Thus $H\le 60$. The projection of $\Lambda$ on $U$ modulo four is a representation. The contributions there are primitive transvections and squares at weights one and two respectively. Its abelianization gives $n_{0}+2n_{1}\equiv 0\pmod4$. Indeed, reduction of $\mathrm{SL}_2(\ZZ)$ modulo four induces $\mathrm{PSL}_2(\ZZ)/\langle\!\langle T^4\rangle\!\rangle\simeq S_4$ for the standard transvection $T$, by the presentation of the spherical triangle group of type $(2,3,4)$. The group $\mathrm{SL}_2(\ZZ)/\langle\!\langle T^4\rangle\!\rangle$ therefore has order at most $48$ and surjects onto $\mathrm{SL}_2(\ZZ/4)$ of order $48$. The map $\mathrm{SL}_2(\ZZ)^{\mathrm{ab}}\simeq\ZZ/12\to\ZZ/4$ taking the class of $T$ to $1$ factors through this quotient. The action modulo two is transitive by vanishing generation, and equals $S_{3}$ if a transposition occurs. We have $n_{0}\ge 4$ by the product relation, since a single II or two equal transpositions cannot give transitive monodromy with product one. All final profiles exclude low II by the estimates below whenever the $S_{3}$ conclusion is used.

Let $a,h$ count entries with $b$ even at weights two and four, respectively, and put $D_{4}=n_{2}-h$. For each nonzero $r$ in $W$ mod two let $a_{r},h_{r}$ count those with $c\equiv r$ in the respective groups. These $W$ directions are nonzero by primitivity. They are preserved on the indicated entries under transport, by pairing with the other generators. The projection on the $V$ Jordan layer mod two acts only at weight four with $b$ odd, by transvections, so $D_{4}$ and $h$ are even. In this assertion we take two formal transvections for a II.

\subsection{Theta bounds}
Use the three principalizations $\Gamma _{r}$ of $\Pi =U+V/2+W/2$, the pairs $C_{r}$ and quadruples $F_{r}$ of even constants in Section~\ref{sec:148M8}. Here the three directions $r$ are individually fixed because weight eight is absent. At most one $C$ constant and at most one $F$ constant vanish identically, by the pencil and intrinsic-stabilizer arguments there. On the same $\Gamma _{r}$ the two omissions cannot occur together since a simple principally polarized threefold has at most one vanishing even theta null.

The following are lower bounds in eighths of a unit of upper Hodge degree. The last column keeps any three of the four $F$ constants, when this set is invariant.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllll@{}}\toprule
Weight & Condition & $C_{r}$ pair & $F_{r}$ quadruple & Three $F_{r}$ \\ \midrule
1 & any & 2 & 4 & 3 \\
2 & $b$ odd & 0 & 4 & 2 \\
2 & $b$ even, $c\equiv r$ & 4 & 8 & 6 \\
2 & $b$ even, $c\not\equiv r$ & 4 & 0 & 0 \\
4 & $b$ odd & 2 & 2 & 1 \\
4 & $b$ even, $c\equiv r$ & 4 & 4 & 0 \\
4 & $b$ even, $c\not\equiv r$ & 0 & 4 & 3 \\
\bottomrule\end{tabular}\end{adjustbox}}

These are the individual quotient counts of Section~\ref{sec:148M8}. At weight four with $b$ even, the matching quotient has one shifted factor of each product at width four. Each nonmatching quotient has a width-one transvection in $\eta$, swapping the two $C$ constants and shifting all four $F$ constants. At a type III fibre of weights one and two with $b$ odd on the middle entry, the full $F$ quadruple has two active-odd factors, giving lower bound $4+2\cdot 6=16$ against the formal contribution eight. If $b$ is even, all four are active-odd when $c\equiv r$, and none otherwise. In the latter case the Hodge contribution four suffices. At a III of weights two and four one $F$ factor is active-odd, giving $4+6=10$ against the formal six. With an $F$ omission at worst the Hodge loss three equals the formal $2+1$. At II all low or high $C$ factors are active-odd. For $F$ there are four or one respectively, giving strict excess over the formal contributions on a full quadruple. The Hodge loss alone suffices at a high II if the active-odd $F$ factor is omitted.

Put $p=n_0+2a+D_4$, $q=2n_0+2(n_1-a)+n_2+h$.
The following enumeration includes the cases where $C$ and $F$ vanish identically on different quotients.

\begin{enumerate}
\item For every $r$, $p+2h_{r}$ and $q$ are divisible by four. Indeed the formal eighth-unit sums for the $C$ and $F$ products are $2(p+2h_{r})$ and $2(q+4a_{r})$. Their multipliers are characters after the integral determinant Hodge power is removed. On Siegel space, where the products are nonzero generically, the multiplier at a transvection is the exponential of $2\pi i$ times its eighth-unit sum divided by eight, by Fourier expansion in an adapted symplectic basis. An unshifted pair exchanged by a transvection has trivial product multiplier, as is seen by following either series through the doubled circuit. Thus the phase computation uses the full formal sums, including any omitted factor. The product relation and the exact factorization at additive points give the assertion, as in Section~\ref{sec:1216small}.
\item We have $p\le 16$. The sharper $p+2h_{r}\le 16$ holds if both $C$ factors on $\Gamma _{r}$ are retained. A missing $C$ factor on $\Gamma_r$ forces $h_r=h$ since any such entry in a different direction would exchange the two constants. In particular for the inequality $p\le16$ one may always use either of the two complete pairs. When $h=0$ all the individual $C$ factors are invariant up to scalars, and $p$ is divisible by eight. For this last congruence use any nonvanishing factor. At nodes the shifts compute its exact order modulo integers. At III it has Hodge contribution $1/8$ and stable order zero modulo one, or $1/4$ modulo one if active-odd. At II it has Hodge contribution $1/12$ and stable order $1/6$ modulo one. These congruences follow from the normal-coordinate character calculation in Section~\ref{sec:1416large} and agree with the formal contributions. The total degree of the factor is two.
\item We have $q+4a_{r}\le 32$ unless one $F$ factor is missing on $\Gamma _{r}$. In that case use the last column to obtain
$3n_0+2(n_1-a)+6a_r+D_4+3(h-h_r)\le48$.
\end{enumerate}
We derive the list by eliminating the counts $a_r$. Put $(u,v,w)=(n_0,n_1,n_2)$. Since $2h_r\equiv-p\pmod4$, the three $h_r$ have the same parity. Their sum $h$ is even, so each $h_r$ is even and $4\mid p$. At least two $F$ quadruples are complete, so $q\le32$. Thus $48-u+w=p+q\le48$.
Substitution gives $N=48-3u-v$ and $H=192-15u-6v$. Using $w=48-4u-2v$, the inequalities $0<w\le u$, $N\ge16$, $H\le60$ and $4\mid u+2v$ leave
\[
 (u,v,w)=(4,14,4),(6,9,6),(6,11,2),(8,4,8),(8,6,4),(10,1,6).
\]
For each triple $16+w-u\le p\le16$, so $p=12$ or $16$. Put $d_0=(32-q)/4$ and $a=(p-u-w+h)/2$. For $p=16$ one has $(h_r)=(0,0,h)$ up to permutation. For $p=12$ one has $h>0$, and either the same distribution or all $h_r\le2$. Here $h$ runs over even integers from zero to $w$ with $0\le a\le v$.

On a complete $F$ quadruple we have $a_r\le d_0$. On the one possible incomplete quadruple the $C$ pair is complete, so $p+2h_r\le16$. Substitution of $2v=48-4u-w$ reduces the bound for this quadruple to $6a_r\le u+2a-2h+3h_r$. Consequently the exact condition for distributing $a$ subject to these bounds is
\[
 a\le 2d_0+\max\left\{d_0,\max_{p+2h_r\le16}
 \left\lfloor\frac{u+2a-2h+3h_r}{6}\right\rfloor\right\}.
\]
Indeed each nonempty range of permitted counts is an integer interval starting at zero. The sum of three such intervals contains every integer from zero up to the sum of their upper endpoints, and we can keep every quadruple complete if $a\le3d_0$. For example, for $(4,14,4)$ and $(6,9,6)$ we have $d_0=0$, $p=16$, so $4a\le u-2h$ would be necessary, contrary to $2a=16-2u+h$. The remaining four triples give the following list, up to permutation of the last column.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}llllll@{}}\toprule
$n_{0}$ & $n_{1}$ & $n_{2}$ & a & $h$ & $(h_{r})$ \\ \midrule
6 & 11 & 2 & 4 & 0 & $(0,0,0)$ \\
8 & 4 & 8 & 0 & 0 & $(0,0,0)$ \\
8 & 4 & 8 & 1 & 2 & $(0,0,2)$ \\
8 & 6 & 4 & 1 & 2 & $(0,0,2)$ \\
8 & 6 & 4 & 2 & 0 & $(0,0,0)$ \\
8 & 6 & 4 & 3 & 2 & $(0,0,2)$ \\
10 & 1 & 6 & 0 & 0 & $(0,0,0)$ \\
10 & 1 & 6 & 0 & 4 & $(0,0,4)$ or $(0,2,2)$ \\
10 & 1 & 6 & 1 & 2 & $(0,0,2)$ \\
10 & 1 & 6 & 1 & 6 & $(2,2,2)$ \\
\bottomrule\end{tabular}\end{adjustbox}}

\subsection{Exclusions by fixed strata}
Every weight-four $v/2$ with $b$ even is globally fixed, since $\lambda (v,v')$ is divisible by eight at weight four and the pairings with lower weights suffice automatically. For $b$ odd the same is true whenever all the odd directions of $b$ are equal modulo two. No such entry belongs to a high II, since the two $V$ projections there pair oddly. The involution fixes the stratum, whose polarization degree eight excludes an IHS fourfold. If $b$ is odd the type is $(1,8)$. At a node correct the $U$ basis by $V$ vectors to make it perpendicular to $v$ over $\ZZ _{2}$. At a III the projection changes the $U$ pairing by an even number, since the moving vectors have $U$ projections divisible by two and four, respectively, and pairing of magnitude four.

Whenever a weight-four $v/2$ with $b$ odd is fixed, the prime has degree at least four. Indeed a K3 product is impossible. The group $R$ contains $W/2$, and on such a product $R$ has exponent two by Section~\ref{sec:fixed4}. The subgroup fixing that product pointwise is cyclic by its faithful action on the symplectic normal pair, hence generated by $v/2$. An independent involution acts trivially on the elliptic factor of degree one, since it preserves the polarization line, and fixes eight K3 factors. By the complementary-normal argument in Section~\ref{sec:148M8}, each of these K3 surfaces is contained in a second fixed fourfold, necessarily IHS. To spell out the last step, the normal pairs of the K3 in the two fourfolds are complementary simultaneous eigenspaces in $X$. A second K3 product would have trivial normal pair along the K3, as the other involution preserves both pencils. The same holds for a torus-covered fourfold by lifting the K3. This would leave a trivial normal bundle in $X$, impossible by Section~\ref{sec:fixed4}. Each second IHS fourfold accommodates at most one of the eight K3 surfaces by \cite[Theorem~4.1]{Mon12}, since the original involution acts nontrivially there. But only weight-two strata with even $b$ can support such an IHS component, and $a\le 4$ throughout the table.

It follows in particular that $D_{4}=2$ is impossible. The product relation gives two equal mod-two directions in $V$, and the total degree is too small. This disposes of the first, fourth, sixth and eighth rows.

In the last row all weight-four $b$ are even. Hence $S\subset 2K$ and $R$ contains $K[2]$. A fixed half-class has only two entries available, by $(h_{r})=(2,2,2)$. It must therefore fix a K3 product. The order-four exclusion forces $R\subset K[2]$, so $R=K[2]$, and the action on the product has elementary rank three after dividing by the pointwise stabilizer. The degrees on its elliptic factors multiply to eight, so one is at most two. Some nonidentity element of this rank-three image acts trivially on that factor, since the two-torsion there has rank two. The eight K3 surfaces fixed on the other factor would again require eight different irreducible holomorphic symplectic fourfolds, whereas here $a=1$.

In each remaining case with $h=2$, the two entries with $b$ even force a K3 product. Consequently $R$ is elementary, $S$ contains $2K$, and $2S$ contains $W/2$. If the $V$ action is cyclic, all $D_{4}$ entries with odd $b$ have the same $V$ direction, since $p=16$ in these rows excludes II by the $C$ degree bound. Each such prime has degree at least four, hence there is at most one. There is also at most one prime with even $b$. Since the half-classes are fixed, these primes generate $2S$ with at most two vectors, one of which has nonzero $V$ projection. This cannot contain $W/2$. If the $V$ action is $S_{3}$, the projections of $2S$ onto $V$ mod two span that plane, so $2S=K[2]$. Then $S=K[4]$, of order 256. For $(10,1,6)$ this contradicts $|S|^{2}\le 2^{n_{1}+2n_{2}}$. Thus $h=2$ leaves only $(8,4,8)$, and in that case $2S$ has rank four.

The fifth row has $h=0$, $D_{4}=4$, $a=2$ and $p=16$. We claim that by adapting the symplectic splitting at two we can make every weight-four $W$ component even. If the $V$ action is cyclic, all four weight-four entries come from a single prime by the lower bound of four on the degree. Their half-class is fixed, so all $(b,c)$ agree modulo two, giving the claim. Suppose the $V$ action is $S_{3}$. For each $r$, its action on the four $F_{r}$ labels in the sense of the full monodromy group is generated by four transpositions, counting the upper entry of a III once. Other meridians act trivially and II is excluded by the $C$ degree bound. In fact on $\Gamma _{r}$ modulo two the four $F_{r}$ labels are the four refinements on $V'$, since fixing $q(\eta )=1$ and odd parity uniquely determines the remaining value. A weight-four vector induces a transvection in the nonzero $V$ projection $b$ with a possible $\eta$ shift. This fixes two labels and exchanges the other two. The induced permutation of differences of labels gives the transitive action on the three nonzero $V$ directions.

Four transpositions of product one cannot act transitively on four letters. Otherwise the associated connected four-sheeted cover of the general line would have $2g-2=-8+4=-4$ by Riemann--Hurwitz. They cannot preserve a partition into two orbits of size two either, by the $S_{3}$ quotient just described. Thus there is a fixed refinement $q_{r}$ on $V'$. For every weight-four entry it satisfies
$q_r(b)+\chi_r(c)=1$,
where $\chi _{r}$ is the nonzero functional on $W$ mod two with kernel $r$. Indeed an invariant refinement takes value one on the transvection vector. Subtracting the odd refinement on $V'$ shows that $\chi _{r}(c)$ is linear in $b$. Taking two independent $\chi _{r}$ proves that $c$ is a common linear function of $b$ over $\FF_2$. This was also true in the cyclic case.

Replace the $V$ block by the graph in $V\oplus W$ of any integral lift of this linear function, with $W$ replaced by its orthogonal over $\ZZ _{2}$. This is again a splitting with scales 4,8, since the restricted form on the graph divided by four is unimodular. The $W$ components of all weight-four entries are now even. Hence $R$ contains $W/4$ in the new splitting. The two weight-two entries with $b$ even still have that property, since the new $V$ projection agrees modulo two with the old one. They give fixed components of irregular base by the first subsection, requiring degree at least four. This contradiction finishes the fifth row.

\subsection{Remaining configurations}
We have reduced to three rows.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lll@{}}\toprule
$(n_{0},n_{1},n_{2})$ & $(a,h)$ & Further condition \\ \midrule
$(8,4,8)$ & $(0,0)$ &  \\
$(8,4,8)$ & $(1,2)$ & $2S$ has rank four \\
$(10,1,6)$ & $(0,0)$ &  \\
\bottomrule\end{tabular}\end{adjustbox}}

All have $p=16$, so neither low nor high II occurs. In both rows with eight low entries the complete $F$ quadruples have formal contribution at least 64 in eighths. At least two quadruples are complete. They exclude every III with odd $b$ on the middle entry by strict excess, while the $C$ products exclude low III with even $b$. Thus these two rows have only nodes. The ten-low row has at most one III since $n_{1}=1$.

We prove that the weight-one primes cannot all be planes. We also prove, in either $h=0$ row when $V$ acts through $S_{3}$, that the weight-four primes cannot all be planes.

\subsubsection*{Finding the angular directions}
For the first assertion choose the $U$ layer modulo two. For the second choose the $V$ layer. The chosen representation is $S_{3}$ on a symplectic two-plane over $\FF_2$. Its nontrivial meridians are transvections in $n$ distinct planes, $n=6,8$ or 10. The count $n=6$ occurs only with one adjacent entry. The representation factors through the complement of these planes by normal generation. Every plane belongs to a moving edge, meaning a line at which the incident angular actions generate $S_{3}$. Indeed perturb a general line on the plane to a generic line, grouping its intersections in small disks at the lines cut by the other planes. If no edge moves the chosen direction then paths near the plane preserve it, and all the resulting meridians preserve it too, contradicting generation on a generic line. This is the cluster argument of Section~\ref{sec:edges}.

At such a line $L$ the radial product centralizes $S_{3}$ and is trivial in the chosen representation. Thus the number of incident planes is even and at least four. At every point of $L$ the angular directions of these planes still generate $S_{3}$, by taking the corresponding angular loops near the direction of $L$. At the edge or at a point the angular generators admit lifts commuting with the full radial monodromy, by using the boundary circle bundle off the entire tangent cone as in Section~\ref{sec:edges}. Any additional tangent components with the same direction are included in such a lift. They act trivially on the chosen layer modulo two.

The sign of an axis will be detected modulo four. For $U$ use the projection on $U$ modulo four. Only the chosen planes and weight-two entries act, the latter by squares of transvections. For $V$ use $K[4]$, represented by $(d,f)/4$ with $(d,f)\in(V\oplus W)/4(V\oplus W)$. Only the chosen planes and weight-two entries act there as well. For a top vector $x$ with reductions $(b,c)$, on this module its transvection reduces modulo two to
$(d,f)\longmapsto (d,f)+\langle d,b\rangle(b,c)$.
A weight-two transvection is the identity modulo two and adds $2\langle d,b\rangle (b,c)$ modulo four. These formulas follow by applying $\lambda$ to $(d,f)/4$. Here $h=0$ so every top $b$ is odd. A III uses the product of the two formal actions. A low III considered on $K[4]$ has only its weight-two contribution, supported on a plane if it occurs, since $n_{1}=1$ in the row admitting a III. All calculations of signs on nodal planes take place in the complement of this projected active divisor.

Write $M_{0}$ for the radial element at $L$ or a point of $L$. On $U$ its mod-four action, when this is the chosen layer, is $\pm I$. Indeed after reducing modulo two it is the identity, and then $(M_{0}-I)/2$ commutes with the two independent transvections modulo two. In the $V$ case the action on $K[4]$ is the identity modulo two as well. Its diagonal blocks are identity, by the $S_{3}$ centralizer and the trivial $W$ action, and commutation with the displayed transvections kills the lower off-diagonal block. Hence $M_{0}=I+2B$ on this module. The endomorphism $B$ over $\FF_2$ commutes with each projected angular transvection, so it preserves each of the lines $(b,c)$. Its scalars agree on any two with distinct $b$ by their nonzero mutual pairing through $V$, and hence on all the lines by transitivity. Thus in either representation $M_{0}$ sends each of the incident axes to itself with a common sign modulo four. In the $V$ statement, the axis on $K[4]$ is $x/4$ and the conclusion holds for every lift of the indicated mod-two vector.

\subsubsection*{Obtaining a positive radial sign}
If $n_{1}=1$ choose a nodal plane $D$ among the incident planes at a moving line $L$. All other active branches in the mod-four representation are planes, as the single adjacent entry has degree one. In a linear arrangement the sign of radial transport on this axis agrees with angular transport along $D$. Indeed one may take a direction arbitrarily close to $D$, since no other active plane has the same direction in a generic transverse slice. The extra normal winding contributes only a power of the $D$ meridian, which fixes its own axis. Thus a positive sign at $L$ gives the required radial element. If the sign is negative, the normal Hamiltonian quadratic on $D$ from Section~\ref{sec:edges} has $L$ and a second line $L'$ as its two odd components. At their intersection the sign is positive since both wind once. The same comparison works at this point.

Suppose now $n_{1}=4$. Then $n=8$. First all eight chosen planes pass through a common line $L$. Otherwise, at a moving edge every external plane must belong to a moving pencil through at least three external planes, since a different pencil can use at most one plane of the original pencil. Thus four external planes remain. Their moving pencils coincide, since any two share at least two planes. The second pencil contains all four external planes and at most one of the original four. By evenness it contains precisely the four external planes. The two sets of four planes cannot both give $S_{3}$. If their two lines are skew, the vector space splits into two coordinate planes, and the complement upstairs before projectivization is a product of the two planar central complements. If the lines intersect, take their spanning plane as the hyperplane at infinity. This leaves two sets of parallel affine planes in distinct directions, whose complement is the product of two punctured affine lines and an affine line. In either case the indicated open complement surjects on the projective complement group, and the two moving groups commute, a contradiction.

The complement of the eight planes maps to the punctured pencil with affine-plane fibres. Its three-sheeted $S_{3}$ cover of nonzero directions is induced from a connected trigonal cover $Y$ of the pencil. Its completion has eight simple branch points, hence $2g(Y)-2=-6+8=2$ by Riemann--Hurwitz.

Consider an adjacent weight-two prime $F$. At its general point the direction of the adjacent square in the chosen layer is nonzero. For $U$ this follows from exact divisibility and for $V$ from $a=0$ in the two cases where we use $V$. This direction is preserved along the smooth general locus of $F$, since such transport centralizes the meridian. For the $V$ calculation, use the image line of the correction divided by two on $K[4]$, then project onto $V$. Consequently, unless $F$ is a pencil plane, projection to the pencil lifts rationally from $F$ to $Y$.

Set $d=\deg F$ and $m=\operatorname{mult}_L F$, with $m=0$ if $L$ is not contained in $F$. Then three divides $d-m$. In fact the sections by general planes of the pencil, after removal of $mL$, have degree $d-m$. On the normalization of $F$ the lift is defined away from finitely many points by properness of $Y$. Over a general parameter each residual component maps to one of the three points of $Y$ in its fibre. The total degrees in these three groups agree by transitivity, and each is positive since the lift is dominant. Equivalently one may resolve the rational maps and subtract the fixed divisorial part before taking their Stein factorization. If $d\le 3$, a general plane section of $F$ has geometric genus at most one and dominates $Y$, which is impossible. Hence $\deg F=4$ and no other adjacent prime occurs. Since the projection is nonconstant, $4-m$ is a positive multiple of three, so $m=1$.

In this quartic case $F$ is smooth at a general point of $L$, and its tangent-plane map there is constant. Otherwise that map lifts rationally from $L$ to $Y$, since projection to the pencil extends generically along $L$ on $F$ by cancellation of the fixed curve, and the rational lift to the proper curve $Y$ also extends. This is impossible for a rational line. We can therefore choose an incident plane $D$ such that at every $p$ on $L$
$\operatorname{mult}_p(F|_D)-\operatorname{mult}_p F\le1$.
Discard the constant tangent plane. In a remaining plane write $t=0$ for $L$. The first coefficient of $F$ in $t$ is then a nonzero multiple of the same binary cubic on $L$, since the two normal derivative cubics are proportional. At smooth points of $F$ on $L$ the excess is zero. A singular point with excess at least two has multiplicity exactly two on $F$, and multiplicity four on $F|_D$. This requires a triple root of the binary cubic, hence at most one point. The quadratic initial form there must vanish identically on $D$, excluding at most two more planes. We have eight choices. If all adjacent primes are planes no such argument is needed.

For this $D$ the common radial sign is again the angular sign on $D$, at $L$ and at its points.  In a general two-dimensional slice with $D$ given by $s=0$, take coordinates $t$ along $D$ and $q=s/t$ in the blowup. Compare radial circles at small fixed $q$ and at $q$ sufficiently small relative to the radius in $t$ that one is computing angular sign about the centre in $D$. The other chosen planes cause no crossing. After dividing the adjacent equation by the multiplicity power of $t$, its restriction to $q=0$ has order precisely the displayed excess. At order zero there is no crossing. At order one the equation is $t=h(q)$ with $h$ holomorphic and not identically zero. Its modulus on a sufficiently small generic ray decreases strictly towards zero. Thus at most one conjugated adjacent square intervenes. Such a square cannot send the chosen primitive axis to its negative modulo four. Its nonzero correction would be twice a vector pairing oddly with that axis on the chosen layer, whereas the correction for a sign change is twice the axis. Transport of the projected axis in this comparison is unchanged modulo two. This proves sign agreement. The same two-line argument at the normal Hamiltonian quadratic now supplies a positive radial sign at $L$ or at a point of $L$.

\subsubsection*{Ruling out a positive sign}
Use the lattice $\Lambda$ in the $U$ case. In the $V$ case use the stable intermediate lattice
$\Gamma=\Lambda+\tfrac14V+\tfrac14W$,
the inverse image of $K[4]$ in the $\lambda$-dual lattice. In either lattice reduction modulo two has a filtration with diagonal factors $U,V,W$ reduced modulo two, the $W$ factor being trivial. This follows from the elementary divisors on $\Lambda$. On $\Gamma$ the quotient $V/2$ is given by the $V/4$ coordinates modulo two, the kernel is represented by $U$ and $W/4$, and the two actions there are the original $U$ action and the trivial action. These statements also follow entry by entry from the transvection formula. Write $\Lambda _{0}$ for the lattice in use. In both cases there is thus an equivariant quotient onto the chosen rank-two mod-two layer.

Let $P$ be the commutator of two angular lifts acting by noncommuting transvections on that quotient. It commutes with $M_{0}$ and has order-three reduction on the quotient. Over $\ZZ _{2}$ let $J$ be the Fitting summand of $\Lambda _{0}$ on which $P-1$ is invertible, obtained by lifting the relatively prime characteristic factors modulo two. This summand maps onto the chosen layer, and is stable under $M_{0}$. It has rank at most four, since $P$ acts trivially on $W$ modulo two. There is no $M_0$-invariant vector on $J$ since the radial invariant-cycle lemma of Section~\ref{sec:edges} makes every such vector invariant under $P$.

There is a surjection from $J$ onto $(\ZZ /4)^{2}$ killing $(M_{0}-1)J$. In the $U$ case use the two $U$ coordinates, by positive radial sign. In the $V$ case take two transported top vectors $x_{i}=(4u_{i},b_{i},c_{i})$ with independent mod-two $b_{i}$ among the angular directions. Use the two functionals $\lambda (x_{i},-)$ on $\Gamma$. They are integral there and reduce to the pairings with $b_{i}$ on the chosen layer. Positive sign gives $(M_{0}-1)x_{i}$ in $4\Lambda$, and $\lambda (\Lambda ,\Gamma )$ is integral, proving the required vanishing by symplecticity. In both cases surjectivity follows by reduction modulo two.

Every eigenvalue $\xi$ on $J$ is a root of unity different from one and satisfies $\ord_{2}(1-\xi )\le 1$, with equality only at $-1$. The determinant bound therefore forces rank four and all eigenvalues $-1$. The cokernel has order sixteen over $\ZZ_2$ and maps onto $(\ZZ/4)^2$, so that map is an isomorphism. The Smith factors of $M_0-1$ on $J$ are exactly $1,1,4,4$. Hence $N=M_{0}+1$ on $J$ has rank two modulo two and rank two over $\QQ _{2}$, since $N^{2}=0$ by weight-one monodromy. The complementary rank-two Fitting summand has identity reduction for $M_{0}$, since the only remaining diagonal factor is $W$. More explicitly the characteristic factors of $P-1$ on $U,V$ must both be invertible mod two by the rank count, leaving just $W$ on the nilpotent part. The splitting is symplectically orthogonal, since reciprocal eigenvalues of $P$ have the same reduction property. Thus $M_{0}$ on the complement has eigenvalues either both one or both minus one. Indeed a pair different from one forces the same determinant bound in rank two.

On the rational generalized minus-one space of $M_{0}$ let $B$ be the image of $M_{0}+1$, of dimension $b_{0}=2$ or 3. It is isotropic and the angular lifts act on its lattice by a finite group preserving the definite monodromy form. To see that every one of the at least four chosen directions acts nontrivially on $B$, consider the angular group on $\Lambda _{0}$ modulo two. Both $U$ and $V$ are simple nontrivial factors, since $P$ is their nonidentity commutator and each image is therefore $S_{3}$. The primitive filtration by $B$ and its symplectic orthogonal has outer factors $B$ and its rational dual, with a middle term of rank at most two. Modulo two the outer terms have dual semisimplifications, since commensurable stable lattices have the same composition factors on reduction. This last fact follows also by inserting one stable lattice into the other and cancelling the composition factors of the finite quotient modulo multiplication by two. Each nontrivial simple plane is self-dual. If either occurs in an outer factor, it occurs also in the opposite one. If neither occurs there, the middle term must have rank at least four. Thus the two planes occur one in each outer factor and are isomorphic as angular modules. Thus the chosen plane occurs on $B$ and every indicated transvection direction acts nontrivially there.

We give the analytic count for this spectrum, using the period estimates and maximum principle of Subsection~\ref{sec:edges-sub3}. The $b_{0}$ toric A-periods on $B$ have exponent $1/2$ and positive definite logarithmic metric coefficient. Their leading derivative rows are homogeneous of degree $-1/2$ in normal coordinates. Complete them by a remaining row if necessary, dropping the logarithmic B-periods in the terminology of normalized period matrices. With the notation of Subsection~\ref{sec:edges-sub3}, each projected row is $r^{\alpha-1}(J_\alpha+O(r))$ with $\alpha=1/2$ or $1$. If a nonzero vector lay in the common kernel of the leading rows, its Hodge norm would be $O(|r|^{1/2}\sqrt{\log(1/|r|)})$, contradicting the uniform lower bound. Thus the leading derivative matrix is invertible. Here we spell out how to use the inverse columns when a further row is present.

\begin{enumerate}
\item At a point with $b_0=3$ all rows are toric and the inverse columns have common metric scale $|r|^{1/2}/\sqrt{\log(1/|r|)}$.
\item At an edge the moving span has dimension at most four. Since $2b_0\le4$, we have $b_0=2$ and a fixed longitudinal direction. Use the two transverse rows. By closedness their longitudinal coefficients after division by $r^{-1/2}$ are $O(r)$. Thus the inverse column of the fixed row projects to $O(r)$ in the normal plane and gives no term at the preceding scale.
\item At a point with $b_{0}=2$ the third row is a pure or toric row of exponent one on a plus-one block, or a pure row of exponent $1/2$ on a further minus-one block. Its inverse column dominates the two toric columns even in the tie of exponents, because a pure inverse column has no logarithmic denominator. By the rank-one constancy test of Subsection~\ref{sec:edges-sub3}, its limiting physical direction is a constant line, since the homogeneous degree is zero or $1/2$. In the tie the same test applies to the limiting rank-one norm after division by $|r|$, the toric terms tending to zero by the logarithm. In the case of a dominating toric column of exponent one, multiply the squared norm by $\log(1/|r|)$ as there.
\par Restrict now to constant cotangent vectors annihilating this fixed line. The leading contribution of the third column disappears. In the flat projected derivative matrix each row, after extraction of its radial power, differs from its leading row by $O(r)$ locally uniformly on regular angular sets. Indeed the retained cycles have finite radial monodromy with only their specified character, so the subsequent exponents increase by integers. Therefore this third contribution is negligible even after dividing the norm by the toric scale. On the quotient by the fixed physical line the two leading toric inverse columns are just the inverse of the two leading toric rows. In particular their angular action is the finite action dual to that on $B$, with no ambiguity from the choice of the third projected row.\end{enumerate}
In all cases the toric inverse columns so obtained are bounded across angular divisors in the monodromy-form metric. Indeed for each constant cotangent vector use the dual Hodge norm divided by the toric scale on a fixed-radius transverse angular disk. Its logarithm is subharmonic, the boundary limits are locally uniform, and the surviving toric metric is positive definite and constant by the weight-one logarithmic period formula. Their determinant is nonzero on the regular angular open and has homogeneous degree $b_0/2$ up to a finite character. On raising to an even power $d$ killing this character it defines a section of $\cO(db_0/2)$ on the projective space of angles. Boundedness excludes poles across the missing directions. Each distinct direction acting nontrivially on $B$ contributes at least $1/2$ in its zero divisor. In a diagonalizing unitary basis each nontrivial eigencharacter contributes its positive fractional exponent by boundedness, and the eigenvalues are real signs or conjugate pairs because the action is real orthogonal. Restrict to a general projective line of angles in the point case and take the whole angle line at an edge. The four directions require degree at least two, exceeding $b_{0}/2\le 3/2$. This proves the angular exclusion.

\subsection{When both extreme weights have nonlinear primes}
There is a nonlinear low prime by the angular exclusion. In the $h=0$ cases, if the $V$ image is cyclic every top half-class is fixed, so all top primes have degree at least four. Otherwise the $V$ angular exclusion ensures a nonlinear top prime. In the $h=2$ case the two entries counted by $h$ give a fixed K3 product with a degree-two prime. We therefore have nonlinear primes at both extremes in every case.

By the ratio-four argument of Section~\ref{sec:parabolic}, the integral parabolic lattice splits orthogonally as $w$ copies of a line of norm two, up to common sign, and the fixed lattice $T$. Only one spanning orbit at each extreme is needed for that argument. Since the global polarization is primitive and symmetric the parabolic lattice is even. For $d=32$ the Riemann--Roch condition makes every norm on the dual of $T$ integral, so that the discriminant form of $T$ has integral values. The signature of $T$ is $(2,r-4)$ for $r=b_{2}$. The normalized Gauss sum is real since the discriminant norms are integral. By Milgram's formula it is $\exp(2\pi i(6-r)/8)$, so $r\equiv2\pmod4$. Since $4\le r\le 8$ by the section and characteristic number inequalities, $r=6$. The row $(10,1,6)$ would have $w=N-10-r=1$, excluded by Subsection~\ref{sec:radon-sub8}. Both remaining rows have $w=4$.

At a nonlinear low prime use the endpoint labels of Section~\ref{sec:endpoints}. Its dual is a curve of degree $m$ with distinct labels in $\Hom(\Lambda ,\FF_{2})$ carrying the full symmetric action on $m$ letters. Their differences span the two-dimensional $U$ dual. Indeed they are generated by the orbit of a nonzero low direction under the global $S_{3}$ action on that dual. Thus $m=3$ or 4. Every low meridian acts nontrivially on the labels, since it acts nontrivially on their differences. In particular the hyperplane-section cover of the normalization of this curve has ramification degree at least eight over a generic pencil. This includes any branch at a plane coming from ramification of the normalization map. For $m\le 3$ the ramification degree is at most $2m-2+2g\le 6$ by the plane genus bound. Hence $m=4$.

The four low labels have a common nonzero restriction to $V\oplus W$ modulo two, since their differences span two dimensions and they span three. In the case $h=2$ this restriction annihilates every weight-four vector. For $b$ odd this follows from preservation of the common restriction, since a weight-four transvection acts on $V\oplus W$ modulo two by adding $\langle -,b\rangle v$. For $b$ even the corresponding prime is the nonlinear quadric already identified. Its generic meridian is unbranched on the low hyperplane-section cover, since the only nonlinear branch prime is the dual of that low curve. Hence it fixes each low label, which gives the same vanishing on $v$ by the primitive transvection formula. Thus the reductions of the weight-four vectors span at most three dimensions, contradicting rank four of $2S$.

It remains to consider $h=0$. If $V$ acts cyclically, a high half-class on a nonlinear prime is fixed, so that prime has degree two by Lemma~\ref{lem:high-labels-six}. This contradicts the lower bound of four on the degree already proved for odd $b$.

Thus $V$ acts through $S_{3}$. Use the high endpoint labels on one nonlinear weight-four prime. Their ambient space is $\Lambda ^{s}/2\Lambda ^{s}$, with $\Lambda ^{s}$ the inverse image of $R$ in the $\lambda$-dual lattice. The image of a weight-four vector here is precisely its $V$ projection $b$. Indeed $W/2$ is fixed and the $U$ coordinates are multiples of four. Also $V$ modulo two injects, since any nonzero $V$ half-class pairs nonintegrally with some weight-four generator of $S$, by the span of the $b$ directions. In particular the high label is nonconstant, since the transvection at the marked collision changes it by this nonzero class. The difference span of the labels is the $V$ plane. To see this, the differences across transpositions of the nonlinear prime are the conjugates of $b$, and these transpositions generate the full symmetric group on the labels by normal generation inside that symmetric group. The actions on this plane are trivial for weights one and two and are precisely the indicated transvections at weight four.

The high dual curve therefore has degree three or four. Indeed in the full permutation action a relation other than the sum would identify two labels by subtracting its transposed relation. Thus the dimension of the difference span is at least $m-2$ and at most $m-1$ for $m$ labels. As before every one of the eight weight-four meridians acts nontrivially on this plane and contributes ramification. Hence the degree is four.

Finally use Subsections~\ref{sec:radon-sub7}--\ref{sec:radon-sub10}. The orthogonal short-root lines give signed labels of squared norm $1/2$ in the dual parabolic lattice, so the scalar in \eqref{eq:orbit} is one. Evaluation cannot have rank two since $4w=16>3\cdot 4$ by the Hodge index bound. At rank one the two distinct degree-four dual curves consume at least eight branch points of the curve on the unsigned surface, by the signed tangency calculation of Subsection~\ref{sec:radon-sub10}. This is exactly the case $w=4$ and branch degree at least eight excluded there, including the possibility of a nonzero anti-invariant Albanese. This proves the assertion for all $M\le 4$ in the numerical list.

\section{\texorpdfstring{Type $(1,4,8)$ with maximal weight eight}{Type (1,4,8) with maximal weight eight}}\label{sec:148M8}

We exclude $M=8$ for the type $(1,4,8)$ by distinguishing the two possible actions on the three principal quotients.

Assume the model of Proposition~\ref{prop:rank2} and local conventions of Section~\ref{sec:arithmetic}, Section~\ref{sec:parabolic}, Section~\ref{sec:edges} and Section~\ref{sec:124M4}. Suppose the generic fibre is simple and at least one entry has weight eight. Allow arbitrary linear components at every weight, along with II and III. Use the normalization, minimum irregular degree four, and fixed-fourfold conclusions of Section~\ref{sec:fixed4} and Section~\ref{sec:fixed_small}. We prove that this case is impossible. Write $\Lambda =U\oplus V\oplus W$ of scales 1,4,8. Let $n_{i}$ count formal entries of weight $2^{i}$. We use
\displaybox{8n_0+4n_1+2n_2+n_3=96,\qquad12\mid H=n_0+2n_1+4n_2+8n_3.}
Here $H$ is the sum of the formal weights, and the divisibility follows from Riemann--Roch as in Section~\ref{sec:1216small}. The action on $U$ modulo two implies $n_{0}$ is even. Each lowest node or III gives one transposition and each lowest II gives a three-cycle.

On the top Jordan layer $W$ mod 2, only weight-eight entries act, by a transvection per node or upper III entry and a three-cycle per top II point. This follows from the elementary divisors and the local formula below. We treat first the case of a transitive subgroup on the three nonzero vectors. This requires $n_{3}\ge 4$ since $n_{3}$ is even by the reciprocal sum, and if $n_{3}=2$ the meridian product allows only two equal transpositions.

\subsection{Conventions for the binary cases}
Use the fixed subgroup of symplectic translations $R=S^{\perp }$ in the polarization kernel $K$, with $S$ generated by the images of $T-1$. We use $R$ for a block of a principalized lattice only in the theta calculation below. An entry $v$ of weight $g$ contributes $v/g$ to $S$. At III the two entries are $e$ and $v=(T-1)e$ with weights $g$ and $2g$. The pairing has absolute value $2g$. In the convention with positive transvection $z\mapsto z+\lambda (z,e)e/g$ the two formal transvections, first for $e$ and then for $v$, multiply to the actual $T$, since $Te=e+v$ and $Tv=-2e-v$. At II the analogous basis has the same weights $g$ and pairing of magnitude $g$. It gives $Te=e+v$ and $Tv=-e$. Reversing the common sign convention reverses the alternating form.

At a nodal stratum the lattice is $v^{\perp }/\ZZ v$ and its degree is $d/g$. The toric stabilizer meets the polarization kernel in $\langle v/g\rangle$. At III with moving rational plane $E$, the stratum is obtained from its abelian complement by projecting the original period lattice onto $E^{\perp }$. Indeed the gluing subgroup is of order two and the additive elliptic special point is fixed by the gluing translation. It follows that $v/2$ fixes the stratum. This is the nonzero gluing class because $(T-1)^{-1}\langle e,v\rangle$ is obtained by adjoining $v/2$. The projected form is integral, since on the active projection the elementary divisor is $g$. The direct sum of the two projected lattices contains the original lattice with index two, so the projected complementary degree is $d/(2g)$. The fixed singular stratum at each such prime is the general fibre of a unique fixed fourfold whenever the indicated torsion element is globally fixed. This follows from the irreducible stratum and the symplectic fixed-component argument of Section~\ref{sec:fixed4}. The binary cases here have globally induced primitive polarization since the second elementary divisor is even.

\subsection{Two products}
Let $\Pi =U+V/2+W/2$, of type $(1,1,2)$. It is stable, for example $\Pi /\Lambda =K[2]$, $K$ the polarization kernel. On $\Pi$ mod 2 write the radical as $W'$, identified with $W$ mod 2. The quotient modulo the radical splits as $U\oplus V'$, $V'$ identified with $V$ mod 2, and both planes are preserved. For each nonzero $r\in W'$ take the principal quotient $\Gamma _{r}=\Pi +\ZZ r/2$ (using a primitive lift in $W/2$). Its mod-two space is $U\oplus R$, where $R$ contains the nonzero image $\eta$ of $W'$, and $R\cap \eta ^{\perp }$ modulo $\eta$ is $V'$. In the transitive case the three quotients form one monodromy orbit. The stated $U$ is the image of $U$ inside $\Pi /2\Pi$, preserved even before reducing modulo $W'$ by the following local tables.

Take all six even theta constants on each $\Gamma _{r}$ corresponding to $q$ odd on $U$ and odd on $R$. On each quotient separate the two with $q(\eta )=0$ and the four with $q(\eta )=1$. Denote the respective products over all quotients by $C$ and $F$. Thus their upper bounds on the degrees are 12 and 24. The six constants in $C$ are pullbacks from three bases of a single two-dimensional theta pencil on $\Pi$, with semicharacter trivial on the radical and odd on both $U$ and $V'$. By Lemma~\ref{lem:even-pencil-six}, at most one factor of $C$ can vanish identically, which the transitive permutation of the three quotients precludes.

If a factor of $F$ vanishes identically, one of the quotients $J_r$ is a hyperelliptic Jacobian with effective even refinement $q$ satisfying $q(\eta)=1$. Hence $\eta$ is a Weierstrass difference and the stabilizer of a component of the pencil base locus determines $r$ uniquely by Section~\ref{sec:11c}. This contradicts transitivity. Thus $F$ is generically nonzero as well.
At a node of weight $g$, write $v$ for the primitive moving vector and $b$ for its $V$ component, $c$ for its $W$ component. The contributions below are summed over all three quotients and given in quarter units.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllll@{}}\toprule
$g$ & $x$ primitive on $\Gamma _{r}$ & width & $C$ & $F$ \\ \midrule
1 & $v$ & 1 & 3 & 6 \\
2, $b$ odd & $v/2$ & 2 & 0 & 6 \\
2, $b$ even & $v/2$ & 2 & 6 & 4 \\
4, $b$ odd & $v/2$ & 1 & 3 & 3 \\
4, $b$ even & $v/4$ if $r=c$, $v/2$ otherwise & 4 or 1 & 2 & 6 \\
8 & $v/4$ if $r=c$, $v/2$ otherwise & 2 or $1/2$ & 1 & 5 \\
\bottomrule\end{tabular}\end{adjustbox}}

Here odd means nonzero modulo two, and comparison with $c$ uses its reduction. At weights 2 and 4 with $b$ even the $U$ component divided by the weight is odd by exact divisibility. At weight 2 with $b$ odd this is also true. At weight 4 with $b$ odd the $U$ component disappears on $\Gamma _{r}$ mod 2. These facts give the vectors and widths $2^{2k}/g$ for $x=v/2^{k}$. In the final row the half-width quotients are taken after a double base change and the orders divided by two.

For the table, one characteristic contributes $1/8$ of the width if $q(x)=1$, by Fourier expansion. On the first four rows the $R$ component of $x$ lies in $\eta ^{\perp }$. When its $V'$ projection is nonzero, exactly half the $F$ factors per quotient have $q_{R}=1$ there, whereas the $C$ factors both have value one. If that projection is zero, the $R$ component is either zero or $\eta$. At weight 2 with $b$ even it is zero only on the matching quotient. In the last two rows it is $\eta$ on each nonmatching quotient. On a matching quotient it pairs oddly with $\eta$, so precisely one of the $C$ factors and three of the $F$ factors have $q_{R}=1$ there. Indeed, the plane spanned with $\eta$ is nondegenerate, and an odd genus-two refinement is odd on exactly one of the two complementary planes. On the matching quotient $q_{U}(x_{U})$ is one at weight 4 and zero at weight 8. This proves the table.

\subsection{Additive estimates}
At II of weight less than eight the active plane has weight one or four. A middle II is impossible since all pairings of two weight-two vectors lie in $4\ZZ$. The lower or higher active plane embeds in $\Gamma _{r}$ as a split unimodular plane, unchanged or halved, respectively. Modulo two the first is $U$ and the second lies in $R$, projecting isomorphically to $V'$ and allowing $\eta$ components. At a III with $e$ the lower entry and $v=(T-1)e$ the higher one, $|\lambda (e,v)|$ is the higher weight. At weights 1,2 take $z=e$ and $y=v/2$. At weights 2,4 take $z=v/2$ and $y=e/2$. These give a unimodular active plane in every $\Gamma _{r}$. $T$ on this plane reduces to the transvection in $z$. For weights 2,4 both $V$ components are odd and independent modulo two by the pairing. These checks also verify the stability statements above. For reference, acting on an arbitrary vector $x$, the correction $Tx-x$ in coordinates $e,v$, up to simultaneous sign conventions from $\lambda$, has coefficients
\displaybox{\lambda(x,e)/g,\qquad\lambda(x,e)/g+\lambda(x,v)/(2g)}
with $g$ the lower weight.

Use the stable Hodge and closed period estimates of Section~\ref{sec:114}. For a point of order $m=6$ or 4, $C$ and $F$ contribute at least $3/m$ and $6/m$ respectively in ordinary units. Each active-odd characteristic adds at least $(m-1)/m$. At lowest II all factors are active-odd. At higher II all six $C$ factors and three $F$ factors are active-odd. At III of weights 1,2 the $C$ factors are all active-odd when $b$ is even for the middle vector, and none when $b$ is odd. There are four active-odd $F$ factors when $b$ is even and six when $b$ is odd. Indeed $q(z)=1$ always, and $q(y)=1$ precisely when $q_{R}(y_{R})=0$. At III of weights 2,4 there are no active-odd $C$ factors, while precisely three $F$ factors are active-odd, by evaluating on $z_{R},y_{R}$ which project to a basis of $V'$. All these lower bounds dominate the sum of the two formal rows, separately in each product.

At top II the active plane splits in $\Lambda$. On $\Pi$ it has degree two and its reduction mod 2 gives the radical. Each $\Gamma _{r}$ gives a split unimodular active plane after the base change, with $\eta$ on the plane. The Hodge loss $1/2$ covers the two formal entries for $C$. For $F$ there are three active-odd factors on each quotient, giving a contribution of at least $1+9\cdot 5/6$.

At a III of weights 4,8 the matching quotient is fixed, the other two exchanged. On the matching quotient the active plane has symplectic basis $z=e/2$, $y=v/4$, both reducing into $R$ with $y$ pairing oddly with $\eta$. If $b=e_{V}$ is odd then $z$ has nonzero $V'$ projection and one $C$ factor and two $F$ factors are active-odd. In fact $\eta$ projects nontrivially to both this active plane and its orthogonal inside $R$. If $b$ is even, both $e_{W}$ and $v_{W}$ must be independent modulo two by $\lambda (e,v)=\pm 8$. Thus $z$ reduces to $\eta$ and three $F$ factors are active-odd. In the latter case $e/2$,$v/2$ in $\Pi$ give a symplectic plane of degree two reducing onto the radical. It is split since its pairings with $\Pi$ are even, so all three quotients have an active elliptic factor after base change with $\eta$ in that factor. On either nonmatching quotient complete $\eta$ to an active symplectic pair with $y'$. The $R$ projection of $y'$ pairs oddly with $\eta$, so three of the four refinements in $F$ take value one on this projection. A possible nonzero $U$ projection interchanges zero and one in the four values. Thus at least one factor per nonmatching quotient is active-odd, even if the active plane is not contained in $R$. On the two nonmatching quotients when $b$ is odd the Hodge loss alone suffices for both products ($1/2$ for $C$ and one for $F$). One only needs holomorphic stable theta expansions there, even if there is no split elliptic factor. These estimates dominate both products' two formal rows.

\subsection{Consequences of the two degree bounds}
Let $a$ count weight-two entries with $b$ even, and $h$ count weight-four entries with $b$ even. In the transitive case the table gives
\displaybox{3n_0+6a+3n_2-h+n_3\le48,\qquad6n_0+6n_1-2a+3n_2+3h+5n_3\le96.}

Adding the first and three times the second, then eliminating $n_{1}$, yields
$15n_0\ge96+3n_2+8h+\tfrac{23}2n_3$.
Since $n_{3}\ge 4$, $n_{0}$ is even and $n_{0}\le 10$, this forces $n_{0}=10,n_{3}=4,n_{2}\le 2$. By the reciprocal sum $n_{2}$ is even and $n_{2}=2$ would have $H=54$. Thus $n_{2}=0$ and $n_{1}=3$. Put $S=\sum_T(T-1)K$ as in Section~\ref{sec:arithmetic}. Two highest generators $v/8$ with independent $W$ components span a symplectic subgroup of order 64. Their integral numerators have elementary pairing eight times a 2-adic unit, so use them over $\ZZ _{2}$ as the new orthogonal W-block, with the lower two blocks on its complement. Such a splitting exists since each of these two vectors has divisibility eight. By the finite complex in Section~\ref{sec:parabolic}, $|S|^2$ divides $2^{3+12}$. Thus $|S|\le128$ and $S$ modulo this $W$ subgroup has order at most two. In particular the complementary projection of each $v/8$ has order dividing two. In the new basis this says $v_V\in4V$.

\subsection{The last transitive profile}
We have $n_{3}=4$, $n_{2}=0$, $n_{1}=3$ and $n_{0}=10$. The two degree bounds read $34+6a\le48$ and $98-2a\le96$, hence $a=1$ or $2$. The latter contribution is at least $94$ quarter units, or $47/2$ in ordinary units. Hence there are no additive components. Indeed a low II, a top II or a III with weights 1,2 adds more than $1/2$ to the formal $F$ contribution by the preceding computations.

In the adapted splitting, $V'\subset\Gamma_r/2\Gamma_r$ is fixed pointwise under transport between the three quotients. Indeed a vector of $V'$ is represented by $d/2$ with $d\in V$. The correction at a node of weight $g$ and vector $v=(v_U,b,c)$ is $2\langle d,b\rangle v/g$, using the unimodular pairing on $V$. At $g=1$ it is even. At $g=2,8$ the coefficient is integral, since $b\in4V$ at $g=8$, and $v\in2\Pi$ since $v_U\in2U$. These calculations involve only the lattices over $\ZZ_2$.

For each fixed even refinement on $V'$ use the triple of theta constants consisting of that refinement and the odd ones on $U$ and the last principal plane. Each triple is preserved, and all factors occur among $F$, so no factor vanishes identically. The degree bound is six. Low entries contribute at least $30/8$. The four top entries contribute at least $4\cdot (2+1/2+1/2)/8=3/2$ as they have nonzero reduction only on the last plane. There remains $3/4$.

A middle entry with $b$ even contributes $1/4$, as its $W$ component is odd and disappears exactly on the matching quotient. For $b$ odd write $t=1$ if its $W$ component is even and $t=0$ otherwise. On the three quotients together it contributes $(1-t)/2$ if the chosen refinement takes value one on $b$, and $(1+2t)/4$ if that value is zero. This is direct substitution of $x=v/2$ from the table. All odd $b$ agree modulo two, since the projections of $v/2$ to the complementary polarization kernel belong to the same subgroup of order at most two found in the bound for $S$. If $a=1$, two entries have $b$ odd. If $t=0$ for both, use the refinement taking value one on $b$. If at least one $t=1$, use one taking value zero. In either case the total contribution exceeds $3/4$. If $a=2$ use the larger of the two bounds for the single $b$ odd, contributing at least $1/2$, again a contradiction.

\subsection{Nontransitive top action}
All top entries now have the same $W$ direction $r$ and there are no top II points. The two nonmatching quotients are exchanged. Their $C$ and $F$ subproducts are nonzero by the two uniqueness proofs above. On the matching quotient at most one of its six constants vanishes identically. Keep the notation $a,h$ for the counts with $b$ even and use $A,H'$ for those among $a,h$ having $W$ direction $r$. Put $p=n_{0}+2a+n_{2}-h$. The nonmatching $C$ subproduct bound, in quarter units, is
$2p+2(h-H')\le32$.
If the matching $F$ subproduct is nonzero, the full $F$ bound above holds, so that
$\tfrac72n_3\le6n_0+2a-3h-48\le5n_0-32-n_2-2h\le18$.
This uses $n_{0}\le 10$, hence $n_{3}\le 4$. Otherwise the matching $C$ pair is nonzero and three matching $F$ constants remain. Their bounds, respectively in quarter and eighth units, are
\displaybox{p+2H'+n_3\le16,\qquad3n_0+2(n_1-a)+6A+(n_2-h)+3(h-H')+4n_3\le48.}

For the second, at a middle entry with $b$ odd, at least one of two shifted factors remains. With $b$ even all four shifted exactly when its $W$ direction is $r$. At weight four with $b$ odd at least one of two remains, and with $b$ even one may drop the matching shift entirely but retains three nonmatching shifts. At weight eight at least two of three remain. The additive estimates apply to the matching and nonmatching products separately. At a III of weights $4,8$ the distinction between matching the top and matching the lower entry matters. If $b=e_V$ is even then $e_W$ and $v_W$ are independent modulo two. Thus the quotient indexed by $r=v_W\bmod2$ does not match $e_W$. The formal contributions for $C$ on that quotient and on the other two together are $1/4$ and $1/2$, respectively, exactly their Hodge losses. For $F$ on the other two the formal contribution is $1+1/2$, covered by the Hodge loss one and at least one active-odd factor. If $b$ is odd then the two other quotients contribute $1/2$ and one for $C,F$, respectively, and on the matching quotient an active-odd $C$ factor supplements the Hodge loss. In particular for the three remaining $F$ constants at a higher II of weight four one can lose the sole active-odd constant, but the Hodge loss $1/4$ equals the formal bound. At III of weights 2,4 the Hodge loss $3/8$ similarly suffices. At III of weights 1,2 remove at most one active-odd factor from the counts 4,0,2 according as $y_{R}$ equals zero, $\eta$ or a vector with nonzero $V'$ projection. At III of weights 4,8 there is still at least one active-odd factor and the contribution is at least $3/8+3/4$. These bounds dominate the indicated rows. Eliminating $n_{1}$ in the last inequality and applying the first yields
$\tfrac72n_3\le n_0+2a-6A-2h+3H'\le16-n_2-h+H'-n_3-6A\le16-n_3$,
whence $9n_3\le32$. Since $n_3$ is positive and even, $n_3=2$.

For use below, we record $n_{1}+2n_{2}+3n_{3}\le 17$. In both cases $n_{2}-h$ is even by the permutation action on $V'$. The nonmatching $F$ bound is
$2n_0+2n_1+n_2+h+n_3-2A\le32$,
hence $A\ge 8-n_{0}+n_{3}/4+h/2$. If $F$ is complete then $5n_{0}\ge 32+n_{2}+2h+7n_{3}/2$, forcing $n_{0}=10$ (at $n_{3}=2$ both $n_{2},h$ are odd). If the matching $F$ factor is missing then $n_{3}=2$ and $n_{2}\le 7-6A$ as above. So $n_{0}\le 8$ would force $A\ge 1$, $n_{2}=1$, $n_{0}=8$ by the lower bound for $A$. This gives $H=42$, impossible. Thus always $n_{0}=10$. Now
\[
 4n_1+2n_2+n_3=16,\qquad H=10+2n_1+4n_2+8n_3\equiv0\pmod{12}.
\]
The options for $(n_{1},n_{2},n_{3})$ are $(1,5,2)$, $(3,1,2)$, $(1,4,4)$, $(3,0,4)$. In the third option $F$ is complete, $h=0$ and $a\le 1$, whereas the matching $F$ product requires
$2n_0+2n_1-2a+4A+n_2+h+3n_3\le32$,
an impossibility. The three remaining options give the claimed bound.

\subsection{Fixed fourfolds in the nontransitive case}
All top vectors have the same half-class $h_{8}=v/2$, globally fixed. It pairs integrally with every generator $e/g$ of $S$ from Section~\ref{sec:parabolic}, by divisibility eight and $\lambda (v,v')\in 16\ZZ$ for top vectors with the same $W$ direction. At a node and at a III this involution fixes the singular abelian stratum, by the local model above. The induced polarization there has type $(1,4)$. Indeed at a node use $v^{\perp }/\ZZ v$, which has degree four and still contains an odd pairing. For this, correct both basis vectors of $U$ over $\ZZ _{2}$ by $W$ vectors to make them pair trivially with $v$. At III take the projected complement of the moving plane as above. Projecting the two $U$ vectors alters their pairing by multiples of four, since $e_{U}\in 4U$ and $v_{U}\in 8U$. The degree is again four. This excludes an IHS fixed component by the possible fourfold polarization ratios.

By the lower bound of four on the degree in Section~\ref{sec:fixed4}, an irregular base would require a single irreducible quartic with $n_{3}=4$ and hence $(n_{0},n_{1},n_{2})=(10,3,0)$. The matching $F$ is complete and its bound gives $38-2a+4A\le 32$, so $a=3$. Thus all weight-two generators of $S$ lie in $W[2]$. All top generators agree up to sign modulo $2S+W[2]$. Indeed their numerators form one monodromy orbit up to sign, the lower corrections on top generators land in $W[2]$, and every top correction is even times its top generator since top pairings are multiples of sixteen. Thus $S$ is generated by one top generator and $S\cap W[2]$, by reduction modulo $2S$. Four times the top generator already lies in $W[2]$, so $|S|\le 16$. Hence $k\ge 64$, impossible by the section inequality with $x=4$ and $D=32$.

Every top divisor therefore corresponds to a K3 product. By the involution case in the proof of Proposition~\ref{prop:fixed-product-six} there is at most one such product for the same involution. Its degree is a multiple of two by the pullback of the hyperplane on its base $\PP^1\times \PP^1$. It must be degree two or four. In the latter event it is still a single K3 product, which is all that is needed below.

By Section~\ref{sec:fixed4} the fixed group $R$ has no element of order four, hence contains only two-torsion, or equivalently $S$ contains $2K$. By the preceding estimate and the product relation $|S|^{2}$ divides $2^{17}$. Therefore $|R|=2^{10}/|S|\ge 4$. Thus the nontrivial quotient $R/\langle h_{8}\rangle$ acts faithfully by translations on the generic elliptic product of this fixed component. The kernel on the product is precisely $\langle h_{8}\rangle$, since the normal representation to a fixed fourfold embeds any finite elementary abelian pointwise stabilizer in $SL_{2}$ and it already contains $-1$. The induced polarizations on the two elliptic factors have degrees one and four since the polarization splits on the K3 product. Accordingly a nontrivial element $g$ of this quotient is trivial on the degree-one factor and has a symplectic involution on the other, because it preserves the line bundle and acts over the base.

Along each of its fixed K3 factors exactly one of $g,gh_{8}$ fixes a second fourfold through this K3. Indeed $g$ acts by minus on the normal pair in the product and by a sign on the transverse ambient normal pair, while $h_{8}$ acts by minus on just that latter pair. It cannot be IHS. To check all possibilities, a weight-four stratum has degree eight and the top stratum was treated above. The only remaining possibility is a weight-two stratum for a node or a III of lower weight one. Its fixing involution is $v_{2}/2$. If $b$ is even, this lies entirely in $W[2]$, and invariance forces it to be $h_{8}$ by pairing with $v/8$. If $b$ is odd, the induced form has degree 16 with some pairing of valuation exactly one, excluding a square polarization of type $(4,4)$. For a node choose $y\in V$ with $\lambda (y,v_{2})$ four times a unit. The $U$ projection of $v_{2}$ is twice a primitive $u$ over $\ZZ _{2}$. Choose $x\in U$ with $\lambda (x,u)=1$. In the perpendicular lattice the pair $u$ and $y-(\lambda (y,v_{2})/2)x$ has the required valuation. At III the correction to $\lambda (x,y)$ under projection has numerator $\lambda (x,e)\lambda (y,v_{2})-\lambda (x,v_{2})\lambda (y,e)$ and denominator two. Choose $x\in U$ with $\lambda (x,e)$ odd and $y$ as before. The numerator is four times a unit. This proves the exclusion.

In either the product or torus-covered alternative for the second fixed fourfold the fixed K3 has trivial normal bundle within that fourfold. On a K3 product this follows from preservation of the two pencils by a symmetry over the base, and on a product cover with a torus any lifted K3 is a factor. The two normal pairs are complementary simultaneous eigenspaces of $g,h_{8}$ along the K3. This gives trivial normal bundle for the K3 in $X$, impossible by the fixed-locus argument of Section~\ref{sec:fixed4}. This concludes the nontransitive case.

\section{Degree 64 and maximal weight four}\label{sec:higher4}

We exclude $d=64$ and $M=4$ by comparing the discriminant of the parabolic lattice with the local restrictions on the three polarization types.

Use the model of Proposition~\ref{prop:rank2}, the parabolic and Radon lattices, the angular period estimates, and the fixed-fourfold tests. We use also the lower bound of four on the degree for irregular bases, the exclusion of $w=1$, and Lemma~\ref{lem:six-integral-labels}.

Write $K=\Lambda^\vee/\Lambda$, $S$ for the subgroup generated by the transported entries $v/g$, and $R=S^\perp$ of order $k$ for the fixed translation group. The polarization degree $d=64$ gives $T=9$, $48\Delta=27$, and the polarization multiplicity is one. The counts $n_0,n_1,n_2$ at weights one, two and four satisfy $n_0\in 2\ZZ$ and
\displaybox{4n_0+2n_1+n_2=36,\quad H=n_0+2n_1+4n_2,\quad
 n_0\ge4,\quad N=n_0+n_1+n_2\ge16.}
As $k\ge|4K|\ge16$, apply Lemma~\ref{lem:six-bound} at $r=4$ with $D=27$ and $x=H/16$. The bound on $k$ is
\[
 \left\lfloor 24\left(\frac{5x^3}{216}+\frac{8x}{57}(1-3x/8)^2\right)^{-1}\right\rfloor.
\]
The expression inside the inverse increases for $x\ge66/16$ and at $x=66/16$ is $8745/4864>24/16$. Since $H=144-15n_0-6n_1$ is divisible by six, $H\le60$. Substituting $n_2=36-4n_0-2n_1>0$ into $N\ge16$ gives $n_1\le20-3n_0$. Thus $n_0=4$ with $4\le n_1\le8$, or $n_0=6$ with $0\le n_1\le2$. This gives the table below. The last column applies only to type $(1,8,8)$ and is proved below.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}llll@{}}\toprule
$(n_0,n_1,n_2)$ & $H$ & upper bound on $k$ & lower bound on $k$ for $(1,8,8)$ \\ \midrule
$(4,4,12)$ & 60 & 18 & 32 \\
$(4,5,10)$ & 54 & 25 & 128 \\
$(4,6,8)$ & 48 & 38 & 128 \\
$(4,7,6)$ & 42 & 57 & 512 \\
$(4,8,4)$ & 36 & 88 & 256 \\
$(6,0,12)$ & 54 & 25 & 64 \\
$(6,1,10)$ & 48 & 38 & 256 \\
$(6,2,8)$ & 42 & 57 & 256 \\
\bottomrule\end{tabular}\end{adjustbox}}

\subsection{Type \texorpdfstring{$(1,2,32)$}{(1,2,32)}}
Now $|4K|=64$, leaving only $(4,8,4)$ and forcing $k=64$. Thus $R=4K$ and $S=(4K)^\perp=K[4]$. The subgroup $2S$ has rank two, coming from the scale-32 plane. Write the plane decomposition as $U,V,W$ in ascending scale. A highest vector has the form $v=(4u,2b,c)$. Its half-class $h=v/2$ is invariant by pairing against all generators of $S$, and the prime is nodal or upper III since highest mutual pairings are divisible by eight.

Each such prime must have degree at least four. In fact $4K\subset R$ supplies an order-four element, excluding a fixed K3 product. If $b$ is even, $v/4$ is fixed as well by the pairing test. The prime is then nodal, and the order-four fixed-fourfold theorem excludes an irreducible holomorphic symplectic fixed component. If $b$ is odd, the stratum of polarization degree sixteen has odd pairing. At a node correct a basis of $U$ by $V$ vectors over $\ZZ_2$ to be perpendicular to $v$, retaining an odd pairing. At III the projected pairing of the two $U$ basis vectors changes by an even multiple, since the active divisibilities are two and four and their mutual pairing has absolute value four. This excludes equal elementary divisors. The degree bound for an irregular base therefore applies. The highest half-classes generate $2S$ and are constant on each prime. Two primes require $n_2\ge8$, a contradiction.

\subsection{Type \texorpdfstring{$(1,8,8)$}{(1,8,8)}}
All vectors of even weight have fixed half-class since weight-four pairs have pairing in $8\ZZ$, weight-two pairs in $4\ZZ$, and mixed pairs in $8\ZZ$. At these weights no II is possible. Nor is a III with weights two and four possible, by the same divisibilities. A weight-two entry gives a stratum of polarization degree 32. At weight four its type is $(2,8)$. To see this choose $v$ first and $u$ with $\lambda(v,u)=4$, and complete the basis by four vectors in $v^\perp$. The remaining four-block has Pfaffian sixteen. Its entries are even since the ideal of four-row Pfaffians is $8\ZZ$. If the block had type $(4,4)$, choose a symplectic basis for it. An odd pairing of $u$ with one basis vector and the complementary pair of the block would give a Pfaffian four times an odd integer, again impossible. Without such an odd pairing the whole form would be even. Thus neither weight supports an irreducible holomorphic symplectic fixed fourfold.

We verify the K3-product exclusion in this case. If $R$ contains an element of order four the fixed-fourfold theorem applies. Otherwise $4K\subset R$ implies $R=K[2]$ of rank four. Suppose a product $Y$ is fixed by the half-class $h$ of an even entry. Its singular abelian stratum is unique over the general point of its prime. Thus $R$ preserves $Y$ and acts trivially on the Stein base. The specialization kernel on the product is precisely $\langle h\rangle$, by the toric stabilizer at a node or the order-two gluing stabilizer at III. The action of $R/\langle h\rangle$ on a general product of elliptic fibres is faithful and by translations. Its rank-three subgroup of the product of two rank-two groups of two-torsion therefore has an element $g$ acting nontrivially on just one factor.

A finite symplectic action over the product base preserves the two K3 factors. On the moving factor the symplectic involution has eight fixed points. Along each resulting fixed K3 in $Y$, either $g$ or $gh$ acts trivially on the normal pair of $Y$, because $h$ is minus one there. Thus there is a second fixed fourfold with complementary tangent decomposition along that K3. It cannot be irreducible holomorphic symplectic, since the only possible strata have weights two or four as above. On a torus-covered fourfold a K3 lifts to a K3 factor with trivial normal pair. On another K3 product the same statement follows by the action over its Stein base. The two normal pairs of the common K3 would both be flat, contradicting the fixed-fourfold normal bundle test. This excludes all K3 products and proves that every prime with an even entry has degree at least four.

A transported highest class $v/4$ changes by an element of $2S$. A top transvection adds an even multiple of its own class, while lower meridians fix it. Middle half-classes are fixed outright. Thus $S/2S$ needs at most one generator per prime with an even entry. There are at most $\lfloor n_2/4\rfloor$ such primes of weight four and $\lfloor n_1/4\rfloor$ of weight two. Their representatives have orders at most four and two respectively, and these representatives generate $S$ by the finite 2-group version of Nakayama's lemma. Hence
$k\ge 4096\,2^{-2\lfloor n_2/4\rfloor-\lfloor n_1/4\rfloor}$.
This is the last column of the table, contradicting the section bound in every row.

\subsection{Type \texorpdfstring{$(1,4,16)$}{(1,4,16)} and the theta profiles}
Write $\Lambda=U\oplus V\oplus W$ with scales $1,4,16$. We use the principalization and theta-transformation calculation for $(1,4,16)$ in Section~\ref{sec:1416large}, restricted to entries of weight at most four. To fix the notation, on $\Gamma=U+V/2+W/4$ the three symplectic planes are preserved modulo two. The following table specifies the weight $g$, width $m$, $V$ component of the original vector $v$, and mod-two support of the primitive vector $v/\sqrt{mg}$ on $\Gamma$. Odd means nonzero modulo two. Write the entry letters also for the counts.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllll@{}}\toprule
Entry & $g$ & $m$ & $v_V$ & support \\ \midrule
$A$ & 1 & 1 & arbitrary & $U$ \\
$B$ & 2 & 2 & even & $U$ \\
$C$ & 2 & 2 & odd & $UV$ \\
$D$ & 4 & 1 & odd & $V$ \\
$E$ & 4 & 4 & divisible by four & $UW$ \\
$F$ & 4 & 4 & twice odd & $UVW$ \\
\bottomrule\end{tabular}\end{adjustbox}}

For $X=U,V,W$ let $Q_X$ be the triple of even theta constants even on $X$ and odd on both other planes. The contributions in eighth-units and the lower bounds on omitting one factor are
\displaybox{\begin{array}{c|rrrrrr}
 &A&B&C&D&E&F\\ \hline
 Q_U&1&2&4&3&8&4\\
 Q_V&3&6&4&1&0&4\\
 Q_W&3&6&0&3&8&4\\
 Q_V\text{ with omission}&2&4&2&0&0&0\\
 Q_W\text{ with omission}&2&4&0&2&4&0
\end{array}}
Indeed a factor contributes $m$ when its refinement takes value one on the primitive direction. The only additive pairs are $AA,DD$ at II and $AB,AC,CD$ at III. The split elliptic basis on $\Gamma$ gives the same lower bounds by the closed-period estimate. A full triple has degree bound 48, a retained pair 32. There can be at most one vanishing constant by simplicity. It cannot occur in $Q_U$ since the $U$ action is transitive on even refinements. The action has no fixed nonzero vector by generation, and a nontransitive subgroup of $S_3$ has a fixed letter.

The formal contribution to $Q_U$ is divisible by eight by the order calculation of Section~\ref{sec:1416large}. Indeed $Q_U$ is nonzero, its upper degree is six and its normalized local orders agree with the formal orders modulo $\ZZ$. Also $A+2(B+C)\equiv0\pmod4$ by the abelianization of the first plane action modulo four, and $D$ is even by the sign on the $V$ grade.

Each of $B,E,F$ is zero or at least four. All three entries have fixed half-class by pairing against the generators of $S$. The $B$ stratum has degree 32. At $E$ the quarter-class is fixed as well and the prime is nodal, excluding an irreducible holomorphic symplectic fourfold by order four. At $F$ write $v=(4u,2b,c)$, with $u,b$ odd. The vectors $(u,0,0),(2u',b',0)$ with $\langle u,u'\rangle=-\langle b,b'\rangle$ a unit belong to $v^\perp$ and have mutual pairing of valuation one. All pairings in $v^\perp$ are even by the $U$ projection modulo two. Thus the stratum has type $(2,8)$. These tests are intrinsic on primes by the elementary-divisor blocks. For example the condition $4\mid v_V$ at weight four is unchanged by the contributions from $U,W$ since $4\mid v_U$ and the block from $W$ to $V$ is divisible by four. No K3 product is possible because $4K\subset R$ has elements of order four. This gives the degree bounds.

If $D=2$, the product relation on $V$ modulo two forces two equal transpositions, and excludes a single order-three rotation. Both half-classes are fixed. At a $D$ node a basis of $U$ can be corrected by $V$ vectors to obtain odd stratum pairing. At an upper III the projected $U$ pairing stays odd by the weight-two and weight-four divisibilities. This again gives degree at least four. We may exclude $D=2$.

Put $b=n_1$, $c=n_2$, $L=A+2B$, $C=b-B$ and $F=c-D-E$. The congruence $4\mid A+2b$ leaves the four triples in the next table. The three complete contributions are
\[
 L+4C+4c-D+4E,\qquad 3L+4C+4c-3D-4E,\qquad 3L+4c-D+4E.
\]
The difference of the third and first sums is $2L-4C$, divisible by eight since $L+2C=A+2b\equiv0\pmod4$. The sum of the first two is $4L+8C+8c-4D$, also divisible by eight since $L,D$ are even. Thus it suffices to impose the first congruence. For each $B\in\{0,4,5,\ldots,b\}$, with only $0$ allowed if $b<4$, take $D=0$ or even with $4\le D\le c$, and $0\le E\le c-D$ with neither $E$ nor $c-D-E$ in $\{1,2,3\}$. The successive counts of $(B,D,E)$ after the indicated restrictions are
\[
\begin{array}{c|rrrr}
 (A,b,c)&\text{initial}&8\mid Q_U&Q_U\le48&\text{all bounds}\\ \hline
 (4,4,12)&30&12&1&0\\
 (4,6,8)&24&8&3&0\\
 (4,8,4)&18&5&4&2\\
 (6,1,10)&10&1&1&1
\end{array}
\]
Here $Q_X$ denotes the corresponding contribution. For the last column we impose $Q_V,Q_W\le48$, allowing the replacement of either inequality by $2L+2C\le32$ or $2L+2D+4E\le32$, respectively. This gives precisely
$(A,B,C,D,E,F)=(4,0,8,4,0,0),\ (4,4,4,4,0,0),\ (6,0,1,10,0,0)$.

\subsection{The integral discriminant and small variable ranks}
Write $t_4=\dim_{\FF_2}2S$, $t=\dim_{\FF_2}S[2]$. Then $|S|=2^{t+t_4}$, $t\le4$. The finite parabolic complex $K\to P\to K$ has $P$ of type $4^{n_2}2^{n_1}$, first image $H_0$ dual to $S$, and last image $S$. The image of $H_0$ in $P/P[2]$ has dimension $t_4$ by doubling. The surjection $P/P[2]\to2S$ sends the class of $p$ to twice its image in $S$. It kills the image of $H_0$ since the two arrows form a complex. The space $P/P[2]$ has dimension $n_2$, so $2t_4\le n_2$.

For $n_2=4$ we have $k\le88$, so $t+t_4\ge6$. Hence $t=4,t_4=2,k=64$, and the preceding two subspaces of $P/P[2]$ have full complementary dimensions. The kernel of $P/P[2]\to 2S$ is therefore the image of $H_0$. Subtracting an element of $H_0$ gives each class of $\ker(P\to K)/H_0$ a representative in $P[2]$. Hence the discriminant group of $L$ is elementary. Its order is $|P|/|S|^2=2^{8+2\cdot4-2\cdot6}=16$.

For $n_2=10$ the bound $k\le38$ gives $t+t_4\ge7$. At $k=16$ we have $S=K[4]$, $t=t_4=4$, and the discriminant of $L$ has order 32 with at least two order-four factors by the $n_2-2t$ bound for the finite complex. At $k=32$ the discriminant has order 128. In fact its order in both cases is $2^{1+2\cdot10-2(t+t_4)}$, with $t+t_4=8$ or $7$, respectively.

Let $\mathcal W$ be the rational variable space and $T_{\QQ}$ the fixed part, and put $J_0=L^\vee\cap T_{\QQ}$. Its dual is the projection of $L$ to the fixed part. By the integral fixed-part calculation
\displaybox{|\det J_0|=\frac{|\det(\mathcal W\cap L)|}{|\operatorname{disc}L|},
 \qquad \operatorname{sign}J_0=(2,r-4).}
For $x\in J_0$, let $\widetilde x\in\ell^\perp$ be the integral lift given by Subsection~\ref{sec:parabolic-sub3}, normalized to have degree zero on a section line. Then $q(\widetilde x,\theta)=0$ since $\theta=u+h\ell$. Put $Q(x)=2q(x)$. Riemann--Roch gives $\chi(\widetilde x)=\binom{Q(x)+4}3$. If $v_p(Q(x))<0$, then $v_p(\chi(\widetilde x))=3v_p(Q(x))-v_p(6)<0$, a contradiction. Thus $Q(x)\in\ZZ$, so $4J_0$ is an even integral lattice, where the number scales the form. Since $\widetilde x\in\ell^\perp$, its restriction to a smooth fibre vanishes. Thus $\widetilde x+\theta$ has the same fibre commutator as $\theta$. When this is nontrivial on $R$, the topological index argument in Section~\ref{sec:arithmetic} gives
\displaybox{2\mid\binom{2h+4+Q(x)}3.}
Since $\binom{m}{3}$ is odd exactly for $m\equiv3\pmod4$ by counting factors of two in $m(m-1)(m-2)$, $Q$ avoids $3-(2h+4)\pmod4$, an odd residue for $h=3,4$. Then $2J_0$ is integral. Indeed if $4(x,y)$ is odd and $Q(x)$ odd, adding $2y$ changes this odd residue by two modulo four. The same applies to $y$, and if both norms are even use $x+y$ paired with $y$.

In ranks $w=2,3$, a spanning monodromy orbit of norm-two roots generates $A_1^w,A_2$ or $A_3$ with the appropriate rank. These are the simply laced root lattices in these ranks with all components of one type, by transitivity. They admit no proper even overlattice. Indeed the discriminant norms modulo $2\ZZ$ of nonzero classes are $j/2$ for $1\le j\le w$ on $A_1^w$, $2/3$ on $A_2$, and $3/4$ or $1$ on $A_3$, up to the common sign. Thus none of these groups contains a nonzero isotropic class. A spanning orbit of norm-four vectors pairing evenly with $L$ gives the same list scaled by two before allowing an overlattice. For either $A_2$ case the discriminant at three cannot be removed by such an overlattice, and must be glued to the fixed part since $L$ has power-of-two determinant. Thus monodromy acts trivially on that odd discriminant and lies in $S_3$ in the sum-zero model. Simplicity forces a transitive orbit of the three permutations of $(2,-1,-1)$. Lemma~\ref{lem:six-integral-labels} then requires $9$ or $18$, respectively, to annihilate the pairing on $S$. Both $A_2$ cases are impossible whenever $S$ contains a pair with pairing of order four.

\subsection{The two profiles with \texorpdfstring{$n_2=4$}{n2=4}}
Here $w=6-r$, hence $w=2,r=4$. The theta commutator on $R$ is nontrivial. Otherwise $R$ would be maximal isotropic of order 64, so $R=S$. But $S$ contains $K[2]$ since $t=4$, and a $D$ generator pairs nontrivially with some element of $K_V[2]$. Thus $2J_0$ is integral and $Q$ avoids one modulo four.

If any nonlinear low or high entry occurs, there is a spanning orbit of norm-two roots in $\mathcal W$. Indeed for a high arc of norm eight pairing into $4\ZZ$, its quarter lies in $L^\vee$ and its half in $L$ by the elementary discriminant. The determinant identity gives $\det(2J_0)\le4\cdot4/16=1$. A positive integral binary lattice of determinant one is the identity by binary reduction, contradicting the avoidance of one. Hence every low and high entry is linear. The four $D$ entries supply two independent $V$ directions. Indeed a $DD$ at II supplies such a pair itself. Otherwise a common direction would give fixed half-classes, so each corresponding prime would require degree at least four by the $D=2$ argument. Thus $S$ has a pairing of order four. Indeed write the two vectors as $v_i=(4u_i,b_i,c_i)$, where $b_1,b_2$ are independent modulo two. On the kernel the pairing is the reduction modulo $\ZZ$ of
\[
 \lambda(v_1/4,v_2/4)
 =\langle u_1,u_2\rangle+\tfrac14\langle b_1,b_2\rangle+\langle c_1,c_2\rangle
\]
with the unimodular pairing in each block.

The only nonlinear entries are now middle ones. Their arcs give scaled $A_2$ or scaled $A_1^2$. The first has just been excluded. For the second an even overlattice of index at least two gives the same determinant-one contradiction. Thus $\mathcal W\cap L$ has Gram matrix $4I$ up to sign. The positive binary lattice $2J_0$ has determinant four and avoids norm one modulo four. In a reduced basis with Gram entries $a,b,b,c$ we have $2|b|\le a\le c$ and $4=ac-b^2\ge3a^2/4$. Thus $a\le2$ and $a\ne1$. With $a=2$ the determinant forces $b=0,c=2$, giving $2I$. So $J_0^\vee$ has odd vectors.

The gluing subgroup on the variable side is fixed pointwise in the discriminant of $4I$, since the other summand is fixed. Monodromy contains the individual sign changes by nodal tangencies and acts transitively on the two axes. Indeed a nonlinear middle entry can only be nodal since II is impossible and III would share a prime with an extreme entry. The fixed classes in $(\ZZ/4)^2$ are therefore represented by $(0,0)$ and $(2,2)$, since each coordinate is fixed by negation and exchange makes the coordinates equal. The second class has norm $\pm(2^2+2^2)/4=\pm2$. In the even ambient lattice the paired projection to $J_0^\vee$ must therefore always have even norm, a contradiction.

\subsection{The profile \texorpdfstring{$(6,0,1,10,0,0)$}{(6,0,1,10,0,0)} with a nonlinear low prime}
Now $w=7-r\in\{2,3\}$. We first show that the $V$ action is noncyclic.

For the theta estimate use any retained factor of $Q_W$. Each factor is individually invariant since the $W/4$ plane is fixed pointwise and the odd refinements on the other planes are unique. Its formal shifted contribution is $6+10=16$ eighths, the full degree bound, since the single $C$ contributes zero. At a III of type $AC$ or $CD$ the width-one vector has value one and the width-two vector has value zero, so the Hodge loss alone accounts for both formal entries. At II of type $AA$ or $DD$ the factor is active-odd, giving strict excess. Thus there are no such II points. The ten $D$ entries therefore act on $V$ by transvections. In a cyclic image all their directions coincide, so every $D$ half-class is invariant and every corresponding prime has degree at least four. At most two primes would generate $2S$, giving $t_4\le2$, contrary to $t+t_4\ge7$ and $t\le4$. Thus there are two independent directions. As in the preceding profile this gives a pairing of order four on $S$.

Suppose a low prime is nonlinear. Then $\mathcal W\cap L$ has a spanning orbit of norm-two roots. At $k=32$ the theta commutator on $R$ is nontrivial. Indeed $R$ projects injectively to $K_W$ by the independent $V$ directions in $S$. Its image contains $4K_W$ and has order 32, hence some element pairs nontrivially with $4K_W$. Therefore $2J_0$ is integral. The determinant gives
$1\le|\det(2J_0)|\le 2^{r-2+w}/128=1/4$,
an impossibility. Thus $k=16$. The $A_2$ alternative was excluded above. For $A_3$ the positive even lattice $4J_0$ has rank two and determinant $4\cdot16/32=2$, impossible modulo four. For $A_1^w$ the gluing subgroup on the variable side is contained in the diagonal order-two subgroup by transitivity.

For $w=3$ the binary positive even lattice $4J_0$ has determinant four, hence is $2I$. Its dual rescaled by four gives $J_0^\vee=2I$. The diagonal glue has nonintegral norm and cannot pair with this lattice. Thus the splitting is integral and the discriminant would be elementary, a contradiction.

For $w=2$ the even lattice $4J_0$ has rank three and absolute determinant eight. If every pairing is even then half the form is unimodular, making $J_0^\vee$ even. The diagonal glue of odd norm is therefore impossible. If some pairing is odd then $4J_0$ splits over $\ZZ_2$ as a unimodular plane and a line of valuation three. The form of $J_0^\vee$ is four times the inverse of the Gram matrix of $4J_0$. The line therefore contributes a norm of valuation $2-3=-1$, impossible even with the diagonal glue, whose norm is integral. One may test this over $\ZZ_2$ since the projection and integral gluing commute with tensoring by $\ZZ_2$. Thus in the only possible case there is no glue. The resulting fixed integral part $J_0^\vee$ has determinant eight, so the discriminant of $L$ cannot have the required two order-four factors.

\subsection{An angular obstruction at a line}
\begin{lemma}\label{lem:six-radial-416}
Let $U,V,W$ have rank two and scales $1,4,c$, respectively, with $8\mid c$. Suppose the radial element $M$ at a line or a point acts trivially on $U$ modulo four, and two angular lifts commuting with $M$ induce noncommuting transvections on $U$ modulo two. Then the following hold.
\begin{enumerate}
\item The angular action on $V$ modulo two is noncyclic.
\item At a line the angular actions on $U,V$ modulo two are isomorphic.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose the centre is a line, or it is a point and the action on $V$ modulo two is cyclic. Let $R_0$ be the commutator of the two lifts. In the Fitting decomposition over $\ZZ_2$ take the summand $J$ on which $R_0-1$ is invertible. It is $M$-stable and projects onto $U$ by reduction and Nakayama, since $R_0$ acts on that plane with order three modulo two. It lies in the moving span over $\QQ_2$, since $R_0-1$ maps into this span and is invertible on $J$. At a line $\rk J\le4$ by the radial bound of Section~\ref{sec:edges}. At a point the action on the three blocks is triangular modulo two, with $R_0$ trivial on the middle diagonal block, giving the same bound.
All $M$-invariants are fixed by $R_0$, so $(M-1)|_J$ is injective. Its cokernel maps onto $U/4U$. Every eigenvalue $\xi$ of $M|_J$ is a root of unity different from one, so $v_2(1-\xi)\le1$, with equality only at $-1$. Hence
\displaybox{4\le v_2\det((M-1)|_J)=\sum_\xi v_2(1-\xi)\le\rk J\le4.}
In particular $\rk J=4$, the spectrum is $\{-1\}$, and $N_0=(M+1)|_J$ has square zero by weight-one monodromy. Its image is isotropic since $-M$ is symplectic and unipotent on this summand.
Take $x,y\in J$ projecting to a basis modulo two on $U$, and put $z=(M-1)x,\ z'=(M-1)y$. Since $z_U,z'_U\in4U$,
$0=\lambda(2x+z,2y+z')\equiv4\lambda(x,y)+4\langle z_V,z'_V\rangle\pmod8$,
where $\langle\ ,\ \rangle=\lambda|_V/4$. Since $\lambda(x,y)$ is odd, the displayed congruence forces $\langle z_V,z'_V\rangle$ odd. Thus $z_V,z'_V$ are independent modulo two. If the angular action on $V$ were cyclic, $R_0$ would be trivial on this diagonal block. Since the $U$-projection of $M-1$ is zero modulo two, $(R_0-1)(M-1)J=(M-1)J$ would then project trivially to $V/2V$, a contradiction.
It follows that the centre is a line and the angular image on $V/2V$ is $S_3$. Its centralizer forces $M$ to act trivially there. On the quotient $(U\oplus V)/2(U\oplus V)$, $M-1$ has just one nonzero block $U/2U\to V/2V$. This block is invertible by the independence just proved, and intertwines the two actions.
\end{proof}

\begin{corollary}\label{cor:six-angular-4}
In the setting of Lemma~\ref{lem:six-radial-416}, the angular directions at a line cannot contain either of the following configurations on $U/2U$.
\begin{enumerate}
\item Three directions with transposition monodromy.
\item Two directions with transposition monodromy and a third with monodromy of order three.
\end{enumerate}
\end{corollary}
\begin{proof}
At a line $J\otimes\QQ_2$ equals the rational moving span after extension of scalars by the rank count in the lemma. The isotropic image of $N_0$ has rank two, since $N_0^2=0$ and the vectors $N_0x,N_0y$ are independent modulo two. The vectors $N_0x,N_0y$ form a basis of its saturated lattice over $\ZZ_2$, since their reductions are independent. Their $U$ projections vanish modulo two and their $V$ projections form a basis. Thus the projection of this lattice to $V/2V$ is equivariant for the angular group, by block triangularity. The finite angular group on this lattice preserves the positive monodromy form and reduces onto $S_3$.

Use radial coordinate $r_0$ in a generic transverse plane and angular coordinate $q_0$, retaining physical coordinates for the one-forms. The two toric $A$-period rows have leading order $r_0^{-1/2}$, and the remaining $A$-period row is fixed and regular, nonzero along the tangent of the line. Indeed the fixed rank-two summand is fixed by all local transports. Its period forms extend and their values at the center are independent of angle. The leading toric rows annihilate the tangent of the center, by closedness. The matrix with its toric rows scaled by $r_0^{1/2}$ has an invertible limit on the ordinary angular open by the leading derivative test in Subsection~\ref{sec:edges-sub3}. In particular a vanishing leading toric derivative in a transverse direction cannot be compensated by logarithmic growth. Write $K_1,K_2,K_3$ for the inverse columns of that limiting matrix. The first two have homogeneous degree $1/2$ and lie in the kernel of the fixed row. The last column pairs to one with that row.

The two columns $K_1,K_2$ are bounded at every bad angle after finite angular cover. For precision apply the maximum principle of Subsection~\ref{sec:edges-sub3}, to the dual Hodge norm squared on the second exterior power of physical cotangent vectors. Its leading terms on an ordinary angular disk are the two minors involving the fixed inverse column and one toric inverse column. Dividing by $|r_0|/\log(1/|r_0|)$ gives a positive definite constant Hermitian norm on the components obtained by evaluation on $K_1\wedge K_3,K_2\wedge K_3$, by the toric logarithmic period formula. The fixed elliptic limit is constant by the invariant period rows along the tangent. The normalized norms are uniformly bounded on the boundary of a small disk about any excluded angle, hence also inside it since the normalizing factor depends only on $|r_0|$. Contracting the bounded leading wedges with the fixed row gives the asserted boundedness of $K_1,K_2$.

Their nonzero exterior product thus has homogeneous degree one with no poles, and carries the determinant character of the finite orthogonal angular action. A transposition modulo two acts by reflection. Indeed the orientation-preserving subgroup is cyclic. Its image contains the order-three subgroup of $S_3$ since the orientation homomorphism has order at most two. A finite rotation preserving a rank-two lattice has integral trace $2\cos\phi$, hence has order $1,2,3,4$ or $6$. Thus this cyclic subgroup has order three or six. Rotations of orders three or six reduce with order three, and $-1$ reduces trivially. Thus each transposition contributes at least $1/2$ of vanishing order. An order-three reduction acts by a rotation of order three or six, with neither eigenvalue one. In a complex eigenbasis the bounded columns have respective fractional orders at least $\alpha,1-\alpha$ for some $0<\alpha<1$, so this direction contributes at least one. The bounds add by taking a power killing the determinant character on the angular projective line. In the two cases the required degree is at least $3/2$ and $2$, respectively, a contradiction.\end{proof}

\subsection{Six linear low entries}
It remains to consider the last profile when all six low entries are linear. They are distinct planes by the exclusion of II, and each acts by a transposition on $U$ modulo two. At most one is a III plane. The projected representation on $U$ modulo four sees only these planes and possibly the unique $C$ plane. This is the first-block transvection calculation, with the adjacent weight acting by a square.

The six planes share a line $L_0$. Indeed every plane has an intersection line where its mod-two axis is moved by the local group. Otherwise a general line on that plane perturbed slightly off it, grouping punctures in disks around the intersections with the other planes, would give a generating system preserving that axis. One can make this comparison in the projected arrangement alone since the representation factors through its complement. At a moving line the radial product of the incident transpositions centralizes the local $S_3$, hence is trivial. There are at least four incident planes since the number is even and two equal transpositions cannot move one another. Two different lines with at least four incident planes each would need at least seven distinct planes. Thus the moving line is common to all six.

If there is a separate $C$ plane it too contains $L_0$. Otherwise the local radial element around $L_0$, centralizing two noncommuting transvections modulo two, is scalar modulo four. Indeed its reduction is the identity and the first correction must commute modulo two with both transvections. On a perturbed transverse line the radial element is inverse up to conjugacy to the only projected meridian outside the cluster, a nontrivial square transvection. This is not a scalar. Consequently the entire projected arrangement is a pencil, and the radial element acts trivially modulo four by projection to the punctured pencil. The local angular group maps onto the mod-two pencil group and contains the required noncommuting lifts, since deleting additional inactive directions preserves this surjection. Corollary~\ref{cor:six-angular-4} applies to the six transposition directions, a contradiction.

\section{\texorpdfstring{Type $(1,2,32)$, $M=8$ or 16}{Type (1,2,32), M=8 or 16}}\label{sec:1232large}

We use twelve even theta constants on three principal quotients to exclude $M\in\{8,16\}$ for the type $(1,2,32)$.

Use the hypotheses and local conventions of Section~\ref{sec:148M8} and Section~\ref{sec:fixed4}, except for changing elementary divisors and allowing both maxima. Put $n_{j}$ for the formal weight-$2^j$ counts. We have
$16n_0+8n_1+4n_2+2n_3+n_4=144$.
Write $U,V,W$ for scales 1,2,32. For the rational form $2\lambda$ use the lattice $\Pi =U+V/2+W/8$ of type $(1,1,2)$. It is monodromy invariant by elementary divisibility of the action blocks, and the quotient of its reduction modulo two by the radical is split into invariant planes $V'$ and $W'$. The radical is $U$ mod two, with transitive action on its three nonzero elements by vanishing generation and the local meridian types. Use the three principalizations $\Gamma _{r}$ of $\Pi$ given by halving each direction $r$ of $U$ modulo two. On each there is a distinguished nonzero class $\eta$, the image of $U$ modulo two. The images of $V',W'$ in $\eta^\perp$ modulo $\eta$ are invariant. $W'$ itself is preserved in $\Gamma _{r}$ modulo two since the blocks of $W/8$ into $U$ and into $V/2$ are multiples of four.

Use the twelve even theta constants $F$ over the three principalizations that are odd on $W'$ and satisfy $q(\eta )=1$. They are nonzero by the intrinsic stabilizer argument of Section~\ref{sec:148M8}. In fact if one quotient is hyperelliptic with $\eta$ a Weierstrass difference then it alone can be such a quotient. The degree bound is 96 in quarter units. Write $R$ for the orthogonal of $W'$ in the principal reduction. For an $x_{R}$ in $R$ pairing oddly with $\eta$, three of the four odd $R$ refinements with $q(\eta )=1$ have $q(x_{R})=1$. For $x_{R}$ in $\eta^\perp$ with nonzero $V'$ projection, the count is two. This follows by splitting a symplectic plane off at $\eta$ as in Section~\ref{sec:148M8}.

At a node of weight $g$, write $v$ for its primitive vector. Whenever $x=v/2^{j}$ is primitive on a principalization the transvection width there is $2^{2j}/(2g)$. Fractional widths use a local base change, dividing back all orders. The contributions are as follows.

\begin{enumerate}
\item At weight one, $v/2$ has width two on the quotient matching $v_{U}$. Its reduction pairs oddly with $\eta$ and has zero $W'$ projection. On the others $v$ has width $1/2$ and reduces to $\eta$. The total contribution is five.
\item At weight two, if $v_{V}$ is odd, $v/2$ has width one with nonzero $V'$ projection and zero $W'$ projection, contributing three. If $v_{V}$ is even then $v_{U}/2$ is odd. Use $v/4$ of width four on the matching quotient, with odd $\eta$ pairing and zero $W'$ projection, and $v/2$ of width one reducing to $\eta$ on the others. This contributes ten.
\item At weight four, if $v_{V}/2$ is odd use $v/4$ on every quotient at width two. Its $V'$ projection is nonzero, its $W'$ projection is zero and the contribution is six. Otherwise $v_{U}/4$ is odd. Even just the two nonmatching quotients with width two in direction $\eta$ contribute eight.
\item At weight eight, $v/8$ has width four and nonzero $W'$ projection. If $v_{V}/4$ is odd this contributes twelve. Otherwise $v_{U}/8$ is odd, and on the matching quotient all four shift, giving eight.
\item At weight sixteen the vector $v/8$ has width two and pure $W'$ direction, contributing twelve.\end{enumerate}
The only II possibilities have weights one and two. The split plane of weight one gives degree two on $\Pi$, so that each quotient has $\eta$ in that moving elliptic plane. The split plane of weight two becomes principal on $\Pi$ and $\eta$ lies on its complementary surface. Thus respectively three and one factors per quotient are active-odd. The Hodge and closed-period estimates of Section~\ref{sec:114} dominate the two formal entries (using the minimum row contributions above).

At III of weights 1,2 use $e/2$,$v/2$ on the quotient matching $e_{U}$, with $v=(T-1)e$. The unimodular plane lies in $R$ modulo two, and $\eta$ has nonzero projection to it from the first vector. At least two $F$ factors on this quotient are active-odd. Thus even ignoring off-block contributions on the remaining quotients, the Hodge contribution six plus at least another six in quarter units exceeds the required lower bound $5+3=8$. For III of weights 2,4 the moving pairing forces $e_{V}$ and $v_{V}/2$ both odd and independent modulo two. The plane $e/2$,$v/4$ is unimodular on all three quotients, with $\eta$ in the complement. One factor per quotient is active-odd. Again the formal contribution is covered. At III of higher weights the requisite pairing is impossible by the coordinate divisibilities.

We conclude that
$96\ge5n_0+3n_1+6n_2+8n_3+12n_4=54-n_0+\tfrac92n_2+\tfrac{29}4n_3+\tfrac{93}8n_4$.

Here $n_{0}$ is even and at most eight. The weight identity makes $n_4$ even. The bound excludes $n_4\ge6$ immediately. For $n_4=4$ the weight identity modulo eight gives $n_2+n_3>0$, so the right side is at least $54-8+93/2+9/2=97$, again impossible. If $n_{4}=2$ the two $W$ directions agree. On the $W$ projection modulo four of $32U+16V+W$, only these entries act, by squared transvections. Their product is identity. Hence for any top $v$ the class $v/4$ is globally fixed. Indeed top mutual pairings are divisible by 64, since the $V$ coordinates are divisible by eight and the $W$ directions agree. All pairings with lower weights $g\le 8$ are divisible by $4g$. The order-four translation fixes the nodal stratum, impossible at degree $\le 2$ by Section~\ref{sec:fixed4}.

Finally suppose $n_{4}=0$ and $n_{3}>0$. All $v/4$ at weight eight are fixed, by top pairings in $32\ZZ$ and lower weight pairings in $4g\ZZ$. Only irregular bases can occur, so $n_{3}\ge 4$. If $n_{3}=4$, a single quartic prime occurs. The transported $v/4$ agree up to sign, so their $W$ coordinates are collinear modulo four. As in the next paragraph this gives $k\ge 32$, contradicting the first term of the section bound if $H\ge 54$. For $H<54$ use $4n_{0}+2n_{1}+n_{2}=34$ and $H=66-3n_{0}+3n_{2}$, where $n_{0}$ is even and $\le 8$ and $n_{2}$ is even. Here $n_0>4+n_2$, whence $(n_0,n_2)\in\{(6,0),(8,0),(8,2)\}$. Since $n_1=17-2n_0-n_2/2$, these give $N=21-n_0+n_2/2=15,13,14$, respectively, contradicting $N\ge16$.

It remains to consider $n_3\ge6$. The inequality gives $29n_3/4\le50$, hence $n_3=6$. The weight identity modulo eight now gives $n_2$ odd. Substitution gives $9n_2/2\le n_0-3/2\le13/2$, hence $n_2=1$ and $n_0\in\{6,8\}$. Now $n_1=16-2n_0$ and $N=23-n_0\ge16$, so $n_0=6$. All top entries lie on one irreducible sextic prime. Its $v/4$ are the same up to sign under transport. Thus their $W$ coordinates are collinear modulo four. The $W$ projection of $S=\sum_T(T-1)K$ inside $W/8$ has order at most 32. In coordinates modulo eight, all generators with weight eight have a multiple of four in one coordinate and those at lower weights have an even entry there. Consequently the $W$ projection lies in a group of order $8\cdot4=32$. The $V$ projection contributes at most four. Consequently the fixed group has order at least 32. Since $H\ge 60$ and $x=H/16$, the first term of the section inequality of Section~\ref{sec:arithmetic} alone gives a contradiction, as $32(60/16)^{3}(5/8)/27>24$.

For $M=32$ use the joint highest-weight argument of Section~\ref{sec:1216large}.

\section{\texorpdfstring{$(1,4,16)$ with $M=8$ or 16}{(1,4,16) with M=8 or 16}}\label{sec:1416large}

We exclude the remaining cases of type $(1,4,16)$ by comparing the monodromy actions on successive quotients of the lattice modulo two.

Assume the hypotheses on the fibration with a section and Picard number two and local models of Section~\ref{sec:arithmetic} and Section~\ref{sec:parabolic}. Use the angular and radial tests of Section~\ref{sec:edges}, the arc ratio of Section~\ref{sec:radon}, the Hodge comparison of Section~\ref{sec:114}, and fixed fourfold conclusions of Section~\ref{sec:fixed4} and Section~\ref{sec:148M8}. We allow all linear components. Here $d=64$, the reciprocal sum is 9, and $N\ge16$ by Section~\ref{sec:pure}.

\subsection{Principalization and three products}
Write $\Lambda =U\oplus V\oplus W$ for scales 1,4,16. The principal lattice $\Gamma =U+V/2+W/4$ is invariant and its mod-two reduction preserves all three symplectic planes. This follows directly by applying polarization divisibility to each column of the monodromy. Label each local entry by the following table. We give the weight $g$, primitive width $m$ on $\Gamma$, and support in the three mod-two planes of the primitive $\Gamma$ vector. The fourth column specifies the $V$ projection of the primitive $\Lambda$ vector $v$, with odd meaning nonzero modulo two. The primitive $\Gamma$ vector is $v$ divided by $\sqrt{mg}$.

\par\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.98\linewidth}\small\renewcommand\arraystretch{1.19}\begin{tabular}{@{}lllll@{}}\toprule
Entry & $g$ & $m$ & $v_{V}$ & support \\ \midrule
A & 1 & 1 & any & $U$ \\
$B$ & 2 & 2 & even & $U$ \\
$C$ & 2 & 2 & odd & UV \\
$D$ & 4 & 1 & odd & $V$ \\
$E$ & 4 & 4 & divisible by 4 & UW \\
$F$ & 4 & 4 & twice odd & UVW \\
$G$ & 8 & 2 & twice odd & VW \\
$H$ & 8 & 2 & divisible by 4 & $W$ \\
I & 16 & 1 & divisible by 4 & $W$ \\
\bottomrule\end{tabular}\end{adjustbox}}

This follows by exact divisibility and primitivity. In particular at $g=4$ with even $V$ projection, $v_{U}/4$ and $v_{W}$ are both odd. We also write the entry letters for the counts. The sums at the five weights are $n_{0},\ldots ,n_{4}$.

The same table applies to the two formal entries at an additive point. In fact at II the moving lattice splits integrally and is of weight one, four or sixteen. Its primitive enlargement in $\Gamma$ is unimodular and its plane mod two is the corresponding indicated plane. At III the consecutive entries $e$ and $v=(T-1)e$ have pairing of magnitude the higher weight. Thus the possibilities are AB, AC, CD, DG, GI, HI. For weight eight the distinction between $G$ and $H$ is intrinsic, since the $W$ to $V$ block is divisible by four and the $U$ projection is divisible by eight. At a III with upper weight eight, the other choice of upper generator differs up to sign by twice the lower vector. Independence of the two relevant $V$ directions keeps it in $G$. For instance a middle pair of weights 2,4 needs independent odd $V$ projections, and weights 4,8 need independent odd $V$ projections after dividing the latter by two. Each corresponding pair of primitive $\Gamma$ vectors spans a unimodular plane and $T$ reduces modulo two to the transvection in its width-one vector. In these formulas both additive monodromies factor into the two positive transvections of the formal entries. Indeed in a basis $e,v$ with $\lambda (e,v)=jg$, $j=1$ or 2, we have $Te=e+v$, $Tv=-je+(1-j)v$. This is the transvection in $e$ with coefficient $1/g$ followed by that in $v$ with coefficient $1/(jg)$ in the convention $x\mapsto x+\lambda (x,e)e/g$. Reversing conventions reverses the common sign of the alternating form.

The $U$ projection of $\Lambda$ modulo four, and likewise the $W$ projection in the reversed lattice $\Lambda^\vee$ with polarization $16\lambda$, are representations by the elementary divisors. In the latter lattice the primitive vector corresponding to $v$ is $v/g$ and its weight is $16/g$. In the first projection only weights 1 and 2 act, by a primitive transvection or its square. The corresponding statement holds at the other end. The character of $\mathrm{SL}_{2}(\ZZ/4)$ constructed in Section~\ref{sec:148M4} gives
$n_0+2n_1\equiv n_4+2n_3\equiv0\pmod4$.
Also $D$ is even by the sign of the $V$ action mod two. The $U$ action mod two is transitive on the three nonzero vectors, by generation of the vanishing lattice, and generates $S_{3}$ when a transposition is present. Indeed a fixed vector would pair trivially with every formal entry, since an order-three II has no fixed vector.

Consider the triple $Q_{X}$ of even theta constants, even on the indicated plane $X$ and odd on the other two. By simplicity at most one of the nine constants vanishes identically. It cannot occur in $Q_{U}$ since the $U$ action permutes those three transitively. If it occurs in $Q_{V}$ or $Q_{W}$ the corresponding plane action mod two is cyclic of order at most two. Drop the identically vanishing constant when necessary.

For a full triple the upper bound on the order, in eighths, is $48$. On omitting one factor the bound is $32$. For the individual entries we obtain the following lower bounds.
\displaybox{\begin{array}{c|rrrrrrrrr}
 & A&B&C&D&E&F&G&H&I\\ \hline
 Q_U&1&2&4&3&8&4&0&6&3\\
 Q_V&3&6&4&1&0&4&4&6&3\\
 Q_W&3&6&0&3&8&4&4&2&1\\
 Q_V\text{ with one omission}&2&4&2&0&0&0&2&4&2\\
 Q_W\text{ with one omission}&2&4&0&2&4&0&2&0&0
 \end{array}}

Indeed a shifted factor, $q(x)=1$ for the primitive $\Gamma$ vector, contributes $m$ by Fourier expansion. At most $m$ per row is lost on dropping one factor. For a complete triple with nonzero product, the sum of the displayed lower bounds in eighths is divisible by eight, since the upper degree is six and the actual and formal orders agree modulo $\ZZ$. We verify the divisibility at the nodal and additive components.

For a full triple at a node the difference from the displayed contribution is an integer in ordinary units. With an omission this assertion applies to the actual sum of shifted widths of the retained factors divided by eight. The last two rows in the table are only lower bounds for those sums in eighths. With odd width the two unshifted exchanged factors have product series in integral powers, and all fixed shifted factors have series in integral powers after extracting the leading fractional monomial. For even width there are no exchanges and the assertion follows from the same Fourier series. At an additive point of order $l=6$ or 4 write $k$ for the number of retained characteristics odd on the split elliptic plane. Each such factor adds at least $(l-1)/l$ by closed periods. Each of the $b$ retained factors also contributes $1/(2l)$ by Hodge loss. The order in ordinary units is congruent to
$(b/2+k)/l\pmod{\ZZ}$.
To see the congruence use a good marking on $t=s^{l}$. At a generic point of the block diagonal locus $E\times B$ with the prescribed elliptic modulus, the product has first nonzero normal term of degree $k$. The remaining factors are nonzero there. The active-odd factors have nonzero linear terms there by the heat equation and nonzero odd gradients on an elliptic curve and a smooth genus-two Jacobian. The elliptic automorphism acts on the off-block tangent directions by $\zeta$, where the good Lie moving line has character $\zeta$ for $s\mapsto \zeta s$, since the Siegel tangent is the symmetric square of the Lie space. By the modular transformation law the product evaluated at $\zeta s$ therefore differs from its value at $s$ by a holomorphic unit with value $\zeta ^{k}$ at the origin in the stable frame. This value is the same on the entire connected fixed block locus by the transformation law (the determinant factor of the elliptic automorphism is constant there). Thus the stable order is $k$ modulo $l$. Passing to the upper frame adds $b/(2l)$ as asserted. On the base the scalar multiplier does not affect the total degree, by taking a power killing the finite character and dividing orders by that power.

At II the formal pair contribution agrees with this congruence for a full triple. A triple even on the active plane has total contribution 2 in eighth units and $k=0$. A triple odd there has contribution 6 and $k=3$. The lower bounds hold also on dropping a factor, since an invariant omission must be active-odd. At III let $z$ be the width-one and $y$ the width-two direction. The factors with $q(z)=0$ occur in pairs swapped by the transvection, with complementary values on $y$. The pair contributes two eighth units in the table, exactly its Hodge loss. Remaining factors each contribute one plus twice $q(y)$ in eighths and are active-odd exactly when $q(y)=1$. Thus the congruence holds, and each retained active-odd factor adds at least four eighths over the formal contributions. This proves the assertions.

The following table gives lower bounds for the excess over the formal contributions of the complete triples at the two extreme weights. Here $II$ in the right half of the table denotes the pair of entries $I,I$ at weight sixteen.
\displaybox{\begin{array}{c|rrr@{\qquad}c|rrr}
 & Q_U&Q_V&Q_W& & Q_U&Q_V&Q_W\\ \hline
 AA&0&16&16&II&16&16&0\\
 AB&0&12&12&HI&12&12&0\\
 AC&4&8&0&GI&0&8&4
 \end{array}}

At a type II point a retained active-odd factor contributes at least $8(1/12+5/6)=22/3$ eighths against a formal two, an excess of $16/3$. At III the corresponding comparison is $8(1/8+3/4)=7$ against three, an excess of four. Thus on dropping one factor it suffices to subtract six at type II or four at type III from the displayed lower bound. Replacing the actual formal contributions of the retained factors by the weaker omission rows can only increase the excess.

\subsection{The numerical possibilities}
Put $b=n_1$, $c=n_2$, $i=I/2$ and $J=H+i$, where $H$ here denotes the count in the preceding table. The columns for $H$ and $I$ are proportional in all five rows. Write
\[
 R=G+J=72-8A-4b-2c,\qquad G=R-J,\qquad C=b-B.
\]
Indeed $16A+8b+4c+2n_3+n_4=144$. We have $A\in\{4,6,8\}$, $4\mid A+2b$, $R\ge2$ even, $0\le J\le R$ and $\max(0,16-A-b-c-R)\le i\le J$. These are exactly the numerical restrictions from the two extreme congruences, the bounds on $A$, the weight sum, $n_3+n_4>0$ and $N\ge16$. We recover $H=J-i$ and $I=2i$.

Set $L=A+2B$, $z=D-4E$ and $X=L+4C+4c+6J$, $Y=3L+4C+4c+4G+6J$, $Z=3L+4c+4G+2J$.
The three complete contributions are $X-z$, $Y+z-4D$, $Z-z$. Since $D$ is even and $8$ divides $X+Y$ and $X-Z$, it suffices for the congruences to take $z\equiv X\pmod8$. Only the congruence for $Q_U$ is needed, and $Q_U$ is always complete. Nonnegativity of $D,E,F$ and the $Q_U$ bound are equivalent to
\[
 \max(-4c,X-48)\le z\le c,\qquad
 \max(0,z)\le D\le (4c+z)/5,\qquad D\equiv z\pmod4,
\]
where $E=(D-z)/4$, $F=c-D-E$. The remaining two inequalities are $Y+z-4D\le48$, $Z-z\le48$.
For an omission in $Q_V$ replace the first by $L+C+G+2J\le16$. For an omission in $Q_W$ replace the second by $2(L+G)+3D-z\le32$.

For a given $A$ take $0\le b\le(70-8A)/4$ of the specified parity and $0\le c\le35-4A-2b$. For fixed $A,b,c$ we have
\[
 \max(0,16-A-b-c-R)\le J\le\min\left(R,\frac{48-A-2b-3c}{6}\right).
\]
For each $J$ the allowed interval $0\le B\le b$ is cut down by $X-c\le48$ and the two linear inequalities in the corresponding row of the table below.
\[
\begin{array}{c|ll}
 \text{omission}& & \\ \hline
 \text{none}&Y-4c\le48& Z-c\le48\\
 V&L+C+G+2J\le16& Z-c\le48\\
 W&Y-4c\le48&L+G\le16
\end{array}
\]
These bounds use $z\le c$, $4D-z=3D+4E\le4c$ and $3D-z\ge0$. For $A=4$ and $b=0,2,4,6,8$ this leaves respectively $0,1,4,3,4$ choices of $(c,J,B)$ in the union. For $A=6$ and $b=1,3,5$ the counts are $14,18,3$, and for $(A,b)=(8,0)$ the count is four.

For each surviving quadruple $(b,c,J,B)$ at fixed $A$, put $z_0=\max(-4c,X-48)$. The first possible $z$ is $z_0+((X-z_0)\bmod 8)$, taking residues in $\{0,\ldots,7\}$. Increase by eight up to $c$. For each such $z$ start at $D_0=\max(0,z)$, add the least nonnegative residue of $z-D_0$ modulo four, and increase by four up to $\lfloor(4c+z)/5\rfloor$. Keep the values satisfying the two remaining bounds for the indicated omission. This gives the following table. The subscript specifies the allowed omission, and $*$ means all three choices, including no omission. For example, if $(A,b,c,J)=(4,6,6,0)$, then $G=4$, $X=52-2B$ and $Z=52+6B$. The complete $V$ bound is impossible since $Y-4c=52+2B$. Thus $Z-c\le48$ forces $B=0$, and $z\ge4$, $z\le6$ imply $z=D=4$.
\[
\begin{array}{rrrr|l}
 A&b&c&J&(B,D,E)\\ \hline
 4&6&6&0&(0,4,0)_{V}\\
 4&6&7&0&(1,6,0)_{V}\\
 4&8&2&0&(0,0,1)_{V}\\
 4&8&3&0&(0,0,0)_{V},\ (1,2,1)_{V},\ (2,0,1)_{V}\\
 6&1&9&0&(0,6,0)_{W}\\
 6&1&9&2&(1,8,0)_{W}\\
 6&3&4&0&(0,2,2)_{W},\ (0,2,0)_{V}\\
 6&3&4&1&(0,0,0)_{V}\\
 6&3&4&2&(0,2,1)_{V},\ (1,4,0)_{V}\\
 6&3&4&3&(0,4,0)_{V}\\
 6&3&5&0&(0,2,3)_{W},\ (0,2,1)_{*},\ (1,0,3)_{W},\ (1,4,0)_{*}\\
 6&3&5&1&(0,0,1)_{V},\ (0,4,0)_{*},\ (1,2,2)_{W},\ (1,2,0)_{V}\\
 6&3&5&2&(0,2,0)_{V},\ (1,0,0)_{V},\ (1,4,1)_{*}\\
 6&5&0&1&(0,0,0)_{V}\\
 6&5&1&2&(1,0,0)_{V}\\
 8&0&1&2&(0,0,0)_{V}\\
 8&0&2&2&(0,0,1)_{*}\\
 8&0&2&3&(0,2,0)_{*}\\
 8&0&2&4&(0,0,2)_{*},\ (0,0,0)_{V}\\
\end{array}
\]
Put $i_0=\max(0,16-A-b-c-R)$. For each listed triple $(B,D,E)$ take multiplicity $m=3$ at a star and $m=1$ otherwise. It contributes $m$ cases with $i=0$ if $i_0=0$ and none otherwise, and $m\max(0,J-\max(1,i_0)+1)$ with $i\ge1$. Summing gives $33$ and $51$ cases respectively. For the exclusion of additive points when $I\ge4$ and $D\le4$, for $T\in\{U,V,W\}$ let $s_T$ be the difference between the permitted and the displayed contribution to $Q_T$, using $32$ and the shorter row in case of omission. For each pair let $e_T$ be the excess from the preceding table, decreased in the omitted row by six at type II and by four at type III. For each pair the table gives the number of choices containing it and the minimum of $\max_T(e_T-s_T)$ over these choices.
\[
\begin{array}{c|rrrrrr}
 & AA&AB&AC&II&HI&GI\\ \hline
 \#&32&6&10&32&12&14\\
 \min\max_T(e_T-s_T)&8&8&4&6&6&2
\end{array}
\]
Indeed it suffices to take $2\le i\le J$, requiring $i<J$ for $HI$, $G>0$ for $GI$, $B>0$ for $AB$ and $C>0$ for $AC$. Here one retains the lower bound $i\ge i_0$ in addition to $i\ge2$. The differences are independent of $i$ because every increase by one replaces one $H$ by two $I$ entries, of equal total contribution. Positivity excludes every such pair. We deduce the following assertions.

\begin{enumerate}
\item For $M=8$ we have $n_{3}\in\{2,4\}$. If $n_{3}=4$ then $G>0$ and $n_{2}\le6$.
\item For $M=16$ and $n_{4}=2$, $n_{3}=1,3,5$.
\item For $M=16$ and $n_{4}\ge 4$, if $D>4$ there is an omission in $Q_{W}$ and $n_{4}=4$, $n_{3}=0$. For $D\le4$ there is no additive point involving either extreme weight, by the displayed excesses. In this range a noncyclic $V$ action requires $D\ge4$ by the product relation and precludes an omission in $Q_V$. The enumeration then gives $D=4$ and $n_{4}=4,n_{3}=0$. If $n_{1}$ and $n_{3}$ are both at least two then $n_{4}=4$ and $n_{3}=2$.\end{enumerate}
\subsection{\texorpdfstring{$M=8$}{M=8}}
Every highest $v/2$ is fixed since the pairing of two weight-eight vectors lies in $16\ZZ$. Each corresponding fourfold has abelian stratum of polarization degree eight, so is never IHS. Thus the component is either a K3 product or has irregular base of degree at least four. For $n_{3}=2$ the $W$ projection modulo four in the reversed lattice gives the product of two squared transvections equal to the identity. Both $W$ directions agree. The fixed fourfold has to be a K3 product, so the fixed group contains no order-four element by Section~\ref{sec:fixed4}. Thus $S=\sum_T(T-1)K$ contains $2K$. But $S\subset V/4\oplus W/8$ has projection of rank at most one modulo two on $W/8$ because only weight-eight entries contribute there. This contradicts $2K\subset S$.

When $n_{3}=4$ a type $G$ occurs. Such an entry has polarization type $(1,8)$ on the stratum. At a node correct the $U$ basis by $V$ vectors to make both perpendicular to $v$. At III the projection of the $U$ basis changes the pairing by multiples of four, using divisibilities four and eight and moving pairing eight. Suppose one such entry lies on a K3 product fixed by $h=v/2$. Since the fixed group contains $8K$, there is an independent fixed involution $g$. As at the end of Section~\ref{sec:148M8}, $g$ is trivial on the degree-one elliptic factor, so fixes eight K3 surfaces inside the product. Each lies on a second fixed fourfold of $g$ or $gh$, necessarily IHS by the complementary normal argument. At most one K3 per such IHS fourfold can occur, since $h$ acts there by a nonidentity symplectic involution and Mongardi's theorem applies. But only weight four could support an IHS fixed fourfold. The positive even weights 2 and 8 have nonsquare stratum degrees 32 and 8. There are at most six weight-four entries. This is a contradiction.

If a type $G$ entry belongs to an irregular base, its prime has degree at least four. Thus all four entries belong to that prime and have type $G$. Taking $i=0$, $G=4$ in the table gives
\displaybox{\begin{array}{rrrrrrrrr|c}
 A&B&C&D&E&F&G&H&I&\text{omission}\\ \hline
 4&0&6&4&0&2&4&0&0&V\\
 4&0&8&0&1&1&4&0&0&V\\
 6&0&3&2&0&2&4&0&0&V\\
 6&0&3&2&2&0&4&0&0&W
 \end{array}}

In each row $V$ acts cyclically on the middle principal plane, by the omission or $D\le 2$. In the first two rows use $K'=V/4\oplus W/8$ containing $S$. The image of $S$ in $K'/2K'$ is spanned by the $D$ projections (dimension at most one and solely in $V$) and one additional vector from the upper orbit. Indeed the $W$ direction is constant at weight eight, while the $V$ components there, divided by two, vary only by the cyclic action on $V$. Their differences belong to the $D$ span. This remains true at III by the formal transvection formula. Thus in the first case $|S|\le 2^{8}$ and $k\ge 16$, and in the second $|S|\le 2^{7}$ and $k\ge 32$, as $D=0$. Both contradict the section bound already in the first term with $H=72$ and 60 respectively.

The last two rows have $n_{0}=6$ and three adjacent entries. All lowest primes are planes by the ratio bound against the nonlinear weight-eight entry. There is no II at weight one by the strictly insufficient excess in a complete product odd on $U$. At most one low III can occur. In the third row the pair left in $Q_{V}$ has six eighths of its degree left, and each AC point adds at least four. In the fourth row $Q_V$ is saturated. Apply the last angular argument of Section~\ref{sec:188large} at the low end. The same projection modulo four on $U$ applies here and sees only the extreme planes and their adjacent entries. A possible single III plane counts as one of the transvections modulo two and its own adjacent action is on that same linear plane. At a moving edge at least four distinct low planes occur. In the presence of this III, discard its plane as a choice of $D$. There is then at most a quadratic nonlinear part among the adjacent entries, so every remaining low plane is available for the sign comparison. Without it the degree-three contact bound there applies. This gives trivial radial action modulo four at an edge or point with two noncommuting angular actions modulo two. Apply Lemma~\ref{lem:six-radial-416} with $c=16$. Its conclusion contradicts the cyclic $V$ action.

\subsection{\texorpdfstring{$M=16$}{M=16}, preliminary exclusions}
If $n_{4}=2$ the top directions in $W$ mod two coincide, say $c$. Top II cannot be the sole action, by the meridian product. Use the $W$ projection mod four in the reversed lattice. There are two transvections with that common direction mod two, and $n_{3}$ squared transvections. The product identity implies an odd number of squared transvections in direction $c$. Indeed the squares commute with each other, and transporting them past the two simple transvections preserves whether their direction equals $c$. In a basis taking the first primitive axis to $e$, the second has coordinates $(1,2a)$ modulo four up to sign. In the convention $T_x(z)=z+\langle z,x\rangle x$ their product is
\[
 \begin{pmatrix}1&-1\\0&1\end{pmatrix}
 \begin{pmatrix}1+2a&-1\\0&1-2a\end{pmatrix}
 \equiv\begin{pmatrix}1+2a&2a-2\\0&1-2a\end{pmatrix}\pmod4.
\]
This is $1+2N_e$ or $1+2I$ according as $a$ is even or odd. The three transvection operators $N_{d}$ for the three directions form a basis of trace-zero matrices mod two, summing to I. The claim follows. The same argument uses formal transvection factors at III. A lower entry of a III of weights 8,16 cannot have $W$ direction $c$, since its pairing with the higher vector is 16 whereas the $U,V$ pairings are divisible by 32.

Each counted weight-eight entry therefore supports a fixed fourfold for the common highest half-class. This half-class is fixed by the top action and pairs integrally with all lower generators of $S$. Its stratum degree at those weight-eight entries is eight, ruling out IHS. The base degree of a K3 product is even by squaring the hyperplane pullback on $\PP^1\times \PP^1$. All the other possible bases have degree at least four. The odd count therefore requires at least one odd degree, hence at least five. Since $n_3\le5$, there is a single prime of degree five and its base is irregular. Taking $i=1$ in the table, the only corresponding tuple with $n_{3}=5$ is $(8,0,0,0,0,1,4,1,2)$ with omission $V$. But all five weight-eight entries come from that one quintic. Its transverse type is nodal, since there are no weight-four or weight-sixteen counts large enough for a quintic of type III, and II cannot have weight eight. The distinction between $G$ and $H$ is constant on a prime by the first subsection. Thus the five entries must all be of one type, contrary to $G=4$ and $H=1$.

If $n_{4}\ge 4$ and $D>4$ we have $n_{4}=4,n_{3}=0$ with a fixed even refinement on $W$. Top II is impossible in this cyclic action and top III would require a weight-eight entry. All top nodes have the same $W$ direction and give the same fixed half-class. Their strata have type $(1,4)$, by correcting $U$ vectors with $W$ vectors over $\ZZ _{2}$. There is exactly one top prime, since a K3 product is unique for this involution and an irregular component would consume all four entries. Its transported axes agree up to sign modulo four on $W$. Indeed all lower actions on $W$ mod four are trivial and the top actions preserve each axis line modulo four by the common reduction modulo two. For clarity, a transvection along $(1,2a)$ sends $e$ to a multiple of $e$ modulo four. All other axes are conjugate to the first, proving the assertion. It follows that $v/4$ for the first top vector is globally fixed. Indeed the top pairings are multiples of 64 and lower weights $g\le 4$ give multiples of $4g$. Thus $k\ge 4$. The unique numerical tuple here is $(6,1,0,8,0,1,0,0,4)$, so $H=108$. The first term of the section inequality alone excludes $k\ge 4$ since $x=108/16$ and $D$ in the section inequality equals 27.

\subsection{Application to the remaining \texorpdfstring{$M=16$}{M=16} cases}
Neither extreme has additive points. To interchange the ends, pass from $(\Lambda,\lambda)$ to $(\Lambda^\vee,16\lambda)$ and reverse the order of the blocks. The scales are again $1,4,16$. One of the two extreme weights consists entirely of linear primes by the arc ratio. We apply Lemma~\ref{lem:six-radial-416} at such a linear end. At the low end the action on $U$ is $S_{3}$. If the high end is linear the $W$ action is also $S_{3}$. Otherwise the common top half-class would be fixed and a fixed fourfold over a plane with type $(1,4)$ would be impossible. When working at that end the sign in the actual nodal vanishing line is detected by the primitive vector in the dual lattice as well, since it is just the original vector divided by its weight.

The chosen extreme gives an arrangement of planes acting by transvections mod two. The adjacent weight acts by squares modulo four, and all other weights act trivially there. For now suppose the adjacent weight also consists only of planes. There is a plane $D$ and a moving edge $L$ inside it, meaning an intersection line at which some other local extreme transvection moves its mod-two direction. To see this, perturb a general line of $D$ slightly to a generic line and group the punctures in the small disks of the intersections on $D$. Paths to the disks close to $D$ preserve the distinguished mod-two vector. The resulting cluster meridians together with $D$ generate the global image by the generic line theorem. If there is no moving edge the whole group fixes that vector. At a moving edge two noncommuting angular actions arise from different extreme directions. They have lifts commuting with the radial element by the exceptional circle bundle argument of Section~\ref{sec:edges}.

If $D$ has trivial sign, the radial loop at $L$ fixes its primitive axis modulo four. This comparison takes place in the complement of the extreme and adjacent planes, where radial transport differs from transport along $D$ only by a power of its own meridian. Since the radial action centralizes the two noncommuting transvections, whose primitive vectors form a basis, it is scalar $\pm I$ modulo four. Thus it is $I$. More generally if the $V$ action is cyclic and $D$ has nontrivial sign, the squared eigenvalue on $D$ has branch divisor two distinct lines as in Section~\ref{sec:edges}. Indeed the sign is detected modulo four and is unramified away from the intersections with the two active weights. Use the radial loop at the point where these lines intersect. When the original moving edge was not a sign line the previous comparison works at that edge already. Otherwise this point belongs to that moving edge, and the noncommuting angular actions are still obtained near the point by directions close to the edge. The point-radial transport has positive sign since it winds once around each sign line in $D$. Again it fixes the primitive axis and acts as $I$ modulo four. Lemma~\ref{lem:six-radial-416} gives a contradiction whenever the action on $V$ modulo two is cyclic.

If an adjacent component is nonlinear, use the opposite linear end with linear adjacent components unless both extremes are linear and both adjacent weights have nonlinear primes. Indeed a nonlinear prime at one extreme forces the opposite extreme and its adjacent weight to be linear by ratios 16 and 8. In the exceptional case the table gives $n_{4}=4,n_{3}=2$. Use the high end. As in Section~\ref{sec:1216large}, the four planes generating $S_{3}$ meet along a common line $L$. There is a single adjacent quadric. For a high plane whose quadric section is reduced, the sign is trivial away from $L$. Indeed, along any other edge the action modulo four is generated by its own transvection $T_{x}$ and the square of a single other transvection $T_{y}$. For a general intersection with this quadric the two branches are transverse except possibly along a double line. In the transverse case $T_{y}^{2}$ fixes $x$ if it acts by sign on it, since $T_{y}^{2}x=x+2\langle x,y\rangle y$ cannot equal $-x$. In the double-line case angular transport close to the plane can include two conjugate squares. This case can be avoided by the choice of plane, as detailed next.

An irreducible quadric in $\PP^3$ is smooth or a cone. For a smooth quadric no plane section is a doubled line. For a cone a doubled-line plane is tangent along its generator and passes through its vertex. Among planes of the pencil through $L$, if $L$ does not pass through the vertex only one passes through it. If $L$ passes through the vertex, the tangent planes of this pencil are indexed by the intersection of a line with the conic of tangent planes of the cone, hence at most two. We can therefore choose a high plane $D$ whose quadric section is reduced. If the quadric contains $L$, choose $D$ also different from its tangent at a generic point of $L$ (an identically tangent plane there already has doubled section). Away from $L$ there are now no sign lines on $D$, by the transverse calculation, so the sign is trivial by the quadratic eigenvalue. At $L$ the radial comparison near the $D$ direction is unchanged since no other active branch has the same tangent direction. This gives the same contradiction. In this exceptional case $V$ is cyclic, since $D=4$ with noncyclic $V$ would force $n_{3}=0$ by the table.

It remains to consider noncyclic $V$. Then $D=4$ in the table notation, $n_{0}=6,n_{1}=3,n_{4}=4,n_{3}=0$. If the high end is linear, the four planes meet along a single line, there are no adjacent entries, and the sign must be trivial since the divisor of odd multiplicities of a plane quadratic cannot consist of just one line. If the high end has a nonlinear component, all low and next-to-low components are planes. Every low plane has trivial sign, since a sign lasso of norm four would violate the bound on the ratio against the nonlinear weight-sixteen tangent orbit of Section~\ref{sec:radon} (the ratio here is sixteen). In either situation we apply Lemma~\ref{lem:six-radial-416} at a moving edge. On $U$ the angular product in the projected arrangement is identity modulo two, so at least four distinct extreme planes pass through this edge. The count is even, and two equal transvections could not move each other. Each of their angular directions must also carry a nonidentity $V$ action. The only contributions on $V$ are the four $D$ entries, one per node or III and two per II. The total multiplicity in a general normal slice at the edge is at most four, by the degrees. Thus all four directions occur with multiplicity one and the degree-four divisor of the $D$ entries has multiplicity four along the edge. Its equation is therefore binary homogeneous, so it is a union of planes of the pencil. Its four required directions coincide with extreme planes, impossible since the extreme components are nodal with only their one assigned weight. This finishes the proof.

\section{\texorpdfstring{Type $(1,8,8)$ with maximal weight eight}{Type (1,8,8) with maximal weight eight}}\label{sec:188large}

We show that the theta inequality for $(1,8,8)$ and $M=8$ is incompatible with the local monodromy.

Use the fibration with a section and simple generic fibre of Section~\ref{sec:1416large} with $d=64$ and $M=8$. Write $\Lambda =U\oplus W$ of scales 1,8, with $W$ of rank four. Then
$8n_0+4n_1+2n_2+n_3=72$.
The low projection onto $U$ modulo four gives $n_{0}+2n_{1}\equiv 0$ mod 4 as in Section~\ref{sec:1416large}. We use $N\ge 16$ by Subsection~\ref{sec:radon-sub8}, and $n_{0}\ge 4$.

\subsection{A theta bound}
For the pairing $2\lambda$ take $\Pi =U+W/4$ of type $(1,1,2)$. Take the three principalizations $\Gamma _{r}$ of Section~\ref{sec:148M8} by halving a generator in direction $r\in U$ modulo two. The rank-four block $W/4$ is preserved mod two in all quotients, as the $W$ block into $U$ in the original monodromy is divisible by eight. Its orthogonal is the principalized $U$ plane. Write $\eta$ for the nonzero element of the image of $U$ there. The low action permutes the three quotients transitively. By the intrinsic stabilizer lemma of Section~\ref{sec:148M8} no theta constant with $q(\eta )=1$ on any quotient vanishes identically.

Take the eighteen constants odd on both planes. Their degree bound is 144 in quarter units. At a node with vector $v$ and weight $g$ the width on primitive $x=v/2^{i}$ is $2^{2i}/(2g)$.

\begin{enumerate}
\item Weight one. On the matching quotient $v/2$ at width two gives pure $U$, on the others $v$ at width $1/2$ gives $\eta$. All shift and contribute nine together.
\item Weight two. The $U$ component divided by two is odd, as is the $W$ component. On the matching quotient $v/4$ of width four has both projections nonzero, so two shift. Elsewhere $v/2$ of width one reduces to $\eta$ and all shift. The contribution is ten.
\item Weight four. The vector $v/4$ has width two. Its $W$ projection is nonzero. The $U$ projection vanishes on the matching quotient and equals $\eta$ on the others. Four shift on the first and two on each other, contributing eight.
\item Weight eight. The vector $v/4$ has width one with pure nonzero $W$ projection, so four shift on each quotient, contributing six.\end{enumerate}
At II the split moving plane has weight one or eight. In the former case after principalization it is the $U$ plane mod two. All eighteen characteristics are active-odd. The Hodge and closed period estimate contributes at least $9/6+18\cdot5/6=33/2$ in ordinary units, so the excess over the formal rows is 12. At weight eight the active elliptic plane is in $W$, and nine characteristics are active-odd. This contributes at least nine ordinary units, with excess six.

At III with weights 1,2 let $e$ be the lower vector, $v=(T-1)e$ the higher one. Then $e,v/2$ in $\Pi$ span an active plane of degree two mapping onto the radical, since their $U$ components are independent modulo two by the pairing. The plane splits by its even pairings with $\Pi$. For $r$ the direction of $e_{U}$, the active elliptic plane after principalization reduces to pure $U$, so all six factors are active-odd. For the other quotients the plane contains $\eta$ and the other basis vector has $W$ projection $v_{W}$ nonzero modulo two. Two factors per quotient are therefore active-odd. The contribution is at least $9/4+10\cdot3/4=39/4$ ordinary units, exceeding the formal contribution by five. Weights 2,4 are impossible as the pairing is divisible by eight. At weights 4,8 the active pair $e/4$,$v/4$ is unimodular, with symplectic $W$ projections. The former reduces into $W$ on the matching quotient, with $\eta$ added on the other two. Thus three, one and one factors are active-odd on the respective quotients. This contributes at least six ordinary units, exceeding the formal contribution by $5/2$.

Consequently
$9n_0+10n_1+8n_2+6n_3\le144$.
With the preceding numerical and parity conditions the only tuples are
\displaybox{(6,3,3,6),\qquad (6,3,4,4),\qquad (6,3,5,2),\qquad (8,0,0,8).}
Indeed $n_{0}$ is 4, 6 or 8. Fix $n_{1}\ge 0$ with $n_{0}+2n_{1}$ divisible by four, and substitute $n_{3}=72-8n_{0}-4n_{1}-2n_{2}$ into the displayed inequality and $N\ge 16$. More explicitly the interval is
\[
 \max\bigl(0,\lceil(288-39n_0-14n_1)/4\rceil\bigr)
 \le n_2\le
 \min\bigl(56-7n_0-3n_1,\lfloor(71-8n_0-4n_1)/2\rfloor\bigr).
\]
For $n_0=4$ it is empty for all admissible $n_1$. For $n_0=6$ it gives $n_1=3$ and $3\le n_2\le5$, and for $n_0=8$ it gives $n_1=n_2=0$. The differences between $144$ and the formal contributions are $0,4,8,24$ quarter units respectively. The first three are purely nodal by the excesses. In the last one the low entries are nodal and at most one top II can occur.

\subsection{Angular obstruction for a separated extreme}
If working at the top replace $\Lambda$ by its integral dual scaled by eight, so the chosen end has scale one. The projection mod four onto the first block of rank two or four is a representation, seeing just this end and the adjacent weight, by ordinary transvections and squares respectively. The other block has scale eight. The actual signs on a nodal moving line are unchanged by dualizing.

\begin{lemma}\label{lem:six-radial-188}
At an edge or a point let the radial element $M$ commute with two angular lifts. Suppose the first induces a transvection in $x$ on the first block modulo two and the second takes $x$ to $y$ with $\langle x,y\rangle$ odd. Neither of the following is possible.
\begin{enumerate}
\item The first lift acts modulo four by a transvection in a primitive lift of $x$ fixed by $M$ modulo four.
\item The action of $M$ on the whole first block is trivial modulo four.
\end{enumerate}
\end{lemma}
\begin{proof}
Lift $x$ modulo four, using the specified vector in the first case, and let $y$ be its image under the second angular lift. Commutation shows that $M$ fixes both vectors modulo four. Conjugating the first angular lift by the second gives two angular lifts acting by transvections in $x,y$ modulo four in the first case, modulo two in the second. Let $R$ be their commutator. Modulo two it acts by order three on the indicated plane. The rational image $L$ of $(R-1)^6$ is the sum of the primary spaces of $R$ away from one, since the lattice has rank six. As $R$ fixes the radial invariant vectors and is symplectic, this image lies in their orthogonal, the moving span. The restriction of $M$ to $L$ has no eigenvalue one. To see the latter, the ordinary $M$-invariants are fixed by all local elements by Section~\ref{sec:edges}, and the generalized eigenspace at one modulo the invariant space identifies via $M-1$ with a subspace of the invariant space by weight-one monodromy. Thus $R$ has only eigenvalue one there. Take integral lifts of $x,y$ in the full lattice and apply $(R-1)^{6}$ to them, obtaining $x',y'$ in $L$. In the first case their first projections modulo four still belong to the indicated plane since both transvections preserve it, and have odd mutual pairing. Thus $M$ fixes both projections modulo four. In the second case the projections of $x',y'$ are still independent modulo two and have odd pairing, while all first projections are fixed modulo four. The two rows on $L\cap \Lambda$ given by pairing with $x',y'$ are independent modulo two. Composing each row with $M-1$ gives zero modulo four by symplecticity and the scale eight of the other block. The two rows thus give a surjection from the cokernel of $M-1$ on the integral lattice of $L$ onto $(\ZZ/4)^2$, by independence modulo two. Consequently 16 divides its nonzero determinant.

Every cyclotomic primary of $M$ of multiplicity one, or having a single rational Jordan block, has commutative linear centralizer there, so $R$ kills it after subtracting the identity. The remaining rational primary spaces have total dimension at most six. A nontrivial contribution to the determinant valuation comes only from factors $\Phi _{2}$, $\Phi _{4}$, $\Phi _{8}$. Indeed for $n>1$ the integer $\Phi_n(1)$ is even only for $n$ a power of two, when it equals two. A repeated $\Phi_8$ would require rank eight. Writing $m_2,m_4$ for the multiplicities of $\Phi_2,\Phi_4$ on $L$, we have $m_2+m_4\ge4$ and $m_2+2m_4\le6$. If $m_4=1$, the corresponding primary in the full lattice would have multiplicity at least two to survive $R-1$, which already needs rank $3+4>6$. If $m_4=0$, no other nontrivial primary can survive alongside at least four copies of $\Phi_2$ since it would require rank at least four. Thus either only $-1$ occurs, or $m_2=m_4=2$. In the latter case the full lattice is exhausted by these two primaries. Both are semisimple, since a single Jordan block was killed. Thus $f(M)|_L=0$ for $f(t)=(t+1)(t^2+1)$. This is impossible after pairing $f(M)x'$ with $y'$ modulo eight. The constant term $f(1)=4$ contributes four times an odd number, and the first-order term $f'(1)=6$ times a multiple of four. For $j\ge2$ the pairing of $(M-1)^jx'$ with $y'$ equals the pairing of $(M-1)^{j-1}x'$ with $(M^{-1}-1)y'$. Both first projections are divisible by four and the other block has scale eight, so this pairing is zero modulo eight. If only $-1$ remains then $(M+1)^{2}=0$ on $L$ by weight-one monodromy. Use $f(t)=(t+1)^2$. In either case $f(1)=4$, $2\mid f'(1)$, so $0=\lambda(f(M)x',y')\equiv4\pmod8$. \end{proof}

When the adjacent weight is absent or nodal and linear, and the chosen extreme is all linear, a nodal plane $D$ whose projected axis is moved by some meridian yields the contradiction directly. Perturb a general line of $D$ as in Section~\ref{sec:edges}. The generating local clusters have some edge $L$ with an angular action sending the projected axis to a vector with odd pairing, since the active actions are transvections or an order-three rotation on a symplectic plane. An order-three rotation moves $x$ only if the projection to its plane is nonzero, and that projection pairs oddly with its rotate. Choose $D$ at the low end using the $S_{3}$ action. At a linear high end a nodal plane also has to move. Indeed if its direction were fixed modulo two then $v/2$ would be fixed in the original polarization kernel, since $v_U$ is even. The resulting fixed fourfold over that plane is impossible for stratum degree eight. The angular lifts commute with the radial element by the exceptional circle-bundle argument of Section~\ref{sec:edges}. In the projected representation the lift about the direction of $D$ acts by its primitive transvection modulo four, since the other active planes have distinct directions and the remaining branches have trivial projection. In this linear arrangement the radial action on $x$ modulo four agrees with the sign of the transport on $D$, since the extra $D$ meridian fixes $x$. This comparison takes place entirely in the projected representation. A positive sign gives the contradiction at $L$. A negative sign requires a second sign line by the normal Hamiltonian quadratic on $D$, and the radial sign is then positive at the intersection point of the two lines. Near this point take the moving angular directions close to the original edge, as in Section~\ref{sec:1416large}. This again contradicts Lemma~\ref{lem:six-radial-188}.

This excludes $(8,0,0,8)$. Indeed one end must be all linear by the arc ratio. Both have nodal entries as at most one top II is allowed by the degree bound.

\subsection{The three tuples with six low nodes}
Suppose some low component is nonlinear. Then all highest components are linear by the ratio bound of Section~\ref{sec:radon}. Their reductions modulo two include two with odd pairing in the $W$ block. Indeed otherwise all highest $v/2$ would be invariant since all generators of $S$ of weight less than eight pair integrally with them. A fixed fourfold over a plane of stratum degree eight is impossible, by Section~\ref{sec:fixed4} and Section~\ref{sec:fixed_small}. Consequently the Weil pairing on $S$ has exponent eight, by evaluating it between the two corresponding generators $v/8$, $v'/8$.

A nonlinear component of weight four would now give the ratio-four situation of Section~\ref{sec:parabolic}. The short roots of norm two are perpendicular or parallel, and their orbit spans the variable space of dimension $w$. Thus a short-root orbit has at most $2w$ members. It lies in the integral parabolic lattice, so Lemma~\ref{lem:six-integral-labels} applies. The scalar $C$ in \eqref{eq:orbit} of Section~\ref{sec:radon} is positive, integral and at most four, and must annihilate the Weil pairing on $S$. This contradicts exponent eight. Hence the adjacent weight at the top also consists entirely of planes. Apply Lemma~\ref{lem:six-radial-188} at that end.

We are left with the case of six low planes. Project onto $U$ modulo four, where only these planes and the three weight-two entries act. On $U$ mod two choose a moving edge $L$ of the plane arrangement. The radial mod-two action commutes with two noncommuting transvections, hence is identity. Thus at least four distinct low planes pass through $L$. The count is even and two alone would have equal directions.

Choose one of these planes $D$ as follows, writing $F$ for the degree-three divisor of weight-two entries. We require for every $p$ on $L$
$\operatorname{mult}_p(F|_D)-\operatorname{mult}_p F\le1$.
For planes and quadrics this is automatic (a distinct plane contributes zero). For an irreducible cubic the only difficulty is a smooth point of $F$ where $D$ is tangent and its section has multiplicity three. If the cubic does not contain $L$ there are at most three candidate planes. If it contains $L$, the tangent-plane map along $L$ is given by the two normal derivatives of $F$, binary quadratics. If constant it gives at most one plane. Otherwise cancel their common divisor. At a smooth point with multiplicity three in the tangent section the map must ramify. The mixed coefficient of the line coordinate times the in-plane transverse coordinate vanishes. The map to the pencil has degree at most two so gives at most two such points. This proves the choice.

The radial $M$ at a generic point of $L$, and also the point-radial $M$ at any point of $L$, commutes with two angular lifts of noncommuting mod-two transvections. Its action on $U$ modulo four is scalar $\pm I$. In fact commutation modulo two gives identity there. Writing $M=I+2B$ modulo four, $B$ commutes modulo two with the two transvections, hence is scalar. As above the angular obstruction proof works for lifts only reducing to the desired transvections since the whole first block is fixed modulo four in the positive case.

We detail why this scalar equals the sign along $D$. Take a generic direction inside $D$ at the centre and a general normal direction, writing $t$ for the coordinate along the former and $s$ normal to $D$. In the blowup chart $q=s/t$ compare the radial circle $|t|=\epsilon$ at a small fixed generic $q$ and a circle at much smaller $q$, sufficiently close to the strict transform of $D$ that the action on its axis gives the angular sign. Shrink $q$ along a generic ray. Other low planes can be avoided by choice of direction and the small starting $q$, since none shares the direction of $D$ in this slice. Among the adjacent branches, after dividing out $t^{\operatorname{mult}_p F}$, the equation on $q=0$ has order precisely $\operatorname{mult}_p(F|_D)-\operatorname{mult}_p F$ in $t$ by the generic choice. If this order is zero there is no crossing. If it is one the strict equation is smooth and can be written $t=h(q)$ with $h(0)=0$ by the implicit function theorem. It is not identically zero since the strict equation has no exceptional component in a generic slice. The modulus of $h$ along a small ray is strictly increasing, so one crossing occurs. The two circles therefore differ in monodromy by at most one conjugated adjacent square. A possible change of winding along $D$ does not alter the sign. Since both actions preserve the projected axis up to sign and a square $1+2N_{y}$ cannot send a primitive $x$ to $-x$ modulo four, their signs agree. All comparisons here use the representation ignoring inactive branches, which factors through this projected complement by normal generation.

If $M$ is positive the angular obstruction applies at the edge. If it is negative, the sign line $L$ and its second sign line on $D$ give positive radial sign at their intersection. The same comparison and the same noncommuting angular directions near $L$ apply at that point. This gives the final contradiction.

\section{Polarizations of degree 256}\label{sec:d256}

We prove that no triple of elementary divisors of product $256$ in Section~\ref{sec:pure} can occur.

We exclude the three types
\displaybox{(1,4,64),\qquad (1,8,32),\qquad (1,16,16)}
for every maximal weight, including linear discriminant components. We use the model of Proposition~\ref{prop:rank2}, the integral parabolic lattice, the angular period and lasso estimates, and the fixed-fourfold tests. The arithmetic data are $12t=6$ and $dt^3=32$. We need only the following upper gap estimate from the angular section. If the largest nonlinear weight is $y$, every weight is at most $8y$. Equality requires all nonlinear weights to equal $y$, and gives a lasso of norm $4(8y)$ pairing into $8y\ZZ$. In particular there is no need to exclude a gap of three by an additional local argument.

Write $\Lambda=U\oplus V\oplus W$ with scales $1,a,c$. Write $n_j$ for the number of formal entries of weight $2^j$ on a general line, $N=\sum n_j$, $r=b_2(X)$ and $w=N-10-r$ for the rational variable rank. The signed two-label argument of Subsection~\ref{sec:radon-sub8} gives $w\ge2$ and $N\ge16$.

The first projection modulo four is a representation since the other scales are divisible by four. A formal transvection of weight one projects to a primitive transvection and one of weight two to its square, while larger weights give the identity. Indeed the correction of a vector $x$ by the formal entry $v$ is $\lambda(x,v)v/\operatorname{div}(v)$, and $v_U$ is divisible by the weight. For weights one and two its quotient by the weight is primitive at two. Use the two formal factors for II and III as in Section~\ref{sec:1216small}. The order-four abelianization character gives
$n_0+2n_1\equiv0\pmod4$.
The reciprocal sum $\sum n_j/2^j=6$ and $N\ge16$ exclude $n_0=6$. By the congruence $n_0$ is even, so $n_0\ge4$ leaves only four. Then $n_1$ is even, and $n_1=4$ would use the entire remaining reciprocal sum with only eight entries in all. This gives
\displaybox{n_0=4,\qquad n_1=0\text{ or }2 .}
The action on $U$ modulo two has no common fixed nonzero vector by vanishing generation. If there is a low node or III the group is $S_3$. Otherwise there are exactly two II points counted with degrees, and the image is cyclic of order three.

\subsection{Two low II points}
Use principalizations with invariant symplectic splitting modulo two into blocks of ranks two and four, permitting the principalizations to be permuted. At low II the split active elliptic plane reduces to the first block. On each quotient take the six even theta constants odd on both blocks, omitting the effective even one if necessary. By simplicity there are at least five retained per quotient. If $b$ denotes the number of retained factors, the degree bound is $2b$. In case of permutation take sums over the quotients and divide by their number, so $b$ denotes the average. The two low II points contribute at least
$2(1/12+5/6)=11/6$
per retained factor by the Hodge and closed-period estimates. Every other nodal entry contributes at least $1/8$ per quotient for the entire retained product. Indeed the width is at least one. For a direction supported only in the first or only in the second block, six or four of the refinements take value one respectively. For a direction supported in both, the odd refinement of the first plane complements the second-block values, leaving two. Thus at least one retained factor shifts. A further additive point contributes at least $5/12$ by Hodge loss, more than two such formal entries. The remaining $N-4\ge12$ entries therefore require
\[
 2b\ge \frac{11b}6+\frac{N-4}8,\qquad
 1\ge \frac b6\ge \frac{12}8,
\]
a contradiction.

We verify the lattice assertions.

\begin{enumerate}
\item For $(a,c)=(4,64),(16,16)$ use $\Gamma=U+V/\sqrt a+W/\sqrt c$ with form $\lambda$. The elementary-divisor blocks preserve this principal lattice and the decomposition of its reduction into $U$ and its complement. At weight $g$ the component in any block of scale $b$ is divisible by $g/\gcd(g,b)$ in the original lattice. Its content in $\Gamma$ is thus at least $\sqrt g$, since $\sqrt b\,g/\gcd(g,b)\ge\sqrt g$. The width is content squared divided by $g$. The low II plane is unimodular and reduces to $U$.
\item For $(a,c)=(8,32)$ use $\Pi=U+V/4+W/8$ with form $2\lambda$, of type $(1,1,2)$. The radical modulo two is $U$. Take all three principalizations $\Gamma_s$ obtained by halving a nonzero direction $s$ of this radical. The $V/4,W/8$ blocks project to even vectors in $U$ under transport, and their cross blocks are even by the scale ratio. Their four-space and its orthogonal therefore give the required splitting. The low II plane in $\Pi$ has degree two and projects onto the radical. Its enlargement on each principalization is unimodular and reduces to the first plane since the $V/4,W/8$ components of its halved vectors are even. At weight $g\ge2$ the contents in $\Pi$ are at least $\sqrt{2g}$, using the lower bounds $g,4g/\gcd(g,8),8g/\gcd(g,32)$ on the blocks. Hence the width, now content squared divided by $2g$, is at least one.\end{enumerate}
\subsection{Existence of a nonlinear low prime}
Suppose all low entries occur on planes. The projected group modulo two is $S_3$ by the preceding exclusion. It acts through a linear arrangement of four transpositions or two transpositions and one three-cycle. The planes have a common line. Indeed a plane carrying a transposition must have an intersection line where its direction is moved locally, or the generic-line cluster argument would give a fixed vector. The radial product there is central in $S_3$ and therefore trivial. For four transpositions there must be four incident planes, since the count is even and two alone could not move one another. With only three planes all three are needed for the same reason. Projection to the punctured pencil shows the full $S_3$ already occurs locally. Additional angular directions invisible modulo two do not affect the surjection.

At a general point of the common line the radial element $M$ acts trivially on $U$ modulo four. To see this, it commutes with angular lifts of two noncommuting transpositions modulo two. Thus its first projection modulo two is the identity. Writing that projection modulo four as $I+2B$, the matrix $B$ must commute modulo two with both transvections, hence is scalar. The only possibilities are $I,-I$. Perturb a general transverse line through the point slightly. All low intersections lie in the radial cluster, and outside it at most $n_1\le2$ formal square transvections can act on the first projection modulo four. A product of at most two squares cannot equal $-I$. The three rank-one nilpotents $N_u(x)=\langle x,u\rangle u$ for the nonzero vectors of $\FF_2^2$ are linearly independent with sum $I$, and the squares are $I+2N_u$ modulo four. The general-line product relation now proves the claim without a tangency assumption on adjacent primes.

For $a=4$ Corollary~\ref{cor:six-angular-4} applies with $c=64$, since it uses only divisibility of the last scale by eight. There are either four reflection directions or two reflections and an order-three reduction. Their minimum total angular order exceeds one in either case.

For $a\ge8$ there is already a pairing contradiction by the first part of the proof of Lemma~\ref{lem:six-radial-416}. In the Fitting summand of the angular commutator on which the commutator minus identity is invertible, the radial eigenvalues are all $-1$ and the rank is four. This conclusion uses only the first projection and the radial rank bound. The image of $M+1$ is isotropic there. For $x,y$ projecting onto a basis of $U$ modulo two, the first components of $(M-1)x,(M-1)y$ are divisible by four and all other blocks have scale divisible by eight. Thus
$0=\lambda((M+1)x,(M+1)y)\equiv 4\lambda(x,y)\equiv4\pmod8$,
a contradiction. Therefore some weight-one prime is nonlinear.

\subsection{The finite parabolic count}
The nonlinear ratio bound now makes every nonlinear weight at most four. The upper gap estimate gives the following alternatives.

\begin{enumerate}
\item If there is a nonlinear weight four, every weight is at most sixteen. A weight 32 would require all nonlinear weights to equal four, contradicting the nonlinear weight one.
\item If the largest nonlinear weight is two, every weight is at most eight by the same argument. Here $n_1=2$ and the residual load is one, allowing at most eight more entries and giving $N\le14$.
\item If the largest nonlinear weight is one, again every weight is at most eight. With $n_1=2$ the preceding count still applies. With $n_1=0$ and maximum weight at most four we have $N\le4+8$. Thus the only remaining possibility in this case is $n_1=0$ and maximum weight eight.\end{enumerate}
In the first alternative a norm-eight arc pairs into $4\ZZ$. It has nonzero pairing with some norm-two root $e$ since the short orbit spans the variable part. Equality in Cauchy forces the arc to equal $\pm2e$. In the last alternative the extremal lasso $u$ has norm 32 and pairs into $8\ZZ$. Taking a short root $e$ with nonzero pairing again forces equality in Cauchy and $u=\pm4e$. In both cases $(e,L)\subset2\ZZ$. The orbit of $e$ spans the variable part, and its distinct directions are mutually orthogonal by the even pairings. For each norm-two generator $e$ the projection of $x\in L$ is $(x,e)e/2$ in the positive convention and hence lies in $\ZZ e$. Subtracting the projections to these mutually orthogonal lines leaves an integral vector orthogonal to the variable space. This gives an orthogonal splitting of $L$ with variable summand $A_1^w$. At most $r-2$ elementary divisors of the discriminant of $L$ can be divisible by four, since only the fixed summand contributes them.

In the finite parabolic complex write
\displaybox{K\longrightarrow P=\bigoplus_{j\ge1}(\ZZ/2^j)^{n_j}
 \longrightarrow K .}
Write $A=\ker(P\to K)$, $B=\im(K\to P)$, and let $\nu$ denote the minimum number of generators of a finite abelian two-group. The quotient $2P/2A$ is a quotient of $P/A\subset K$. Also $2A\cap B$ is a subgroup of a quotient of $K$. Both have at most four generators, since a subgroup or quotient of a finite abelian $2$-group cannot require more generators than the group. The exact sequences with these respective quotient and kernel terms give
\[
 \sum_{j\ge2}n_j=\nu(2P)\le \nu(2A)+4
 \le \nu\bigl(2(A/B)\bigr)+8 .
\]
Here $A/B$ is the discriminant group of $L$. Hence $N-4-n_1\le8+(r-2)$, $w\le n_1$.
It follows that $n_1=2,\ w=2$, and the first alternative holds.

At least two weight-four entries occur on a nonlinear prime, contributing at least $1/2$ of the remaining reciprocal sum of one. Each further reciprocal weight is at least $1/16$. Thus
\[
 \frac{N-8}{16}\le 6-4-\frac22-\frac24=\frac12,\qquad N\le16 .
\]
Equality is necessary by $N\ge16$. Every entry after the two required weight-four entries must then have reciprocal weight $1/16$, so there are exactly eight weight-sixteen entries. We have
\displaybox{(n_0,n_1,n_2,n_3,n_4)=(4,2,2,0,8),\quad r=4,\quad H=144 .}
The parabolic determinant formula gives
\displaybox{|\operatorname{disc}L|
    =\frac{k^2}{256^4}\,2^{2+2\cdot2+4\cdot8}=64k^2 ,}
where $k$ is the order of the fixed kernel. Since the variable part splits as $A_1^2$, the fixed integral lattice $T_{\mathrm{fix}}$ has determinant $16k^2$. It is positive definite of rank $r-2=2$.

The integral fixed-part theorem lifts every $x\in T_{\mathrm{fix}}^\vee$ to an integral class on the sixfold with normalized square $q(x)$. At $d=256,\ t=1/2$ the Riemann--Roch polynomial gives
\displaybox{4\binom{2q(x)+3}{3}\in\ZZ .}
Thus $2q(x)$ is integral. Indeed at any prime of negative valuation all three numerator factors would have that same negative valuation, which even the factor $4/6$ could not offset. By polarization, multiplying the form on $T_{\mathrm{fix}}^\vee$ by four gives an even integral positive binary lattice. Its determinant is $16/(16k^2)=1/k^2$. For $k>1$ this is not an integer, and for $k=1$ it is one, impossible since the determinant of an even binary form is zero or three modulo four. This excludes the final profile for all three types.

\section{Galois covers of directions and lifting weight labels}\label{sec:all-lift}

We extend the evaluation maps to the normalization of the space of lines through a general point and determine the obstruction to division of these maps by an integer.

Let the base be $B=\PP^n$, with $n\ge3$, and write $U$ for the open of smooth fibres. Let $A=f^{-1}(U)\to U$ be the abelian scheme of Section~\ref{sec:notation}. We use geometric integrality in codimension one, the parabolic comparison and the orbit formula of Sections~\ref{sec:parabolic}--\ref{sec:all-linecomparison}, simplicity of the very general fibre and maximal variation. Write $W$ for the nonzero, absolutely simple variable part of the parabolic cohomology and $w$ for its dimension. Give $W$ the negative of the parabolic intersection form, which is positive definite. At a smooth value $b$ we have $\Lambda_b=H_1(A_b,\ZZ)=H^1(A_b^\vee,\ZZ)$. Denote the primitive alternating form by $\lambda$. For $N>0$ the moving lattices generate $\Lambda_b$, so
\[
 (A_b^\vee[N])^{\pi_1(U,b)}
 =\Hom\left(\Lambda_b\Big/\sum_i(T_i-1)\Lambda_b,\ZZ/N\right)=0 .
\]

Over the open of transverse lines let $L$ be the free integral parabolic lattice. An integral dual label $m\in W\cap L^\vee$ gives a section of the dual abelian scheme on the smooth part of the corresponding line. These sections are additive and vary algebraically on the appropriate finite covers. Additivity follows also by tensoring the line bundles in the construction, since the ambiguity from the base restricts trivially to a fibre. We denote their evaluations at a marked smooth base point by $\nu_m$.

\subsection{Extension on the finite cover}
Take a very general $b\in U$ with simple fibre at which the derivative of the period map is injective. We have $\dim P_b=n-1$ for the star $P_b=\PP(T_bB)$. Let $\pi:Y\to P_b$ be a connected component of the normal finite cover splitting the monodromy on $W$, obtained by taking the normalization in a finite Galois extension of the function field. Its deck group is the monodromy on this star. One may use any larger finite Galois cover. Put $H=\pi^*c_1(\cO_{P_b}(1))$.
\begin{lemma}\label{lem:star-extension}
For each $m\in W\cap L^\vee$, evaluation at $b$ extends uniquely to a morphism
$\nu_m:Y\longrightarrow A_b^\vee$.
\end{lemma}
\begin{proof}
Indeed, resolve $Y$ and use the tautological family of lines over the resolution. This family is smooth, being a projective bundle over a smooth variety. Its rational evaluation section extends over the open of marked points in $U$ by the extension theorem for maps to abelian schemes. Equivalently resolve indeterminacies by smooth blowups and use that their fibres are connected by chains of rational curves, all mapped constantly in the appropriate abelian fibre.

Over a point of $Y$ lying over a possibly special line $\ell$, the connected exceptional fibre now gives a connected family of sections over $\ell\cap U$. The generic dual abelian variety over this line has zero constant trace. A positive-dimensional constant part would specialize to a positive-dimensional abelian subvariety at $b$ by extension of homomorphisms over the smooth curve and local constancy of their rank on first homology. Simplicity at $b$ then makes the family isogenous to a constant family, contradicting injectivity of the period derivative along $\ell$. By Lang--Néron \cite{LN59}, the sections over this line form a countable group. Evaluation at $b$ therefore maps the connected exceptional fibre to one point. The graph descends by properness, quasi-finiteness and normality, proving the assertion even above higher-codimension boundary strata.
\end{proof}

\subsection{The trace identity}
\begin{lemma}\label{lem:star-trace}
Extend $m\mapsto \nu_m^*a$ linearly to rational or real labels, writing $x_m(a)$ for these degree-one classes when the evaluation is only defined up to isogeny. For an orthonormal basis $e_1,\ldots,e_w$ of $W_\RR$ and $a,a^\prime\in H^1(A_b^\vee,\QQ)$, we have in $H^2(Y,\RR)$
\begin{equation}\label{eq:all-lift-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \sum_{i=1}^w x_{e_i}(a)\smile x_{e_i}(a')
          =\lambda(a,a') H .$}
\end{equation}
\end{lemma}
\begin{proof}
Choose the sign of $\lambda$ compatible with positivity. The class on the left is invariant under the deck group. Over characteristic zero the invariant cohomology of a finite group quotient is the cohomology of the quotient, including for a singular cover, by proper base change and exactness of invariants. The class is therefore proportional to $H$. To compute its coefficient choose any nonzero integral label $m$, and use the full line-monodromy orbit $\cO$. Absolute simplicity gives
\displaybox{\sum_{u\in\cO} u\otimes u
       =\frac{|\cO|\|m\|^2}{w}\,\mathrm{id}.}
On a general pencil in the star, consisting of lines through $b$ in a general plane, the integral of the left side of \eqref{eq:all-lift-1}, divided by the degree of the cover, is thus $\lambda(a,a')$ by the orbit pairing formula. If a cover splits over the pencil one takes the whole orbit in the pairing formula, counting each label once. Indeed, after summation over the orbit, each sheet contributes the same sum. Dividing the orbit pairing by $|\cO|\|m\|^2/w$ gives the pairing for the orthonormal basis. The normalized integral of $H$ on the inverse image of the pencil is one by the projection formula.
\end{proof}

Consequently $w\ge n-1$.

Indeed choose $a,a'$ with nonzero pairing. The $(w+1)$-st power of the left side of \eqref{eq:all-lift-1} vanishes by anticommutativity in degree one. The powers of $H$ are nonzero up to exponent $n-1$ by finiteness. The dimension formula of Section~\ref{sec:parabolic} now gives $N=w+4n+r-2\ge 5n+r-3$, where $r=b_2(X)$ and $N$ counts the transverse weights.

\subsection{The lifting torsor}
Let $R\subset W\cap L^\vee$ be any full-rank monodromy-invariant lattice of integral labels. Let $P\supset R$ be a monodromy-invariant overlattice, with $F=P/R$ killed by $N$. These are local systems on the open of transverse lines. The rational evaluations of integral labels extend over the smooth transverse marked incidence on the finite cover trivializing the labels, by extension of rational maps from a smooth variety to an abelian scheme over the base. The descent relations hold by separatedness. Over the incidence of a transverse line and a smooth marked point there is therefore a finite étale torsor of homomorphisms $s:P\to A_b^\vee$, $s|_R=\nu$.
Fibrewise this follows from Smith normal form and surjectivity of multiplication on an abelian variety. Its coefficient group is
\displaybox{T=\Hom(F,A_b^\vee[N])
         = E\otimes_{\ZZ/N} A_b^\vee[N],
 \qquad E=\Hom(F,\ZZ/N).}
The first tensor factor comes from lines, the second from marked points. The lift is required only on the star of a fixed very general $b$. If it exists there, each lifted label is a morphism on its own finite normal cover. Indeed it is a section over an open of that cover and its multiple $N s_m=\nu_{Nm}$ extends by the preceding result, applied to the label cover, or by taking the quotient of the Galois cover. Since multiplication on the target is finite, normality extends the lift. In particular its class on first cohomology is exactly $x_m(a)$. This construction takes place over $P_b$.

For the vanishing test, use a fixed general primal plane $P_0\subset B$, varying $b$ on it, and the dual plane parametrizing its lines. On that dual plane the divisorial boundary consists of the duals of nonlinear discriminant curves and finitely many lines through the duality correspondence with finitely many bad points $z_j\in P_0$. This follows by stratifying the discriminant and taking a transverse plane section. The latter lines account for all codimension-two strata, including singularities of the plane curves. Finitely many isolated bad lines can be ignored for a general pencil.

Assume the following condition at each generic nonlinear tangency. Its inertia $g$ acts trivially on $F$, and $P^g\to F$ is onto. Then the torsor and its coefficient system extend across that tangency on the marked incidence, generically along the divisor. In fact a loop around it changes a chosen lift by a homomorphism $F\to A_b^\vee[N]$. For an invariant representative $m$, the section $\nu_{Nm}$ extends across the transverse disc and locally has single-valued $N$-th roots. This follows by taking the normalization for the fixed label and using the extension theorem on the smooth local branch. The change is therefore zero on the image of $P^g$. Here the marking can vary in a small contractible open of the smooth base, so its torsion local system has trivial local transport. The conclusion gives trivial inertia on the whole finite set of lifts. Normalizing across the divisor thus extends the cover étale at its general point, and purity fills the remaining subsets of codimension at least two away from the other boundary divisors. It suffices to choose fixed representatives of a generating set of $F$.

Deleting the remaining punctures gives a pencil $C_b=\PP^1\setminus\{\overline{bz_j}\}_j$.
The obstruction belongs to
\begin{equation}\label{eq:all-lift-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle H^1(C_b,E)\otimes_{\ZZ/N} A_b^\vee[N].$}
\end{equation}
It is a flat section as $b$ varies on the good part of the fixed plane. Indeed the torsor is defined on the incidence and locally the punctured pencils form a fibre bundle. Put $M=H^1(C_b,E)$ and $M^*=\Hom_{\ZZ/N}(M,\ZZ/N)$. For any finite free $\ZZ/N$-module $D$, evaluation gives $M\otimes_{\ZZ/N}D\simeq\Hom_{\ZZ/N}(M^*,D)$. For $D=\ZZ/N$ this is biduality on each cyclic summand of $M$. In particular we can take $D=A_b^\vee[N]$ without assuming that $M$ is free. Vanishing on a general pencil implies vanishing on the open star, by surjectivity of the fundamental group of the general line in a hypersurface complement and the interpretation of the torsor as a finite set with monodromy. A finite étale torsor with a monodromy-fixed sheet has an algebraic section. The generic choice of the plane and point gives a general pencil for a general star.

We obtain the following vanishing criteria for \eqref{eq:all-lift-2}.
\begin{enumerate}
\item \textbf{Trivial action on $F$.} The punctures are individually labelled by the $z_j$. The induced action on $H^1(C_b,E)$ is trivial, since the classes of the small loops generate $H_1(C_b,\ZZ)$. If there are $d_0$ distinct punctures, then $H^1(C_b,E)$ is a sum of $\max(d_0-1,0)$ copies of $E$. Decomposing $E$ into cyclic groups reduces the tensor product to a sum of $A_b^\vee[d]$ for $d\mid N$, since multiplication by $N/d$ identifies $A_b^\vee[N]/dA_b^\vee[N]$ with $A_b^\vee[d]$. These groups have no nonzero invariants by Lefschetz surjectivity from the smooth part of the plane.
\item \textbf{Primary action through a $p$-group.} Suppose that $F$ is $p$-primary and that the line monodromy on it is a $p$-group. Filter $E$ by trivial $\FF_p$ quotients. By the exact sequences of cohomology, $H^1(C_b,E)$ has a filtration with trivial simple quotients as a module for variation of $b$, since the punctures are individually labelled. For $N=p^h$ a nonzero invariant in \eqref{eq:all-lift-2} gives a nonzero equivariant map $M^*\to A_b^\vee[p^h]$. The action on any subquotient factors through a finite $p$-group. Indeed an element of prime order different from $p$ acting trivially on all successive quotients acts trivially on the group, by induction on the filtration and averaging over the cyclic group. The image would therefore contain a nonzero fixed vector of order $p$, a contradiction. In particular this works for the 2-primary part of an A diagram sign and for simultaneous blocks when the induced action is a 2-group.
\item \textbf{Generation by nonlinear vanishing lattices.} Without a hypothesis on the block action, the first factor of \eqref{eq:all-lift-2} extends across every generic nonlinear component of the primal plane. Indeed two punctures can coincide only on the finitely many lines through pairs of the $z_j$, and $E$ after filling nonlinear tangencies is a local system on the dual plane away from the fixed line arrangement. View \eqref{eq:all-lift-2} as an equivariant map $M^*\to A_b^\vee[N]$. Each nonlinear meridian acts trivially on the domain, so every element of the image annihilates its moving lattice. Equivariance gives the same assertion for every conjugate. If these lattices generate $\Lambda$ modulo every prime dividing $N$, the obstruction vanishes. In particular this holds if there are no linear discriminant components.
\end{enumerate}
Even when \eqref{eq:all-lift-2} is nonzero, one can lift after an isogeny at $b$. Explicitly let $T_b\subset A_b^\vee[N]$ be the image of the map from the Pontryagin dual of the first factor given by \eqref{eq:all-lift-2}. Push forward the torsor by the quotient $A_b^\vee\to A_b^\vee/T_b$. The tensor expression for the obstruction maps to zero there, by functoriality and freeness of the new target's $N$-torsion. This constructs the evaluations in that quotient even without complete vanishing. In case \textup{(c)} one may enlarge $T_b$ to the annihilator of the sum of the nonlinear moving lattices.

\subsection{A rank test after lifting}
Write $A'=A_b^\vee/T_b$, allowing $T_b=0$, and identify its rational cohomology through the isogeny. Suppose the rational Hodge classes in $H_4(A',\QQ)=\bigwedge^4 H_1(A',\QQ)$ on the very general fibre are spanned by $\lambda^2$, as happens for full symplectic Hodge group. Let $e_1\mid e_2\mid\cdots\mid e_n$ be the elementary divisors of $\lambda$ restricted to the smaller integral lattice $H^1(A',\ZZ)\subset\Lambda$. If $\lambda\bmod p$ has rank $2j$ and the $p$-rank of $T_b$ is at most $j-2$, both $e_1,e_2$ are units at $p$. Indeed the image of the smaller lattice modulo $p$ has codimension equal to the $p$-rank of $T_b$, by Smith normal form on homology and duality. Restricting an alternating form to a subspace of codimension $d$ lowers its rank by at most $2d$, as one deletes $d$ rows and $d$ columns. The restricted rank is therefore at least four.

Take an orbit of $D$ labels with common norm, $C=D\|m\|^2/w$, and assume the cover of the star for these labels is connected. Write $\nu_m$ for the morphism to $A^\prime$ induced by the lift of $m$. Restrict the finite normal cover to a general plane of directions, and resolve it. Put $\eta=\nu_m^*\lambda^{-1}$ in the positive convention for the rational dual polarization. The pencil trace formula gives $H^2=D$, $H\eta=nC$.
If the evaluation has rank at least two, a general tangent two-plane avoids the kernel of its differential at a general point over the étale locus. The resolved surface therefore maps generically finitely onto its image. Hence the pushforward of the surface is a positive integral multiple of $\lambda^2/(2e_1e_2)$, the primitive integral class on this rational ray. Indeed in elementary divisor coordinates the coefficients of $\lambda^2/2$ have greatest common divisor $\gcd_{i<j} e_i e_j=e_1e_2$. Pairing this primitive class with $(\lambda^{-1})^2$ gives $2\binom n2/(e_1e_2)$, since each pair of symplectic coordinate planes contributes twice. Thus $\eta^2\ge n(n-1)/(e_1e_2)$, and the Hodge index theorem implies
\displaybox{D\le\frac{n}{n-1}\,C^2e_1e_2.}
For an ordinary block of type $A$ of rank $r-1$ with roots of square $2y$, the weights divided by $y$ have orbit size $r$ and coefficient $1/y$. Adjoining the negatives doubles both when distinct. For the signed vector orbit of a block of type $D$ of rank $r$, the corresponding numbers are $2r,2/y$. For a transitive union of $s$ equal blocks the orbit size is multiplied by $s$ and the coefficient stays the same.

\section{Conormal orbits and a quadratic Plücker bound}\label{sec:all-star}

We identify the incidence of the evaluation points with a conormal variety. For a surface image we bound the span of its tangent planes in the Plücker embedding.

\subsection{Evaluation and the transform}
We use the line transform of Section~\ref{sec:radon} with the restriction argument of Section~\ref{sec:all-radonhigher}. Suppose $n\ge3$, the marked point $b$ is very general, $A_b$ is simple with Mumford--Tate group $\operatorname{GSp}$, and $W$ is nonconstant. By \hyperref[sec:all-radonhigher]{the monodromy comparison}, restriction to this star preserves the full finite group on $W$. In particular the cover associated with any one orbit is connected. Write $V_b=H^1(A_b^\vee,\QQ)$. As in Subsection~\ref{sec:radon-sub9}, the incidence of a point, a line and another point on that line is the blowup of the diagonal. Its direct image with the pulled-back intersection complex $I$ contains the summands $I[-2j](-j)$, $1\le j\le n-1$, in addition to the constant complex. Consequently in the intersection cohomology of the star of lines through $b$, with coefficients $W$ of weight zero, the only possible nonconstant term in degree $a$ is a subquotient of $V_b(-(a-1)/2)$ for $a$ odd. Indeed the constant term in the double transform is $\mathrm{IH}^{a+1}(B,I)(1)$, and one takes direct summands of polarizable Hodge modules. In particular the summand of type $(a,0)$ for $a\ge2$ is constant in $b$.

On a resolution of a finite cover for an orbit of labels, the holomorphic $a$-forms come from the intersection complex of the finite cover. Indeed the complementary summands of the decomposition theorem restrict to zero over a dense open. A holomorphic form with this property is zero by the description of the kernel of restriction by classes supported on a proper closed subset, of Hodge coniveau at least one. Evaluation, after multiplication of the labels by a common integer, pulls back forms on $A_b^\vee$. The projection of this pullback to the $(a,0)$-part of any copy of the $W$ summand vanishes for $a\ge2$. To form the projection in families one can mark the finite deck group after a finite base change and use a common Galois cover. Its finite direct image decomposes by the rational representations of the group. Each copy of $W$ gives the same middle extension on the star, with a constant multiplicity space after marking. The connected algebraic monodromy on $V_b$ is $\Sp(V_b,\lambda)$. For $n\ge4$ this is Proposition~\ref{prop:variation}. In the remaining dimension let $G^\circ$ be the connected algebraic monodromy group. By \cite[Theorem~1]{And92}, $\Lie G^\circ$ is an ideal of $\mathfrak{sp}(V_b,\lambda)$. If $G^\circ=1$, the fixed part theorem on a finite cover makes the period map constant, contradicting maximal variation. Hence $\Lie G^\circ=\mathfrak{sp}(V_b,\lambda)$ by simplicity. A finite base change leaves the connected group unchanged. For $a\le n$ the source of type $(a,0)$ generates the primitive symplectic representation in $\bigwedge^a V_b$, which has no constant quotient, and for $a>n$ the source vanishes. The invariant representation of the finite cover cannot contribute positive holomorphic degree, since the star is projective space. Thus for a permutation module $\mathbf 1\oplus W$ the evaluation has rank at most one. For the signed axes with odd module $W$, taking $a=3$ gives rank at most two.

\subsection{The conormal description}
Fix a nonzero orbit. At a general line through $b$, distinct labels in a transitive orbit have distinct evaluations after any prescribed common nonzero integral scaling. In fact on a general line their parabolic classes are distinct, so their sections are distinct at the generic point of the line. For each pair the coincidence locus is therefore proper on the marked incidence. Finiteness of the pairs and genericity of the marking give distinct values on a general direction. It follows that the label cover of the star is birational to its image in $\PP(T_bB)\times A_b^\vee$. Denote the image of evaluation in $A_b^\vee$ by $Z$, of dimension $k>0$ by the positive trace pairing of \hyperref[sec:all-lift]{the lifting calculation}.

Identify $T_bB$ with the space of invariant one-forms on $A_b^\vee$ via the symplectic form and polarization. The closure of the incidence image is $\overline{\PP(N^*_{Z_{\rm sm}/A_b^\vee})}$, where the closure is taken in $\PP(T_bB)\times A_b^\vee$. Indeed the line direction annihilates the image of the evaluation differential by the pullback of the relative symplectic form to the universal line, using the isogeny for the dual. Dimensions agree and the conormal variety of an integral variety is irreducible. In particular over a general direction $[a]$ the points are the zeros of the invariant one-form $a$ on $Z_{\rm sm}$. On a resolution of the Nash blowup, the rank-$k$ tautological cotangent quotient is generated by the ambient forms. For general $a$ its zero locus is reduced, avoids every exceptional stratum by dimension and consists precisely of the indicated points.

\subsection{The quadratic relation}\label{sec:all-star-sub3}
Suppose $k=2$. Put $A=A_b^\vee$, $V=H^0(A,\Omega_A^1)$, $U=V/\CC a$. Consider an orthonormal frame $e_1,\ldots,e_w$ of $W$ up to a common scaling, with the labels realized by evaluation maps $\nu_i$ on the common cover. Assume that all these evaluations have rank two. Write $L_i\subset U^*$ for the translated two-dimensional tangent plane at the $i$-th value. The opposite sheets have the same plane. The differential at the chosen direction is, up to a common scalar, a symmetric map $Q_i:U\to U^*$ with image $L_i$, by the universal-line formula in Subsection~\ref{sec:radon-sub8}. Indeed, writing $B=\PP(V_0)$, for a line $\PP(L)\subset B$ the two-form on the cover of the Grassmannian lies in $\det L\otimes\Sym^2(V_0/L)^*$. Pairing a deformation fixing $b$ with a variation of $b$ identifies its symmetric tensor with the differential.

For $a',b'\in V$, the sum $\sum_i\nu_i^*a'\wedge\nu_i^*b'$ is independent of the orthonormal frame. By Lemma~\ref{lem:star-trace} its cohomology class on the resolution is zero, since $\lambda$ vanishes on pairs of holomorphic forms. Hodge decomposition then gives vanishing as a differential form. Thus
\displaybox{\sum_i\bigwedge^2 Q_i=0
                      \quad\text{in }\Sym^2(\bigwedge^2 U^*).}
Each summand is a nonzero scalar multiple of the square of a Plücker vector for $L_i$. The row space of the matrix of these vectors is totally isotropic for a nondegenerate diagonal form on $\CC^w$. Consequently the Plücker vectors of the frame span a space of dimension at most $w/2$.

\subsection{Spanning by the whole orbit}
\begin{lemma}\label{lem:conormal-span}
Over a general $[a]$ the Plücker vectors of the entire conormal fibre span $\bigwedge^2 U^*$.
\end{lemma}
\begin{proof}
Let $R$ be a smooth projective resolution of the Nash blowup of $Z$ and $j:R\to A$ the induced map. The differential $V\otimes\cO_R\to\Omega_R^1$ kills the kernel of the tautological quotient $E$ on the dense smooth open, hence everywhere. The induced map $E\to\Omega_R^1$ is an isomorphism there and injective as a map of sheaves, since $E$ is locally free. Let $T$ be the zero scheme of the general section $a$ of $E$. Any $\beta\in\bigwedge^2 V$ annihilating the indicated Plücker vectors gives a section of $\mathcal I_T\det E$. The Koszul sequence is
\displaybox{0\longrightarrow\cO_R\xrightarrow{a}E\longrightarrow
                           \mathcal I_T\det E\longrightarrow 0 .}
The map $H^1(\cO_R)\to H^1(E)$ is injective. In fact a nonzero class in the kernel of its composite to $H^1(\Omega_R^1)$ would yield $0\ne\theta\in H^0(\Omega_R^1)$ with $j^*a\wedge\bar\theta=0$ in cohomology. Integrating the product with the conjugate gives $j^*a\wedge\theta=0$. If the forms are independent, Castelnuovo--de Franchis gives a fibration to a curve from which both are pulled back. Its general fibre cannot be contracted by $j$, and every nonconstant curve in the simple $A$ generates it. This contradicts the vanishing of $j^*a$ along the fibre. Dependence is excluded by pairing with a K\"ahler class.

It follows that $j^*\beta=j^*a\wedge\gamma$ for some $\gamma\in H^0(E)\subset H^0(\Omega_R^1)$. Modulo $a\wedge V$, take $\beta$ in $\bigwedge^2(a^\perp)$ for the Hermitian form induced by a polarization $\eta$ on $A$. Then
\displaybox{\int_R j^*\beta\wedge\overline{j^*\beta}
                  =\int_A a\wedge j_*\gamma\wedge\bar\beta=0 .}
Indeed $j_*H^1(R)\subset H^{2n-3}(A)$ has Hodge level at most one. Full symplectic Hodge group forces it into $\eta^{n-2}H^1(A)$, since the other irreducible summand has Hodge level three. The last integral therefore vanishes by orthogonality. Since $[Z]$ is a positive multiple of $\eta^{n-2}$, this implies $\beta=0$. This proves the spanning assertion.
\end{proof}

\section{The odd cup products of signed labels}\label{sec:all-cubic}

We show that each signed coordinate has evaluation of rank one.

In the setting of \hyperref[sec:all-lift]{the lifting calculation}, suppose $n\ge4$ and the absolutely simple, nonconstant variable system $W$ is a signed permutation representation. This means that there is a basis $e_1,\ldots,e_w$ over $\QQ$ such that monodromy permutes $\{\pm e_i\}$. The form declaring these basis vectors orthonormal is invariant. Absolute simplicity makes it proportional to the given form, so the axes are mutually orthogonal and of equal length. The axes may be multiplied by any common nonzero integer so that all of them belong to the dual parabolic lattice. Use the corresponding evaluation maps for this common multiple.

\subsection{The varying part in degree three}
Let $b$ be very general, put $P=\PP(T_b B)$ and let $\pi\colon Y_b\to P$ be the normalization in the signed-label cover, retaining every component. Sign reversal induces an involution $\iota$. The maps of the lifting calculation give an actual morphism $v:Y_b\to A_b^\vee$, with $v\iota=-v$. Write $V_b=H^1(A_b^\vee,\QQ)$, and let $\lambda$ be its invariant alternating form. Put
\displaybox{H=\pi^*c_1(\cO_P(1)),\qquad \alpha(a)=v^*a\in H^1(Y_b,\QQ).}
All these data can be used in families after shrinking a dense open in $b$. For example one takes the normalization of the incidence in the finite cover, then a resolution and generic smoothness. The rational evaluation becomes a morphism on the resolution over the smooth marked locus by the extension theorem. Its constancy on exceptional fibres over very general $b$ follows from the zero-trace argument in \hyperref[sec:all-lift]{the lifting calculation}. Take the closure of its graph. The set where the projection of the graph has a positive-dimensional fibre is closed, and its image in the base of marked points is closed by properness. It misses very general $b$, so normality gives the morphism after shrinking. Normality of the fibres holds after shrinking by the generic fibre assertion and openness. All cohomological maps below are maps of local systems on a possibly smaller open, by stratified topological triviality, or by using the decomposition theorem for the incidence.

In unshifted intersection degrees the only possible nonconstant summand of
$\mathrm{IH}^3(Y_b,\QQ)^-$
as $b$ varies is a single copy of $V_b(-1)$. We give $V$ weight one and $W$ weight zero. The variable summand of the parabolic group before this normalization is $W(-1)$. To check the multiplicity, the direct image of an intersection complex under a finite map is the middle extension of its generic coefficient system. The anti-invariant part of the signed permutation module is exactly $W$. The invariant metric may be used to identify a dual if required. Thus this group is $\mathrm{IH}^3(P,W)$. Let $p,q$ be the maps from point-line incidence to the base and to the Grassmannian, respectively, and let $I$ be the intersection complex of the original system on the base, in degree zero over the smooth open. The unshifted middle extension $IC(W)(-1)[-1]$ is a direct summand of $Rq_*p^*I$, by the general-line calculation and decomposition. The point-line-point incidence is the blowup of the diagonal in $B\times B$. Hence
\displaybox{Rp_*q^* Rq_*p^* I
  \simeq \text{a constant complex}\ \oplus
             \bigoplus_{j=1}^{n-1} I[-2j](-j).}
The star over general $b$ is transverse for the restriction of middle extensions. In generic degree four, $\mathrm{IH}^3(P,W)(-1)$ is thus a summand in the sum of a constant system and $V_b(-2)$. Untwisting gives the asserted multiplicity and twist. This argument uses the whole signed cover, without an assumption that a particular restriction to a star is connected.

\subsection{Passage from ordinary cohomology to a ring}
Let $Y$ be projective and let $r\colon\widetilde Y\to Y$ be a resolution of its components. The graded subring $\im r^*\subseteq H^*(\widetilde Y,\QQ)$ satisfies $\ker r^*=\ker[H^*(Y,\QQ)\to\mathrm{IH}^*(Y,\QQ)]$. Indeed, choose the decomposition-theorem summand $IC_Y\subset Rr_*\QQ$, in unshifted notation, with retraction and inclusion restricting to the identity on the smooth open over which $r$ is an isomorphism. The idempotent defined by projection and inclusion preserves the unit $\QQ_Y\to Rr_*\QQ$. Indeed both morphisms from $\QQ_Y$ correspond to the same element of $H^0(\widetilde Y)$, as is checked over that open. Thus ordinary pullback factors through the summand. The projection of the unit to $IC_Y$ is the canonical comparison since its restriction to the open determines the element of $\mathrm{IH}^0(Y)$. In particular ordinary classes with the same image in intersection cohomology have equal pullbacks to the resolution. The argument works component by component and equivariantly for sign. One may choose resolutions and apply the same argument on the total space, then restrict to general fibres by transversality. Equivalently this image is the top weight quotient of ordinary cohomology.

Use the ring on the resolution for all products in the rest of the proof, with notation unchanged. The orbit intersection formula gives
\begin{equation}\label{eq:all-cubic-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \int_{\widetilde Y_b} H^{n-2}\alpha(c)\alpha(c')
               = C\lambda(c,c'),\qquad C>0.$}
\end{equation}
For $0\le j\le n-2$, the map $c\mapsto H^j\alpha(c)$ is injective. Indeed $H^j\alpha(c)=0$ gives $C\lambda(c,c')=\int_{\widetilde Y_b} H^{n-2-j}(H^j\alpha(c))\alpha(c')=0$ for every $c'$.

\subsection{Cubic products}
\begin{proposition}\label{prop:signed-axis}
The evaluation of any signed coordinate has rank one.
\end{proposition}
\begin{proof}
The map
\displaybox{\bigwedge^3 V_b\longrightarrow \mathrm{IH}^3(Y_b)^-,\quad
       a\wedge b'\wedge c\longmapsto \alpha(a)\alpha(b')\alpha(c)}
means cup product in ordinary cohomology followed by comparison. Its source has no constant quotient by full symplectic monodromy. The varying copy of $V_b(-1)$ in the target is exhausted by $c\mapsto H\alpha(c)$ by the preceding injection. The space of symplectic-equivariant maps $\bigwedge^3 V_b\to V_b$ is one-dimensional, generated by contraction. Consequently there is a scalar $\kappa$ such that in the cohomology ring of the resolution
\begin{equation}\label{eq:all-cubic-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \alpha(a)\alpha(b')\alpha(c)=
   \kappa H\bigl(\lambda(a,b')\alpha(c)
            -\lambda(a,c)\alpha(b')+\lambda(b',c)\alpha(a)\bigr).$}
\end{equation}
Choose $a,b'$ with $\lambda(a,b')=1$ and a nonzero $c$ orthogonal to both. Multiply \eqref{eq:all-cubic-2} by $\alpha(a)\alpha(b')$ and apply \eqref{eq:all-cubic-2} again. Anticommutativity gives
$0=\kappa^2 H^2\alpha(c)$.
Thus $\kappa=0$ by \eqref{eq:all-cubic-1}. Every cubic product vanishes. The square of the pullback of any polarization on the abelian variety vanishes as well, since the cohomology algebra of an abelian variety is generated in degree one. An image of dimension at least two would give positive intersection of this square against an ample class to the complementary power on the resolution, a contradiction. Finally \eqref{eq:all-cubic-1} gives nonconstancy. The coordinate lines form a single orbit by irreducibility. If the signed vectors formed two orbits, the sum over one of them would be a nonzero invariant vector of $W$. Thus every signed coordinate has rank one.
\end{proof}

\section{Blocks and cup products}\label{sec:all-block}

We determine the possible ranks of the simultaneous evaluation associated to a block and deduce the rank of the individual weights for the permutation representation.

\subsection{Trace identities}
Use the argument of \hyperref[sec:all-cubic]{the odd cup products} for the absolutely simple variable system $W$, without assuming a signed permutation action. Suppose $n\ge4$. For the Galois normalization $Y$ of the star of $b$ use ordinary cohomology modulo the kernel of pullback to a resolution. The cover is connected by \hyperref[sec:all-radonhigher]{the comparison of the two monodromy groups}.

Normalize $\int$ by dividing by the degree of $Y$ over the star. Put $m=n-1$, $V=H^1(A_b^\vee,\QQ)$ and $x_v(a)=\nu_v^*a$ for $v\in W$, $a\in V$, extending rational labels by linearity. For an orthonormal basis of $W$ write $x_i=x_{e_i}$. The trace and orbit formulas for the pullback $H$ of a hyperplane are
\displaybox{\sum_i x_i(a)x_i(b')=\lambda(a,b')H,\qquad
 \int H^{m-1}x_v(a)x_u(b')=\frac{\lambda(a,b')(v,u)}{w}.}
In this section $b'$ denotes a cohomology class. As $b$ varies, every map of local systems equivariant for the deck group, linear in $v\in W$ and trilinear in $a,b',c\in V$, obtained by cup product in degree three, is a linear combination of
\displaybox{Hx_v(a)\lambda(b',c),\qquad Hx_v(b')\lambda(a,c),\qquad Hx_v(c)\lambda(a,b').}
The coefficients are independent of $v$ and the arguments. Here equivariance is for the finite group on the common splitting cover. We can mark one sheet over a reference direction varying locally with $b$, or work over a finite base cover carrying this marking, to keep the deck group and the labels identified. For example, on a dense open the line joining $b$ to a fixed general point is transverse, and the finite cover choosing a sheet above this line provides the marking. The resulting subgroup of finite index still has full connected symplectic monodromy. To see this take equivariant $\Hom$ from $W$ into the direct image of the intersection complex under the finite Galois map. This gives the middle extension for $W$, since the same is true over the open of the Galois cover and finite direct image preserves middle extension. The double incidence calculation of \hyperref[sec:all-cubic]{the preceding section} gives at most one nonconstant summand in this degree. It is exhausted by $c\mapsto(v\mapsto Hx_v(c))$ by the integral formula. The assertion follows by full symplectic monodromy and the three invariant pairings of four arguments. The source $V^{\otimes3}$ has no constant quotient.

\subsection{The evaluation associated to one block}
Suppose $W$ is an orthogonal sum of $s$ nonzero rational spaces permuted transitively. Write $U$ for one of them, $l=\dim U$. For $l=1$ apply Proposition~\ref{prop:signed-axis}. Henceforth $l\ge2$. Put $D_U(a,b')=\sum_{e\in\mathcal B_U}x_e(a)x_e(b')$ for an orthonormal basis $\mathcal B_U$. This sum is independent of the basis. For a rational basis $\mathcal B$ of $U$, let $F_U=(\nu_{Ne})_{e\in\mathcal B}$, where $N>0$ clears all denominators. Its rank is independent of both choices. Fix $a_0,b_0\in V$ with $\lambda(a_0,b_0)=1$ and write $D_U=D_U(a_0,b_0)$.

\begin{proposition}\label{prop:block-rank}
\begin{enumerate}
\item Either $\rk dF_U=1$, or $\rk dF_U=m$ and $l\ge m$.
\item For $a,b'\in V$ we have $D_U(a,b')=\lambda(a,b')D_U$. Moreover $D_U^2=\mu HD_U$ for some $\mu\ge0$, with $\mu>0$ if $\rk dF_U=m$.
\end{enumerate}
\end{proposition}
\begin{proof}
The map $v\mapsto D_U(a,b')x_v(c)$ for $v\in U$, extended linearly across the summands, is equivariant. By alternation of the first two arguments,
\displaybox{D_U(a,b')x_v(c)=\mu H\lambda(a,b')x_v(c)+
        \delta H\bigl(\lambda(a,c)x_v(b')-\lambda(b',c)x_v(a)\bigr).}
Multiply by $x_v(c)$ and choose $\lambda(a,c)=1$ with $b'$ orthogonal to both. This gives $\delta H x_v(b')x_v(c)=0$. If $\delta\ne0$, then every rational $v$ in $U$ has evaluation of rank at most one. Indeed take independent holomorphic $b',c$, choose $a$ as above and integrate against the conjugate holomorphic wedge and $H^{m-3}$. The resulting norm is strictly positive if the wedge is generically nonzero, since $H$ has a strictly positive representative on the étale open.

For each nonzero rational basis vector $e$ of $U$ the derivative $Q_e$ is therefore symmetric of rank one by \hyperref[sec:all-star]{the conormal calculation} and the positive trace pairing. All rational linear combinations have rank at most one. Two symmetric matrices of rank one with distinct image lines would have sum of rank two, so the image lines coincide. Thus $D_U(a,b')x_v(c)=0$ as differential forms, because the simultaneous evaluation has rank one. Taking $\lambda(a,c)=1$, $\lambda(a,b')=\lambda(b',c)=0$ contradicts injectivity of $b'\mapsto Hx_v(b')$ for $v\ne0$. Hence $\delta=0$.

For a nonzero holomorphic $a$, let $b'$ be proportional to its conjugate with $\lambda(a,b')=1$, so $D=D_U(a,b')$ is semipositive. We have
\displaybox{D^2=\mu HD,\qquad
 \int DH^{m-1}=\frac1s,\qquad
 \int D^2H^{m-2}=\frac{\mu}s .}
In particular $\mu\ge0$. If $\mu=0$, then for each general holomorphic $a$ the covectors $x_e(a)$ are pointwise proportional, by semipositivity, since $D^2H^{m-2}$ is represented on the unramified locus by a nonnegative form whose integral is zero. The corresponding minors are polynomial in $a$. Vanishing for general $a$ therefore gives vanishing for all $a$ at a general point. Equivalently the symmetric matrices $Q_e$ send every $a$ to proportional covectors. If one of the matrices has rank at least two, all are its scalar multiples. Indeed apply pointwise proportionality to two vectors with independent images and their sum, then to their translates by vectors in the kernel. In the remaining case the matrices have common rank-one image.

For rank at least two use independent rational labels $e_0,e$ with $Q_{e_0}$ of rank at least two. After clearing denominators, $d\nu_e=f_e d\nu_{e_0}$ gives $df_e\wedge\nu_{e_0}^*\omega=d(\nu_e^*\omega)=0$ for every invariant one-form $\omega$. Two independent pullbacks give $df_e=0$. Thus $f_e$ is constant. The abelian subvariety generated by differences of points of the simultaneous image in $A_b^\vee\times A_b^\vee$ satisfies the same linear tangent relation, since a finite sum of differences dominates this subvariety. Its first projection is surjective by simplicity and nonconstancy. Its differential is injective by the tangent relation, so the projection is an isogeny. Since $\End(A_b^\vee)=\ZZ$, the scalar is rational. This contradicts the positive trace pairing for independent rational labels. When the matrices have common rank-one image, symmetry gives a common kernel, so the simultaneous evaluation has rank one.

Consequently joint rank at least two implies $\mu>0$ and $\int D^m=\mu^{m-1}/s>0$. As $D$ is a sum of $l$ decomposable classes, $l\ge m$ and the simultaneous evaluation has full rank $m$. In either case $D_U(a,b')x_v(c)=\mu\lambda(a,b')Hx_v(c)$ for $v\in U$. Moreover $D_U(a,b')=0$ whenever $\lambda(a,b')=0$. Indeed for $a,b'$ holomorphic the cubic identity gives $D_U(a,b')x_e(c)=0$ for every $e\in U$, hence $D_U(a,b')\overline{D_U(a,b')}=0$. Integration against $H^{m-2}$ proves vanishing of the holomorphic form, since $H$ is strictly positive on the unramified locus. The kernel of the map from the primitive exterior square to degree two contains the nonzero space of holomorphic wedges after complexification. It is a sub-local system over the finite cover marking the block. Irreducibility under connected symplectic monodromy makes this kernel the whole primitive exterior square. Since $a\wedge b'-\lambda(a,b')a_0\wedge b_0$ is primitive, $D_U(a,b')=\lambda(a,b')D_U$. In particular $D=D_U$.
\end{proof}

\subsection{The weights of a permutation block}
Suppose each block is the augmentation space of $p$ letters, with the permutation action possibly multiplied by a simultaneous sign. Identify it isometrically over $\RR$ with $\{(t_i)\in\RR^p:\sum t_i=0\}$ by the usual type $A_{p-1}$ coordinates, in which the weights are rational up to common scaling. In each take the $p$ weights $f_i=e_i-\frac1p\sum_j e_j$, permuted up to a common sign, and put $x_i=x_{f_i}$. Their quadratic sum equals $D_U$ since they are orthogonal projections of an orthonormal basis. For the unsigned case the differences $x_i(a)x_i(b')-x_j(a)x_j(b')$ have zero primitive part by the calculation of $\mathrm{IH}^2$ in \hyperref[sec:all-star]{the conormal argument}. Indeed subtracting the block average gives an equivariant map from the sum of the augmentation spaces $W$. Since $D_U(a,b')=0$ for $\lambda(a,b')=0$, all $x_i$ have rank one by the holomorphic wedge criterion.

For the signed case put $T(a,b',c)=\frac1p\sum_i x_i(a)x_i(b')x_i(c)$ in the block. Subtract the block average from the individual cubes. This gives an equivariant map from the signed augmentation spaces, since both sides transform by the same common sign. Thus for $\lambda(a,b')=1$ and $c$ orthogonal to both,
$x_i(a)x_i(b')x_i(c)=T(a,b',c)+\kappa H x_i(c)$.
If $\kappa=0$, choose orthogonal holomorphic one-forms $a,c$ and normalized conjugates $b',c'$. Multiply by $x_i(c')$ and sum over $i$. The right side vanishes since $\sum_i x_i(c')=0$. Integration against $H^{m-2}$ expresses the left side as a sum of squared norms of $x_i(a)x_i(c)$, up to one common nonzero factor. Thus each individual evaluation has rank one.

Suppose $\kappa\ne0$. It suffices to consider joint rank at least two, so $\mu>0$. Multiply first by $x_i(c)$ to obtain $T x_i(c)=0$. Multiplying this by $x_i(c')$ with $\lambda(c,c')=1$ and summing over $i$ gives $T D_U(c,c')=0$. Applying the block formula to one factor of each term of $T$ yields $\mu HT=0$. Consequently
$H x_i(a)x_i(b')x_i(c)=\kappa H^2 x_i(c)$.
Multiply by $x_i(a)x_i(b')$ and use the identity again. This gives $\kappa^2H^3x_i(c)=0$, impossible for $m\ge4$ by the positive pairing. This proves rank one for all these weights for $n\ge5$. For $n=4$ and $l=2$ the simultaneous rank is one by $l<m$. For $l=3$, we use the signed axes of $A_3=D_3$ in Proposition~\ref{prop:signed-axis}, without asserting the same statement for its four weights. The case $n=4,\ p\ge5$ uses \hyperref[sec:all-exceptions]{the full-rank block and diagram argument}.

\section{Blocks with evaluation of maximal rank}\label{sec:all-exceptions}

We prove that a block with evaluation of maximal rank equals $W$. We then exclude a complex structure preserved up to sign and treat the remaining signed action of type $A$.

Put $m=n-1\ge3$. Let $W$ be an orthogonal direct sum of $s$ rational blocks of dimension $l\ge3$, permuted transitively by monodromy. In Subsections~\ref{subsec:67-1}--\ref{subsec:67-5} we assume $\rk dF_U=m$ for one, hence every, block $U$.

Fix a very general smooth marked point $b$, and write $Y\to P_b$ for the connected finite Galois normalization of the star of lines through $b$ splitting $W$. We use $H$ for the pullback of the hyperplane class and $D_U$ for the trace class of a block $U$. By Section~\ref{sec:all-radonhigher}, the star group is the full line group.

Use an invariant finite collection of integral multiples of labels spanning $U$, and denote their simultaneous evaluation by $F_U:Y\to (A_b^\vee)^N$. By Proposition~\ref{prop:block-rank}(b), $D_U$ is a positive rational multiple of the pullback of an ample polarization on this product. Indeed, in a rational basis the quadratic sum defining $D_U(a,b^\prime)$ uses the inverse of the Gram matrix of the block. Contract in $a,b^\prime$ with the inverse polarization and divide by $n$ in symplectic coordinates. The primitive-pair identity identifies the result with $D_U(a,b^\prime)$ for $\lambda(a,b^\prime)=1$. After clearing denominators the resulting positive definite rational matrix defines a product polarization up to isogeny. For a redundant spanning set, choose a rational splitting of the map onto $U$, add a positive definite form on its kernel, and average over the finite stabilizer. All labels can be multiplied by a single integer. This does not change contracted subvarieties. We use
\begin{equation}\label{eq:all-exceptions-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle D_U^2=\mu D_U H,\qquad \mu>0 .$}
\end{equation}
The identity holds in ordinary cohomology modulo the kernel of pullback to a resolution. Thus it holds after pullback to the resolutions needed below. For a positive-dimensional irreducible subvariety $T\subset Y$, either $F_U(T)$ is a point, or $\dim F_U(T)=\dim T$. Indeed for $j=\dim T$ the top intersection on $T$ is $\mu^{j-1}D_U H^{j-1}\cdot T$, which is positive when the image is positive-dimensional. To apply the relation to a subvariety in the singular locus one can pull back to a subvariety of the resolution dominating it generically finitely, obtained by general ample cuts of a dominating component.

\subsection{Contracted curves are contained in contracted divisors}\label{subsec:67-1}
\begin{lemma}\label{lem:contracted-divisor}
Every curve in $Y$ contracted by $F_U$ lies in a prime divisor of $Y$ contracted to a point by $F_U$.
\end{lemma}
\begin{proof}
Let $Z$ be the normal projective image in the Stein factorization of $F_U$. The map $Y\to Z$ is projective birational since $F_U$ has full rank. On a smooth projective resolution $\pi:\widetilde Y\to Y$ put $f:\widetilde Y\to Z$. The class $D_U$ upstairs is the pullback of a rational ample class on $Z$. The class $N=D_U-\mu H$ is killed by cup product with $D_U$ by \eqref{eq:all-exceptions-1}. Project $H^2(\widetilde Y)$ to $\mathrm{IH}^2(Z)$ by the decomposition theorem, using a projection that is the identity on the smooth open of isomorphism. The projection is compatible with cup product by classes from $Z$, since it is a map of complexes on $Z$. If $\bar D$ is the ample class on $Z$, the projected class is killed by $\bar D$, hence by $\bar D^{m-2}$ because $m\ge3$. Hard Lefschetz on $\mathrm{IH}^*(Z)$ then shows that the projection kills $N$. Thus $N$ restricts to zero on that open. The complement can be taken to have codimension at least two downstairs, since $Z$ is normal and the map is birational. Cohomology with supports in degree two on the smooth source shows that $N$ is represented in cohomology by a real linear combination $E$ of $f$-exceptional prime divisors.

If one of these divisors maps onto a divisor in $Y$, the preceding dimension bound shows that the latter is contracted to a point. Suppose a contracted curve $C$ is not contained in their union downstairs. Delete that union from $Y$. On the remaining open, $E$ is exceptional for $\pi$ and numerically trivial over it, since its class is pulled back from $Y$. The negativity lemma \cite[Lemma~4.16]{Fuj11} applied with both signs implies that all coefficients of these remaining exceptional components vanish there. Hence every component of $E$ has image in the deleted union. Also $-E$ is $f$-nef on the whole resolution since $-N=\mu H-D_U$. The negativity lemma gives $E\ge0$. A proper curve upstairs mapping generically finitely onto $C$ and meeting the remaining open would have nonnegative intersection with $E$, whereas $N$ has strictly negative intersection with it. This proves the claim, including for curves in the singular locus of $Y$.
\end{proof}

\subsection{A torsion test and disjoint clusters}\label{sec:all-exceptions-sub2}
Choose a small disc about each special point of the limiting line. We call the nearby punctures in such a disc a cluster. We use a limiting line not contained in the discriminant, so these discs are disjoint and finite in number. In the parabolic presentation, the subspace supported in a disc consists of classes having a representative with zero entries off that disc. A local movement supported in another disc fixes this subspace pointwise. This follows either from the capped chains or by placing the base point and paths for the first disc outside the second. The monodromy on the complementary compact set is trivial under sufficiently small motions. For several simultaneous disjoint clusters the same assertion holds. The difference between a class and its transport around a meridian supported in one cluster is itself supported there.

We need a relative version of this fact. Suppose that on a divisor in the finite labelled-line space, the evaluations of all labels of $U$ are torsion of bounded order at the general marking of the general line. Then the divisor maps to a bad-line divisor, and $U$ is supported in the disc of its generic bad cluster. To prove this, work over a transverse disc upstairs at a general point of that divisor, taking a further finite base change if needed. Rationally the class of a labelled section of the dual abelian family on the smooth portion of the line is the corresponding degree-one class with fibre coefficients. This is the mixed Leray class of its relative line bundle. On a complement of the coalescing cluster, restrict to a finite system of generating loops avoiding the ordinary punctures. They and the ordinary punctures can be followed continuously over the disc. The sections extend over those marked smooth points, by extension to a smooth marked resolution, or the relative finite-normalization argument of Section~\ref{sec:all-lift}. If a smaller dense open of a limiting line is needed, deleting finitely many more points still surjects on fundamental groups. After fixing a common multiple, the specialization is the zero section wherever it is defined, by separatedness. On the chosen loops the family is a homotopy of sections of the smooth group bundle. Thus the rational class, which for a torsion section is zero, is unchanged under specialization. Therefore the nearby class restricts to zero on the exterior punctured disc. Subtract a single global coboundary agreeing with it on the exterior generators. This gives a representative supported in the cluster. For an ordinary line there is no cluster, giving zero for every label, which contradicts $U\ne0$.

Here and below the clusters of a generic bad-line divisor are unique. A nonlinear tangency has one ordinary contact, by taking a general plane and using plane duality. A divisor of lines meeting a fixed codimension-two subvariety has one general intersection point with it. Bitangencies, lines joining two such points and the remaining special lines are of higher codimension. Near a more special limiting line, a local irreducible branch of a bad-line divisor still has a unique assigned limiting disc. Indeed each nearby generic bad point must lie in one of the chosen discs. On the connected regular general part of the branch it cannot change discs. Thus the support conclusion just proved holds in that disc after local transport, even if the limiting line is on several additional bad-line divisors or the intersection is not transverse.

Let $\mathcal Y\to B^\circ$ be the marked incidence of the finite Galois normalization of the labelled-line space over a dense open $B^\circ\subset B$ of smooth markings. By the graph argument of Section~\ref{sec:all-cubic} we may shrink $B^\circ$ so that the joint evaluation $\mathcal F_U$ is a morphism with restriction $F_U$ on the normal star cover over very general $b$. Put
$\mathcal E=\{y\in\mathcal Y:\dim_y\mathcal F_U^{-1}(\mathcal F_U(y))>0\}$.
This is a proper closed subset by upper semicontinuity and $\rk dF_U=m$. For very general $b$ every point of $\mathcal E_b$ lies on a contracted curve, by taking ample sections in a positive-dimensional component of the projective fibre through it. By Lemma~\ref{lem:contracted-divisor} each component of $\mathcal E_b$ is therefore a divisor contracted to a point.

Suppose $S\subset\mathcal Y$ is irreducible, dominates $B^\circ$, has positive-dimensional general fibres and satisfies $[M]\mathcal F_U|_S=0$ for some $M>0$. Then $S\subset\mathcal E$, since the $M$-torsion is finite over $B^\circ$. Choose a component $\mathcal D$ of $\mathcal E$ containing $S$. A general point of $\mathcal D$ lies on no other component, so over very general $b$ the components of $\mathcal D_b$ are components of $\mathcal E_b$. Thus $\dim\mathcal D=n+m-1$ and $\dim\mathcal F_U(\mathcal D)=n$. Since $\mathcal F_U(S)$ dominates $B^\circ$, it is dense in $\mathcal F_U(\mathcal D)$. It follows that $[M]\mathcal F_U|_{\mathcal D}=0$.

\subsection{The complementary interchange}\label{sec:all-exceptions-sub3}
Let $Z_0\subset B$ be an irreducible codimension-two centre whose incident-line meridian $g$ moves a block $U$ to a different block. At a general $z\in Z_0$ vary the lines through $z$. Their directions form $P_z=\PP^{n-1}$. Consider the projection to the projective normal line of $Z_0$, away from $\PP(T_z Z_0)$. Exclude the finitely many normal directions in the tangent cone of the discriminant in the normal plane. Also exclude every angular value whose entire fibre belongs to the bad locus of directions, whether or not it is tangent to a branch at $z$. There are only finitely many such extra values, since the closure of each such fibre is an irreducible divisor of $P_z$ and the bad locus is proper. In particular this deletion includes a hyperplane of directions swept out by lines meeting another centre whenever it is a whole angular fibre. After shrinking the open in $Z_0$, these exclusions can be made in families, by taking the divisorial components of the bad locus that are vertical for the angular projection. A meridian of a remaining bad divisor of directions can be lifted off the incidence branch so that its monodromy $h$ is supported away from the disc at $z$. Indeed the line at $z$ is transverse to every direction of the normal cone of the discriminant branches. Shrink to a Whitney stratification at general $z$. The limiting tangent hyperplane at a nearby smooth discriminant point contains $T_z Z_0$ and the limiting normal secant direction to $Z_0$, by Whitney conditions (a) and (b). The normal cone in the transverse plane has only finitely many tangent directions. Thus in a small neighbourhood of the chosen good direction there are no additional collisions in the disc at $z$ after a sufficiently small transverse displacement. Choose a fixed nonzero displacement in a local normal parameter of the incidence hypersurface. The loop is trivial on the local cluster at $z$ and is supported in the other discs. In particular it fixes the image of $1-g$.

For $v\in U$ we have $h(v-gv)=v-gv$. For $v\ne0$ the two nonzero projections of $v-gv$ are exactly those onto $U$ and $gU$. Since $h$ permutes the summands, it preserves this unordered pair. Comparing the two projections for every $v$ shows that $h$ either fixes $U$ and $gU$ pointwise or interchanges them with $hv=-gv$, $hgv=-v$.
Suppose the second case occurs. Take both loops based on the same nearby sheet in a small ball about the limiting line. By finiteness the inverse image of the ball separates into neighbourhoods of the points over its centre. The deck transformations corresponding to both loops stabilize the same point upstairs. At every smooth marking where evaluation extends, additivity and equivariance give, for integral labels $v\in U$,
$\nu_v=\nu_{gv}=-\nu_{hv}=-\nu_v$.
These equalities hold on a component over the general member of the chosen family of limiting lines. Indeed the common fixed locus of $g$ and $h$ is closed, and the images of its components under the finite map are closed. A component through a point over a general member therefore dominates the family.

The locus of these lines with a marking dominates $B$. Otherwise for a general $z$ the union of the lines in the bad divisor of directions would be a divisor swept out by lines and a cone with vertex $z$, independent of general $z$ in the chosen irreducible family. Its vertex would contain the span of $Z_0$, of dimension at least $n-2$. An irreducible hypersurface with a vertex of dimension at least $n-2$ in projective $n$-space is a hyperplane. Such a hyperplane through $Z_0$ is an excluded angular direction. Let $S\subset\mathcal Y$ be the closure of the corresponding marked component upstairs. A general such line is not contained in the discriminant, by the exclusion of the tangent directions at $z$. Hence the choice of $z$ on it is finite, and
$\dim S=(n-2)+(n-2)+1=2n-3$, $\dim S_b=n-3\ge1$
for general $b$. Applying Subsection~\ref{sec:all-exceptions-sub2} with $M=2$ gives a divisor $\mathcal D\supset S$ with $[2]\mathcal F_U|_{\mathcal D}=0$.

The divisor $\mathcal D$ cannot dominate the labelled-line space. In fact, compose any one of the nonzero evaluations, after multiplication, with the inverse polarization isogeny into $X$. Its pullback of the holomorphic symplectic form extends to a resolution of the universal labelled line, and comes from a holomorphic two-form $\beta_v$ on a resolution of the labelled-line space. For extension one can resolve the rational map to the compact smooth target, then use birational invariance of holomorphic forms on smooth spaces. Descent follows by using the projective line bundle on the resolved parameter space. The form is nonzero since the evaluations vary along a general star. Indeed pairing the derivative on the star with an arbitrary tangent of the marked point is precisely symplectic pairing of the corresponding vertical vector with a lift of the base tangent. Nonconstancy follows from the orbit intersection calculation. On a torsion-valued locus the pullback of the two-form is zero. Local torsion sections are Lagrangian, as follows by translating the zero section by a rational combination of the closed period forms. Dominance would force $\beta_v=0$ in characteristic zero. Since $\dim\mathcal D=2n-2$ and the marking varies in a line, the image closure has dimension $2n-3$ and $\mathcal D$ contains the general marking of its general line. The torsion test of Subsection~\ref{sec:all-exceptions-sub2} applies.

This is impossible. Near the limiting line the support of the generic torsion divisor is confined to one disc. If it is the disc at $z$, then $h$ fixes $U$ pointwise. If it is any other disc, then $g$ fixes $U$ pointwise. In either case we have a contradiction. To make the choice of sheets explicit, take the local component upstairs containing the contracted divisor and choose paths from an ordinary nearby sheet to its general points. Local changes of this path act by the local decomposition group. The subspace supported in each of the disjoint discs is preserved by this group, since a sufficiently small movement cannot exchange the discs. Thus the same support conclusion holds in the marking that exhibits the two interchanges. This excludes the complementary interchange without numerical proportionality.

The argument uses the section of the original fibration only to realize the evaluation two-form by a map to $X$. It works equally with a holomorphic two-form on a smooth compactification of the translation group, or on a resolution of such a compactification, provided it restricts on the smooth group to the cotangent symplectic form in local period coordinates. Indeed one may resolve the rational map of the marked incidence to that model. Pullback, descent along the universal line, the pairing with vertical vectors and the vanishing on torsion then give the same argument. In Subsection~\ref{sec:all-exceptions-sub4} and Subsection~\ref{subsec:67-7} the only further identity for that form is its negation under inversion.

\subsection{The angular restriction of the two-form}\label{sec:all-exceptions-sub4}
Work over the normalization of the ramification divisor, with a resolution of the parameter space over a general open in $Z_0$. A specialized evaluation of $v\in U$ agrees with the evaluations for its $g$-orbit. By Subsection~\ref{sec:all-exceptions-sub3} a meridian in $P_z$ outside the exceptional angular fibres acts trivially on this specialized orbit. Consequently its field of definition is contained in the pullback of a finite cover of the angular line. Indeed the projection
\displaybox{P_z\setminus \PP(T_z Z_0)\longrightarrow
        \PP(T_z B/T_z Z_0)}
is an affine-space bundle. After deleting finitely many fibres, the additional omitted divisors have trivial inertia on the orbit. The kernel of the homomorphism on fundamental groups induced by filling the remaining divisors is normally generated by their meridians. After filling, the affine fibres are contractible, so the fundamental group is that of the punctured angular line. Deleting a subset of complex codimension at least two does not change this conclusion. For several labels take the common finite cover of the angular line. Only the field needed for the specialized labels is relevant. The restricted forms descend to this smaller cover because the restricted evaluations agree, and extend as holomorphic forms on its smooth compact model by resolution of the rational maps to $X$.

On a chosen component of the ramification divisor of the Galois cover the decomposition group centralizes the oriented meridian $g$, since local transport preserves the orientation of the complex normal disc. Equivalently, inertia acts by a faithful character on the normal line, and conjugation preserves that character. The quotient by inertia acts on $W/(1-g)W$. Take the intermediate cover in the ramification divisor given by the stabilizer of the class of $v$ in this quotient. The restricted evaluation descends after a common multiplication because two integral representatives differing by $(1-g)W$ have equal specializations after clearing denominators. The pulled-back two-form descends with it. For Subsection~\ref{subsec:67-7} take also the stabilizer of the pair of opposite classes. This gives an intermediate cover of relative degree at most two, with its involution defined in the family whenever that degree is two. On each general fibre over $z$, and on every component there, the non-angular meridians fix the indicated classes in Subsection~\ref{sec:all-exceptions-sub4} or their unordered opposite pairs in Subsection~\ref{subsec:67-7}. Conjugates satisfy the same test by the centralizer property. The asserted angular description follows on that fibre. If a double cover splits on the general fibre, one can use the angular argument separately on each sheet.

In an affine chart on the Grassmannian write a line near the chosen one as $(t,a+tc)$, where $a$ is its intercept and $c$ its slope. Take $t=0$ at $z$, with fixed intercept $a_0$. A smooth local equation $h(a,c)=0$ of the incidence branch has $h(a_0,c)=0$ for all nearby slopes and a nonzero intercept derivative. The latter follows from transversality to $T_z Z_0$ and smoothness of $Z_0$. Upstairs write $h=r^e$ at a general ramification point. Choose one transverse intercept vector $d$ with nonzero derivative and solve
$h(a_0+u d,c)=r^e$.
Since $h(a_0,c)=0$, we have $u=O(r^e)$ and $\partial_ch(a_0+ud,c)=O(r^e)$. The lift of a slope tangent $\dot c$ at fixed intercept satisfies
$e r^{e-1}\dot r=\partial_ch(a_0+ud,c)\dot c=O(r^e)$.
Thus $\dot r=O(r)$, and the lift tends to the slope tangent at fixed $r=0$. On the unramified open, $\beta_v$ vanishes on pairs of constant-intercept slope tangents by the Lagrangian property of the smooth fibres. This is a tensor identity on the transverse-line open and hence extends there even if the specific marked point being held fixed lies on the discriminant. Regularity upstairs and the preceding limit give zero on pairs of slope tangents on the ramification divisor over fixed $z$.

Contracting the two-form with a lift of a tangent vector of $Z_0$ now gives a well-defined holomorphic one-form on the smooth complete fibre over general $z$. Local lifts agree on that fibre by the vertical vanishing just proved. Generic smoothness is used after resolving the proper family. The fibre is birational to a projective bundle over an angular curve, so its holomorphic one-forms come from that curve. In particular these contractions vanish on the tangents in a fixed angular fibre.

On the incidence parametrized locally by $(z,b)$ let $p$ forget the marking. Write $\widetilde\nu_v$ for the evaluation composed with the isogeny to $X_b$, and $\omega$ for the symplectic form on $X$. For $\dot z\in T_zZ_0$, $\dot b\in T_bB$ and any lift $\widetilde{\dot b}$ at the evaluated point, we have
\displaybox{(p^*\beta_v)((\dot z,0),(0,\dot b))
=\omega\bigl(d\widetilde\nu_v(\dot z,0),\widetilde{\dot b}\bigr).}
Indeed $d\widetilde\nu_v(\dot z,0)$ is vertical and the fibre is Lagrangian. Thus the rank of this pairing equals the rank of the evaluation on the star divisor, since $z\mapsto\overline{zb}$ is generically finite and the vertical tangent identifies with $T_b^*B$. Let $K$ be the hyperplane spanned by $b$ and the embedded tangent space of $Z_0$ at $z$. For $\dot b\in T_bK$, the tangent $dp(0,\dot b)$ lies in the fixed angular fibre. Hence every evaluation differential has image in $(T_bK)^\perp\subset T_b^*B$, a line. Their joint rank is also at most one. If that line is constant, a nonconstant map would have its abelian span of tangent dimension at most one, impossible by simplicity. If the line varies, the differential image of each nonconstant evaluation describes the Gauss map of its image curve. That map is nonconstant, hence generically finite on the curve. All such evaluations therefore factor, up to finite ambiguity, through the same curve of tangent lines. The tuple of nonconstant values thus lies in a fibre product of curves generically finite over that same image of the Gauss map. Its dimension is at most one, proving the joint bound.

Since the star divisor has dimension $n-2\ge2$, the dimension test following \eqref{eq:all-exceptions-1} gives the following conclusion. The joint evaluation of a block is constant on each divisor whose inertia moves that block.

\subsection{The finite block cover}\label{subsec:67-5}
\begin{proposition}\label{prop:one-block}
Let $n\ge4$ and $W=\bigoplus_{i=1}^s U_i$ be an orthogonal sum of rational blocks of dimension $l\ge3$ permuted transitively by monodromy. If $\rk dF_{U_1}=n-1$, then $s=1$.
\end{proposition}
\begin{proof}
Let $Y_0\to P_b\simeq\PP^m$ be the normal cover recording just one block, of degree $s$. Concretely it is the quotient of $Y$ by the stabilizer of that block. It is connected by the monodromy argument at the start of the section. The joint evaluation followed by the finite quotient of its target by the block stabilizer descends to a morphism from $Y_0$. To arrange this equivariantly, use a finite spanning orbit of labels, including signs, as the coordinates of the joint map. The target is a product of abelian varieties with a finite permutation action. The descended map is generically finite onto its image since the joint map has full rank. Write $q:Y_0\to Y'$ for its Stein factorization to a normal projective variety, so $q$ is birational.

Every ramification divisor of $Y_0\to P_b$ is $q$-exceptional. Indeed a ramification divisor of this quotient corresponds to a cycle of length greater than one on blocks. A simple tangency to a nonlinear discriminant component has moving rank at most two on $W$, whereas an interchange of blocks contributes at least $l\ge3$. Thus any such cycle comes from an incidence divisor. Apply Subsection~\ref{sec:all-exceptions-sub4} to the moved block. Because the source and target quotients are finite, the resulting divisor on $Y_0$ is contracted to a point.

Finally a finite map from a normal projective variety to $\PP^m$ with all ramification divisors exceptional for such a birational contraction has degree one. Lift each global vector field of $\PP^m$ through the finite map on its étale locus. Transport it to $Y'$ by the birational identification. It is regular at every codimension-one point because a proper birational morphism to a normal variety is an isomorphism at those generic points, and all ramification divisors are exceptional. A rational derivation regular in codimension one is regular on a normal variety, by the intersection description of its local rings. Brackets agree on the dense open, giving an injective Lie algebra map
\displaybox{\mathfrak{sl}_{m+1}\longrightarrow
              \Lie(\Aut^0(Y')) .}
The identity component of the automorphism group of a projective variety is an algebraic group in characteristic zero. The map lands in the Lie algebra of its linear part by Chevalley's theorem and perfectness. The simply connected semisimple group $\mathrm{SL}_{m+1}$ therefore acts on $Y'$ with these infinitesimal fields. One may see algebraicity by embedding the linear part in a general linear group and integrating the finite-dimensional representation of the semisimple Lie algebra. Its connected image lies in the linear part since the Lie algebra does.

The rational map $Y'\dashrightarrow\PP^m$ is equivariant. Indeed the graph closure is invariant under the diagonal infinitesimal action on its dense smooth open, hence under the connected group. Equivalently the local flows on the étale open preserve the graph there. At a general point the lifted fields span the tangent, giving an open orbit. The stabilizer of this point lies in the parabolic stabilizer of its image, and the two have equal dimension. Since that parabolic is connected the stabilizers coincide. The map on the dense orbit thus has degree one. As the original degree is $s$, this proves $s=1$.
\end{proof}

\subsection{A complex structure preserved up to sign}
\begin{lemma}\label{lem:no-complex}
For $n\ge4$, the monodromy on $W_{\RR}$ preserves no orthogonal complex structure up to sign.
\end{lemma}
\begin{proof}
Suppose it preserves $J$ up to sign. If the sign is trivial, Schur's lemma gives $J\in\RR\,\mathrm{id}_W$, contrary to $J^2=-1$. Otherwise a divisorial meridian $g$ anticommutes with $J$, since the Grassmannian is simply connected.

Such a meridian cannot be a nonlinear tangency. Indeed $w\ge n-1$ by the degree-two trace identity, so $w$ is even and at least four. The fixed space of an antiunitary operator has real dimension at most $w/2$ and contains no complex line. Thus its moving rank is at least $w/2$. Equality at moving rank two would require $w=4$ and the operator to act as minus the identity on the two-dimensional $J$-translate of the fixed plane. This does not occur for a rank-two tangency, whose action is $-T$ on the additive moving plane. Hence the meridian is incident to a codimension-two centre.

At a non-angular bad direction with the notation of Subsection~\ref{sec:all-exceptions-sub3}, the disjoint movement $h$ has $\im(1-h)\subset W^g$. If it commutes with $J$, this image is a complex subspace and is zero. If it anticommutes, all dimension bounds are equalities. Then $\im(1-h)=W^g$, so the two meridians have zero common fixed space. The corresponding intersection on the star has dimension $n-3\ge1$ and dominates the point base in the sense of Subsection~\ref{sec:all-exceptions-sub3}. The orthogonal complement of $(1-g)W+(1-h)W$ is $W^g\cap W^h=0$. The local decomposition group contains both operators, so the evaluations vanish on the two difference lattices there. Their sum has finite index and all evaluations are torsion of bounded order on this intersection. Equivalently the trace identity restricted there would have zero left side and a nonzero multiple of an ample class on the right. This excludes the second possibility.

All specialized labels therefore come from the angular curve in the sense of Subsection~\ref{sec:all-exceptions-sub4}. The joint rank of every evaluation on the branch is at most one. But the full trace is $H$. Its square restricts nontrivially on the branch of dimension $n-2\ge2$, impossible. This excludes a complex structure preserved up to sign.
\end{proof}

\subsection{One signed \texorpdfstring{$A_{p-1}$}{Ap-1} block, \texorpdfstring{$p\ge5$}{p >= 5}}\label{subsec:67-7}
Assume $n\ge4$ and $W$ is the standard augmentation module on $p\ge5$ positions, with permutations and a possible simultaneous sign. Let $f_i=e_i-p^{-1}\sum_j e_j$. Use a common multiple to make all labels integral.
\begin{lemma}\label{lem:signed-rank}
Each $\nu_{N f_i}$ has rank one, where $N>0$ clears the denominators of the labels.
\end{lemma}
\begin{proof}
If the sign is trivial, the quadratic argument in Section~\ref{sec:all-block} applies. Otherwise take a sign-changing divisorial inertia $g=-\sigma$. It cannot occur at a nonlinear tangency. The fixed dimension equals the number of even cycles of $\sigma$, so the moving rank is at least $p-1-\lfloor p/2\rfloor$. For $p\ge7$ this is at least three. For $p=5,6$ a moving rank two requires two transpositions and a fixed point, or three transpositions, respectively. These give two moving eigenvalues minus one, impossible for an additive tangency.

Use the incidence centre and the angular projection as above. In a non-angular bad direction the disjoint movement $h$ fixes each of the vectors
$(1-g)f_i=f_i+f_{\sigma(i)}$.
A negative permutation cannot do this. The multiset of the two indices is determined by the sum, and its negative cannot again be such a sum. In the full permutation space that would require a sum of four coordinate vectors to be $4/p$ times the all-ones vector. Thus $h$ is a permutation preserving every indicated unordered pair. It fixes all positions in cycles of length other than two and can interchange the members of a two-cycle. On the ramification divisor the evaluations for $f_i$ and $f_{\sigma(i)}$ are negatives. Consequently on a fixed specialized label every non-angular meridian acts at most by sign. This holds for all choices of paths defining those meridians. Local continuation along the incidence open commutes with the oriented meridian $g$, and the pair-sum argument applies to every disjoint lift.

If $f_i\in(1-g)W$, a multiple of the evaluation vanishes on the divisor, so its rank there is zero. Otherwise, for general fixed $z$, the field of the specialized label modulo sign is pulled back from a finite angular curve, exactly as in Subsection~\ref{sec:all-exceptions-sub4}. The field of the oriented label has degree at most two over this field. If the degree is one, Subsection~\ref{sec:all-exceptions-sub4} gives the desired bound. In the double-cover case the restricted two-form $\beta_{f_i}$ is anti-invariant, because inversion on the abelian fibration negates the symplectic form. All contractions with tangents of $Z_0$ give holomorphic one-forms on the compact fibre, by the vertical vanishing of Subsection~\ref{sec:all-exceptions-sub4}. They are anti-invariant as well. The construction can be performed on an equivariant resolution, after shrinking in $Z_0$. If necessary take the cover recording the unoriented label and its two choices of orientation. Exterior products of two such one-forms are invariant, so descend to holomorphic two-forms on a smooth model of the unoriented field. To justify regularity, resolve the quotient and normalize in the upstairs field. At a general point of a branch divisor, a regular invariant differential descends without poles by the coordinate calculation $t=u^e$, separating terms containing $du$ from those without it. At divisorial valuations on a resolution the same argument applies after taking the normalization over that resolution and resolving it. The unoriented field is birational to a projective bundle over a curve and hence has no holomorphic two-forms. Thus the contractions have pairwise zero wedge and span at most a line pointwise. Their pullbacks by $\dot b\mapsto dp(0,\dot b)$ are precisely the rows of the pairing in Subsection~\ref{sec:all-exceptions-sub4}. Hence the evaluation has rank at most one on the star divisor.

Apply this conclusion to every component over the chosen sign-changing divisor of the star. Their inertias are conjugate, and the argument works for every index $i$. Denote by $\eta_i$ the pullback of an ample polarization under the integral evaluation of $f_i$. Its square vanishes on all these components. Their sum with ramification multiplicities is a positive multiple of $H$. Intersecting this pullback divisor with $\eta_i^2H^{m-3}$, permissible since $m\ge3$, gives
\displaybox{\int_Y \eta_i^2 H^{m-2}=0.}
Since $H$ is ample, the evaluation has rank at most one on the whole star. Nonconstancy follows from the orbit intersection formula, completing the proof.
\end{proof}

\section{The tangent-root lattice and rotations of order three}\label{sec:all-groups}

We determine the permutation and rotation subgroups generated by tangencies and construct the surface associated with an orbit of rank-one evaluations.

Assume $n\ge4$. Use the construction of Subsection~\ref{sec:parabolic-sub5}, and fix a tangent root of weight $y$ at a nonlinear discriminant component. Its squared norm is $2y$. Let $\Gamma$ be the finite monodromy group of $W$ on the open Grassmannian and $L$ the free parabolic lattice. The lattice $R$ generated by the orbit of this root under $\Gamma$ has full rank in $W$ by absolute simplicity.

Divide the positive scalar product on $W$ by $y$, and use $(\, ,\,)$ for this normalized product in the root calculations below. By tangency divisibility, $R$ is even integral and generated by roots of squared norm two. Reflections in its norm-two vectors preserve it, so these vectors form a finite root system generating $R$. By the classification of reduced crystallographic root systems, $R$ is an orthogonal sum of simply laced root lattices. The blocks are permuted transitively. For the weight lattice $P=R^\vee$ the same tangency divisibility gives $R\subseteq W\cap L\subseteq\pr_W L \subseteq P$.
For every other tangent root $u$ of weight $z$, both $u$ and $(y/z)u$ lie in $P$. Indeed $u\in L\cap W$, and its pairing with $R$ before rescaling lies in $z\ZZ$. Their squared norms are $2z/y$ and $2y/z$. Write $z/y=a/b$ in lowest terms. By Bézout there is a vector $v\in P$ with
\displaybox{u=av,\qquad (y/z)u=bv,\qquad (v,v)=\frac{2}{ab}.}
In types $E_6,E_7,E_8$ the minimum nonzero squared norms in $P$ are $4/3,3/2,2$, respectively. Indeed a dominant weight has nonnegative fundamental coordinates and the inverse Cartan matrix has positive entries, so its least diagonal entry gives the minimum. Hence $ab=1$ and $z=y$. In particular all nonlinear components in these types are nodal or of type $\mathrm{II}$, since the two weights of each other additive type differ. For type $A$ of rank at least two the norm test gives $ab\le2$ in rank at least three and $ab\le3$ in rank two.

\subsection{The classical root blocks}
A factor of type $A_1$ gives signed axes. The same holds for $D_r$, $r\ge5$, and $A_3=D_3$, because the root automorphisms preserve the coordinate axes in the signed permutation realization. For $D_4$ one can make that choice coherently if its block stabilizer fixes one of the three frames. Indeed one transports the chosen frame by the block permutations. In the absence of a fixed frame, the stabilizer acts transitively on the three frames. The arguments below exclude repeated blocks of rank at least three, leaving a single triality block for the \hyperref[sec:all-F4]{separate calculation}.

Consider $A_{p-1}$ for $p=3$ or $p\ge5$. The group permutes blocks and acts on each by permutations of $p$ letters with a possible simultaneous sign. If the stabilizer of one block has no diagram sign, choose the orientations of all the other blocks by transport from this one. Independence of the transport follows precisely from the condition on the stabilizer. There is no vector of squared norm one in the weight lattice even with several blocks. Two nonzero projections already have squared norm at least $2(p-1)/p>1$. In one block the coset minima have squared norms
\displaybox{\frac{k(p-k)}p,\qquad 0\le k<p,}
and all increments within a coset are even integers. This follows by subtracting the mean from integral coordinates, minimizing by making the coordinates differ by at most one, and using the even root lattice. The equation $k(p-k)=p$ gives $(k-1)(p-k-1)=1$, hence $p=4$. Thus the weight ratio test above excludes $ab=2$. All nonlinear tangent weights agree for $p\ge5$, and only a factor of three is possible in addition for $p=3$.

For every block the pointwise stabilizer of the other blocks contains the alternating group on its $p$ positions. To see this, use just the initial orbit generating $R$. Its root axes in a chosen block give a connected graph of differences of coordinate vectors on the $p$ letters, because they span that block. A nodal orbit gives the supported transpositions of the graph, hence the symmetric group there. For type $\mathrm{II}$, each generating axis lies in a plane containing its image under the tangent rotation. These two roots are nonorthogonal, so lie in the same block. They form a coordinate triple, and the rotation acts by a three-cycle on that triple and trivially on the orthogonal complement. In type $\mathrm{IV}/3$, possible here only for $p=3$, use the square of the order-six tangent rotation. This again gives a supported three-cycle through the initial axis.

In either rotation case the triples form a connected hypergraph, so generate the alternating group. Start with one triple and enlarge the known alternating group along intersecting triples. A triple with two old letters attaches its remaining letter by conjugation, using also inverses when the old set has size three. With just one old letter, conjugating by a permutation of the old set first gives two triples sharing both new letters. These generate the alternating group on their four letters, reducing to the previous step. This proves the independent support and primitivity used in \hyperref[sec:all-Ablocks]{the position argument}.

\subsection{Exceptional blocks}
We first treat a single exceptional factor of type $E$. Repeated factors are considered at the end of this section.

If the original component is nodal, the generating reflections belong to $\Gamma$ and generate the Weyl group of $R$. Indeed the reflection closure of the generating roots contains every norm-two vector of their lattice by the minimal-sum argument in the proof of Lemma~\ref{lem:rotation-planes}. If it is of type $\mathrm{II}$, two tangent roots of that component span an $A_2$ plane, and the rotation through $120^\circ$ belongs to $\Gamma$ by the local braid calculation of Subsection~\ref{sec:radon-sub2}. In particular the orbit contains all three root axes of that $A_2$. Use all translates of this plane under $\Gamma$. The planes span $W$, and their nonorthogonality graph is connected by irreducibility of the root system of $R$. Let $H$ be generated by their rotations of order three.

\subsection{Rotations of \texorpdfstring{$A_2$}{A2} planes}
\begin{lemma}\label{lem:rotation-planes}
Either $H$ contains the determinant-one Weyl group of $R$, or $W_{\RR}$ has an orthogonal complex structure $J$ preserved up to sign by $\Gamma$.
\end{lemma}
\begin{proof}
On the set of root axes use the equivalence relation
$a\sim b\quad\Longleftrightarrow\quad s_a s_b\in H$,
where $s_a$ denotes reflection in a root on the axis $a$. The axes in each of our planes are equivalent. Two distinct nonorthogonal planes generate a root lattice of type $A_3,A_4$ or $D_4$ by the rank bound. In $A_3$ or $A_4$, the planes are triples in the coordinate realization, overlapping in two or one coordinates, and the rotations generate the alternating group on their union. Indeed the three-cycles on triples with two common letters generate $\operatorname{Alt}_4$. With only one common letter, conjugate one cycle by the other to obtain two triples with two common letters and then $\operatorname{Alt}_5$. Thus all the axes of both planes are equivalent, and the common equivalence class contains a full $A_3$.

In the $D_4$ case the two planes project to each other by similarities of ratio $1/\sqrt3$. Represent each $A_2$ by differences of signed coordinate vectors on a triple. Their supports must differ, since the rank is four. On the two common indices the relative signs are opposite, since otherwise a root is shared. After a signed permutation the two triples are $(e_1,e_2,e_3)$ and $(e_1,-e_2,e_4)$. The projections of $e_1-e_2,e_2-e_3,e_1-e_3$ all have squared length $2/3$, by subtracting the mean of their three signed coordinates. These three values determine the quadratic form on the first plane, proving the assertion.

If a class contains a full $A_3$, every plane of our collection meeting it nonorthogonally belongs to that class. Indeed the rotations of all the $A_2$ planes in that $A_3$ already belong to $H$ by the definition of equivalence. If no such $A_2$ forms an $A_3$ or $A_4$ with the new plane and no root is shared, project the four defining vertices of $A_3$ to the new plane. Every triangle either collapses to a single point or is equilateral of the same nonzero side by the $D_4$ case. Four points in a plane cannot satisfy this unless all coincide, which would imply orthogonality.

The argument propagates. A class is closed under reflection by its axes, since
$s_{s_a(b)}s_b=(s_a s_b)^2$.
Thus for two planes in the same class the class contains all roots in the subsystem generated by the planes. Indeed any norm-two vector in the lattice generated by a reflection-closed set of roots and their negatives already lies in the set. Express it as a sum of as few of these roots as possible. If there is more than one summand, some pair has negative inner product. They either cancel or have inner product $-1$, in which case their sum is the reflection of one in the other. Both possibilities shorten the expression.

In any connected simply laced root system of rank at least three, each root belongs to an $A_3$, by transitivity of roots and a three-vertex chain in its Dynkin diagram. This proves the propagation assertion also for a $D_4$ pair attached to the class. Connectivity gives the first alternative, since the axes generate $R$ and products of pairs of generating reflections generate the even Weyl group.

Suppose instead that all nonorthogonal pairs of distinct planes have the $D_4$ projection rule. Orient each plane provisionally and record the sign of the determinant of each nonsingular projection. Every triangle in the graph has sign product $+1$. Indeed let $P,Q,T$ be its vertices, let $\rho$ be a rotation on $P$, and write $A_{TQ}:Q\to T$ for orthogonal projection, with similar notation for the other pairs. The projection from $\rho Q$ to $T$, composed with $\rho$ on $Q$, is
\displaybox{A_{TQ}+A_{TP}\bigl(\rho|_P-1\bigr)A_{PQ}.}
Both terms are similarities of ratio $1/\sqrt3$, since $\rho|_P-1$ has ratio $\sqrt3$ and positive determinant. If their signs were opposite, composing by the inverse of the first would give the identity plus an orthogonal reflection, of rank one. But $\rho Q$ is another plane in the collection, whose projection to $T$ has rank zero or two.

For a chordless cycle of length at least four, take $P$ between $Q$ and $T$ and replace $Q,P$ by $\rho Q$. Its projection to $T$ is the second term alone and the projection to the previous vertex is unchanged because that vertex is perpendicular to $P$. With the transported orientation on $\rho Q$ this produces a shorter cycle with the same sign product. No new coincidence occurs. The plane $\rho Q$ is nonorthogonal to $P$, and its projections to $P$ and $T$ have ratio $1/\sqrt3$, excluding equality with either. Every other remaining vertex is orthogonal to $P$. Cycles with chords split into shorter cycles.

Therefore orientations can be chosen so that every projection is complex linear for the positive quarter-turns. These quarter-turns give one orthogonal complex structure on $W_{\RR}$. Performing them on all the planes preserves their pairwise inner products and hence every linear relation. The choices are unique up to simultaneous reversal by connectivity, proving the second alternative.
\end{proof}

\subsection{Elimination and the invariants}
Lemma~\ref{lem:no-complex} excludes the second alternative of Lemma~\ref{lem:rotation-planes}.

Thus the determinant-one Weyl group acts. It has the same orbits on individual roots and minuscule weights as the Weyl group, since the stabilizers contain a reflection. Its invariants in all degrees below the number of positive roots coincide with Weyl invariants. Indeed the difference under a reflection of any invariant polynomial for the even group transforms by the determinant and is divisible by the product of all reflection equations. This covers every degree used in \hyperref[sec:all-Ecases]{the exceptional orbit calculation}. In the gluing case of index three for $E_6$ the diagram action is impossible since it acts nontrivially on $P/R$, whereas the gluing to the fixed orthogonal complement is pointwise fixed.

\subsection{The rank-one incidence and repeated blocks in higher dimensions}
For $n\ge3$ take a full orbit of rational labels and multiply all labels by a common positive integer so that they define sections. We use the symmetric tensor of Subsections~\ref{sec:radon-sub8}--\ref{sec:radon-sub9} and the conormal description of Section~\ref{sec:all-star}. When the evaluation has rank one, for fixed general $b$ its incidence is birational to the conormal of a curve by \hyperref[sec:all-star]{the star calculation}. In particular directions through $b$ with the same general evaluation on this sheet fill, with degree one, the projective space of lines through $b$ contained in a hyperplane $H$.

The rank-one symmetric tensor of the label on the Grassmannian determines this hyperplane, so it is the same for every general marked point on the line. In vector-space notation write $D$ for the two-space defining the line and $H$ for the vector hyperplane of dimension $n$. The tangent spaces of the pencils just described, as $b$ runs on the line, span
$T_D\Gr(2,H)=D^\vee\otimes(H/D)$.
Indeed fixing $b$ gives the subspace of maps vanishing on the corresponding one-dimensional subspace of $D$. Thus the derivative of the distinguished-hyperplane map has rank at most two. The label space has dimension $2(n-1)$, and the lines in a fixed hyperplane have dimension $2(n-2)$, giving equality.

On a general fibre after Stein factorization take the normalization of $\Gr(2,H)$ in its function field. General pencils of lines in $H$ through a given point and contained in a general plane, with both point and plane varying, lift with degree one on every general sheet by the preceding calculation. For precision, take the flag space of the sheet, its line, a point on it, and a projective plane in the distinguished hyperplane containing the line. On a dense open of this flag space the conormal fibre gives a rational section of the corresponding pencil. Its distinguished hyperplane is constant, so it remains over a single point of the finite part of the Stein factorization. For a general such point and a general pencil, choose a general line on the pencil. Every sheet over it satisfies the same open conditions, by generic finiteness of the flag projection. Hence the inverse image of the unramified open of the general pencil is a disjoint union of copies of that open. There is no branch divisor. In fact such pencils are the general translates of a Schubert line, meet every nonzero effective divisor by Picard rank one, and have transverse intersection away from codimension two by generic transversality. Ramification at the general point of a branch divisor would give nontrivial monodromy on such a pencil. Purity and simple connectivity of the Grassmannian finish the proof of degree one.

Thus the label cover is birational to the incidence of the resolved Stein surface $S$ with the lines in its hyperplanes. Its holomorphic two-form is pulled back from $S$ by birational invariance, since this incidence has Grassmannian fibres. For a general point $b$ write $C_b$ for the curve on $S$ cut out by hyperplanes containing $b$. The labelled star is birational to the projective bundle over $C_b$ of directions in those hyperplanes. Evaluation factors through $C_b$ because abelian varieties contain no rational curves. Pairing a tangent to $C_b$ with a lifted motion of $b$ gives the contraction formula of the incidence calculation in Subsection~\ref{sec:radon-sub9}. On the one hand this is the symplectic pairing with the vertical evaluation derivative. On the other hand it is contraction of the induced two-form on $S$ with the normal displacement of $C_b$.

The surface image $U\subset(\PP^n)^\vee$ is nondegenerate by maximal variation. In fact the evaluation of $C_b$ in $A_b^\vee$ is nonconstant, so the induced homomorphism of its Jacobian onto the simple target is surjective. On fixing $C_b$ the simple abelian fibre is an isogeny factor of its Jacobian, with only countably many polarized possibilities. Degeneracy would keep $C_b$ fixed on positive-dimensional families of parameters, contradicting maximal variation. On $S$ the general $C_b$ is finite over its image curve in the hyperplane $b^\perp$, and this curve spans $b^\perp$ by nondegeneracy. If another linear equation vanished there, the sections with those equations on $S$ would be proportional by linear equivalence and projectivity. The curves contracted by the resolution of the finite surface cover have only finitely many image points, avoided by a general hyperplane. Consequently projection of the projective bundle of directions over $C_b$ to the star is proper and quasi-finite, hence finite. Each direction cuts the image curve by a proper hyperplane of $b^\perp$.

Suppose now $n\ge4$ and $W=\bigoplus_i U_i$ is a transitive system of blocks of common rank $l\ge3$ and every nonzero rational label in each block has rank one. Choose in one block a label outside all proper fixed subspaces there of elements preserving the block, and take its orbit. That orbit spans $W$. All its labels in a given block define the same distinguished hyperplane, since every rational combination has derivative of rank at most one and a linear system of symmetric matrices of rank at most one has a common image line.

A position in the general degree-$\delta$ linear section of $U$ therefore carries one or more entire blocks of labels. The coefficient system of these blocks descends to a finite local system on a dense open of $U$. Indeed the labelled incidence over the chosen position is the pullback of the covering $S\to U$, and continuation acting trivially on labels at that position acts trivially on the corresponding blocks, since those labels span. Surjectivity on the fundamental group follows by the connected Grassmannian fibres, also after deleting a proper closed subset. Thus the coefficient on $U$ is well-defined and has rank $R\ge l$, using $R$ here for the rank at a position.

The degree-one Radon summand for the curve has nonconstant part $V$ with multiplicity one by the \hyperref[sec:all-cubic]{double transform} and the actual evaluation. The direct image for the resolved hyperplane curve uses its usual $H^1$ because of the finiteness just proved. The Morse rank bound for this coefficient system follows from the arguments of Subsections~\ref{sec:all-Ablocks-sub2} and~\ref{sec:mixedrank1-sub2}. At a point $z\in U$ the dual hyperplane $z^\perp\subset B$ has generic moving rank at most two on $V$, including rank zero if $z^\perp$ is not a discriminant component. The coalesced-position argument of Subsections~\ref{sec:all-Ablocks-sub2}--\ref{sec:all-Ablocks-sub3} uses neither a sign hypothesis nor a particular root type before the last equality case. It implies $R=2$, a contradiction.

If one of the labels in a block has rank at least two, Propositions~\ref{prop:block-rank} and~\ref{prop:one-block} give $s=1$. Thus the single-block discussion above covers the $E$ series. For type $A$ blocks, with or without diagram action, use the individual weights and \hyperref[sec:all-Ablocks]{the position argument}. For a signed permutation action, equality of distinguished positions among the unoriented axes gives a system of blocks of axes by taking simultaneous spans. The incidence construction applies directly with the signed labels. At rank two over a position this last situation involves two signed axes and needs a separate check on the cone. In that case the group on the rank-two summand is contained in the signed permutation group on two letters, which has no element of order three as required by the cone bound of Subsection~\ref{sec:all-Ablocks-sub3}.

\section{Meridians of the lines meeting a stratum of codimension two}\label{sec:all-local}

We prove triviality of the meridian in the presence of a torus or in defect at most one. For the remaining case we compute the lattice of relations inside a small disc. The applications in \hyperref[sec:all-residue]{the residue calculation} use this lattice without a general Weyl group hypothesis.

\subsection*{The transverse pencil}
Let $f\colon X\to B=\PP^n$ be the Lagrangian fibration of Section~\ref{sec:torsor}, with $X$ smooth of dimension $2n$ and a regular section. Assume the fibres over the generic points of discriminant divisors are integral. Use the symplectic Hamiltonian action of the connected group of translations, with Lie algebra $T_b^* B$ and affine stabilizers, as constructed in Lemma~\ref{geo:group}. On this model evaluation at the regular section is an open immersion. Indeed it is birational, separated and étale, and the target is normal, so this follows by Zariski's main theorem. In particular the period lattice of the Hamiltonian action at the section is the exponential kernel of the connected translation group itself. We use the usual defect inequality at a general point $b$ of a stratum $S$ of codimension two. The affine part $F$ of the group at $b$ has dimension at most two. In fact this bound can be read from the action. A maximal connected affine subgroup has a fixed point on the component through the section, by the fixed point theorem for connected solvable groups. On a general fibre over $S$, the differential at every point has image containing $T_b S$, by generic smoothness applied to a finite stratification of $f^{-1}S$. Thus the infinitesimal stabilizer has dimension at most two. If $\dim F=2$, the inclusion $\Lie F\subset (T_bS)^\perp\subset T_b^*B$ at this fixed point is therefore an equality.

Take a general projective plane through $b$, transverse to $S$, and a general line through $b$ in that plane. A sufficiently small disc of parallel perturbations of the line is transverse to the corresponding bad-line divisor at a general point. We assume the other intersections with the discriminant are ordinary and transverse, as holds at a general such line unless divisors under consideration coincide. Preimages of the plane are smooth near the fibre at $b$ by transversality. In the affine chart of the plane write the pencil as $g=\epsilon$, with $g$ a general affine linear function vanishing at $b$, pulled back to the inverse image of the plane. Use a projective pencil with its base point in the smooth base away from $b$ and blow up the fibre over that point. The resulting map to a disc is proper. The blowup leaves each pencil member unchanged, since the base fibre is Cartier in that member. Near the base fibre the pencil is a submersion by the smooth local product description. At the other transverse intersections with the ordinary discriminant the image of $df$ contains the tangent space to the discriminant, hence the pencil is also submersive there. Thus the vanishing cycles are supported over $b$. We study the monodromy on $H^2(X_{\ell_\epsilon},\QQ)$, hence on the variable parabolic part. Nearby and vanishing cycles below have unshifted degrees.

\subsection{Trivial action in the cases with a torus}
\begin{proposition}\label{prop:toric-meridian}
The meridian acts trivially on $H^2(X_{\ell_\epsilon},\QQ)$ if $\dim F\le1$ or if $F$ contains a nontrivial torus.
\end{proposition}
\begin{proof}
If $\dim F\le1$, any positive-dimensional stabilizer has the same Lie algebra. A general conormal direction does not belong to it. At a point $x\in X_b$, criticality of $g$ on the inverse image of the plane is equivalent to membership of that direction in the infinitesimal stabilizer. Indeed the cotangent map identifies the latter with $\ker(df_x^*)$, and restriction to the transverse plane identifies $(T_bS)^\perp$ with the cotangent space of that plane. Thus $g$ has no critical point on this fibre. If $F$ is a two-dimensional torus or $\mathbf G_m\times\mathbf G_a$, a general conormal direction can lie in a stabilizer only if this stabilizer contains $F$. Indeed there are only countably many subtori, and in the mixed case there are only two one-dimensional connected algebraic subgroups. The excluded subtori can even be taken finite by finite orbit types for a torus acting on a projective variety.

Choose a basis of cocharacters of the torus in $F$, taking $2\pi i$ times their infinitesimal generators as periods. At each period the vertical differential of the relative exponential is invertible, since translation identifies it with the differential at zero in the commutative group. The implicit function theorem therefore extends the periods uniquely to holomorphic covectors $\xi_j$ near $b$. The period identity on the smooth fibres and density give $d\xi_j=0$. Integrate them to moment functions $t_j$ vanishing at $b$. The map
\[
 (z_j)_j\longmapsto \exp\left(\sum_j z_j\xi_j\right)
\]
factors through $\CC^{\rk T}/\ZZ^{\rk T}$, where $T$ denotes the chosen torus. It restricts to the original torus embedding at $b$. The induced action is effective as a germ at each fixed point over $b$. Indeed an element acting trivially there acts trivially along the connected central fibre by analytic continuation in the smooth total space, hence at the section, whose stabilizer is trivial. Linearize the maximal compact torus by averaging and use equivariant holomorphic symplectic Darboux coordinates. In these coordinates a moment function for weights $a_i,-a_i$ is a common nonzero scalar times $\sum_i a_i x_i y_i$, up to its additive constant.

For a two-dimensional torus, at a full fixed point there are at least two nontrivial symplectic weight pairs. Since the $n-2$ independent differentials of the remaining base coordinates are invariant and Poisson commute, the symplectic fixed locus has dimension at least $2n-4$. Thus there are exactly two pairs, and effectiveness makes the two characters a lattice basis. The fixed locus maps submersively onto the germ cut out by the two moment values. After restricting to the plane the critical set is smooth of dimension $n-2$. The Hessian normal to it is the sum of two nonzero pairings, by the general choice of $g$. By the holomorphic Morse lemma with parameters the transverse equation is $x_1y_1+x_2y_2=\epsilon$. Its Milnor fibre has the homotopy type of $S^3$. Thus $\mathcal H^j\phi_g=0$ for $j\le2$, and the vanishing cycle sequence gives trivial monodromy on $H^2$.

For the mixed case denote the circle moment coordinate by $t$. At a full fixed point there can be either one or two nontrivial weight pairs, by the same dimension count. If there are two, the fixed locus has dimension $2n-4$. Its map to the base has rank at least $n-2$ by transversality and at most $n-2$ by Poisson commutation on the symplectic fixed locus. Hence its image is a smooth germ of dimension $n-2$ in $t=0$. At a general point of $S$ such a germ must be $S$ itself. Indeed the invariant differentials factor through the tangent to the fixed locus, so this image lies in the locus of values admitting a point of differential rank at most $n-2$. That closed locus has codimension at least two by generic smoothness on strata. On the inverse image of the transverse plane the fixed locus is therefore smooth of dimension $n-2$ over $b$, with the four nonzero weight directions as its normal space. The pencil differential vanishes there. The normal Hessian of $t$ is nondegenerate by the weight formula, and a pencil member whose differential on the plane is $dt$ at $b$ has the same Hessian there, since the restricted differential of the map to the plane is zero. The ratio of the normal Hessian determinants of $g$ and $t$ is holomorphic on each connected compact component and hence constant. There are finitely many components by compactness, so a general pencil direction has nondegenerate Hessian on all of them. The holomorphic Morse lemma with parameters gives no vanishing cohomology below degree three.

In the one-pair case the fixed component $Y$ is smooth of dimension $2n-2$ and maps to the smooth divisor $D=(t=0)$. Its image contains a neighbourhood of $b$ in $D$, since otherwise it would have fibres of dimension at least $n$ in a symplectic manifold of dimension $2n-2$, contrary to isotropy. At a general value of $D$ the extended period $dt$ is nonzero and the corresponding one-parameter group fixes a point of $Y$. Thus $dt$ lies in the Lie algebra of the affine stabilizer of that point, and is a nonzero period there. An additive group has no such period. Since the affine part has dimension at most one in codimension one, it must be a torus. Hence $D$ is a nodal discriminant branch. By the integral rank-one model the fixed set over an ordinary value of $D$ is its connected nodal stratum. The union of the dominating fixed components is closed and proper over $D$ after shrinking about $b$. Its Stein factor is finite and generically of degree one, since the general fibre is connected and smooth. The source is smooth and every component dominates, so there is only one component and normality of $D$ makes the finite map an isomorphism. In particular all fibres are connected. After restriction to the plane this gives a proper map $h:Y_P\to D\cap P$ from a smooth $n$-fold to a disc with connected fibres, smooth away from the centre. Smoothness of $Y_P$ follows from transversality at $b$, since invariant differentials at a fixed point factor through the tangent to the fixed locus.

In equivariant coordinates near $Y_P$, the function $g$ has the form
$g=h(z)+xy\,a(xy,z)$.
Here the coordinate on $D\cap P$ is chosen to be the restriction of the affine pencil parameter. Fix a linear coordinate $g_0$ on the plane restricting to a coordinate on $D\cap P$. On $Y_P$ the critical locus of $h$ is independent of this choice. At every point of that locus the differentials of the pullbacks of $g_0$ and $t$ vanish, so their normal Hessians are intrinsic. The invariant quadratic forms on the two opposite weight lines are multiples of $xy$, and the coefficient for $t$ is nonzero. The ratio of the coefficients for $g_0$ and $t$ is thus a holomorphic function on the reduced proper critical locus and is constant on each of its finitely many connected components. Varying the differential of $g_0$ by a scalar multiple of $dt$ adds that scalar to each ratio. Hence a general choice of $g$ makes $a(0,z)$ nonzero at every critical point. Absorb the unit by changing $y$. The two normal lines are globally distinguished by their opposite weights, so the orientation system for the suspension $xy$ is trivial. By the Thom--Sebastiani suspension formula \cite{Sai26}, $\mathcal H^i\phi_g=0$ for $i<2$, and
$\mathcal H^2\phi_g\simeq \mathcal H^0\phi_h(-1)$
on this part of the fibre. To check the transition maps, put $q=xy$. After identifying the coordinates on the fixed locus, an equivariant change preserving $h+xy$ has the form
\[
 (z,x,y)\longmapsto (Z(z,q),xU(z,q),yV(z,q)),\qquad
 Z(z,0)=z,\qquad h(Z(z,q))+qUV=h(z)+q.
\]
Here $U,V$ are units because the two normal characters are distinct. For $0\le s\le1$ replace $q$ in $Z,U,V$ by $sq$ and replace the resulting last factor $V(z,sq)$ by $sV(z,sq)+(1-s)/U(z,sq)$.
This preserves $h+xy$. At a critical point $UV=1$ for $q=0$, by differentiating the identity in $q$. Thus the changes remain invertible germs there. They deform the transition to reciprocal rescaling of the two lines, preserving the positive generator of $H^1(xy=\epsilon)$. By local homotopy invariance the suspension identification therefore glues without a sign twist.

Finally $H^0(h^{-1}(0),\mathcal H^0\phi_h)=0$. Indeed the inclusion of constants in $\mathcal H^0\psi_h$ splits by averaging over the local connected components of the Milnor fibre. To see the splitting globally, take a common multiple of the orders of the permutations on the finitely many strata meeting the proper central fibre. For such a common multiple $d$ and monodromy $T$, the projector is $d^{-1}\sum_{j=0}^{d-1}T^j$. This projector commutes with every restriction map. Locally these components are permuted transitively by the disc monodromy, since the complement of a hypersurface in a small ball is connected. Specialization preserves this averaging, equivalently one takes the invariant projector for the finite permutation action on this constructible sheaf. The global sections of $\mathcal H^0\psi_h$ are just constants by proper base change and connectedness of the nearby fibre. Consequently $\mathbb H^2(\phi_g)=H^0(\mathcal H^2\phi_g)=0$. The specialization $H^2(X_{\ell_0},\QQ)\to H^2(X_{\ell_\epsilon},\QQ)$ is surjective and its image is monodromy invariant.
\end{proof}

\subsection{The lattice of relations in a small disc}\label{sec:all-local-sub2}
Write $V$ for the rational moving span of the local group and $M$ for the generic radial monodromy. Proposition~\ref{geo:movrank} with $c=2$ gives $\im(M-1)=V$, $\dim V+\dim(V\cap V^\perp)\le4$.
When $F$ is a two-dimensional vector group, the same proposition gives $\dim V=4$ and identifies the radial invariant lattice with the central period lattice of rank $2n-4$. The displayed inequality then implies $V\cap V^\perp=0$. In particular $M-1$ is invertible on $V$. The rest of this section assumes the purely additive rank-two case. In particular, the determinant formula and orthogonal decomposition below use invertibility on the moving space.

In a general line displaced slightly from the central one, group all the nearby punctures first. Let $E=\bigoplus_i U_i$, where $U_i$ are the transported integral moving images for that cluster, $s:E\to V$ the sum map, $K=\ker s$ and $\partial$ the restriction of the coboundary operator of Subsection~\ref{sec:parabolic-sub2}, to this cluster. Denote by $B$ the triangular pairing, with sign making relation norms positive. With the compatible sign on $\lambda$,
\displaybox{B(\partial a,x)=\lambda(a,sx),\qquad s\partial a=(M-1)a,
 \qquad B(x,y)-B(y,x)=-\lambda(sx,sy).}
Number the transported punctures in the order of the boundary product. The boundary circle of the displaced disc is homotopic in the smooth base to that of the transverse disc before displacement, so its product monodromy is $M$. The identities follow by telescoping the triangular formula, without imposing the sum relation. The images $U_i$ lie in $V$ by Proposition~\ref{geo:movrank}, while $s\partial V=(M-1)V=V$. In particular $sE$ is a lattice of full rank four in $V$. Over the rationals one has the orthogonal decomposition for this possibly nonsymmetric form
$E_{\QQ}=K_{\QQ}\perp \partial V$.
The restriction to $K$ is symmetric and nondegenerate. Inclusion by zero outside the cluster embeds $K_{\QQ}$ into global parabolic cohomology. Indeed a global coboundary supported in the cluster and with zero sum comes from a vector fixed by $M$. By the radial invariant-cycle equality this vector is fixed by the full local group, so its cluster entries vanish.

The image belongs to $W$. Indeed $K$ pairs trivially with the restricted holomorphic symplectic form, as follows by specialization. Every such capped cycle is supported above an arbitrarily small ball of the base about $b$ and therefore in a neighbourhood retracting onto $X_b$. Its image in $H_2(X)$ is represented on that projective Lagrangian fibre, where the holomorphic two-form restricts to zero. For a chain in homology with fibre coefficients a closing meridian can be realized by the family of actual loops on the torus using the section. Boundary sums of homologous loops can be filled in single fibres. This gives the same period pairing. Irreducibility of the transcendental Hodge structure gives orthogonality to the fixed part. In particular $K$ is positive definite in our sign convention.

The meridian of the bad-line divisor acts by a local braid. On $E$ it preserves $B$, commutes with the sum map and fixes $\partial V$ pointwise. To verify these facts, transport the punctures by the braid relative to the boundary of the small disc, trivializing the local system at the boundary base point. The triangular pairing is the intersection of two relative chains with their common boundary base point displaced to one specified side. Equivalently the assertions follow by the usual change of the two entries under an elementary Hurwitz move. On global parabolic classes its difference from the identity has image in $K$, since the outside entries and the cluster sum are unchanged.

Put $V_{\ZZ}=sE$, and denote by $D_V$ the absolute determinant of $\lambda$ on it. The integral determinant calculation is
\displaybox{\det K=\frac{|\det((M-1)|_V)|}{D_V}\prod_i |\det B_i|.}
Here the $B_i$ are the diagonal blocks of the triangle. Choose an integral basis of $K$, extended by lifts of a basis of $V_{\ZZ}=sE$. The projection of the lift of $v$ to $\partial V$ is $\partial((M-1)^{-1}v)$. Replacing all lifts by these projections is a rational triangular change of determinant one. The two summands are orthogonal in both orders, and the second has form $\lambda((M-1)^{-1}v,w)$ of absolute determinant $D_V/|\det((M-1)|_V)|$. Comparing the product with the determinant of the original triangular matrix gives the formula. It includes the multiplicities and indices of all moving lattices. Since all eigenvalues of $M$ have absolute value one, the numerator factor is at most 16.

\section{Simultaneous nodes on an invariant curve}\label{sec:all-torus}
In this section, we apply the primitivity of simultaneous vanishing periods to a family of curves with an involution.

Let $D$ be a small polydisc about a value of $f$. Suppose all divisorial degenerations through its centre are generically nodal. Let $e_i\in\Lambda$ be their primitive vanishing periods. If all local meridians fix all $e_i$, then Lemma~\ref{geo:joint} gives
\[
 \sum_i\ZZ e_i=\Lambda\cap\sum_i\QQ e_i .
\]
At a normal crossing the transvections commute and hence fix each other's axes. More generally, it suffices that a generating set of meridians acts by transvections with pairwise orthogonal axes.

Let $C$ be a nearby smooth curve in a family over $D$ with involution $\tau$ and nodal central fibre $C_0$. Suppose $\tau$ preserves each irreducible component of $C_0$ and exchanges the two branches at each fixed node. Put $\Gamma=H_1(C,\ZZ)^-$. Suppose the period local system of $f$ on the smooth open is identified with a sublattice $\Lambda\subseteq\Gamma$ by a monodromy-equivariant embedding, and the discriminant branches correspond to the orbits of the nodes. For an exchanged pair choose the oriented core circles $\delta_i,\tau\delta_i$ and set $a_i=\delta_i-\tau\delta_i$. At a fixed node with exchanged branches write $\delta'_j$ for its core circle, so $\tau\delta'_j=-\delta'_j$.

The classes $a_i,\delta'_j$ are independent and pairwise orthogonal. Indeed, let $A$ be the union of the disjoint core circles. The kernel of $H_1(A,\QQ)\to H_1(C,\QQ)$ is the image of the boundary map from $H_2(C,A,\QQ)$. By excision the latter group has one generator for each component of the normalization of $C_0$, represented by the corresponding oriented surface with boundary. All these generators are invariant. Thus $H_1(A,\QQ)^-\to H_1(C,\QQ)^-$ is injective.

The local monodromy fixes each core class. In disjoint neighbourhoods of the nodes the local equations are $xy=t_\alpha$ with $t_\alpha$ holomorphic on the base. The monodromy of a loop is a product of twists about the cores with exponents the winding numbers of $t_\alpha$. The two exponents in an exchanged pair agree because $\tau$ identifies the local smoothings. For $x\in\Gamma$ the Picard--Lefschetz contributions of such a pair are proportional to $(x,\delta_i)a_i$, and those at a fixed node to $(x,\delta'_j)\delta'_j$. This argument does not require the smoothing parameters to be independent.

Let $e_\alpha\in\Lambda$ be the primitive moving periods on these lines. If the divisorial degenerations of $f$ are generically nodal, independence and Lemma~\ref{geo:joint} give, for each nonempty index set $I$,
\[
 \frac12\sum_{\alpha\in I}e_\alpha\notin\Lambda .
\] To test this condition, take a union of the cut components. Orient the crossing circles by its boundary and let $I$ index the exchanged pairs crossing the cut. The boundary relation gives
\[
 \sum_{i\in I}(\delta_i+\tau\delta_i)=0,\qquad
 \frac12\sum_{i\in I}a_i=\sum_{i\in I}\delta_i\in\Gamma .
\]
In the applications we determine whether this class, possibly modified by contact circles, belongs to the given sublattice $\Lambda$.

\section{Repeated factors of type A and signed triples}\label{sec:all-Ablocks}

We determine the possible systems of blocks of type $A$ by comparing the monodromy of the labels with that of linear sections of a surface.

Assume $n\ge4$, with the hypotheses of the rank-one incidence construction of Section~\ref{sec:all-groups}. Write $W=\bigoplus_{i=1}^s W_i$ for the transitive family of standard $A_{p-1}$ blocks, each of dimension $p-1\ge2$, with or without simultaneous sign on a block. We use the $p$ weights $f_i=e_i-p^{-1}\sum_j e_j$ in each block, adjoining their negatives in the presence of diagram monodromy. Assume their individual evaluations have rank one. Assume for each block that a subgroup of monodromy acts primitively on its $p$ weights and identically on the other blocks. This was proved for the tangent systems with $p=3$ or $p\ge5$ in \hyperref[sec:all-groups]{the calculation with roots}. The factor $A_3=D_3$ can be handled by its signed axes, independently of this hypothesis. We call the point of the dual projective space determined by the distinguished hyperplane of a label its position. Opposite labels have the same position, since inversion preserves the kernel of the evaluation differential.

\subsection{The distinct-position possibility}\label{sec:all-Ablocks-sub1}
Equality of distinguished hyperplanes at the geometric generic point defines an invariant equivalence relation on unoriented labels. By primitivity and transitivity on blocks, its restriction to every block is the same, either equality or the universal relation.
\begin{lemma}\label{lem:distinct-positions}
If the $p$ positions in one block are distinct, then $s=1$ and the action is the ordinary permutation action.
\end{lemma}
\begin{proof}
Two positions in different blocks cannot be equivalent, since applying a permutation supported in the first block would then identify distinct positions within it. Thus the unoriented labels are in bijection with the general codimension-two linear section of the distinguished surface $U$. Such sections have full symmetric monodromy. To check this, intersect first with a generic hyperplane to obtain an integral curve and then take general hyperplanes on the curve. In characteristic zero the hyperplane-section monodromy on distinct points of an integral curve of degree at least two is the symmetric group, also seen from two-transitivity by ordered-pair incidence and a simple tangency. This action is primitive, so $s=1$.

There is no nontrivial simultaneous diagram character in this distinct-position case. It would be a character on the general-line open of the Grassmannian. A divisorial failure of transversality for the label incidence occurs at simple tangency to the smooth locus, or when the codimension-two space passes through a general point $z$ of a curve stratum of $U$, including any branching of the normalized signed cover. Isolated points and less general incidences have codimension at least two. At a simple tangency the residual $p-2\ge1$ positions are unramified. For a curve stratum there is again a residual transverse position over the good locus. Indeed projection of $U$ from $z$ has two-dimensional image, since otherwise $z$ is a cone vertex, and an integral surface of degree greater than one cannot have a curve of vertices. A general codimension-two section through $z$ has residual good points by this projection. A meridian therefore fixes at least one oriented label, making the simultaneous sign trivial. The same is true at any additional divisor with generically transverse incidence, by unramifiedness there. Normal generation by meridians and simple connectivity of the Grassmannian exclude the character. \end{proof}

\subsection{Coalesced blocks}\label{sec:all-Ablocks-sub2}
Suppose all $p$ weights of one block have the same position. Let $U$ be the surface of positions, $\delta=\deg U$ and $R=s(p-1)/\delta$ the rank of the direct sum of the blocks over a general point of $U$. Every such point carries at least one whole block. The image is nondegenerate by maximal variation, since otherwise the hyperplane curves and their associated isogeny classes depend on fewer parameters. Thus $\delta\ge n-1$. We obtain a local system $\mathcal V$ of finite monodromy and rank $R\ge2$ on a dense smooth open in $U$, taking zero sum on each $p$-tuple and odd part under the sign if applicable. The same construction works when a position carries more general whole blocks spanned by its labels. One embeds their coefficient space in functions on those labels by the invariant pairing. On the incidence of a chosen position and a general linear section, the labels there are pulled back from the surface cover. Hence loops acting trivially on its labels act trivially on the coefficient space, because these labels span. The projection of this incidence to a dense open of $U$ surjects on fundamental groups, by the connected open Grassmannian fibres. This descends the coefficient space to $U$. The system is absolutely simple, since a proper complex subsystem would induce one of $W$ on linear sections. In particular the argument in this subsection applies to a surface whose positions carry any direct sum of label spaces as above. The rank bound at a point below works also for $n=3$. In the cone calculation the inequality $\delta\ge3$ will use $n\ge4$.

Let $q=\dim_{\CC}\mathrm{IH}^{1,0}(U,\mathcal V)$, the dimension of the corresponding summand of holomorphic one-forms on a resolution of the surface cover. For a generic hyperplane curve the holomorphic one-form dimension of its coefficient summand is $n+q$, and its only varying first-cohomology system is $V$. In detail, the incidence of the label curve and directions in its hyperplanes is a projective bundle over the curve, finite over the star by nondegeneracy of the curve. Its direct image with the coefficient projector gives the middle extension of $W$, since a finite projection is small. The coefficient projector can be applied on smooth models by passing first to a common smooth equivariant resolution of a Galois cover and using invariants. Thus the first cohomology in question is $\mathrm{IH}^1(P_b,W)$. The double transform gives at most one varying summand, realized by the actual evaluation. The invariant cycles come from the label surface, since the family of its hyperplane curves is a projective bundle over the surface. Restriction of one-forms is injective by positivity against the big base-point-free hyperplane class. These assertions are compatible with the projector by applying the general-section calculation upstairs on the common cover. The holomorphic two-form of the evaluated incidence belongs to the coefficient summand, by additivity of evaluation and of the symplectic form in cotangent coordinates.

For $z\in U$, define the normal Morse rank to be the dimension of the vanishing cycles at $z$ of $IC_U(\mathcal V)[2]$ for a general local linear function, with the intersection complex normalized in degree zero on the smooth open.
\begin{lemma}\label{lem:morse-position}
The normal Morse rank at every point of $U$ is at most two.
\end{lemma}
\begin{proof}
Work with the shifted perverse intersection complex on $U$, extended by zero to the ambient space. Its projective Radon transform has exactly one nonconstant simple summand, counted with multiplicity and including all shifts and possible boundary supports. The reverse transform of a nonconstant simple object must contain a nonconstant summand, and the double transform is the shifted original plus constants by the point--hyperplane--point calculation of Subsection~\ref{sec:radon-sub2}. Thus the unique nonconstant summand comes from the varying curve system $V$, in unshifted cohomological degree one. At a general hyperplane through the chosen point, take a disc transverse to the hyperplane of such sections. The local middle extension on this disc has stalk the meridian invariants in that same degree, or the whole system if smooth. The constant summands have unchanged Euler characteristic. The difference of the Euler characteristics of the special and general hyperplane sections with intersection coefficients is therefore the moving rank on $V$, at most two. The special hyperplane is transverse away from the chosen point to any fixed adapted stratification by Bertini. In a transverse pencil the Euler difference is localized there by proper base change for vanishing cycles, and is exactly the normal Morse rank for a generic linear form.
\end{proof}

\begin{lemma}\label{lem:coefficient-cone}
If $R\ge2$, then $U$ is a cone.
\end{lemma}
\begin{proof}
A cycle of length $a\ge2$ on distinct positions of $U$ has moving rank at least $(a-1)R$ on $W$. If this number is two, equality of the moving rank to two requires two positions and $R=2$, with inverse maps between the two summands, hence two eigenvalues minus one. Neither this nor moving rank greater than two is possible at a nonlinear tangency, by the tangency-arc calculation. Suppose $U$ is nondevelopable. Its dual $U^\vee\subset B$ is a nonlinear hypersurface. For a general line $\ell$ tangent to $U^\vee$ at $b$, biduality \cite[Theorem~1.7(b)]{Tev03} gives $z\in U_{\rm sm}$ satisfying
\displaybox{\ell\subset T_bU^\vee=z^\perp,\qquad T_zU\subset b^\perp.}
Thus $z\in\ell^\perp$ and $U\cap\ell^\perp$ is nontransverse at $z$. The position incidence over $U_{\rm sm}$ is smooth. Its proper closure is irreducible and generically finite over the Grassmannian, hence finite at the generic point of this divisor. Its projection has nontrivial differential kernel there, so inertia cycles distinct positions. In a general primal plane the tangent lines to $U^\vee$ form a nonlinear curve in the dual plane. The corresponding ramification cannot come from the lines through finitely many points of the plane. Hence it is a nonlinear tangency of the original discriminant, a contradiction.

A developable surface which is not a cone is generically the union of tangent lines to a nonlinear focal curve. In fact the tangent plane is constant along the general ruling. Differentiation of the line family gives a rank-one map from the two-dimensional ruling space of vectors to its quotient in the ambient vector space. Its kernel gives the focal point and its derivative lies on the ruling. A constant focal point gives a cone and a linear moving focal curve cannot yield a surface of distinct rulings.

At a general focal point the ruled parametrization has differential of rank one and is finite there, since a positive-dimensional fibre would give a cone. A general codimension-two linear section through that point has ramification index at least two on this parametrization. For example, the map from the incidence of a point of the ruling surface and a linear space through it to the Grassmannian has deficient differential there. This locus maps onto the prime of linear spaces meeting the nonlinear focal curve, so at its generic point the finite map ramifies. The ruling parametrization is generically one-to-one, since the general Gauss fibre is a linear space. Thus the sheets permuted by inertia give distinct positions on $U$. This prime is a nonlinear tangency divisor by biduality. Indeed on a general primal plane its section is the nonlinear dual of a discriminant curve, whereas lines through a codimension-two bad point give only straight lines. Thus the same interchange obstruction applies. We conclude that $U$ is a cone.
\end{proof}

\subsection{The cone bound}\label{sec:all-Ablocks-sub3}
Let $g$ be the genus of the normalization of a general hyperplane section of the cone. Use the ruled resolution with negative section $E$, fibre $F$ and hyperplane pullback $H$. Thus $E^2=-\delta$, $H\equiv E+\delta F$. Let $r_0$ be the dimension of invariant coefficients around $E$.
\begin{lemma}\label{lem:cubic-position}
If $R\ge2$, then
\displaybox{n=4,\qquad \delta=3,\qquad g=0,\qquad R=2,\qquad r_0=q=0.}
The inertia $T_E$ about $E$ has order three.
\end{lemma}
\begin{proof}
The normal Morse rank at the vertex is at least
$(\delta-1)r_0+(\delta+2g-2)(R-r_0)$.
At the exceptional points $x$ of the stratification on $E$ write $\chi_x$ for the stalk Euler characteristic of the unshifted coefficient intersection complex and $b_x$ for the sum of other conductors times intersection numbers with $E$. The shifted vanishing cycles of a local equation of $E$ form a perverse sheaf on $E$ of generic rank $R-r_0$. Their stalk Euler characteristic satisfies $\chi_x-(R-b_x)\ge -(R-r_0)$, since for a perverse sheaf on a curve the degree $-1$ stalk injects into the local invariant part of its generic fibre. The sign follows from the triangle of restriction, nearby cycles and vanishing cycles, with the last term shifted by $-1$. Thus $\chi_x-r_0+b_x\ge0$. The nearby affine hyperplane is a graph over the base minus $\delta$ disks with Euler characteristic $R(2-2g-\delta)-\sum b_x$. The vertex stalk Euler characteristic after semismall contraction is $r_0(2-2g)+\sum(\chi_x-r_0)-h$ with $0\le h\le r_0$ by the degree-two cohomology on $E$. Indeed the ruled resolution has finite fibres away from the vertex, and its only possible additional perverse summand under pushforward is a skyscraper at the vertex. In unshifted degrees this accounts for $h$ in degree two. On the smooth ruled surface the degree-one sheaf of the unshifted middle extension is supported at finitely many points, by the local description across a smooth divisor, and higher sheaves vanish. Thus degree two on $E$ is a quotient of the degree-two cohomology of its degree-zero sheaf. The latter has dimension at most $r_0$ by restriction to the punctured curve and compactly supported duality. Subtracting the first Euler characteristic from the second gives the displayed bound plus $(r_0-h)+\sum_x(\chi_x-r_0+b_x)$, a nonnegative correction. By Lemma~\ref{lem:morse-position} this bound is at most two.

Since $\delta\ge n-1\ge3$ and $R\ge2$, the only possibility is $n=4,\delta=3,g=0,R=2,r_0=0$. Let $B_j$ be the horizontal branch curves other than $E$, and $r_j$ their local moving ranks. Put $L_0=\sum_j r_j(F\cdot B_j)$. The hyperplane curve is rational downstairs, with total conductor $12+2q$. Let $F^\circ\subset F$ be the complement of the branch points on a general ruling. Since $F$ meets $E$ transversely, $H^0(F^\circ,\mathcal V)\subseteq\ker(T_E-1)=0$ by $r_0=0$, where $T_E$ is the local monodromy along $E$. The $q$ fixed holomorphic differentials restrict injectively to the ruling cover, since a form with zero restriction is horizontal and, by closedness, would have invariant coefficients along the punctured ruling. The contraction of the nonzero surface two-form with motion of the ruling gives another nonzero differential orthogonal to these, by fibre integration of the product of the two-form with a conjugate one-form to the rational base. Indeed on a smooth proper model the pushforward of this closed form is a closed current of type $(1,0)$ on $\PP^1$, hence a holomorphic one-form and zero. On smooth fibres its coefficient is the asserted pairing. For the coefficient summand one uses the invariant positive inner product on the finite representation. By duality $\mathrm{IH}^2(F,\mathcal V)=0$. Since $E$ contributes $R-r_0=2$, the Euler characteristic formula gives $2+L_0-2R=\dim\mathrm{IH}^1(F,\mathcal V)\ge2q+2$. Since $H=E+3F$ numerically and $E B_j\ge0$, we obtain $4+2q\le L_0$, $3L_0\le12+2q$.
It follows that $q=0$ and $L_0=4$, with no vertical ramification and all horizontal branch curves disjoint from $E$. Its punctured tubular neighbourhood is homotopy equivalent to the circle bundle of degree $-3$ over $\PP^1$. Thus $T_E^3=1$, and $r_0=0$ forces the inertia to have order three.
\end{proof}

By Lemma~\ref{lem:cubic-position}, in type $A$ the equalities $R=2$ and $\delta=3$ together with $p\ge3$ give $p=3$ and $s=\delta=3$. Each position carries exactly one block.
For ordinary labels the entire first cohomology on the triple cover of a general hyperplane curve is the standard summand, since the curve downstairs is rational. It has genus four. Denote by $L$ the pullback of $H$ to a smooth model $S$ of this triple cover, and by $C\in |L|$ the pullback of a general hyperplane. Then $L^2=3\delta=9$ and $K_SL=2g(C)-2-L^2=-3$, contradicting nefness of $L$ and $H^0(S,K_S)\ne0$. This excludes coalesced ordinary blocks. For diagrams, the remaining case is the signed triples on the cubic cone.

\section{The signed triples on the cubic cone}\label{sec:all-Atriples}

We exclude the remaining signed action of Subsection~\ref{sec:all-Ablocks-sub3}. The base is $\PP^4$. There are three rank-two blocks over the three positions of a general codimension-two section of the cubic cone $U$. The ruled resolution is $Y=\mathbb F_3$, with negative section $E$, ruling $F$ and $H=E+3F$. There is one triple of unoriented labels over each general point of $U$. The diagram labels are the two opposite triples. The finite local system $\mathcal V$ on $U$ is the standard representation of $S_3$ tensored by a sign, and the six-sheeted cover of $U$ is its signed-label cover.

\subsection{Characters and degrees}\label{subsec:72-1}
\begin{lemma}\label{lem:diagram-group}
The image of the monodromy representation of $\mathcal V$ is $S_3\times\{\pm1\}$.
\end{lemma}
\begin{proof}
Absolute simplicity of the local system excludes an abelian image and the projection to $S_3$ must be onto. If the group is the graph of the trivial character we are in the ordinary case. Suppose the group is the graph of the permutation sign. Put $v_1=f_2-f_3,\ v_2=f_3-f_1,\ v_3=f_1-f_2$. Then $(\sigma,\operatorname{sgn}\sigma)v_i=v_{\sigma(i)}$. Transporting this triple to each of the other blocks is independent of the transport as an unordered set, since every return preserves the triple. After clearing denominators the evaluations of the $v_i$ are differences of the original evaluations. They are constant on the same fibres of the projective bundle of directions and are nonconstant on the star by Lemma~\ref{lem:star-trace}. They therefore have rank one and the same positions. This gives an ordinary triple, excluded by Subsection~\ref{sec:all-Ablocks-sub3}.
\end{proof}

Each horizontal branch curve is disjoint from $E$ and is linearly equivalent to an integer multiple of $H$. There is no vertical ramification. Each horizontal branch curve is nonlinear in the cone embedding, since its degree is a positive multiple of $H^2=3$. Its incident-line divisor therefore gives a nonlinear tangency by biduality. In particular the central minus identity cannot occur. Let $a,b,c_0,d_0$ be the sums of the $H$-multipliers for positive transpositions, negative transpositions, positive three-cycles and negative three-cycles, respectively. The conductor identity on the ruling is
$a+b+2c_0+2d_0=4$.
By Lemma~\ref{lem:diagram-group}, the diagram character and its product with the permutation sign both give nontrivial double covers. They are unramified over $E$ since its inertia is an order-three element. Their horizontal degrees $b+d_0$ and $a+d_0$ are positive even numbers, by restriction to a ruling, the absence of vertical ramification and simple connectivity of $Y$. Thus $c_0=0$, $b+d_0=a+d_0=2$.
There is a transposition, since otherwise every divisorial inertia on the simply connected ruled surface would project to the alternating subgroup, contrary to surjectivity onto $S_3$. In particular both positive and negative transpositions occur. The unsigned triple cover over the normalized general hyperplane is connected, as is the signed one. For this, restrict the connected Galois cover by the general hyperplane system, using Bertini irreducibility on that surface. The ruling group contains an order-three element from $E$ and both signs of transpositions. Thus its image on the block is again $S_3\times\{\pm1\}$. The order-three subgroup acts transitively on the three unsigned labels over a position.

On the general hyperplane the downstairs curve is rational. The unsigned cubic curve $C_3$ has genus four by Riemann--Hurwitz since the total conductor of the cubic sheets is $3(a+b+2d_0)=12$. Each of the two character doubles $C_2$ has genus two by its six branch points. The sixfold label curve $C$ is the normalization of the fibre product of the cubic and the diagram double. Its first cohomology is the sum of that of the cubic, that of the double and the standard signed summand of holomorphic dimension four. This follows from the permutation modules, or from the finite pushforward and invariants on the punctured rational base. Thus $g(C)=10$. The other choice of diagram sign gives the same dimensions. In fact tensoring the standard representation of $S_3$ by its permutation sign gives an isomorphic representation, as the difference labels $v_i$ above show. This also identifies the two rational varying summands, while their integral polarizations must be checked on their respective curves.

\subsection{The two degree-nine polarizations}\label{subsec:72-2}
Write $K$ for the kernel of the primitive fibre polarization, $G$ for its fixed subgroup, $k=|G|$, $d=\sqrt{|K|}$. The positive and negative reflections give two orbits of root lines in the $A_2$ plane. Their relative squared lengths for the integral tangent arcs are three to one. Indeed their angle has cosine of absolute value $\sqrt3/2$ when nonorthogonal, and the Cartan integers obtained from norm and divisibility have product three. The three-cycle conjugates ensure a nonorthogonal pair. In the notation of the mixed-weight splitting the weights are $y$ and $3y$, and $L=W_{\ZZ}\perp T$, $W_{\ZZ}\simeq -y A_2^{\,3}$.
This is the mixed-weight splitting of Subsection~\ref{sec:parabolic-sub5}. Indeed the short roots and their rotations generate each $y A_2$, and the short-root pairings put the projection of $L$ in its weight lattice with the same scaling. Pairing with the long roots in multiples of $3y$ cuts the projection back to the root lattice. We take the label coordinates so the positive reflections are short, swapping the two possible triples if necessary. The long roots divided by $3y$ are then the signed coordinate weights. They belong to the dual parabolic lattice, have square $2/(3y)$, and all eighteen labels have orbit coefficient $2/y$.

\begin{lemma}\label{lem:degree-nine}
Let $\Theta$ be the principal polarization of $J(C)$. For either diagram sign, let $P\subset J(C)$ be the abelian subvariety corresponding to the signed standard summand of $H^1(C,\QQ)$. Then $\lambda_P=\tfrac12\Theta|_P$ is an integral polarization of degree $\int_P\lambda_P^4/4!=9$.
\end{lemma}
\begin{proof} By Riemann--Hurwitz, the ramification divisors of $C\to C_3$ and $C\to C_2$ have degrees $18-2\cdot6=6$ and $18-3\cdot2=12$, respectively. Pullback of a Jacobian by a ramified cover of prime degree is injective because a nonzero point killed by pullback would give an étale cyclic factor of the same prime degree, using the norm and the cyclic cover of a torsion line bundle. In the unimodular Jacobian the orthogonal complement of the cubic pullback is the Prym of the double cover, of dimension six. It has degree $2^4$ and elementary divisors $(1,1,2,2,2,2)$, by equality of the discriminant groups of two primitive orthogonal complements. The pullback from $J(C_2)$ lies in the Prym since the covering involution acts as $-1$ on $H^1(C_2)$. It carries three times the principal form, so it splits off unimodularly at two. Its orthogonal complement is $P$. Consequently the restriction to $P$ is divisible by two on its full lattice. At every odd prime the Prym is unimodular, so $P$ has odd degree part $3^2$ from the double-curve pullback. Thus $\deg_{\rm pol}(\Theta|_P)=2^4\cdot3^2$. Its divisibility by two gives an integral positive Riemann form $\lambda_P=\Theta|_P/2$ of degree $3^2$, as claimed.
\end{proof}

\begin{lemma}\label{lem:cubic-polarization}
We have $y=1$ and $9\mid d\mid9k$.
\end{lemma}
\begin{proof}
The first label orbit gives an isogeny from the abelian fibre $A$ to $P$, pulling the restricted theta form back to $(2/y)\lambda$, by the orbit pairing. Its image is in $P$ by oddness and the zero sums. Hence $\lambda/y$ is integral and $y=1$ by primitivity. The induced map identifies $\Lambda$ with a sublattice of the $P$-lattice equipped with the half form. In particular $9\mid d$.

The orbit of all eighteen short roots now has coefficient six and corresponds to the other diagram character. Its sections lift to $A/G$. Indeed the corresponding primal classes are integral, so the lifting construction of Section~\ref{sec:all-ineq}, before \eqref{eq:all-ineq-10}, applies. Their evaluations factor through the corresponding hyperplane curve, since a finite-isogeny lift of a map constant on a connected rational ruling is constant there as well. The induced map from $(A/G)^\vee$ to the other $P$ pulls its half form back to $3\lambda^{-1}$ on $H^1(A/G,\ZZ)$, by the same pairing calculation over the rationals. That lattice has index $k$ in $H^1(A,\ZZ)$, so the degree is $3^4 k/d$. The polarization on the second target has degree nine by Lemma~\ref{lem:degree-nine}. Comparing polarization degrees under the two isogenies gives
\displaybox{9\mid d,\qquad d\mid 9k.}
\end{proof}

\subsection{The equation determined by a genus-two pencil}
Let $S$ be a resolution of the first signed-label surface and let $L$ be the hyperplane pullback from $U$. We have $L^2=18$ and $K_S L=2g(C)-2-18=0$. The evaluation two-form is nonzero. Write $M$ for the minimal model and $L_M$ for the image of $L$. Both $L_M$ and $K_M$ are nef. If $m_i\ge0$ are the successive base multiplicities, then $0=K_SL=K_ML_M+\sum_i m_i$. Thus $L$ descends to $M$, and $K_M\equiv0$ by the Hodge index theorem since $L_M^2>0$. Thus $M$ is K3 or abelian. The Stein factor of the morphism to $U$ is the normalized label surface. Its singularities, if any, are rational double points. Indeed on a K3 surface the contracted null curves are the negative-definite configurations of smooth rational curves of square minus two, and an abelian surface contracts none under a big nef class.

Over the vertex the normalization has precisely two smooth points $p_+,p_-$. Indeed the cone near the vertex is the scalar order-three quotient of a smooth two-dimensional germ. No other branch meets a punctured neighbourhood of the vertex, and the meridian acts by two disjoint three-cycles, one in each signed triple. Each local cover is therefore the smooth uniformizing cover. The minimal model is unchanged at these points. A general ruling of the cone pulls back to a curve of a pencil $|F_0|_{\rm pencil}$ with those two simple base points, by the local uniformizing coordinates. No fixed curve lies above the vertex. The general member is connected by Subsection~\ref{subsec:72-1} and smooth by Bertini and the simple local equations at the base points. For a general hyperplane through the vertex, the section of the cone is a union of three rulings and misses the finitely many images of the remaining exceptional curves. Hence $L=3F_0$, $F_0^2=2$. An abelian surface would give only one section of this ample class. We obtain a K3 surface. Since $|F_0|$ has no fixed curve and $F_0^2=2$, Saint-Donat's theorem \cite{SD74} identifies the associated morphism with the resolution of a double plane branched along a sextic.

Use coordinates $[x:u:v]$ on this plane with the pencil given by the lines through $[1:0:0]$. Write $j$ for the hyperelliptic deck involution and $\tau$ for diagram sign reversal. The latter is regular on the smooth minimal K3, by minimality. The two points over the pencil base point are distinct and interchanged by $j$ and by $\tau$. The quotient of a general pencil member by $\tau$ has genus one because its cubic map to the ruling has conductor four away from the vertex and two at the vertex. Thus $\tau\ne j$. Its induced projective involution on the plane fixes each line of the pencil and can be written $x\mapsto-x$. In the double-plane model $y^2=f_6(x,u,v)$ we can take the coefficient of $x^6$ to be one since the pencil centre lies outside the branch curve. The sextic is even in $x$ and $\tau$ fixes $y$ because interchange of the two points over the centre gives this sign in weights $(1,1,1,3)$.

The hyperplane subsystem contains the four binary cubics in $u,v$, by the rulings. Its fifth coordinate $s$ is $\tau$-invariant. On a fixed general pencil member the degree-six map to the ruling factors through the genus-zero diagram double of the ruling, via a degree-three map totally ramified at the two marked points. They have distinct images there. Choose its rational coordinate $h$ with divisor $3p_+-3p_-$ on the genus-two curve. For constants $c_1,c_2\ne0$ one has $j^*h=c_1/h$ and $\tau^*h=c_2/h$. These constants are opposite because the commuting involutions give ratio of order dividing two, and equality would make the degree-three map invariant by the nontrivial involution $j\tau$. On the ruling the affine coordinate $s$ has a simple pole at the vertex, so its pullback to the double is a linear combination of $h,1/h,1$. The two poles are simple there, since the diagram double is unramified over the vertex and separates the two points over it. Invariance gives $s=A(h+c_2/h)+B$, with $A\ne0$. Consequently $s-B$ is $j$-odd. The global decomposition
$H^0(3F_0)=H^0(\PP^2,\cO(3))\oplus\CC y$
now shows that $s$ is a nonzero multiple of $y$ plus a binary cubic, since its $j$-even part is constant in the affine $x$-coordinate on each general pencil member. Change $s$ by this binary cubic and rescale it.

The complementary function $h-c_2/h$ is $j$-even and $\tau$-odd. It is a cubic odd polynomial in the affine $x$-coordinate, by its poles. Its square differs from the square of $h+c_2/h$ by a constant. Comparing coefficients on general pencil members, then comparing the globally normalized coefficients of $x^6,x^4$, yields the model
\begin{equation}\label{eq:all-Atriples-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle y^2=x^2(x^2+a_2(u,v))^2+c_6(u,v),\qquad y=s_3(u,v).$}
\end{equation}
Here $s_3$ ranges over binary cubics on the complement of the hyperplane of sections through the vertex. The cone coordinates are the four binary cubics and $y$. Put
\displaybox{a=a_2,\qquad c=c_6,\qquad e=c-4a^3/27 .}
Neither $c$ nor $e$ vanishes identically, since otherwise the branch sextic would be nonreduced. Also $a\not\equiv0$, since the unsigned triple $X=x^2$ over the cone would be cyclic. In these coordinates the diagram double has equation $z^2=y^2-c$ with $z=x(x^2+a)$. The other branch curve is $y^2=e$, from $x^2=-a/3$. Over a generic point of the former the diagram sign flips and the transposition is negative, while the latter has a positive transposition. Since $e-c=-4a^3/27\ne0$, the two curves have no common component. The two generic inertia types just computed exclude horizontal negative three-cycles.

\subsection{Shared roots and divisorial degenerations}
A shared root of $c$ and $e$ is a zero of $a$, and both sextics must have a simple root there. To see this, use a parameter $t$ with the root at zero. If $c$ has order at least three, the surface in \eqref{eq:all-Atriples-2} has a noncanonical singularity at $x=t=y=0$. To see this, use the weighted blowup with weights $(1,2,3)$ on $(x,t,y)$. The weighted multiplicity is six and the discrepancy is $1+2+3-1-6=-1$. The initial form has a smooth generic point with all coordinates nonzero by its $y^2$ and $x^6$ terms. This contradicts the rational double point property.

Suppose $c$ has order two, with coefficient $c_2\ne0$. A general hyperplane through this surface point has affine equation $y=s_3(t)$ with constant term zero and linear coefficient $\gamma$, where $\gamma^2\ne c_2$. Smooth transversely by putting the constant term equal to $u^3$. In the chart $x=uX,t=u^3 T$ the limiting equation is
$X^6+c_2 T^2=(1+\gamma T)^2$.
The smooth completion is a genus-two curve, since completing the square in $T$ gives a square root of a polynomial of degree six with six simple roots. This is a component of the stable reduction. Indeed the indicated chart is obtained by a weighted blowup after base change and is smooth at the generic point of the reduced component. At its generic point $u$ is a local parameter, since the displayed equation is generically smooth and the component has multiplicity one. A further cyclic base change is therefore totally ramified along this component with unchanged residue field. Its strict transform has the same function field on a semistable resolution and cannot be contracted on stabilization, since its genus is two. The deck transformation acts by $X\mapsto\zeta^{-1}X,T\mapsto T$ for $u\mapsto\zeta u$, $\zeta$ a primitive cube root. The differential
$dX/((c_2-\gamma^2)T-\gamma)$
is $\tau$-odd and has character $\zeta^{-1}$. Indeed $\tau$ sends $X$ to $-X$ and fixes $T$. The weight-one graded piece of the limit on a semistable curve is the direct sum of the first cohomologies of the normalized components, equivariantly for the deck group. The displayed differential therefore contributes this character in the odd part. The diagram double has only a node of thickness two here, with unipotent monodromy, so the nontrivial character belongs to the varying standard summand. On a Jacobian the Abel map intertwines the action on one-forms with the action induced by transport of divisors. Hence the comparison is with the same deck generator $u\mapsto\zeta u$ on the good reduction of the abelian family. The only allowed nontrivial character on the moving holomorphic differential is $\zeta$, by Subsection~\ref{sec:heights-sub1}. This is a contradiction. At any shared root, therefore, the two sextics have order one.

On the affine parameter space the possible singularities of the plane sextic \eqref{eq:all-Atriples-2} are detected by
\displaybox{\partial_x\big(x^2(x^2+a)^2\big)=2x(x^2+a)(3x^2+a).}
They occur at a multiple zero of $s_3^2-c$ or $s_3^2-e$. A prescribed direction away from the zeros of the respective sextic requires its value and first derivative to be prescribed on one of the two smooth sheets. This gives the ordinary tangency divisors. At a simple root of the respective sextic the zero cannot be multiple. At a root of multiplicity $m\ge2$ there is precisely the hyperplane $s_3(t_0)=0$. It is disjoint generically from the other branch degenerations by the preceding paragraph. The corresponding binary polynomial has one double root and four simple roots at a general member. A second collision would impose an additional condition, since for $t_1\ne t_2$ restriction $H^0(\PP^1,\cO(3))\to H^0(2t_1+2t_2,\cO(3))$ is an isomorphism. The generic tangency is ordinary by the independent second jet in one direction. The two nonlinear tangency families are distinct by biduality.

Let $\mathcal L$ and $\mathcal J$ denote the lists of multiplicities greater than one in $e$ and $c$, respectively. Each is obtained by deleting ones from a partition of six. The sums of the degrees of the positive and negative tangency divisors are respectively
\displaybox{14-\sum\mathcal L,\qquad 14-\sum\mathcal J.}
Indeed in homogeneous parameters $[v:s_3]$ the discriminant of $s_3^2-v^2 c$ has degree twenty. At $v=0$ each of the three simple roots of the cubic splits to order one, so the order there is six. A multiple zero of $c$ of order $m$ contributes $m$ along the associated hyperplane. Locally the polynomial has the form $(s_3(0)+\gamma t+\cdots)^2-t^m\cdot\mathrm{unit}$, with $\gamma$ generic. At its critical point the critical value has order $m$ in the constant term, either by completing the square for $m=2$ or by using the simple zero of the linear factor as centre for $m>2$. This proves both the contribution and nodal thickness $m$. The remaining discriminant has order one at each general smooth tangency. The same argument applies to $e$.

At a general member of any indicated divisor the curve is integral. Its diagram double $z^2=s_3^2-c$ has smooth normalization of genus two or one, according as there is no double root or one double root. The triple equation $x(x^2+a)=z$ would give a section if it were reducible over that curve. Such a root would be a global section of the pullback of $\cO_{\PP^1}(1)$ on the normalization, by the monic equation and normality. That line bundle has exactly two sections in both genera, by Riemann--Roch in genus one and the double cover in genus two. A root would therefore come from the base, which is impossible since $z$ is odd under the double involution. This proves integrality. Cutting the nearby smooth curve along the nodal circles leaves a connected surface, since the central normalization is connected. For each circle, a path between its two boundary copies then closes to a dual loop disjoint from the other circles. The nodal cycles are therefore independent.

At an $e$-degeneration there are two exchanged nodes, with cycles $\delta_1,\delta_2$ labelled so that $\tau\delta_1=\delta_2$. Put $v=\delta_1-\delta_2$. At a $c$-degeneration there are three nodes. Orient their cycles $\delta_0,\delta_1,\delta_2$ by the same cycle on the diagram double, so $\tau\delta_0=-\delta_0$ and $\tau\delta_1=-\delta_2$. Put $v=\delta_1+\delta_2-2\delta_0$. These descriptions follow by the implicit function theorem at the distinct roots of $x(x^2+a)=0$ in the latter case and at the two simple ramification points over $x^2=-a/3$ in the former. The vectors are in the standard signed rational space because they are anti-invariant and orthogonal to the pullback of the diagram double. In the first case the nodes map to regular points of the double, and in the second the pullback of the pinching cycle is the sum of the three cycles. All nodes in the group have the same thickness $m$, where $m=1$ at smooth tangencies.

Put $g_0=1$ for a degeneration of $e$ and $g_0=3$ for a degeneration of $c$. On the signed standard lattice the Picard--Lefschetz formula gives, up to orientation,
\displaybox{(T-1)x=m\,\frac{\lambda_P(x,v)}{g_0}v.}

Indeed $2\lambda_P$ is the ambient intersection pairing. The intersections with the two exchanged cycles are opposite at $e$. At $c$ the two exchanged intersections are equal and that with the third is minus twice either of them. In both cases $\lambda_P(x,v)/g_0$ is an actual integral intersection with one of the node cycles. Consequently on the original lattice $\Lambda$ its values generate $b\ZZ$ for some positive integer $b$. The moving image is generated by $mbv$. Since $\lambda_P$ restricts to $\lambda$ on $\Lambda$ by the proof of Lemma~\ref{lem:cubic-polarization}, its divisibility there is $mb\cdot g_0b=mg_0 b^2$, the asserted weight. At the nonlinear tangencies the weights have already been proved to be one and three, so $b=1$ there.

At the remaining hyperplane, sections through the cone vertex, the moving rank is two with order three. The local cone is the scalar $\mu_3$ quotient, and a nearby hyperplane pulls back to the Milnor fibre of a binary cubic with three distinct factors. The two nontrivial characters of the scalar group each occur once on its first homology, since the Milnor number is four and the invariant rank is two, from the quotient sphere minus three points. Local monodromy of a transverse pencil acts by the same scalar group. Local transfer identifies cohomology with coefficients in $\mathcal V$ with the invariants of the tensor product of the dual of this homology with $\mathcal V$. Each nontrivial character occurs once in $\mathcal V$, because it is rational of rank two with no inertia invariants. Thus exactly the two nontrivial characters contribute, once each. Equivalently apply the local Morse computation on the cone with these two characters, with no constant summand carrying nontrivial local monodromy. The only allowed weights are $z,3z$ for a positive integer $z$.

In particular the complete multiset consists of
\begin{equation}\label{eq:all-Atriples-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \underbrace{1,\ldots,1}_{14-\sum\mathcal L},\quad
 \underbrace{3,\ldots,3}_{14-\sum\mathcal J},\quad
 \{m b_m^2:m\in\mathcal L\},\quad
 \{3m b_m^2:m\in\mathcal J\},\quad z,3z.$}
\end{equation}
The multipliers are independent for repeated entries. There are no other divisorial meridians because the curves are smooth on the remaining open and no allowed singular divisor has trivial meridian.

\subsection{Integral indices of the section model}
Use the notation of the section inequalities, with $r=b_2$,
\displaybox{A=\prod_{j=0}^3\frac{r+j}{r+2j},\qquad
 12h=\sum w_i,\qquad 12t=\sum 1/w_i,\qquad x=ht,}
where the $w_i$ are the entries in \eqref{eq:all-Atriples-3}. Since $n=4$ and $w=6$, the equality $w=N-4n-r+2$ gives $N=r+20$. Hence $r=10-\sum_{m\in\mathcal L\sqcup\mathcal J}(m-1)$. We use only $r\ge4$, which follows from $\rho(X)=2$ and $h^{2,0}(X)=1$. The parabolic formulas, including the integral orthogonal splitting in Subsection~\ref{subsec:72-2}, give
\displaybox{k\mid d^2,\qquad w_i\mid d,\qquad w_i\mid d^2/k,\qquad
   \Delta=|\det T|=\frac{k^2\prod w_i}{27d^4}\in\ZZ_{>0}.}
By the section inequalities of Section~\ref{sec:all-ineq}, applied to the $k$ disjoint translates,
\begin{equation}\label{eq:all-Atriples-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle x\le49/4,\quad
 A d t^4\le120,\quad A k h^4\le120d,\qquad
 k\left(\frac{(x-1/4)(x-9/4)}{24}\right)^2\le25.$}
\end{equation}

For the normalized index polynomial $P_X(s)$ one has
\begin{equation}\label{eq:all-Atriples-5}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle P_X(s)=5+\frac{d}{24}\big((s+t)^4-t^4\big)+
             C\big((s+t)^2-t^2\big)$}
\end{equation}
for some $C\in\QQ$, by $P_X(s)=P_X(-2t-s)$ from Section~\ref{sec:all-ineq}.

Use the notation $\theta,b,\ell$ of Section~\ref{sec:notation} and put $\theta_2=(2/b)\theta$. We have $b\mid 2$, $q(\theta_2)=4h$, $q(\theta_2,\ell)=2$ and $q(\ell)=0$. For $i,j\in\ZZ$ the index of $i\theta_2+j\ell$ is integral at
$s=q(i\theta_2+j\ell)/2=2i^2h+2ij$.
In addition, by the integral fixed-part lifting in the parabolic calculation, every $a\in T^\vee$ lifts to an integral vector orthogonal to $\ell$ and $\theta_2$, after subtracting the section degree times $\ell$. Here $T^\vee=H_{\rm fix}$ by the integral orthogonal splitting. We may therefore add $m^2 q(a)/2$ to any of these arguments, by the topological index theorem.

For every prime $p\mid\Delta$ there exists $a\in T^\vee$ such that $s_0=q(a)/2$ has negative $p$-adic valuation. Otherwise polarization would make $T^\vee$ integral at $p$, although its determinant is $\pm1/\Delta$. Multiplying $a$ by a power of $p$, we may assume $v_p(s_0)=-1$ or $-2$.

Put $F(s)=s(s+2t)$. By \eqref{eq:all-Atriples-5},
\[
 P_X(s)-5=F(s)\left(C+\frac{d}{24}\big(F(s)+2t^2\big)\right).
\]
Suppose that $P_X(s)$ and $P_X(s')$ are integral. Take $D>0$ with $u=DF(s)$ and $v=DF(s')$ integral and nonzero. Multiply the two identities by $v/\gcd(u,v)$ and $u/\gcd(u,v)$, respectively, and subtract. We obtain
\begin{equation}\label{eq:cubic-pair}
 \frac{d\,uv(u-v)}{24D^2\gcd(u,v)}\in\ZZ .
\end{equation}
For $F(s)\ne F(s^\prime)$ this is equivalent to the following inequality for every prime $p$
\begin{equation}\label{eq:cubic-val}
 v_p(d/24)+\max\{v_p(F(s)),v_p(F(s'))\}+v_p(F(s)-F(s'))\ge0 .
\end{equation}

\subsection{Exclusion of the signed triples}
\begin{proposition}\label{prop:no-signed-triples}
The signed triple over each of the three positions of the cubic cone cannot occur.
\end{proposition}
\begin{proof}
Set $B=120/A$. By Lemma~\ref{lem:cubic-polarization}, $k=db/9$ for a positive integer $b$. Thus \eqref{eq:all-Atriples-4} gives $h^4\le9B$. Since
\[
 A=\frac{(r+1)(r+3)}{(r+4)(r+6)}\ge\frac7{16},
 \qquad 9B<(85/12)^4,
\]
we have $12h\le84$. In \eqref{eq:all-Atriples-3} the sum before the last two terms is $56$ if all the multipliers are one. Hence
\[
 4z+\sum_{m\in\mathcal L}m(b_m^2-1)
       +\sum_{m\in\mathcal J}3m(b_m^2-1)\le28 .
\]
In particular $1\le z\le7$ and every multiplier is at most three.

Both $\mathcal L$ and $\mathcal J$ range over
\[
 \varnothing,\ (2),\ (3),\ (4),\ (5),\ (6),\
 (2,2),\ (2,3),\ (2,4),\ (3,3),\ (2,2,2).
\]
Keep $r\ge4$. Starting with the ones, threes and the pair $z,3z$ of \eqref{eq:all-Atriples-3}, adjoin the entries of $\mathcal L$ and $3\mathcal J$ successively. For a list $I$ of entries still to be adjoined and remaining allowance $e$, the sets of additional multisets are given by
\[
 \mathcal S(\varnothing,e)=\{\varnothing\},\qquad
 \mathcal S((a,I),e)=
 \bigcup_{\substack{1\le j\le3\\a(j^2-1)\le e}}
 \big\{\{aj^2\}\sqcup V:V\in\mathcal S(I,e-a(j^2-1))\big\},
\]
with initial allowance $28-4z$. Take the union of the resulting multisets, counting coincident multisets once. Each choice of a multiplier occurs in the corresponding summand.

For such a multiset put $L_0=\operatorname{lcm}_i w_i$. Take $D$ to be the least common denominator of $F(2h+2i)$ for $0\le i\le2$, and put $u_i=DF(2h+2i)$. Write $\operatorname{den}$ for the positive denominator in lowest terms. By Lemma~\ref{lem:cubic-polarization} we have $9\mid d$. Combining $L_0\mid d$ with \eqref{eq:cubic-pair}, we obtain the following divisor of $d$
\[
 L_1=\operatorname{lcm}\left(9,L_0,\
 \operatorname{den}\frac{u_i u_j(u_i-u_j)}
 {24D^2\gcd(u_i,u_j)}\ \Big|\ 0\le i<j\le2\right).
\]
Keep $x\le49/4$, $h^4\le9B$ and then $L_1t^4\le B$. For each remaining multiset take
\[
 d=L_1a,\quad 1\le a\le \frac{B}{L_1t^4},\qquad
 1\le b\le\frac{9B}{h^4}.
\]
The conditions on $b$ from divisibility and the last inequality of \eqref{eq:all-Atriples-4} are $b L_0\mid9d$, $k(4x-1)^2(4x-9)^2\le25\cdot384^2$.
Finally $\Delta=b^2\prod_iw_i/(3^7d^2)$ must be integral. The successive sums are
\[
\begin{array}{l|rrrrrrr}
 r&4&5&6&7&8&9&10\\ \hline
 \text{multisets}&385&322&244&146&64&23&7\\
 x\le49/4,\ h^4\le9B&385&269&178&95&42&14&5\\
 L_1t^4\le B&11&2&6&0&2&0&0\\
 \text{choices including }d&15&2&9&0&3&0&0\\
 \text{choices including }b&17&2&13&0&4&0&0\\
 \Delta\in\ZZ&9&2&10&0&3&0&0
\end{array}
\]
Grouping the $9+2+10+3=24$ choices in the last row by $h,t$ gives the following table. The third column lists the possible $d$, the fourth counts the choices with multiplicity, and the last gives a prime dividing $\Delta$ in every case of that row.
\[
\begin{array}{cc|lrr}
 h&t&d&\#&p\\ \hline
 5&3/2&18,36&2&3\\
 6&3/2&36&1&3\\
 5&5/4&36,72&7&3\\
 6&5/4&36,72&3&3\\
 6&9/8&144&2&3\\ \hline
 5&4/3&54&1&2\\
 5&7/6&54&1&2\\
 6&7/6&108&1&2\\ \hline
 16/3&13/12&108&3&3\\
 16/3&7/6&54,108&2&3\\
 19/3&7/6&54&1&3
\end{array}
\]

Take $s_0$ at the indicated prime as above. The allowable arguments include $s_0$, $2h+2j$ and $s_0+2h+2j$ for every integer $j$.
\begin{enumerate}
\item In the first five rows $v_3(d/24)=1$, $t$ is $3$-integral and $v_3(F(s_0))\le-2$. Choose $s'=2h+2j$ avoiding $0,-2t$ modulo three. Then $v_3(F(s'))=0$, contradicting \eqref{eq:cubic-val} with $s=s_0$.
\item In the middle three rows $2t$ is $2$-integral. Thus $v_2(F(s_0))\le-2$. Take $s'=2$, which is allowed since $h$ is integral. The valuation of $F(2)=4(1+t)$ is two for $t=4/3$ and one for $t=7/6$. In both cases $v_2(d/24)+v_2(F(2))\le0$, again a contradiction.
\item In the last three rows $v_3(d/24)=2$. Put $c=6t\bmod3$, so $c\ne0$. The residue $3(2h)$ is nonzero. If $v_3(s_0)=-2$, then $v_3(F(s_0))=-4$, whereas $v_3(F(2h+2j))=-2$ if $6h\equiv c\bmod 3$. If $6h\equiv-c\bmod 3$, choose $j$ with $2h+2j+2t$ a unit, giving valuation $-1$. This contradicts \eqref{eq:cubic-val}.

If $v_3(s_0)=-1$, the residues of $3s$ for $s=s_0,2h,s_0+2h$ include both nonzero residues, since they are two nonzero elements of $\FF_3$ and their sum. The residue $c$ gives $v_3(F(s))=-2$. For the residue $-c$ we can obtain $v_3(F(s'))=-1$. Indeed, if the argument contains $2h$, vary $j$ to make $s'+2t$ a unit. If the argument is $s_0$ alone, replace it by $4s_0$ if necessary. This is allowed by doubling the lattice vector, and the difference $3s_0$ is a unit, so the two sums with $2t$ cannot both vanish modulo three. The left side of \eqref{eq:cubic-val} is now $2-1-2<0$.
\end{enumerate}
This proves the proposition.
\end{proof}

\section{The ordinary permutation representation}\label{sec:all-Acase}

In this section, we determine the generic abelian variety in the ordinary permutation case. We show that the hyperplane system embeds the minimal surface and that the homomorphism to the Jacobian has trivial kernel.

\subsection{The homomorphism to the Jacobian}\label{sec:all-Acase-sub1}
Let $B=\PP^n$, $n\ge4$. Work on the section model of Picard number two, smooth projective irreducible symplectic, equidimensional with integral reduced fibres over the generic points of all base divisors. Write $A$ for its smooth abelian family, $\Lambda=H_1(A_b,\ZZ)$ and $\lambda$ for the primitive monodromy invariant polarization. Use saturation and generation of $(T_i-1)\Lambda$ on a general line, and the list of transverse types $I_1,II,III/2,IV/3$ with the specified action on the elliptic good reduction in the additive cases. Assume that $\mathrm{IH}^1(B,\Lambda_{\QQ})$, in weight-two normalization, has no rational Hodge classes. This follows from Picard number two by the decomposition theorem, since the base and the relatively ample class already account for two independent classes.

Let $S$ be a smooth resolution of the label surface and $H$ the hyperplane system, base point free, giving a birational morphism onto a nondegenerate surface in the dual projective space. Birationality follows whenever the sheet action is primitive and the image degree exceeds one, since otherwise the finite fibres of the surface map partition the labels on a general codimension-two linear section into nontrivial blocks. In particular the natural symmetric action in ordinary type $A$ has this property. Write $C=C_b$ for a general hyperplane curve. The surface and its hyperplane sections satisfy
\displaybox{H^2=w+1,\qquad q=h^{1,0}(S),\qquad g(C)=n+q,
 \qquad H^1(C,\QQ)=H^1(S,\QQ)\oplus V,}
where the varying summand $V$ is the first cohomology of $A$ up to rational isomorphism, compatibly with variation of Hodge structure. Assume that $S$ carries a nonzero two-form $\sigma$ and that contraction with the $n$ variations of the hyperplane equation gives the $n$ varying differentials on $C$. For the integral steps assume a homomorphism over the generic field
\displaybox{\phi:A_b\longrightarrow J(C),\qquad \phi^*\Theta=\lambda}
with image the connected variable part. Here $\Theta$ is the canonical principal polarization on $J(C)$ and equality is taken in the group of homomorphisms $A_b\to A_b^\vee$. It is enough to know that the equality holds with $\lambda/y$ for a positive integer $y$, since primitivity then gives $y=1$. A homomorphism on the geometric generic fibre obtained from a curve evaluation defined up to translation descends when the translation ambiguity is the only ambiguity, because pullback on degree-zero Picard varieties forgets translation, and hence satisfies descent.

We will use in Subsection~\ref{sec:all-Acase-sub3} that an ordinary tangency to the surface has the same weight $y$ as the roots of type $A$. In the ordinary single-block application for $p\ge5$ this follows from Section~\ref{sec:all-groups}. All nonlinear tangent weights equal $y$, and the dual of a nonruled embedded surface is a nonlinear hypersurface. The equality $\phi^*\Theta=\lambda/y$ and primitivity of $\lambda$ then give $y=1$.

In particular a lift obtained only on a fixed very general star is enough if the multiplied label is global and the chosen signed or unsigned label cover itself is global. Suppose the multiplied evaluation is $\nu_{Nm}$. Its morphism from the hyperplane curve gives a homomorphism $\phi_N$ globally over the generic field. A star lift $\nu_m$ on the same label cover is constant on the general rational fibres over the curve since its multiple is constant and multiplication by $N$ is finite. It therefore gives $(\phi_N)_b=N\phi_b$ for very general $b$. Consequently $\phi_N$ kills all of $A[N]$. On a connected common open the restriction $\phi_N|_{A[N]}$ is a homomorphism of finite étale group schemes to $J(C)[N]$, so its vanishing is detected on a single geometric fibre. Factorization through the quotient by $A[N]$ gives the required homomorphism globally, without choosing a global fractional evaluation section.

Consider \hyperref[sec:all-Ablocks]{the distinct-position case}. For $n\ge4$ the trace bound $w\ge n-1$ excludes a single $A_2$, and $A_3$ is taken in the signed-axis calculation. Thus $p=w+1\ge5$. In standard sum-zero coordinates write $m_i=(e_i-\sum_j e_j/p)/\sqrt y$ for the scaled weight labels, using the positive orthonormal convention. All $m_i-m_j$ are integral dual labels by the orbit and divisibility of the generating roots. The quotient of the lattice of weights by the lattice of differences is cyclic of order $p$, with trivial monodromy. At every nonlinear tangent meridian some position is fixed, since the permutation has moving rank at most two, so all quotient classes have fixed representatives. The trivial-action criterion of \hyperref[sec:all-lift]{the lifting calculation} gives lifts on the general star. The incidence over $C$ is a projective bundle, with pullback of the star hyperplane class restricting to degree one on the lines of its projective fibres of dimension $n-2$. Hence its pencil pairing is the curve pairing. The orbit coefficient $p\|m_i\|^2/w=1/y$ gives $\phi_b^*\Theta=\lambda/y$ on the homomorphism induced by pullback to the Jacobian. This verifies the required integral hypothesis by the preceding paragraph. For the cohomological hypothesis the same incidence identifies $H^1(C)$ with $\mathrm{IH}^1(P_b,W)$, since the extra trivial permutation summand has zero first cohomology. The double transform gives the single varying summand and global invariant cycles give $H^1(S)$, as in \hyperref[sec:all-Ablocks]{the incidence calculation}. The two-form and its contraction are supplied by \hyperref[sec:all-groups]{the rank-one construction}.

The determination of the minimal surface in Subsection~\ref{sec:all-Acase-sub2}, up to completeness of the descended system, uses only the rational variation, the nonzero two-form, birationality and the bound on holomorphic two-forms over a pencil. In particular it does not use the integral comparison $\phi^*\Theta=\lambda$. This distinction matters when applying that calculation to a torsor. In dimension $n=3$ the same proof still gives completeness. The assertion of very ampleness on the abelian surface at the end uses $n\ge4$.

\subsection{The smooth minimal surface}\label{sec:all-Acase-sub2}
\begin{proposition}\label{prop:minimal-ordinary}
The system on $S$ descends to the complete system of a big and nef line bundle on its smooth minimal model $M$. Moreover $M$ is a K3 surface or an abelian surface.
\end{proposition}
\begin{proof}
First $p_g(S)=1$. A general hyperplane pencil has smooth total surface obtained by blowing up the distinct base points. The degree-two cohomology is the sum of the degree-one intersection cohomology of the first cohomology of the smooth curves and classes of the section, a fibre and the additional fibre components. This is the decomposition theorem over a curve, with remaining summands of type $(1,1)$. The constant first cohomology has zero degree-one cohomology on the pencil. On the abelian side the smooth inverse image of a general line has $h^{2,0}=1$. To verify this, restrict Matsushita's $R^i f_*\cO=\Omega^i_B$ successively by general hyperplanes, using injectivity of the hyperplane equation on each locally free direct image. On the line $\Omega^1_B=\cO(-2)\oplus \cO(-1)^{n-1}$ after restriction, and the restricted symplectic form is nonzero. Hence the varying pencil intersection cohomology supplies at most one holomorphic two-form. The given form on $S$ supplies one.

Put $D=(\sigma)_0|_C$ and $k=K_S H$. By adjunction $K_C-D=H|_C$ and $h^0(K_C-D)\ge n$. When $k>0$, Clifford gives $n\le g(C)-k/2$, $k\le 2q$.
Equality in the second inequality would make $H|_C$ a multiple of the hyperelliptic pencil, since both $D$ and its complement are nontrivial and the complement has at least three sections. Its subsystems could not be birational. Thus $0<k<2q$ if $k\ne0$. Since $\kappa(S)\ge0$, the Enriques--Kodaira classification and the Bogomolov--Miyaoka--Yau inequality give $0\le\chi(\cO_S)=2-q$.

Let $M$ be the smooth minimal model and $L$ the pushforward of $H$. Resolve the corresponding subsystem on $M$ by successive blowups with multiplicities $m_j\ge0$, allowing irrelevant blowups of multiplicity zero. Then
\displaybox{k=K_M L+\sum m_j,\qquad L^2=H^2+\sum m_j^2,\qquad H^2=2n+2q-2-k.}
The system on $M$ has no fixed curve, so $L$ is big and nef. The canonical class of $M$ is nef.

For $q=0$ we obtain $K_M L=0$, hence $K_M\equiv0$, and all multiplicities vanish. The classification gives a K3 surface. For $q=1$ we have $k\le1$. General type would give $K_M L\ge\sqrt{L^2}>1$, and Kodaira dimension zero is incompatible with $p_g=q=1$. For Kodaira dimension one consider the elliptic fibration over $Z$ with general fibre $F$. If $Z$ has positive genus, the canonical bundle formula gives $K_M\ge_{\rm num}F$, since $\chi(\cO_M)=1$. Here $LF\ge3$ by birationality on a general elliptic fibre. Genus zero of $Z$ is impossible as well. Indeed the unique one-form restricts nontrivially to a general fibre by the fixed part description, so the Albanese map is nonconstant there. Every component of a singular elliptic fibre other than a smooth multiple is rational and maps to a point, which contradicts constancy of the degree of the Albanese polarization on fibres. With smooth multiples only, the Euler number is zero, contrary to $12\chi(\cO_M)=12$.

For $q=2$, $k\le3$ and $\chi(\cO_M)=0$, excluding general type. Suppose the Kodaira dimension is one. The base $Z$ of the elliptic fibration has genus at least one by the fixed part bound. Genus at least two would give $K_M L\ge2FL\ge6$. In genus one there are only smooth multiple fibres, since the topological Euler number vanishes. There is an elliptic quotient $E'$ of the Albanese nonconstant on the general fibre, by complete reducibility and the fixed part. Then
$(f,g):M\longrightarrow Z\times E'$
is finite, étale away from the multiple fibres. In fact the degree on a reduced fibre of multiplicity $a$ is the general degree divided by $a$. On the product open the vertical fundamental group acts transitively and abelianly on the sheets, hence regularly. Its centralizer equals itself, so the entire monodromy group is abelian. If there were only one multiple fibre, its meridian would be a product of commutators in the punctured base curve and hence act trivially, which is impossible. There must be at least two by Kodaira dimension one. The canonical bundle formula gives $K_M L\ge FL\ge3$, with equality requiring two double fibres and $FL=3$, contrary to evenness of the degree on a double fibre. Thus $M$ is abelian.

On the abelian surface $M$, $L$ is ample. There is no elliptic curve $E$ with $LE\le2$, by birationality on general translates. Riemann--Roch gives
\displaybox{h^0(L)=n+1+\sum_j\binom{m_j}{2}.}
If all positive multiplicities are one, the subsystem must be complete, and Reider's theorem \cite{Rei88} excludes base points since $L^2\ge8$. A multiplicity two with total at most three leaves room for just one imposed condition. But $L^2\ge10$ gives very ampleness by Reider, and a double point contributes three. A multiplicity three gives $L^2\ge14$ and allows three imposed conditions. Consequently $H^0(M,L\otimes\mathfrak m_x^2)=H^0(M,L\otimes\mathfrak m_x^3)$ at that point $x$. Trivialize $L$ by a nonvanishing section and choose two affine linear coordinates of the embedding as local parameters $u,v$. Subtracting the constant and linear parts of any other coordinate leaves a section vanishing to order at least two, hence to order at least three by the equality just proved. Thus in each direction $(a,b)$ the subscheme $Z$ given by $(u,v)=(at,bt)$ modulo $t^3$ maps into a line. Choose the direction tangent to no elliptic translate, possible since there are only countably many elliptic subgroups. Separation fails minimally at $Z$. The usual Reider argument gives an effective divisor $D'\supset Z$ with
$LD'-3\le (D')^2<LD'/2<3$.
The minimal failure of separation supplies a locally free Serre extension of $I_Z L$ by $\cO$. Bogomolov instability gives a saturated line $L-D'$ with $L-2D'$ in the positive cone. Its nonzero map to $I_Z L$ gives the containing divisor. Writing the quotient as $I_{Z'}(D')$, we get $3=(L-D')D'+\operatorname{length}(Z')$. Moreover $(L-2D')D'>0$ since $D'$ is nonzero and nef on the abelian surface. Combining the two inequalities gives $LD'<6$. Now $LD'\le5$, $(D')^2\le25/14<2$, so evenness and nefness give square zero. The divisor is a sum of parallel elliptic translates and their degrees are at least three. It is therefore one reduced elliptic curve, contrary to the chosen direction.

In both cases the original system descends without base points. The complete system has exactly $n+1$ sections by Riemann--Roch and vanishing. In the abelian case Reider gives an embedding of $M$ for $L^2\ge10$. In the K3 case the complete birational system contracts precisely a configuration $R$ of smooth rational curves whose connected dual graphs are Dynkin diagrams of type $A$, $D$ or $E$ and embeds the resulting normal K3 surface $\Sigma$ with rational double points, by Saint-Donat's projective model theorem \cite{SD74}. We henceforth write $H$ for the descended class as well.
\end{proof}

\subsection{Singular pencils and the integral vanishing lattice}\label{sec:all-Acase-sub3}
For an abelian surface put $\Sigma=M$. A generic discriminant member singular in the smooth locus has one ordinary node and avoids the singular points. Indeed the image is not developable, since a developable surface in characteristic zero is ruled. The assertion follows from biduality and generic smoothness of the conormal projection. Such a nodal member is integral. The ample curve is connected and a separating node would be a base point of the dualizing system by residues, whereas that system is generated by the ambient hyperplanes. A general hyperplane through one singular point cuts out an integral curve on $\Sigma$ by Bertini irreducibility because projection from the point has two-dimensional image, since the surface is not a cone. These are all the divisorial degenerations. On the smooth minimal resolution the only extra components at generic divisors of the base are contracted curves.

Write $R$ for the exceptional configuration, with $R=\varnothing$ if $M$ is abelian. We have
$\NS(M)_{\QQ}=\QQ H+\langle R\rangle_{\QQ}$.
In the K3 case it follows that $\operatorname{Cl}(\Sigma)_{\QQ}=\QQ H$.

Indeed consider the point--hyperplane incidence over $M$. It is a projective bundle of relative dimension $n-1$, so its second cohomology is that of $M$ plus the base class. In the decomposition over $B$ the full-support degree-two terms are the base, the fibre-degree term and $\mathrm{IH}^1(B,H^1(C))$. The constant part of the last term vanishes and the varying part has no rational Hodge classes by hypothesis. The summands of proper support restrict to zero over a dense open. By the cohomology sequence with supports, their degree-two classes are linear combinations of classes of prime divisors over its complement. The map is flat of relative dimension one, so such divisors lie above divisors. The component description just proved gives only the base class and the pullbacks of the contracted curves, the residual component being determined by the whole fibre. This proves the claim.

At a singular point of type $D$ or $E$ a generic transverse pencil cuts out a plane cusp on the singular surface. The local genus-one monodromy can be computed with the usual minimal Weierstrass table. Indeed the splitting lemma and Weierstrass preparation in the cusp coordinate give a local equation $y^2=x^3+a(t)x+b(t)$, where $t$ is the pencil coordinate. Its compactification by the smooth point at infinity changes no moving first homology. The equation is minimal because the total surface has a rational double point. The types $D_j,E_6,E_7,E_8$ give respectively $I^*_{j-4},IV^*,III^*,II^*$. The first has eigenvalue minus one and the last three have the opposite elliptic character from the allowed types. Explicitly after $t=u^e$, with $e=3,4,6$ respectively, set $x=u^{2(e-1)}X, y=u^{3(e-1)}Y$. The deck transformation $u\mapsto\zeta u$ acts on the differential $dX/Y$ at good reduction by $\zeta^{e-1}$, as opposed to $\zeta$. Here we compare the oriented real planes. The Milnor fibre of the central cusp is a genus-one surface with one boundary component. Its first homology is a symplectic direct summand of the homology of the nearby curve, by the separating boundary circle. Outside the Milnor ball the family is trivial over the disc up to an isotopy fixing the boundary. The compact Weierstrass model thus computes the same oriented moving plane. The starred and unstarred actions on this plane are nonreal rotations in opposite senses. Passing from the deck action to loop monodromy inverts both and preserves this distinction. The identity $\phi^*\Theta=\lambda$ makes the comparison preserve the symplectic orientation. Rotations through opposite angles different from $0,\pi$ cannot be conjugate by a real matrix of positive determinant. Thus only $A_{m-1}$ points remain. At these the general transverse local equation is $xy=t^m$. This follows by the splitting lemma with parameter from the ordinary node on the central curve and the type of the total surface.

Use $\phi_*$ to regard $\Lambda$ as a sublattice of $H_1(C,\ZZ)$, with pairing the ordinary intersection form up to uniform orientation. At a generic smooth tangency the monodromy is $T_\delta$, with $T_\delta x=x+(x,\delta)\delta$ in a compatible sign convention. If $\Lambda\cap\QQ\delta=\ZZ a\delta$, saturation gives $(\Lambda,\delta)=a\ZZ$, and the divisibility of the moving generator is $a^2$. Thus the ordinary tangency weight one gives $a=1$. This is where the weight-one assertion, in addition to the equality of polarizations, is used.

\begin{lemma}\label{lem:thickness-ideal}
At a singular point $P$ of type $A_{m-1}$ let $\delta$ be the primitive pinching cycle of a generic section through $P$. Then $(\Lambda,\delta)=\ZZ$, $(T-1)\Lambda=\ZZ m\delta$.
\end{lemma}
\begin{proof}
The second assertion follows from the first and the thickness $m$.

To prove the first, choose a hyperplane through $P$ whose quadratic section of the tangent cone has rank one. In analytic coordinates for $xy=z^m$, for $m>2$ take the linear part $ax+by$ with $ab\ne0$. For $m=2$ take a plane tangent to the ordinary quadric cone. These sections can be chosen reduced. For $m>2$ the subsystem contains a prescribed tangent line, so any fixed curve is that line and the general hyperplane does not contain the tangent plane at its general smooth point. Bertini applies to the moving part. For $m=2$ fix the contact direction as well, requiring the ambient hyperplane to contain the corresponding two-plane inside the embedded tangent space. A repeated fixed curve would require that two-plane to be tangent to the surface along a curve. A general choice of contact direction avoids this because the fixed two-planes lie in the single embedded tangent three-space at $P$. When $n\ge4$, its intersection with the nondegenerate surface has only finitely many curve components. A component cannot have its tangent plane equal to two distinct fixed planes. Hence we can choose the required reduced section. Its isolated germ is $A_r$ for some $r\ge2$, by the splitting lemma.

Take a small Milnor tube of the pencil germ at $P$ and perturb its defining hyperplane slightly, leaving the total surface fixed. There is one thickness-$m$ node at $P$ and otherwise ordinary Morse critical points in the tube, at distinct values, by genericity of pencils. The compact total tube is contractible before perturbation, by the local conical Milnor tube description, and its homotopy type and that of the regular boundary fibre are unchanged by a sufficiently small perturbation. More explicitly one chooses a Milnor ball with transverse outer boundary, then the small value disk. With these choices the perturbation is an isotopy on the two boundary faces, fixing a neighbourhood of the singular point in the interior. The regular local fibre is the Milnor fibre of the original plane section. Its integral first homology is generated by the transported vanishing cycles of these critical values. For this last statement, retract the value disc onto paths to disjoint little critical discs. Over the paths transport identifies each regular fibre with a reference fibre. Van Kampen then quotients the fundamental group of the reference fibre by the normal closures of the respective local kernels. Abelianization gives the asserted generation since the total tube is contractible. An ordinary critical disk attaches the vanishing thimble. At the remaining critical point the local total piece $xy=t^m$ is a cone, so it kills the core circle of the local annulus itself, irrespective of $m$. In the regular fibre the residual core $\delta$ pairs to one with some cycle. Indeed the splitting lemma in the nearby family gives a double cover of a disk branched in $r+1\ge3$ points. The core is the lift of an arc joining two nearby branch points, and the lift of an arc to a third, meeting it only at a common endpoint, intersects it once. As $(\delta,\delta)=0$, the other Morse cycles already generate the full unit ideal of intersections with $\delta$. Every one of these belongs to $\Lambda$ by the ordinary weight-one calculation. Intersections of compactly supported cycles in the local fibre are their intersections in the global curve. This proves the claim.
\end{proof}

In the smooth abelian case the ordinary vanishing cycles generate
$\ker[H_1(C,\ZZ)\to H_1(M,\ZZ)]$
by a general pencil and van Kampen on its blown-up total surface. The varying lattice is contained in that kernel, so equality follows. This establishes an isomorphism over the generic field with the connected kernel of $J(C)\to M$. In the smooth K3 case the identical argument gives the entire Jacobian lattice.

For a singular K3 surface put $\Sigma^o=\Sigma_{\rm sm}$. In the pencil on $\Sigma$ omit the isolated singular points of the total surface. An ordinary tangency still kills its whole vanishing class. At a thickness-$m$ node the punctured local piece has fundamental group $\ZZ/m$, generated by the core circle in the nearby annulus, as is seen from the uniformizing map $(s,v)\mapsto(s^m,v^m,sv)$. Thus this piece kills exactly $m$ times that core. Every singular member of the chosen general pencil is integral by the preceding argument. Remove the singular points of all pencil fibres. Away from these points each fibre that is restored is smooth and connected, and a meridian can be chosen at the pencil section. Over the punctured base, the section splits first homology as the sum of base homology and the coinvariants of $H_1(C,\ZZ)$. Restoring the smooth parts of the omitted fibres kills the meridians at the section, hence exactly the base summand. Indeed each restored part is connected, so all its meridians have the same homology class. Restoring the smooth points of the total surface removed at ordinary nodes does not change first homology. The coinvariant relations at a thickness-$m$ fibre are exactly $m\ZZ\delta$ by the primitivity of the vanishing cycle in the unimodular lattice. Blowing up the smooth base points preserves first homology. By Lemma~\ref{lem:thickness-ideal} and generation of $\Lambda$ by its moving images, we obtain
$G:=H_1(C,\ZZ)/\Lambda=H_1(\Sigma^o,\ZZ)$.
In particular the kernel group of the isogeny is constant, and the local class of the generator at $P$ is the image of $\delta$. The description is intrinsic as the quotient map is induced by inclusion of the curve into the smooth locus.

The quotient in this formula coincides with $(\Lambda^\#/\Lambda)^{\pi_1}$. Indeed, put $U=H_1(C,\ZZ)$, with its unimodular intersection pairing. Since $\lambda=\phi^*\Theta$, one has $\Lambda\subset U=U^\#\subset\Lambda^\#$ and $U/\Lambda$ is pointwise fixed by the description above. Conversely, if $x\in\Lambda^\#$ gives a fixed class modulo $\Lambda$, then for each primitive pencil vanishing cycle $\delta$ of thickness $m$ one has
$(T-1)x=\pm m(x,\delta)\delta\in\Lambda\cap\QQ\delta=\ZZ m\delta$.
Here $m=1$ at an ordinary tangency. Hence $(x,\delta)\in\ZZ$. Filling the isolated singular points kills the primitive cycles themselves. The same pencil calculation gives zero first homology after filling, since the resolution is a K3 and the exceptional fibres are connected trees of rational curves. These cycles therefore generate $U$, so $x\in U^\#=U$.

\subsection{The simultaneous local test}\label{subsec:73-4}
At every singular point of type $A_{m_i-1}$ the image $h_i\in G$ of the local meridian has order exactly $m_i$, since $\Lambda\cap\QQ\delta_i=\ZZ m_i\delta_i$ by saturation and Subsection~\ref{sec:all-Acase-sub3}. Consequently normalization of $\Sigma$ in the maximal unramified abelian cover of $\Sigma^o$ gives a smooth projective surface $\widehat\Sigma$, with group $G$. Indeed the local cover above each singular point is a disjoint union of universal covers of the punctured rational double point, and these fill in by smooth points. The holomorphic two-form lifts without zeros, so $\widehat\Sigma$ is K3 or abelian. The group acts symplectically. On rational divisor classes the invariant part upstairs is exactly the pullback of the rational divisor classes downstairs, by averaging divisors. In particular its rank is one.

\begin{proposition}\label{prop:simultaneous-links}
Let $Z=\{P_1,\ldots,P_r\}$ be a set of distinct singular points imposing independent hyperplane conditions. Let $C$ be a reduced hyperplane section containing $Z$. Suppose $I_{Z/C}\otimes L_C$ is $H$-stable for some $L_C\in\Pic(C)$ of degree $r$. Then the homomorphism
\begin{equation}\label{eq:ordinary-links}
 \bigoplus_{i=1}^r\ZZ/m_i\longrightarrow G,\qquad
 (a_i)\longmapsto\sum_i a_i h_i
\end{equation}
is injective. In particular this holds whenever $C$ is integral.
\end{proposition}
\begin{proof}
Let $\mathcal J$ be the stable locus in the relative compactified Jacobian parametrizing torsion-free sheaves of rank one and degree zero, with Hilbert polynomial $H^2t+1-n$. Denote by $Y\subset\mathcal J$ the closure of the generic Jacobian, with the reduced structure. On an integral curve every rank-one torsion-free sheaf is stable, since a proper subsheaf of positive rank has quotient of positive finite length. A divisor of $r$ smooth points gives a line bundle of degree $r$. An integral transverse member with one node has an irreducible compactified Jacobian with dense generalized Jacobian. The description also follows from gluing the two fibres on its normalization and allowing the two limiting lines in the gluing projective line. Thus at generic base divisors $Y$ has just one vertical divisor and its generic point lies in the generalized Jacobian.

Normalize $Y$ in the function field of $X$ via the generic isogeny. We verify that at a generic base divisor there is just one divisor in the finite normalization and the birational identification with $X$ matches its valuation. Work over the generic strict local trait. At a smooth member this is immediate. At a transverse nodal member, resolving $xy=t^m$ inserts a chain of $m-1$ smooth rational curves. The regular model is proper and flat over the trait, its special fibre is reduced and the residue field has characteristic zero. By \cite[Théorèmes~8.1.4 and~8.2.1]{Ray70}, the relative Picard scheme of multidegree zero is the identity component of the Néron model. Pullback from the original family identifies its relative generalized Jacobian with this group. Indeed it is an isomorphism on the generic fibre and on the special fibre, since a line bundle of degree zero on each inserted component is trivial there and only the gluing scalar between the two ends remains. Both groups are smooth over the trait. The Néron identity component on the $X$ side has the same vertical valuation as $X$. In fact the smooth locus maps to the Néron model and every special point of the latter lifts to a section over the strict henselian trait. Properness extends its generic point to a section of $X$. Such a section meets the smooth locus because the base parameter is part of a regular system of parameters in the regular total space, by the section. Thus the smooth locus maps surjectively on geometric special points, and it has irreducible special fibre. This proves both connectedness of the Néron special fibre and equality of the vertical valuations, since the local rings at the two generic points are discrete valuation rings in the same field, one dominating the other.

The extension of the isogeny to the identity components is étale, surjective, and has finite kernel on each fibre. An opposite isogeny extends by the Néron mapping property, and both composites remain multiplication by the same nonzero integer by separatedness. The two isogenies thus induce maps on relative Lie algebras that are inverse up to a unit in characteristic zero. Translation and the relative Jacobian criterion give étaleness, and the image on each geometric fibre is an open subgroup of the connected target, hence the whole fibre. The entire generic kernel has constant local system $G$, so every kernel point extends to the Néron model on the $X$ side and lies in its identity component by the trivial component group. The kernel is étale and separated over the trait. Its diagonal is open and closed, so distinct generic kernel sections cannot meet in the special fibre. The special kernel is exactly the specialization of the generic kernel. Indeed étaleness lifts every additional special kernel point over the strictly henselian trait, contradicting the count of generic points. Each geometric fibre of the map of special identity components is a translate of this kernel, so the induced function field extension has degree $|G|$. The base parameter has order one at both generic points by smoothness over the trait. Thus the divisor of $X$ prolongs the vertical valuation of $Y$ with ramification index one and residue degree $|G|$. These numbers are unchanged by strict henselization since the special fibres under consideration are geometrically integral. The sum of ramification indices times residue degrees is the degree of the field extension, since the normalization of the discrete valuation ring is finite and torsion free. This proves uniqueness. In particular the finite normalization is étale over the regular locus wherever it has no divisorial ramification, by purity. The field extension is Galois with abelian group $G$.

Put $F=I_{Z/C}\otimes L_C\in\mathcal J$. We first identify the germ of $\mathcal J$ at $F$ and prove that $F\in Y$. Locally analytically on the base a line bundle on $C$ extends to the family. To see this, write it as a difference of divisors supported in the smooth part of $C$ using a sufficiently ample auxiliary bundle and lift the smooth points by local sections. Choose a general divisor $W$ in a sufficiently large multiple of a very ample system on $C$. Then $W$ is reduced and supported in the smooth locus away from $Z$. Fix a local extension $L$ of $L_C(W)$. The Abel map sends a varying subscheme $Z'$ on a curve $C'$ to $I_{Z'/C'}\otimes L|_{C'}$, so its value at $Z\cup W$ is $F$. The relative Abel map to $\mathcal J$ is smooth at $Z\cup W$. Indeed the hyperplane curves are Gorenstein. After duality and a fixed twist this is the map forgetting a section of a torsion-free sheaf of rank one which is nonzero at the generic point of every component. The sheaf whose distinguished section is dual to the inclusion of the ideal is $F^\vee\otimes L_C(W)$. Its first cohomology vanishes by Serre vanishing, and semicontinuity preserves this vanishing locally. The stable sheaf stack is a $\mathbf G_m$-gerbe over its moduli space. Étale locally a universal sheaf exists, and the sections form a projective bundle near the point, with the finite-cokernel condition open. Relative duality for maximal Cohen--Macaulay modules on Gorenstein curves commutes with base change, and biduality identifies this open with the corresponding ideal-sheaf incidence. This proves the smoothness assertion.

At the reduced set of marked points the relative Hilbert scheme is the incidence of independently moving points and a hyperplane containing them. Positions of $W$ contribute only smooth parameters by the implicit function theorem along the curves. The evaluations at the $r$ singular points are independent, so solve the remaining equations for $r$ hyperplane parameters. The resulting analytic germ is
\displaybox{\prod_i(\Sigma,P_i)\times\text{a smooth germ}.}
It is normal and irreducible, and the projection to the base is equidimensional there because with fixed hyperplane the marked points vary independently on curves. The product germ has dimension $2r+(n-r)+|W|=n+(r+|W|)$, and its fibres over the hyperplane parameter have dimension $r+|W|$. Thus it dominates the base. Locally analytically a smooth map is a product projection. Normality, local irreducibility and the fibre dimension statement, with the relative dimension subtracted, therefore pass through the Abel map. Hence $(\mathcal J,F)=(Y,F)$. Since $\dim Y=2n$ and $\dim_F Y_{[C]}=n$, no divisor over a base subset of codimension at least two passes through $F$.

At the generic point of every divisor of $B$, the generalized Jacobian is smooth over the base. Indeed line bundles extend over infinitesimal thickenings since $H^2(C',\cO_{C'})=0$ for every fibre $C'$. Thus the normal locus of $Y$ contains the generic points of all divisors dominating $B$ or a divisor of $B$. Restrict to this normal locus and remove the divisors mapping into subsets of codimension at least two in $B$. Indeed all these divisors lie in the closed locus of points where local fibre dimension exceeds its generic value. Each is a component of that proper closed locus, so there are finitely many. Denote the finite normalization over this open by $U$. It is quasi-projective, and isomorphic in codimension one to $X$. To check the latter assertion, horizontal valuations agree by the generic isogeny and integral closure, and vertical valuations agree by the preceding Néron calculation. Equidimensionality on $X$ excludes other divisors there. Choose an ample line bundle on $U$. Its strict transform on the smooth $X$ restricts to an ample line bundle on the generic fibre. Its relative numerical class is therefore a positive multiple of a relatively ample class since $\rho(X/B)=1$. Thus the strict transform is relatively ample. After twisting by a sufficiently positive pullback from $B$ it is ample on $X$, and still ample on $U$. The section rings are identical by normality and agreement in codimension one. In each degree they consist of rational sections whose orders at the common divisorial valuations are nonnegative. The open immersion of a quasi-projective variety with an ample line bundle into the Proj of its section ring now identifies $U$ with an open subset of $X$. In particular it is smooth.

Over the regular locus the cover is étale in codimension one, by the generic isogeny at horizontal divisors and the Néron calculation at vertical divisors. Purity gives étaleness on the entire regular locus. Pull the cover back by the local smooth Abel map. Its total space is smooth over $U$, hence smooth, and the cover is étale over the regular locus of the product germ. Locally the regular locus of the product germ above has fundamental group $\bigoplus_i\ZZ/m_i$. The image of each factor in $G$ is the local class $h_i$, up to orientation. Choose a nearby general hyperplane through $P_i$ and move all other marked points to smooth points of its section in their respective neighbourhoods. They extend to local sections along a transverse pencil by the implicit function theorem. On a nearby smooth member hold these other points and the twisting bundle fixed and let only the $i$-th point trace the core of $xy=t^{m_i}$. In uniformizing coordinates $(u,v)\mapsto(u^{m_i},v^{m_i},uv)$ a lift of this loop ends at $(\zeta u,\zeta^{-1}v)$ for a primitive $m_i$-th root $\zeta$. Thus it generates precisely the $i$-th link factor. The Abel map on this fixed curve is a translate of the negative Abel map, so on first homology the map to $G$ is the negative of the quotient in Subsection~\ref{sec:all-Acase-sub3}. Conjugacy along the deformation is immaterial because $G$ is abelian. Write $K'$ for the kernel in \eqref{eq:ordinary-links}, using the corresponding orientations. Over the regular locus a connected component of the cover is the quotient by $K'$ of the product of the punctured uniformizing balls and a smooth ball. The quotient of the full product by $K'$ is finite over the germ and normal. By uniqueness of normalization it gives the corresponding germ of the smooth pullback. Each cyclic factor acts on its coordinate pair by opposite characters, so no nonidentity element of $K'$ is a complex pseudoreflection. If $K'\ne0$, the quotient is singular by the Chevalley--Shephard--Todd theorem. This contradiction proves the test.
\end{proof}

\subsection{Stabilizers at distinct singular points}
\begin{lemma}\label{lem:distinct-stabilizers}
If $P_i\ne P_j$, then $\langle h_i\rangle\cap\langle h_j\rangle=0$.
\end{lemma}
\begin{proof}
Let $P,Q$ be distinct singular points of the K3 image and let $l$ be their joining line. Consider the subsystem of hyperplanes through $l$. If $l$ belongs to the surface it occurs with multiplicity one in the general member, since a general hyperplane through $l$ avoids the tangent plane at its general point. Otherwise there is no fixed curve.

If projection from $l$ has surface image, the moving residual is integral by Bertini. If its image is a curve, that curve spans $\PP^{n-2}$ and has degree at least $n-2$. General irreducible moving components lie in planes through $l$ and have degree at least three, since covering lines or conics would make the surface uniruled. Thus
$3(n-2)\le 2n-2-\mathbf 1_{\{l\subset\Sigma\}}$.
The only possibility is $n=4$, $l\not\subset\Sigma$, and the general section is the reduced union of two plane cubics. Indeed all the coverings of parameter curves in the Stein factorization are separable, and the bound forces degree two and one integral cubic in each moving fibre.

If $C$ is integral, Proposition~\ref{prop:simultaneous-links} applies directly since $P$ and $Q$ impose independent conditions. In either reducible case write $C=D_1\cup D_2$, with $D_1$ a line or a plane cubic and $D_2$ integral. Their intersection has length three. To see this, $\omega_C=H|_C$ and duality identifies $\omega_{D_1}$ with the ideal of the intersection on $D_1$ tensored by $H|_{D_1}$. Taking degrees gives the length
$HD_1-(2p_a(D_1)-2)=3$.
Both $H$-degrees are odd. Let $F=I_{\{P,Q\}/C}\otimes L_C$ with total twisting degree two and variable multidegrees. Such line bundles exist by using smooth points of each component. Write $F_i$ for the torsion-free restriction to $D_i$. The sum $\chi(F_1)+\chi(F_2)-\chi(F)$ equals three minus the number of chosen points common to both components, hence is at least one. Indeed the torsion-free restriction of the ideal is just the ideal of the chosen points on the component. For $i=1,2$, stability requires
$\chi(F_i)>-HD_i/2$.
These are exactly the tests on proper-support pure quotients, as any proper subsheaf of full multirank has smaller Euler characteristic. The sum of the two lower bounds is $\chi(F)$, and both bounds are half-integers. The available excess is at least one, so integral Euler characteristics satisfying both inequalities exist and are realized by the multidegrees. This proves the existence required in Subsection~\ref{subsec:73-4}, even when every hyperplane in the prescribed subsystem is reducible.

By Proposition~\ref{prop:simultaneous-links} the stabilizers at distinct singular points have trivial intersection in $G$.
\end{proof}

\subsection{The consequences of disjoint stabilizers}
\begin{lemma}\label{lem:label-configurations}
Suppose $\Sigma$ is singular. After choosing generators of the local cyclic groups, the following are the possibilities for $G$ and $\{h_i\}$.
\begin{enumerate}
\item $G=\FF_2^4$ and $\{h_i\}=G\setminus\{0\}$.
\item $G=\FF_2^5$ and $\{h_i\}=\{1\}\times\FF_2^4$.
\item $G=\FF_3^3$ and $\{h_i\}=\{1\}\times\FF_3^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose first that the smooth cover is K3. Every nonidentity element has an isolated fixed point by the holomorphic Lefschetz formula, and a symplectic finite-order automorphism fixing a curve would be the identity by linearization. An element of prime order $p$ fixes $f_p=24/(p+1)$ points. For example its quotient resolves to a K3, and the Euler formula is $24=24/p+f_p(p-1/p)$. For a fixed order-$p$ subgroup all fixed points are a single $G$-orbit by disjointness of the stabilizers downstairs. If the stabilizer order there is $m$, this gives $|G|=f_p m$. No stabilizer can contain elements of two distinct prime orders, since their fixed point counts would be equal. Hence $m=p^a$, and $|G|/24=p^a/(p+1)$. Its reduced denominator is exactly $p+1$. A second prime $p^\prime$ dividing $|G|$ would give the same rational number with reduced denominator $p^\prime+1$, which is impossible. Since $p+1\mid24$ and $24/(p+1)$ is a power of $p$, we have $p=2$ or $23$. An $A_{22}$ configuration on a projective K3 surface is impossible since $\rho\le20$. An order-four element would have four fixed points by holomorphic Lefschetz, since each contributes $1/((1-i)(1+i))=1/2$ to the Lefschetz number two. Its square has eight. Both fixed sets are nonempty and $G$-stable. The smaller one is contained in the larger, a single $G$-orbit, which is impossible. Consequently $G=(\ZZ/2)^4$ and the singularities are fifteen points of type $A_1$ labelled by the nonzero elements of this vector space.

Suppose the cover is abelian. The derivative group of the finite abelian symplectic group is cyclic in $\mathrm{SL}_2(\CC)$. Its order $b$ lies in $\{2,3,4,6\}$ if there are singular points, since the trace on integral first homology is twice the sum of reciprocal eigenvalues, so that sum is a rational algebraic integer of absolute value at most two. Translate a fixed point of a lift of a generator to the origin. The kernel $T$ of the derivative consists of translations by points fixed by that generator. The order of this fixed subgroup is, respectively, $16,9,4,1$, by the lattice determinant. For $b=4,6$ the involution in the linear subgroup fixes sixteen points, more than the size of any $G$-orbit with nontrivial stabilizer. If $b=p=2,3$, its fixed points form a single orbit only if $T$ is the entire fixed subgroup. It is then an elementary abelian $p$-group of rank four or two respectively. This follows from $1-g=2$ for inversion and $(1-g)^2=-3g$ for order three. We obtain either sixteen points of type $A_1$ with labels the affine hyperplane $(1,t)$ in $\FF_2^5$, or nine points of type $A_2$ with labels the affine hyperplane $(1,t)$ in $\FF_3^3$, choosing the generator projecting to 1. In each case every such generator has fixed points and hence occurs exactly once by Lemma~\ref{lem:distinct-stabilizers}.
\end{proof}

\subsection{Hyperplanes corresponding to a minimal relation}\label{sec:all-Acase-sub7}
We exclude the three configurations of Lemma~\ref{lem:label-configurations} by Proposition~\ref{prop:simultaneous-links}. Choose a minimally dependent set $I$ of labels, of size $r$ as follows.

\begin{enumerate}
\item For the fifteen points of type $A_1$ choose independent $a,b\in\FF_2^4$ and use $a,b,a+b$, so $r=3$.
\item For the sixteen points of type $A_1$ use an affine two-plane, so $r=4$.
\item For the nine points of type $A_2$ use an affine line, so $r=3$.
\end{enumerate}
In each case the sum of the chosen labels is zero. Minimality follows in the first and third cases from pairwise independence, and in the second case from distinctness and the nonzero first coordinate, which excludes a relation on an odd number of labels. Write $Z_i$ for the fundamental exceptional cycle, one exceptional curve in type $A_1$ and the sum of the two in type $A_2$. It has square minus two. Put
\displaybox{m=H^2=2n-2,\quad D=H-\sum_{i\in I} Z_i.}
For the sixteen-node case $m$ is divisible by four, so $m\ge8$ when $n\ge4$. To check this, divide the abelian cover by the translations first. The resulting map $B'\to\Sigma$ is the inversion quotient of an abelian surface. The pullback of the Cartier class $H$ is symmetric with trivial fibre weights at every point of $B'[2]$. The quadratic-refinement identity for the weights of a symmetric bundle gives that its alternating Chern class is zero modulo two. Thus the class is twice an integral class, of even square on $B'$. Comparing squares gives $4\mid m$. In all cases $m\ge 2r$.

\begin{lemma}\label{lem:ordinary-nef}
The divisor $D$ is nef.
\end{lemma}
\begin{proof}
It is nonnegative on exceptional curves and lies in the closed positive cone. If it pairs negatively with any other irreducible curve $C$, that curve has square minus two. Put $e=HC\ge1$. In type $A_1$ let $E_i$ be the exceptional curve over $P_i$ and put $s_i=CE_i$. In type $A_2$ write $a_i,b_i$ for the intersections with the two curves, and $s_i=a_i+b_i$. Since $\NS(M)_{\QQ}$ is exactly the $H$-line and the exceptional space, the negative squared norm of the exceptional projection of $C$ is $2+e^2/m$. Applying Cauchy--Schwarz in the negative of the exceptional pairing to this projection and $\sum_{i\in I} Z_i$, of squared norm $2r$, gives
\begin{equation}\label{eq:ordinary-cauchy}
 (e+1)^2\le \left(\sum_{i\in I}s_i\right)^2\le 2r(2+e^2/m).
\end{equation}
The other constraint is the boundary relation. On removing small links of the exceptional divisors, $C$ has boundary class zero in the first homology of the smooth locus. In the local link the meridians of the two exceptional curves of an $A_2$ are opposite generators, by the intersection matrix. Consequently
\begin{equation}\label{eq:ordinary-boundary}
 \sum_i s_i h_i=0\text{ in type } A_1,\qquad
 \sum_i(a_i-b_i)h_i=0\text{ in type } A_2.
\end{equation}
In the second formula choose the ordering of the two curves at each point to match the selected generator. These relations also follow by intersecting a transverse perturbation of $C$ with the exceptional configuration. The coefficients of $C$ in the orthogonal decomposition give the same residues, by the inverse Cartan matrix.

We show that \eqref{eq:ordinary-cauchy} and \eqref{eq:ordinary-boundary} are incompatible in each case.
\begin{enumerate}
\item In type $A_1$, $\sum s_i^2=4+2e^2/m$, so $m\mid 2e^2$. For $r=3,m=6$, \eqref{eq:ordinary-cauchy} gives $e\le5$, hence only $e=3$. The total square sum is seven. Reaching sum four on the selected triple requires $(2,1,1)$ and a further 1 outside. The two selected odd labels determine the third uniquely, contrary to \eqref{eq:ordinary-boundary}. For $r=3,m\ge8$, \eqref{eq:ordinary-cauchy} gives $e\le3$. The only possibilities are $(e,m)=(2,8),(3,18)$. In the second case the square sum five cannot reach sum four on three places. In the first, the pattern $(2,1,0)$ already exhausts the square sum and leaves a single nonzero residue in \eqref{eq:ordinary-boundary}. Thus the three selected entries must all equal one and there must be two further ones. Their sum cannot vanish since the selected labels already sum to zero and the two others are distinct.
\item For $r=4,m=8$, \eqref{eq:ordinary-cauchy} gives $e\le7$, hence $e=2,4,6$. For $e=2,6$ the square sum is odd, impossible by the first affine coordinate in \eqref{eq:ordinary-boundary}. For $e=4$ the square sum is eight. Reaching five on the selected four places requires $(2,1,1,1)$ and one outside, whereas three labels in the affine two-plane determine the fourth. For $r=4,m\ge12$, \eqref{eq:ordinary-cauchy} gives $e\le4$. Since $4\mid m\mid 2e^2$, the only candidates are $e=4$ and $m=16,32$. But then $2r(2+e^2/m)\le24<25=(e+1)^2$.
\item In type $A_2$,
\displaybox{\sum_i(a_i^2+a_ib_i+b_i^2)=3+3e^2/(2m).}

Again $e\le5$ for $m=6$ and $e\le3$ for $m\ge8$. Integrality leaves only $m=6$ with $e=2,4$. For $e=2$ the norm sum is four, and reaching three on the selected triple requires either three entries with $s_i=1$ and one more outside, or $(a,b)=(1,1)$ and a single unit. The first is impossible since the three chosen labels span a plane in $\FF_3^3$ containing no other affine label, and the second leaves a single nonzero residue. For $e=4$ the norm sum is seven and the only way to reach five is two pairs $(1,1)$ and a unit, again impossible.

\end{enumerate}
\end{proof}

\begin{lemma}\label{lem:impose-conditions}
In each case one can choose $I$ such that the points with indices in $I$ impose independent conditions and are contained in an integral hyperplane section.
\end{lemma}
\begin{proof}
If $m=2r$, we can choose $I$ so $D$ is primitive. For $A_2$ it already pairs to one with a selected exceptional curve. For $A_1$ only divisibility two is possible. Choose two of the indicated triples meeting at one label, or two of the affine planes meeting along an affine line. If both classes $D$ were divisible by two, their half-difference would be an integral class of square minus two, orthogonal to $H$ and having nonintegral exceptional coefficients on the four curves of the symmetric difference. Riemann--Roch would make it or its negative effective. Such a divisor is supported on the exceptional curves, a contradiction. For a primitive nef isotropic class the complete system is an elliptic pencil with integral general member.

If $m>2r$, $D$ is nef by Lemma~\ref{lem:ordinary-nef} and big since $D^2>0$. A fixed part on a K3 forces $D=dF+\Gamma$, where $F$ is an elliptic pencil, $\Gamma$ an irreducible rational curve, $F\Gamma=1$, and $d=n-r\ge2$, by Saint-Donat's fixed-part theorem for K3 linear systems. But
\displaybox{HF=1+\sum_{i\in I}FZ_i\ge3}
by birationality on general elliptic fibres. In type $A_2$, the exceptional intersection equations $DE\in\{0,1\}$ force $FE=0$ except possibly for $E=\Gamma$, in which case $dFE\le3$. The sum is at most one since $F\Gamma=1$. In type $A_1$, $DE\in\{0,2\}$, so $d\ge3$ similarly allows at most one. If $d=2$ and $\Gamma$ is exceptional then $2F=H-\sum_{i\in I}E_i-\Gamma$. The odd intersection set of $F$ is the symmetric difference of $I$ with that one index, contradicting \eqref{eq:ordinary-boundary}. If $\Gamma$ is not exceptional then $F$ has only simple intersections with a subset of the selected exceptional curves. By minimal dependence and \eqref{eq:ordinary-boundary} all selected curves must occur. This would give $HF=r+1=m/2$, forcing $H\Gamma=0$, impossible. There are consequently no fixed parts. The complete system is base point free with integral general member.

Finally, $|D|$ is the system of hyperplanes through the indicated points after removing the indicated fundamental cycles. At each $A_1$ or $A_2$ the pullback of any function vanishing at the singularity has order at least one on each exceptional component, and the converse holds by contraction. Moreover $h^0(D)=n+1-r$ by vanishing in the big case and the pencil calculation in the isotropic case. Thus the points impose independent conditions. The general member does not contain exceptional curves, so its image is an integral hyperplane curve. Here the Cartier section on the normal Cohen--Macaulay surface has no embedded points and its cycle has multiplicity one.
\end{proof}

Apply Proposition~\ref{prop:simultaneous-links} to the integral section of Lemma~\ref{lem:impose-conditions}. This contradicts the chosen dependence. This excludes all singular K3 models under the stated hypotheses for $n\ge4$.

\subsection{Descent and the terminal moduli argument}
\begin{proposition}\label{prop:ordinary-conclusion}
In the ordinary permutation case $X$ is of type $\mathrm{K3}^{[n]}$ or $\mathrm{Kum}^{[n]}$.
\end{proposition}
\begin{proof}
For $n\ge4$, Subsections~\ref{sec:all-Acase-sub3}--\ref{sec:all-Acase-sub7} give a smooth surface $M$ of Picard number one and an isomorphism of generic abelian varieties with the degree-zero Jacobian in the K3 case or with the connected kernel of its map to the surface in the abelian case. This isomorphism is defined over the base field. The homomorphism $\phi$ is defined there, its image in the abelian case lies in the kernel by the fixed-part characterization, and the degree-one assertion can be checked on a complex fibre of a common open. The chosen origin identifies the original generic fibre with this abelian variety, so there is no residual torsor.

Let $H$ be the hyperplane class on $M$ and put $v=(0,H,-H^2/2)$. For a pure sheaf of dimension one on $M$ with first Chern class $D$ and Euler characteristic $\chi$, the Mukai vector is $(0,D,\chi)$ and the reduced Hilbert polynomial is $t+\chi/(D\cdot H)$. Since $\rho(M)=1$, equality of these polynomials implies proportionality of the vectors. Thus $H$ is $v$-generic. Take the projective moduli space of $H$-semistable pure sheaves of vector $v$. On the K3 surface the desired model $Y$ is this moduli space. On the abelian surface take the Albanese fibre through the sheaves $\cO_C$, fixing both the determinant $H$ and the second Albanese coordinate. The latter coordinate is constant on these structure sheaves since their classes in the Grothendieck group equal $[\cO_M]-[\cO_M(-H)]$. On the degree-zero Picard variety of a smooth curve, relative to $\cO_C$, that coordinate is the map to $M$ induced by addition of the points of a degree-zero divisor, up to sign. This follows by the skyscraper-sheaf calculation of the Fourier--Mukai determinant. Its kernel is connected by integral weak Lefschetz. Thus the support morphism to $|H|$ realizes the prescribed generic fibre in either case and gives a birational map $X\dashrightarrow Y$ over $B$.

In the abelian case put $\widehat M=\Pic^0(M)$ and let $i\colon C\hookrightarrow M$ be a smooth member of $|H|$. The action $(x,\xi)\cdot E=t_x^*E\otimes\xi$ of $M\times\widehat M$ induces translations on the Albanese variety by rigidity. We use the determinant coordinates of \cite[Corollary~3.7]{PR23}. Since $\rk E=0$, the first coordinate changes by $t_x^*H\otimes H^{-1}$. For $x=0$ the change of the second coordinate is, up to sign,
\[
 \widehat M\xrightarrow{i^*}\Pic^0(C)\xrightarrow{i_*}M .
\]
This is the homomorphism of the pullback of the principal polarization under $i^*$, hence an isogeny since $i^*$ is injective by weak Lefschetz. As $H$ is ample, the translation homomorphism is an isogeny. Taking the origin to be the image of $\cO_C$, its base change identifies the Albanese fibration with $Y\times M\times\widehat M\to M\times\widehat M$ by the action and its inverse.

Write $H=kH_0$ with $H_0$ primitive in $\NS(M)$. We can take this equality in $\Pic(M)$ since multiplication by $k$ on $\Pic^0(M)$ is surjective. Then $v=kv_0$, where
\[
 v_0=(0,H_0,-kH_0^2/2),\qquad v_0^2=H_0^2\ge2 .
\]
The third component of $v_0$ is nonzero. The class $H_0$ is ample and effective by Riemann--Roch. Since $\NS(M)=\ZZ H_0$, every member of $|H_0|$ is integral. On such a member, a line bundle of Euler characteristic $-kH_0^2/2$ gives an $H$-stable sheaf of vector $v_0$. Thus the rank-zero hypotheses of \cite[\S\S~2.3--2.4]{KLS06} hold.

Suppose $k>1$. The case $k=2$, $H_0^2=2$ is impossible. On a K3 surface the morphism of $|2H_0|$ then factors through the double plane of $|H_0|$, since its six quadratic products exhaust $H^0(2H_0)$. On an abelian surface $H^2=8$ would give $n=3$. Otherwise $(M,v,H)$ has type $(k,H_0^2/2)$ in the sense of \cite[Definition~1.6]{PR23}. The moduli space is normal and symplectic by \cite[p.~351]{PR23}. Its singular locus is nonempty by \cite[Proposition~6.1 and Theorem~6.2]{KLS06}. For $1\le i\le\lfloor k/2\rfloor$, the stratum of direct sums of stable sheaves with vectors $iv_0$ and $(k-i)v_0$ has codimension
\[
 (k^2H_0^2+2)-(i^2H_0^2+2)-((k-i)^2H_0^2+2)
 =2i(k-i)H_0^2-2 .
\]
By \cite[Proposition~6.1]{KLS06} their closures are the irreducible components of the singular locus. The minimum $2(k-1)H_0^2-2$ is at least six. In the abelian case the étale product just proved gives the same codimensions in $Y$, and $Y$ is normal and symplectic by \cite[pp.~351--353]{PR23}. Thus $Y$ is singular and terminal by Namikawa's criterion \cite[Proposition~3.3]{BGMM25}.

Both $X$ and the terminal $Y$ have trivial Cartier canonical class. Their birational map is an isomorphism in codimension one. Indeed on a common resolution the zero divisor of a generator of the canonical system is supported exactly on the exceptional divisors of either morphism by strict positivity of terminal discrepancies, and the space of sections has dimension one. A relatively ample line bundle of $Y$ transforms to a line bundle on smooth $X$ that is positive on a general fibre, hence relatively ample by relative Picard number one. Twist both by the same high power from the base. The ample section rings agree by normality, forcing an isomorphism. This contradicts singularity, so $H$ is primitive.

For primitive $v$, we apply \cite[Theorem~1.7]{PR23} with the second vector the Mukai vector of an ideal sheaf of length $a$. On a K3 surface take $a=1+H^2/2=n$ and the vector $(1,0,1-a)$. The resulting moduli space is the Hilbert scheme of $n$ points. On an abelian surface take $a=H^2/2=n+1$ and the vector $(1,0,-a)$. Fixing the determinant and the sum gives the generalized Kummer variety of dimension $2(a-1)=2n$. In either case both vectors are primitive of square $H^2$ and both triples have type $(1,H^2/2)$. Rank-one ideal sheaves are stable for every polarization. Thus $Y$ is smooth and has the indicated deformation type. Since $X$ and $Y$ are birational, the assertion follows from \cite{Huy99}.
\end{proof}

\section{Exhaustion of the signed permutation case}\label{sec:all-signedproof}

We prove that the monodromy of the variable part of the parabolic cohomology cannot act by signed permutations.

\subsection{The incidence of the curves on the resolution}
Let $S$ be a smooth projective K3 surface with an involution $\tau$. For a $\tau$-module $M$ write $M^-=\ker(1+\tau)$. Let $B=\PP^n$ parametrize a base point free linear system of $\tau$-invariant divisors on $S$ with smooth connected general member. Suppose that the associated morphism $S\to B^\vee$ has two-dimensional image. Let $E_1,\ldots,E_a$ be its contracted curves. Let $p\colon\mathcal C\to B$ be the universal curve and let $B^\circ\subset B$ parametrize its smooth fibres. Put $\mathcal V=((R^1p_*\QQ)|_{B^\circ})^-$.

\begin{lemma}\label{lem:signed-incidence}
Suppose that, over the geometric generic point of each divisor in $B$, every component other than the $E_i$ is preserved by $\tau$. Then there is an isomorphism of rational Hodge structures
\[
 \mathrm{IH}^1(B,\mathcal V)\simeq
 H^2(S,\QQ)^-\cap\langle [E_1],\ldots,[E_a]\rangle^\perp .
\]
\end{lemma}
\begin{proof}
Since $\mathcal C\to S$ is a projective bundle with invariant relative hyperplane class, $H^2(\mathcal C,\QQ)^-=H^2(S,\QQ)^-$. Apply the decomposition theorem to $Rp_*\QQ[n+1]$. A summand of support codimension $c$ in perverse degree $j$ contributes generically to fibre cohomology in degree $1+c+j$. By duality the degree $1+c-j$ also occurs. All fibres have dimension one, so $c+|j|\le1$. In full support the terms from $H^0$ and $H^2$ of a general fibre are invariant. The remaining full-support term in $H^2(\mathcal C,\QQ)^-$ is $\mathrm{IH}^1(B,\mathcal V)$.

The proper supports are divisors in perverse degree zero. Their generic coefficient spaces are quotients of the top cohomology of the fibre, generated by its components. By hypothesis the anti-invariant part is generated by the differences of exchanged contracted curves. For each $E_i$, the members containing $E_i$ form the hyperplane of sections through its image in $B^\vee$. Thus the corresponding components have trivial transport on that hyperplane. The dimension of the contribution to $H^2(\mathcal C,\QQ)^-$ is at most $\dim\langle[E_i]\rangle^-$.

Conversely, the pullbacks of the classes $[E_i]$ restrict to zero over $B^\circ$. Indeed a smooth connected member cannot contain $E_i$, and its intersection number with $E_i$ is zero. The map $\mathrm{IH}^1(B,\mathcal V)\to H^1(B^\circ,\mathcal V)$ is injective. Indeed, for $j\colon B^\circ\hookrightarrow B$ the unshifted intersection complex has $\mathcal H^0=j_*\mathcal V$ and $\mathcal H^1\hookrightarrow R^1j_*\mathcal V$ by the successive truncations defining the middle extension. Thus the cone of its map to $Rj_*\mathcal V$ belongs to $D^{\ge1}(B)$. Restricting the decomposition to $B^\circ$ therefore gives injectivity on this summand. Thus the kernel on the anti-invariant part is exactly $\langle[E_i]\rangle^-$. The intersection matrix of the contracted curves is negative definite by the Hodge index theorem for the contraction. Orthogonal projection identifies the quotient with the indicated complement.
\end{proof}

\subsection{The signed permutation representation}
\begin{proposition}\label{prop:signed-exclusion}
Let $n\ge4$ and $b_2(X)\ge5$. On the model of Proposition~\ref{prop:rank2}, chosen with very general period, the nonzero variable part $W$ admits no rational basis permuted up to sign by monodromy.
\end{proposition}
\begin{proof}
Assume there is such a basis. Put $w=\dim W$. Absolute irreducibility implies transitivity on the $w$ coordinate lines. The form making this basis orthonormal is invariant. By Schur's lemma it is proportional to the negative parabolic form, so a common real rescaling gives orthonormal coordinates. The action is transitive on orientations as well as on the unoriented positions. Otherwise the sum of one orbit of oriented vectors would give a nonzero invariant. Multiplying the original rational basis and its negatives by a common denominator gives one orbit of integral vectors. By \hyperref[sec:all-cubic]{the odd cup product}, each axis gives a curve as its evaluation at a general point of the base. The construction of \hyperref[sec:all-groups]{the incidence surface} therefore gives a generically finite surface over a nondegenerate integral surface $U\subset(\PP^n)^\vee$. Inversion gives a regular involution $\tau$ after equivariant resolution, negating the two-form. The latter follows on the smooth abelian locus from fibrewise inversion with respect to the Lagrangian section.

Suppose the quotient by $\tau$ has degree $R\ge2$ over $U$. The $R$ axes at a general position span a signed permutation system on an open of $U$, as in Subsection~\ref{sec:all-Ablocks-sub2}. A proper complex subsystem would induce a proper subsystem of $W$ on general complementary sections. The signed coefficients are the odd functions on the $2R$ labels, so the hyperplane and ruling contractions of Subsection~\ref{sec:all-Ablocks-sub3} apply. Lemmas~\ref{lem:coefficient-cone} and~\ref{lem:cubic-position} give
\[
 n=4,\qquad \deg U=3,\qquad R=2,\qquad \ord(T_E)=3 .
\]
This is impossible in the signed permutation group of order eight. Thus the quotient is birational to $U$.

Let $S$ be an equivariant resolution of the incidence surface. Blow up the isolated fixed points of $\tau$ and set $T=S/\langle\tau\rangle$, so $T$ is smooth. Write $H$ for the hyperplane system, $C$ for its general member upstairs and $B_0=C/\tau$. Set $q_-=h^{1,0}(S)^-$, $g=g(B_0)$, and let $2l$ be the branch degree of $C\to B_0$. The anti part of the permutation representation on the $2w$ sheets is exactly $W$. By \hyperref[sec:all-signed]{the surface calculation}, the subsystem downstairs is complete, and
\displaybox{H_T^2=w,\qquad H_S^2=2w,\qquad
       g(C)=n+q_-+g,\qquad l=n+q_-+1-g.}
We have $h^{2,0}(S)^-=1$. Section~\ref{sec:all-signedq} now excludes $q_->0$.

Since $q_-=0$, Lemma~\ref{lem:signed-minimal} gives a minimal K3 surface to which $H$ descends. Denote it again by $S$. The involution descends by uniqueness of the minimal model. It has no isolated fixed point there, since its determinant at a fixed point is minus one. Its smooth quotient $T$ has zero irregularity. A free involution gives the \hyperref[sec:all-enriques]{Enriques case}, which is excluded. With fixed curves the double-cover formula gives a nonzero effective divisor in $|-2K_T|$, so $T$ is rational by the surface classification.

\par\smallskip\noindent\emph{The normal models and general pencils.}\enspace
Let $S_0,T_0$ be the contractions in the Stein factorizations for $H$. Thus $S_0$ has rational double points and $S_0/\tau=T_0$. By \hyperref[sec:all-branch]{the local quotient argument} there is no cone, $T_0$ is Gorenstein with rational double points, and $l>0$. The double cover is flat. The branch is reduced, lies in $|-2K_{T_0}|$, and avoids the singularities of $T_0$ by \hyperref[sec:all-fixedbranch]{the local classification}. On the crepant resolution of $T_0$, or on the smooth quotient of $S$, adjunction gives
\displaybox{g=n+1-l,\qquad H^2=2n-l,\qquad -K H=l .}
We distinguish these two smooth surfaces when referring to self-intersections of canonical classes.

For $l\ge3$ the system embeds $T_0$. Indeed the restriction to a general quotient curve is complete of degree at least $2g+1$, and its normal generation gives generation of the full section ring by restriction and division by the equation of that curve. For $l=1,2$ use \hyperref[sec:all-immersion]{the separation argument}. The associated morphism is immersive away from the contracted curves and a finite set. The branch is embedded even in these degrees, by the full system on the K3 model as proved in Section~\ref{sec:all-fixedbranch}, in the subsection on embedding the branch. That argument uses only the double-cover formula and birationality downstairs.

Put $V=H^2(S,\ZZ)^-$ and $V_0=V\cap\langle [E_i]\rangle^\perp$, where $E_i$ are the curves contracted by the hyperplane system. Denote the weight-one system of the smooth abelian family by $V_{\rm ab}$. By the incidence construction the anti-invariant system of the hyperplane curves is isomorphic to $V_{\rm ab}$ on a common dense open. A general section through a singular point is integral on $S_0$ by projection and Bertini, since the image is not a cone. At a general branch tangency the normalized pullback is connected by the $2l-2$ remaining simple branch points if $l\ge2$, and by the adjunction argument of Section~\ref{sec:all-fixedbranch} if $l=1$. At a general surface tangency the curve is integral for $g\ge1$ by Section~\ref{sec:all-fixedbranch}, and for $g=0$ its two components are individually invariant by Section~\ref{sec:all-scrollA}. Hence Lemma~\ref{lem:signed-incidence} and the parabolic comparison give
\displaybox{V_{0,\QQ}\simeq \mathrm{IH}^1(\PP^n,V_{\rm ab})
                        \simeq H^2(X,\QQ)_{\rm tr}.}
For $r=b_2(X)$ this gives $\rk V_0=r-2\ge3$ and $V_0$ contains no nonzero rational algebraic classes. Whenever $V_0=V$, the period of the pair may be taken very general in its equivariant deformation space by the countability and equal-dimension argument in Section~\ref{sec:all-signed}. When $V_0\ne V$, only the projected statement is used.

\par\smallskip\noindent\emph{The two integral orientations.}\enspace
Put $\Gamma=H_1(C,\ZZ)^-$, $M=(1-\tau)H_1(C,\ZZ)$, and let $J$ be the usual intersection pairing. We use the integral inclusion $\Lambda\subset\Gamma$, $J|_\Lambda=c\lambda$.
For $g\ge1$ use the ordinary-tangency and orientation argument of Section~\ref{sec:all-fixedbranch}. For $g=0$ use \hyperref[sec:all-scrollA]{the minimal-degree calculation}. If $s_t$ is the surface weight and $u_i$ the orthonormal axes, the tangency arc divided by its weight gives dual labels $(u_i\pm u_j)/\sqrt{s_t}$. The connected graph and the nonzero signed cycle give the full even-sum lattice in these units. A vector-coset lift in Section~\ref{sec:all-lift} then gives the actual evaluation for $u_i/\sqrt{s_t}$. Its trace on the signed pencil is $2\lambda/s_t$. If the lift was chosen only on one star, divisibility of the homomorphism is tested on the torsion of the abelian family, exactly as in Subsection~\ref{sec:all-Acase-sub1}. Consequently $c=2/s_t$ is integral. For the ordinary moving generators write $\delta$ for a branch vanishing circle and $a$ for the difference of the surface vanishing circles, equal to twice a core in genus zero.

We call the cases $c=1$ and $c=2$ orientations $A$ and $B$, respectively. For an ordinary branch tangency of weight $s_b$ the generator is $u\delta$ with $u^2=c s_b$.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}llllll@{}}\toprule
Orientation & $c$ & $s_t$ & Surface generator & Branch weights & Branch generators in the same order \\
\midrule
$A$ & 1 & 2 & $a$ & $1,4$ & $\delta,2\delta$ \\
$B$ & 2 & 1 & $a$ & 2 & $2\delta$ \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
This computation uses primitivity of $\lambda$ and does not assume that the ordinary tangencies generate all the monodromy. For the further divisors over special points, use the local classification and the cusp exclusion of Section~\ref{sec:all-fixedbranch}. In low degrees one uses first its argument on the singular curve and then the displaced-pencil argument at the last possible cusp. For an embedded quotient an exchanged cusp would require an $A_1$ or $A_2$ surface germ, whose general hyperplane section is nodal. At each singular point the local equation on a transverse pencil is $xy=t^m$, with total space of type $A_{m-1}$.

\par\smallskip\noindent\emph{The abelian covering and the local orders.}\enspace
Let
$A_0=M/(M\cap\Lambda)$.
For $g\ge1$, monodromy acts trivially on $A_0$ by Lemma~\ref{lem:signed-displacement}. For $l\le2$ its hypotheses follow from the low-degree calculation at the end of Section~\ref{sec:all-fixedbranch}, including Lemma~\ref{lem:signed-line-immersion}. In genus zero use Section~\ref{sec:all-scrollA}. Thus $A_0$ defines an abelian cover of the smooth locus of $S_0$ and embeds into the monodromy-invariant torsion of the abelian family by $M\to\Lambda_\QQ/\Lambda$.

At an exchanged pair the actual generator is $m a$, and the covering label has order $m$. At a fixed singularity the generator is $m d_p\delta$ where $d_p=\gcd J(\delta,\Lambda)$ is one or two. The covering label is $2\delta$ modulo $\Lambda$, of order $m d_p/\gcd(2,m d_p)$. In $B$ one has $d_p=2$, since all actual generators lie in $M$. The labels of these exceptional points generate $A_0$ by the pencil presentation.

Each cyclic label is represented by a rational multiple of the primitive moving generator. The discriminant prime is a hyperplane and its geometric generic fibre on $X$ is integral by Lemma~\ref{lem:integral}. Thus Proposition~\ref{gn:fixed} gives
\[
 m\le2\quad\text{at an exchanged pair},\qquad
 \frac{md_p}{\gcd(2,md_p)}\le2\quad\text{at a fixed point}.
\]
Since $m\ge2$, $A_0$ is elementary abelian at two and the possibilities are exhausted by the table.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}lllll@{}}\toprule
Point on $S_0$ & $m$ & $d_p$ & Order & Orientations \\
\midrule
Exchanged pair of nodes & 2 &  & 2 & $A$, $B$ \\
Fixed node & 2 & 1 & 1 & $A$ \\
Fixed node & 2 & 2 & 2 & $A$, $B$ \\
Fixed $A_3$ & 4 & 1 & 2 & $A$ \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
Thus $A_0=0$ permits fixed nodes with $d_p=1$ in orientation $A$.

\par\smallskip\noindent\emph{The nontrivial coverings.}\enspace
The minimal resolution of the normalization in the cover has trivial canonical bundle. It is therefore K3 or abelian. The deck transformations preserve its holomorphic two-form by pullback.

\begin{enumerate}
\item For $g=0$ the quotient is a smooth scroll or the Veronese surface. The endpoint calculation of Section~\ref{sec:all-scrollA} gives $A_0=0$. Orientation $B$ in genus zero is impossible in any event. All its generators belong to $2\Gamma$, whence $J|_\Lambda=2\lambda$ is divisible by four.
\item For $g\ge1$ in orientation $A$ and $l\ge3$, apply the pair test of Section~\ref{sec:all-fixedbranch} to the embedded quotient. Use the counts $e,f,j,k$ of Section~\ref{sec:all-coverA} for exchanged pairs, ordinary fixed nodes with trivial label, fixed $A_3$-points and fixed nodes of order two, respectively. Its column count for a K3 cover and its index interpolation exclude these covers. In the abelian case no exceptional rational curve can remain on the cover. The last part of that section excludes both abelian configurations. For $l\le2$ use Section~\ref{sec:all-coverAlow}, which includes a separate argument for the abelian cover without assuming the pair test for a nonembedded surface. In fact $A$ already requires $l\ne1$, since $J$ on the anti homology is even for a double cover branched at two points.
\item In $B$ the covering has only full-order nodal stabilizers, so the model of the cover is smooth. In particular every singularity has a nonzero label. Apply Subsections~\ref{sec:all-Bsingular-sub2}--\ref{sec:all-Bsingular-sub6}. These sections exclude the K3 and nonsplit abelian cases. The last split configuration has eight exchanged pairs and a deck group of order sixteen. Apply the argument for rank four at the end of Section~\ref{sec:all-coverA}, explicitly given for either orientation. It uses the two rulings on the quotient and the local lattice, and does not depend on $c=1$.
\end{enumerate}
\par\smallskip\noindent\emph{Trivial covering.}\enspace
Suppose $A_0=0$, so $M\subseteq\Lambda\subseteq\Gamma$. In orientation $B$ we have $\Lambda=M$, $S_0=S$, $T_0=T$ and $d=2^{l-1}$. For $l\le2$ apply Subsection~\ref{sec:all-Bsingular-sub2}, with no singular points. For $l\ge3$ the calculation in Section~\ref{sec:all-signedlattice} leaves only $V\simeq U(2)^{\oplus2}$, where $U$ is the even unimodular hyperbolic plane. This case is excluded in Sections~\ref{sec:all-grid}--\ref{sec:all-contracted}.

In $A$ the table of local orders leaves just ordinary fixed nodes with generator $2\delta$, possibly none. The quotient $T_0$ is smooth. In degrees $l\le2$ apply Proposition~\ref{prop:signed-trivial-low}. In the other degrees call the branch components of weight one low and those of weight four high, and include lines among the low components. On the resolution $T\to T_0$ the branch is smooth, and every contracted curve is an exceptional curve of the first kind over a branch node. Write $p$ for the sum of the high degrees and $b_l$ for the number of low components. Put $\epsilon=1$ if all degrees are even and all components are low, and zero otherwise. The endpoint description and the determinant calculation of Section~\ref{sec:all-fixednodes} give
$v_2(d)=n-l-1+p+b_l+\epsilon$.
At least one component of weight one has degree $\ge3$ by the endpoint pairing of Section~\ref{sec:all-signedlattice}. For a nodal branch the same proof applies by Section~\ref{sec:all-fixednodes}.

The remaining cases are as follows.
\begin{enumerate}
\item For smooth branch and $g=0$, the minimal-degree surfaces are treated at the end of Section~\ref{sec:all-signedlattice}. This includes the scrolls $\FF_2$ and $\FF_4$ outside Proposition~\ref{prop:signed-delpezzo}.
\item For smooth branch and $g>0$, apply Section~\ref{sec:all-signedpositive} if a component has positive genus, and Section~\ref{sec:all-signedrational} otherwise.
\item For nodal branch apply Section~\ref{sec:all-fixednodes}, including its treatment of the contracted curves in the adjoint system.
\end{enumerate}
In the rational-branch case the lattice calculation leaves only the even lattice $V=U(2)^{\oplus2}$. This is the grid case. Here the \hyperref[sec:all-grid]{smooth grid argument} supplies the marking and the nef chamber. The treatment with contractions is given in \hyperref[sec:all-contracted]{the contracted grid calculation}. In both cases a sum of independent simultaneous nodal generators becomes divisible by two in $\Lambda$, contrary to \hyperref[sec:all-torus]{local primitivity}. This excludes the signed permutation case.
\end{proof}

\section{Rank-one signed axes and double covers}\label{sec:all-signed}

We determine the linear system on the quotient and treat the case of a smooth del Pezzo quotient.

\subsection{Surface inputs}
Let $\mathcal O$ be the orbit of $2w$ signed labels. Suppose the $(-1)$-eigenspace of inversion on $\QQ[\mathcal O]$ is $W$ and the evaluation has rank one. In the application the $w$ unoriented positions are distinct by the opening argument of Section~\ref{sec:all-signedproof}. We use this hypothesis for birationality downstairs. The completeness and minimality arguments below only use the incidence data and apply also for $n=3$ when these data hold. We use the incidence construction of Section~\ref{sec:all-groups}. After a common integral scaling, distinct labels give distinct values at a general pointed line, and the same is true after \emph{any} further nonzero integral scaling, by the nonzero parabolic classes. The signed surface is a smooth equivariant resolution $S$, with sign involution $\tau$, and we may blow up isolated fixed points so that $T=S/\tau$ is smooth. Write $H$ for the hyperplane system on $T$, also using its pullback on $S$, and $C\to B_0$ for a general hyperplane curve and its quotient. Here
\displaybox{H_T^2=w,\quad H_S^2=2w,\quad
 q=h^{1,0}(S)^-,\quad g=g(B_0),\quad
 g(C)=n+q+g,\quad l=n+q+1-g .}
Let $\pi\colon S\to T$ be the quotient map and $L$ the line bundle determined by $\pi_*\cO_S=\cO_T\oplus L^{-1}$. Riemann--Hurwitz gives $g(C)=2g-1+l$, where $l=\deg(L|_{B_0})$. The anti-cohomology of $C$ is the direct sum of the fixed anti-part from $S$ and the varying first cohomology of the given abelian variety up to rational isogeny. This follows from point--line--point incidence and the multiplicity-one argument in the star calculation, followed by invariant cycles as in \hyperref[sec:radon]{the Radon section}. Indeed the cover of the star is birational to a projective bundle over $C$, and this projective bundle maps finitely to the star since a general hyperplane curve image is integral and nondegenerate in its hyperplane. The bundle is normal, so the finite birational comparison identifies it with the normalization. Birational invariance of first cohomology on smooth projective models gives the same calculation on a resolution. The same general-pencil computation as in \hyperref[sec:all-Acase]{the ordinary case} gives $p_g(S)^-=1$. The nonzero anti two-form $\sigma$ gives all $n$ moving differentials on $C$ by contraction with the hyperplane motions.

\begin{lemma}\label{lem:signed-system}
The given system on $T$ is complete. In particular $h^0(T,H)=n+1$.
\end{lemma}
\begin{proof}
Let $s\in H^0(T,H)$ cut out $B_0$. Contraction of $\sigma$ with the normal motion induced by $u\in H^0(T,H)/\CC s$ on the pullback curve is orthogonal to the restrictions of the holomorphic one-forms of $S$. For a form $\alpha\in H^0(S,\Omega^1_S)$, integrate the closed form $\sigma\wedge\bar\alpha$ on the real cylinder swept out by a one-parameter family of curves. The integral is locally zero, since all the divisors are linearly equivalent and have constant Abel--Jacobi class. More explicitly the chain integral functional on the Hodge filtration of degree three lies in the countable period group and varies continuously from zero. Differentiating shows that the contraction pairs to zero with the restriction of $\alpha$. Since the motion is invariant, the contraction is anti-invariant and lies in the $n$-dimensional varying space. The contraction on the space of motions is injective, since $\sigma$ is generically nonzero on the ambient tangent space along the curve. The tangent space of the complete system at $B_0$ is $H^0(T,H)/\CC s$. Its pullback injects into the normal sections by the divisor sequence on $S$ and $H^0(S,\cO_S)=\CC$. Thus the original $n$-dimensional system exhausts the bound.
\end{proof}

\subsection{The case of vanishing anti-invariant irregularity}
\begin{lemma}\label{lem:signed-minimal}
If $q=0$, the minimal model of $S$ is a K3 surface and $H$ descends to it.
\end{lemma}
\begin{proof}
The double-cover formula gives $H^0(C,\omega_C)^-=H^0(B_0,\omega_{B_0}\otimes L|_{B_0})$. As the normal motions of the hyperplanes generate the normal bundle, the common zero divisor on $C$ is $(\sigma)_0|_C$. For $l\ge2$ the system downstairs is base-point-free by Riemann--Roch. For $l=1$, a base point forces $L|_{B_0}=\cO_{B_0}(z)$. Then the reduced branch pair belongs to $|2z|$ and the curve is hyperelliptic with $z$ a Weierstrass point. For $l=0$, the connected étale cover has nontrivial line bundle of order two. A base point forces $L|_{B_0}=\cO_{B_0}(z-p)$ with $2z\sim2p$ and $p\ne z$. Again the curve is hyperelliptic and both points are Weierstrass points.

In the latter two cases the hyperelliptic involution preserves the square-root bundle and the branch, so lifts to $C$. Its action on the anti-invariant differentials is scalar, since projectively the corresponding system factors through the hyperelliptic pencil. For $l=1$ this is the canonical system with a fixed point, and for $l=0$ it is the $(g-2)$-fold pencil with the two fixed points. An unramified Weierstrass point has a two-point fibre preserved by either lift. Its square thus fixes both points, so it is the identity, since it acts over $B_0$. Thus one of the two lifts acts identically on all anti-invariant differentials. The evaluation curve in the abelian variety is then unchanged up to a translation of order at most two. The lifted points have the same image in the dual projective space by the description of the differentials. Indeed, outside the zero divisor of $\sigma$, contraction identifies the projective evaluations of the moving differentials with those of the normal motions, which are the hyperplane coordinates restricted to $C$. The lift moves a general point because it induces the hyperelliptic involution on $B_0$. The two points therefore give distinct sheets over each general direction in their common hyperplane, by the projective bundle description of the star. After doubling this contradicts distinctness of the labelled values at a general direction.

Consequently $K_S H_S=0$. On the minimal model the canonical class is nef, and the pushforward of the hyperplane system is big and nef. The canonical intersection formula for successive blowups gives zero intersection on the minimal surface and zero at every blown-up multiplicity. The linear system descends. The Hodge index theorem gives numerically trivial canonical class. Since a two-form exists, the minimal model is K3 or abelian. On an abelian surface an involution negating its two-form has exactly one anti-invariant one-form, contrary to $q=0$. Thus the minimal surface is K3.
\end{proof}

\subsection{Smooth del Pezzo quotient with a very ample system}
\begin{proposition}\label{prop:signed-delpezzo}
Suppose $n\ge4$, $q=0$, $S$ is minimal, $T$ is a smooth del Pezzo surface and $H$ is very ample on $T$. Then the signed permutation case is impossible.
\end{proposition}
\begin{proof}
Put $z=K_T^2$. The smooth branch $B'\in |-2K_T|$ is connected by ampleness. Choose the period of $X$ very general subject to preserving the section and the fibration.

Use $D\in |H|$ for the quotient curve with double cover $C$. Then $l=-K_T H$, and $l\ge2$ since the embedded branch curve has genus $1+z\ge2$ and degree $2l$. First take $g\ge1$. The divisorial discriminant consists of tangency to $T$ and tangency to the branch curve. Both are irreducible, and distinct by biduality. A general member of the first kind has a single ordinary node on $D$ away from the branch, by generic smoothness and projective duality. Indeed the dual must be a hypersurface, since otherwise a general pencil on $T$ would be smooth and the positive-genus fibre would have its entire first homology in the rational total surface. A general $D$ with this single node is integral. Otherwise its vanishing cycle would be separating and the Lefschetz pencil on $T$ could not kill first homology, since all such degenerations are conjugate. The pullback has two exchanged nodes with connected normalization by the remaining branch points. A general branch tangency gives a smooth $D$ and one ordinary node on $C$ with branches exchanged by $\tau$. Its normalization is connected because at least two branch points remain. These nodes have ordinary first-order smoothing parameter in the linear system. There are no other divisorial degenerations. The varying anti-system has nontrivial monodromy of rank one at both types. Conversely all allowed singular primes of the original fibration have nontrivial monodromy, so the two primes are precisely its divisorial discriminant, and the meridians are nodal.

The preceding description verifies the component hypothesis of Lemma~\ref{lem:signed-incidence}. Since $H$ is very ample on $T$ and $\pi$ is finite, its pullback to $S$ is ample. The lemma and the fixed-part calculation therefore give
\[
 H^2(S,\QQ)^-\simeq H^2(X,\QQ)_{\rm tr},\qquad
 r-2=22-b_2(T)=12+z .
\]
By local Torelli the period dimensions of the involution pair and of the fibration with its section are both $10+z$. After marking, the rational Hodge identifications come from countably many linear maps. A closed failure locus for a general-branch condition has smaller dimension on each equivariant deformation chart. Indeed on the given $T$ one can vary the smooth double cover by deforming its branch, preserving the involution and the pulled-back class. Thus the images of these loci under the countably many period identifications miss a very general period of $X$.

\par\smallskip\noindent\emph{The two integral orientations.}\enspace
Write $s_b,s_t$ for the formal weights at branch and surface tangencies respectively. On the signed axes the former inertia is a sign change, the latter a transposition of two positions with compatible signs. Let $u_i$ be the resulting orthonormal basis. Up to signs the corresponding parabolic arc vectors are
\displaybox{\sqrt{2s_b}\,u_i,\qquad \sqrt{s_t}(u_j\pm u_k).}
Their pairing, for incident indices, is divisible by both weights. Hence $2s_b s_t$ is a square divisible by the squared least common multiple. Since all weights have gcd one, the only alternatives are $(s_b,s_t)=(1,2),(2,1)$. In the first let $m_i=u_i/\sqrt2$, and in the second $m_i=u_i$. These are rational labels by the displayed vectors. In both cases signed axes have integral lifts on the star. In the second case the branch arc divided by two is an integral dual label by its divisibility. In the first case $2m_i$ and $m_i\pm m_j$ for the transposed positions are integral dual labels. The monodromy of general codimension-two sections of $T$ acts transitively on the $w$ positions. These permutations are generated by the tangency transpositions, since the remaining inertia acts only by signs. Hence the transposition graph is connected. Thus the lattice of even coefficient sum is integral in the dual parabolic lattice. The missing vector coset has order two and is fixed by the group. Each generic tangency fixes some axis, since $w>2$ in this case. Indeed an embedded nondegenerate surface of degree at most two is a plane or quadric and has sectional genus zero. Apply the first test of \hyperref[sec:all-lift]{the lifting argument}.

For a smooth hyperplane curve, pullback from the resulting evaluation on $C$ gives
\displaybox{\phi:\Lambda\longrightarrow H_1(C,\ZZ)^-,\qquad
 (\phi x,\phi y)=c\lambda(x,y),\qquad
 c=2\|m_i\|^2 .}
The label cover of a general pencil in the star is birational to $C$, since the pencil cuts out on $C$ the directions through the given point in the given plane, one for each point of $C$. The equality is therefore exactly the orbit pairing formula. Ambiguity of lift by translation disappears on first cohomology, as also follows from its specified integral multiple. The rational map of local systems is thus a morphism on the integral lattices. Its image has finite index in the anti-lattice. The alternating pairing on the right of the target is that from the Jacobian, identifying homology and cohomology.

At a branch tangency let $\delta$ be the primitive vanishing circle on $C$. It is anti. At a surface tangency take $a=\delta-\tau\delta$ for the two nodes. This vector is primitive since the normalization is connected. Picard--Lefschetz on anti-homology gives the transvections with coefficients one on $\delta$ and one-half on $a$ respectively. If the primitive moving generator on $\Lambda$ maps to $u\delta$ or $u a$, comparison gives $u^2=c s_b$ or $u^2=c s_t/2$, respectively. Integral vanishing generation on the given fibration now gives the following generators for the actual lattice.
\displaybox{\begin{array}{c|c|c}
 (s_b,s_t)&\text{branch generators}&\text{surface generators}\\ \hline
 (1,2)&\delta&a\\
 (2,1)&2\delta&a .
 \end{array}}
In the second row the lattice is exactly $(1-\tau)H_1(C,\ZZ)$. Indeed the full list of vanishing circles on $S$ generates $H_1(C,\ZZ)$ since a general pencil blown up on $S$ is simply connected. The usual van Kampen proof works for two simultaneous nodes by attaching each of the two disjoint thimbles. In the first row the lattice also contains this difference lattice and equals the full anti-lattice. We give the topological argument. Modulo differences, anti-homology is generated by $(1-\tau)\gamma$ for paths $\gamma$ between branch points upstairs. Choose a triangulation equivariant under the deck group, with only the branch vertices fixed and all positive-dimensional cells free. If a cycle $z$ represents an anti-class, then $(1+\tau)z=\partial P$. The chain $P$ is invariant since $\tau P-P$ is an anti two-cycle on an oriented connected surface. Indeed the two-cycles in a triangulation form the rank-one group generated by the invariant fundamental chain. Thus $P=(1+\tau)Q$. Subtracting $\partial Q$ from $z$ gives an anti-chain $(1-\tau)\gamma$. Its boundary condition says $\partial\gamma$ is invariant. Subtracting transfers of paths to a fixed vertex reduces the boundary to fixed vertices alone, and using paths between them proves generation. Such path classes modulo differences depend only on the endpoints up to orientation. Branch tangencies give such paths, and the endpoint graph is connected because the pencil on $B'$ is a connected simply branched cover. The surface tangencies do not permute these points. This proves the first-row assertion.

We record the precise lattice statement for any connected double cover of a genus-$g$ curve branched at $2l>0$ points. Write $J_0=H_1(C,\ZZ)$, $\Gamma=J_0^-$, $M=(1-\tau)J_0$, and let $J$ be the intersection form. Then
\displaybox{M=2\Gamma^\#,\qquad |\det(J|_\Gamma)|=2^{2g},\qquad
    \Gamma/M\simeq
    \{x\in\FF_2^{2l}:\textstyle\sum x_i=0\}/\langle(1,\ldots,1)\rangle.}
The dual in this formula is taken for $J$. Indeed the projection of the unimodular lattice $J_0$ to the primitive anti-invariant summand over $\QQ$ is its dual. The invariant lattice is the transfer of downstairs homology, since projection on homology is onto, as seen by closing a lift with a small branch circuit. By duality this makes the transfer primitive, and its form is doubled. The two primitive orthogonal lattices have equal absolute determinants. Since $\rk\Gamma=2(g+l-1)$, the index $[\Gamma:M]$ is $2^{2l-2}$, and the Pfaffian of $J/2$ on $M$ has absolute value $2^{l-1}$.

The path construction above maps the even subsets of the endpoints onto $\Gamma/M$. One can use lifts of arcs downstairs, since changing paths with the same endpoints changes the class by a difference of closed cycles. The pairing modulo two is the parity of the intersection of the endpoint sets. Indeed crossings of the interiors lift in pairs, and at each common endpoint arcs with distinct tangents give one transverse crossing in the square-root coordinate. The kernel is therefore contained in the radical, generated by the full set, and equality follows from the index. This proves the stated identification with its pairing.

\par\smallskip\noindent\emph{A special transverse curve for each orientation.}\enspace
For $g\ge2$ the adjoint system $|H+K_T|$ is base-point-free. Indeed, to prove generation at a point, choose a smooth hyperplane section through it and restrict by adjunction, using $H^1(K_T)=0$ and base-point-freeness of the canonical system of that curve. If $(H+K_T)^2>0$, a general member is smooth and connected and $-K_T(H+K_T)\ge2$. Indeed degree one would give $z=(H+K_T)^2=1$ by the Hodge index theorem and then $H+K_T\equiv-K_T$, contrary to the base point of the degree-one anticanonical system. Numerical and linear equivalence coincide on $T$. If $(H+K_T)^2=0$, a general member consists of disjoint smooth fibres, each having anticanonical degree two by adjunction and ampleness of $-K_T$. In either case write it as a sum of disjoint smooth connected $F_j$.

In the first orientation take a general smooth anticanonical curve $E$. In the second choose a smooth anticanonical curve having exactly $z$ distinct double contacts with $B'$, with connected normalized preimage. To verify existence for general branch, start with a smooth $E$, put $N_E=(-K_T)|_E$, and choose a nontrivial $\epsilon\in\Pic^0(E)[2]$. Take a reduced divisor $Z\in|N_E\otimes\epsilon|$. Lift $2Z$ to a member of $|-2K_T|$, possible by $H^1(-K_T)=0$. A general such lift is smooth. Off $E$ this follows from Bertini by adding the equation of $E$ times anticanonical sections. At the contact points the same additions freely vary the normal derivative. When $z=1$ the unique anticanonical base point is not $Z$ because $\epsilon\ne0$. The normalized double cover of $E$ is the connected étale cover specified by $\epsilon$. To see that the contact incidence dominates the branch parameter space, observe that the first-order motion of $E$ at the $z$ contacts is arbitrary since
$H^0(N_E)\to H^0(N_E|_Z)$
is an isomorphism, by nontriviality of $\epsilon$. The simple double tangencies are therefore preserved uniquely locally after small branch deformation, by the implicit function theorem applied to their critical values. The property is constructible, hence holds for a general branch.

Choose the $F_j$ generally after $E$ so all crossings are transverse, avoiding contacts, and their intersections with the branch are simple. In both cases the normalized preimage of $E$ is connected, and the preimages of the $F_j$ are connected. The curve
\displaybox{E+\sum F_j\in|H|}
has $k_j\ge2$ intersections with each $F_j$. Upstairs these give exchanged pairs of nodes. In the second orientation there are additionally $z$ nodes over the contacts, each with branches exchanged. Near this hyperplane the local discriminant consists of the individual ordinary nodal smoothing branches. They are distinct by the embedding and the first-order smoothing functional given by evaluation at the point on $T$. Independence of all parameters is unnecessary. The moving periods are pairwise orthogonal and locally fixed, so \hyperref[sec:all-torus]{local primitivity} applies. The vanishing vectors $a_i$ for exchanged pairs and $\delta_s$ at the contacts are linearly independent. Indeed all the relations between the neck circles come from the oriented boundaries of the cut components, by the surface homology sequence. In this case these relations are invariant, and the listed vectors span the anti-space on the necks.

In the first orientation, summing the circles at the crossings with one fixed $F_j$, using boundary orientations from the preimage of $E$, gives
\displaybox{\tfrac12\sum_{i\text{ at }F_j} a_i
                 =\sum_{i\text{ at }F_j}\delta_i
                 \in H_1(C,\ZZ)^- .}
This contradicts local primitivity. In the second orientation, using all crossings and contacts, one has
\displaybox{\sum_s\delta_s+\tfrac12\sum_i a_i
                        \in (1-\tau)H_1(C,\ZZ).}
The cut component over $E$ is a free double cover of an oriented surface with boundary, with all boundary circles grouped in exchanged pairs. Pick one boundary circle of each pair with boundary orientation. Their sum belongs to the difference lattice. Indeed choose a triangulation of the quotient and one lifted oriented triangle per triangle. The boundary of their sum differs from the chosen sum of circles by $(1-\tau)\gamma$ for an integral chain $\gamma$, as is seen by projection to the quotient. The boundary of $\gamma$ is invariant, so is a transfer of a degree-zero chain on the quotient. Subtract a transfer of paths to make $\gamma$ closed. In the smoothed curve a circle from a contact pair represents $\delta_s$, and the remaining sum is $\sum_i a_i/2$ by the component relations. This proves the inclusion. The displayed element is the half-sum of the primitive moving axes $2\delta_s,a_i$ in the actual lattice, again impossible.

For $g=1$, restriction by adjunction gives an effective $H+K_T$ of zero intersection with $H$, so $H=-K_T$. The second orientation is excluded by the fully tangent $E$ alone by the same argument. In the first orientation, if $T$ contains an exceptional curve $J$, project from its embedded line. Hyperplanes containing $J$ separate it from each point off $J$, and at each point of $J$ some such hyperplane misses the transverse tangent direction. Thus $|-K_T-J|$ is generated. A general member is smooth, with every connected component having positive anticanonical degree. It meets $J$ in two points. If its square is positive it is connected. If square zero, then the degree of the del Pezzo is three and it is a single conic by adjunction and degree. Choose general branch to meet all these curves transversely. The two surfaces without exceptional curves admit analogous splittings. For $T=\PP^1\times\PP^1$ split $(2,2)=(1,0)+(1,2)$. For the plane split a cubic into line and conic. Each gives the same local contradiction.

\par\smallskip\noindent\emph{Hyperelliptic pullbacks.}\enspace
Finally suppose $g=0$. By adjunction and rationality the embedded $T$ is a smooth surface of minimal degree, so is a rational normal scroll or a Veronese plane. A plane is excluded by the dimension of the linear system. A general tangent hyperplane section consists of a ruling and the residual rational curve, or of two lines in the plane description of the Veronese. They meet transversely in one point. On the scroll the two binary forms of the hyperplane equation have one simple common root at a general resultant zero, and the residual pair gives a section. Each component meets the branch in a positive even number of points by ampleness of $-K_T$, and the general tangency avoids branch coincidences, by the distinctness of the two dual divisors. Thus the preimages are connected with two exchanged crossing nodes. The core circles are homologous up to sign, and the primitive circle $\delta$ is anti. On anti-homology the surface monodromy is the square of a transvection, equivalently the preceding formula with $a=2\delta$.

For $w>2$ the two-orientation argument applies unchanged up through the table of generators, replacing $a$ by $2\delta$. In the second row the image of $\phi$ is contained in twice the integral homology and $c=2$, contradicting primitivity of $\lambda$. In the first row it contains twice the integral homology by vanishing generation on $S$, since the involution is hyperelliptic. It therefore is the entire homology by the branch-path argument above. Then the moving generator at a surface tangency would be twice a primitive vector, impossible. Here $w\ge n-1\ge3$.
\end{proof}

\section{Positive anti-invariant irregularity on the signed surface}\label{sec:all-signedq}

For $n\ge4$ we prove that the anti-invariant irregularity of the signed incidence surface is zero. We argue by contradiction throughout this section.

\subsection{Set-up and numerical conventions}\label{sec:all-signedq-sub1}
Use the signed incidence surface of Section~\ref{sec:all-signed}. The map from the quotient to its image is birational by Section~\ref{sec:all-signedproof}. Write $S$ for the smooth signed surface with sign involution $\tau$, $T$ for a smooth quotient after blowing up isolated fixed points, and $H$ on either surface for the chosen linear system, complete on $T$. The system on $S$ in this discussion is its invariant pullback, not necessarily the full system. Put
\displaybox{q=h^{1,0}(S)^->0,\quad p=h^{1,0}(S)^+=h^{1,0}(T),\quad
 w=H_T^2,\quad t=w-2n+2,\quad m=K_SH_S/2.}
By the signed incidence calculation $h^{2,0}(S)^-=1$, with generator $\sigma$. The existence of this form excludes ruled surfaces. Write $C\to B$ for the connected double cover of a general hyperplane section on $T$, with branch degree $2l$, $g=g(B)$. We have
\displaybox{g=n+q+1-l,\qquad
 m=2q+2-t-l,\qquad K_TH_T=m-l,\qquad H_S^2=2w.}
In particular $m\ge0$. The intersection with the fixed curves on the smooth signed surface is $2l$. It is unchanged by a further equivariant blowup with zero hyperplane multiplicity. We may contract any exceptional curves of the first kind of degree zero equivariantly when working on $S$. Indeed two distinct such curves are disjoint by negative definiteness on the orthogonal of the big and nef class. We need not keep the quotient smooth during this operation.

The adjunction sequence gives
\begin{equation}\label{eq:all-signedq-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle H^0(S,K_S+H)^-=\sigma\cdot H^0(T,H).$}
\end{equation}
Use $0\to K_S\to K_S+H\to K_C\to0$ and Kodaira--Kawamata--Viehweg vanishing for $K_S+H$. Taking anti-invariants, the dimension on the left is $1+(n+q)-q=n+1$, proving \eqref{eq:all-signedq-1}. At any nonfixed point of the zero divisor of $\sigma$, the adjoint therefore fails to separate the point and its partner, since the invariant sections give proportional evaluations on the pair. At a general point of a fixed curve in that divisor the adjoint has a base point, since invariant canonical sections vanish there. The natural linearization of $H$ is trivial on every fixed fibre.

If $H|_B$ is special then $t\ge0$ by Clifford, since the displayed system on $B$ has at least $n$ independent sections. If $H|_B$ is special and $t=0$ then $H|_B=K_B$ by birationality and the equality case of Clifford, in particular $m=l$. If $T$ is nonruled then $K_T H\ge0$, and for $m>l$ the same inequality $t\ge1$ holds provided the restricted line is special. When $T$ is ruled, $p_g(T)=0$, hence $q+p\le2$ by $\chi(\cO_S)\ge0$. For ruled $T$, Riemann--Roch and $H^2(T,H)=0$ give $h^1(T,H)=m+p-q$. In the nonspecial case the restriction sequence gives $h^1(T,H)\le p$, hence $m\le q$. More generally Riemann--Roch on $B$ alone gives
$h^1(B,H|_B)=h^0(B,H|_B)-n+m-q$.
In particular if $H|_B$ is nonspecial then $m\le q$ even without ruledness.

\subsection{An adjoint separation test with the contracted curves retained}\label{sec:all-signedq-sub2}
Assume $w\ge5$, $m>0$. Let $D$ be a component of $(\sigma)_0$ with $HD>0$ and $x\in D$ very general. We construct an effective nef divisor $E$ through $x$ such that
\begin{equation}\label{eq:all-signedq-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle H E=2,\qquad E^2=0,\qquad \tau E=E.$}
\end{equation}
Except in the ruling considered below, every component of $E$ of positive $H$-degree belongs to $(\sigma)_0$.

Apply the instability argument of Reider \cite{Rei88} to a minimal failure of separation in \eqref{eq:all-signedq-1}, of length $d=1$ or 2. For $d=1$ use the point $x$ and for $d=2$ use $x,\tau x$. If $x$ is fixed we are in the first case. Minimality gives the Cayley--Bacharach condition for $Z$ with respect to $K_S+H$, hence a locally free extension $0\to\cO_S\to\mathcal F\to\mathcal I_Z(H)\to0$ whose section has zero scheme $Z$. Since $H^2>4d$, the destabilizer gives an effective divisor $E_0\supset Z$ with
\displaybox{H-2E_0\text{ in the positive cone},\qquad
 H E_0-E_0^2\le d.}
Since $x$ avoids the contracted curves, $HE_0>0$. The positive-cone inequality gives $H E_0<H^2/2$, so Hodge index yields $E_0^2\le(H E_0)^2/H^2<H E_0/2$ and $H E_0<2d$. For $d=2$, the value three would force $1\le E_0^2\le9/(2w)<1$. The value one would force the same degree-one curve to contain both members of a general nonfixed pair. But $x$ avoids all contracted curves, and a degree-one curve maps isomorphically to a line, so it cannot contain two distinct points with the same image. For $d=1$, the value is one. Thus $HE_0=d$ and $0\le E_0^2\le d^2/(2w)<1$. Equality in the Chern class bound gives the exact destabilizing extension with subbundle $\cO(H-E_0)$ and quotient $\cO(E_0)$. Restricting the original section to $E_0$ now gives a section of $\cO_{E_0}(H-E_0)$ with zero scheme precisely $Z$. A general hyperplane through the common image cuts out $Z$ on $E_0$ because the noncontracted components have total degree $d$, all $d$ points are distinct and present, and the very general image of $x$ is outside the finite set of contracted images. Hence $\cO_{E_0}(E_0)$ is trivial and $E_0$ is nef.

For $d=2$ put $E=E_0$. The extension in this case is unique up to scale. Indeed the cokernel of evaluation at $Z$ has dimension one by minimality, and $H^1(K_S+H)=0$, so duality gives a one-dimensional extension space. The positive-cone destabilizer is the unique maximal destabilizing line for an invariant ample class. Hence the projected zero divisor $E_0$ is invariant. For $d=1$ take $E=E_0+\tau E_0$. Nefness and the index theorem give $0\le 2E_0\cdot\tau E_0\le4/(2w)<1$. Thus in both cases $E$ satisfies \eqref{eq:all-signedq-2}. Any two choices of $E$ are orthogonal by Hodge index since $2E E'\le16/(2w)<2$. Nef isotropic vectors of the same $H$-degree with this property are numerically equivalent. The total $H$-degree of the noncontracted components is two.
If $D\subseteq\operatorname{Supp}E$, then $\tau D\subseteq\operatorname{Supp}E$. For $D\ne\tau D$ the two curves exhaust the positive degree. For an invariant $D$ which is not pointwise fixed, $H|_D$ factors through the involution and $HD\ge2$. Finally for pointwise fixed $D$ we have $d=1$, and $E$ contains $2D$. Hence in all three cases the positive part of $E$ is supported on the orbit of $D$.

\subsubsection*{Moving pencil exception}
\begin{lemma}\label{lem:signed-moving}
If $D\not\subseteq\operatorname{Supp}E$ for a very general $x\in D$, then $T$ is ruled and $g=p$. In particular $m\le2$, and $H|_B$ is nonspecial.
\end{lemma}
\begin{proof}
An irreducible curve through $x$ in the support of $E$ has positive $H$-degree, since $x$ avoids the contracted curves. It varies in a family covering $S$. Indeed isolated integral curves occur in countably many Hilbert schemes and meet $D$ in finite sets unless they equal $D$. The moving curve $F$ cannot have $HF=1$, since it would map isomorphically to a line and $S$ would be ruled. Thus $HF=2$ and $\tau F=F$. These conditions persist in the family of invariant curves, using the fixed loci of the induced involutions on the Hilbert schemes in the same countability argument. A general such $F$ is not pointwise fixed, hence maps two-to-one onto a line.

The index theorem gives $0\le F^2\le4/(2w)<1$. Take a complete irreducible parameter curve in the closure of this family. Its general members are integral and pairwise disjoint. Hence the incidence variety dominating this parameter curve maps birationally onto $S$. The resulting rational map to the parameter curve is a morphism. Indeed a base point would lie on two general fibres. It descends to a ruling on the quotient with general fibre of $H_T$-degree one. Therefore $B$ maps in degree one to the ruling base, so $g=p$. By the numerical bounds above,
\displaybox{q+p\le2,\qquad l=n+q+1-p,\qquad m=n+q+p-1-w\le q+p,}
since $w\ge n-1$ by nondegeneracy. As $q>0$, we have $p\le1$, whence $H^1(B,H|_B)=0$.
\end{proof}

\subsubsection*{The numerical dichotomy}
Outside the case of Lemma~\ref{lem:signed-moving}, use one $E$ as in \eqref{eq:all-signedq-2}. For each orbit of components in $(\sigma)_0$ of positive degree the preceding construction gives a divisor numerically equivalent to $E$. Its part of positive degree is the reduced orbit for an orbit of degree two and twice the orbit for a fixed component of degree one. Subtract these divisors with their canonical multiplicities, halved in the latter case. In numerical equivalence one obtains
$K_S\equiv mE+P-Q$
with $P,Q$ effective rational combinations of $H$-null curves, without common components. The following bound also works with half-integral coefficients. Let $k=E P$. If $K_S E>0$, then $k\ge K_SE\ge2$, by adjunction. For any $H$-null divisor $F$, Hodge index on the span of $H$ and $E$ gives
$-F^2\ge w(EF)^2/2$.
In particular $-P^2\ge wk^2/2$. On the model with no $H$-null exceptional curves of the first kind, every irreducible $H$-null $F$ has $K_S F\ge0$. For $E F>0$ it has
$K_SF\ge-F^2-2\ge\lceil w/2\rceil EF-2$. Indeed for $u=EF\in\ZZ_{>0}$ one has $\lceil wu^2/2\rceil\ge u\lceil w/2\rceil$. Thus, if $K_SE>0$,
\begin{equation}\label{eq:all-signedq-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle mk=K_S P-P^2+PQ\ge (\lceil w/2\rceil-2)k+wk^2/2,
\qquad
      m\ge w+\lceil w/2\rceil-2.$}
\end{equation}
If $K_SE=0$, then $E$ is pulled back from the minimal model because all exceptional curves and the nef minimal canonical part are orthogonal to $E$, by nonnegativity. Thus the minimal canonical divisor is zero numerically or proportional to that isotropic class by Hodge index. In particular $\kappa(S)\le1$.

\subsection{When the anti-invariant one-forms have rank two}\label{sec:all-signedq-sub3}
Suppose that the anti-invariant forms on $S$ generate a rank-two subsystem at the general point. Their wedges descend to $T$, which is nonruled. The anti-invariant forms restrict independently to $C$ by the positive degree pairing of one-forms against $H$. On $C$ the wedges span a subspace of $H^0(B,K_T|_B)$ of dimension at least $q-1$. Indeed the anti-invariant forms have rank two also at a general point of $C$, since a general $C$ is not contained in the rank-drop locus. Choose a nonzero subspace generating a single line over $\CC(C)$ with maximal dimension $j$. Its products with the images of the complement in the quotient give at least $j+(q-j)-1$ independent sections by ordering vanishing orders. The determinants here are taken in $\Omega_S^1|_C$, before projecting to $\Omega_C^1$. They are restrictions of invariant two-forms on $S$, hence of pullbacks of regular two-forms on $T$. In local coordinates $(u,v)\mapsto(u^2,v)$ the coefficient of an invariant form in $du\wedge dv$ is odd in $u$, which verifies regularity along the branch as well. By adjunction
$h^1(B,H|_B)=h^0(B,K_T|_B)\ge q-1>0$.
Now $\deg K_T|_B=m-l=2q+2-t-2l$. Applying Clifford to the two residual systems and Riemann--Roch on $B$ gives $0\le t\le6-2l$, $h^0(B,H|_B)\ge\max(n,n-3+t+l)$.
In particular $w\ge6$, so Subsection~\ref{sec:all-signedq-sub2} applies if $m>0$. If $m=0$, the minimal model has numerically trivial canonical bundle and the system descends. The only irregular possibility with $p_g>0$ is abelian, where a sign with anti two-form has just one anti differential.

Suppose $K_SE>0$. Put $u=\max(0,t+l-3)$ and $s=n-1+u$. The complete system $\lvert\cO_B(H)\rvert$ is birational of degree $w$ and dimension at least $s$. By Castelnuovo's inequality,
\[
 g\le\pi(w,s)=\sum_{i\ge1}\max\{0,w-1-i(s-1)\}.
\]
Write $v=s-1=n-2+u$ and $b=w-1-2v=1+t-2u$. Since $0\le t\le6-2l$, we have $1\le b\le4\le 2v$. Hence $\pi(w,s)=v+2b+\max(0,b-v)$. By $m=2g-2-w+l$ and \eqref{eq:all-signedq-3},
\[
\begin{aligned}
0&\le 2\pi(w,s)-2w+l-\lceil w/2\rceil\\
 &=5-3n+\lfloor 3t/2\rfloor+l-6u+2\max(0,b-v).
\end{aligned}
\]
If $u>0$, then $b\le3\le v$ and $\lfloor 3t/2\rfloor+l\le\lfloor3(u+3)/2\rfloor$, a contradiction. For $u=0$ we have $t+l\le3$ and $b-v\le t-1$. For $t=0,1,2,3$ the respective upper bounds are $8-3n,8-3n,11-3n,13-3n$. Thus $n=4$, $t=3$, $l=0$, $w=9$. Now $12\le m=2g-11$ and $g\le12$ imply $g=12$, $q=7$, $m=13$.

In the remaining case the determinant space of the seven anti-invariant forms on $B$ has dimension exactly six. Indeed $\deg K_T|_B=13$, and any seventh section would force $h^0(H|_B)\ge5$, contradicting Castelnuovo. The map $\bigwedge^2\CC^7\to\CC^6$ has a decomposable nonzero vector in its kernel by the projective dimension theorem. Thus the maximal line-generating dimension $j$ above is at least two. If $2\le j\le5$, the product of the two spaces of functions gives a space of the minimum possible dimension six, so the determinant system is composed with a pencil and is the pullback of a quintic rational normal curve. For the elementary equality assertion, successively take codimension-one subspaces vanishing at a general point in the second factor until it has dimension two. The product dimension drops by at least one each time, hence exactly by one by the lower bound. After scaling the resulting pencil to $1,x$, the first factor $V$ has $\dim(V+xV)=\dim V+1$. Intersect $V$ with $x^{-1}V$ and induct to see that $V$ is a scalar multiple of the consecutive powers of $x$. Now add its powers to the product with the original second factor. Each step must increase dimension by exactly one, giving the same description of the second factor. All ratios are on $B$ because the anti-invariant forms have the same character. As the degree of the determinant system is at most 13, $B$ would have a pencil of degree at most two. This contradicts birationality, since the moving part of a special degree-nine system of dimension three on a hyperelliptic genus-twelve curve is composed with the hyperelliptic pencil.

If $j=6$, the two-planes of anti-form evaluations in $(\CC^7)^*$ above $B$ projectivize to lines through a common point. The lines at the two lifts of a point of $T$ agree, by anti-invariance. For two general points of $T$ there is a general hyperplane section through both, in the sense that the incidence of ordered pairs and hyperplanes is dominant on both factors. Consequently the lines of the whole irreducible family are pairwise incident. Such lines either lie in a single projective plane or pass through a common point. Indeed take two distinct intersecting lines, and observe that a third meeting both is in their plane or passes through the intersection point. Both conditions are closed and the parameter space is irreducible. Containment in a plane, including a constant family of lines, would contradict independence of the seven forms. Therefore a common point exists. The six forms in the annihilator of this common line have generic rank one on $S$. By Castelnuovo--de Franchis and Stein factorization they come from a curve of genus at least six. The involution acts nontrivially on that curve, so a general fibre is mapped birationally, of $H$-degree at least three. This gives $K_SH\ge(2\cdot6-2)3=30>26$ by relative canonical nefness on the relatively minimal model. This excludes \eqref{eq:all-signedq-3}.

\subsection{The anti-invariant Albanese pencil and the low-degree exceptions}
Now suppose the anti Albanese image is a curve. In its Stein factorization the base $Z$ has genus $h\ge q$, and the involution is nontrivial on $Z$ by anti-invariance. Its general fibre is nonrational and maps birationally by $H$ since the only generic identification is by $\tau$, which moves the fibre. Thus $a=HF\ge3$, and
$m\ge(h-1)a$.
Here and throughout this argument the inequality for a positive-genus base follows from nefness of the relative canonical bundle on the relatively minimal model, with all exceptional corrections nonnegative. In particular $3(q-1)\le m$. The numerical alternatives of Subsection~\ref{sec:all-signedq-sub1} give $m\le2q+1$ in all cases. Indeed for a special restriction with $t=0$ one has $m=l=q+1$, whereas $t\ge1$ gives the stated bound directly. Thus $q\le4$. In the special case with $t\ge1$, \eqref{eq:all-signedq-3} would give $2q+1\ge m\ge9$ because $w\ge7$. Equality requires $q=h=4$, $a=3$, $m=9$, $w=7$. A general fibre is then elliptic since it is nonrational and of degree three. All relative canonical contributions have degree zero against $H$. After contracting the $H$-null exceptional curves this gives a relatively minimal elliptic surface with canonical class numerically proportional to $F$. By Hodge index $E F\le 2a/w<1$ for the nef isotropic $E$ of Subsection~\ref{sec:all-signedq-sub2}, contradicting $K_SE>0$. In the special case $t=0$, $m=q+1\le5$ already excludes \eqref{eq:all-signedq-3}. When nonspecial $m\le q$, hence $q=1$ and $m\le1$. This covers also Lemma~\ref{lem:signed-moving}, where $g=p\le1$, so the system is nonspecial. If $w<5$, then $w<2n-2$ and the system is again nonspecial. With $m\le1$ general type is impossible by Hodge index on the minimal model, whose hyperplane square is at least $2w\ge6$.

We have proved that in all cases $\kappa(S)\le1$. When the restriction is special and $m>0$, the construction \eqref{eq:all-signedq-2} is available and $K_SE=0$. Indeed the moving pencil and low-degree exceptions only arise in the nonspecial case.

\subsection{Elliptic minimal models}\label{sec:all-signedq-sub5}
Suppose first $\kappa(S)=1$, and use the elliptic fibration of its minimal model $S_0\to Z$, now writing $h=g(Z)$, $F$ for the fibre and $a=H_0F$ for the degree of the pushforward of $H$. The involution descends and acts on the base by $\beta$. Let $\chi=\chi(\cO_{S_0})\ge0$, and write $M_z$ for the fibre multiplicities. By the elliptic canonical bundle formula, the divisor of the chosen anti form downstairs on $S_0$ is
\displaybox{\sum_z (e_z M_z+M_z-1)F_z^{\rm prim},
       \qquad \sum e_z=2h-2+\chi,}
where $F_z^{\rm prim}$ is the full fibre divided by its multiplicity and the $e_z$ are nonnegative integers. Every blowup of multiplicity $b_i$ in the hyperplane system adds $b_i$ to the canonical intersection, so
\begin{equation}\label{eq:all-signedq-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 2m=(2h-2+\chi)a+\sum_{M_z>1}(a-a/M_z)+\sum b_i .$}
\end{equation}
An extra one-form on the elliptic fibres, meaning a global one-form independent of the pullbacks from $Z$, exists precisely when the irregularity exceeds $h$. Then the excess is one, the Albanese map is nonconstant on every fibre, and all fibres are smooth elliptic curves up to multiplicity. Any other Kodaira fibre is formed of rational curves and would have Albanese degree zero. In that case $\chi=0$, and the monodromy consists of translations on an isotrivial elliptic curve. The base orbifold loop relation implies that if there are any multiples then there are at least two. One justification is to restrict a relatively ample bundle of fixed degree to the smooth elliptic fibres, reducing the translation structure group to a finite torsion subgroup after choosing origins giving the fixed bundle. The local monodromy of a smooth multiple fibre is a translation of precisely the multiplicity order, by the cyclic base change and the local quotient model. The holomorphic two-forms in this case are exactly the products of the extra one-form with base forms, by dimension.

For the product description used below, choose an elliptic quotient $E'$ of the Albanese variety nonconstant on the general elliptic fibre by complete reducibility. Let $\psi:S_0\to E'$ be the corresponding morphism. Then $(f,\psi):S_0\to Z\times E'$ is finite since the reduced fibres are irreducible and the degree on each is positive. It is étale over $Z^\circ\times E'$ away from the multiple values, since there the maps of the fibres are translates of isogenies. The image of $\pi_1(E')$ acts transitively on a geometric fibre of the finite cover by connectedness of the elliptic fibres. It is abelian, thus regular and equal to its own centralizer. The image of $\pi_1(Z^\circ)$ lies in that same finite group of translations. Kill this latter image by a connected finite étale cover of $Z^\circ$ and complete to $C'\to Z$. Over the open set the resulting cover of the product is the product with a fixed isogeny $E\to E'$. Uniqueness of normalization over $C'\times E'$ identifies the normalization of the dominating component of the base change with $C'\times E$. This gives a finite surjection $C'\times E\to S_0$.

\subsubsection*{Nontrivial action on the base}
Suppose $\beta\ne1$, so $a\ge3$ by birationality on a general fibre. Assume first the hyperplane restriction is special. Any fibre with a positive coefficient in the canonical formula satisfies
\begin{equation}\label{eq:all-signedq-5}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle a/M_z\in\{1,2\}.$}
\end{equation}
Indeed at least one component of its total transform has positive $H$-degree. The associated divisor $E$ from \eqref{eq:all-signedq-2} is perpendicular to the general fibre, since it is proportional to the pullback of the minimal canonical divisor. Every component of $E$ is therefore vertical by nefness of the fibre class. Nefness and the fibre intersection matrix make it an integral sum of primitive fibres. Its $H$-degree two proves \eqref{eq:all-signedq-5} and if the fibre is exchanged with another the degree is one. In particular a supported fibre is multiple. If the primitive degree is one, at least one positive blowup multiplicity is required on the fibre. Indeed in characteristic zero the reduced primitive multiple fibre is a smooth elliptic curve or a cycle of rational curves of arithmetic genus one, on which a generated line of total degree one is impossible. This follows on the cycle by taking constants on all components of degree zero and identifying the endpoint values on the degree-one component. The same argument applies to an irreducible nodal fibre. Thus the total extra contribution in \eqref{eq:all-signedq-4} of every supported fibre beyond the basic $e_z a$ is at least two, and at least three for $a=3$.

If $2h-2+\chi>0$, there is at least one such extra contribution. Write $h'=g(Z/\beta)$. If there is no extra one-form then $h=q+h'$. For $h'\ge1$, \eqref{eq:all-signedq-4} gives $2m\ge6q+2$, impossible since $m\le2q+1$. For $h'=0$, a zero of the basic divisor cannot occur in an exchanged pair, nor with multiplicity two at a fixed base point. Otherwise the anti form is divisible by the pullback of a point from the rational quotient, giving a second independent anti form by multiplication by a rational function with that single simple pole. Therefore there are $2q-2+\chi$ distinct supported basic zeros. Each contributes at least six in \eqref{eq:all-signedq-4}, since the extra contribution is at least three for $a=3$ and at least two for $a\ge4$. Thus $6(2q-2+\chi)\le4q+2$. If $q\ge2$ this is impossible. For $q=1$ the only positive basic degree possible is one, $\chi=1$, with $m=3,t=1,l=0$. Equality requires $a=3$ or four. For $a=3$ there is a unique blowup with positive multiplicity one at the fixed fibre, since $M_z=3$. Its first centre is fixed, and an exceptional line of $H$-degree one fixed setwise must be fixed pointwise. This contradicts $l=0$. For $a=4$, $M_z=2$ and no positive blowup occurs there. The sign acts freely on this fibre, since at a fixed point a pulled-back base parameter is the square of a local equation up to a unit. Its square root would transform by a square root of minus one, impossible for an involution. Its generated invariant hyperplane bundle of degree two would descend to a generated line of degree one on the free quotient of this genus-one fibre, again impossible by the cycle argument.

If there is an extra one-form and positive basic degree then $\chi=0$, $h\ge2$. If the extra form is invariant, then $q=1$ by the product description, so already $2m\ge6+2$ is impossible. If it is anti then $h'=1$ and $q=h$, again by that description. The basic zeros are the $2h-2$ distinct ramification points of the degree-two map to the elliptic quotient. Each contributes at least six as above, impossible for $q\ge2$.

There remains basic degree zero. If $h=0$, positive anti irregularity gives an extra form and hence $\chi=0$, contrary to $2h-2+\chi=0$. For $h=1$ one has $\chi=0$, and existence of a two-form requires an extra one-form. Therefore $q=p=1$ by the product description, and the involution acts by opposite signs on the two independent one-forms. There must be at least two multiple fibres to have Kodaira dimension one. At a fixed base point, suppose the multiplicity is even and the primitive $H$-degree is two. Then the sum of the positive blowup multiplicities on this fibre is at least two. Indeed the sign acts freely by the same local square-root argument. Any positive centres come in pairs. In their absence the generated degree-two bundle descends to the genus-one quotient. An exchanged multiple fibre has primitive $H$-degree one. By \eqref{eq:all-signedq-4}--\eqref{eq:all-signedq-5}, for $a=4$ every multiple therefore contributes at least four, and for $a\ge5$ the contribution is at least four as well. Hence $a=3$, there are two multiples of order three, and each has precisely one positive blowup of degree one. Thus $m=3,l=0,t=1$.

This last case is also impossible. Here $p_g(T)=0$, $q(T)=1$, so Riemann--Roch gives $h^1(H_T)=3$. But $H_0^2=2w+2$, $K_{S_0}H_0=4$, hence $(H_0-K_{S_0})^2=2w-6>0$. There are no negative curves on this minimal smooth-multiple elliptic surface. Indeed a negative curve would pull back under the finite product cover just constructed to an effective divisor of negative square. On the product a nonvertical curve moves under elliptic translations, whereas each vertical curve has square zero. Thus the positive-cone class $H_0-K_{S_0}$ is nef and big. Vanishing gives $h^1(H_0)=0$. Two simple blowups can increase this dimension by at most two, whereas $h^1(H_T)\le h^1(H_S)$.

For a nonspecial restriction we have $m\le1$ in the only case left by the preceding two subsections. A positive basic degree in \eqref{eq:all-signedq-4} already contributes at least three. In basic degree zero the same elliptic translation description applies. There are at least two multiples, each costing at least $a/2$, again impossible. This does not use \eqref{eq:all-signedq-5}.

\subsubsection*{Trivial action on the base}
Now $\beta=1$. There must be an extra anti-invariant one-form, since $q>0$. Thus $\chi=0$ and the generic fibre action is inversion up to translation. The product description of the unique anti two-form gives $h=1$ and $p=q=1$. In particular all singular fibres on the minimal surface are smooth multiples. Each multiplicity is two because the local translation monodromy commutes with the fibre involution. Equivalently the local model has deck action $(x,u)\mapsto(x+e,\zeta u)$ with $e$ of the multiplicity order. The fibrewise inversion lifts with base coordinate fixed and commutes with the deck generator, so specialization of its translation parameter gives $2e=0$. Write $M\ge2$ for the number of multiples. Here $a$ is even and at least two.

For $a\ge4$ each multiple contributes at least two to \eqref{eq:all-signedq-4}. For $a=2$ each contributes one plus at least one positive blowup, since a generated degree-one bundle on the reduced elliptic fibre is impossible. Thus $m\ge2$, excluding a nonspecial restriction. In the special case the proof of \eqref{eq:all-signedq-5} applies to the multiples just as before, bounding $a$ by four. Let $R$ be the sum of the horizontal fixed curves on the minimal model. It has degree four over $Z$. On the product cover constructed above the involution over the identity of the base is $(z,x)\mapsto(z,d(z)-x)$ on the smooth open. The map $d$ to the elliptic curve extends across the omitted points by properness. Pass to a connected component of the pullback of multiplication by two along $d$ to choose a half of $d$, and translate the origin by this half. The four fixed sections on the resulting product are constant. Their sum is the pullback of $R$ as a divisor, since the equality holds over the smooth open and a finite map cannot contract a vertical curve to a point of $R$. The mixed component of the pulled-back class vanishes since inversion negates it. If $d_0$ is the degree of the product cover and $b_0$ the degree on a constant section, then $d_0 H_0^2=2ab_0$ and $d_0 H_0 R=4b_0$. Hence
$H_0R=2H_0^2/a$.
The horizontal fixed curves are disjoint and smooth on the minimal model by linearization. At each blowup their strict transforms have total multiplicity at most one at the centre. Thus their contribution to $2l$ is at least $2H_0^2/a-\sum b_i$, and $\sum b_i=2m-Ma/2$. Hence
$8-2t=2(l+m)\ge4w/a+Ma/2$.
For $a=2,4$ this gives $8\ge8-2t\ge\min(2w+M,w+2M)\ge10$, a contradiction.

\subsection{The abelian minimal model}\label{sec:all-signedq-sub6}
Suppose now $S_0$ is abelian. Then $p=q=1$. If the restriction to $B$ is special and $m>0$, then $t\ge0$, $w\ge6$, and Subsection~\ref{sec:all-signedq-sub2} gives a nef isotropic $E$ of degree two orthogonal to all exceptional curves. It is therefore pulled back from an effective isotropic divisor on the abelian surface. Such divisors move by translation as unions of parallel elliptic curves. A general such curve has $H$-degree at most two, hence exactly two and maps two-to-one to a line. Since the generic map identifies precisely the involution, the general elliptic translate is setwise invariant and the sign acts by inversion along it and trivially on the quotient. In particular the sign has fixed points on $S_0$. Let $R$ be their divisorial sum. By the product formula in Subsection~\ref{sec:all-signedq-sub5}, $H_0R=H_0^2$. Since $K_{S_0}=0$, the total blowup multiplicity is $2m$, so
\displaybox{2l\ge H_0^2-2m=2w+\sum b_i^2-\sum b_i\ge2w.}
This contradicts $m+l=4-t$.

If the restriction to $B$ is nonspecial, the only case with blowups of positive degree has $m=1$. Thus the multiplicities are two at one centre or one at each of two centres, possibly infinitely near. The transformed line bundle $H_0$ is ample, since its square is positive and it is nef. Its invariant sections subject to the point conditions form the given linear system. The linearization on $S$ is the pullback one, so the projection formula gives $H^0(S,H_S)^+=H^0(T,H_T)$. The equivariant direct image under the blowdowns imposes precisely the indicated multiplicities, including those at infinitely near centres. On $S_0$, $H^1(H_0)=0$, whereas $h^1(H_S)^+=h^1(H_T)=m=1$, by the quotient and Riemann--Roch. Thus the specified conditions on invariant sections must fail to be independent.

Suppose the involution is fixed-point-free. The two simple centres must be exchanged and the single invariant condition would have to be identically zero. Equivalently the descended ample line on the smooth bielliptic quotient has a base point. But in this case $l=0$, $w=2n+1$, and the descended line has square $w+1>4$. Apply Reider's base point criterion there to that line minus the numerically trivial canonical class. A base point would lie on an effective square-zero curve of degree one. Since the line is ample this curve is irreducible, of arithmetic genus one by adjunction, hence smooth elliptic (there are no rational curves on an étale abelian quotient). The inverse image on the abelian surface consists of parallel elliptic curves of degree one or two for the pulled-back line, since their total degree is two and their intersections vanish. Their translates sweep the surface. The involution preserves this direction, so a general translate maps to a smooth elliptic curve in the quotient. Indeed it is disjoint from its partner or is preserved with a free action. The degree of the image is at most two by projection. A line bundle of degree at most two on an elliptic curve cannot give a birational map. This contradicts generic birationality, since a general member of this covering family avoids the assigned centres and meets the open set where the map is an isomorphism onto its image. This excludes fixed-point-free sign with $m=1$.

Assume for now that there are fixed points on $S_0$. Use one as origin. Write the abelian surface as $(E_+\times E_-)/G$, $k=|G|=1,2,4$,
where the two elliptic factors are the sign eigencurves, and $G$ is the graph of an isomorphism of subgroups of their two-torsion. Indeed the addition map is an isogeny and its kernel is the common intersection, on which both signs agree. The sign acts by inversion on the second factor. The fixed divisor consists of $4/k$ translates of $E_+$, coming from the four two-torsion points of $E_-$. The line bundle upstairs splits as a product by invariance under sign. The involution must act trivially on all its fixed fibres, since the assigned sections have no fixed curve. Consequently the second factor descends under the elliptic quotient to $\cO_{\PP^1}(c)$. Introduce
\displaybox{Y=E_+\times\PP^1,\quad T_0=Y/G,\quad
 H_0|_Y=N\boxtimes \cO(c),\quad b=\deg N,\quad s=b/k,}
where the notation for $H_0|_Y$ means the pullback of its descent on $T_0$. On $S_0$ the square is $4cs$. The degree on an invariant elliptic fibre $E_-$ is $2c$. The dimension of invariant sections before the conditions is $(c+1)s$, by Künneth and descent through the free translations of $G$ on the first factor. Alternatively the identity has trace $(c+1)b$ and nonidentity traces vanish by holomorphic Lefschetz. In particular $b$ is even when $k>1$, since $N$ is invariant by the corresponding translations. When $k=4$, the integer $c$ is even if $4\mid b$ and odd if $b\equiv2\pmod4$. Indeed the commutator on $N$ of the two generating translations is $(-1)^{b/2}$ by the Weil pairing, and the corresponding projective involutions of $\PP^1$ lift to anticommuting matrices in $\mathrm{SL}_2$. The product commutator must be trivial.

We detail the interpolation facts used here and subsequently. $G$ acts on the second factor as a cyclic involution or the Klein four group. A nontrivial stabilizer has order two, and its orbit avoids the four branch points of $E_-\to\PP^1$ because $G$ acts freely on those four points. If $b>k$, evaluation of $N$ at the $k$ distinct points of any orbit is onto. Averaging thus supplies all sections of $\cO(c)$ on every vertical fibre of $T_0$. If $b>2k$, this works also for two fibres and first jets in the elliptic direction. When $c\ge k-1$, interpolation at a free orbit in $\PP^1$ similarly supplies the full restriction to any of the fixed elliptic curves.

We exclude the two remaining sets of point conditions.

\begin{enumerate}
\item If $k=1,b\le2$, the system already factors through a nonbirational map on the elliptic factor or has a fixed component. If $k=2,b=2$, the two eigensections of $N$ have disjoint degree-two zero orbits. At each of the two fixed directions on $\PP^1$, only one eigensection is visible. Thus there are at least two base points on $T_0$, hence four on $S_0$ away from the branch. These require strictly more than the available simple centres. If $k=4,b=2$, for each of the three length-two orbits in $\PP^1$, the restriction at one point uses only the corresponding one-dimensional eigenspace of $N$ under its stabilizer. Such an eigensection has a zero, hence again there are at least three base points downstairs. None of these possibilities gives a generated minimal system either.
\item If $k=4,b=4$, then $c\ge4$ since the available dimension is at least five. The $N$-sections split into four characters, whose zero orbits are disjoint. They descend to distinct degree-one bundles on $E_+/G$. At every point of $\PP^1$ at least two characters of $H^0(\cO(c))$ are visible by interpolation on the orbit, whose length is at least two. Thus the system is base-point-free. All remaining possibilities with $b\ge3$ are base-point-free by the preceding orbit interpolation.
\item A pair of exchanged simple conditions is independent on invariant sections precisely when their common image is not a base point. For a fixed centre, the differential of the sign on $S_0$ has eigenvalues $1,-1$. A single blowup with a degree-one remaining exceptional curve is impossible. The involution is nontrivial on that curve, whereas the map to a line would be injective. For two successive simple blowups, the second point must be the transverse eigenline of the first blowup, since at the tangent eigenline the same obstruction recurs. At the transverse eigenline the derivative condition is automatic by invariance in the normal coordinate. The only effective condition is the value at the fixed point, and the simultaneous sheaf of the two conditions has an invariant space of dimension one. Thus base-point-freeness again gives independence.
\item A double centre must be fixed. Its invariant jet conditions are the value and the tangent derivative along the fixed curve. They are independent if $c\ge k-1$ by the full restriction to the elliptic curve of degree $b\ge3$, or if $b>2k$ by jet interpolation. The remaining possibility is $k=4,c=1,2$. For $c=1$, dimension at least five gives $b\ge10$. For $c=2$, dimension and parity give $b\ge8$. In the equality case $b=8$, $N$ has four character spaces descending to distinct elliptic degree-two lines, at most one of which fails to separate the prescribed tangent. At the given free orbit on the second factor at least two characters are visible, since evaluations at distinct points for $\cO(2)$ are independent in pairs. Thus the invariant jet conditions are independent also here.
\end{enumerate}
This excludes all positive hyperplane blowup multiplicities. We may use the minimal model, with
\displaybox{n+1=(c+1)s,\qquad w=2cs,\qquad l=2s,\qquad g=1+(c-1)s.}
\subsection{Divisorial geometry for the split and glued products}\label{sec:all-signedq-sub7}
Suppose the sign has fixed curves. The map of $T_0$ has no point of rank zero, has rank two except at finitely many points, and embeds each fixed elliptic curve, with distinct images. In the cases $b>2k$ this follows directly from interpolation. For $b=2k$, evaluation on the first infinitesimal neighbourhood of a general elliptic orbit, of total length $2k$, is onto, failing by just one dimension when the divisor twice the given orbit belongs to $|N|$. This exception occurs over finitely many base points. Only one character is missing in the derivative after fixing the values. At a point of the projective line fibre this can cause rank drop only if its evaluation vector on the Veronese curve is in that single character space, a finite set since the curve spans and the group is nontrivial. The vertical differential never vanishes. For fixed curves use the full restriction when $c\ge k-1$. If $k=4,c=2,b=8$, at a free orbit at least two of the degree-two character systems are visible. Two distinct degree-two bundles on an elliptic curve separate points and tangents jointly, so this suffices on pairs with distinct base coordinates. For points over the same base use the vertical embedding. Distinct fixed curves cannot have the same image. For a general point on one such curve the induced system on the other separates it, using two base orbits when $b>2k$. When $k=2,b=4$, two distinct degree-two character systems visible at the free directions distinguish the base points, and the vertical system separates within the fibre. In the split case this is immediate.

We check the remaining gluings.

\begin{enumerate}
\item If $k=4,b=4$, then $c\ge4$ is even. Write the evaluating vector on the projective factor as $p(y)\in H^0(\cO(c))^*$ in character blocks. The joint vector on the product has blocks $s_i(z)p_i(y)$ with scalar elliptic character sections $s_i$. All four blocks of $p$ are nonzero on a free orbit by interpolation. At a shorter orbit exactly two are nonzero, and the first derivative supplies both complementary characters by interpolation of first jets on that pair. Away from the finitely many zeros of the $s_i$, the horizontal derivative is a diagonal vector with entries $(s_i'/s_i)p_i$. On a general free orbit, some block of dimension at least two has $p_i,p_i'$ independent, by nonconstancy of the ratio of two linearly independent binary forms in that block. The derivative can then be tangent to the vertical Veronese only if it is radial, impossible by the elliptic embedding of degree four. For each exceptional free direction it is not tangent identically in $z$ either. Logarithmic derivatives modulo common addition span all differences, by taking residues at the disjoint zeros. On a shorter orbit the two visible characters have nonconstant ratio and their derivative cannot lie in the complementary vertical tangent at general $z$. Where one $s_i$ vanishes the horizontal derivative uses the missing block for all free $y$, and the vertical projection to the remaining blocks is nonconstant. There is no rank-zero point, since at a shorter orbit the vertical derivative still has at least one surviving complementary block. This proves the asserted rank statement. The unique fixed curve has its full elliptic embedding by interpolation on the free orbit.
\item If $k=4,b=6$, then $c$ is odd and at least three. The two anticommuting generators, rescaled to square one, generate the two-by-two matrix algebra. Hence the two spaces of sections are copies of the unique two-dimensional projective module with multiplicities three and $(c+1)/2$, paired by the invariant contraction. In matrix form the evaluated tensor is $L(z)P(y)$ with sizes $3\times2$ and $2\times((c+1)/2)$. The elliptic matrix $L$ has rank two everywhere by interpolation of the four orbit points. The matrix $P$ has rank two at the free directions by the same argument. The derivative of $L$ modulo its column space is never zero. Otherwise first jets at all four orbit points would span at most four dimensions, while they span six by degree. Thus the horizontal derivative is independent of the vertical one on the free locus. On the shorter orbits the restriction uses the complete elliptic degree-three bundle on the quotient by the stabilizer, by interpolation on the two directions. This is an immersion, and the vertical derivative is independent because it transforms by the opposite character of the stabilizer in the two-dimensional module. Indeed write $P(y)=v\otimes p$ with $v$ in one eigenline and, modulo the radial term, $P^\prime(y)=v^\prime\otimes p^\prime$ with $v^\prime$ in the other. The rows $p,p^\prime$ are independent, since otherwise the values and first jets on the two-point orbit would span at most two dimensions, whereas interpolation gives four. The horizontal derivative has row factor $p$ and hence cannot absorb the vertical derivative. The fixed curve again has full restriction.
\end{enumerate}
For a point at which the map to projective space has rank $r$, the hyperplane sections singular there have codimension $1+r$ in the parameter space. Thus the finitely many rank-one defects off the branch give no divisorial contribution. Along the branch the differential of the pullback map has rank one everywhere by the embeddings of the fixed curves. The only divisorial sources of singularities on $S_0$ are therefore surface tangencies and tangencies to the branch curves. The former are simple by biduality and generic smoothness. To see that the surface dual is a hypersurface, a general pencil must have positive total Euler defect on the ruled quotient, namely $w+4g-4=(6c-4)s>0$. Thus there must be a divisorial critical locus, and the rank statements exclude contributions from any other source. The duals of the branch curves are distinct as prime divisors from this dual and from one another by biduality. A general point of the surface dual gives two exchanged nodes upstairs. For $c>1$ the general such member on $T$ is integral. Otherwise all vanishing cycles of the nodal pencil would be separating, implying $g=h^{1,0}(T)=1$ by invariant cycles. Its normalized preimage is connected by branching. For $c=1$ the member consists of a vertical fibre and a section, since the condition for a linear equation on a fibre to vanish identically is exactly the generic failure to give a section. There is one crossing and both components have connected inverse images. The residual branch has positive degree $4(s-1)$, since $n\ge4$ and $2s=n+1$. The two neck circles represent opposite homology classes when both are oriented as boundary components on the same side of the cut. At a general branch tangency the member downstairs is smooth by distinctness of the dual divisors and avoidance of the finitely many rank defects. Use local coordinates $(u,z)$ with branch $u=0$. The tangent member has equation $u=z^2$ after absorbing a unit, since the contact has order two. Pullback by $u=v^2$ produces one ordinary node, and the remaining branch points make its normalization connected. For a surface tangency with irreducible member downstairs the two exchanged necks are independent, since the normalization is connected. In the reducible case each is nonseparating and their difference is twice a nonzero class. At a branch tangency the involution exchanges the local branches and reverses the neck. Thus in each case the Picard--Lefschetz operator is nonzero on anti-homology. Each neck bounds a thimble in the surface and hence belongs to the kernel of the map to surface homology. The divisors just found exhaust the divisorial degenerations of the varying system. Indeed the fixed summand from $S_0$ has trivial monodromy, the two varying systems agree over the common open by Section~\ref{sec:all-signed}, and any additional discriminant divisor of the original fibration would have nonidentity meridian where the curve family is smooth. Writing $B_t$ for the number of surface tangencies and $B_j$ for the number of tangencies to the $j$-th branch component in a general pencil, we obtain
\displaybox{B_t=(6c-4)s,\qquad B_j=2b\quad\text{for each of the }4/k
                   \text{ branch components}.}
The latter follows from Riemann--Hurwitz for their elliptic pencils.

\subsection{The integral lattices in the product case}\label{sec:all-signedq-sub8}
Write $J=H_1(C,\ZZ)$, $U=H_1(S_0,\ZZ)$, and $V=\ker(J\to U)$. This map is surjective by integral Lefschetz for the ample curve, or by van Kampen for the pencil after attaching the nodal thimbles. The ordinary vanishing circles generate $V$ by the latter argument, including when the two nodes are simultaneous. Put
$M_0=(1-\tau)V\subset V^-$.
Choose the signed axes orthonormally. An arc of surface tangency has the form $\sqrt{y}(e_i\pm e_j)$, with $y$ the weight of the common transposition type. An arc of the $j$-th branch tangent is $\sqrt{2s_j}\,e_i$. A conjugate of the first meets a conjugate of each of the second. Their pairing is divisible by both weights by the parabolic calculation. Thus $s_j/y=1/2$ or 2, respectively called low and high in this section. Since all weights have gcd one, the possibilities are
\begin{enumerate}
\item $y=1$ and $s_j=2$ for every $j$.
\item $y=2$, $s_j\in\{1,4\}$ for every $j$ and $\min_j s_j=1$.
\end{enumerate}
Using rational labels $e_i/\sqrt y$ in the evaluation pairing, the associated rational isomorphism from $\Lambda$ to $V^-_\QQ$ multiplies the symplectic form by $2/y$. Indeed the curve of labels on the pencil of directions is $C$ and the signed sum has precisely that trace coefficient. No integral lifting assertion is required. Rationality follows by adding or subtracting incident signed arcs divided by $y$. One may also use a multiple of the label throughout and divide the resulting map on homology.

At the two exchanged nodes let $a_i=\delta_i-\tau\delta_i$ for a neck circle $\delta_i$. At a fixed node use the anti circle $\delta$. On the anti part the Picard--Lefschetz coefficients are respectively $1/2$ for $a_i$ and one for $\delta$. The same formulas hold with $a_i=2\delta_i$ for the reducible surface tangency at $c=1$. Let a primitive generator of weight $s'$ map to $u$ times the indicated rational axis, whose Picard--Lefschetz coefficient is $h'$. Since the rational comparison multiplies pairings by $2/y$, the equality of the two transvections gives $u^2=(2/y)s'h'$. Thus for a surface tangency $s'=y$, $h'=1/2$ and $|u|=1$. At a branch tangency $h'=1$ and $|u|=1$ or $2$ according as $s'=y/2$ or $2y$. The axes are therefore $a_i$, and $\delta$ or $2\delta$, up to signs. Let $I=\{j:s_j=y/2\}$ and let $\mathcal D_j$ denote the set of transported vanishing circles of type $j$. Integral generation identifies the image of $\Lambda$ with
\[
M_I=M_0+\sum_{j\in I}\langle\mathcal D_j\rangle_{\ZZ}\subset V^- .
\]
For an involution lattice $P$ write $A^\pm(P)=P^\pm/(1\pm\tau)P$. By the calculation of Section~\ref{sec:all-signed},
\[
 A^+(J)=0,\qquad
 A^-(J)=\{x\in\FF_2^{4s}:\textstyle\sum_i x_i=0\}/\langle(1,\ldots,1)\rangle .
\]
Indeed the transfer from the quotient is primitive and equals $(1+\tau)J$, and the mod-two pairing in the second space is the dot product.
Both $A^\pm(U)$ have dimension $e=2-\log_2 k$ by the explicit product gluing. Apply the cohomology sequence of $0\to V\to J\to U\to0$ with alternating maps $1-\tau$ and $1+\tau$. The vanishing of $A^+(J)$ and the surjectivity proved below give
\displaybox{0\longrightarrow A^+(U)\longrightarrow V^-/M_0
    \longrightarrow A^-(J)\longrightarrow A^-(U)\longrightarrow 0 .}
For the right surjectivity note that paths joining branch points from different components give the differences of their half-periods in the anti elliptic factor, modulo the gluing subgroup. These span the quotient of its two-torsion by $G$. Explicitly lift a connecting path to $E_+\times E_-$. The difference of the path and its transform gives twice the displacement on the second factor. Thus the endpoint map has the claimed image. This proves $\dim V^-/M_0=4s-2$, and also $J^-\twoheadrightarrow U^-$ integrally, since the ordinary difference images already map onto $(1-\tau)U$.

If $I$ is nonempty, $M_I/M_0$ contains the full initial group $A^+(U)$. Its image in endpoint space is exactly the subsets supported on $I$ with even count on each member of $I$, modulo the all-points identification. To check both facts choose a general pencil. The inverse image on a fixed elliptic curve of a tree of paths to the simple branch values gives a connected graph, with the two moving sheets at each simple ramification forming an edge. The other lifts ending at unramified points can be pruned. The complementary discs show that the graph generates first homology as well. The transported vanishing arc is of the form $(1-\tau)\gamma$ for a path on $C$ between the endpoints, and $\gamma$ in $S_0$ is homologous relative endpoints to the indicated edge on the fixed curve. Indeed transport the lifted vanishing path along the thimble until it collapses, its endpoints travelling along the fixed locus. A sum along a loop in this graph therefore gives a difference of a closed chain whose projection ranges over the first homology of that fixed translate of $E_+$, namely all of $U^+$. These are precisely the connecting images from $A^+(U)$. Connectivity gives the stated endpoint span. Conversely every branch arc has the required endpoints. Put $a_I=\dim(M_I/M_0)$. Then $a_\varnothing=0$. Put $\epsilon_I=1$ if $I$ consists of all components and $b$ is even, and $\epsilon_I=0$ otherwise. For $I\ne\varnothing$,
\begin{equation}\label{eq:all-signedq-7}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle a_I=|I|(b-1)+e-\epsilon_I.$}
\end{equation}
The absolute Pfaffian, or volume, of $J^-$ is $2^g$, by the invariant lattice calculation above. Its fixed elliptic sublattice, from $H^1(S_0)^-$ by restriction and Poincaré duality, has volume $b$. Indeed the anti-invariant forms are pulled back integrally from the quotient elliptic curve $E_-/G$, with connected fibre $E_+$, and the map of $C$ to this elliptic curve has degree $b$. Under $J^-\to U^-$ the fixed elliptic sublattice has index $b^2/k$ in the target, since the further projection to $H_1(E_-/G)$ sends $U^-$ to an index $k$ lattice and sends the restricted elliptic cohomology to $b$ times the full lattice. The orthogonal sum of $V^-$ and the fixed elliptic sublattice thus has index $b^2/k$ in $J^-$. Its volume is both $b\,\operatorname{vol}(V^-)$ and $(b^2/k)2^g$, giving $\operatorname{vol}(V^-)=b2^g/k$. In the notation of the Riemann--Roch test the polarized volume of the integral variation is
\displaybox{d=s\,2^{g+4s-2-a_I}(y/2)^n.}
\subsubsection*{The split rank-four denominator test}
The fixed parabolic space is split of rank four over $\QQ$. In fact blowing up the base points on $S_0$ of a general pencil adds $w$ pairs of exceptional curves. There are no anti vertical components in degree two. Even for $c=1$ both components over a surface tangency are invariant. Consequently the parabolic cohomology on the line with anti fibre coefficients agrees with this anti second cohomology by the surface Leray argument in Section~\ref{sec:all-signedlattice}. The constant anti fibre summand contributes zero on the projective line. The signed exceptional differences are the signed permutation system $W$ as the pencil varies. The remaining summand is $H^2(S_0,\QQ)^-$, fixed, and the pairing there is a nonzero scalar multiple of intersection by the polarization scaling. This is the tensor product of the rational first cohomologies of the two elliptic factors, with the product of their alternating forms. It has a rational isotropic plane.

Use $H_{\rm fix}$ from \eqref{eq:all-ineq-8} in Section~\ref{sec:all-ineq}. If $v_2(\Delta_{H_{\rm fix}})\le -j<0$, then
\begin{equation}\label{eq:all-signedq-9}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle v_2(d)\ge n\lceil j/4\rceil.$}
\end{equation}
Indeed extend a basis of a saturated isotropic plane to a lattice basis. The determinant is the square of the determinant of the off-diagonal two-by-two block. Thus some isotropic lattice vector $u$ pairs with a lattice vector $x$ with valuation at most $-\lceil j/4\rceil$. The corresponding integral lifts in the perpendicular of the fibration class have these same pairings. Write $P(s)=R(2s)$ as in Section~\ref{sec:all-ineq}. Choose lifts orthogonal to the section line class. The topological index gives $P(q(x+tu)/2)\in\ZZ$ for $t\in\ZZ$. Since $q(u)=0$, the argument of $P$ is affine with slope $q(x,u)$. The $n$-th finite difference is therefore $d\,q(x,u)^n\in\ZZ$, proving \eqref{eq:all-signedq-9}.

Write $S_{\rm loc}$ for the subgroup of the polarization kernel generated by the primitive axes divided by their weights. Then $\Delta_L=\prod s_i/|S_{\rm loc}|^2$ by the integral parabolic formula. The lattice of $W$ contains all transported arcs. To see that the surface tangency graph is connected, intersect $T$ with a general hyperplane $B$ and take a general pencil on that curve. This gives a connected simply branched cover, whose transpositions act transitively. Indeed the map of $B$ is birational and immersive by Subsection~\ref{sec:all-signedq-sub7}, avoiding the finitely many rank defects. Biduality gives simple tangencies. All signs can be changed by conjugating a branch arc.

If $y=1$, all components are high. Then $S_{\rm loc}=M_{\rm all}/M_0$ since the surface axes are not divided and the high axes give the circles $\delta$ after division. Thus $v_2(\Delta_L)=8s-2a_{\rm all}\ge4$. The arc lattice contains the ordinary $D_w$ lattice by connectivity, so $v_2(\Delta_{W_{\ZZ}})\le2$. The ratio of discriminants and \eqref{eq:all-signedq-9} give
$n\le v_2(d)=v_2(s)+2s$.
If $c=1$, the quotient curve has genus one and the entire invariant homology is fixed. Hence $V$ is anti and $M_0=2V$. Half the curve intersection on this lattice is even-valued, impossible for a primitive polarization. If $c\ge2$, then $v_2(s)\ge(c-1)s-1$, with $(c+1)s\ge5$ and $s\ge1$ integral or half-integral. This leaves only $c=s=2$. Indeed nonintegral $s$ has valuation minus one, and for integers $s\ge3$ one has $v_2(s)<s-1$.

Suppose $y=2$ and three branch components are high. Necessarily $k=1$, $s=b$, and exactly one component is low. Write $J'$ for the set of high components. In this case $S_{\rm loc}=(\tfrac12 M_{J'})/M_I$. Indeed the surface axes are divided by two, the high circles occur with coefficient one half, and the low circles are already integral. Thus $\log_2|S_{\rm loc}|=2n+a_{J'}-a_I=2n+2(b-1)$. It follows that
$v_2(\Delta_L)=(6c-4)b+12b-2(2n+2b-2)=w+8$.
The low arcs include all $\sqrt2 e_i$, so $v_2(\Delta_{W_{\ZZ}})\le w$. Thus \eqref{eq:all-signedq-9} gives $v_2(d)\ge2n$, contradicting $v_2(d)=v_2(b)+(c+2)b-2$.

\subsection{Simultaneous nodal tests in the product case}\label{sec:all-signedq-sub9}
We apply Lemma~\ref{geo:joint} to the following nodal curves. Each curve downstairs will be smooth or a reduced normal crossing union, immersed at all crossings as a divisor on the abstract smooth surface $T$. Its preimage upstairs has just pairs of exchanged nodes at the crossings, away from the branch curves, and possibly fixed nodes at ordinary double contacts with the branch curves. For a nodal member defined by a section $s$, let $v\in H^0(T,H)/\CC s$ be a first-order deformation. Choose analytic coordinates $x,y$ at a node $o$ of the pullback so that the local equation is $xy=0$. The induced smoothing class in $\cO_{S_0,o}/(x,y)$ is $v(o)$ up to a unit. This linear form is nonzero by generation. In a small polydisk in the system around this curve each node thus gives a smooth analytic discriminant branch, with the two exchanged nodes giving the same branch. There are no other local branches by compactness and smoothness elsewhere. Two distinct node orbits cannot give the same analytic branch. Otherwise the general member along its open smooth part would still have singular points in both disjoint collections of Milnor balls. This contradicts the single orbit at a general point of each global discriminant prime proved in Subsection~\ref{sec:all-signedq-sub7}. The same argument uses Subsection~\ref{sec:all-signedq-sub10} in the free case. Choose disjoint Milnor balls for the nodes. The family on the complement of their interiors is a proper submersion with boundary over the polydisk. Hence it is topologically trivial there. In the $i$-th ball the parametric Morse lemma gives $x_i y_i=t_i$, where $t_i$ is a local equation of the associated discriminant branch. Each loop therefore acts by the product of the Dehn twists about the disjoint necks with exponents equal to the winding numbers of the $t_i$. In particular the local monodromies commute, even when the $dt_i$ are linearly dependent. At a smooth point of the $i$-th branch off all the others, a positive meridian winds once in $t_i$ and zero times in every other smoothing parameter. Connecting back to the reference fibre using the trivialization off the balls identifies the moving vector up to sign with the corresponding vector in Subsection~\ref{sec:all-signedq-sub8}. Thus the actual primitive generators in $M_I$ are $\delta_i-\tau\delta_i$ for exchanged nodes and $\delta$ or $2\delta$ for low or high contacts, respectively. All these vectors are fixed by every local loop, since the necks are disjoint. Section~\ref{sec:all-torus}, specifically Lemma~\ref{geo:joint}, now makes their integral span saturated in $M_I$. This application requires no independent choice of the smoothing parameters.

Write $L$ for the disjoint union of neck circles in the smoothed curve $C$. By exactness the relations in $H_1(L,\QQ)$ are the image of the boundary map from $H_2(C,L,\QQ)$. Cutting along $L$ identifies the latter group with the direct sum of the relative top homologies of the cut components, so the relations are generated by their oriented boundary sums. When this graph of components is connected the only dependence among the boundary sums is their total sum, since the coefficients of a dependence have to agree across each edge. In particular if every component is invariant, its boundary sum is invariant since the involution preserves the complex orientation. No nonzero anti-invariant combination can be a relation. If there are exchanged components, the anti relations are generated by the differences of their two boundary sums, by projecting with $(1-\tau)/2$ over $\QQ$. For an invariant component or invariant subunion $R$, orient all crossing circles from $R$ towards its complement, with paired orientations carried to one another. Then the vector
\begin{equation}\label{eq:all-signedq-10}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle u_R=\tfrac12\sum (\delta_i-\tau\delta_i)
                         =\sum\delta_i$}
\end{equation}
is in $V^-$, where the sum uses one circle of each exchanged pair between the two sides. All circles bound thimbles in $S_0$. The second equality follows from the boundary relation. Its image in $A^-(J)$ is exactly the subset of endpoints on $R$, including both near each contact on $R$. To see this, smooth the internal nodes and use the subsurface cut out by the external necks. Intersect the right side of \eqref{eq:all-signedq-10} modulo two with a path difference joining two branch points. Each crossing of its projected path with the boundary contributes once, so the answer is one precisely when the endpoints are on opposite sides. The endpoint pairing in Subsection~\ref{sec:all-signedq-sub8} is nondegenerate. A fixed contact circle by itself has the two nearby endpoints as its image. When $I$ is nonempty these endpoint tests completely determine membership in $M_I$ for a vector of $V^-$, by \eqref{eq:all-signedq-7} and the preceding exact sequence.

\subsubsection*{The last case with all components high}
Here $c=s=2$, and $(k,b)=(2,4)$ or $(4,8)$. In the first case take both constant directions fixed by the projective involution, in the second take a single short orbit of length two. Their union on $Y$ descends to one or two disjoint horizontal curves on $T$. Its inverse images on $S_0$ are connected over each such curve, since the stabilizer translation exchanges the two elliptic points over a fixed direction. The horizontal divisor can be completed to a hyperplane divisor by adding two general vertical fibres. Indeed the remaining bundle has trivial restriction to every projective-line fibre and hence comes from a degree-two line on the elliptic base. Take a reduced member of this degree-two pencil. All upstairs components are invariant. Each horizontal component $R$ has empty endpoint subset, hence $u_R$ lies in the initial group $A^+(U)$ modulo $M_0$. This group has dimension zero for $k=4$, one for $k=2$. There are two horizontal components for $k=2$ and one for $k=4$, strictly more than the corresponding dimension of $A^+(U)$. Thus some nonempty sum of their vectors lies in $M_0$. Each horizontal component meets the vertical fibres and no crossing belongs to two horizontal components. Consequently the sum has a coefficient of absolute value $1/2$ on an independent axis, contradicting saturation.

\subsubsection*{All components low}
For $k=1$ take a grid of $b$ distinct vertical fibres and $c$ distinct horizontal constant sections disjoint from the branch, using the two factor systems. The horizontal components lift to exchanged pairs. Accordingly the anti relations on the axes are precisely the sums, one for each horizontal row, of the $b$ crossing axes in that row oriented towards the vertical components. Take $R$ to be two vertical fibres. Its endpoint subset has two points from each branch component and therefore $u_R\in M_I$. Its coefficients in any row are half-integral at two crossings and integral at the others, so no rational row relation can turn these into all integers, as $b\ge3$.

For $k=4,b=4$ we have even $c\ge4$. Take as $R$ one horizontal curve descending from an orbit of length two as in the preceding all-high case. The residual class pulls back to $N\boxtimes \cO(c-2)$, with its induced linearization. It is ample and generated on $T$. Indeed $c-2$ is even and at least two, so the four elliptic character sections have disjoint zero orbits, and at least two projective characters are visible at every direction by separation of two distinct points in the orbit. A general residual member is smooth connected, intersects $R$ transversely, and meets the branch transversely in four points. The lift of $R$ is connected by the order-two stabilizer, and the residual lift is connected by branching. Thus $u_R$, with empty endpoint subset, gives the contradiction on independent axes.

In the remaining cases with $k>1$ remove one vertical fibre and take a general residual curve. The residual is smooth and connected, intersects that fibre transversely at $c$ points away from the fixed curves, and meets all branch components transversely. We give interpolation details below. The inverse images of both components are connected by branching. For $R$ the vertical fibre there are $k$ endpoints from each branch component, an even number. Again $u_R\in M_I$ and the independent axes contradict saturation.

For the claimed residual construction the new elliptic degree is $b'=b-k>0$. If $b'>k$ orbit interpolation gives generation, also on the chosen fibre. For $k=4,b'=4$, $c$ is even and at least two. The four characters of the elliptic sections have disjoint zero orbits as in Subsection~\ref{sec:all-signedq-sub6}. At every projective direction there are at least two visible characters, since $\cO(c)$ separates two points of the orbit. Hence there are no base points. The only remaining cases are $k=2,b'=2$ or $k=4,b'=2$. For the former $c\ge2$ and for the latter $c\ge3$, since $n\ge4$. Interpolate on each projective orbit. At a free direction the full elliptic degree-two system is visible. At a short orbit the restriction is the eigenspace of the corresponding stabilizer and has two distinct zeros on the elliptic factor, translated by the nontrivial two-torsion element. Thus there are finitely many base points, away from the branch, and a general member is smooth there by the simple zeros. In every case Bertini gives smoothness and transverse intersection with the branch, and ampleness gives connectedness. On the chosen vertical fibre the residual system has no base points for general choice of that fibre. For the two exceptional cases with $b'=2$, let $z\in E_+$ be a lift of the point defining the removed fibre and let $G_+$ be the translation subgroup on $E_+$. A base point over this fibre at a short direction with stabilizer generated by $e$ would force
\[
 N\simeq\cO_{E_+}\left(\sum_{u\in G_+}[z+u]+[z]+[z+e]\right),
\]
after choosing the lift at that base point. Indeed the residual eigensection has its two zeros at $z,z+e$. In the elliptic Picard variety the right side varies as $(k+2)z$ plus a constant. For each of the finitely many possible $e$ this equality holds at only finitely many $z$. Bertini on that fibre gives the crossing assertion.

\subsubsection*{Both high and low components}
By Subsection~\ref{sec:all-signedq-sub8} we need only $k=1$ with one or two high components, or $k=2$ with one high component. Suppose first $b$ is even. Choose a smooth quotient curve with exactly simple double contacts along every high branch component, and transverse to the low components. Its lift has connected normalization by the low points. The sum of the high contact circles belongs to $M_I$, since its endpoint set consists of all high endpoints, equivalent to all low endpoints, even on every component. This is half the sum of the independent axes $2\delta$.

If $b$ is odd then $k=1$. Split off one general vertical fibre $R$, and impose the same contacts on the residual curve of even elliptic degree $b-1$. Choose the crossings transverse and away from all branch points. Both normalizations upstairs remain connected. Now take $u_R$ plus the sum of the residual high contact circles. Its endpoints are equivalent to the residual low endpoints, even on every component. Again this vector belongs to $M_I$ and is outside the span over the integers of the independent axes.

In the product case denote the even residual degree by $d'$ (equal to $b$ if $b$ is even). Prescribe at the one or two high constant directions squares of sections of elliptic square roots of the residual $N$. Choose reduced disjoint zero divisors, avoiding the coordinate of any vertical component removed earlier. For degree two one can choose distinct square roots among the four, with distinct single zeros. For general removed coordinate $z$, coincidence with one of these zeros would imply $N=\cO(3z)$ in the only exceptional degree $b=3$. Interpolate the prescribed values by polynomials of degree $c$. If there are free coefficients, the variation consists of the product of the prescribed linear factors times arbitrary sections of the residual external product of projective degree $c$ minus the number prescribed. This residual product is generated since $d'\ge2$. Hence the span of one interpolant and the variations has base locus precisely the prescribed contacts. At each such point the product of linear factors has a simple zero in the normal direction, so the additional requirement of a zero normal derivative excludes a proper affine hyperplane of coefficients. Avoiding the finitely many such hyperplanes and applying Bertini off the contacts gives smooth curves with transverse low restrictions. It also gives simple crossings on any removed vertical fibre, by base-point-freeness of the span there. If there are no free coefficients then $c=1$ and two values are prescribed. The resulting curve is a graph, since the two squares have no common zeros. Every low restriction is a combination with two nonzero coefficients of the squares. For a general choice of their relative nonzero scalar these have only simple zeros by the generated pencil, and avoid the removed vertical coordinate.

For $k=2$ prescribe the square at one free direction in the high orbit and its forced translate at the other. For $c\ge2$ these restrictions are available by averaging and interpolation. The remaining variation has projective degree $c-2$ and is generated by the elliptic orbit interpolation $b>k$, including when $c=2$. This gives the required Bertini and normal derivative statements. For $c=1$, one has $b\ge6$. Choose a square-root section $f$ of degree at least three. It can be chosen with simple zeros disjoint from their translate, since evaluation at each pair of distinct translated points is onto. This gives a smooth graph upstairs on $Y$. A low restriction has equation $A f(z)^2+B f(z+e)^2=0$ in local trivializations with nonzero coefficients and $e$ the nonzero translation. At every zero the derivative in the varying section is nonzero by the same evaluation surjectivity. Generic smoothness gives simple zeros simultaneously for the finitely many low directions. This completes the mixed case and the fixed-curve product analysis.

\subsection{The free abelian sign}\label{sec:all-signedq-sub10}
We finish the case deferred in Subsection~\ref{sec:all-signedq-sub6}. Here $m=l=0$, $w=2n+2\ge10$, and $S=S_0$ is abelian with a free anti-symplectic involution. The complete system on the smooth quotient $T$ is ample and generated. Its map has rank two except at finitely many points and never has rank zero. Indeed apply Reider to $H_T-K_T$, numerically $H_T$ since the quotient is étale. Every length-two infinitesimal failure lies on an effective isotropic curve of degree two. The instability proof in Subsection~\ref{sec:all-signedq-sub2} works verbatim, since a generated ample bundle cannot have degree one on any curve of this surface with no rational curves. This also gives irreducibility of the degree-two curve. It is smooth elliptic by adjunction. There are only finitely many such curves. A positive-dimensional family would sweep the surface, contradicting generic birationality, since the full system maps each of these curves two-to-one to a line. Their Hilbert polynomial is fixed, so dimension zero gives finiteness. A failed tangent direction must be tangent to one of these curves at one of the finite ramification points of its degree-two map. Hence the deficient directions form a finite set, which also excludes a point of rank zero.

As a consequence only the general surface tangencies can contribute a discriminant prime. They give a single ordinary node downstairs by biduality and generic smoothness. There must be a critical prime since the anti variation has nontrivial monodromy and singularities away from the full-rank locus have codimension at least two. Its two exchanged nodes upstairs act nontrivially on the anti variation for the same reason. The nodal weight is one, since there is only this prime and the primitive axes generate. Thus by the same comparison as Subsection~\ref{sec:all-signedq-sub8} the actual lattice at a smooth $C$ is
$M_0=(1-\tau)V$.
For rational labels in the trace comparison one can take sums and differences of the signed transposition arcs over the rationals. Their span is $W$ by absolute simplicity and their coordinates have integer entries in the orthonormal signed basis.

Let $E_+,E_-$ be the elliptic eigencurves of the linear part of the sign. As before $S_0=(E_+\times E_-)/G$ for a graph of gluing order $k$. Up to translating the origin along the negative factor the sign lifts to
$(z,u)\longmapsto(z+t,-u)$.
Here $t\in E_+[2]$, since the square translates by $(2t,0)$ and the gluing graph has injective projections. Freeness says $t$ is outside the projection of $G$, so $k=1,2$. The hyperplane bundle pulled back to the product is $N_b\boxtimes M_a$ of degrees $b$ and $a$. Indeed the mixed homomorphism between the elliptic factors is negated by the linear part of the involution and unchanged by translations, hence zero. The bundle $N$ is invariant by $t$, so $b$ is even. Both degrees are at least three, since a general translate of either factor on $S_0$ is sent to a distinct translate by the involution and therefore maps birationally by the system. Thus $b\ge4$, and for $k=2$ also $a\ge4$ is even by invariance by the second gluing translation.

For the nodal members below the same local proof as in Subsection~\ref{sec:all-signedq-sub9} applies. Each orbit consists of two nodes exchanged by the free involution, and the meridian has primitive generator $\delta_i-\tau\delta_i$ in $M_0$ by the weight-one comparison. The only lattice bound now needed is
\begin{equation}\label{eq:all-signedq-11}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \dim_{\FF_2} V^-/M_0\le1-\log_2 k.$}
\end{equation}
In the notation of Subsection~\ref{sec:all-signedq-sub8} one has $A^-(J)=0$ for the connected étale double cover of curves. Indeed the image on homology downstairs is the kernel of the nonzero double-cover character, of index two. The invariant lattice upstairs is the primitive closure of the pullback with index two, so its determinant is $2^{2g-2}$. The anti lattice has that same determinant and rank $2g-2$, and $(1-\tau)J$ equals twice its dual, proving the assertion. It follows that $V^-/M_0$ is the cokernel of $A^+(J)\to A^+(U)$. The latter target has dimension $2-\log_2 k$ as in Subsection~\ref{sec:all-signedq-sub8}. The image contains the nonzero class of $2t$, where $t$ here is represented by a half-period. To see this, join a point of $C$ to its partner by a path and add its translate to form a closed invariant cycle. Lift the first path to the product universal cover. The horizontal displacement is $t$ up to a lattice vector and a gluing translation, and the two vertical displacements cancel in the sum. Twice the lattice or gluing ambiguity belongs to $(1+\tau)U$. Since $t$ is outside the gluing subgroup, its doubled displacement gives a nonzero class. This proves \eqref{eq:all-signedq-11}.

Take a horizontal curve from any two-torsion point of the negative factor. Its orbit under $G$ descends to an invariant elliptic curve on $S_0$. For $k=1$ use two distinct such curves, for $k=2$ just one. Remove their descended divisors on $T$ from the system. The residual bundle pulls back to a product of degrees $b$ and $a-2$. If $a\ge4$, a general residual has smooth connected inverse image on $S_0$, transverse to these chosen curves. For $b>2k$, interpolate $N$ on the orbit of the group of $2k$ translations generated by $G$ and $t$, then average to get the full vertical system of degree $a-2$ everywhere. This gives generation. In the remaining case $k=2,b=4$, split $N$ under the full two-torsion translation group into four one-dimensional character spaces with disjoint simple zero divisors. Such a linearization exists by descent of $N$ to degree one on the quotient. The residual product linearization then supplies the inverse character action on the second factor. At every vertical coordinate some character is visible, and at a general coordinate at least two are visible, because the gluing translation on the elliptic factor has two eigenspaces of sections, both nonzero by descent. Thus any base points are isolated and a general member is smooth there by the simple zeros of the elliptic sections on the first factor. On each chosen horizontal curve the same argument gives transverse intersection, including at any base points. Bertini away from the base points and ampleness give the claim. In this configuration the crossing axes are independent, all components being invariant. The vectors \eqref{eq:all-signedq-10} from the chosen horizontal components lie in $V^-$. By \eqref{eq:all-signedq-11} a nonempty sum belongs to $M_0$, contradicting saturation.

Lastly $a=3$ implies $k=1$. The symmetric degree-three bundle on $E_-$ has sum a two-torsion point. Choose three distinct two-torsion points with this sum, by omitting the indicated point from the set of four. The resulting three invariant horizontal curves can be completed by a sum of vertical pairs. The residual degree $b$ on $E_+$ descends under translation by $t$ to degree $b/2\ge2$, so choose a reduced divisor there. The only anti relations are the three-crossing sums in each vertical pair, by the boundary description in Subsection~\ref{sec:all-signedq-sub9}. By \eqref{eq:all-signedq-11} some nonempty subset of the first two horizontal vectors of \eqref{eq:all-signedq-10} sums into $M_0$. Its coefficients in each vertical column have both integral and strict half-integral entries. No relation can make these all integral. This last contradiction completes the exclusion for $q>0$ under the signed surface inputs and birationality for $n\ge4$.

\section{The signed K3 case with fixed-point-free involution}\label{sec:all-enriques}

We exclude the case of an Enriques quotient by computing the discriminant of the fixed lattice.

Assume $n\ge4$. Continue the notation of Section~\ref{sec:all-signed} with $q=0$ and minimal K3 surface $S$, and suppose its involution is fixed-point-free. The quotient $T$ is Enriques. Let $T_0$ be the contraction of the $H$-trivial curves, so that it is normal even if its projective image is not. The exceptional curves are ADE configurations by adjunction and negative definiteness. Contract their lifts on $S$ to obtain $S_0$. Each exceptional tree splits into two copies, since a tree of smooth rational curves has no connected nontrivial étale cover. Thus $S_0\to T_0$ is again étale. The quotient curve has genus $n+1$ and $w=H^2=2n$.

\subsection{Linear system details}
The morphism defined by $|H|$ is birational onto its image by Section~\ref{sec:all-signedproof} and Lemma~\ref{lem:signed-system}.

\begin{lemma}\label{lem:signed-enriques-immersion}
The differential of the morphism given by $|H|$ has rank two outside the contracted curves and a finite set.
\end{lemma}
\begin{proof}
Suppose that a length-two tangent scheme $Z$ at a very general point $x$ of an uncontracted curve $D$ fails to impose two conditions. Write $K=K_T,\ J=H-K$. Since $H=K+J$ is generated, $Z$ satisfies Cayley--Bacharach for $H$. The Serre construction gives a rank-two bundle $F$ with a section vanishing precisely on $Z$ and
\displaybox{c_1(F)=J,\qquad c_2(F)=2,\qquad
        \chi(\End\,F)=H^2-4\ge4 .}
Stability for any ample slope would give $h^0(\End\,F)=1$, $h^2(\End\,F)=\dim\Hom(F,F(K))\le1$,
a contradiction. Choose a saturated line $\cO_T(J-E)\subset F$ of at least the same slope for $H+\epsilon A$ with $A$ ample and $\epsilon>0$ small. The quotient is $\mathcal I_W(E)$ with $W$ of finite length. The image of the section is nonzero since the section has no divisorial zeros and the subline has positive slope. Its divisor $E$ contains $Z$. Since $AE\ge0$, choosing $\epsilon AJ<1$ gives $2HE\le H^2$ by integrality. Put $a=HE>0$. The Chern formula and Hodge index give
\displaybox{a-2\le E^2=a-2+\operatorname{length}(W)
                    \le a^2/H^2\le a/2.}
Thus $a\le4$, and $a=3$ is impossible by evenness. For $a\le2$ the positive-degree part must be $2D$ with $HD=1$. Indeed a moving component of degree one or two maps birationally to a line or smooth conic by generic birationality, impossible on a nonruled surface. Among the remaining components only $D$ can pass through very general $x$, and the restriction to $D$ has nonzero differential at $x$ by separability. Thus $Z$ is transverse to $D$. This excludes $a=1$.

Suppose $a=2$. Then $E^2=0,\ W=\varnothing$. The restriction of the section to $E$ cuts $Z$ by a section of $\cO_E(J-E)$, and a general hyperplane through the image of $x$ cuts precisely $Z$ on $E$ as well. Hence $\cO_E(K+E)$ is trivial. In particular $E$ pairs trivially with every component of its support and is nef. Its support is connected, since any other component of the support away from $D$ would be a disjoint exceptional cycle of square zero. The multiplicities are primitive by the degree-one argument of Section~\ref{sec:all-immersion}. Indeed if $E=2P$, write $P=D+G$ with $G$ exceptional. Duality gives $h^1(\cO_P(H))=0$, since the dual sections vanish on $D$ and $h^0(\omega_G)=0$ on any effective ADE cycle. Riemann--Roch then gives just one section of a generated line of degree one, a contradiction.

The intersection matrix on the support has one-dimensional kernel generated by the positive multiplicities of $E$, by the connected graph Laplacian calculation. Thus the reduced divisor has negative square, since the multiplicities are primitive and not all one. Adjunction implies it is a rational tree. Its Picard group has no two-torsion, and the same holds on $E$ since the kernel of restriction to the reduction is unipotent. Hence $\cO_E(K)$ and $\cO_E(E)$ are trivial. Lifting the constant section since $q(T)=0$ gives a free pencil with connected general member by connectedness and primitivity of $E$. A genus-one pencil of $H$-degree two contradicts birationality.

Finally $a=4$ forces $H^2=8,\ E\equiv H/2,\ W=\varnothing$. The extension splits as $\cO_T(D_1)\oplus\cO_T(D_2)$ with $D_i\equiv H/2$, since a numerically trivial bundle on an Enriques surface is trivial or canonical, with zero first cohomology. By vanishing and Riemann--Roch each $|D_i|$ is a pencil. If they agree, a finite intersection has fixed support, impossible for varying $x$. Otherwise the map to the product of the two pencil bases is dominant. Indeed, if its image were a curve, resolve both pencils and take the common Stein curve. It is rational by irregularity zero. Completeness and dimension one of the moving systems imply that their moving parts on $T$ are one common pencil $|M|$. Write $D_i=M+R_i$. There is a finite intersection, so the fixed parts have no common component. Then
$2=D_1D_2=M^2+2MR_1+R_1R_2$.
All terms are nonnegative. If $M^2>0$, then $M^2=2$ and $MR_i=0$, whence $R_i^2=0$. Hodge index gives $R_i=0$, impossible. If $M^2=0$, then $|M|$ is a free connected genus-one pencil and $MR_i=MD_i>0$ by Hodge index. Thus $MR_i=1$, so there is a multiplicity-one component of degree one over the pencil base, giving a section. Thus the pencil has no multiple fibres. The relatively minimal canonical bundle formula gives $K\equiv -M$ with $\chi(\cO_T)=1$, contradicting $K\equiv0$.

By dominance a general finite intersection contains a general point where the $H$-map is immersive and injective on the entire fibre of that point. It therefore separates this length-two intersection. But the Koszul sequence twisted by $H=K+D_1+D_2$ gives a nonzero cokernel of restriction, by $h^2(K)=1$ and vanishing for $K+D_i$ and $H$. This proves the assertion.
\end{proof}

Consequently a general member through one prescribed projective point is integral on the normal models, including upstairs by Bertini, since projection from a point has surface image by nonruledness of an Enriques surface. A general member through two prescribed points is reduced on these models. The only possible fixed curves map onto the joining line. At their generic points the map is immersive, and containment of the line does not force containment of an entire tangent plane. Bertini applies to the moving part. This reducedness is all that is needed for the local transport argument below.

\subsection{Local monodromy and the integral map}
The dual of the surface gives the ordinary tangency, with a pair of exchanged nodes on $C$. This dual is a hypersurface since a developable surface would be uniruled. By projective duality a generic tangency lies at one smooth embedded point and the section has no other singularity except possibly at a contracted or nonimmersive point. Those are avoided by genericity. A general tangent section downstairs is integral. If its node separated it into two components $A$ and $B$, then $A^2=HA-1$, $B^2=HB-1$ are nonnegative and even. At least one square is zero by Hodge index, giving an integral isotropic curve of degree one, impossible since such a curve would map isomorphically to a line despite having arithmetic genus one. If the connected double cover splits after normalization, the two exchanged components on $S$ meet twice. Each has degree $2n$ against the pullback of $H$, so their squares would be $2n-2$, impossible by Hodge index.

By Lemma~\ref{lem:signed-enriques-immersion}, the remaining divisorial degenerations are hyperplanes through finitely many special points of the projective image, from the singularities of $T_0$ and any isolated failure of the immersion condition. For a general section through such a point the sum of the Milnor numbers of the curve singularities on $T_0$ is the moving rank on anti-homology, hence at most two. Indeed the nearby and central curves upstairs are integral, and the singularities occur in exchanged pairs. For each pair the vanishing cohomology has anti-rank one copy of the local Milnor number, by the local smoothing exact sequence, since the specialization on degree two is an isomorphism. The nearby invariant space equals the image of central cohomology by invariant cycles on the resolved total pencil surface. Locally the transverse pencil is the graph of the section equation on the normal surface. Resolving the total space replaces points of the central member by connected rational trees, which preserves first cohomology by proper base change. The curve singularities are complete intersections. For a reduced curve with $r'$ branches one has $\mu=2\delta-r'+1$ and $\delta\ge r'-1$. Thus $\mu\le 2$ allows a node, a unibranch germ of $\delta=1$ (the cusp), or a three-branch germ of $\delta=2$. In the last case the local ring inside the normalization is exactly the ring of triples of functions having the same constant term, by equality in the codimension bound. This is the union of three independent axes and is not Gorenstein. Two separate nodes downstairs would give unipotent rank two by independence of the necks, which is not an allowed type. Thus there is a single downstairs node or cusp.

At a node the transverse total surface has equation $xy=t^m$, with $m=1$ allowed. At a cusp use the local Weierstrass computation of Section~\ref{sec:all-Acase}. The single moving factor is the anti-diagonal of the two cusp smoothings. The admissible types are II, III and IV, with total surface smooth, $A_1$, $A_2$ respectively. All starred types have either eigenvalue minus one or the wrong elliptic character. Thus every singularity of $T_0$ is $A_{m_i-1}$, and a cusp with total surface order $m$ has $m=1,2,3$ respectively. In the formulas below smooth exceptional point pencils are allowed with $m=1$.

Put $\Gamma=H_1(C,\ZZ)^-$. This is $(1-\tau)H_1(C,\ZZ)$, with unimodular pairing $P=(\ ,\ )_C/2$, by the elementary topology of a connected étale double cover of a curve. For example choose a symplectic handle decomposition of the quotient adapted to the nonzero mod-two character defining the cover, so only one handle has nontrivial character. The other $n$ handles lift in pairs. Their differences span a lattice of determinant $2^{2n}$ for curve intersection. The transfer of downstairs homology has primitive closure of index two, since the image on homology downstairs is the kernel of the double-cover character. Thus the invariant lattice has determinant $2^{2n+2}/4=2^{2n}$. By unimodularity the differences form a basis of anti-homology. At a nodal value let $\delta,\tau\delta$ be the two vanishing circles and put $a=\delta-\tau\delta$. For $x\in\Gamma$ one has $(x,\delta)_C=P(x,a)$, so Picard--Lefschetz gives $x\mapsto x+mP(x,a)a$, with $m=1$ at an ordinary tangency.

On $W$ every ordinary tangency exchanges two signed coordinates with compatible signs. Transported arcs of square $2y$ for the common weight $y$ are therefore $\sqrt y(u_i\pm u_j)$ in an orthonormal axis basis. They span $W$ and their graph on the positions is connected, since the tangency transpositions on the positions generate the transitive monodromy on general codimension-two sections of $T_0$. Incidence of a codimension-two linear space meeting an isolated singular point is of codimension two on the Grassmannian and gives no further meridian. The full signed graph cannot be balanced, since otherwise all its vectors would be orthogonal to one simultaneous choice of signs. Choosing signs on a spanning tree gives all differences. A remaining edge gives a sum, so the integral span is $\sqrt y D_w$. The integral dual labels contain $D_w/\sqrt y$. By the order-two vector-coset criterion of Section~\ref{sec:all-lift} the axis labels $u_i/\sqrt y$ have integral lifts on a general star, since a generic tangency fixes several axes. They give a homology embedding
\displaybox{\Lambda\hookrightarrow\Gamma,
                 \qquad P|_\Lambda=\lambda/y.}
This uses the orbit coefficient $2/y$ for the Jacobian polarization. Thus $y=1$ by primitivity. Generic ordinary moving generators map to $a$ by comparison of the transvection coefficients. The actual image lattice is denoted by $\Lambda$ below.

At any special point pencil let $V$ be the integral local vanishing group in $\Gamma$, transported to a nearby smooth reference curve. It is the difference of the homologies of the two exchanged local Milnor fibres. It is primitive by connectedness of the normalization. For cusps it is a unimodular symplectic plane. We claim
$(T_i-1)\Gamma\subset\Lambda$.
To see this consider the action on $\Gamma/\Lambda$. Ordinary tangencies act trivially by their weight-one calculation. Fix one special point $p$, and denote its hyperplane in the base by $D$. Take a general line inside $D$ and displace it slightly to a general pencil. Base its loops close to a general point of $D$ and group the other punctures into disks about the intersections on the limiting line, with a further puncture being the intersection with $D$ itself. Paths to the disks may be taken close to $D$ away from the finitely many other bad values. The local vanishing space $V$ of $p$ transports along these paths inside its local Milnor neighbourhoods, by local triviality along the good stratum of $D$.

At each limiting value the normal-model hyperplane curve is reduced by the preceding two-point argument. Thus its singularities are isolated and one can use disjoint Milnor neighbourhoods, grouping each with its exchanged lift. The nearby $p$-vanishing space is supported inside the corresponding $p$-neighbourhood even if the singularity there worsens. Each meridian in the little disk for a \emph{different} special point has variation supported in the distinct neighbourhood for that point, hence fixes those cycles. This assertion follows by choosing transverse ball boundaries for the limiting section and trivializing outside the balls, then transporting to a small disk about the individual meridian. The $p$-neighbourhood has no singularity on a general member of the other point's hyperplane. The remaining ordinary tangency loops already act trivially on the quotient. By the product relation on the displaced line the distinguished $D$-meridian fixes the image of $V$ too. This line surjects on fundamental groups, so the image of $V$ is globally fixed. This argument applies at every special point, and transport along any further path does not affect the conclusion.

The groups $V$ together with ordinary tangency cycles generate $\Gamma$. Indeed on the resolved K3 pencil van Kampen identifies the first homology quotient by all local vanishing groups with the first homology of the surface, which is zero. The whole local group is killed even at a thicker node or a cusp, since the contracted local total space is conical and the resolution adds only rational trees. Apply $1-\tau$. Thus the action on $\Gamma/\Lambda$ is trivial, proving the claim. By divisorial saturation we obtain
$\Lambda\cap V=(T_i-1)\Gamma=(T_i-1)\Lambda$.
At the $i$-th nodal value, of thickness $m_i$, write $a_i$ for the difference of the two vanishing circles. The moving lattice is $\ZZ m_i a_i$ and its weight is $m_i$. At a cusp it is $(T_i-1)V$, of index $m$ in $V$. Indeed the local plane is a unimodular direct summand of $\Gamma$ and $\det(T_i-1)|_V=m$. The restriction of $P$ to the actual moving plane therefore has elementary divisor $m$, so the two weights are $1,m$. In counting conductors this differs from a thickness-$m$ node by one extra weight-one entry.

\subsection{The abelian covering of the singular K3}
The finite group $G=\Gamma/\Lambda$ has order $d$ by unimodularity of $P$. As in the pencil calculation of Section~\ref{sec:all-Acase}, the kernel of the map from first homology of $C$ to first homology of the smooth locus of $S_0$ is generated by the ordinary circles, the multiples $m_i\delta_i,m_i\tau\delta_i$ at nodes and the images of the local monodromy minus identity in each of the two local cusp homologies. Here the two local groups at exchanged points can be treated separately even though their critical values agree. Connectedness of the exterior normalization supplies a dual cycle to either neck independently, and each cusp plane is a unimodular summand. Consequently the image of monodromy minus identity on the full curve homology is the sum of the two local images. For the cusp calculation the Milnor fibre surjects on the first homology of the link of the surface singularity, since the open book for a reduced isolated curve germ has nonempty binding and a meridian mapping once around the base is killed on restoring the binding. The link homology is cyclic of order $m$ and the quotient by the local variation operator has that same order. Thus there is precisely the stated relation. Applying $1-\tau$ gives exactly $\Lambda$, by integral generation of the moving images. Therefore
\displaybox{H_1(C,\ZZ)\xrightarrow{1-\tau}\Gamma\longrightarrow G}
factors through the smooth-locus homology, defining an abelian covering with inversion action of $\tau$ on its deck group. The image of a local meridian at either lift of the $i$-th singularity has order $m_i$ by the equality for $\Lambda\cap V$. The cyclic local fundamental group at an $A_{m_i-1}$ point has order $m_i$, so full local order gives the smooth universal cover there. The normalized cover $\widehat S\to S_0$ is smooth, with the two-form lifted without zeros. It is K3 or abelian. The involution lifts to a fixed-point-free involution $\widehat\tau$ with $\widehat\tau g\widehat\tau^{-1}=g^{-1}$. Indeed any lift is free, since the covering involution downstairs is free. For its square use a path on $C$ from a point to its translate and its image path back. Their concatenation is invariant in homology and so has zero image in $G$. Choosing the lift specified by the first path makes its square trivial. Every deck translate of the lift is also free.

We have $k=d$ for the number of fixed translations in the primitive polarization kernel. In fact in $\Lambda^\#/\Lambda$ the group generated by the moving images is precisely $\Gamma/\Lambda$. The ordinary tangency acts trivially on the discriminant group. At the thicker node the image is generated by the class of $a_i$, since $m_i a_i$ is primitive in $\Lambda$. At a cusp the projection of $\Lambda^\#$ to the local plane is the dual of $\Lambda\cap V$ by primitivity. Applying $T_i-1$ gives $V$ itself since the adjoint of this operator has the same image and $V$ is unimodular. These classes generate by the vanishing cycles of the full pencil on $S$ followed by $1-\tau$. Orthogonal complementation now gives the claim.

The anti degree-two part of $S$ has rank twelve. The contracted pairs of trees contribute their rank once to the anti-part, leaving
\displaybox{r=14-\sum_i(m_i-1).}
Equivalently compute on $S_0$ with rational coefficients, since its rational double points are rational homology manifold points, and use the degree-two incidence identification of Section~\ref{sec:all-signed} with integral generic divisorial members. Hence the number of weight-one entries left after setting aside one entry of weight $m_i$ at each singular point is $6n+12-\sum_i m_i$ by the conductor identity. Consequently
\displaybox{12h=6n+12,\qquad 12t=6n+12-\sum_i(m_i-1/m_i).}
Euler characteristic of the cover gives
\displaybox{e(\widehat S)=d\big(24-2\sum_i(m_i-1/m_i)\big).}
By the determinant formula and $D_w\subset W_{\ZZ}$ we have
\begin{equation}\label{eq:all-enriques-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \Delta_{H_{\rm fix}}=\frac{\Delta_{W_{\ZZ}}}{\Delta_L}
             \le \frac{4d^2}{\prod_i m_i}.$}
\end{equation}
\subsection{The K3 cover}
For $e(\widehat S)=24$ substitution gives $2t=n+2/d$. The polynomial $P_X(s)=\chi(q=2s)$ has symmetry $P_X(s)=(-1)^nP_X(-2t-s)$, by the square-root Todd polynomial symmetry. Let $b$ be the global line multiplicity, dividing two. The two integer-valued progressions obtained by this symmetry from $b^2h/2+b\ZZ$ differ by $-2t-b^2h$. If $p\mid d$ is odd, the step between progressions has valuation $-v_p(d)$, impossible by the interpolation bound \eqref{eq:all-ineq-7} of Section~\ref{sec:all-ineq}. If $a=v_2(d)\ge2$, use the rigidified bundle of multiplicity two. Then $4h=2n+4$ and $v_2(-2t-4h)=1-a$ for $a\ge2$. Thus
$a\ge \lceil n/2\rceil(a-1)$.
Only $n=4,d=4$ remains for $a\ge2$.

If $d=1$, there are no singularities. The lattice $H_{\rm fix}$ is even integral by the denominator test, has rank twelve and determinant at most four by \eqref{eq:all-enriques-1}. Thus $q(x)/2$ is an odd integer for some integral $x$ therein, since otherwise all pairings would be even. The progressions for the double-multiplicity bundle and its translate by that odd integer give integer values of $P_X$ on all of $\ZZ$, since $2h=n+2$. But the coefficient of $\binom{s}{n-1}$ in the binomial expansion of $P_X(s)$ is $t+(n-1)/2=n+1/2$, impossible.

For $d=2$, the only singularities have $m_i=2$ and the Euler identity gives four of them. The interpolation test makes $H_{\rm fix}$ even integral. By \eqref{eq:all-enriques-1} it is unimodular of signature $(2,6)$, impossible.

When $n=d=4$, one can dispose of the case even without assuming very ampleness of a degree-eight Enriques class. The group has exponent two or four. In the first case the Euler identity gives six points of order two, so \eqref{eq:all-enriques-1} gives $\Delta_{H_{\rm fix}}\le1$, with $r=8$. In the cyclic case the order-four automorphism on a K3 has four fixed points, hence two singularities downstairs on $T$ of order four and one of order two by Euler. Then $\Delta_{H_{\rm fix}}\le2$ and $r=7$. The denominator argument below, with the stated ranks and determinants, gives $q(x)/2$ an odd integral value on $H_{\rm fix}$, or rules out the lattice immediately. Therefore the rigidified double-multiplicity progression and its translate by this odd integer give an integer-valued progression of step one, and its reflection differs by a half-integer. Together the two progressions give an integer-valued progression of step $1/2$. Taking fourth differences gives $d/16\in\ZZ$, impossible.

\subsection{The abelian cover}
The translation subgroup $G_0$ is the kernel of the linear action on $\widehat S$. The linear quotient is a finite abelian subgroup of $\mathrm{SL}_2(\CC)$, hence cyclic, of order $j=2,3,4,6$ by the lattice condition on eigenvalues. Order one cannot give a K3 quotient. Choose a lift $g$ of a generator and take a fixed point as origin, possible since its linear part has no eigenvalue one. Then $G_0\subset K=\ker(1-g)$, and the lift of the involution has form $x\mapsto Lx+t_0$, where
\displaybox{LgL^{-1}=g^{-1},\qquad t_0\in K,\qquad (1+L)t_0=0,
               \qquad L|_{G_0}=-1.}
The coset $t_0+G_0$ avoids both $\im(1-L)$ and $\im(1-Lg^a)$ for every $a$, by freeness of every lift. In particular it avoids zero. For $j=6$, $K$ is trivial. For $j=3$, $K$ has odd order, and $t_0=(1-L)(t_0/2)$ using division in $K$, also impossible.

For $j=4$, $K$ has order four and exponent two. Since $G_0$ is proper its size is one or two. If it has size two, $L$ fixes $K$ pointwise since it fixes both $G_0$ and $t_0$. On the two-torsion of $\widehat S$, let $N=1+g$. Here $N^2=0$, $\ker N=\im N=K$. Hence $1+L$ and $1+Lg$ have images in $K$, by commutation with $N$ and trivial action on $K$. Both images must be contained in $G_0$ to avoid the other coset. But their sum as operators equals $LN$ and is onto $K$, impossible. Thus $d=4$. The torus quotient of order four has four stabilizers of order four and six singularities of order two, by counting the sixteen points fixed by $g^2=-1$. Downstairs on $T$ the list is $4,4,2,2,2$, so $r=5$, $\Delta_{H_{\rm fix}}\le1/2$. For $n\ge5$ the interpolation bound makes the lattice integral, impossible. For $n=4$, use the denominator argument below.

For $j=2$, $K$ is the entire two-torsion. Each of $t_0$ and $G_0$ is fixed by $L$. The fixed subspace $K^L$ equals the sum of the two-torsion subspaces of the two elliptic subtori $E_+,E_-$ of the involution $L$. Indeed if $u\in K^L$, its decomposition into the two eigensubtori has the form $u=x+y$, and the equalities $Lu=u=-u$ give $2x=2y=0$. The coset $t_0+G_0$ avoids each of the two summands by freeness. Therefore $G_0$ has codimension at least two in $K^L$. A hyperplane avoiding both summands in its other coset must contain both. This gives $d\le8$.

The quotient by translations followed by inversion has sixteen singularities of type $A_1$, hence eight downstairs on $T$. Here $r=6$ and \eqref{eq:all-enriques-1} gives $\Delta_{H_{\rm fix}}\le d^2/64$. For $d=2$ or $d=4$ this contradicts integrality, using the denominator check below when $n=d=4$. In the exceptional case $n=d=4$, $|\det(2q)|\le4$ in rank four. If the binary reduction has rank two and its nonsingular block is anisotropic, a complementary rank-two block with all norms divisible by eight would have determinant divisible by sixteen. The denominator check below therefore either gives the forbidden pair of shifts or makes $q$ even integral.

It remains to treat $d=8$. The preceding coset argument now forces $K^L=K$ and the two elliptic two-torsion subspaces to be complementary. Thus $\widehat S$ is a product of its eigencurves (their intersection is killed by two). The two-dimensional translation subgroup projects onto at most a line in each factor, since its other coset avoids both summands. It is therefore a product of two lines. After quotienting by translations we have a product $A=E\times F$, with $S_0=A/\{\pm1\}$, $\tau(x,y)=(x+t,-y+s)\pmod {\pm1}$,
where $t$ and $s$ are nonzero two-torsion points, each lifted by a two-torsion point upstairs. They are nonzero by freeness. The pullback of $H$ to $A$ has no mixed Néron--Severi component by the two opposite linear signs. It is the external product of the pullbacks of $\cO(a),\cO(b)$ by the elliptic inversion quotients onto two projective lines. Its restrictions to the coordinate elliptic curves descend through their inversions, and there is no mixed component. Both $a$ and $b$ are positive. If one is one, the sections in that factor are entirely even, so all the simultaneous-inversion invariant sections factor through the two projective lines separately, contrary to birationality on $T$. Hence $a,b\ge2$.

In coordinates $X$,$Y$ on these projective lines the remaining involution acts by $(-X,-Y)$. The two-torsion images in each factor are four branch values, in pairs exchanged by the sign, none fixed. Choose one pair in each, $\{\pm X_0\},\{\pm Y_0\}$. Inside the complete system on $T$ there is one of the two simultaneous-sign eigensystems of bidegree $(a,b)$ on the projective-line product. Inversion acts trivially on the pullback subspace, and the remaining linearization specifies one sign. Impose vanishing on the four-point grid of the chosen pairs. A general member downstairs on the projective-line product is smooth, avoids all other branch-value crossings and meets each branch ruling transversely. Indeed the system contains
$(X^2-X_0^2)P_{a-2,b}(X,Y)+(Y^2-Y_0^2)Q_{a,b-2}(X,Y)$
in homogeneous notation with $P$ and $Q$ in the specified sign spaces. At each grid point the two first derivatives can vary independently. Away from the grid the only possible base points are the four fixed pairs of the sign involution, by separating sign-conjugate points in the indicated factors. At any such base point at least one linear coefficient is free, since the factors in front are nonzero and one can take a monomial of local degree one with the required parity in the variable of degree at least two. Bertini applies to the surface and to the branch rulings away from these base points. The resulting curve is connected by ampleness.

Pull this curve back to $A$. Its normalization is connected. There are simple branch points for each of the two double coverings separately, since on the two unchosen branch rulings in each factor there are intersections avoiding the other branch locus. The pullback is nodal at precisely the four chosen grid points. Locally the quadratic part is $c u^2+c'v^2$ with both coefficients nonzero. Quotient by inversion gives nodes in the normal model with ordinary transverse thickness two. Thus the curve on $S_0$ is integral, with two exchanged pairs of nodes. The corresponding two special points of $T_0$ impose distinct hyperplane conditions by interpolation on the four grid points and projection to the chosen sign space.

Their local meridians in $G$ coincide. Indeed for a two-torsion point of $A$ choose any lift $z$ to $\widehat S$. Its stabilizing deck involution is $x\mapsto -x+2z$, and changing either coordinate by $t$ or $s$ does not change $2z$. Hence the two independent moving axes $2a_1,2a_2$ in $\Lambda$ have nonprimitive span, since $a_1-a_2$ belongs to $\Lambda$. This contradicts \hyperref[sec:all-torus]{local primitivity}, completing the fixed-point-free case.

\subsection{Denominator check in dimension eight}
Here $n=4$, $v_2(d)=2$. The interpolation bound \eqref{eq:all-ineq-7} of Section~\ref{sec:all-ineq} shows that the form $B=2q$ on $H_{\rm fix}$ is even integral. If $q(x)/2$ is strictly half-integral at some $x$, and is an odd integer at some other vector, then the step-two progression for double multiplicity extends to one of step one by the odd integer translate. Use three consecutive points there and two points spaced by two on the half-integrally shifted progression. Each Lagrange denominator has valuation at most $-1$, giving $v_2(d)\ge4$, a contradiction. If $B$ has mod-two rank at least four, the quadratic form $B(x,x)/2\bmod 2$ has a nonradical isotropic vector. Adding twice a vector pairing oddly changes $B(x,x)/2\bmod4$ by two, giving the needed odd integer value of $q(x)/2$. The same argument works in rank two modulo two unless the binary part is anisotropic and the radical isotropic. In that exception, a radical vector of $B(x,x)/2\equiv2\bmod4$ also suffices. In particular for rank three with $|\det B|\le4$ either the mod-two rank is two with a unary summand of norm two or four times a unit, or the stated determinant bound is impossible. When the unary norm is twice a unit it changes the binary anisotropic value modulo two to an isotropic value. When it is four times a unit it supplies the required radical vector. This disposes of the rank-three lattice with $\Delta_{H_{\rm fix}}\le1/2$ in the abelian case.

For the K3 cases of ranks five and six the same argument finishes as follows. If the mod-two rank of $B$ is zero, $q$ is integral. Its rank modulo two is at least four by $|\det q|\le2$. Suppose no $q$-norm is two modulo four. Then the subgroup with even $q$-norm, of index at most two, has all norms divisible by four and hence all pairings even. Its reduction gives a totally isotropic subspace of codimension at most one for the bilinear form modulo two, forcing rank at most two, a contradiction. In the remaining exceptional case split off the binary anisotropic unimodular block over the 2-adics. The residual lattice of rank at least three has all norms divisible by eight if there is no odd integral norm half. Thus its pairings are divisible by four and after dividing the pairing by four it is even. The determinant of $B$ is consequently divisible by at least $4^3\cdot2$ in rank five (the scaled residual lattice has odd rank), and by $4^4$ in rank six. Both contradict $|\det B|\le64$. The congruence tests on 2-adic vectors apply to integral vectors by reduction modulo eight.

\section{Local reductions for the signed K3 surface with fixed curves}\label{sec:all-branch}

We prove that the contracted rational quotient has only rational double points and that the branch has positive hyperplane degree.

Use the setup of Section~\ref{sec:all-signed}, with $n\ge4$, $q=0$, minimal K3 surface $S$, and smooth rational quotient $T$. Denote by $T_0,S_0$ the normal contractions defined by the hyperplane classes, even before knowing whether the image is normal. The contraction on $S$ has only rational double points by adjunction and negative definiteness. It is equivariant and $T_0=S_0/\tau$, since the quotient is normal with the same function field and finite over the projective image.

The induced morphism of $T_0$ is birational by Section~\ref{sec:all-signedproof}. On a smooth general hyperplane section $D$ of $T$, rationality gives the complete system $\bigl|K_D+L|_D\bigr|$, where $L=-K_T$ is the double-cover line bundle. Its degree is $2g-2+l$.

\subsection{No non-Gorenstein points on the quotient model}
Suppose that $p$ is a non-Gorenstein point of $T_0$. Its unique preimage $o$ is fixed by $\tau$, and is a singular point of $S_0$ since an anti-symplectic involution on a smooth surface has smooth quotient. Consider a general hyperplane through the image of $p$. On the normal models the section is integral also upstairs by Bertini, since projection of the image surface from a point has two-dimensional image. For now we exclude the possibility of a cone, addressed separately below.

Write $f$ for the local equation of this section at $o$ and take a transverse disk giving the local smoothing. Let $\mu$ be the rank of first homology of its connected Milnor fibre upstairs, $\mu_0$ that downstairs, and $a$ the number of fixed points in this local nearby fibre. By the double-cover Euler formula $\mu=2\mu_0+a-1$, $\mu_-:=\mu-\mu_0=\mu_0+a-1$.
Here $\mu_-$ is the anti moving rank contributed by this germ. The degree-two specialization in the local-to-global vanishing sequence is an isomorphism over $\QQ$, since both curves are integral and the hyperplane class has the same positive degree on them. The vanishing homologies in disjoint Milnor balls therefore inject as a direct sum into nearby homology. Here the nearby local fibre is connected because the link complement is connected and a meridian of any reduced branch maps with degree one to the base circle of the Milnor fibration. The global moving rank is the difference between the smooth and special first Betti numbers in the anti-part by invariant cycles on the resolved pencil, whose rational exceptional trees do not change first Betti numbers. Thus $\mu_-\le2$ by the list of permitted transverse monodromies, and $\mu\le5$.

If $f\in\mathfrak m_o^2$, the curve germ upstairs is a complete intersection of multiplicity $m\ge4$ in embedding dimension three. For a reduced Gorenstein curve singularity of multiplicity $m\ge3$ one has $\delta\ge m$. Indeed if $R$ is the local ring, $\bar R$ its normalization and $h$ a general parameter, then for each branch the order of $h$ is the minimum order of an element of $\mathfrak m_R$. Thus $\mathfrak m_R\subset h\bar R$, and the image of $R$ in $\bar R/h\bar R$ consists of constants, giving $\delta\ge m-1$. Equality would imply $h\bar R\subset R$ and $\mathfrak m_R=h\bar R$, so the maximal ideal in the length-$m$ Artinian Gorenstein ring $R/hR$ would have square zero and dimension $m-1>1$, impossible. Since $\mu=2\delta-r+1$ for $r$ branches and $r\le m$, the only possibility is $m=r=4,\delta=4,\mu=5$. The local Milnor homology then has a rank-three boundary subspace with eigenvalue one because the function is reduced with four branches. For the local monodromy $T_f$ and an embedded resolution of the pair $(S_0,\{f=0\})$ at $o$, let $E_i^\circ$ denote each exceptional curve with the other components of the total transform removed, and put $m_i=\ord_{E_i}f$. The normal-crossing calculation of A'Campo \cite{AC75} gives
\[
 1-\tr(T_f\mid H^1)=\sum_{m_i=1}\chi(E_i^\circ).
\]
Indeed the resolution is an isomorphism over the punctured disk. By proper base change for nearby cycles, one sums the local alternating traces over the exceptional fibre, weighted by Euler characteristic. At a smooth point of the total transform the local model $u^{m_i}=t$ gives the trace of an $m_i$-cycle. At a crossing $u^{m_i}v^{m_j}=t$ the annuli are permuted and the traces on $H^0$ and $H^1$ coincide. Hence the formula applies also to the singular ambient surface here. Since $f\in\mathfrak m_o^2$, every $m_i\ge2$ and $\tr(T_f\mid H^1)=1$. The two other eigenvalues are necessarily minus one. The invariant part for the covering involution is the rank-three homology of the downstairs Milnor fibre. The Euler formula forces $a=0,\mu_0=3$. The involution acts by $-I$ on the tangent three-space of $S_0$. Indeed choose averaged ambient coordinates and a semi-invariant hypersurface equation. If the involution has two negative eigenvalues, the ambient determinant is positive, so the surface equation is anti-invariant by the character of the canonical form. The invariant axis is contained in the surface, giving $a>0$. With one negative eigenvalue the surface equation is invariant and taking the quotient of the ambient reflection gives a hypersurface, which is Gorenstein. With no negative eigenvalue the action is trivial.

Each smooth branch is preserved because their tangent directions are distinct. For smooth branches with local parameters, normalization modulo terms of order three has dimension twelve. The images of constant, linear and quadratic functions on the complete intersection have dimensions at most one, three and four in their associated Taylor coefficients, since the two independent initial quadrics vanish on all directions. Indeed multiplicity four is equality in the product bound for the two hypersurface orders. Their initial quadrics have no common factor, by local intersection on a general plane slice. Repeated directions lower the dimension of the space of quadratic Taylor coefficients to at most three. This forces codimension at least five in the twelve-dimensional space, whereas the normalization quotient has length four. Thus all four branches are preserved by $-I$, the three-dimensional boundary is invariant, and the two negative eigenvalues occur in the anti-part, forbidden.

Now suppose $f$ has a nonzero linear term. The curve is a plane curve with local involution, and its dualizing module has negative character at the fixed point by adjunction, since $f$ is invariant and the surface has a nonvanishing anti canonical form. Diagonalize on the two-dimensional ambient space by averaging parameters and choose a semi-invariant defining equation. If the action is a reflection, the equation is invariant by the character formula and the quotient is a plane hypersurface, impossible since the Cartier curve through $p$ is not Gorenstein. If the action is trivial, the equation cannot have negative character. Thus the action is $-I$, the equation is odd and has multiplicity at least three. Its Milnor number is even, because its gradient is an even map germ of finite local degree, and at least four by the plane multiplicity bound. Hence it is four and the cubic tangent cone is reduced. This is an ordinary triple point. All three branches are preserved. In the tangent three-space of $S_0$ the third coordinate is $f$ and is invariant. Thus the hypersurface equation of $S_0$ is anti-invariant, and its nonzero quadratic term must be $f$ times a nonzero linear form in the other two coordinates. The singularity is of type $A$ and $f$ has order one along at least one exceptional component. Already on blowing up the point, one line of the reduced tangent cone is not contained in $f=0$.

On the minimal resolution write $m_i$ for the exceptional orders. For every exceptional curve of order one the sum of the orders of its neighbours plus its intersection with the strict transform equals two, by intersection with its $(-2)$-class. Its complement of intersection points thus has nonnegative Euler characteristic. At least one such complement has strictly positive Euler characteristic. Otherwise every order-one vertex has only order-one neighbours and all intersections with the strict transform are simple and distinct. By connectedness all orders are one, and the chain has total intersection two with the strict transform, impossible for three branches. Further blowups required for embedded resolution introduce no new component of order one and preserve the punctured Euler characteristics of the old order-one vertices. Thus the A'Campo formula gives trace at most zero on the four-dimensional local first homology. The boundary contributes two invariant eigenvalues one, so the two remaining eigenvalues are minus one. The quotient Milnor fibre has three boundary circles, so $\mu_0=2+2g_{\rm loc}$ for its genus $g_{\rm loc}$. Since $\mu_0\le3$, the invariant homology is exactly the boundary subspace. Thus both negative eigenvalues belong to the anti-part. This again contradicts the permitted meridians.

Consequently $T_0$ is Gorenstein. It has rational singularities by finite quotient, so these are rational double points. In particular any branch curves contracted by $H$ would require a nonminimal resolution of a Gorenstein quotient point. When there is no visible branch ($l=0$), $S_0\to T_0$ is étale in codimension one and can have no fixed point. An invariant generator at a Gorenstein point pulls back to a nowhere-zero generator at its preimage by the codimension-one formula and normality. This contradicts the anti character of the latter canonical fibre. Thus the involution is free on $S$ as well. This reduces that case to Section~\ref{sec:all-enriques}, and in particular excludes the Coble case with all branch curves contracted.

\subsection{The cone possibility}
If the image is a cone, its ruling base is dominated by the rational surface $T$, so the normalization of a general hyperplane section is rational. Thus $g=0$, $w=n-1\ge3$, and the image is the normal rational cone over a rational normal curve of degree $w$. The quotient model $T_0$ is this cone and its vertex $p$ is not Gorenstein (the resolution has one exceptional curve of square $-w$). Consequently there is one fixed singular point $o$ above it. The hyperplane through $p$ cuts $w$ general ruling lines on the cone. Upstairs each has connected elliptic normalization. Indeed the minimal resolution $\FF_w$ is dominated by $T$, and a general fibre avoids all other centres, so meets the branch of the smooth K3 double cover of $T$ in four distinct points. It has only one point above the vertex because the negative section on the minimal resolution is a component of the pushed-forward reduced branch. The latter belongs to $|-2K|$ and has negative intersection with that section.

The local Milnor fibre at $o$ is connected by the same reduced-branch argument. It has $w$ boundary circles and genus one, since the smooth total curve has genus $w+1$, and one glues $w$ punctured elliptic curves to these boundaries. Each boundary is preserved by the involution. The invariant homology of the Milnor fibre is exactly the boundary subspace of rank $w-1$, since the downstairs nearby curve is rational. The remaining rank two is anti and survives in the nearby global homology. Indeed each of the $w$ exterior pieces has a single boundary component. Mayer--Vietoris identifies the kernel from the local fibre with its boundary subspace, and transport in the exterior is trivial. The Lefschetz number of the local monodromy is nonnegative by the order-one argument above. If $w=3$, it is positive. Indeed the local Milnor number $w+1=4$ rules out a quadratic or higher-order section by the multiplicity estimate. The section has linear term and a plane triple point, so as above its exceptional orders include order one, and the three branches force the strict estimate. Thus for $w\ge4$ the local trace is at most one and for $w=3$ it is at most zero. On the quotient by the boundary subspace the trace is therefore at most $-2$. The two eigenvalues are roots of unity by the monodromy theorem, so both equal $-1$, which is forbidden. This rules out cones.

\section{Generic immersion at the rational ADE quotient in low branch degree}\label{sec:all-immersion}

We prove generic immersivity along every uncontracted curve when the branch has degree two or four.

Use Section~\ref{sec:all-branch} after its exclusion of non-Gorenstein points. Let $T_0$ be the normal rational surface with rational double points, $S_0$ the K3 model with rational double points, and $S_0\to T_0$ the quotient by the anti-symplectic involution. Write $T$ for the minimal crepant resolution of $T_0$ in this argument. It need not be the quotient of the smooth K3. Let $H$ be the pulled-back complete generated hyperplane system, assumed birational, and put
\displaybox{l=-KH\in\{1,2\},\qquad w=H^2=2n-l,\qquad z=K^2,\qquad n\ge4,}
where $K=K_T$.
\begin{lemma}\label{lem:signed-rational-immersion}
Off the contracted curves, the differential of $|H|$ has rank two except at finitely many points.
\end{lemma}
\begin{proof}
The finite cover is locally given by the square root of a section of $-2K_{T_0}$. Indeed the anti summand $M$ of the direct image of the structure sheaf is rank-one reflexive by finite duality or the depth condition on normal surfaces. The anti summand of the direct image of the dualizing sheaf is trivial since the chosen canonical form is anti and nowhere zero on the Gorenstein model. By finite duality this summand is $M^*\otimes K_{T_0}$. Thus $M=K_{T_0}$, proving the claim. Write $R$ for the full pullback of this branch divisor to $T$. It is reduced even along the exceptional curves. If the vanishing order over a prime curve were $m$, write the double cover locally as $w_0^2=t^m$ up to a unit and normalize. Its canonical generator pulled from $S_0$ is a unit times $dt\wedge du/w_0$, by crepancy. For even $m$ its order is $-m/2$, and for odd $m$ it is $1-m$. Canonicity of $S_0$ excludes negative orders. Hence $m\le1$.

Every component $C$ of $R$ has
$RC=4p_a(C)-4+2(R-C)C\ge-4$
by adjunction. Every contracted curve is $K$-trivial. There are at most $2l$ uncontracted components of $R$, so
\begin{equation}\label{eq:all-immersion-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle z\ge -2l.$}
\end{equation}
In the equality case all the positive-degree components are disjoint rational lines of self-intersection minus four, disjoint from all the other components. There are no residual exceptional components by negative definiteness and orthogonality of $R$ to them.

\par\smallskip\noindent\emph{The length-two argument, including small squares.}\enspace
Suppose an uncontracted curve $D$ consists of points of rank less than two. At a general point $x$ of $D$ choose a failed tangent scheme $Z$ of length two for $H$. The tangent direction is transverse to $D$ by characteristic zero. Set $J=H-K$. Use the Reider extension
$0\to \cO_T\to F\to I_Z(J)\to0$.
It is locally free with the indicated zero scheme by the minimal failure of separation. Indeed $K+J=H$ is generated, and every proper nonempty subscheme of $Z$ is its reduced point. Failure of separation means that each section through that point vanishes on $Z$. This is the Cayley--Bacharach condition in the Serre construction, and $Z$ is a local complete intersection on the smooth surface. We give the small-square detail since $J^2$ may be only six. For an ample rational class $H+\epsilon A$ sufficiently close to $H$, a stable bundle $F$ would have scalar endomorphisms and no homomorphism to $F(K)$, since $K$ has negative slope. Thus $\chi(\End F)\le1$, whereas this Euler characteristic is $J^2-4\ge2$ by \eqref{eq:all-immersion-1} and rationality. Take a saturated rank-one subsheaf of at least equal slope, necessarily a line bundle $\cO_T(J-E)$, with quotient $I_W(E)$ for a zero-dimensional $W$. The original section projects to a nonzero section of $\cO_T(E)$ containing $Z$, since otherwise it has a divisorial zero from the positive slope of the subbundle. Use $E$ for the resulting effective divisor. The slope inequality gives $a=HE\le n$, using $HJ=2n$ and sufficiently small $\epsilon$ since $AE\ge0$. We have
\begin{equation}\label{eq:all-immersion-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle a-\frac{(a-l/2)^2}{w}+\frac z4
 \le\ JE-E^2=2-\operatorname{length}(W)\le2.$}
\end{equation}
Here the lower bound is Hodge index applied to $E+K/2$. The middle expression has the parity of $a$ by adjunction. A degree-one $E$ is impossible since $x$ avoids the contracted curves and a degree-one curve maps isomorphically to a line. In particular $a\ge2$.

These inequalities give only
\begin{equation}\label{eq:all-immersion-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \begin{array}{c|l}
  a=2 &\text{all cases}\\
  a=4 & n=4,\ z\le-l,\quad\text{or}\quad n=5,\ l=2,\ z=-4.
 \end{array}$}
\end{equation}
In either case the middle expression of \eqref{eq:all-immersion-2} is two. For the check, the lower bound increases with $a$ up to $n$. At $a=3$ it is at least $3-4/6-1>1$ for $l=2$, and at least $3-25/28-1/2>1$ for $l=1$. This excludes all odd values. At two it is strictly positive. At four the explicit bound with \eqref{eq:all-immersion-1} gives the indicated exceptions, and for $n\ge6$ even four is impossible. Thus $W$ is empty. In particular the original section on $E$ gives a section of $\cO_E(J-E)$ with zero scheme $Z$. On every reduced component of $E$ through $x$ its restriction has a zero and is nonzero generically.

We use a simple observation on positive parts of degree at most two. No moving lines are possible. A one-parameter family of curves mapping isomorphically to lines has square zero by Hodge index. Its general curves are disjoint and form a rational ruling of the rational surface. A general $H$-section would map in degree one to the base, contradicting its genus $n+1-l\ge3$. A moving irreducible component of degree two maps generically birationally by the surface hypothesis, hence is embedded as a smooth conic and cannot contain the failed scheme. Thus, if an effective divisor of $H$-degree at most two contains $Z$ for general $x$ on $D$, its positive part is $2D$, with $HD=1$. In applying this observation one can take $x$ very general, since the families of curves are countable in number and all isolated possibilities except $D$ avoid a very general point of $D$. A reduced $D$ alone at $x$ could not contain $Z$.

\par\smallskip\noindent\emph{The degree-two case.}\enspace
By this observation $E=2D+E_{\rm exc}$ with exceptional remainder. A general hyperplane through the image of $x$ cuts precisely $Z$ on $E$. Indeed it contains $Z$, has total intersection two and avoids all exceptional components of $E$. This hyperplane section and the section of $\cO_E(J-E)$ are nonzerodivisors on the Cohen--Macaulay curve $E$, since their zero schemes are finite. They identify $\cO_E(H)$ and $\cO_E(J-E)$ with the same invertible sheaf $\cO_E(Z)$. Comparing the two sections vanishing on $Z$ gives $\cO_E(K+E)=\cO_E$. In particular $E$ is orthogonal to every exceptional component in its support. One must also check exceptional curves outside its support. The following argument avoids assuming this extra orthogonality.

The support of $E$ is connected. Any other connected component would be purely exceptional and have self-intersection zero by the adjunction just obtained, contradicting negative definiteness. Also $E^2=2ED=-KE=RE/2$. If $ED<0$, all other components of $R$ have nonnegative intersection with $E$. Exceptional components in $E$ have intersection zero and all curves outside $E$ pair nonnegatively with it. Thus $RE\ge ED$, since $R$ is reduced. This contradicts $RE=4ED$. Hence $E^2\ge0$, and Hodge index forces $E^2=0$. Now $E$ is nef, and every component of $E$ is a smooth rational curve of self-intersection minus two by adjunction, since $D$ maps isomorphically to a line.

The multiplicities of $E$ are primitive. Otherwise $E=2P$, with $P$ of arithmetic genus one and $H$-degree one. Write $P=D+G$ with $G$ exceptional. By duality $h^1(\cO_P(H))=h^0(\cO_P(K+P-H))$. The restriction to $D$ has negative degree, so these sections come from $\cO_G(K+G-H)=\omega_G$, since $H$ restricts trivially to $G$. But $h^0(\omega_G)=h^1(\cO_G)=0$ for every effective cycle on a rational exceptional configuration, by rationality of the singularities and the theorem on formal functions, or the ADE intersection criterion. Thus $h^0(\cO_P(H))=1$ by Riemann--Roch, impossible for a generated line of degree one.

The reduced branch $R$ is disjoint from $E$. Indeed $RE=0$, and every component of $R$ has nonnegative intersection with $E$. A component outside $E$ therefore misses $E$. If a component is shared, the part of $R$ in $E$ is orthogonal to each component of $E$ since $R=-2K$. The intersection matrix has nonnegative off-diagonal entries and kills the positive multiplicity vector. Scaling rows and columns by these multiplicities gives the negative Laplacian of a connected weighted graph. Hence the multiplicities generate the kernel. The shared part would be a positive integral multiple of $E$ by primitivity, impossible by reducedness.

Consequently $\cO_E(2E)=\cO_E(-2K)$ is trivial. The reduced support of $E$ has arithmetic genus zero. Indeed it is not proportional to $E$ by primitivity and nonreducedness, hence has negative square by the kernel computation and has canonical intersection zero. It is thus a rational tree by connectedness. Its Picard group has no two-torsion. The same holds on $E$, since the kernel of restriction to the reduction is unipotent, by the nilpotent ideal sequence and the logarithm in characteristic zero. Hence $\cO_E(E)$ is trivial. Rationality of $T$ now gives a free pencil of divisors of class $E$, by lifting the constant section on $E$. Its general fibre is connected by primitivity of the multiplicities, since otherwise over the rational base a member of the pencil is a sum of disjoint fibres or a multiple of a single fibre. The connected special $E$ cannot be such a sum or multiple. This is a genus-one pencil of $H$-degree two, impossible by generic birationality.

\par\smallskip\noindent\emph{The degree-four exceptions.}\enspace
Put $L=J-2E$. Then $HL=2n-8$, $L^2=2n+l+z-8$.
For $n=4$, $HL=0$. If $L^2=-1$, then $KL$ is odd and one of $L,-L$ has Euler characteristic at least one. This class is effective since $H(K\mp L)<0$, but an effective $H$-null class is $K$-trivial. This is a contradiction. If $L^2=0$, then $L$ is numerically zero by Hodge index and trivial by rationality. The extension with subbundle $\cO_T(J-E)$ therefore splits as $\cO_T(E)^2$, since $H^1(\cO_T)=0$. The failed scheme is a finite intersection of two members of $|E|$. Moreover any finite such intersection $Z^\prime$ fails separation by $H$. Indeed the Koszul sequence $0\to\cO_T(K)\to\cO_T(K+E)^{\oplus2}\to I_{Z^\prime}(H)\to0$ gives a surjection $H^1(I_{Z^\prime}(H))\to H^2(K)$ since $H^0(-E)=0$. Also $H^1(H)=0$ by the restriction sequence to a general $H$-section and $l>0$. The system has no fixed component. If it maps to a curve, the finite intersections of general pairs are supported in the finite base locus, of total intersection two there, so every finite pair has that same support. This contradicts the variation of $x$ on $D$, since $2E\sim J$ determines $E$ uniquely in the torsion-free Picard group of the rational surface. If it maps to a surface, the finite intersection of general pairs includes a general point of $T$ at which the $H$-map is a local isomorphism onto a smooth open of its image and is injective on the full fibre. The map then separates the length-two intersection, a contradiction. This disposes of $L^2=0$.

The remaining case for both $n=4,5$ has $l=2,z=-4$. By \eqref{eq:all-immersion-1}, $R$ consists of four disjoint rational lines $C_i$ of square minus four. All contracted curves are disjoint from these lines by $R=-2K$. Write $t_i=LC_i$, which are odd since $JC_i=-1$. In dimension parameter $n=5$, $L^2=0,HL=2$. Put $H'=H+\sum C_i/4$, of square nine and perpendicular to all $C_i$. Projection gives
\displaybox{0\le (2+\textstyle\sum t_i/4)^2/9-\sum t_i^2/4 .}
Writing $a=\sqrt{\sum t_i^2}/2\ge1$, Cauchy gives $3a\le 2+a$. Thus every $t_i=1$. Then $EC_i=-1$ for all $i$. The four lines exhaust the positive degree of $E$, leaving no possibility of containing the failed tangent at general $x$.

For $n=4$, $L^2=-2$ and $HL=0$. As in the odd-square case, Riemann--Roch forces $KL=0$, since otherwise one of $\pm L$ is effective with nonzero $K$-intersection. Thus $\sum t_i=0$, and projection to the four disjoint components gives $\sum t_i^2\le8$ by negative definiteness in $H^\perp$ after orthogonalizing, or directly as follows. The residual vector after projecting $L$ onto the $C_i$ is still perpendicular to $H$ since $\sum t_i=0$. Hence all $t_i=\pm1$, with two of each. Therefore $E$ contains at least two fixed lines, say $C_1,C_2$, with $EC_1=EC_2=-1$. For every $C_i$ one has $(J-E)C_i\le0$, so a line $C_i$ cannot be $D$. The section on $E$ with zero scheme $Z$ would restrict nontrivially to that line with a zero. Subtracting $C_1+C_2$ leaves a divisor of degree two still containing $Z$. By the observation following \eqref{eq:all-immersion-3} its positive part must be $2D$. Intersecting $E$ with $C_1$ now gives $-1=-4+2DC_1$ since all exceptional curves are disjoint from the branch. This is impossible. The exclusion of all failed tangent curves proves the assertion.
\end{proof}

\section{Fixed singular points of the signed K3 model}\label{sec:all-fixedbranch}

We determine the local moving lattices at the singular points and bound the number of occurrences of a nonzero label.

Continue Section~\ref{sec:all-branch}, after the quotient $T_0$ has been shown Gorenstein and the cone case excluded. All local assertions here use a general hyperplane through the prescribed image point, with integral total member upstairs. This allows several points over one projective image point until the local moving-rank test itself separates them.

\subsection{Local classification}
\begin{lemma}\label{lem:signed-local-model}
Let $o\in S_0$ be a singular point fixed by the anti-symplectic involution and $p\in T_0$ its quotient. Then $T_0$ is smooth at $p$, and there are analytic coordinates in which
\displaybox{S_0:\quad u^2=y^2-x^m,\qquad
          T_0:\quad (x,y),\qquad m\ge2 .}
The general hyperplane curve through the image of $p$ is smooth at $p$. There are two local possibilities.
\begin{enumerate}
\item Contact of order two gives anti moving rank one and a nodal smoothing upstairs of thickness $m$.
\item Forced contact of order three requires failure of immersion on the quotient. The possibilities are $m=2$ with type III and $m=3$ with type IV.
\end{enumerate}

\end{lemma}
\begin{proof}
First the cover is flat near $p$. In fact multiplication by the nowhere-vanishing anti generator of $\omega_{S_0}$ identifies the anti part of $\pi_*\cO_{S_0}$ with $(\pi_*\omega_{S_0})^+=\omega_{T_0}$. The latter assertion follows in codimension one by the local double-cover formula, then by reflexivity, or by finite duality. Both direct images are Cohen--Macaulay on the normal surface, as is seen on a system of parameters. Thus the anti-summand is invertible and the equation is $u^2=f$. The branch is reduced by normality.

Write $h$ for a local equation of the hyperplane curve on $T_0$ and $a$ for the length of $\cO_{T_0,p}/(f,h)$. The notation of Section~\ref{sec:all-branch} gives $\mu_0+a-1\le2$. If $p$ is singular then $a\ge2$, $\mu_0\ge1$, hence $a=2$ and the downstairs germ is a node. Indeed a parameter ideal of colength one would make $T_0$ regular. The reduced Cartier curve at a singular surface point has embedding dimension at least two, and its Milnor number is $2\delta-r+1$ for $r$ branches. Equality to one forces $r=2$ and $\delta=1$, since $\delta\ge r-1$. Since $S_0$ has embedding dimension three, $f$ has nonzero linear part in an ambient three-space for $T_0$. The functions $h,f$ have independent linear parts there and the remaining coordinate gives a nonzero square in the quadratic term of the hypersurface equation. Indeed otherwise the length of the quotient by these two functions would exceed two. Splitting off that square gives
$T_0:\quad z^2=F(f,h)$.
The order of $F(f,0)$ is two by the node assertion. Substituting $f=u^2$ gives a central curve of type $A_3$ upstairs, with its two branches individually preserved by $u\mapsto -u$. Its local first homology has rank three. The one-dimensional boundary subspace is invariant under the involution and has monodromy one. It is the entire invariant part since $\mu_0=1$.

To compute the action on the anti-part apply Weierstrass preparation to $F$ as a polynomial of degree two in $f$, obtaining
$z^2=u^4+A(h)u^2+B(h)$.
Here $\ord_0 A\ge1$ and $\ord_0 B\ge2$, since $F$ has no linear term. Absorb the square root of the unit into $z$. On a nearby fibre the double cover of the local $u$-disk contains all four branch points and capping the two boundaries gives its smooth elliptic compactification. Write $h=t^2$, $u=tU$, $z=t^2 Z$. The descended family before twisting is
$Z^2=U^4+(A(h)/h)U^2+B(h)/h^2$.
If the central quartic has four distinct roots, the central curve is smooth. If it has a double zero but is not $U^4$, or two double roots, the central family is nodal, so its monodromy on elliptic homology is unipotent. For two double roots the normalization has two rational components meeting at two nodes, and the same conclusion follows by the local nodal formulas. Returning to the original family twists by $(U,Z)\mapsto(-U,Z)$, acting as minus one on elliptic homology. This gives forbidden eigenvalues minus one.

Suppose that the central quartic is $U^4$. In this case $\ord_0 A\ge2$, $\ord_0 B\ge3$. The equation $z^2=u^4+A(h)u^2+B(h)$ can then define a rational double point only if $\ord_0 B=3$. Otherwise the ordinary double-plane branch has multiplicity at least four, impossible by the ADE equations (equivalently the weighted orders $(1,1,2)$ of $(u,h,z)$ give a discrepancy at most minus one). For order three use instead $h=t^4,\ u=t^3 U,\ z=t^6 Z$. The limit quartic is $Z^2=U^4+c$, $c\ne0$, and gives good elliptic reduction. The deck action $t\mapsto\zeta t$ acts on $dU/Z$ by $\zeta^3$, the character opposite to allowed type III. The elliptic quotient here is exactly the moving weight-one piece with nontrivial character. Capping the two boundary circles kills the invariant boundary. Equivalently in the semistable reduction one sees the smooth elliptic component with this action by the displayed rescaling, on the affine chart away from the two points at infinity. Its smooth model has the elliptic compactification as a component, and the involution negates its differential. Any other parts with this character would already exceed moving rank two. Thus the character test of Section~\ref{sec:all-Acase} applies. This excludes every singular quotient point below a fixed singularity.

At a smooth quotient point we have $f\in\mathfrak m_p^2$, so $h$ must have a linear part by the local rank bound and intersection multiplicity. In coordinates $(x,h)$, $a=2$ gives the claimed normal form by splitting off the square in $x$, with thickness $m\ge2$ by singularity. The crossing branches upstairs are exchanged. The pinching circle is anti. If $a=3$ the central curve upstairs is a cusp and the moving elliptic part is anti. The Weierstrass test in Section~\ref{sec:all-Acase} allows only types III and IV among singular total spaces. In a Weierstrass equation $u^2=x^3+A(h)x+B(h)$, singularity means $\ord B\ge2$. For III the total singularity would be $A_1$, corresponding to a branch node. For IV the total singularity is $A_2$, corresponding to a branch cusp. Thus one must also allow $m=2$ if the linear part of every hyperplane through the point is forced along one of the two branch tangent directions. Both anomalies require failure of immersion of the quotient map at the prescribed point.

For $l\ge3$ there is no such anomaly. On a smooth general hyperplane section $D$ of $T_0$ the system restricts to the complete system of a line bundle of degree at least $2g+1$ by Section~\ref{sec:all-branch}. This line bundle is normally generated by the classical normal generation theorem for curves. The section ring of $H$ on $T_0$ is then generated in degree one. Indeed any section in degree $j$ restricts on $D$ to a polynomial in degree-one restrictions, which lift, and the difference is divisible by the defining section of $D$. Since $H$ is ample on $T_0$, it therefore embeds that model.
\end{proof}

\subsection{Ordinary tangencies and integral orientations on singular models}
This step works for every $g=n+1-l\ge1,\ l>0$, before any bound on the thicknesses. For $l\le2$ first use only Lemma~\ref{lem:signed-rational-immersion} and the paragraph \emph{The branch is embedded} below, whose proof uses the complete K3 system independently of the integral arguments. Thus the morphism of $T_0$ to projective space is finite birational, immersive on the smooth locus outside finitely many points, and embeds the branch scheme. For $l\ge3$ the entire quotient is embedded as above.

The dual variety of the surface is a hypersurface. Indeed a developable surface in characteristic zero is ruled by lines, including the cone case. The ruling base would be rational since the surface is rational. The general hyperplane curve would be birational to this base by intersecting each ruling line once, contradicting $g>0$. By biduality and generic smoothness, a general tangent hyperplane gives one ordinary node at a general smooth point, away from the branch. There are no further singularities of the section on $T_0$. In fact the isolated exceptional images impose linear conditions of containment, and at immersed points on the exceptional curves of a birational parametrization into a nonnormal image the hyperplanes containing the tangent plane sweep out a set of dimension at most $n-2$. Here one considers uncontracted curves on the finite model above the nonsmooth locus of the projective image. The nonlinear duals of branch components are distinct from the surface dual and from one another by biduality. On the normalization of the branch, any exceptional points of nonimmersion or singularities impose further linear conditions. Thus the only other nonlinear divisorial degenerations are ordinary simple tangencies to the nonlinear components of the branch. An embedded branch line gives none.

The general nodal member $D$ of the surface tangent divisor is integral. It avoids the singularities of $T_0$, and is connected by ampleness. If two components $D_1,D_2$ met in the single separating node, on the minimal resolution they would have $D_i^2=HD_i-1\ge0$. If both squares are positive, Hodge index forces both to equal one since $D_1D_2=1$. Then $w=H^2=4$, so $n=4,\ g=1,\ l=4$. The quotient is embedded and both components are integral conics, giving genus zero for $D$, a contradiction. Otherwise a component of square zero has degree one and maps isomorphically to a line. It gives a free rational pencil by the restriction sequence and rationality, and a smooth $H$-member maps by degree one to the pencil base, again impossible. The double cover of the normalization of $D$ is branched at $2l>0$ distinct smooth points. It is connected, and deleting the disks at the inverse images of the node preserves connectedness. Their first-order smoothing parameters come from the usual node evaluation.

A general branch tangency has smooth connected $D$. Its pullback has an ordinary node with first-order smoothing by the ordinary contact. Its normalization is connected for $l\ge2$ by the remaining branch. For $l=1$, a splitting would force $L_D=(-K_{T_0})|_D=\cO_D(p)$ at the contact point, since the restricted branch section would be a square. Then $H|_D=K_D+p$ has a base point, impossible. These arguments also show that the above nonlinear degenerations give genuine unipotent rank-one monodromies on the anti-part. Conversely every nonlinear discriminant prime of the original fibration must occur among them because the permitted local types all have nontrivial monodromy.

Write $s_t$ for the ordinary surface weight. In orthonormal signed coordinates $u_i$ the corresponding tangent arc has the form $\sqrt{s_t}(u_i\pm u_j)$, and an ordinary branch arc has the form $\sqrt{2s_b}\,u_i$ for its weight $s_b$. Indeed in a general codimension-two linear section the first meridian transposes two positions with compatible signs and the second changes one sign. These inertia descriptions also hold in the low degrees. A general linear section through the image of an immersed branch of the surface meets that branch transversely, giving an unramified sheet even if there is another preimage of the same point. The finitely many singular or nonimmersive points impose codimension two in this Grassmannian. In particular the only ramification in codimension one comes from the two ordinary tangencies. The Grassmannian is simply connected, so their conjugates generate, and transitivity makes the transposition graph connected.

Use the scale $m_i=u_i/\sqrt{s_t}$. The surface orbit spans $W$ by simplicity and its scaled edges $m_i\pm m_j$ are integral dual labels by arc divisibility. Changing vertex signs on a spanning tree gives all differences, and some sum is required for full span. This proves integrality of the even-sum lattice. The extra vector coset is fixed and has fixed representatives at all nonlinear meridians, since $w=n+g-1\ge4$. Apply criterion 1 of \hyperref[sec:all-lift]{the lifting calculation} to obtain the individual labels on a general star. Their pairing on the curve, computed as in \hyperref[sec:all-signed]{the smooth calculation}, gives
\displaybox{\Lambda\subset\Gamma,\qquad J|_\Lambda=c\lambda,\qquad c=2/s_t .}
Indeed the orbit coefficient is $2w\|m_i\|^2/w$, and the multiple of the induced cohomology map is globally defined, so integrality on one general star gives an inclusion of integral local systems. The map has full rational anti-image by $q=0$. Primitivity of $\lambda$ forces $c$ integral, so $s_t=2$ or 1 without any assumption on the gcd of the ordinary weights. The pairing of incident arcs is divisible by both weights and has square $2s_ts_b$, giving $s_b/s_t\in\{1/2,2\}$. For a surface node difference $a=\delta-\tau\delta$ the coefficient in the $J$-transvection is $1/2$. If the actual generator is $u a$, comparison with the primitive $\lambda$-transvection gives $u^2=c s_t/2=1$. A branch circle has coefficient one instead, giving $u^2=c s_b$. The branch generator is $\delta$ or $2\delta$ for $c=1,\ s_b=1$ or 4 respectively, and $2\delta$ for $c=2,\ s_b=2$. In particular $(T_i-1)M\subset\Lambda$ for all ordinary meridians, where $M=(1-\tau)H_1(C,\ZZ)$.

\subsection{Local monodromy at the point hyperplanes}
Suppose $g\ge1,\ l>0$. Write $J$ for the intersection form on $H_1(C,\ZZ)$, $\Gamma=H_1(C,\ZZ)^-$, $M=(1-\tau)H_1(C,\ZZ)$, and $J|_\Lambda=c\lambda$ as above. A \emph{special point} is the image on $T_0$ of a singularity of $S_0$. For the moment suppose the general curve over each special point hyperplane is integral upstairs and has just one orbit of nodes of thickness $m$. Suppose also that these hyperplanes and the ordinary tangencies exhaust the discriminant divisors. These assumptions hold when $H$ embeds $T_0$. Indeed the fixed points were treated in Lemma~\ref{lem:signed-local-model}, and off the branch one applies the exchanged-pair calculation of Section~\ref{sec:all-enriques}. An embedded generic section of a rational double point of type $D$ or $E$ cannot be nodal, and the allowed cuspidal types have total space smooth, $A_1$ or $A_2$.

Write $\delta_p$ for the pinching circle at a fixed point $p$. At an exchanged pair over $q$ write $a_q=\delta_q-\tau\delta_q$, with one of the two circles chosen.
\begin{lemma}\label{lem:signed-displacement}
Assume that the special points have distinct projective images, that those off the branch map outside its image and that $H$ is immersive along every branch line containing at least two special points. For a fixed special point $p$, let $d_p$ be the positive generator of $J(\delta_p,\Lambda)$. Then the following hold.
\begin{enumerate}
\item $(T_i-1)M\subseteq\Lambda$ for every meridian $T_i$.
\item We have $d_p\in\{1,2\}$ and the local moving generators and weights are
\displaybox{\begin{array}{c|c|c}
 & \text{primitive moving generator in }\Lambda & \text{weight}\\ \hline
  p\text{ fixed} & m_p d_p\delta_p & m_p d_p^2/c\\
  q\text{ exchanged} & m_q a_q & 2m_q/c
\end{array}}
\end{enumerate}
\end{lemma}
\begin{proof}
Write $G=M/(M\cap\Lambda)$. The ordinary meridians act trivially on $G$ by the ordinary moving generators. We first prove the same for the point hyperplanes of points on a branch line containing at least two special points.

\par\smallskip\noindent\emph{When a fixed singularity lies on a branch line.}\enspace
Let $L$ be such a line and $p\in L$ a special point. The residual system of hyperplanes containing $L$ is generated along $L$. Indeed at any point of $L$ some such hyperplane misses the transverse tangent direction by immersivity. Since $HL=1$ and $H^2>1$, we have $L^2\le0$ by index. A general residual member $R$ thus meets $L$ transversely in $1-L^2>0$ points away from branch singularities. Fix a crossing $r$.

Displace $L+R$ by a section whose restriction to $L$ has one simple zero $a$, allowed to move along $L$. Off the crossings, the perturbed curve is a graph near $L$. It meets $L$ at $a$, and meets the other branch near $p$ in the group of points determined by the contact there. One of these points coalesces with $a$ in the ordinary thickness-$m_p$ degeneration as $a\to p$. To see this, write $p=(0,0)$, $L=(x=0)$ and the other branch as $x=y^k v(y)$ with $v(0)\ne0$ and $2k=m_p$, choosing $y$ unramified on both branches. The graph is $x=t(y-a)u(y,a,t)$ with $u$ a unit. At $a=0$ the derivative at $y=0$ of $y^kv(y)-tyu(y,0,t)$ equals $v(0)-tu(0,0,t)$ for $k=1$ and $-tu(0,0,t)$ for $k>1$. Both are nonzero for sufficiently small $t\ne0$. Hence exactly one of the other endpoints approaches $a$. Its difference from $a$ vanishes to order $k$, by substituting $y=a$ and dividing by a unit. The local smoothing of the double cover has parameter a unit times the square of this difference. For a fixed sufficiently small displacement, follow the arc defining the pinching circle from the endpoint $a$ to that second endpoint, along a path of $a$ from near $p$ to near $r$ avoiding the finitely many remaining marked points and crossings. Outside small endpoint disks this can be done in a narrow strip along the path by the graph description. Choose disjoint disks about $p$ and $r$. Once $a$ leaves the first disk the other endpoints near $p$ remain inside it, by continuity of the intersections with the other local branch. Extend their isotopy inside that disk, attaching the exterior part of the arc along the strip. The joining arc can be chosen to enter the disk of $r$ only once, ending at $a$.

At $r$ choose coordinates with $L=(x=0)$, $R=(y=0)$. The perturbing section may be taken linear in the coordinate $a$ of its zero on $L$, using two sections spanning $H^0(L,\cO_L(1))$. After multiplication by units and a change of the transverse coordinate, the perturbed equation has the form
$F=xy-t(y-a+xB(x,y,a))=0$.
For $t\ne0$ small there is a unique nearby nodal parameter $a_*(t)$. Indeed the equations $F_x=F_y=0$ solve for $x_*=t+O(t^2)$, $y_*=O(t)$ by the implicit function theorem. At this critical point $F/t=a+O(t)$, with derivative $1+O(t)$ in $a$. Hence $a_*=O(t)$, and the Hessian is nondegenerate. In particular the node is off the branch.

Fix a small $\rho>0$. For $|a|<\rho/4$ the circle $|y|=\rho$ on the graph
$x=t(1-a/y)+O(t^2)$
has winding number zero about $x=0$. At the critical parameter the branch of the nodal curve meeting this circle avoids $x=0$ throughout the disk. In fact, substituting $x=x_*+(y-y_*)u$ into $F$ and dividing by $(y-y_*)^2$ gives at $t=0$ the equation $u=0$. Its constant term in $u$ is $O(t^2)$ since $F_{yy}=-tx B_{yy}$ at $x=x_*$. Thus $u=O(t^2)$ uniformly on the disk. The outer circle consequently represents the vanishing circle in the complement of the branch, by the nodal smoothing in a smaller ball and the intervening annulus. Its two lifts give a difference $a_r\in\Lambda$ by the ordinary surface calculation. Here the local discriminant germ is smooth by $\partial_a F\ne0$, and general points of this germ are ordinary surface tangencies by immersivity at the node. We may perturb the paths off the other discriminant components without changing the isotopy in these disks.

Transport to a smooth parameter near $a_*(t)$ inside the disk at $r$. The other endpoint stays in the disk at $p$, and the strip can be kept fixed outside these two disks. The joining arc crosses the outer circle at $r$ once. Its two lifts forming $\delta_p$ meet the two lifted circles once each with opposite intersection numbers. Hence
$J(a_r,\delta_p)=\pm2$.
Consequently $d_p\mid2$, so $2m_p\delta_p\in\Lambda$ by Picard--Lefschetz. In particular $(T_p-1)M\subset\Lambda$ at these points, since intersection with a difference is even.

\par\smallskip\noindent\emph{Transport at all point hyperplanes.}\enspace
Fix any special point $p$, and let $D_p$ denote its point hyperplane. Let $V_p\subseteq M$ be the image under $1-\tau$ of the local vanishing homology at $p$, transported from a general point of $D_p$. It is generated by $2\delta_p$ or by $a_p$. We show that its image in $G$ is fixed by every meridian.

Take a general line in $D_p$ and displace it to a general line in the full system as in Section~\ref{sec:all-enriques}. For any other special point $q$ whose meridian has not yet been proved trivial on $G$, the joining line of the two images cannot be a branch line. A general member through the two images is therefore reduced upstairs. Indeed fixed curves downstairs map to the joining line and occur with multiplicity one, since the morphism is generically immersive along each curve and a hyperplane containing a line need not contain a prescribed tangent plane. None is a branch component. Apply Bertini to the moving part and use the reduced double cover away from the branch.

Choose disjoint small disks about the exceptional values of the limiting line in $D_p$. Outside these disks the local cycles at $p$ transport in Milnor neighbourhoods along the displaced line. At a limiting value belonging to $D_q$ as above, reducedness gives isolated singularities. Use disjoint Milnor balls about them, grouping exchanged balls in pairs. Over the small disk the family outside the balls is topologically trivial by proper submersion with boundary. The $p$-cycles can be transported inside the balls at $p$, even if the singularities there worsen at the limiting value. A meridian about the displaced $D_q$-value acts trivially on these cycles, since the family in the $p$-balls is smooth near that value. This works for each $q$ separately, including when several $D_q$ meet the limiting line at the same value. All other meridians in the disks act trivially on $G$ by the preceding calculation.

Choose the paths to the discs and to the individual punctures inside them as a geometric basis of meridians. The remaining puncture, the intersection of the displaced line with $D_p$, is determined by the product relation. Hence it too fixes the image of $V_p$. The general line surjects on the fundamental group of the discriminant complement. Thus this image is fixed by the entire group, independently of the path used to transport it. Van Kampen on the resolved K3 pencil gives generation of $H_1(C,\ZZ)$ by the full local vanishing groups. At a node of thickness $m$ the resolved fibre inserts a rational chain. Collapsing the neck kills its primitive circle in the tube, even though the image of monodromy minus identity on the nearby fibre contains only its $m$-fold multiples. The differences at ordinary tangencies already vanish in $G$. Applying $1-\tau$ proves triviality on $G$.

The normalization of the general member on a point hyperplane is connected. Thus a cycle dual to a single neck can be closed in the exterior of all the necks. Taking differences gives $J(\delta_p,M)=2\ZZ$ and $J(a_q,M)=2\ZZ$. The Picard--Lefschetz coefficients for $J$ are $m_p$ and $m_q/2$, respectively. Indeed for an anti-cycle $v$ the contributions of an exchanged pair add to $m_q J(\delta_q,v)(\delta_q-\tau\delta_q)$, and $J(a_q,v)=2J(\delta_q,v)$. Hence $2m_p\delta_p,m_q a_q\in\Lambda$. By saturation,
$(T_i-1)M\subseteq \Lambda\cap\im(T_i-1)_{\QQ}=(T_i-1)\Lambda$.
At a fixed point the last group is $m_pd_p\ZZ\delta_p$, so $d_p\mid2$. At an exchanged pair, $J(a_q,\Gamma)\subseteq2\ZZ$, so the group is $m_q\ZZ a_q$. Dividing the $J$-pairings of these generators with $\Lambda$ by $c$ gives the indicated weights.
\end{proof}

\subsection{The abelian covering}
Put
$G=M/(M\cap\Lambda)$.
The map $H_1(C,\ZZ)\to G$ via the difference descends to $H_1((S_0)_{\rm sm},\ZZ)$. Indeed at an ordinary tangency the differences of the vanishing circles lie in $\Lambda$. At a singular point the multiples by the thickness of the corresponding differences lie there. These are exactly the relations imposed upon passage to the smooth-locus homology by the pencil calculation of Subsection~\ref{sec:all-Acase-sub3}. We obtain a connected abelian cover of the smooth locus, with involution acting on $G$ by inversion. The image $h_p\in G$ at a fixed singularity has order
$m_p d_p/\gcd(2,m_pd_p)$,
since it is the class of $2\delta_p$. At an exchanged pair the order is $m_q$ and the labels are opposite, since they are the classes of $\pm a_q$. For $c=2$ the relation $m_p d_p^2/2\in\ZZ$ implies $2\mid m_p d_p$. All ordinary branch generators are then doubled too, so $\Lambda\subset M$ by integral generation, and $d_p=2$ at every fixed singularity. In general the normalization in the cover is smooth except possibly for residual $A_1$-points at the even fixed points with $d_p=1$, by the link order computation.

\subsection{Repeated order-two labels for an embedded quotient}
\begin{lemma}\label{lem:signed-repetition}
Suppose $T_0$ is embedded, $g\ge1$, $l>0$, all exchanged singularities have thickness two and $2G=0$. Then each nonzero element of $G$ occurs at most twice among the labels on $S_0$, counting an exchanged pair twice. If the two occurrences are fixed points, they lie on a common branch line and both satisfy $(m_p,d_p)=(2,2)$.
\end{lemma}
\begin{proof}
The order formula gives $(m_p,d_p)\in\{(2,2),(4,1)\}$ at a fixed point with nonzero label and $(m_p,d_p)=(2,1)$ at a fixed singular point with zero label.

\par\smallskip\noindent\emph{The simultaneous test.}\enspace
Suppose that $p$ and $q$ are distinct points of the quotient with nonzero equal labels and denote their joining line by $J_0$. A generic section through the two points is parametrized by the codimension-two linear system of hyperplanes containing this line. Unless $J_0$ is a branch line, we will show that at a general member the two point axes $e_p,e_q$ are independent and are the only moving directions, with nodal local models. This is incompatible with Section~\ref{sec:all-torus}. In the discriminant quotient $G=M/(M\cap\Lambda)$, the primitive vectors $e_p,e_q$ have halves in $M$ representing their respective labels. Indeed the halves are $a_i$ at an exchanged pair, and $2\delta_i$ at either of the listed fixed types. Their half-sum belongs to $\Lambda$, contradicting primitivity. Here the local axes are constant under the local monodromy, by the ordinary nodes with no other degenerations. The simultaneous test also applies in the presence of isolated singularities having identically trivial anti-monodromy.

For use with possibly reducible central members, independence can be seen by the limiting period covectors. At a thickness-$m$ node write the transverse family as $xy=t^m$, where $t$ is the hyperplane evaluation at the singular point up to an analytic unit. This normal form holds also in other hyperplane parameters near a section with an ordinary node there. The relative parametric Morse lemma gives $xy=F$, and the only nearby local critical values are the hyperplanes through the point, with fixed generic thickness $m$. On the slice with those other parameters fixed, the K3 form is a unit times $dx\wedge dt/x$ by crepancy and the hypersurface residue formula. The period of its contraction with the transverse motion tends to a nonzero multiple of $2\pi i$ on the shrinking circle. For motions tangent to $t=0$ the period tends to zero. Indeed their variations of the section equation vanish at the node, hence multiply the contracting differential by a function tending uniformly to zero on the shrinking neck, using a fixed local family of hyperplane equations divided by a nonvanishing section. At exchanged nodes the two contributions to the difference add by anti-invariance. Thus these two periods have linearly independent limits, the two evaluation covectors on the hyperplane system. They are independent because $T_0$ is embedded and $p\ne q$. Any rational linear relation of the cycles would give the same relation on these periods and their limits.

\par\smallskip\noindent\emph{A line not on the quotient surface.}\enspace
Assume first $J_0\not\subset T_0$. At an exchanged point, the section downstairs is a node. Indeed at an embedded $A_1$ the tangent cone is a nonsingular projective conic and containing $J_0$ imposes at most one further linear condition on the forms cutting its tangent cone. They cannot all be tangent to the conic since its dual contains no line. At a fixed point, $T_0$ is smooth and the general section through both points is smooth there, since containment of a line does not force containment of the entire tangent plane.

If one point is fixed, projection from the line has surface image. Otherwise the moving system is composed with a pencil and a general hyperplane pulls back to at least $n-2\ge2$ moving pieces since the projected curve spans $\PP^{n-2}$. Each such piece would contain the fixed point, which is a base point. Indeed resolve the system and take its Stein factorization over a curve. If the exceptional fibre of a base point mapped to a finite set on this curve, a general member would avoid the point. Hence the exceptional fibre dominates the curve and every moving piece passes through the base point. This contradicts smoothness there.

When the projection has surface image, a general member $D$ is integral both on $T_0$ and after pullback to $S_0$, by Bertini with finite base locus. We check there is no forced extra contact at a fixed point $p$. Write $L_D=(-K_{T_0})|_D$ of degree $l$. The hyperplane system on $D$ is complete $K_D+L_D$, by adjunction and rationality. If the branch contact exceeds two, then the line $J_0$ contains the length-three scheme $Z=2p+q$ on $D$. The tangent direction at $p$ is forced by one tangent direction of the branch, which is possible only when the joining line is that tangent. Thus $H$ fails to separate $Z$. Duality on the integral Gorenstein curve $D$ gives a nonzero injection
$I_Z\hookrightarrow \cO_D(-L_D)$
with cokernel of length $3-l$. This already excludes $l\ge4$.

If both points are fixed, $l\le2$ is impossible in this extra-contact situation by the total branch degree $2l$. For $l=3$ we have $L_D\sim 2p+q$. Thus the branch on $D$ is linearly equivalent to $4p+2q$, and contains $3p+2q$. The remaining effective divisor of length one must be $p$. Indeed $D$ has positive arithmetic genus and cannot carry two distinct linearly equivalent smooth points of degree one, which would give a finite birational map to the projective line. Consequently the branch is the square of a section of $L_D$, contradicting integrality upstairs.

If $q$ is exchanged, $l=3$ would make the ideal of a node invertible at $q$, impossible. For $l=2$ the cokernel of the injection must be supported at $q$ for the same reason. Its image is therefore $I_q(-L_D)$. On the partial normalization at $q$, cancelling the common pullback of $I_q$ gives $L_D\sim 2p$ there. This integral curve has positive arithmetic genus since $g=n+1-l\ge3$. Again the remaining length-one branch divisor equals $p$, forcing a split double cover. For $l=1$ the contact is automatically at most two. This proves the claimed ordinary local form at both points.

At an integral member upstairs the vanishing spaces from separate isolated singularities are independent. One can see this from the local-to-global vanishing sequence and the isomorphism on degree two, or by cutting the nearby curve and using connectedness of the exterior normalization. The two ordinary node axes lie in the radical of the combined local moving space since all other singularities are disjoint. By the affine rank inequality
$\dim V+\dim(V\cap V^\perp)\le4$
of Proposition~\ref{geo:movrank} at a general point of this codimension-two system, there is no other nontrivial anti-invariant moving space. To justify this use disjoint Milnor balls for the integral central curve. The exterior has trivial local transport after shrinking the base around this member. Any deformation loops supported in the remaining balls give moving vectors in the other independent vanishing spaces. Thus only the two axes occur. In particular, every additional divisorial branch through the member would supply a nonzero meridian image supported in another Milnor neighbourhood, which is impossible. The two local twists have disjoint supports, so Lemma~\ref{geo:joint} applies.

It remains here to consider projection composed with a pencil, necessarily for two exchanged points. The moving pieces all contain both nodes, so there are exactly two pieces and $n=4$. Each general piece lies in a plane through $J_0$. The two planes are distinct. Write $a=(8-l)/2$ for their common degree. The intersection length of the two integral plane curves is
$g+1-(a-1)(a-2)=-a^2+5a-4$
by the genus formula and $g=5-l$. This length is at least two from the two nodes. Here the two pieces have the same degree since they vary in the same family. Each has arithmetic genus $(a-1)(a-2)/2$, and the exact sequence of their union subtracts their intersection length from the sum of their Euler characteristics. Since $l>0$, one has $a=2$ or 3, and the length is exactly two. In particular there are no other base points, as they would belong to both moving pieces. Away from the two nodes the general section and its pullback are smooth by Bertini. The period covectors prove independence even in this case. This completes the simultaneous test when $J_0$ is not on the surface.

\par\smallskip\noindent\emph{A line on the quotient outside the branch.}\enspace
On the minimal resolution $T'\to T_0$ write $J$ for the strict transform of $J_0$. This is a smooth rational curve. Its proper map onto the line has degree one and finite fibres. We have $J^2\le-1$. Indeed its $H$-degree is one, so the index theorem gives $J^2\le0$. Equality would give a free rational pencil by restricting $\cO(J)$ to $J$ and using rationality, and a general hyperplane curve would map with degree one to its base, contrary to $g\ge1$. For the branch divisor $B$ pulled back to $T'$,
$BJ=4+2J^2$
by adjunction. Thus if the line is not a branch component, $J^2=-1$ or $-2$, and there is room for at most one fixed singularity on it.

We recall the period requirement used below. Under the very general period assumption, $H^2(S_0,\QQ)^-$ contains no algebraic classes. Lemma~\ref{lem:signed-incidence} and the fixed-part comparison identify it with the transcendental part on the fibration side. To compute this part, on the resolution, project away the contracted roots, which give the vertical anti-components in the pencil. This uses integrality of generic divisorial members, or more generally absence of any additional anti vertical component. The lines considered here occur over codimension two and do not enter that identification. In particular, if the lift of a curve on $T_0$ splits into two exchanged curves, their numerical classes projected away from the contracted roots must agree.

Let $s$ be the number of exchanged quotient singularities on $J_0$, all $A_1$-points in the present argument. Each contributes $1/2$ to the projected self-intersection, since the strict line meets the exceptional curve once. Indeed the order of the maximal ideal on the strict line is one by the embedding, and the blowup of an $A_1$ is its resolution. Put $x=s/2$. Thus $J_0^2=J^2+x\le1/w$, $w=H^2\ge n$.
The last inequality uses $l\le n$. If the line contains a fixed point $p$, then $J^2=-1$ and the only intersection with the branch is at $p$ with multiplicity two. Its preimage splits into two exchanged smooth rational curves on the resolution, say $A$ and $\tau A$. Choose the projection coordinate $x$ in the branch normal form transverse also to $J$ by taking a general $x$ and splitting off the square in the complementary coordinate. At $p$ each lift meets one end of the $A_{m_p-1}$ configuration transversely, giving correction $(m_p-1)/m_p$. Restrict the branch equation to the transverse line. At an ordinary node the two lifts give distinct tangent directions on the blowup. For higher even thickness the two functions $u+y,u-y$ have orders one and $m_p-1$, in opposite order on the two lifts. On the chain resolution the corresponding end is met once. Every exchanged point contributes $1/2$ to each lift. Consequently the projected class $A_0$ satisfies
$A_0^2=-2+(m_p-1)/m_p+x$.
The period requirement gives $2A_0=\pi^*J_0$ numerically, hence $A_0^2=J_0^2/2$. This would require $x=1+2/m_p$, impossible for $m_p=2,4$ since $x\le1+1/w$.

Now suppose both chosen points are exchanged. If $J^2=-2$, then the branch misses $J$, so the lifts split, and the same argument without the fixed correction gives $J_0^2=0$, that is, $s=4$. This would give the genus-one divisor
\displaybox{E=2J+\sum_{i=1}^{4}E_i}
on $T'$, with the $E_i$ the four disjoint exceptional curves. It has square zero, intersects every one of its components in zero, and $HE=2$. Its support is disjoint from $B$. The line bundle $\cO_E(K_{T'})$ is trivial. It is killed by two and the Picard group of $E$ has no two-torsion, since the reduction is a rational tree and the nilpotent kernel is unipotent in characteristic zero. The dualizing sheaf $\omega_E$ is also trivial. For instance its restriction to the reduced tree is trivial by degrees. Its nonzero section from Serre duality cannot vanish on the whole reduction, since the kernel of restriction to that reduction is $\cO_J(K_{T'}+J)=\cO_J(-2)$. Hence its section is nowhere vanishing on the reduction, and trivializes the sheaf. Thus $\cO_E(E)$ is trivial. Rationality gives a free pencil with this fibre and the fibre multiplicities are primitive, so the general member is connected by Stein factorization. This contradicts generic birationality of $H$, which has degree two on a smooth genus-one fibre.

Finally if $J^2=-1$ the bound on $x$ gives $s=2$. The general hyperplane containing the line has one ordinary node at each of the two points downstairs by the tangent-cone argument. At an ordinary point of the line the residual system is generated by the embedding, as before. On the resolution its general member has residual class $H-J-E_1-E_2$. At each of the two nodes the total hyperplane transform has exceptional multiplicity one. This residual class has zero intersection with $J$. There are no further nodes or branch contacts from the residual system, since both downstairs and on the cover the moving system is smooth away from the line by Bertini, and the residual misses it on the resolution. A double branch contact on $J$, whether at a branch singularity or at a smooth tangency, would split its lift. In the smooth tangency case this would give $A_0^2=-2+x=-1$ but $J_0^2=0$, again contradicting the period requirement. In the singular case the preceding fixed-point argument applies, including a node with zero label. Thus the two chosen node axes are the only degenerations, and the period covectors prove their independence. This completes the simultaneous test off branch lines.

\par\smallskip\noindent\emph{On a branch line.}\enspace
For a branch line $L$ one has $L^2\le-1$ by the ruling argument. The sum of contact orders with the other components of $B$ is
$(B-L)L=4+L^2\le3$.
Every singular point on $L$ has even thickness $m_p$, and contributes $m_p/2$ here. Its other branch is smooth, with that order of tangency to $L$. In the abelian group $G$ one has
\displaybox{\sum_{p\in L}(m_p/2)h_p=0.}
Indeed the fixed ramification lift of the punctured line has this monodromy on each boundary circle. Locally in $xy=z^{m_p}$ the ramification curve has orders $m_p/2,m_p/2,1$, so the assertion follows from the uniformization $x=s^{m_p}, y=t^{m_p}, z=st$. Use the product relation on the rational line. This excludes a nonzero thickness-four label sharing the line with any nonzero thickness-two label. Two thickness-fours exceed the bound by the contact count. Three equal nonzero thickness-two labels on the same line are excluded by the displayed relation. This test alone permits two equal labels and a third zero label on a line of square minus one.

It remains to exclude three noncollinear points with the same nonzero label. By the simultaneous test and contact count they would be thickness-two nodes joined pairwise by three different branch lines. Consider the inertia elements of the three branch lines. The deck group $G$ of the chosen abelian cover of the smooth locus of $S_0$ is elementary abelian. Indeed the local meridians generate by the simple connectivity of the resolved K3, and all labels have order at most two. The involution lifts on the normalization since it acts by inversion, hence trivially on this group. Choose a lift fixing one point above a smooth ramification point. Its square is the identity and the total group over $T_0$ is abelian. The meridian of a general point of each branch component gives an element of order two in the nontrivial coset of $G$. At a crossing of two components the sum of these two elements is its local label in $G$. This follows either from the coordinate double cover $u^2=xy$ or by taking a loop winding once around each axis, whose lift generates the $A_1$ link homology. The three labels around the proposed triangle therefore sum to zero, impossible if all three are the same nonzero element. This proves the repetition bound.
\end{proof}

\subsection{The low-degree cusp issue without an embedding of the quotient}
Suppose $l=1$ or $2$. We now require only birationality of the complete system on $T_0$ and the generic immersivity of Section~\ref{sec:all-immersion}. We keep $g=n+1-l\ge3$.

\subsubsection*{The branch is embedded}
The full pullback system on the K3 resolution is generated and birational. Indeed its invariant part comes from the complete system on $T_0$. The anti part is the adjoint system $H+K_{T_0}$ by the flat-cover formula above. By rationality, adjunction and crepant resolution, $h^0(T_0,H+K_{T_0})=g$. Thus the two points over a general image point are separated. By Saint-Donat's projective model theorem \cite{SD74}, the full pullback system embeds the contraction $S_0$. Here the pullback has square $2w\ge12$, and its contraction is exactly $S_0$ by finiteness over $T_0$. The fixed ramification scheme maps to the invariant projective subspace, so the branch curve $B$ itself is embedded by the subsystem on $T_0$, including its scheme structure. Indeed the anti sections vanish there, and the fixed scheme maps isomorphically to $B$ by the flat equation. At a singular fixed point the tangent representation of $u^2=f$ is the sum of the two invariant downstairs directions and one anti direction. Thus $H$ separates all tangent directions downstairs at that point. In particular the two forced fixed cusps listed in the local classification cannot occur. At a smooth branch point the branch tangent is separated, so the general hyperplane through it cuts the branch simply, even if the transverse derivative on the quotient vanishes.

At unbranched exceptional image points (including rank-zero points of the smooth quotient) the hyperplane sections giving divisorial degenerations have singularities in exchanged pairs. By Section~\ref{sec:all-immersion} all exceptional images of differential failure or contracted roots form a finite set away from the ordinary tangency and branch loci. The general section through any prescribed point is integral on both normal models by Section~\ref{sec:all-branch}. The sum of the downstairs local Milnor numbers at the unbranched exceptional points over that image is at most two by the moving rank test of Section~\ref{sec:all-enriques}, and two distinct nodes are excluded by independence and unipotent rank. Nor can a fixed node occur simultaneously. The sum of the two independent rank-one twists would have rank two and be unipotent, whereas an additional cusp would already exceed the rank bound. The only possibilities are therefore one node or one cusp there, with no simultaneous singularity of the lift elsewhere. At a smooth quotient point the total smoothing surface is smooth. At a singular point the allowed cusp total spaces are $A_1,A_2$, as in Section~\ref{sec:all-Acase}. We check the exceptional cusp and coincidence possibilities in detail.

\subsubsection*{A separation calculation on the singular section}
Let $D$ be such an integral downstairs member and $L_D=(-K_{T_0})|_D$. It is Gorenstein, $\deg L_D=l$, and the restriction of $H$ is the complete $K_D+L_D$ by rationality. Every failed length-two scheme $Z$ on $D$ gives an injection
$I_Z\longrightarrow \cO_D(-L_D)$
with cokernel of length $2-l$, by duality and $H^0(-L_D)=0$. At a singular point $q$ the ideal $I_q$ is not invertible. Consequently if $q$ and a smooth point $p$ of $D$ had the same image, for $l=2$ the injection would already be impossible, and for $l=1$ it would have image $I_q(-L_D)$. Cancelling $I_q$ on the partial normalization at $q$ gives $L_D'=\cO(p)$ there. To justify the cancellation, pull back the isomorphism $I_q(-p)\simeq I_q(-L_D)$ and divide out the torsion of both pullbacks. The pullback of $I_q$ modulo torsion is invertible since the partial normalization is smooth over $q$ and $I_q$ is trivial elsewhere. The partial normalization remains integral and has arithmetic genus $g-1$ because an ordinary node or cusp has $\delta=1$. This excludes any coincidence of an unbranched node or cusp with the image of a branch point $p$. Indeed the branch is cut simply at $p$, while its pullback would be linearly equivalent to $2p$ on the partial normalization of positive arithmetic genus. The remaining length-one divisor would have to equal $p$. A fixed singularity at the same image was already excluded by the independence of the two local vanishing groups and the list of allowed meridians.

At a cusp with parameters $z^2=x^3$, the length-two tangent scheme in the cusp tangent direction has noninvertible ideal $(z,x^2)=(t^3,t^4)$. It fails separation in the following three cases.

\begin{enumerate}
\item At a smooth quotient point producing a cusp the differential of $H$ has rank zero, since a general hyperplane through the point has no linear part.
\item At an $A_1$ quotient point the image of the hyperplane linear terms has dimension at most one, since all must be tangent to a nonsingular projective conic. It must have dimension one, since otherwise the curve would have embedding dimension three. Thus $H$ on $D$ separates no tangent direction there.
\item At an $A_2$ point written $xy=z^3$, every hyperplane linear part must omit $z$ for the general section to be a cusp. The cusp tangent direction is exactly the $z$ direction for a general such member. Its linear part must involve both $x$ and $y$ for the restricted quadratic term to be nonzero. Thus this length-two scheme fails here as well.
\end{enumerate}
Noninvertibility excludes all three for $l=2$. For $l=1$ the image of the injection must be $I_q(-L_D)$. Pullback to the partial normalization and the orders three and two of the respective ideals give $L_D'=\cO(q')$ for the point over the cusp. At the first two types every length-two scheme there fails, in particular a Cartier one, for example the scheme cut by $x$. Its image in the injection must be invertible, so the length-one cokernel is at a smooth point $r$ distinct from $q$. This would give $2q'\sim q'+r$, again impossible. Thus only an exchanged $A_2$ cusp for $l=1$ could still occur.

The same separation calculation excludes a nodal section at an unbranched smooth point of rank zero. In local coordinates $xy=0$ on $D$ both branch tangent schemes, with ideals $(x^2,y)$ and $(x,y^2)$, fail separation. Their ideals are noninvertible, so $l=2$ is impossible. For $l=1$ each injection must have image $I_q(-L_D)$. On the partial normalization, whose two points over the node are $q_1,q_2$, the torsion-free pullbacks of the two ideals have vanishing divisors $2q_1+q_2$ and $q_1+2q_2$, respectively. Thus $L_D'\sim q_1\sim q_2$, impossible on this integral curve of positive arithmetic genus. In particular no additional unbranched thickness-one exceptional point needs to be counted.

\subsubsection*{Excluding the last cusp}
For $l=1$ the branch is a smooth conic or two distinct lines, possibly disjoint, so it has at most one singularity, an ordinary crossing. We have $\Gamma=M$ and $J/2$ is unimodular on $\Gamma$. Thus $c=2$, $d=[\Gamma:\Lambda]$ and the ordinary surface weight is one by the ordinary tangency calculation above. That calculation uses only the embedding of the branch, generic immersion and birationality of the quotient.

The displaced pencil argument of Section~\ref{sec:all-enriques} gives $(T_i-1)\Gamma\subset\Lambda$ at each exceptional point, including a cusp. In fact a joining line of two of these exceptional images cannot be a branch image line. The only possible fixed point is the single crossing of two branch lines, and no unbranched exceptional image lies on the projected branch by the preceding calculation. Thus the general member through two prescribed exceptional points has reduced pullback. A fixed curve maps onto the joining line, is generically immersive by Section~\ref{sec:all-immersion}, and is not in the branch. The remaining moving part is reduced by Bertini. The transported differences of local vanishing groups generate $M=\Gamma$, including both local cusp generators in the exchanged anti-diagonal, so precisely the same proof applies. At the fixed node a circle dual to its vanishing circle before taking differences gives pairing two, hence $d_p=2$.

Suppose that an exchanged $A_2$ gives a cusp. Let $V_q$ be its difference plane, $T_q$ the local monodromy and $E=(T_q-1)\Lambda$. The two local cusp homology groups are unimodular symplectic planes for $J$, and the difference plane is unimodular for $J/2$. Thus $V_q$ splits off in $\Gamma$. By saturation and the preceding inclusion,
$E=\Lambda\cap V_{q,\QQ}=(T_q-1)\Gamma=(T_q-1)V_q$.
Since $\det((T_q-1)|_{V_q})=3$, the transverse type is $\mathrm{IV}/3$ by Lemma~\ref{lem:height-fibre}. But $\Gamma/\Lambda\subseteq\Lambda_{\QQ}/\Lambda$ is monodromy-invariant pointwise, and contains
$V_q/E=(T_q-1)^{-1}E/E\simeq\ZZ/3$.
By finite étale descent these invariant torsion classes give sections over the smooth locus. Since the cusp divisor is a point hyperplane, this contradicts the second assertion of Proposition~\ref{gn:fixed}, whose hypotheses $\rho(X)=2$, $b_2(X)\ge5$ and integrality over the generic point of the hyperplane hold in Proposition~\ref{prop:signed-exclusion}. Hence every special hyperplane gives ordinary nodes upstairs.

\begin{lemma}\label{lem:signed-line-immersion}
Let $1\le l\le2$. The morphism given by $H$ is immersive along every branch line containing at least two special points. Thus Lemma~\ref{lem:signed-displacement} applies in both orientations.
\end{lemma}
\begin{proof}
Let $T\to T_0$ be the crepant resolution, $R\sim-2K_T$ the pullback of the branch, $U$ such a line and $v=(R-U)U$. By the embedding of the branch, $l=2$. Adjunction gives $U^2=v-4$. Since $HU=1$, the index theorem gives $U^2\le0$. Equality would give a rational ruling of degree one on the general hyperplane section, contrary to $g\ge3$. Thus $2\le v\le3$.

Write $b$ for the number of irreducible components of $R$ and $G_R$ for the sum of the genera of their normalizations. Since the singularity $y^2=x^{m_p}$ has $\delta$-invariant $\lfloor m_p/2\rfloor$, adjunction gives
\displaybox{z=K_T^2=G_R-b+\sum_p\lfloor m_p/2\rfloor\ge-2}
by $b\le4$ and the two distinct contacts. This computation allows arbitrary thicknesses. Indeed all singularities of $T_0$ are off the branch by Lemma~\ref{lem:signed-local-model}, so $R$ has no exceptional components. Thus each of its components has positive integral $H$-degree and $b\le HR=4$. The normalization sequence gives $p_a(R)=1-b+G_R+\sum_p\delta_p$, whereas $R\sim-2K_T$ gives $p_a(R)=1+z$.

Immersivity holds at every singular point of the branch by the complete K3 system. Suppose a length-two transverse tangent scheme $Z$ fails separation at a smooth point $x$ of the branch on $U$. No exceptional curve maps to the image of $x$ by the separation calculation above. Apply \eqref{eq:all-immersion-2}--\eqref{eq:all-immersion-3} of Section~\ref{sec:all-immersion}, which use only this avoidance and the failure of separation at $x$. If $HE=4$, then $n=4,\ z=-2$. Hence $b=4,\ G_R=0$, and both contacts are transverse, so $v=2$. The class $H-K_T-2E$ has square zero and degree zero against $H$, hence vanishes numerically. This contradicts $(H-K_T)U=v-1=1$.

Thus $HE=2$, and the section of $\cO_E(H-K_T-E)$ from the extension vanishes precisely on $Z$. Every positive-degree component of $E$ passes through $x$. Otherwise the germ at $x$ would consist of a single reduced line, on which $H$ separates $Z$. Hence a general hyperplane through the image of $x$ cuts out precisely $Z$ on $E$, by degree and avoidance of contracted components. Comparing the two sections gives $\cO_E(K_T+E)\simeq\cO_E$, $E^2=RE/2\le0$,
where the inequality follows from $H^2\ge6$. If $U$ is absent from $E$, then $RE>0$ by the intersection at $x$. Otherwise $EU=-K_TU=v-2\ge0$ and $(R-U)E\ge v>0$, since no other branch component occurs in $E$. Both cases contradict $RE\le0$.

The other hypotheses of Lemma~\ref{lem:signed-displacement} follow from the separation calculation and the nodal classification. In particular two distinct special points with the same image would supply independent nodal directions by integrality of the central curve, contrary to the permitted monodromies.
\end{proof}

\section{The signed K3 lattice and interpolation tests}\label{sec:all-signedlattice}

We compare the anti-invariant K3 lattice with the fixed lattice of the pencil and deduce restrictions on the branch components.

In the notation of Sections~\ref{sec:all-signed} and~\ref{sec:all-branch}, let $E_i$ be the irreducible curves contracted by $S\to S_0$. Put
\displaybox{V=H^2(S,\ZZ)^-,\qquad
 V_0=V\cap\langle [E_i]\rangle^\perp.}
The anti-homology of a smooth curve is $\Gamma$, and the difference lattice is $M=(1-\tau)H_1(C,\ZZ)$. Suppose we have integral labels giving the inclusion $\Lambda\subset\Gamma$ with Jacobian pairing $c\lambda$, where $c=1$ or 2.

\subsection{Integral period inclusions}
\begin{lemma}\label{lem:signed-projection}
Suppose the general member over each discriminant component is integral on $S_0$, or that its components are individually invariant. Let $H$ be the pullback of the hyperplane class to $S$ and write $\pr$ for the orthogonal projection to $V_{0,\QQ}$. Then the fixed lattice $H_{\rm fix}=L^\vee\cap T_{\QQ}$ has the following sublattices. For a lattice $N$, $N(t)$ denotes $N$ with the pairing multiplied by $t$.
\begin{enumerate}
\item Put $D=\{x\in H^2(S,\ZZ): xH\in2\ZZ\}$. Then $\pr(D)(c)\subseteq H_{\rm fix}$ and $[V_0^\vee:\pr(D)]\le2$.
\item If $C\to B_0$ is branched and $\Lambda\subseteq M$, then $\pr(V)(c/4)\subseteq H_{\rm fix}$.
\item If the signed axes of squared norm $c/2$ lie in $L^\vee$, then $V_0^\vee(c)\subseteq H_{\rm fix}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The lattice $V_0$ is primitive as the common kernel of integral homomorphisms. Every integral linear form on it extends to $H^2(S,\ZZ)$ by choosing an integral splitting. Unimodularity represents each extension by a cohomology class, so $\pr(H^2(S,\ZZ))=V_0^\vee$. Restricting to $D$ changes the image by index at most two.

To prove the first assertion, blow up the base points of a general pencil on $S$. They come in exchanged pairs, and one can correct an even degree against the general fibre by an invariant combination of the exceptional classes. A class of degree zero gives an integral degree-one cocycle with coefficients in the fibre cohomology over the smooth open, by the Leray filtration of the punctured pencil. Compose with restriction to the lattice $\Lambda$. This kills the invariant rational part in the coefficient system. This cocycle is rationally parabolic, either by the local invariant cycle description or the decomposition theorem on the pencil. The nonzero Smith invariants of $T_i-1$ on $\Lambda$ are all one by divisorial saturation. They are unchanged on passing to $T_i^{-\mathsf t}-1$. The local dual coinvariants are therefore torsion free, so rational parabolicity implies integral parabolicity. The duality of Section~\ref{sec:all-linecomparison} identifies this integral group with $L^\vee$. The rational parabolic projection of this anti-class is its orthogonal projection away from the anti vertical components. Indeed, on a smooth surface fibred over a line, the rational degree-zero subspace of second cohomology modulo fibre components has a representative orthogonal to all vertical classes, unique modulo a fibre. Its pairing is the parabolic cup pairing, by relative duality or by representing the class on the complement of the singular fibres with compact support after subtracting vertical classes. The degree-two restriction to each singular fibre vanishes for such a representative, since that cohomology is measured by degrees on components. A small neighbourhood retracts to the fibre. Here the anti vertical components span exactly the anti part of the contracted roots by the assumption on the components over the discriminant, and the paired base-point correction added nothing in the anti-part. Hence this projection is the projection onto $V_0$ and is in the fixed part by varying the pencil. The identity $J|_\Lambda=c\lambda$ gives $\lambda^{-1}=c(J|_\Lambda)^{-1}$ on rational dual coefficients, proving the normalization.

For the second assertion use the branch hypothesis and start with an anti class, of degree zero already. Its restriction to the punctured family gives an integral cohomology class. We show that the restricted cocycle can be divided by two. An anti integral class gives an anti cohomology class of the free base group with integral coefficients upstairs, but its representing integral cocycle $z$ need not itself be anti. We have $(1+\tau)z=\partial u$ with integral $u$. Applying $1-\tau$ gives $\partial((1-\tau)u)=0$. The full pencil has no invariant first cohomology by invariant cycles, since its total space is a blowup of a K3 surface. Thus $\tau u=u$. In the branched case the invariant lattice is the transfer from the quotient curve and thus the image of $1+\tau$. Indeed the map on first homology to the quotient surjects (a nonlifting loop can be corrected by a branch loop), so the cohomological pullback is primitive and is the full invariant part. The identity $1+\tau=\pi^*\pi_*$ on degree one proves the claim. Write $u=(1+\tau)v$ and put $z'=z-\partial v$. Then $(1+\tau)z'=0$ and $z'(\gamma)((1-\tau)x)=2z'(\gamma)(x)$ for every loop $\gamma$ and cycle $x$. Thus $z'|_\Lambda/2$ is an integral cocycle. It is parabolic by the torsion freeness of the local coinvariants proved above. For the third assertion use an individual exceptional curve to correct the degree. Its anti projection is half a difference of the exceptional classes, of squared absolute norm $c/2$ after passage to dual parabolic cohomology. The exceptional differences and the signed axes have the same signed permutation action on the $w$ base-point pairs. The equivariant identification is unique up to scalar by absolute simplicity. The absolute norm of the half-difference fixes this scalar up to sign. Subtract this integral dual class to get the assertion.
\end{proof}

For $c=1$, a nonlinear branch component of weight four implies the hypothesis of Lemma~\ref{lem:signed-projection}\textup{(c)}. Indeed division of a branch arc by four gives a signed axis in $L^\vee$, and its monodromy translates give the other axes.

\subsection{Smooth rational quotients with a very ample polarization}
For this subsection and the next three assume $H$ on $T$ is very ample, $T$ and $S$ smooth, and $g\ge1$ and $r\ge5$. The branch has $b$ smooth connected components $B_i$ of degrees $h_i>0$, genera $g_i$ and total genus $G$. Write $z=K_T^2$. Thus $z=G-b$ by adjunction. On the invariant lattice the pullback of the unimodular cohomology of $T$ has index $2^{b-1}$. Indeed an invariant line bundle is linearizable by scaling, and after twisting by some ramification components the stabilizers act trivially, so the bundle descends. The choices of signs are independent up to simultaneous reversal, since the two linearizations of a bundle differ by the sign character. Invariant integral classes are line bundle classes by the Hodge type of the canonical form. Consequently $V$ is even two-elementary, with
\displaybox{\rk V=m=12+z,\qquad
          |\det V|=2^{a},\qquad a=12-z-2b=m-2G .}
Suppose $l\ge2$. There are only the ordinary surface tangencies and ordinary branch tangencies of the components of degree at least two. Indeed very ampleness gives the required ordinary and unique contact off codimension two by biduality. The surface dual is a hypersurface, since otherwise a smooth pencil on a rational surface would have positive-genus fibre. An ordinary nodal member is integral downstairs, by the same vanishing argument as in Section~\ref{sec:all-signed}. The normalized double cover remains connected by the residual branch. The branch tangencies also retain residual branch. Thus the integrality hypotheses above apply. The possibilities for the transposition weight and the ordinary sign weights respectively are
\displaybox{A:\quad 2,\{1,4\},\qquad
               B:\quad 1,\{2\}.}
Indeed compare the arc pairing of $\sqrt{s_t}(u_i\pm u_j)$ with $\sqrt{2s_b}u_i$, divisible by both weights. Thus $s_b/s_t$ is 2 or $1/2$ and the overall gcd is one. If there are no branch tangencies the transposition weight is one, with the signed orbit of tangency roots spanning rationally and integrally generating the ordinary $D$ root lattice by transitivity and the negative cycle in the signed graph. This too is case $B$. Integral lifts follow as in Section~\ref{sec:all-signed} or Section~\ref{sec:all-enriques}. In particular $c=1$ in $A$ and 2 in $B$.

In $B$ one has $\Lambda=M$ and $d=2^{l-1}$. Indeed the branch moving circles are $2\delta$ and surface moving circles are $\delta-\tau\delta$. Use vanishing generation of the full curve pencil and of the given fibration, as in Section~\ref{sec:all-signed}. The equality of $d$ follows from the standard lattice of a double cover, or from the identity $M=2\Gamma^*$ in the Jacobian pairing (project unimodular homology onto the primitive anti-lattice). The orthogonal invariant lattice is the pullback from the genus $g$ quotient and thus has determinant $2^{2g}$. By unimodularity of the full homology, $\Gamma$ has the same determinant. Therefore $[\Gamma:M]=2^{2n-2g}$. Passing to $M$ and dividing its form by two gives $d^2=2^{2g}[\Gamma:M]^2/2^{2n}=2^{2(l-1)}$.

In $A$ declare all components of degree one low, and the remaining components low or high according as their branch weight is 1 or 4. Write $p$ for the sum of the high degrees, $b_l$ for the number of low components. Let $\epsilon=1$ if there are no high components and every low degree is even, zero otherwise. Then
\displaybox{M\subset\Lambda\subset\Gamma,
       \qquad v_2(d)=n-l-1+p+b_l+\epsilon .}
Modulo $M$, each low component contributes its space of even endpoint subsets. Indeed a general pencil restricts to a connected simply branched cover on each nonlinear component. Its transpositions give a connected graph, while a line contributes zero. The full set belongs to this direct sum precisely when $\epsilon=1$. By the endpoint calculation of Section~\ref{sec:all-signed},
\[
 \dim_{\FF_2}(\Lambda/M)=2l-p-b_l-\epsilon,\qquad
 d=2^g[\Gamma:\Lambda].
\]
This gives the formula. If all low components had degree at most two, the endpoint pairing would vanish on $\Lambda/M$, contrary to primitivity. Thus a low component has degree at least three.

\subsection{Consequences in orientation \texorpdfstring{$B$}{B}}
Write $P(s)=\chi(q=2s)$. If $q(x)/2$ on $H_{\rm fix}$ assumes all four classes in $\tfrac12\ZZ/2\ZZ$, then
\displaybox{P\bigl(2h+\tfrac12\ZZ\bigr)\subseteq\ZZ,\qquad 2^{-n}d=\Delta_{1/2}^n P(2h)\in\ZZ.}
Here $\Delta_a P(s)=P(s+a)-P(s)$. Thus $v_2(d)\ge n$.

By Lemma~\ref{lem:signed-projection}, $q(x)/2$ takes the values $(y,y)_S/4$ for $y\in V$. Over $\ZZ_2$ split $V$ as an even unimodular summand of rank $2G$ and twice a unimodular lattice of rank $a$. Two-elementarity gives this decomposition by splitting off unimodular planes. We determine when the even norms represent all residues modulo eight.
\begin{enumerate}
\item In unimodular rank at least four, the quadratic form $(y,y)/2\bmod 2$ has both a nonzero isotropic and an anisotropic vector. In either case adding twice a vector pairing oddly toggles the norm modulo eight by four. The same argument works for a hyperbolic unimodular plane.
\item A binary anisotropic unimodular plane supplies residues two and six. Its complement is nonzero since $m=r-2\ge3$. Twice a unimodular lattice contains a vector of norm two or four times a unit. This supplies four, adding a vector from the plane if necessary.
\item If $G=0$, then $V=J(2)$ for an integral unimodular $J$. If $J$ is odd, it is indefinite of signature $(2,m-2)$ and diagonal by classification. The form $x_1^2+x_2^2-x_3^2$ attains all residues modulo four.
\end{enumerate}
The congruences lift to integral vectors by approximation modulo eight.

Thus, since $l-1=n-g<n$, $B$ requires $G=0$ and $V$ twice an even unimodular lattice. The signature congruence forces $m=4$ or 12. The latter would give $z=0$ and no branch. Thus only the rank-four case $V=U(2)\oplus U(2)$, $z=-8$ remains. In particular any positive-genus branch component rules out $B$.

\subsection{Consequences in orientation A}
Say $V$ has odd discriminant form if some element of $V^*$ has nonintegral square. Write $J(2)$ for the scale-two summand in the preceding decomposition. Odd discriminant form means precisely that $J$ is odd.

First assume that a high component occurs, or some branch degree is odd. In this case we have the full inclusion $V^*\subset H_{\rm fix}$. Indeed the former gives the third inclusion above, and in the latter case the ramification component on $S$ pairs oddly with $H$ while projecting to zero.

If $V$ has odd discriminant form, $a\ge3$, and $G>0$, there is an immediate contradiction. An odd unimodular lattice over $\ZZ_2$ diagonalizes by successively splitting off unit vectors. If the remaining summand is even of positive rank, add a primitive vector of a unimodular plane to the last unit vector. Its new orthogonal complement again contains a unit vector. The sums of subsets of three odd coefficients include all residues modulo four. Indeed for any nonempty proper $D\subset\ZZ/4$ and odd $u$ one has $|D\cup(D+u)|>|D|$. Thus the contribution of the dual of twice $J$ to $q(x)/2$ realizes all quarter classes modulo one. The unimodular summand of $V$ supplies an independent odd integer. Hence the double-multiplicity progression gives integral values on a progression of step one quarter, forcing $v_2(d)\ge 2n$. But $p+b_l\le2l-2$ by the low degree of at least three, and $l\le n$.

If $V$ has even discriminant form and $a>0$, $J$ supplies a vector of norm two times a unit and one obtains a half-integer shift. When $G>0$ we have independent odd integer shifts. Thus $v_2(d)\ge n$. When $G=0$ the only even possibility is the rank-four case as above, with $J$ equal to two hyperbolic planes. Again one has every half-integral shift. The necessary bound for these cases is
$p+b_l\ge l+1$.
Now suppose all branch degrees are even and there is no high component. Then $v_2(d)=n-l+b<n$, because some low degree is at least four. The fixed lattice contains the full $V$, and the allowed subgroup in $V^*/V$ has codimension at most one by the first inclusion. Every vector there has integral square. A strict quarter shift of $q(x)/2$ already forces $v_2(d)\ge 2\lceil n/2\rceil$ by \eqref{eq:all-ineq-7} of Section~\ref{sec:all-ineq}. If $G>0$, every square must moreover be even. Otherwise a half-integer shift and its odd translate occur by using the orthogonal unimodular summand (one may take the representatives inside the scaled summand), forcing $v_2(d)\ge n$. Therefore the subgroup is totally isotropic in the discriminant pairing and $a\le2$.

For $G=0$ and $J$ odd, integrality of the squares forces the subgroup to be exactly the even-support hyperplane in odd diagonal coordinates. Since $a=m\ge3$, two of the diagonal units are equal modulo four and give a strict half-integer shift of $q(x)/2$. A third coordinate supplies both integer parities independently. This contradicts $v_2(d)<n$. If $J$ is even we have $J=U\oplus U$. The allowed hyperplane has a vector whose norm in $J$ is two modulo four, because a totally isotropic subspace of the nondegenerate four-dimensional binary quadratic space cannot have dimension three. A suitable sum with twice a vector pairing oddly changes the shift by an odd integer. For the odd integral shift take a nonzero isotropic vector modulo two in the hyperplane. Such a vector exists since every quadratic form in three variables over $\FF_2$ has a nontrivial zero. Toggling its norm by the same method gives the desired shift. Again a contradiction. In sum, with all even degrees and no high components the only cases left by these tests have $a\le2$.

\subsection{No high component of positive genus in orientation A}
Suppose the high components are nonempty, and put $G_h=\sum_{i\text{ high}}g_i$, $b_h=b-b_l$. In this case
\displaybox{|\det H_{\rm fix}|=2^{-a-4G_h},\qquad
   V^*\ \subseteq H_{\rm fix}\ \subseteq\ \tfrac12 V,}
in the ordinary intersection form. For the second inclusion, use $(1-\tau)H_1(C)\subseteq\Lambda$ to pull integral cocycles in dual coefficients back to the Jacobian pencil. This multiplies the rational anti-class by two and takes parabolic classes to parabolic classes integrally. In the present pencil all singularities are ordinary nodes with first-order smoothing parameters, possibly exchanged pairs. The integral parabolic group of the Jacobian pencil maps to integral cohomology of the blown-up surface modulo a fibre and classes of singular fibre components, by the integral Leray sequence. More explicitly the first direct image equals the sheaf of invariant cycles for these nodal curves. Locally the invariant cycles are dual to the quotient by the vanishing circles. Those circles span a primitive sublattice by cutting the surface. In this situation the direct-image identification holds also if two circles are homologous, since the positive Picard--Lefschetz sum has the same kernel. More precisely, for the blown-up pencil $f:\widetilde S\to\PP^1$, the integral Leray term $H^1(\PP^1,R^1 f_*\ZZ)$ has no incoming or outgoing differentials. It is the quotient of the classes of degree zero on \emph{every} fibre component by $\ZZ[F]$, where $F$ is a full fibre. The section at a base point makes this last subgroup primitive. For $x\in H_{\rm fix}$, choose an integral lift $y$ of its pulled-back parabolic class in that filtration term. Rationally the representative from the K3 summand is $2x$, orthogonal to all vertical components because they are invariant. Thus $y-2x=r[F]$ for some $r\in\QQ$. Pairing with an exceptional section gives $r\in\ZZ$, since the K3 summand pairs trivially with the exceptional sections. This proves $2x\in V$, including for reducible fibres with individually invariant components.

The low arcs give $\sqrt2\,u_i\in L$ and the high arcs divided by four give $u_i/\sqrt2\in L^\vee$ for every $i$. Projection to $W$ therefore gives exactly $\bigoplus_i\ZZ\sqrt2\,u_i$, an orthogonal direct summand of $L$. The subgroup $S$ in the finite polarization kernel generated by all moving images is the image modulo $\Lambda$ of the lattice generated by $M/2$ and all the high branch circles divided by two. Indeed the generators are the low circles, the high half-circles and half the pair differences, and vanishing generation before taking differences gives the assertion. Its order is therefore
$\log_2 |S|=2n+(p-b_h)-(2l-p-b_l)$.
The branch conductor degree, the sum of the degrees of the duals of the visible branch components, is $4l+2z$, of which the high degree is $N_h=2p+2G_h-2b_h$. A rational line contributes zero as required. The remaining conductor degree is $N_t=6n+12-5l-z$, using $r=14+z$ and $w=2n-l$. Hence
$\log_2|\det H_{\rm fix}|=w-N_t-2N_h+2\log_2|S|=-a-4G_h$.
If all positive-genus components are high, this is the determinant of $\tfrac12 V$, giving equality in the upper inclusion. Suppose $G>0$. To obtain all quarter residues of $q(x)/2$ modulo two, it suffices to show that $(y,y)/2$ on $V$ attains all residues modulo eight. In a hyperbolic binary unimodular summand this is immediate. If the unimodular rank is at least four, a nonradical zero and a nonradical one modulo two of the norm half lift to all residues, by successively adding powers of two times a vector pairing oddly. In the binary anisotropic case the unit residues are obtained in that plane, and the complement is twice a unimodular lattice of positive rank. If the latter lattice is odd use an odd value and translate the unit residues to get the even residues. If it is even, it contains a vector of norm twice a unit. This supplies one residue two or six, and adding an even vector in the anisotropic plane toggles by four. The remaining residues zero and four are immediate. Consequently $v_2(d)\ge2n$, impossible.

If $G_h>0$ and some positive-genus component is low, there are two or more disjoint elliptic curves and no branch of higher genus, by the index theorem. These curves are nef and proportional. By rationality two suitable multiples are linearly equivalent and span a free pencil. Stein factorization and adjunction give a genus-one fibration. The relatively minimal rational genus-one model has canonical class $-\alpha f$ numerically for general fibre $f$, where $0<\alpha\le1$ and $\alpha=1-\sum(1-1/m_i)$ by the canonical bundle formula. The two different elliptic members of the branch require $2\alpha\ge 1/m_1+1/m_2$, with multiplicities one permitted. Substituting $\alpha$ gives $2\le 1/m_1+1/m_2-2\sum_{i>2}(1-1/m_i)$. Thus both multiplicities are one and there are no others. The two fibres exhaust the pushforward branch. There can have been no blowups, since the two fibres are smooth and a first blowup would require multiplicity at least two in the branch to have effective strict branch in $|-2K|$. Thus $z=0,b=2,p=l,b_l=1$. In this case $v_2(d)=n$, $4t=n+2$, $h=n+2$ from the weight sums. The discriminant form of $V$ is even. Indeed the invariant lattice contains $\pi^*H^2(T,\ZZ)$ and $\pi^*(-K_T)/2$, since an anticanonical fibre is a branch component. Every element of its dual has the form $\pi^*x/2$ with $x\in H^2(T,\ZZ)$ and $xK_T$ even. Its square $x^2/2$ is integral since $x^2\equiv xK_T\bmod2$. The claim follows by unimodularity of the K3 lattice. As $a=8$ and $G=2$, the inclusion of $V^*$ gives all half-integral residues modulo two. Thus $P(s/2)$ is integer-valued at all integers. Its leading coefficient is $1/n!$, but the coefficient of $\binom{s}{n-1}$ by the reflection symmetry is $2t+(n-1)/2=n+1/2$. This is impossible.

\subsection{The smooth rational-quotient genus-zero case}
For $g=0$ use the scroll or Veronese description of Section~\ref{sec:all-signed}. A smooth scroll quotient is $\FF_e$, and $e$ is at most four since the branch belongs to $|-2K|$. If $e=3$, the negative section and the residual branch have intersection one, impossible by smoothness. If $e\le2$ the connected branch and generic splitting into a ruling and residual section give the proof of Section~\ref{sec:all-signed} unchanged. For $e=2$, the branch is still connected by nefness and bigness of the anticanonical class, and both pieces have positive anticanonical degree.

For $e=4$, write $J$ for the negative section. Then $H=J+uf$ with $u\ge5$, and $B=J+B'$, $B'=3J+12f$ smooth connected of genus ten. At the generic surface tangency the split pieces have connected preimages and the transposition vector is twice the core circle, as in Section~\ref{sec:all-signed}. Orientation $B$ contradicts primitivity of the polarization. In $A$ the formula for $d$ and the preceding exclusion of high positive genus apply if $B'$ is high. The Jacobian pencil argument above permits the two homologous core circles, and the nodal curves upstairs are still integral at the branch tangencies. At the surface tangencies the two components are individually invariant, so no anti vertical class is added and $r=14+z$ still holds. In particular $G=G_h=10$ in that case. Thus $B'$ is low.

For $u=5$, the degree-one $J$ and odd degree of $B'$ make $\Lambda=\Gamma$, contradicting the nonprimitive vector of the surface tangency. For $u\ge6$ choose $u-4$ distinct general rulings and a general member of $|J+4f|$, giving a special member of $|H|$. The last piece is smooth rational and disjoint from $J$. All lifts are connected. There are $u-4$ exchanged pairs of ordinary crossing nodes, whose independent anti axes are twice the core circles. The sum of these core circles belongs to $\Lambda$, since their endpoint supports together include all points from $J$ and the complement consists of twelve points from the low component $B'$. Indeed the lift of a circle around an even subset represents that subset in the endpoint model. Join the points by disjoint slits in the disk and take the boundary of one slit sheet. The branch through each crossing is the ordinary surface tangency. The nonprimitive span contradicts Section~\ref{sec:all-torus}. Thus all smooth very ample genus-zero cases are excluded.

\section{Singular branch on a scroll or a Veronese plane}\label{sec:all-scrollA}

We exclude nontrivial abelian coverings of the smooth locus in sectional genus zero.

Assume $n\ge4$ and use the model with a section and the reduction to signed axes of Section~\ref{sec:all-signed}, Section~\ref{sec:all-branch} and Section~\ref{sec:all-fixedbranch}. Write $B\in|-2K_{T_0}|$ for the reduced branch. The normal embedded quotient $T_0$ is a smooth rational normal scroll or the Veronese plane by the minimal-degree theorem and the exclusion of cones. Its pullback surface $S_0$ has just the fixed singularities over the singular points of $B$. By the local classification these have type $A_{m_p-1}$ for a branch $y^2=x^{m_p}$. The quotient hyperplane curve is rational, so the involution on the smooth curve upstairs is the hyperelliptic involution. Use
\displaybox{\Gamma=H_1(C,\ZZ),\quad M=2\Gamma,\quad
 A=M/(M\cap\Lambda),\qquad J_C|_\Lambda=c\lambda ,}
where $J_C$ denotes the unimodular curve pairing and $c=1,2$ in the two integral orientations. We prove that $A=0$. The only order bound used here is the prohibition of a global invariant translation of order greater than two in a nodal vanishing direction over a linear divisor, from Proposition~\ref{gn:fixed}.

\subsection{Singular fibres and the translation group}
We first justify the two integral orientations from Section~\ref{sec:all-signed} without presupposing that the ordinary tangency weights alone have gcd one. Write $s_t$ for the weight of a surface tangency and use the labels $m_i=u_i/\sqrt{s_t}$ in orthonormal coordinates. The orbit of a surface arc divided by its weight gives integral dual labels $m_i\pm m_j$. The graph of these edges is connected by transitivity and ordinary transposition generation on positions. By changing vertex signs, the edges of a spanning tree may all be taken as differences. There must also be a sum edge since otherwise their span would be proper, contrary to simplicity of $W$. Thus the lattice of even coefficient sum consists of integral dual labels, and all individual labels are rational. Their extra coset is fixed, and each nonlinear inertia fixes some signed position since $w=n-1\ge3$. By the first criterion of Section~\ref{sec:all-lift}, the individual labels lift on the star. The orbit pairing gives the integral inclusion above with $c=2/s_t$. Primitivity of $\lambda$ forces $c$ integral, proving the claimed two alternatives even in the presence of point hyperplanes. The comparison with the ordinary arc weights and the primitive generators is now as in Section~\ref{sec:all-signed}. The surface dual gives the split into a ruling and a residual section, or two lines for the Veronese. Each part meets $B$ in a positive even number of distinct smooth points for a general such splitting. On a scroll with $H=J+uF$, $J^2=-e$, $F$ a ruling, the numbers are four and $2n-2$. Indeed $u\ge e+1$, the residual section system is generated, and the generic splitting is transverse. On the Veronese each number is six. The two crossing circles are homologous up to sign, and their difference as oriented boundary circles is $2\delta$ for a primitive core $\delta$. These are the actual generators for surface tangencies. For a smooth branch tangency the generator is $\delta$ or $2\delta$ in orientation $A$, and $2\delta$ in $B$. Singularities at finitely many branch points add point hyperplanes, leaving the ordinary tangency argument unchanged. Each branch component of degree at least two has immersive normalization once its singularities have only smooth local branches. Even before that fact its general tangencies are ordinary by duality.

The proof of Lemma~\ref{lem:signed-displacement} adapts to sectional genus zero with $M=2\Gamma$. The pencil through a singular point of $B$ has integral generic member upstairs by Bertini, since projection from a point of the noncone surface has two-dimensional image. A branch line $L$ has $L^2\le0$, including a ruling with square zero, and the residual system $H-L$ is generated. Its general member meets $L$ in $1-L^2\ge1$ distinct points off all branch singularities. In the displaced-pencil calculation the ordinary surface difference is now $2\delta$, and its intersection with the fixed-point circle is still $\pm2$, since the arc crosses the downstairs neck once. Displace the pencil at any distinguished singular point $p$. For every distinct singular point $q$ whose meridian has not already been treated, the joining line cannot be a branch component. Otherwise it would contain two special points, so the preceding crossing calculation would already apply to $q$. Thus the general member through $p$ and $q$ is reduced upstairs, also when $p$ lies on a branch line. The disjoint Milnor ball transport proof works with reducible reduced members. Van Kampen on the resolved K3 pencil gives full vanishing generation. At a surface tangency the two crossing circles give just one subgroup before applying the difference. All other local vanishing subgroups are those of the ordinary nodal tangencies or thickness-$m_p$ nodes. In particular degeneration to the split member introduces no new generator in $M$. Thus
\displaybox{(T_i-1)M\subseteq\Lambda,\qquad
 e_p=m_pd_p\delta_p,\quad
 d_p=\gcd J_C(\delta_p,\Lambda)\in\{1,2\},\quad
 s_p=m_pd_p^2/c.}
Here $e_p$ is the primitive moving generator at the point hyperplane and $s_p$ its weight.

When $c=2$ the point generators are even multiples by integrality of $s_p$. The other generators are even as well, contradicting primitivity of $\lambda$ by integral vanishing generation for $\Lambda$. Thus $c=1$. The group $A$ embeds in $\Gamma/\Lambda$ as a subgroup of fixed translations. It is generated by the labels $h_p=[2\delta_p]$, since at all ordinary tangencies these differences already belong to $\Lambda$. The order of $h_p$ is $m_pd_p/\gcd(2,m_pd_p)$ by primitivity of the moving line in $\Lambda$. The order bound stated above therefore leaves
\displaybox{\begin{array}{c|ccc}
 (m_p,d_p)&e_p&s_p&\ord(h_p)\\ \hline
 (2,1)&2\delta_p&2&1\\
 (2,2)&4\delta_p&8&2\\
 (4,1)&4\delta_p&4&2 .
 \end{array}}
In particular $A$ is elementary abelian, and each singular branch has two smooth local branches, transverse or simply tangent. Put $a=\dim_{\FF_2} A$, and suppose $a>0$.

\subsection{Classes of the branch points}
For the hyperelliptic double cover, $\Gamma/2\Gamma$ identifies with even subsets of the $2n+2$ endpoints modulo the full set. The intersection pairing is the dot product modulo two. A lifted arc between two endpoints represents their pair, and a sheet boundary around an even group represents that group, as follows from drawing slits between pairs inside the boundary.

The surjection
\displaybox{\Gamma/2\Gamma\longrightarrow A,\qquad x\longmapsto[2x]}
determines classes $\kappa(x)\in A$ of the endpoints up to simultaneous translation. Fix an endpoint $x_0$, put $\kappa(x_0)=0$ and let $\kappa(x)$ be the image of $\{x_0,x\}$ for $x\ne x_0$. Then $\{x,y\}$ maps to $\kappa(x)+\kappa(y)$, and $\sum_x\kappa(x)=0$ since the full set represents zero. On each irreducible branch component $B_i$ the class is constant, say $\kappa(x)=c_i$. This is immediate for a line. Otherwise a general pencil on its normalization is simply branched with connected source. Its branch transpositions generate a transitive group, and for each the doubled pinching class lies in $\Lambda$. Equivalently one can transport a generic tangency under the symmetric section monodromy. At a crossing of local branches on components $B_i,B_j$, including a self-crossing, the fixed label $h_p$ is $c_i+c_j$ by the local two endpoints of the pinching arc.

There is a low component $B_*$ of hyperplane degree at least three. Here low means its ordinary branch tangency has primitive generator $\delta$, high means $2\delta$. Indeed all generators except low tangencies vanish in $\Gamma/2\Gamma$, and low pairs on components of degree at most two would have zero dot products, contradicting primitivity of $\lambda$. At a crossing of $B_*$ and $B_i$ with $c_i\ne c_*$ one necessarily has $m_p=4$. The other option $m_p=2,d_p=2$ is impossible since a low arc with one common endpoint pairs oddly with $\delta_p$.

For $0\ne\xi\in A^*$ put $U=\sum_{\xi(c_i)=1}B_i$ and $U'=B-U$. Both are nonempty since the $c_i-c_j$ span $A$. The class of $U$ is even in $\Pic(T_0)$. In fact $UH$ is even by the full-set relation. Also $UF$ is even in the scroll case, or $U\cdot L$ is even for the plane line $L$ in the Veronese case. This follows from the ordinary split member, since the core surrounding the endpoints on one piece maps to zero in $A$. Indeed $H,F$ form a basis of the Picard lattice of the scroll and $L$ generates that of the plane.

We claim that $UU'=8$. In the plane this follows from positive even degrees summing to six. On a scroll write $B=4J+(2e+4)F$, $e\ge0$. If $UF=U'F=2$, the intersection is eight directly. Otherwise interchange the parts to have $U=kF$ for even positive $k$. The total number of ruling components of $B$ is at most $4-e$. Every other component of class $vJ+bF$ has $b\ge ev$ unless it is the single possible negative section $J$, by intersecting $J$. Thus $k\ge4$ would require $e=0,\ k=4$ and $B$ a grid of four fibres in each direction. The low component $B_*$ of degree at least three cannot be a ruling fibre. It therefore belongs to the other family and meets each fibre $B_i$ of $U$ transversely. Since $\xi(c_i)\ne\xi(c_*)$, these intersections would have to be tangencies. Hence $k=2$, proving the claim.

For $s\ne0$ in $A$ let $N_s$ count the crossings with label $s$, weighted by the intersection of the two branches, one at $m_p=2$ and two at $m_p=4$. Each nonzero functional $\xi$ has $\sum_{\xi(s)=1} N_s=8$. The sum over all nonzero functionals is $2^{a-1}\sum_{s\ne0}N_s=8(2^a-1)$. By character orthogonality
$N_s=2^{4-a}$ for every $s\ne0$.
Indeed put $N_0=0$. For each $\xi\ne0$ one has $\sum_s(-1)^{\xi(s)}N_s=\sum_s N_s-16$. Fourier inversion therefore gives equal values at all $s\ne0$, and the preceding total determines that value. In particular $a\le4$.

\subsection{Repeated labels}
Two distinct points with the same nonzero label must lie on one branch line. First suppose their joining line is not contained in $T_0$. The embedded scroll and Veronese are cut out set-theoretically by quadrics. Thus the intersection with the joining line consists of exactly the two reduced points. Hyperplanes through the two points have no other base points and impose no tangent direction at either. For a general such hyperplane the only singularities upstairs are the two corresponding ordinary nodes of the curve, with the indicated thicknesses in the deformation. This follows by Bertini upstairs away from the base points, and by the free tangent directions there. One can also check integrality by projection from the joining line, as in Section~\ref{sec:all-fixedbranch}. If the projected image were a curve, it would span $\PP^{n-2}$ and have degree at least two. Its moving pieces would all pass through both prescribed points since there is no fixed curve, contrary to smoothness downstairs there. Bertini thus gives integrality also on the double cover. The two nodal axes are independent by connectedness of the normalization, and the only meridians here are the two point hyperplanes. But the generators $4\delta_p,4\delta_q$ have half-sum in $\Lambda$, contradicting Section~\ref{sec:all-torus}.

Next suppose the joining line lies on the scroll but is not a branch component. It has square at most zero. To meet two branch singularities its branch intersection $4+2L^2$ must be at least four, so $L^2=0$ and the line is a ruling. At each of the two specified points it meets both local branches transversely, with total intersection multiplicity two. Its preimage splits into exchanged rational curves. The projected class of either on $S_0$ must be numerically half the pullback of $L$, by the absence of rational anti algebraic classes on $S_0$. Lemma~\ref{lem:signed-incidence} applies here because ordinary split members in the pencil have individually invariant components upstairs, and hence no new anti vertical class. But the projected square of one lift is
$-2+(m_p-1)/m_p+(m_q-1)/m_q<0$
by the end-curve corrections in the $A_{m-1}$ chains, whereas $L^2/2=0$. This contradiction finishes the assertion.

In particular every label occurring at two or more points is supported on a single branch line. On the scroll the only embedded lines are the ruling fibres and possibly the section $J$ when $u-e=1$. These lines form no triangle. A branch ruling has intersection four with the other components, and an embedded section $J$ carries at most $4-e\le3$, since $e=0,u=1$ is excluded by $n\ge4$.

\subsection{Excluding the nonzero classes}
For $a=1$, the required count eight is impossible. For $a=2$, a count four for every nonzero label requires a branch ruling for each label, with all four intersections on it carrying that label. This already excludes the Veronese. For $a=3$ on the Veronese each nonzero label must come from a single contact of multiplicity two, since no embedded line exists. Thus the classes of all plane lines in $B$ agree, as they meet transversely. There are at most three distinct $c_i$ since the other components have plane degree at least two. This cannot give seven distinct nonzero differences. For $a=4$ every different-color crossing is transverse, impossible since $B_*$ meets every other component in the plane.

It remains to consider the scroll. Translate the $c_i$ so that $c_*=0$. Write $v=B_*F\ge1$. Every branch fibre of nonzero class must meet $B_*$ only in simple tangencies, hence $v$ is even if such a fibre exists. With no such fibre there are at most four distinct $c_i$, from the at most four horizontal components. This precludes seven or fifteen distinct differences.

For $a=4$, the count one excludes every contact of $B_*$ with $B_i$ for $c_i\ne0$, and therefore every branch fibre of nonzero class, a contradiction. For $a=3$ there must be at least five distinct $c_i$. Thus $v=2$, since $v=4$ would give a weighted count at least four at a nonzero fibre. Let $k$ count the ruling components of $B$ and let $k'$ count those of nonzero class. There are at most three horizontal components, so $k'\ge2$. Write $B_*=2J+bF$. Its arithmetic genus is $b-e-1$. The remaining horizontal components require total $F$ coefficient at least $e$, even allowing $J$. Hence $1\le b-e\le 4-k$, $k'\le2(b-e)$.
The last bound is Hurwitz for the degree-two map of the normalization of $B_*$ to the ruling base. Each ruling component of nonzero class lies over a branch value. Consequently $k=2$ or 3, $k'=2$, and there are three horizontal components. The other two are sections. The total pairwise intersection of all distinct components, found by subtracting the individual squares from $B^2=32$ and halving, is
$12+k-(b-e)$.
For $k=2$ this is less than the required fourteen. For $k=3$ it is at most fourteen, but the remaining fibre, of class zero in $A$, meets $B_*$ and these intersections do not contribute to the fourteen. This excludes $a=3$.

For $a=2$, each of the three different nonzero labels is supported on its own ruling component, accounting for every intersection of that fibre with the horizontal components. Thus $c_i=0$ for all horizontal components $B_i$. The three fibres have distinct nonzero classes in $A$. If $v=2$, the preceding genus and Hurwitz bounds give $3\le k'\le2(4-k)$ with $k\ge3$, impossible. Thus $v=4$. Now $B_*=4J+(2e+4-k)F$ is irreducible, so $2e+4-k\ge4e$. This leaves $e=0,k=3$, since $4J$ is not integral when $e=0$.

\subsection{The last scroll configuration}
Here $B_*=4J+F$ is smooth rational by adjunction. Its three branch fibres each meet it at two simple tangencies, giving six points of thickness four.

Resolving each tacnode takes two blowups on the quotient. Thus $\rho(T)=2+12=14$, so $\rk H^2(S,\ZZ)^-=8$. Each of the six $A_3$ chains contributes the anti difference of the exchanged end curves. By Lemma~\ref{lem:signed-incidence} and the fixed-part comparison, $r-2=\rk V_0=8-6=2$, contrary to $r\ge5$. This proves $A=0$ in genus zero.

\section{Nontrivial elementary covering in orientation A}\label{sec:all-coverA}

We exclude nontrivial coverings in orientation $A$ for an embedded quotient of positive sectional genus.

Assume $n\ge4$, $g\ge1$, $l\ge3$ and the situation of Section~\ref{sec:all-fixedbranch}. Thus the normal rational quotient $T_0$ is embedded. Use $R$ for the minimal resolution of $T_0$, $T=S/\tau$ for the smooth quotient and $z=K_T^2$, $z_0=K_R^2$. Write $G$ for the sum of genera of the normalized branch components, $b$ for their number. In orientation $A$ let $A=M/(\Lambda\cap M)$ with the notation of the lattice argument there. The monodromy is trivial on $A$. At each point hyperplane the class in $A$ is represented on the smooth abelian variety by a fraction of the local vanishing period. By Proposition~\ref{gn:fixed}, its order is at most two. The local classes generate $A$, so if $A\ne0$ put $a=\dim_{\FF_2}A\ge1$.

The possible singularities and their multiplicities are given below. The table uses the coefficients in Section~\ref{sec:all-fixedbranch}.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}lllll@{}}\toprule
count & point upstairs & actual moving generator & weight & local order \\
\midrule
$e$ & exchanged pair of $A_1$-points & $2a_q$ & 4 & 2 \\
$f$ & fixed $A_1$ & $2\delta_p$ & 2 & 1 \\
$j$ & fixed $A_3$ & $4\delta_p$ & 4 & 2 \\
$k$ & fixed $A_1$ & $4\delta_p$ & 8 & 2 \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
At each fixed singularity the branch on $R$ has a node or two smooth branches tangent to order two. Blow up once at each node and twice at each tangential crossing. The strict branch is smooth and the new double cover is the crepant resolution of $S_0$, by the canonical bundle formula. Thus $z=z_0-f-2j-k=G-b$. In $H^2(S,\ZZ)^-=V$, the new contracted anti-directions are $e+j$ mutually orthogonal differences of disjoint pairs of $(-2)$-curves. At an $A_3$ the two outer curves are exchanged and the middle one invariant. The anti-part on $S_0$ has lattice $V_0$, the primitive perpendicular in $V$ of these differences. Its rank is
$m=r-2=12+z-e-j$.
This follows from the incidence calculation in Section~\ref{sec:all-signed}, since the generic members are integral on the singular model and the resolutions add just the displayed vertical classes.

\subsection{Counting the columns of the covering}
Let $Y$ be the minimal resolution of the normalization of $S_0$ in the covering. It is K3 or abelian as in Section~\ref{sec:all-enriques}, and $A$ acts symplectically. The only residual singularities before resolution lie above points of types $f$ and $j$. At a point of type $j$ the link order two leaves an $A_1$. The residual deck involution acts on its exceptional curve with exactly two fixed points, since it preserves a symplectic form and is nontrivial. Consequently, in the following list of nonzero elements of $A$, give multiplicity two to $e$ and $j$, one to $k$. Each entry represents one orbit of fixed points with stabilizer the indicated involution. At $f$ the deck action is free. Thus the list has length $2e+2j+k$.

In the K3 case each nonidentity element fixes eight points, by holomorphic Lefschetz (each isolated point contributes $1/4$). Therefore each element occurs $2^{4-a}$ times and $a\le4$. By Lemma~\ref{lem:signed-repetition} each nonzero label occurs at most twice. A fixed $A_3$ accounts for two fixed-point orbits, but cannot share its label with any other point by that lemma. In particular $a=3,4$ and
$2e+2j+k=16-2^{4-a}$.
In the abelian case there can be no $f$ or $j$, since an abelian surface contains no rational curves. The linear action has image of order two generated by $-1$, since an involution in $\mathrm{SL}_2$ is identity or minus identity and the quotient is birational to a K3. The translations are a subgroup of the two-torsion. Every involution with linear part minus identity fixes sixteen points. Thus $a=4,5$ by the same pair argument and each nontranslation occurs $2^{5-a}$ times. A repeated fixed-point label at two points of type $k$ would force a common branch line. Each such line lifts to a smooth rational curve on the resolved K3, and is ramified for the covering at just those two points. Indeed the two singularities account for two intersections with the other branch components, there are at most three by the negative-square bound for a line, and the sum of the local labels on the line is zero. A third point is impossible. The normalized preimage would contain rational curves, a contradiction. Thus $a=4$ has $e=8,k=0$, and $a=5$ has $e=0,k=16$.

\subsection{The denominator calculation for a K3 covering}
Call an ordinary branch component low or high according as its weight is 1 or 4, with lines declared low. Denote by $p$ the total high degree, by $b_l,b_h$ the two counts and by $G_h$ the sum of high genera. Put $P=p-b_h+G_h$. Write $\epsilon=1$ if all degrees are even and all components low, and zero otherwise. The endpoint description in Section~\ref{sec:all-signedlattice} applies without change to the image of $\Lambda$ in $\Gamma/M$. All special generators are differences or multiples of two. Tangencies on each low component generate all even subsets on that component by the connected covering on its normalization. At the nodes or tangencies of distinct local branches, the endpoint permutation at a point hyperplane is trivial. In particular a nonlinear low component has degree at least three and there is at least one such component. Indeed if all low components have degree at most two, the even subsets they supply are mutually orthogonal modulo two, contrary to primitivity of the pairing on $\Lambda$. Moreover the single pair on any low conic would have even intersection with every generator, contradicting $J(\delta,\Lambda)=\ZZ$ for its weight-one tangency. We obtain
\displaybox{\delta=v_2(d)=n-l-1+p+b_l+\epsilon+a
                       \le n+l+a-3\le2n+a-3 .}
For the first inequality use $p+b_l\le2l-2$, with a saving of at least one more in the all-even low case. The index of $\Gamma$ for the anti-pairing contributes $2^g$, and the total endpoint dimension in the image is $2l-p-b_l-\epsilon$.

By Hurwitz on the immersed normalizations, the number of ordinary branch tangencies is $N_b=4l+2z$, of which $2P$ are high. Put $N_t=6n-l+m-N_b-e-f-j-k$. For a general pencil the weights $1,2,4,8$ occur with respective multiplicities
\[
 N_b-2P,\qquad N_t+f,\qquad 2P+e+j,\qquad k.
\]
Substituting $2e+2j+k=16-2^{4-a}$ into the weight identities gives
\displaybox{h=n+2-\frac l2+\frac{P+k}2,\qquad
  2t=\frac{2n+l+z-P}{4}+2^{-a}.}
The reflection $s\mapsto-2t-s$ sends $2h+2\ZZ$ to a progression with offset difference $-2t-4h$. Its valuation is $-a$, since $4h$ is integral, $(2n+l+z-P)/4$ has valuation at least $-2$, and $a\ge3$.

The parabolic root lattice contains $\sqrt2\ZZ^w$ by a low ordinary branch orbit, and the projection of the parabolic lattice to $W$ lies in $\sqrt2D_w^*$ by the surface orbit and divisibility by two. Thus the gluing index is at most two. By \eqref{eq:all-ineq-8} of Section~\ref{sec:all-ineq}, $v_2(\det H_{\rm fix})\le1$. Since $m\ge3$, not every value $q(x)/2$ on $H_{\rm fix}$ is in $2\ZZ_2$, by polarization. Indeed if all such values belonged to $2\ZZ_2$, polarization would make every entry of the Gram matrix divisible by two, forcing determinant valuation at least $m$. Multiplying a class by $2^j$ adds $2j$ to the valuation of its nonzero norm. Thus some shift is either an odd 2-adic integer or a strict half-integer. Throughout, an integral-value progression gives a full coset in $\ZZ_2$ of its step by continuity, so these congruences suffice.

If a strict half-integer occurs, use the two progressions and their reflections, with offsets of valuation $-1$ within each pair and $-a$ across the pairs. Distribute $n+1$ points as equally as possible between the two pairs and within each pair, taking consecutive points on each progression. If a progression has $u$ points and its partner has $v$, then the valuation of each Lagrange denominator on the former is at most
$u-1+v_2((u-1)!)-v-a(n+1-u-v)$.
For $a=3$ and $n=4s+r'$, $0\le r'\le3$, the largest bound occurs on the larger progression of the larger pair. Indeed increasing the size of the pair by one increases the bound whether the extra point is on the progression itself or on its partner. Taking $u+v=\lceil(n+1)/2\rceil$, $u=\lceil(u+v)/2\rceil$ and using
$v_2(n!)=\lfloor n/2\rfloor+s+v_2(s!)$
gives lower bounds $9s,9s+3,9s+5,9s+8$, respectively, for $v_2(d)$. For $a=4$ these lower bounds increase by at least $\lfloor(n+1)/2\rfloor$. All exceed $2n+a-3$ for $n\ge4$. This rules out all negative odd valuations of the norm half, since scaling a class by a power of two changes its norm valuation by an even number. For a negative even valuation use a multiple with valuation $-2$. The same four progressions then have within-pair offset valuation $-2$, strengthening the bound. This proves the integrality assertion.

An odd shift now gives a full step-one progression. Its reflection and \eqref{eq:all-ineq-7} for step one give
$\delta\ge\lfloor n/2\rfloor+a\lceil n/2\rceil$.
Consequently only $a=3$, even $n$, $g=1$, $l=n$, $\delta=2n$ can remain. In this equality case either some branch degree is odd or a high component occurs. With all degrees even and all low, $b_l\le l-1$ gives $\delta\le n+2$.

The integral period inclusions now give $V_0^*\subset H_{\rm fix}$. Hence $V_0$ is even unimodular. At two this follows from the integrality just proved and the dual inclusion. Away from two, $V$ has determinant a power of two, and the perpendicular to the $e+j$ orthogonal differences of norm $-4$ is also unimodular locally. Its signature gives $m\equiv4\bmod8$, and $m\le7$ since $z_0\le9-e$ by the index theorem, $z=z_0-f-2j-k$, and $2e+2j+k=14$. Thus $m=4$.

In fact $e+j=0$. Otherwise the primitive closure of the $s=e+j\le7$ differences in $V$ would be two-elementary since $V$ splits off $V_0$ unimodularly. If a rational linear combination belongs to integral cohomology, pairing with the individual exceptional curves gives half-integral coefficients. The subsets defining such half sums form a binary linear code of length $s$ and minimum nonzero weight at least four. A sum of fewer than eight distinct disjoint exceptional curves cannot be twice a divisor class. To see this, square parity leaves only four curves, whose half sum has square $-2$. K3 Riemann--Roch makes that half sum effective, and its negative intersections force all four curves as components, impossible against an ample class. For $1\le s\le7$ the dimension $u$ of this code is strictly less than $s/2$. Indeed it is zero for $s\le3$. Each nonzero coordinate functional on the code is one on exactly $2^{u-1}$ words. Summing the weights gives $4(2^u-1)\le s2^{u-1}$, so $u$ is at most $1,1,2,3$ for $s=4,5,6,7$, respectively. Hence the primitive closure has determinant $2^{2s-2u}>2^s$, impossible in a two-elementary lattice of rank $s$.

Finally $k=14$ gives seven distinct pairs on seven branch lines by the pair assertion. As $g=1$ and $l=n$, adjunction and rationality give $h^0(H+K_R)=1$ and $(H+K_R)H=0$. The unique member is supported on the contracted curves and orthogonal to them by crepancy, so it vanishes. Thus $H=-K_R,\ z_0=n\le9$. Each branch line has self-intersection $-1$, hence meets the remaining branch in degree three. The third incidence on each line has trivial label by the sum relation there. Each such node lies on at most two branch lines, so $2f\ge7$. But $z=m-12=-8$, and $z_0=z+f+14\ge10$. This contradiction excludes a K3 covering.

\subsection{The abelian case}
For $a=5$ all sixteen points of the Kummer quotient are fixed by $\tau$. Write $B$ for $Y$ divided by the translation subgroup, so $S_0=B/\{\pm1\}$, after choosing an origin fixed by a lift of minus identity. The involution lifts to $x\mapsto Lx+t$ on $B$ with $t\in B[2]$ by normalization of the deck action. Its square is identity. One may choose a lift fixing a point above a smooth branch point, and a nonidentity deck map cannot do so. It acts with opposite signs on the two tangent directions by the character of the canonical form. In this case it fixes all of $B[2]$, so $t=0$ and $B$ is the product of its eigencurves $E$ and $F$. Indeed the fixed two-torsion equals $E[2]+F[2]$, as in Section~\ref{sec:all-enriques}, and their intersection is killed by two. Thus $T_0=\PP^1\times\PP^1$ with branch the grid of four fibres in each ruling. Choose a low component of degree at least three, which exists by primitivity as in the endpoint calculation above. At a crossing on it, a tangency transposition sharing exactly one endpoint of the pinching arc gives an odd pairing with the arc. This contradicts the entry $k$ of the table. This rules out $a=5$ in orientation $A$.

For either orientation, suppose $a=4$ and $e=8$. Again use $S_0=B/\{\pm1\}$. The eight labels on pairs of singular points are distinct. On $B[2]$ the label is an affine function. For a lift $x$ to $Y$ the involution fixing $x$ has the form $z\mapsto -z+2x$, and $x\mapsto2x$ induces a homomorphism from $B[2]$ to the translations of order eight, surjective by division on $Y$. Hence the kernel has order two. The involution $\tau$ permutes every pair without a fixed point and preserves each label. Its action on $B[2]$ is therefore translation by the unique nonzero kernel element. The linear part fixes the two-torsion, so $B=E\times F$ as above. Since $\tau$ has fixed points on $S_0$ but none among its singularities, we can exchange the factors and multiply the lift by minus identity to write the lift as
\displaybox{(x,y)\longmapsto(x,-y+t),
                    \qquad 0\ne t\in F[2] .}
The pullback of $H$ to $B$ is the exterior product of the pullbacks of $O(u),O(v)$ from the two factors of
\displaybox{Q= E/\{\pm1\}\ \times\ F/\langle y\mapsto-y,\ y\mapsto-y+t\rangle
       \simeq\PP^1\times\PP^1.}
Indeed there is no mixed homomorphism term by the opposite signs. The degrees and individual bundles follow by restriction to coordinate curves with the other coordinate a two-torsion point. The resulting bundles on $B$ descend with the linearization from $Q$. The two linearizations differ by a character of the group defining the quotient $T_0$. It is trivial on both generators since both generators have fixed points. In particular every section from $Q$ descends to $T_0$. Here $u,v>0$ and $u\ge2$, since when $u=1$ all sections factor through inversion on $E$, contradicting birationality on $T_0$.

Write $X_1,\ldots,X_4$ for the branch values on the first line. On the second line there are two values $Y_1,Y_2$ with inertia inversion, and two more with inertia $y\mapsto-y+t$. Take a general curve of bidegree $(u,v)$ on $Q$ through
$(X_1,Y_1),(X_2,Y_1),(X_3,Y_2),(X_4,Y_2)$.
It is smooth, misses every other branch crossing and meets the branch rulings transversely. Indeed a subsystem is generated by the product of the first two $X$-factors and the $Y_2$-factor, and the product of the last two $X$-factors and the $Y_1$-factor, times arbitrary polynomials of bidegree $(u-2,v-1)$. Its base locus consists exactly of the four points and first derivatives there are independent. Apply Bertini also upon restriction to the rulings. The curve is connected by ampleness.

Its pullback to $B$ has nodes over the four crossings and no other singularities. In the elementary abelian group of the map to $Q$ denote by $\alpha,\beta,\gamma$ the inversions on $E$ and $F$ and the translated reflection on $F$ respectively. The monodromy subgroup of the normalization contains $\alpha+\beta$ and $\gamma$ by the prescribed intersections and the other two branch rulings. In particular every irreducible component is preserved by both transformations. Thus on $S_0$ the curve is nodal, with four exchanged pairs of nodes of thickness two, and each irreducible component is preserved by $\tau$. The four anti neck vectors $a_i=\delta_i-\tau\delta_i$ are independent, since relations on the necks are generated by boundaries of the components and these are invariant. Away from the chosen crossings the curve upstairs is smooth and the inversion acts freely. The point hyperplanes are distinct since here $l=2u\ge4$ (the two branch curves have degree $2u$ each), hence $H$ embeds $T_0$.

Now the sum of the four labels in $A$ is zero. Each of the four two-torsion points of $E$ appears once and the same two chosen representatives on $F$ each appear twice. Thus $\sum_i a_i\in\Lambda$, whereas the local moving images are generated by $2a_i$, independently. This contradicts Section~\ref{sec:all-torus}, as required.

\section{Orientation A in low branch degree with a nontrivial covering}\label{sec:all-coverAlow}

We treat nontrivial coverings in orientation $A$ when the branch has degree at most four.

We use Lemmas~\ref{lem:signed-displacement} and~\ref{lem:signed-line-immersion}. The embedding hypothesis of Lemma~\ref{lem:signed-repetition} is unavailable here.

\subsection{Local and numerical data}
For $l=1$ the pairing on $\Gamma$ is even, so primitivity of $\lambda$ implies $l=2$. By the ordinary tangency calculation of Section~\ref{sec:all-fixedbranch}, we have $\Lambda\subseteq\Gamma$ and $J|_\Lambda=\lambda$. A general member over each discriminant component is integral on $S_0$.

The embedded branch has degree four. Thus $\Gamma/M$ is the symplectic plane of even endpoint subsets modulo the full subset. Primitivity of $\lambda$ implies that the image of $\Lambda$ in this plane has nonzero alternating form, hence is the whole plane. At any fixed singularity the vanishing circle joins two of the four endpoints and gives a nonzero class. Consequently $J(\delta_p,\Lambda)\not\subseteq2\ZZ$, and $d_p=1$ by Lemma~\ref{lem:signed-displacement}.

The group $A=M/(M\cap\Lambda)$ of Section~\ref{sec:all-coverA} is thus $\Gamma/\Lambda$. Its nonzero local labels have order two by Proposition~\ref{gn:fixed}. An odd thickness greater than one at a fixed singularity would give an odd label order greater than one and is excluded. We now have exactly the $e$, $f$ and $j$ singularities of the table there. The count $k$ is zero, and the singularities of the branch are ordinary nodes or two smooth branches tangent to order two. All their endpoint permutations are trivial. Hence only the ordinary low tangencies contribute to $\Gamma/M$. If every low component had degree at most two, the endpoint pairs on distinct components would be disjoint and span an isotropic subspace. Thus a low component has degree at least three, and any remaining degree is one. Thus $b=1,2$, and if $b=2$ one component is a line. Write $a=\dim_{\FF_2}A$, $s=e+j$, $z=G-b$, $m=12+z-s$.
Here $z$ is the square of the canonical class on the quotient of the smooth K3. The genus sum $G$ is zero or one. On the minimal resolution $R$ of $T_0$, Hodge index gives $K_R^2\le 4/(2n-2)<1$, hence $z=K_R^2-f-2j\le0$. This proves the bound for one component. For two components it follows from the genus bound for an embedded cubic. Since the endpoint plane is filled,
$d=2^{n-1+a}$.
We consider $a>0$. With the notation of Section~\ref{sec:all-coverA} one has $P=0,k=0,l=2$ in the height and Todd-coefficient formulas. For a K3 covering this gives
\begin{equation}\label{eq:all-coverAlow-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle h=n+1,\qquad
       2t=\frac{2n+2+z}{4}+2^{-a}$}
\end{equation}
The branch conductor equals $8+2z$ by Riemann--Hurwitz on the immersed normalizations of the branch components.

\subsection{The K3 covering}
Counting fixed points with multiplicity as in Section~\ref{sec:all-coverA} gives $2s=16-2^{4-a}$. Thus $(a,s)=(1,4),(2,6),(3,7)$. For $a=3$ the interpolation argument in the denominator calculation there applies without any repetition assertion. The same low tangent root and surface orbit give the gluing bound, the offsets in \eqref{eq:all-coverAlow-1} have the required valuation, and the only possible equality would require $g=1$, whereas here $g=n-1$. We treat $a=1,2$ next.

Let $V$ be the anti-lattice on the smooth K3 and $V_0$ the perpendicular to the $s$ exchanged exceptional differences $u_i$ in $V$, each of square minus four. At a fixed $A_3$ use the difference of the two end curves. As in Section~\ref{sec:all-signedlattice} we have
\displaybox{\rk  V_0=m,\qquad
   v_2(|\det V|)=12-z-2b .}
The absolute determinants of $V$ and $V_0$ are powers of two. The latter follows by orthogonal splitting off the differences at all odd primes. Define $r_0$ to be the rank over $\FF_2$ of the map
\displaybox{V\to\FF_2^s,\qquad
                    x\longmapsto ((x,u_i)/2\bmod2)_i .}
These entries are integral since the paired curves are exchanged. Its kernel equals $V_0\oplus\bigoplus_i\ZZ u_i$, since the projection coefficients $-(x,u_i)/4$ are integral exactly on this kernel. If a binary vector $c$ is perpendicular to its image, then $\sum c_i u_i/4\in V^*$, and consequently $\sum c_i u_i/2\in V$ by two-elementarity. This gives an even set of $2\operatorname{wt}(c)$ disjoint exceptional curves after replacing differences by sums. A nonempty even set has size at least eight by the K3 Riemann--Roch argument in Section~\ref{sec:all-coverA}. Thus the binary code of such $c$ has minimum weight at least four. At lengths four and six its dimension is at most one and two respectively, since summing weights in dimension $d$ gives $4(2^d-1)\le s 2^{d-1}$. Therefore
\begin{equation}\label{eq:all-coverAlow-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \begin{aligned}
       v_2(|\det V_0|)&=12-z-2b+2r_0-2s\\
              &\ge m+2-2G .
\end{aligned}$}
\end{equation}
The first period inclusion of Section~\ref{sec:all-signedlattice} gives in the fixed lattice a subgroup $N$ of index at most two in $V_0^*$, with the ordinary cup form. For $b=2$ the branch line allows correction of an odd degree, so $N$ is the full dual. Denote its pairing by $q$ and put $Q(x)=q(x,x)/2$. By \eqref{eq:all-coverAlow-2},
\begin{equation}\label{eq:all-coverAlow-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle v_2(|\det(2q|_N)|)\le
 \begin{cases}
 2G & b=1,\\
 2G-2 & b=2.
 \end{cases}$}
\end{equation}
The rank $m$ is at least four.

We show $2q|_N$ is even integral. The interpolation bound \eqref{eq:all-ineq-7} of Section~\ref{sec:all-ineq} excludes any value $Q(x)$ of valuation below minus two, because $v_2(d)\le n+1<3\lceil n/2\rceil$. Thus $B'=2q$ has integral norms, since $B'(x,x)=4Q(x)$, and no odd denominators occur. If $B'(x,y)$ is strictly half-integral, one of $x$, $y$ and $x+y$ has odd norm, since $2B'(x,y)$ is odd. Denote that vector by $u$. We still have a vector $v$ among $x$ and $y$ with $B'(u,v)$ strictly half-integral, so
$Q(u+4v)-Q(u)=2B'(u,v)+4B'(v,v)$
is odd. Also $Q(2u)$ is odd. The two resulting step-one progressions separated by a strict quarter contradict \eqref{eq:all-ineq-7}, which gives $v_2(d)\ge\lfloor n/2\rfloor+2\lceil n/2\rceil>n+1$. Thus $B'$ is integral. If $B'$ were odd, its binary reduction would have rank at least two by \eqref{eq:all-coverAlow-3}. One can choose a vector $x$ of odd norm for which the linear form $B'(x,-)\bmod2$ differs from $y\mapsto B'(y,y)\bmod2$. Indeed on the quotient by the radical there is only one characteristic vector, whereas at least two vectors have odd norm. Then
$Q(x+2y)-Q(x)=B'(x,y)+B'(y,y)$
is odd for some $y$. The values at zero and $2x$ likewise differ by an odd integer. Hence the index polynomial has two progressions of step one over the 2-adics, separated by a strict quarter. The step-one version of \eqref{eq:all-ineq-7} gives $v_2(d)\ge\lfloor n/2\rfloor+2\lceil n/2\rceil>n+1$. This proves evenness.

If $G=0$ and $b=2$, then \eqref{eq:all-coverAlow-3} gives $v_2(|\det B^\prime|)\le-2$, contrary to $B^\prime$ integral. For $G=0,b=1$ or $G=1,b=2$ it forces an even unimodular lattice of odd rank $m=11-s$, impossible. The remaining case $G=b=1$ has $m=12-s\ge6$. Here $B'$ is even of determinant at most four, hence has a unimodular summand of rank at least four over $\ZZ_2$. The quadratic form $B'(x,x)/2$ on this summand represents both parities at nonzero vectors modulo two. In a nonsingular binary quadratic space of dimension at least four there is a nonzero isotropic vector and an anisotropic vector. Changing either lift by twice a vector pairing oddly toggles its value modulo four by two. Thus $Q(x)$ realizes all half-integer shifts modulo two.

Since $2h$ is integral, the index polynomial $P_X(s)=\chi(q=2s)$ takes integer values on $\frac12\ZZ$. For $a=2$, reflection about $-t$ now yields all quarter steps by \eqref{eq:all-coverAlow-1}, contradicting $v_2(d)=n+1<2n$. For $a=1$ the polynomial $P_X(s/2)$ has leading coefficient $1/n!$. Its coefficient of $\binom{s}{n-1}$ is $2t+(n-1)/2=n+1/2$, impossible for an integer-valued polynomial. This finishes the K3 case.

\subsection{The abelian covering in low degree}
Let $Y$ denote the smooth covering surface. In the abelian case there are no residual exceptional curves, so $f=j=0,\ e=8$. The deck group is generated by inversion and a translation group $K\subset Y[2]$ of rank $a-1$. Choose a lift of $\tau$ fixing a point over a smooth ramification point. It commutes with the deck group since $2A=0$, and its square is the identity since this square is a deck transformation with a fixed point over the smooth locus. It induces $x\mapsto Ux+t$ on $A'=Y/K$, where $U$ is linear with positive and negative elliptic eigencurves $E,F$. Commutation with inversion and existence of a fixed point give $2t=0$ and $t\in(1-U)A'=F$. If $t\in E=(1+U)A'$, the two equations $(1-U)x=t$ and $(1+U)x=-t$ would have intersecting elliptic solution curves, since their directions are distinct. Their intersection would give a fixed inversion node, contrary to $e=8$. Thus $t\in F[2]\setminus E$, so $|E\cap F|\le2$. The four solutions of $2y=t$ in $F$ give $4/|E\cap F|$ fixed translates of $E$, paired by inversion. The branch therefore consists of $2/|E\cap F|$ disjoint elliptic curves. Since it embeds and has total degree four, there is one curve and we may write
\displaybox{A'=(E\times F)/\langle(e_*,f_*)\rangle,\qquad
        0\ne e_*\in E[2],\quad 0\ne f_*\in F[2],\quad f_*\ne t .}
Write $H_A$ for the pullback of $H$ to $A'$. On $E\times F$ its degrees are $4,4v$, $v\ge1$, by restriction to a translate of $E$ mapping isomorphically to the branch, and to the axis $\{0\}\times F$, where the map factors through inversion and translation by $t$. There is no mixed class by invariance under $U$. Since $E\cdot F=2$ in $A'$, and the total degree from the product to $T_0$ is eight,
\displaybox{H_A\equiv 2vE+2F,\qquad H^2=4v,\qquad n=2v+1\ge5.}
The labels of the sixteen inversion nodes are affine functions on $A'[2]$ with differences given by
\displaybox{\phi:A'[2]\longrightarrow K,\qquad P\longmapsto2\widetilde P}
for any lift $\widetilde P$ on $Y$, by the formula for inversion about that lift. The map is surjective by divisibility. Labels agree on pairs exchanged by the sign, since the sign acts by inversion on the elementary abelian group. Thus both $t$ and $(U-1)A'[2]$ belong to the kernel. The latter image is the common subgroup $E\cap F$, by lifting two-torsion to points on the product whose doubles are zero or $(e_*,f_*)$. Hence $\ker\phi$ contains $F[2]$, so $a\le3$, $v_2(d)\le n+2$.
\subsubsection*{Odd \texorpdfstring{$v$}{v}}
We record the integral fact needed on the Kummer resolution $S$. Denote by $b':\widetilde A'\to A'$ the blowup at the sixteen nodes of inversion, and by $\rho:\widetilde A'\to S$ the quotient. The homomorphism
$b'_*\rho^*:H^2(S,\ZZ)\longrightarrow H^2(A',\ZZ)$
is onto. Indeed, its adjoint $\rho_* b'^*$ multiplies intersection by two by the transfer formula, hence gives a sublattice of rank six and determinant $2^6$, orthogonal to the exceptional curves. Their primitive closure has determinant at least $2^6$. To see this, the code of half-sums has minimum nonzero weight eight or more by the K3 argument above and has dimension at most five. Deleting the support of a word of minimum weight $w$ drops the dimension by one, since the only nonzero word supported there must have that entire support. Each remaining nonzero word has a representative with at most $\lfloor w/2\rfloor$ entries on the deleted support, by adding the chosen word if necessary. Its remaining weight is therefore at least $\lceil w/2\rceil$. Dimension six would consequently require length at least $8+4+2+1+1+1>16$. Thus the determinant of the primitive closure is at least $2^{16-2\cdot5}$, as claimed. Equality of complementary determinants in the unimodular K3 lattice proves that the adjoint has primitive image, and the desired surjectivity follows.

The two elliptic classes $E$, $F$ span a primitive lattice $U(2)$ in $H^2(A',\ZZ)$. In fact both classes are primitive by the saturated homology of subtori, and the remaining potential half-sum has odd square, impossible. Thus there is a $\gamma\in H^2(A',\ZZ)$ with $\gamma E=\gamma F=1$. Lift it to a class $\beta\in H^2(S,\ZZ)$ by the surjectivity just proved. The perpendicular $R$ to $E$ and $F$ in abelian cohomology is rationally the anti-space of $U$. Put $\gamma_0=\gamma-(E+F)/2$. Then
\displaybox{H_S\beta=\tfrac12 H_A\gamma=v+1,\qquad
     \pr_{V_0}\beta=\tfrac12\rho_* b'^*\gamma_0,\qquad
     Q(\pr_{V_0}\beta)=\frac{\gamma^2-1}{4}.}
Indeed $V_0$ is the anti-space orthogonal to the exceptional curves, and these formulas follow by adjunction. For odd $v$ this gives a fixed-lattice value of strict denominator four by Section~\ref{sec:all-signedlattice}. Moreover $\gamma_0\in R^\vee\setminus R$, and $2R^\vee\subset R$ since the discriminant group equals that of $U(2)$ up to the sign of the form. If all pairings $\gamma u$ for $u\in R$ were even, then $\gamma_0/2\in R^\vee$ and $\gamma_0\in R$, a contradiction. Choose $u\in R$ with $\gamma u$ odd. Replacing $\gamma$ by $\gamma+2u$ preserves degree and changes the displayed $Q$ by the odd integer $\gamma u+u^2$. Doubling the original projected class gives an odd value as well. This gives two progressions of step one over $\ZZ_2$ separated by a strict quarter. Inequality \eqref{eq:all-ineq-7} forces
$v_2(d)\ge(3n+1)/2>n+2$,
a contradiction.

\subsubsection*{Even \texorpdfstring{$v$}{v}}
Use the further quotient
\displaybox{Q_0=\bigl(E/\langle -1,e_*\rangle\bigr)
          \times\bigl(F/\langle -1,f_*,t\rangle\bigr)
            \simeq\PP^1\times\PP^1 ,}
where the torsion points denote translations. The map $E\times F\to T_0$ divides by simultaneous inversion, $(x,y)\mapsto(x,-y+t)$, and translation by $(e_*,f_*)$. Hence $T_0\to Q_0$ is defined. We claim $H$ is the pullback of $\cO(1,v/2)$ on $Q_0$. On the $E$-axis its pullback to $E$ factors through ordinary inversion, giving $\cO_E(4\cdot0)$. On the $F$-axis it factors through inversion and translation by $t$, giving $\cO_F(4v\cdot0)$. These are also the restrictions from $Q_0$, as is seen by summing the points of any generic orbit on each elliptic curve. There is no mixed part by the $U$-invariance. The two linearizations on the product can then differ only by a character. That character must be trivial on each group element having a fixed point. Simultaneous inversion, the second generator above and simultaneous inversion followed by the gluing translation all have fixed points and generate the group, so the descent agrees.

Write $\alpha,\beta$ for inversion on the respective factors of the product and $\epsilon,\varphi,\theta$ for translations by $e_*,f_*,t$. The full group over $Q_0$ is elementary abelian of rank five. On its first ruling there are four branch values $X_1,X_2,X_3,X_4$, the first two with inertia $\alpha$, the other two with inertia $\alpha+\epsilon$. The four branch values on the other ruling are $Y_0,Y_f,Y_t,Y_{f+t}$, with inertias $\beta,\beta+\varphi,\beta+\theta,\beta+\varphi+\theta$. Take a general curve of bidegree $(1,v/2)$ through the crossing $(X_1,Y_0)$. It is smooth and connected, avoids every other crossing and meets each branch ruling transversely, by very ampleness and Bertini. The inverse image in the product has only ordinary nodes at the preimages of that crossing, by the local squaring map in each coordinate. Its normalization is connected. The monodromies at the ordinary intersections with the rulings of $X_2,X_3,Y_f,Y_t,Y_{f+t}$ already span the full group. Thus it is integral.

Above the crossing the two $E$-coordinates differ by $e_*$, and all four points of $F[2]$ occur. After the gluing translation this gives four inversion nodes in $A'[2]$, with differences in $F[2]$, so all have the same label. In the quotient by inversion each local curve is still nodal with smoothing thickness two, by the local equation of an $A_1$ section transverse to the tangent conic. The lifted member on $S_0$ is integral with just these four nodes, exchanged in two pairs by the sign. Its two point hyperplanes in the base are distinct, since coincident hyperplanes would give two simultaneous exchanged nodal pairs on a general integral member and hence unipotent moving rank two. Near the chosen member only these two smooth local discriminant branches occur, with independent parameters since they are distinct hyperplanes. The four vanishing circles are independent by connectedness of the normalization. For the two anti differences $a_1,a_2$ we have primitive axes $2a_i$ whereas $a_1+a_2\in\Lambda$ by equality of the labels. This contradicts simultaneous primitivity in Section~\ref{sec:all-torus}. This finishes the abelian case.

\section{\texorpdfstring{The nodal singular models in orientation $B$}{The nodal singular models in orientation B}}\label{sec:all-Bsingular}

We exclude the singular models in orientation $B$ by computing the fixed lattice and the local monodromy of the covering.

Assume $n\ge4$, $l>0$ and $T_0$ rational. Suppose that $\operatorname{Sing}(S_0)$ consists of $A_1$-points and that a general section through a special point has only ordinary nodes on $S_0$. The given orientation has curve pairing $J|_\Lambda=2\lambda$. Let $T\to T_0$ be the minimal crepant resolution and $S\to S_0$ the K3 resolution. Put
\displaybox{H_T^2=2n-l,\qquad -K_TH=l,\qquad g=n+1-l,\qquad z=K_T^2.}
The surface $T$ need not equal $S/\langle\tau\rangle$. Denote the numbers of exchanged pairs and fixed singular points of $S_0$ by $e$ and $f$, respectively, and set $F=2e+f$. The reduced branch divisor $R\sim-2K_T$ has $f$ ordinary nodes and is disjoint from the $e$ exceptional curves. Let $\widetilde R_i$ be the normalization of the $i$-th irreducible component, $1\le i\le b$. Put $G_R=\sum_i g(\widetilde R_i)$, $c=\#\pi_0(R)$ and let $\epsilon$ be one if all connected components have even degree, and zero otherwise. Then
$z=G_R+f-b$
by adjunction. All branch components have positive $H$-degrees. The variable $G$ below denotes a finite deck group.

\subsection{Geometric hypotheses}
For $l\ge3$ the class $H$ embeds $T_0$. For $l\le2$ use Lemma~\ref{lem:signed-line-immersion}. In positive genus Lemma~\ref{lem:signed-displacement} gives trivial monodromy on $M/(M\cap\Lambda)$. The general members upstairs over all discriminant divisors in positive genus are integral by the ordinary tangency and point hyperplane calculations of Section~\ref{sec:all-fixedbranch}. Thus Lemma~\ref{lem:signed-projection} applies.

\subsection{The finite cover and its labels}\label{sec:all-Bsingular-sub2}
Write $J_{\ZZ}=H_1(C,\ZZ)$ on the smooth curve, $M=(1-\tau)J_{\ZZ}$. The local calculations of Section~\ref{sec:all-fixedbranch} give $\Lambda\subset M$ with generators and weights
\displaybox{\begin{array}{c|c|c}
  &\text{generator}&\text{weight}\\ \hline
 \text{ordinary surface}&a&1\\
 \text{ordinary branch}&2\delta&2\\
 \text{exchanged special}&2a&2\\
 \text{fixed special}&4\delta&4 .
\end{array}}
Here $a$ is the difference of an exchanged pair of vanishing circles, and $\delta$ the anti circle at a fixed point. At any fixed node the moving generator is $2d_p\delta$, hence lies in $M$. Thus integral generation already places $\Lambda$ in $M$. Then $J(\delta,\Lambda)\subset2\ZZ$, and equality follows from the displaced-pencil argument. In genus zero the ordinary surface generator would again be a difference, namely twice a core circle, with $M=2J_{\ZZ}$. This contradicts primitivity of $\lambda$. Hence $g\ge1$.

For completeness, if $F=0$, then $\Lambda=M$ by vanishing generation. For $l\ge3$ apply the smooth embedded arguments of Section~\ref{sec:all-signedlattice} and Sections~\ref{sec:all-grid}--\ref{sec:all-contracted}. For $l\le2$, $v_2(d)=l-1\le1$ forces an even integral form on the fixed lattice by Section~\ref{sec:all-ineq}. It contains the full anti K3 lattice $V$ with half its intersection form, by the second period inclusion of Section~\ref{sec:all-signedlattice}. Since $V$ has two-elementary discriminant it must be twice an even unimodular lattice. Its determinant exponent is its rank minus $2G_R$, whence $G_R=0$. Its rank $12-b$ with $1\le b\le4$ is incompatible with this even unimodular signature.

Assume from now on that $F>0$. By the smooth-locus calculation of Section~\ref{sec:all-fixedbranch}, $G=M/\Lambda$ gives a connected abelian cover of the smooth locus with nonzero local labels of order two at all the singular points. Since $S$ is simply connected these labels generate. Write $G\simeq(\ZZ/2)^j$, $j\ge1$. Its normalization $\widehat S\to S_0$ is smooth, with trivial canonical class by the codimension-one formula, hence K3 or abelian. The deck group acts symplectically, and $\tau$ has an involutory lift commuting with $G$ by choosing the lift fixing one point above a smooth ramification point.

We count the occurrences of each nonzero label by the fixed points of its deck involution.

\begin{enumerate}
\item On a K3, a symplectic involution has eight fixed points, by the holomorphic Lefschetz formula. Stabilizers have order at most two since they embed into $\mathrm{SL}_2$. Thus each nonzero label occurs $16/2^j$ times on $S_0$, and $F=16-16/2^j$, $j\le4$.
\item On an abelian surface the nontranslation symplectic involutions are inversions about points. Choose one as the inversion. Then $G=\langle-1,K\rangle$ with $K$ a subgroup of two-torsion translations of dimension $j-1\le4$, and $S_0=(\widehat S/K)/\{\pm1\}$. Each inversion label occurs $32/2^j$ times, and $F=16$.
\end{enumerate}
In both statements an exchanged pair gives the same label twice. The meridian of each branch component gives an inertia element in the nontrivial coset of $G$ in the group over $T_0$. At a node the two inertia elements differ by its nonzero label, by the local equation $u^2=xy$. In particular there are no self-nodes. Moreover on any component the sum of its incident labels vanishes. Indeed the cover of the smooth ramification component has precisely these meridians at the deleted nodes, by the $A_1$ uniformization. Use the product relation in abelian homology. Thus each nonisolated vertex of the branch graph has valency at least two.

If $f>0$, a connected component containing an edge has a cycle, so $c\ge b-f+1$. Since $c=b$ for $f=0$ and $\epsilon=1$ for $c=1$,
\displaybox{c+\epsilon\ge2,\qquad c\ge b-f+\min\{1,f\}.}
\subsection{Numerical identities}\label{sec:all-Bsingular-sub3}
Let $m=r-2$ be the rank of the fixed lattice. The degree-two incidence calculation on the K3, projecting away the exchanged exceptional differences, gives $m=12+z-f-e$, $v_2(d)=n-g+j=l-1+j$.
Indeed $S/\tau$ is the blowup of $T$ at the $f$ nodes and its second Betti number is $10-z+f$. Pullback identifies this rational cohomology with the invariant subspace, leaving $22-(10-z+f)$ anti-invariant directions. Removing one exceptional difference for each exchanged pair gives $m$. For $d$ use the Jacobian pairing divided by two on $M$, whose volume is $2^{l-1}$ as in Section~\ref{sec:all-signedlattice}, and $[M:\Lambda]=2^j$.

The ordinary branch conductor, summed by Riemann--Hurwitz on the normalized components including degree-one components contributing zero, is
$N_b=4l+2G_R-2b=4l+2z-2f$.
With $N=6n-l+m$, the weights $1,2,4$ have respective multiplicities $N-N_b-e-f,N_b+e,f$. Thus
\begin{equation}\label{eq:all-Bsingular-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle 4h=2n+4+z+l,\qquad
       2t=n+2-l/2-F/8
       =
       \begin{cases}
         (n+g-1)/2+2^{1-j},&\widehat S\text{ K3},\\
         (n+g-1)/2,&\widehat S\text{ abelian}.
       \end{cases}$}
\end{equation}
For the local subgroup generated by the primitive axes divided by their weights in the polarization discriminant, the quotient by $M/\Lambda$ is the span of the endpoint pairs on each connected component of the branch. Indeed the columns before reduction generate $M$ along with the fixed circles of both kinds. Ordinary tangencies connect the endpoints on each irreducible component and each node joins the corresponding components. Full curve vanishing generation gives $M$ on taking differences. The even-subset model modulo the full subset of Section~\ref{sec:all-signedlattice} then gives
$\log_2 |S_{\rm loc}|=j+2l-c-\epsilon$.
Thus $v_2(\Delta_L)=N_b+2f+e-2\log_2|S_{\rm loc}|=2z+e-2j+2c+2\epsilon$. The signed transported roots of square two span $D_w$ integrally inside $W_{\ZZ}$. Hence the discriminant formula of Section~\ref{sec:all-ineq} yields
\begin{equation}\label{eq:all-Bsingular-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \delta:=v_2(|\det H_{\rm fix}|)\ \le\
            2+2j-2z-e-2c-2\epsilon.$}
\end{equation}
\subsection{K3 covers with at least three generators}\label{sec:all-Bsingular-sub4}
Set $P(s)=R_X(2s)$ and $Q(x)=q(x)/2$ on $H_{\rm fix}$. We use the integral double-multiplicity progressions of Section~\ref{sec:all-ineq}, with the symmetry $P(s)=(-1)^nP(-2t-s)$. After translating by $2h$, the offsets of the step-two progressions include $Q(x)$, $C-Q(x)$, $C=-2t-4h$.
One may use the 2-adic closures by continuity. For $j\ge3$, \eqref{eq:all-Bsingular-2} gives $v_2(C)=1-j$, since the other terms are half-integral.

Suppose first a strict half-integer offset is available in addition to 0. Then the four offsets have pairwise separation of valuation $-1$ within each of two pairs, $1-j$ across the pairs. Choose $n+1$ points evenly distributed among the four progressions, with consecutive points inside each one. Put $u=\lfloor n/4\rfloor$, $v=\lfloor(n+1)/4\rfloor$. The valuation of any Lagrange denominator is at most
$u+v_2(u!)-(n-u)-2v(j-2)$.
Indeed at most $u$ other points are in its own progression, and at least $2v$ belong to the opposite pair. Comparing leading coefficients as in Section~\ref{sec:all-ineq} gives
\displaybox{v_2(d)\ge n+\lfloor n/2\rfloor-u+2v(j-2)
       \ \ge\ n+\lfloor n/2\rfloor+u+2v(j-3).}
This exceeds $n-g+j$ for $n\ge4,\ g\ge1,\ j=3,4$.

An odd integer offset makes both the original progression and its reflection have step one. Their separation forces
$n-g+j\ge\lfloor n/2\rfloor+(j-1)\lceil n/2\rceil$
by the same interpolation. This is impossible except for $n=4,g=1,j=3$. Outside that exception, scaling $x$ by powers of two shows $Q(x)\in2\ZZ_2$, since any nonpositive valuation reaches either zero or minus one. Thus $q(x,y)\in2\ZZ_2$ and $\delta\ge m\ge3$.

For $j=4$ every nonzero label occurs once, hence $e=0$. For $j=3$ we have $e\le7$. In both cases \eqref{eq:all-Bsingular-3} reads
$\delta\le4-2m+e-2(c+\epsilon)$.
Since $m=r-2\ge3$ and $c+\epsilon\ge2$, this gives $\delta\le4-6+7-4=1$, a contradiction.

In the exception $n=4,g=1,j=3$, the effective $H+K_T$ is $H$-null and perpendicular to every exceptional curve, hence zero, so $z=4$. Consequently $\delta\le-4$. Yet $Q(x)$ can only take residues $0,3/4$ modulo $\ZZ_2$. Indeed the two-progression test gives no valuation below $-3$, valuation $-3$ doubles the vector to a forbidden half offset, and $1/4$ reflects to a half offset since $C\equiv3/4$. For the bilinear form $B=2q$ the norms $B(x,x)=4Q(x)$ thus take only residues zero and three modulo four. The pairing $B$ is integral over $\ZZ_2$. Indeed $2B(x,y)$ is integral by polarization, and if it were odd then $B(x+2y,x+2y)-B(x,x)\equiv2\bmod4$, impossible. Any odd unit line splits off over $\ZZ_2$, and then the complementary norms are all divisible by four since two residues 3 would sum to 2. The complement has even pairings by polarization, and the same holds on the entire lattice if there was no unit line. Therefore $q=B/2$ has determinant valuation at least minus one, contrary to \eqref{eq:all-Bsingular-3}. This finishes the K3 covers of ranks three and four.

\subsection{K3 covers with one or two generators}\label{sec:all-Bsingular-sub5}
For $l\ge3$ we have an embedding of $T_0$, so the repetition bound in Section~\ref{sec:all-fixedbranch} applies. Each nonzero label would occur at least four times, impossible.

Suppose henceforth $l=1,2$. By Hodge index
$z\le l^2/(2n-l)<1$.
In particular $f\le b\le2l\le4$, and $e=(F-f)/2$ is between two and six. We have $v_2(d)=l-1+j\le3<n$. The two-progression test at step two therefore makes all norms of $q$ on the fixed lattice integral at two. Indeed any $Q(x)$ of valuation at most minus two would require $v_2(d)\ge2\lceil n/2\rceil$.

\subsubsection*{An even set forced by projection}
Let $V=H^2(S,\ZZ)^-$ and $r_i=E_i-\tau E_i$ be the $e$ exchanged exceptional differences. They have square minus four and are mutually orthogonal. The second projection inclusion of Section~\ref{sec:all-signedlattice} says that projecting every $x\in V$ away from these differences gives a fixed vector of norm
\displaybox{\frac{(x,x)}2+\frac12\sum_i u_i(x)^2,
                      \qquad u_i(x)=\frac{(x,r_i)}2\in\ZZ .}
Thus $\sum r_i/4\in V^\vee$, since integrality of the norm forces $\sum_i u_i(x)$ even. The discriminant group of $V$ is killed by two, by primitivity and unimodularity of K3 cohomology (equivalently $2V^\vee=(1-\tau)H^2(S,\ZZ)$). Hence $\sum r_i/2\in V$, and $\sum(E_i+\tau E_i)/2$ is also integral. This is an even set of $2e$ disjoint rational curves on the K3. To determine its size, take the smooth double cover branched over these curves and contract the ramification curves of square minus one. The resulting connected surface has trivial canonical class by the double-cover formula, hence is K3 or abelian. Indeed the branched cover has Euler number $2\cdot24-2(2e)$ and the contractions reduce it by $2e$. The two possible Euler numbers $24,0$ give $e=4,8$, respectively, and $e\le6$ leaves $e=4$.

\subsubsection*{A small local determinant test}
If $Q(x)$ takes a strict half-integer value, it cannot also take an odd integer value in either of our applications. Indeed the latter gives a full step-one progression. For $j=2,e=4$ we necessarily have $l=2$ as checked below. Then $C$ is itself a strict half-integer by \eqref{eq:all-Bsingular-2}, so reflection gives a full progression of step one half, impossible since $v_2(d)<n$. For $j=1$ a half offset is possible by the step-two denominator test only when $n=4,l=2$. Then take three step-one points and two step-two half-offset points. The Lagrange denominators have valuations at most minus one and minus two respectively, so $v_2(d)\ge4$, again impossible.

When a half offset occurs and no odd integer offset occurs, norms of $q$ are integral with no residue two modulo four. This implies
\begin{equation}\label{eq:all-Bsingular-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \delta\ge m-4 .$}
\end{equation}
If the pairing $q$ is not integral, split off a plane whose two basis elements pair to a strict half-integer. This is an orthogonal summand over $\ZZ_2$ since twice the pairing on it is unimodular. Each basis norm must be odd, since adding twice the other element toggles the norm modulo four by two. Hence the plane supplies both odd residues and all complementary norms must vanish modulo four. Its determinant valuation is minus two, and every complementary pairing is divisible by two. This gives \eqref{eq:all-Bsingular-4}. If the pairing $q$ is integral, split unit lines successively. There are at most two, since two units of the same residue modulo four would sum to two modulo four. All remaining norms are divisible by four and the resulting bound is even stronger.

For $j=2$ the equality $e=4$ gives $f=4$, so $l=2$, $G_R=0$, $b=4$, $z=0$, $m=4$. Formula \eqref{eq:all-Bsingular-3} gives $\delta\le-2$, which precludes an integral pairing. The half offset and \eqref{eq:all-Bsingular-4} give the contradiction.

For $j=1$ we have $f=0,\ z=G_R-b,\ m=8+z$ and $\delta\le-2G_R-2\epsilon\le0$. A strict half offset in the values of $Q$ is possible by the step-two test only when $n=4,l=2$. In that case $H+K_T$ is nef, so $z\ge3l-2n=-2$ and $m\ge6$, contradicting \eqref{eq:all-Bsingular-4}. To prove nefness, it suffices to show that any fixed components have nonnegative adjoint degree. At a general point of every uncontracted curve one can choose a smooth $H$-member through that point by generic immersion and finiteness on the normal model. Restriction of the adjoint to that curve member is the complete canonical system by rationality. On a contracted exceptional curve its numerical degree is zero. This gives nefness.

Thus $q$ is even integral by polarization. The determinant bound forces $G_R=0$. The anti lattice $V$ has rank $12+z$ and determinant $2^{12+z}$ by the two-elementary computation of Section~\ref{sec:all-signedlattice} on the smooth quotient, since $f=0$. In particular $I=V(1/2)$ is integral unimodular. The vectors $r_i$ are now four orthogonal roots of square minus two. Put
$D=\{((x,r_i)_I\bmod 2)_i:x\in I\}\subset\FF_2^4$.
The projected pairing is $(x,y)_I+\sum_i u_i(x)u_i(y)/2$, so $D$ is self-orthogonal. Its orthogonal complement consists precisely of subsets $J$ with $\sum_{i\in J}r_i/2\in V$, by unimodularity of $I$. These subsets have even size since the square in $V$ is $-|J|$. Size two is impossible, since it would give an algebraic anti class of square minus two on $S$, contrary to K3 Riemann-Roch and an invariant ample class. Hence $\dim D^\perp\le1$, contradicting self-orthogonality. This finishes the K3 cases.

\subsection{Abelian covers}\label{sec:all-Bsingular-sub6}
Here $m=4,\ z=8-e$. Indeed $H^2(S_0,\QQ)^-$ identifies by pullback with the anti cohomology on the abelian surface, since translations and inversion act trivially on degree two. The involution has one elliptic eigencurve of each sign on the abelian surface. Thus the anti space, with the pairing scaled by a nonzero rational, is their tensor product of first cohomologies with alternating forms. In particular the fixed lattice is rationally split of rank four, and
\begin{equation}\label{eq:all-Bsingular-5}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \delta\le e+2j-14-2(c+\epsilon).$}
\end{equation}
For $\delta<0$, the determinant argument of Subsection~\ref{sec:all-signedq-sub8} gives
\begin{equation}\label{eq:all-Bsingular-6}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle v_2(d)\ge n\lceil-\delta/4\rceil .$}
\end{equation}
In fact extend a basis of a saturated isotropic plane. The determinant up to sign is the square of the determinant of the two-by-two off-diagonal block, so some isotropic vector $u$ pairs with a fixed lattice vector $x$ at valuation at most $-\lceil-\delta/4\rceil$. For $s\in\ZZ$, $P(2h+Q(x+su))$ is integral by the index test. Since $Q(x+su)=Q(x)+s q(x,u)$, the $n$-th difference gives $d\,q(x,u)^n\in\ZZ$.

If $H$ embeds $T_0$, every inversion label occurs $32/2^j$ times, hence $j\ge4$ by the repetition test of Section~\ref{sec:all-fixedbranch}. At $j=4$, any fixed point would force two fixed nodes with the same label on a common branch line. The sum of the incident labels on the line vanishes, and its valency is at most three, so these are its only two nodes. The inverse image of its normalization in the abelian cover would have components double covering a projective line branched at exactly two points. This is impossible on an abelian surface. Hence $f=0,e=8$ there. At $j=5$ every label occurs just once, whence $e=0,f=16$. Formula \eqref{eq:all-Bsingular-5} gives $\delta\le-8$. By \eqref{eq:all-Bsingular-6} we have $n+g\le5$. This requires $n=4,g=1$. But as in the case of three generators above the adjoint is trivial then, so $z=n=4$, contrary to $z=8$.

\subsubsection*{The free action on the sixteen inversion nodes}
We give the details of $f=0$, also to dispose of the low-degree nonembedded possibilities. On the original abelian surface $A$ choose the origin so one deck generator is inversion. A lift of the sign fixing a point has the form $\tau(P)=L(P)+t$, $t\in F_-[2]$
where $L$ is the linear involution and $F_-$ its negative elliptic eigencurve. Indeed $t\in(1-L)A$ and $2t=0$ by commutation with inversion. Write $E_+$ for the positive eigencurve. Their addition is an isogeny with kernel a graph in their two-torsion. On $A'=A/K$ use the same notation with primes. The image $t'$ is not in $E'_+\cap F'_-$. Otherwise $-\tau$ has fixed points on $A'$, as does $\tau$. The two nonparallel fixed elliptic curves would meet, giving a fixed inversion node. Conversely if $t'$ is outside this intersection, $-\tau$ has no fixed point. Thus the gluing order $s=|E'_+\cap F'_-|$ is one or two. The branch has $2/s$ disjoint elliptic curves, since the solutions of $2y=t'$ on $F'_-$ index $4/s$ fixed curves of $\tau$, exchanged in pairs by inversion.

If $j=4$, then $K\subset A[2]^{L}$ has rank three. For a gluing of order $s_0$ on $A$, lifting the two-torsion points to the product gives $(1-L)A[2]=E_+\cap F_-$ of order $s_0$. In the nonsplit case $|A[2]^L|=16/s_0\le8$. Hence $K$ would contain $F_-[2]$, impossible since $t'\ne0$. Thus $A$ is already a product. The projection of $K$ onto $F_-[2]$ cannot contain $t$, for then $t'\in E'_+$. Consequently $K=E_+[2]\oplus\langle u\rangle$ for some $u\in F_-[2]$, and $A'$ is also split.

Suppose $l\le2$, without assuming that $H$ embeds $T_0$. Hodge index forces $z\le0$, hence $e=8,f=0$. The case $j=5$ is impossible by the label count. The branch embeds and has total degree at most four. Thus $s=2$ and $l=2$ since an embedded elliptic curve has degree at least three. In particular $j\le3$. Combining $\delta\le2j-10<0$ from \eqref{eq:all-Bsingular-5} with \eqref{eq:all-Bsingular-6} gives $n\le v_2(d)=j+1\le4$. To exclude $n=4$, pull $H$ back to $E'_+\times F'_-$. Its two degrees are $4,4v$ with $v\ge1$. The first elliptic curve maps isomorphically onto the branch, and on $\{0\}\times F'_-$ the map factors through the order-four group generated by inversion and translation by $t'$. The polarization has no mixed part by invariance under the sign involution. The total degree to $T_0$ is eight, so $2n-2=H^2=4v$, impossible for $n=4$.

In the remaining case $j=4,\ f=0,\ e=8$, the abelian surface $A'$ is split and $H$ embeds $T_0$. The eight exchanged pairs have distinct labels, each of order two. The simultaneous degeneration in Section~\ref{sec:all-coverA} gives four independent vanishing differences $a_i$ with $\sum_i a_i\in\Lambda$. The primitive generators in the present orientation are again $2a_i$ by the table above. This contradicts Lemma~\ref{geo:joint}.

\section{Orientation A in visible degree two or four over a smooth model}\label{sec:all-fixedlow}

We exclude orientation $A$ with trivial covering and branch degree at most four.

\begin{proposition}\label{prop:signed-trivial-low}
Suppose $1\le l\le2$, $T_0$ is smooth, all singularities of $S_0$ are fixed nodes and the covering group $M/(M\cap\Lambda)$ is trivial. Then orientation $A$ is impossible.
\end{proposition}
\begin{proof}
The integral comparison in Section~\ref{sec:all-fixedbranch} gives $M\subseteq\Lambda\subseteq\Gamma$ and $J|_\Lambda=\lambda$. The alternating form induced by $J\bmod 2$ on $\Gamma/M$ is nondegenerate of dimension $2l-2$ by the endpoint calculation of Section~\ref{sec:all-signedlattice}. Its restriction to $\Lambda/M$ is nonzero since $\lambda$ is primitive. Hence
\displaybox{l=2,\qquad \Lambda/M=\Gamma/M,\qquad \Lambda=\Gamma,\qquad v_2(d)=g=n-1.}
Each exceptional curve on the resolution of $S_0$ is invariant, so $V_0=V$. Let $T\to T_0$ be the blowup of the branch nodes and write $z=K_T^2$, $z_0=K_{T_0}^2$. By the index theorem, $z\le z_0\le4/(2n-2)<1$.

Lemma~\ref{lem:signed-projection} gives a lattice $V\subseteq D\subseteq V^\vee$ in $H_{\rm fix}$ with $[V^\vee:D]\le2$. Let $b\le4$ be the number of branch components, all of positive degree on $T_0$. Since $z\le z_0\le0$ by index, their total genus $G=z+b$ is at most $b$. The length $a=12-G-b$ is therefore at least four. This is impossible by the interpolation argument of Section~\ref{sec:all-signedlattice}. A strict quarter shift forces $v_2(d)\ge n$. If $G>0$, the unimodular summand supplies independent odd shifts and a codimension-at-most-one isotropic subgroup is impossible. If $G=0$, $V$ is twice an odd unimodular lattice of rank at least eight and at most eleven (the even possibility fails by signature). Its diagonal argument gives the same contradiction. This excludes orientation $A$ in both low degrees without any further hypothesis on the special weights.
\end{proof}

\section{Smooth signed quotient with a positive-genus branch component}\label{sec:all-signedpositive}

We exclude the smooth case of orientation $A$ when a branch component has positive genus.

Continue Section~\ref{sec:all-signedlattice} with $H$ very ample on smooth $T$, $g\ge1,l\ge2$, and a very general period. Thus the Picard lattice of $S$ is the invariant lattice, as the full anti-part gives the period space by the incidence argument of Section~\ref{sec:all-signed}. In particular the only negative curves on $T$ are the rational branch components, of self-intersection minus four, and curves of the first kind. Indeed any other negative curve has nonnegative anticanonical degree by the branch formula. The only other possibility by adjunction is a rational curve of square minus two disjoint from the branch. It would split into two exchanged negative curves upstairs, giving a nonzero anti algebraic class.

We treat orientation $A$. All high components are rational by Section~\ref{sec:all-signedlattice}. If there are two or more positive-genus components, they are two elliptic fibres, with no other branch, by the same section. Both are low with degrees at least three, so $v_2(d)<n$. If both degrees are even, the tests there require $a\le2$, whereas $a=8$. An odd degree gives the full dual, providing a nonintegral half shift and both integer parities, again impossible.

Write $B=B_0+R$, where $B_0$ has genus $G\ge1$ and $R$ is the sum of $k$ rational components $R_i$. No component of $R$ means $-K_T$ is nef with square $G-1$, and for positive square it is ample by the negative-curve statement. This is the del Pezzo case of Section~\ref{sec:all-signed}. For square zero the single component is elliptic, $a=10$ and $v_2(d)=g<n$, contrary to the same tests. Hence suppose $k>0$.

\subsection{Arithmetic reduction}
The adjoint class $M=K_T+B_0=-K_T-R$, $2M=B_0-R$
is effective, with its sections restricting isomorphically to the canonical system of $B_0$ by rationality of $T$. In particular $HM>0$, as the class intersects every $R_i$ twice. Write $p$ for the total high degree and $r_l$ for the number of low rational components. Since $l=HM+HR$, the formula of Section~\ref{sec:all-signedlattice} gives
$v_2(d)=n-l+p+r_l+\epsilon<n$.
For $\epsilon=0$ use $HR-p\ge r_l$, and for $\epsilon=1$ all $k$ rational degrees are at least two.

If some branch degree is odd, or there is any high component, the fixed lattice contains $V^*$ with ordinary cup form. This forces $a=0$. Indeed a nonintegral square gives a quarter shift forcing $v_2(d)\ge n$ by interpolation. Otherwise any nonzero even discriminant form of this two-elementary lattice supplies an odd integral square, hence a half shift. The unimodular part of rank $2G>0$ supplies both integer parities independently, again forcing $v_2(d)\ge n$.

If all degrees are even and all components low, the permitted subgroup of the discriminant form is totally isotropic and has codimension at most one by Section~\ref{sec:all-signedlattice}. Thus $a\le2$.

When $a=0$, or when $a=2$ with the isotropic subgroup just found, $V$ has an even unimodular overlattice. Its signature gives $8\mid z$. When $a=1$, glue $V$ to a rank-one lattice of square 2 or minus 2, taking the opposite of the discriminant form of order two. The signature of the resulting even unimodular lattice gives $z\equiv\pm1\pmod8$. Since $z=G-k-1$ and $a=11-G-k$, we have $G=11-a-k$ and $z=10-a-2k$. For each $a=0,1,2$ the indicated congruence and $1\le k\le10-a$ give
\displaybox{\begin{array}{c|l}
a&(G,k)\\\hline
0&(10,1),(6,5),(2,9)\\
1&(9,1),(6,4),(5,5),(2,8),(1,9)\\
2&(5,4),(1,8).
\end{array}}
The last two rows have all branch degrees even and no high components.

\subsection{The decomposition of \texorpdfstring{$M$}{M}}
For $G>1$, $B_0$ is nef of positive square. Consider all curves $J$ of the first kind disjoint from $B_0$. They are pairwise disjoint by negative definiteness in $B_0^\perp$, and each meets two \emph{different} rational components of the branch transversely. If $JR_i=2$, then $(2J+R_i)^2=0$ in $B_0^\perp$, a contradiction. Form the graph with vertices $R_i$ and edges $J$. It is a disjoint union of paths, possibly with isolated vertices. Indeed, after taking the Schur complement of the minus-one diagonal on the curves $J$, the negative of the intersection matrix becomes $4I-D-A$, where $D$ is the degree diagonal and $A$ the adjacency matrix including multiplicities. Positive definiteness rules out cycles by testing the all-ones vector on a cycle. A trivalent vertex is impossible since the star with three leaves already gives a singular matrix (take weight three at its centre and one on the leaves).

Every $J$ is fixed in $M$ since $MJ=-1$. Put $M'=M-\sum J$. Then $M'J=0$ for each edge and $M'R_i=2-\deg(i)\ge0$. A further curve of the first kind with negative intersection would be forced in every member and would meet $B_0$, contrary to the free canonical restriction. Every curve of nonnegative square pairs nonnegatively by effectivity. Hence $M'$ is nef. If there are $c$ paths, then $(M')^2=G-1-c$, $-K_T M'=G-1+c$.
Thus $-K_TM'\ge2$ and $|M'|$ is free by Lemma~\ref{lem:signed-free}. A general member is smooth and transverse to the branch. It is either connected when big, or consists of disjoint rational ruling fibres. Every component meets the branch, since in the latter case each has anticanonical degree two. Its arithmetic genus is $1-c$, so it has at least $c$ components. The fixed curves $J$ are disjoint also from this moving part. Consequently a general $M$ is reduced with smooth disjoint components, all lifting connectedly, and $HM\ge k$.

For $G=1$ and $k=8,9$ the same conclusion holds with $M$ consisting of $k$ disjoint curves $J$. In fact the unique section of $M$ restricts to a nonzero constant under $\cO_{B_0}(M)\simeq\omega_{B_0}$. Thus $2M+R$ and $B_0$ are disjoint and linearly equivalent, giving a genus-one pencil with connected fibres since it contains a smooth connected member. The fibre $2M+R$ is reducible, so all components are negative and consist of the rational branch curves and curves of the first kind. Two curves of the first kind meeting in this fibre would meet once and have sum proportional to a fibre by semidefiniteness, impossible by their anticanonical degree. Each meets two distinct vertices, since a return to the same vertex would saturate the kernel on just those two components, contradicting connectedness. The same graph calculation gives the semidefinite singular matrix $4I-D-A$. A vertex of valency three or more would force exactly the three-leaf star by the kernel argument, impossible for at least eight vertices. A path is positive definite, so the graph is a cycle. The positive fibre multiplicities are then proportional to one on every $R_i$ and two on every $J$. The common factor is odd, and cannot exceed one. A multiple fibre of order at least three implies $\alpha\le1/3$ in the relatively minimal formula $K\equiv-\alpha f$, whereas pushing forward $-2K_T=B_0+R$ gives $\alpha\ge1/2$. This proves the claim.

\subsection{The half-sum for even branch degrees}
Assume all degrees are even and $k\ge4$. Thus $z\le1$ and $k\ge G-2$. Put
$F=H-M=H+K_T+R$.
One has $FR_i=h_i-2\ge0$, and $FB_0=h_0-2G+2>0$ by $h_0=HR+2HM$, $HR\ge2k$ and $G\le k+2$. For every curve $J$ of the first kind, $MJ\le1$, so $FJ\ge0$. Also $F^2=(H+K_T)^2+2HR>0$, $-K_T F=l-(G-1+k)\ge HM-1\ge3$.
Here $H+K_T$ is generated by restricting to smooth hyperplane curves through each point, which have positive genus. Also $FH=2g-2+HR>0$. Thus $F$ lies in the positive cone and is nef by the description of negative curves.

Choose a general $M$ as above. The sections of $F$ restrict onto all the sections of its restriction to $R$ since $H^1(H+K_T)=0$. Prescribe a generic section on each low rational component and the square of a generic section of half the degree on each high rational component, including nonzero constants in degree zero. Their zero sets avoid the chosen $M$. A general lift gives a smooth connected curve. Off $R$ this follows from Bertini by adding the equation of $R$ times sections of the generated adjoint system. The same argument gives simple intersections with $B_0$ and $M$, disjoint from their mutual intersections. At the prescribed contacts the normal derivative varies freely by the same additions. Connectedness follows from nefness and bigness by the index theorem. The normalized preimage of $F$ is connected because its intersections with $B_0$ are simple and nonempty.

The crossings of $F$ and $M$ give exchanged pairs of nodes. There are also ordinary nodes over the high double contacts, with sign-reversed branches. In a smoothing use boundary orientations on the cut lift of $F$. The sum of the high contact circles plus half the sum of the crossing differences belongs to $\Lambda$. By the boundary relation the half-sum of crossing differences equals the sum of one oriented neck from each exchanged pair. Its endpoint class is the set of branch points on the $F$ side, including the two nearby points of each smoothed contact. Indeed pair it modulo two with the lift difference of a path between any two branch points. Each passage of the projected path across the cut contributes once, so the pairing records whether the path joins opposite sides. These pair tests determine the class modulo the full set by nondegeneracy of the endpoint pairing. Adding each contact circle toggles its pair of endpoints, leaving just the simple branch points on $F$. They lie on low components, in even number on each, since $M$ has even intersection with each of them. This proves the inclusion. The primitive moving vectors are the crossing differences and twice the contact circles. They are independent, since the only boundary relations are invariant. There is at least one crossing, since $F+M$ is ample and connected and $M\ne0$. The local smoothing branches are distinguished by very ampleness. The inclusion contradicts Section~\ref{sec:all-torus}.

\subsection{A unimodular invariant lattice and possibly odd degrees}
Suppose $a=0$, $k\ge4$. This treats $(6,5),(2,9)$ without imposing any parity. For both pairs the graph of rational branch curves is a single path. In the second case the square of $M'$ forces this. In the first case, if $M'$ is big its general member is smooth connected and $1-c\ge0$. If $(M')^2=0$, then $c=5$ and $M'$ is a multiple of five ruling fibres by its anticanonical degree. This contradicts the intersection two with a rational branch component.

Now the classes of the $k$ rational branch curves and the $k-1$ joining curves $J$ span the entire orthogonal complement of $B_0$ numerically by negative definiteness and $\rk\Pic T=10-z=2k$. For a class $Y$ set $h_i=Y R_i$, $v_j=Y J_j$, indexing along the chain. The intersection form in these coordinates is
\displaybox{Y^2=\frac{(YB_0)^2}{4G-4}-\frac14\sum_i h_i^2
           -4 u^{\mathsf t} A_{k-1}^{-1}u,\qquad
 u_j=v_j+\frac{h_j+h_{j+1}}4,}
where $A_{k-1}$ is the positive Cartan matrix of the ordinary path. This follows by eliminating the vertices of square minus four. In particular no curve $Y$ of the first kind meets $B_0$ twice. Such a curve would have all $h_i=0$, $v_j\ge0$, and the last term would either vanish or have absolute value at least $4(k-1)/k$, incompatible with square minus one. Also $HB_0>4G-4$ and $l-2(G-1)\ge3$. For $(2,9)$ use $HB_0=HR+2HM$. For $(6,5)$ the inequalities $u_j\ge3/2$ and $\sum_{i,j}(A_4^{-1})_{ij}=10$ give $(HB_0)^2>20\cdot90>42^2$.

The system $|B_0|$ has no base point since the restriction to $B_0$ is complete of degree $4G-4$. A general member $D$ is smooth connected, disjoint from $R$ and transverse to $B_0$. Put $N=H-B_0$. It has nonnegative intersection with every negative curve by the preceding paragraph, and anticanonical degree at least three. The rational surface argument of Section~\ref{sec:all-grid} gives nefness and base-point-freeness. A general member is either smooth connected or a union of disjoint rational fibres. All lifts of the pieces are connected by their simple branch intersections. As $D$ meets just the low branch component and in even degree, the half-sum of all crossing differences belongs to $\Lambda$ by the endpoint calculation. This contradicts Section~\ref{sec:all-torus}.

\subsection{The one rational component}
For $(G,k)=(10,1)$, $T$ is $\FF_4$ with the negative section $J$ as rational branch. Write $H=uJ+vf$, so $u\ge2$ by positive genus. A general $D$ in $|J+4f|$ is smooth, disjoint from $J$ and has twelve simple intersections with the genus-ten branch. The residual system is generated, since $v-4u>0$, with positive square and simple intersections. Thus the same half-sum applies irrespective of the degree or type of $J$.

For $(G,k)=(9,1)$ the rational surface has Picard rank three and a single curve of square minus four. It is the blowup of $\FF_3$ at a point on its negative section or of $\FF_4$ at a point off that section. Indeed the other minimal alternatives are the plane with two blowups or a different ruled surface with one blowup. On a ruled surface the strict transform of any horizontal irreducible curve other than the negative section, of fibre degree $u$, has initial square at least $e u^2$ and loses at most $u^2$. On the quadric its two degrees bound the multiplicity. This also proves that the only other negative curves in our two alternatives are the exceptional curve and the strict transform of its fibre. Write $H$ in the total-transform coordinates as $uJ+vf-mE$. Then $u>m\ge1$, and the even rational branch degree gives $v\ge eu+2$. Hence $l=2v-(e-2)u-m\ge 7$. Use two general ruling fibres as $D$. Their total intersection with each of the two branch components is even. The residual $H-2f$ is nonnegative on all negative curves and has anticanonical degree at least three, so again Section~\ref{sec:all-grid} gives the required free residual. If it is a multiple of ruling fibres, each such fibre still lifts connectedly. This finishes the smooth, very ample case with at least one branch component of positive genus.

\section{Smooth signed quotient with rational branch components}\label{sec:all-signedrational}

In this section, we exclude the odd unimodular case by evaluating the Riemann--Roch polynomial on three coordinates of the dual lattice. We show that the even case reduces to the configuration of rational curves in Section~\ref{sec:all-grid}.

\begin{lemma}\label{lem:signed-three-offsets}
Assume $m=r-2\ge3$, $V=J(2)$ for an odd unimodular lattice $J$ of signature $(2,m-2)$, and $V^\vee\subseteq H_{\rm fix}$ with ordinary intersection form. Then $v_2(d)\ge2n$.
\end{lemma}
\begin{proof}
By the classification of indefinite unimodular lattices, $J\simeq\langle1\rangle^{\oplus2}\oplus\langle-1\rangle^{\oplus(m-2)}$. If $e_1,e_2,e_3$ are the first three basis vectors, then $x=\frac12\sum_{i=1}^3x_ie_i\in V^\vee$ for all $x_i\in\ZZ$, and $q(x)/2=(x_1^2+x_2^2-x_3^2)/4$.
In $\ZZ/8\ZZ$ the set $D=\{0,1,4\}$ of squares satisfies $D+D-D=\ZZ/8\ZZ$. The shifts therefore fill $\tfrac14\ZZ/2\ZZ$. Hence $P_X(2h+\tfrac14\ZZ)\subseteq\ZZ$ by the progressions of Section~\ref{sec:all-ineq}. Since $[s^n]P_X(s)=d/n!$, we get
\[
 \frac{d}{4^n}=\sum_{i=0}^n(-1)^{n-i}\binom ni P_X(2h+i/4)\in\ZZ .
\]
\end{proof}

Assume $g\ge1$, $l\ge2$, $H$ very ample on the smooth quotient and all $b$ branch components rational. In orientation $A$ we have $V=J(2)$ with $J$ unimodular of rank $m=12-b=r-2\ge3$. If $J$ is odd, there are two cases.
\begin{enumerate}
\item If some degree is odd or a high component occurs, Section~\ref{sec:all-signedlattice} gives $V^\vee\subseteq H_{\rm fix}$. A low degree is at least three, so $v_2(d)=n-l-1+p+b_l\le n+l-3<2n$,
contrary to Lemma~\ref{lem:signed-three-offsets}.
\item If every degree is even and all components are low, the isotropy and parity tests of Section~\ref{sec:all-signedlattice} give $m=a\le2$, again impossible.
\end{enumerate}
Thus $J$ is even, $m\equiv4\bmod8$ by signature and $m=4$ since $b>0$. We obtain $V=U(2)\oplus U(2)$. The smooth grid argument of Sections~\ref{sec:all-grid}--\ref{sec:all-contracted} applies because the half-sum at its simultaneous nodes belongs to $M\subseteq\Lambda$ in orientation $A$ as well.

\section{Orientation A with ordinary nodes of the branch}\label{sec:all-fixednodes}

We extend the preceding exclusions to a nodal branch, reducing the last case to eight rational curves on the smooth quotient.

Assume $n\ge4$, $T_0$ smooth and the branch at worst nodal. Let $S\to S_0$ be the K3 resolution, $\pi\colon T\to T_0$ the blowup of the nodes, $K_0=K_{T_0}$ and $z_0=K_0^2$. We omit $\pi^*$ on divisor classes from $T_0$. $T$ is the quotient of $S$, with smooth branch $B$ the disjoint union of the strict transforms. We use $H$ for the pulled-back hyperplane class, $z=K_T^2$, $l=-K_TH$, $g=n+1-l$, and retain the notation of Section~\ref{sec:all-signedlattice}. Thus $H$ is big and nef and the only $H$-null curves are the disjoint exceptional curves of $\pi$, each meeting the branch transversely twice. They lift to individually invariant curves. Use orientation $A$, with transposition weight two. This includes the smooth case. For $l\le2$ use Section~\ref{sec:all-fixedlow}. Hereafter $l\ge3$.

\subsection{The linear system and lattices}
Since $l\ge3$, $H$ embeds $T_0$ by the normal generation argument in Section~\ref{sec:all-fixedbranch}.

The ordinary branch tangencies are at smooth points of the branch image and the general transposition tangency avoids this image. When $g>0$, all the generic divisorial members on $S_0$ are integral. For the surface tangency this follows from the intersection argument of Section~\ref{sec:all-fixedbranch}, which excludes separation at the downstairs node. The remaining simple branch points keep the normalized lift connected. At a branch tangency or a section through a node the remaining branch keeps the normalized double cover connected. For $g=0$ a transposition tangency can be reducible, but both components are individually invariant as detailed below. Hence in both cases the degree-two anti period space is all of $V$ by the incidence calculation of Section~\ref{sec:all-signed}. The exceptional divisors over generic point hyperplanes are invariant, as are all the vertical corrections in the reducible case. Thus one can again assume the anti part has no algebraic class and take a very general pair in the moduli of involutions. In particular the only negative curves on $T$ are the rational branch curves and curves of the first kind.

Assume at each branch node the moving vector in $\Lambda\subset\Gamma$ is $2\delta$, where $\delta$ is the ordinary core circle, and the weight is two. This is the local hypothesis of this section. Equivalently the actual moving lattice is generated by twice the circle, in view of the thickness-two twist on the ambient Jacobian. Ordinary branch arcs have weights one or four. As before declare rational lines low. Set $b_l,p,\epsilon$ as in Section~\ref{sec:all-signedlattice}. Its lattice identities and interpolation tests for orientation $A$ give
\displaybox{\begin{aligned}
  M_{\rm dif}&=(1-\tau)H_1(C,\ZZ)\subseteq \Lambda\subseteq\Gamma,\qquad
  v_2(d)=n-l-1+p+b_l+\epsilon,\\
  m&=12+z,\qquad a=12-z-2b,\qquad V_0=V.
 \end{aligned}}
Here we write $M_{\rm dif}$ to avoid confusion with the adjoint divisor below. The full vanishing homology on $S$ includes $\delta$ at a branch node. Taking differences there gives $2\delta$ and nothing survives in the endpoint model. The low arcs on each smooth branch component connect all its marked points. The map to the pencil is a connected cover of a line, generic ramification being simple at smooth tangencies alone. The fixed lattice contains the projection of all even-degree classes, since there is no anti exceptional class. If some high component occurs or some branch degree is odd it contains all of $V^*$. Write $J_{\ZZ}=H_1(C,\ZZ)$ and $\alpha=1-\tau\colon J_{\ZZ}\to\Lambda$. The map on dual coefficients $\alpha^*\colon\Lambda^\vee\to J_{\ZZ}^\vee$ doubles the rational anti-invariant class. Indeed $\alpha|_\Lambda=2$ and $\alpha|_{J_{\ZZ}^+}=0$. At a node of thickness two,
\[
 \alpha^*(T_i^{-\mathsf t}-1)\Lambda^\vee
  =(T_i^{-\mathsf t}-1)\alpha^*(\Lambda^\vee)
  \subseteq(T_i^{-\mathsf t}-1)J_{\ZZ}^\vee,
\]
so the induced cohomology class is integrally parabolic. The Leray description is unchanged, since the fibre contains the exceptional rational bridge and the invariant cycles are the annihilator of the core circle. The only change to the conductor count is that the weight-two total $6n+12-5l-z$ includes one entry per branch node. This follows by subtracting the degree of the smooth branch tangencies $4l+2z$ from the full conductor. In the formula for the moving subgroup in the finite kernel the extra generator is $\delta$, exactly its contribution to $M_{\rm dif}/2$. Thus in the presence of high components the determinant remains $2^{-a-4G_h}$. The integral lift modulo a full fibre in Section~\ref{sec:all-signedlattice} still applies, because every inserted bridge is invariant and the exceptional sections at the pencil base points remain sections. These observations apply equally to $g=0$, where the two homologous circles at ordinary surface tangencies give twice one circle, with weight two. The impossibility of positive-genus high components follows exactly as in Section~\ref{sec:all-signedlattice}. In the exceptional two-elliptic case described there the two branch degrees both equal $l$, which is at least three, so the same computation applies.

\subsection{Restrictions at the branch nodes}
For a node of the branch, let $\delta$ have endpoints on the two components meeting there on $T_0$, allowing a single component twice. Since the actual moving image is $2\delta$ and the monodromy is a thickness-two twist, $\delta$ pairs oddly with some element of $\Lambda$. In the even-subset model the marked pair must therefore meet a low component of degree at least two. A self-node on this component is impossible. The pair would itself be an even subset of that component, giving $\delta\in\Lambda$ and contradicting primitivity of $2\delta$. Thus every contracted curve meets two distinct components, of which at least one is low of degree at least two.

In fact no low component has degree two. Its two marked points form the entire pair on that component. The corresponding ordinary weight-one vanishing circle pairs evenly with $\Lambda$ by the mod-two intersection of endpoint supports, contrary to the saturated weight-one image.

\subsection{The local half-sum after contraction}
Consider the constructions of Section~\ref{sec:all-signedpositive} as configurations on $T$. If an exceptional curve of $\pi$ occurs exactly once as a component, meets the residual curve transversely at one point off $B$ and meets no other component, then after contraction there is an ordinary section through the corresponding branch node. Its smoothing parameter on the K3 is the square of a local transverse parameter. In the central curve on the smooth K3 the lifted rational curve is a bridge joining two ordinary necks exchanged by the involution. The two oriented circles at its ends are opposites, so the pair difference is twice the corresponding core, precisely the assumed moving generator. Thus this pair can be used without change in the local half-sum. In particular one may compute the endpoints on either side of a cut \emph{before} contraction. The branch endpoints on the bridge are the two marked points converging to the node, by transverse intersection of the section with the two branch germs. Indeed resolving $xy=t^2$ gives two charts with $t=xv$ and $t=yw$, so the two necks have simultaneous first-order smoothings. The proper transforms and the bridge meet transversely at these two points.

If all exceptional curves either occur in this way or are disjoint from the member, and all other singularities are ordinary transverse crossings away from $B$ or simple contacts at smooth high branch points, the local saturation argument applies. The moving axes are independent since all normalized pieces lift connectedly and the relations among the oriented necks are invariant. The reduced local discriminant germs have distinct tangent hyperplanes given by evaluation at distinct points on the embedded $T_0$. This includes the linear hyperplanes through the nodes, even though the smoothing parameters upstairs at them have order two. In all applications a nonempty sum of chosen primitive axes divided by two, belonging to $\Lambda$ by the endpoint calculation, contradicts Section~\ref{sec:all-torus}.

\subsection{A positive-genus branch}
For two elliptic components the preceding arithmetic argument applies. If both are low, $v_2(d)<n$ by $l\ge3$, contradicting $a=8$. In the remaining case take $B=B_0+R$, where $G=g(B_0)>0$ and $R$ is the sum of $k$ rational components. If $k=0$, there are no contractions by the self-node exclusion. This is the smooth case of Section~\ref{sec:all-signedlattice} and Section~\ref{sec:all-signedpositive}.

Take $k>0$. Use $M=K_T+B_0=-K_T-R$, $2M=B_0-R$.
This class is effective as before and $l=HM+HR$. The inequality $v_2(d)<n$ of Section~\ref{sec:all-signedpositive} still holds unless $HM=0$, all low rational degrees equal one and $\epsilon=0$. Indeed the exceptional alternative $\epsilon=1,k=1,h_1=2,HM=0$ would have $l=2$. The equality case is impossible. The class $M$ meets each rational component twice, hence is nonzero. When $HM=0$ an effective representative consists of contracted exceptional curves. For every component $J$ of this representative, $MJ<0$ by disjointness. Since $MJ=-1+B_0J$, this forces $B_0J=0$. Its two branch intersections therefore lie on rational components, all high or low of degree one in the equality case. This contradicts the node restriction above.

Consequently the same table of $(G,k)$ and the same parity conclusions as in Section~\ref{sec:all-signedpositive} hold. The path and cycle calculations for decomposing $M$ were independent of $H$. We use them below. If $k\ge4$, the genus-zero quotient case $g=0$ is impossible. Indeed on a scroll at most four branch components can be horizontal. For the alternatives requiring all even degrees this already contradicts the count, because a vertical component has degree one. For $(G,k)=(6,5),(2,9)$, on $\FF_e$ with $e\le4$ the component of genus $G$ has class $vJ+uf$, where $J$ is the negative section, $2\le v\le4$ and
$G\le(v-1)(u-1-ev/2)$.
There are at most $4-v$ other horizontal components and at most $2e+4-u$ vertical ones. For $(6,5)$, the lower bounds on $u$ for $v=2,3,4$ are respectively $7+e,4+3e/2,3+2e$, contradicting the needed count. For $(2,9)$ the same bounds with genus two again give too few components. On the Veronese plane a positive-genus component has degree at least three and the total plane degree is six.

\subsubsection*{The even-degree rows with at least four rational components}
Assume $g\ge1$, $k\ge4$, and all branch degrees even. Take a general member $M$ with the decomposition already proved in Section~\ref{sec:all-signedpositive}. Put $F=H-M=H+K_T+R$. Thus $FR_i=h_i-2\ge0$ and
$FB_0=HR+2HM-(2G-2)>0$.
Indeed $HR\ge2k$ and $HM>0$ for $G>1$ because the positive-dimensional system cannot be supported on the disjoint exceptional curves. The only pair in the table requiring a stronger bound is $(6,4)$, where all components are low and the even degrees are at least four. If $f$ is the number of nodes, then $f=z_0-z\le9-z$. Consequently
\displaybox{F^2=(H+K_0)^2-f+2HR\ge 4k+z-9=3k+G-10>0.} Here $H+K_0$ is generated on the embedded surface $T_0$ by restriction to smooth positive-genus hyperplane sections through each point. For any curve $J$ of the first kind, $MJ=-1+B_0J\le1$, and equality requires $HJ\ge1$ since a contracted self-node is impossible. Thus $F$ is nef by the description of the negative curves and the positive cone, using $FH=2g-2+HR>0$.

As in Section~\ref{sec:all-signedpositive}, choose independent generic simple zeros on low rational components and double zeros on high ones, avoiding all incidences with the other chosen curves. The sections of $F$ restrict surjectively to $R$ by $H^1(H+K_T)=0$. The variations of a lift include the equations of $R$ and of all exceptional curves of $\pi$ times pullbacks from $|H+K_0|$. The usual Bertini and normal derivative arguments thus apply outside those exceptional curves. On a contracted joining edge the restriction has degree one, with nonzero values at the two marked points, so it cuts one simple point off $B$. On a contracted curve $J$ joining $B_0$ to $R$ it has degree zero and nonzero value at the rational endpoint. These exhaust the contracted curves by the self-node exclusion. In the first case the curve is a fixed summand of $M$ and misses the other summands. In the second case $MJ=0$ and the general $M$ misses $J$ as well. Thus the general lift is smooth and transverse as required outside the prescribed contacts. It is connected by nefness and bigness. Its lift after normalizing contacts is connected by the remaining simple intersections with $B_0$.

Use the $F$ side of the boundary calculation. There are even numbers of remaining simple points on every low branch component and every high intersection is a double contact. The half-sum argument therefore applies. If $M$ consists entirely of contracted edges the sum is still nonempty, since the corresponding nodes give the prescribed twice-circle generators.

\subsubsection*{Possibly odd degrees in the unimodular rows}
For $a=0$ and $k\ge4$ the two pairs are $(6,5),(2,9)$. Use $D\in|B_0|$ general as in Section~\ref{sec:all-signedpositive}. There are no curves of the first kind meeting $B_0$ twice, by the same intersection calculation. Of the curves of the first kind meeting $B_0$ once, at most one can meet any given $R_i$, and the only indices are 2 and $k-1$. Indeed each has intersection vector in the formula of that section with $YB_0=1,h_i=1$ and other rational-branch entries zero. A nonzero joining-edge entry would make the square too negative. Substituting the two possible path lengths, using
$(A_{k-1}^{-1})_{uv}=\min(u,v)-uv/k$, gives exactly those two indices. The vector determines the class, and a negative class has at most one irreducible representative.

For $(6,5)$ there exists at least one of these curves. Otherwise the morphism defined by $M'$ has exactly seven independent exceptional classes (the four edges and the three interior vertices). The complete generated system of dimension five and square four is birational onto a surface of minimal degree, with normal image of Picard rank at most two. Thus it must contract at least eight independent classes from rank ten. Equivalently use that the only singular possible image is a rational normal cone, which is $\QQ$-factorial. Pair $H$ with such a curve in the displayed intersection formula of Section~\ref{sec:all-signedpositive}. Since the vector $u$ for $H$ has coordinates at least $1/2$, the two consecutive rows of the inverse Cartan matrix contribute at least $(2+3)/2$, and
$HB_0/20\ge1/4+5/2$.
For $(2,9)$ use $HB_0=HR+2HM\ge11$.

Let $J$ be the sum of the contracted curves meeting $B_0$ once. Put $N=H-B_0-J$. It is nonnegative on all rational branch components by the count of at most one removed curve per vertex. The mutual pairing of the two possible mixed classes is $1/(4G-4)-9/(4k)$ by the inverse Cartan formula, since their two nonzero pairs of $u$-coordinates are $(1/4,1/4)$ at opposite ends of the path. This is $-2/5$ for $(6,5)$, so at most one position can occur. It is zero for $(2,9)$. Thus $N$ is nonnegative also on all curves of the first kind, since these mixed curves are disjoint from the joining edges. Finally $-KN=l-2(G-1)-\#J\ge3$ by the bounds just proved. The freeness criterion in Section~\ref{sec:all-grid} applies. For a component $J_i$ of $J$ we have $DJ_i=1$, $NJ_i=0$. The general member of $|N|$ is smooth connected or a union of disjoint rational fibres. Each piece lifts connectedly since it meets $B$ transversely in positive degree. Both moving systems miss all contracted joining edges. Thus for general members $D,N$ the only contracted components of $D+N+J$ are precisely the bridges $J_i$. Count boundary circles on the $D$ side including those at the bridges. The only simple branch points on $D$ are on $B_0$, in even number. This gives the contradiction.

\subsubsection*{A single rational component}
For $(10,1)$ there is no exceptional curve on $\FF_4$, so the argument of Section~\ref{sec:all-signedpositive} applies for positive quotient genus, and that of Section~\ref{sec:all-signedlattice} in genus zero. For $(9,1)$, use the same two general ruling fibres as in Section~\ref{sec:all-signedpositive}. The two exceptional curves of the first kind are vertical and meet each other, so at most one can have degree zero. In the notation there one has $u\ge1,0\le m\le u,v\ge eu+2$, whence $l\ge(e+1)u+4\ge8$. The residual is still nonnegative on every negative curve, of anticanonical degree at least three. Its general member misses any contracted curve by freeness and degree zero. The same half-sum works in all genera.

\subsection{All branch components rational}
Again $m=12-b=r-2\ge3$ and $V=J(2)$ with $J$ unimodular. The odd case is excluded exactly as in Section~\ref{sec:all-signedrational}. Indeed even for $g=0$ the bound $p+b_l\le2l-2$ gives $v_2(d)\le n+l-3<2n$ if an odd degree or a high component occurs, since $l\le n+1$. With all degrees even and all components low, one degree is at least four, so $v_2(d)=n-l+b<n$. The even case $V=U(2)\oplus U(2)$ remains for Section~\ref{sec:all-contracted}.

\section{\texorpdfstring{The remaining smooth orientation $B$ and the rational grid}{The remaining smooth orientation B and the rational grid}}\label{sec:all-grid}

We treat the rank-four anti-invariant lattice by constructing a reducible hyperplane section on the blowup of a quadric.

Assume the rank-four alternative in Section~\ref{sec:all-signedlattice}, with $H$ very ample and $V\simeq U(2)\oplus U(2)$. Here the branch $B$ on $T$ consists of eight disjoint rational curves, all of square minus four, and $B\sim-2K_T$.

\subsection{The grid}
A product of two elliptic curves modulo simultaneous inversion, with covering involution induced by inversion of just one factor, gives exactly the smooth K3 double cover of the blowup of the 16-point grid on $\PP^1\times\PP^1$. Its $V$ has rank four and determinant 16 by Section~\ref{sec:all-signedlattice}. Let $\pi:S\to T$ be the double cover. Write $B_1,\ldots,B_8$ for the strict transforms of the eight rulings, ordered by the two factors, and let $B^{(1)}=\sum_{i=1}^4B_i$, $B^{(2)}=\sum_{i=5}^8B_i$. Then $(B^{(1)}-B^{(2)})/4$ is integral since the exceptional coefficients cancel. From $-2K_T=B^{(1)}+B^{(2)}$ we obtain $-K_T\equiv B^{(1)}\pmod2$. Every class $x$ pairing evenly with each branch component therefore has $x^2\equiv xK_T\equiv0\pmod2$. The dual of the invariant lattice consists of $\pi^*x/2$ for exactly these integral $x$, by testing against the pullback lattice and the ramification curves. Its elements have integral square $x^2/2$. The discriminant form is therefore even on the invariant lattice and on $V$ by unimodularity. Thus its invariant two-elementary lattice has signature $(1,17)$, length four, parity zero. By Nikulin's classification and the irreducibility of the corresponding moduli space, see \cite[Theorem~1.1]{Ma12}, the very general pair of this type is such a grid pair. Indeed the two independent elliptic moduli have countable fibres. There are countably many configurations of sixteen exceptional curves on the rational quotient, and contracting one such configuration recovers the two four-point sets. The moduli dimension is also two. The grid construction is algebraic, so its image contains a dense open. The period comparison of Section~\ref{sec:all-signedproof} applies since $V_0=V$ has rank four. We may in particular assume generic cross ratios of the two four-point sets.

\subsection{Linear system on the grid}
Let $\{x_1,\ldots,x_4\}$ and $\{y_1,\ldots,y_4\}$ be the two sets of branch values on $\PP^1$. Write $F_1,F_2$ for the pullbacks of the classes of $\{x\}\times\PP^1$ and $\PP^1\times\{y\}$ and $F_{ij}$ for the exceptional curve above $(x_i,y_j)$. We use the convention $(a,b\mid m)=bF_1+aF_2-\sum_{i,j}m_{ij}F_{ij}$. In this notation an ample integral $H$ satisfies
\displaybox{m_{ij}\ge1,\qquad \sum_jm_{ij}\le a-1,\qquad
 \sum_im_{ij}\le b-1.}
For a $4\times4$ permutation matrix $P$ let $R_P=(1,1\mid P)$ be the root of square $-2$. Define the gap by
\displaybox{D_P(H)=H R_P=a+b-\sum_{ij}m_{ij}P_{ij}.}
The reflection $s_P(D)=D+(D R_P)R_P$ defines another marking of the same surface. In fact the four matched points have no common ruling and are not on a curve of bidegree $(1,1)$ by generic cross ratios. The blowup of these four points is a smooth del Pezzo of degree four. Contract instead the four disjoint curves of bidegree $(1,1)$ through the triples of matched points. The two pencils of bidegree $(2,1),(1,2)$ through the four points give the new rulings. The products of a ruling through one matched point and the $(1,1)$-curve through the other three points generate the respective pencils. Two such products with distinct single points have no common component. The pencil classes have square zero and intersection one, so both pencils are free and the resulting map is birational. The contracted triples and ruling classes are precisely the transforms by reflection. The eight branch ruling classes are fixed by reflection, so all other twelve points are again the remaining grid intersections. The same description follows by restricting the two ruling maps to the branch lines. This change of marking preserves genericity. It is a birational transformation of the two ordered four-point configurations modulo projective equivalence, with inverse given by the same construction. The finite or countably many genericity requirements on such markings are all allowed. If $D_P(H)<0$, then $a'+b'=a+b+2D_P(H)<a+b$. Since each bidegree is nonnegative for nef $H$, iteration terminates with $D_P(H)\ge0$ for all $P$.

We first reduce nefness to intersections with negative curves. Any class $N$ with nonnegative multiplicities, nonnegative row and column remainders and nonnegative gaps pairs nonnegatively with all negative curves. For a nonexceptional curve not contained in $B$ the anticanonical degree is nonnegative. The only negative possibilities by adjunction are then a curve of the first kind or a rational curve of square minus two disjoint from $B$. The difference of the two sums of branch intersections is $4(a-b)$ for a curve of bidegree $(a,b)$. The sum of the two nonnegative totals is two or zero by adjunction, so they agree and $a=b=k$. In the first case the matrix of multiplicities has row sums $k$ except for a single deficiency one, and similarly for columns. Adding one unit at their intersection gives a sum of $k$ permutation matrices by the integral matching theorem. Thus the pairing with $N$ is a sum of $k$ gaps plus one nonnegative entry. In the second case no correction is required.

\begin{lemma}\label{lem:signed-nef}
Let $T$ be a smooth projective rational surface with $\rho(T)\ge3$, admitting an effective divisor in $|-2K_T|$. Let $N\in\Pic(T)$ satisfy $-K_TN>0$. If $NC\ge0$ for every irreducible curve $C$ with $C^2<0$, then $N$ is nef.
\end{lemma}
\begin{proof}
Suppose $N$ is not nef. Choose an ample integral divisor $A$. Let $D=(1-t)A+tN$, $0<t<1$, be the nef boundary point of the segment. Then $DC>0$ for every irreducible curve of negative square and $-K_TD>0$ since $-2K_T$ has a nonzero effective representative. If $D^2>0$, the index theorem and the Nakai--Moishezon criterion imply that $D$ is ample. Thus $D^2=0$.
If $t\notin\QQ$, take infinitely many upper continued-fraction approximations $p/q$ with $0<p/q-t<q^{-2}$. The integral classes $D_q=(q-p)A+pN$ satisfy
\displaybox{D_q^2=O(1),\qquad -K_TD_q\longrightarrow+\infty,\qquad DD_q=(p-qt)D(N-A)<0.}
Since $(K_T-D_q)A<0$ for $q\gg0$, Riemann--Roch gives $h^0(T,D_q)>0$, contradicting nefness of $D$.
If $t\in\QQ$, Riemann--Roch gives a moving part $M$ on a multiple of $D$. Then $DM=0$, $M^2\ge0$, hence $M^2=0$ and $M\equiv cD$ for $c>0$. Two general members have no common component and intersection zero, so the moving system is free. Its image is a curve by the square-zero identity. For a general connected fibre $f$ the class $M$ is a positive multiple of $f$, and $K_T f<0$. Adjunction gives genus zero, so the Stein factorization is a ruling. A relatively minimal rational ruling has Picard number two. Thus there is a reducible fibre with a component of negative square orthogonal to $D$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:signed-free}
Let $T$ be a smooth projective rational surface with a smooth divisor $B\in|-2K_T|$, possibly disconnected. If $N\in\Pic(T)$ is nef and $-K_TN\ge2$, then $|N|$ is base-point-free.
\end{lemma}
\begin{proof}
If $N^2=0$, the rational ruling argument of Lemma~\ref{lem:signed-nef} shows $N\sim sf$ for a ruling fibre $f$ and $s>0$. Indeed the ruling has a section by relative minimalization, and numerical and linear equivalence agree. Suppose $N^2>0$. Kawamata--Viehweg vanishing for the klt pair $(T,B/2)$ gives $H^i(T,N)=0$ for $i>0$. In particular $h^0(T,N)\ge 2$. Write $|N|=|M|+Z$ with $Z$ the fixed divisor. The moving part $M$ is nef.
Suppose first that $H^1(T,M)=0$, as holds if $M^2>0$ by the same vanishing theorem. Since $H^2(T,M)=0$ by duality, Riemann--Roch gives
\displaybox{(N+M-K_T)Z=2\bigl(h^0(T,N)-h^0(T,M)\bigr)=0.}
Write $Z=W+\sum_i z_iL_i$ where $L_i$ are the rational components of $B$ in $Z$, with $L_i^2=-4$ by adjunction. The components of $B$ of positive genus have nonnegative self-intersection, hence are nef. Consequently $(N+M-K_T)Z$ is at least $(N+M)W$ plus the sum over $i$ of the terms
$z_i(NL+ML-2)+WL/2$
where $L=L_i$. Since $WL=NL+4z_i-ML$, each term equals
\displaybox{\bigl(z_i+\tfrac12\bigr)NL+\bigl(z_i-\tfrac12\bigr)ML\ge0.}
Thus $NZ=MZ=0$, whence $Z^2=0$. The index theorem yields $Z=0$.

If $M^2=0$, the moving system is free and $M\sim sf$ for the connected general fibre $f$ of a pencil over $\PP^1$. In particular $h^0(T,N)=s+1$. Adjunction and $Bf\ge0$ give $g(f)\le1$. If $g(f)=0$, then $H^1(T,M)=0$ by Leray, so the previous argument applies. If $g(f)=1$, pass to a relatively minimal model. The canonical bundle formula gives $K\equiv-\alpha f$ there with $\alpha\le1$. Effectivity of the discrepancy gives $2\le -K_TN\le \alpha Nf\le Nf$, $N^2\ge NM=sNf\ge2s$.
Riemann--Roch then implies $h^0(T,N)\ge s+2$, a contradiction.
We have proved $Z=0$. If $|N|$ is composed with a pencil, resolving its base points gives $N\sim sf$ on $T$ for an integral pencil member $f$ with $f^2>0$. But $h^0(T,N)=s+1$ contradicts $N^2-K_TN\ge s^2+2>2s$. Thus a general $C\in|N|$ is integral by Bertini. Its restricted system is complete by $H^1(T,\cO_T)=0$, and $\deg(N|_C)\ge2p_a(C)$ by adjunction. For $x\in C$, duality gives
\displaybox{H^1(C,\mathcal I_x\otimes\cO_C(N))^\vee=\Hom(\mathcal I_x\otimes\cO_C(N),\omega_C)=0}
by degree and integrality. This proves generation also at singular points.
\end{proof}

\subsection{The eight-cycle test}
Call $e$ an eight-cycle if it is the incidence matrix of a connected two-regular bipartite graph on these four rows and four columns. Put $E=(2,2\mid e)$. There is a unique such effective divisor $E$, which is smooth elliptic, avoids $B$ and has connected étale preimage. Here and below the assertions are for generic ordered four-point sets. For uniqueness, restricting to the four rows gives multiples of the four binary quadratics vanishing at consecutive pairs of $y$-values around a cycle. Their one linear relation determines the multiples, since any three are independent by evaluating at the vertices. A bidegree $(2,2)$ polynomial is determined by these restrictions subject to just the interpolation relation. Smoothness can also be checked at one specialization. Use row and column parameters $(0,1,2,3)$ and $(0,1,2,4)$ and take the support matrix with successive rows
$1010,\quad 0110,\quad1001,\quad0101$.
The equation is
$5x^2y-8x^2-5xy^2+xy+16x+9y^2-18y=0$
with discriminant $(5x-9)(5x-6)(x^2-3x+6)$ in $y$. The four roots are distinct. Since the discriminant is square free, the quadratic has no common vertical factor in its coefficients, and the associated double cover of the $x$-line is smooth at each simple ramification point and étale elsewhere. It has only the indicated grid incidences, with simple intersections on the relevant rulings. All eight-cycles are equivalent by row and column permutations. Adjunction identifies the square-root bundle on $E$ with its normal bundle. This bundle is two-torsion since $B$ is disjoint. It is nontrivial because the system has dimension zero and $T$ is rational.

\section{Short permutations and ruling pencils on the grid}\label{sec:all-gridnogap}

In this section, we bound the number of permutations of small gap and construct the required reducible member when there are none.

We use the notation of Section~\ref{sec:all-grid}, allowing $m_{ij}=0$. Write $h_i=HB_i$ for the eight positive branch degrees. In the smooth ample case declare all vertices inactive. In the nodal case of Section~\ref{sec:all-fixednodes}, mark a vertex active if it is low of degree at least three. In both cases $m_{ij}\ge1$ when both endpoints are inactive. If $q$ denotes the number of active vertices, then
\[
 l=2(a+b)-\sum m_{ij}=\tfrac12\sum_i h_i\ge4+q,\qquad
 l\ge6\ \text{if } q>0 .
\]
Indeed for $l=5$ the two colour sums would have to be five each, since both are at least four and their difference is divisible by four. This leaves no vertex of degree three.

A permutation is \emph{short} if its gap is at most three. No two short permutations are disjoint, and no three short permutations have pairwise overlaps one. We check both assertions.
\begin{enumerate}
\item The gap sum of two disjoint permutations equals $l$ plus all entries outside their union. For $q=0$ this is at least twelve. Otherwise the sum can be at most six only if $l=6$ and every entry outside the union vanishes. This would give $q\le2$. One of the two vertex sets contains at most one active vertex. Choose an inactive vertex in the other set. Its line has at least three positive entries, a contradiction.
\item If three permutations with pairwise overlaps one share a position, the sum of their gaps equals $l$ plus the two degrees at that position plus twice the sum of entries in its row and column outside that position. This is at least eighteen for $q=0$, since the six entries have sum at least six and $l\ge4$. For $q>0$, a sum at most nine would force both endpoints to be inactive and the six other entries to vanish. The remaining six endpoints would be active, giving $l\ge10$.
\item Otherwise the three doubled positions occupy distinct rows and columns, since each uses two of the three permutations. Place them on the diagonal of the first three rows and columns. Each permutation contains two doubled positions and uses the two cross entries joining the remaining index to the fourth. The gap sum equals the six degrees at the doubled positions plus twice the sum of the six off-diagonal entries in this block. A sum at most nine allows at most one active vertex among the six, leaving at least four positive off-diagonal entries.
\end{enumerate}

In addition to the eight-cycles we use the following pencils. Take $E=(1,2\mid e)$ with one position in each row and two positions in each of two columns, the other two columns being active. We allow transposition. The two reducible generators on the quadric consist of a used column together with the rows assigned to the other used column. Their base consists of the four transverse intersections in the support. Thus $|E|$ is a free rational pencil on the blowup. Its general member meets each unused column twice and no other branch curve.

Suppose there is no short permutation. For each position of the support of $E$ with $m_{ij}=0$, subtract the exceptional curve at that position from $H-E$. Denote the residual class by $N$. Its multiplicities and gaps are nonnegative. Indeed the subtracted coordinate exceptional curves restore precisely the deficient multiplicities. For a permutation $P$, each such subtraction on $P$ lowers the gap by one, cancelled by the contribution of the same position in the multiplicity sum for $E$. Thus the gap decreases by at most the sum of the bidegrees of $E$, which is at most four. We choose $E$ so that $N$ has nonnegative branch degrees and $-K_TN\ge2$.
\begin{enumerate}
\item If there is at most one active vertex of each colour, take any eight-cycle. At each inactive vertex at most one position is removed and at an active vertex at most two. At most $2q$ positions are removed in all, so $-K_TN\ge4-q\ge2$.
\item Otherwise transpose so that there are $r\ge2$ active columns and at most $r$ active rows. Omit two active columns and use the pencil. Assign a distinct inactive row to each of the $4-r$ inactive columns, then complete the assignment arbitrarily. At each inactive vertex at most one position is removed. Each active vertex loses at most two in total, including the intersections with $E$. At most $r$ positions are removed, so $-K_TN\ge l-2-r\ge2$.
\end{enumerate}
By Lemmas~\ref{lem:signed-nef} and~\ref{lem:signed-free}, $N$ is nef and $|N|$ is base-point-free. Writing $I=\{(i,j):e_{ij}=1,\ m_{ij}=0\}$, we have $H=E+\sum_{(i,j)\in I}F_{ij}+N$, with $EF_{ij}=1$ and $NF_{ij}=0$ for $(i,j)\in I$.

\section{The nodal grid and the simultaneous degeneration in both orientations}\label{sec:all-contracted}

In this section we exclude the nodal branch with eight rational components in orientation $A$ and complete the proof for the smooth grid of Section~\ref{sec:all-grid}.

We finish Section~\ref{sec:all-fixednodes} when the eight rational branch curves on $T$ have $V=U(2)\oplus U(2)$. Use the grid realization and markings of Section~\ref{sec:all-grid}. The period argument applies on the resolution as explained in Section~\ref{sec:all-fixednodes}. The exceptional curves of the contraction are individually invariant upstairs. The involution pair can be taken very general, so the geometric constructions involving finitely many re-markings have generic cross ratios. Here $H$ is nef and big and the pullback of a very ample class on the smooth rational quotient model $T_0$. The branch curves all have positive $H$-degree, and the only contracted curves are disjoint curves of the first kind, meeting the branch twice.

\subsection{Degree restrictions}
First suppose the branch on $T_0$ has a node, so we are in orientation $A$. A vertex is active if it is low of degree at least three. By primitivity of the polarization there is at least one active vertex. By Section~\ref{sec:all-fixednodes}, no low component has degree two and every contracted curve has an active endpoint.

Denote the degrees by $h_i=HB_i$, so $\sum h_i=2l$. Write
\displaybox{A=7-l+\sum_{i\ \mathrm{inactive}}(h_i-1).}
The sum here equals $p-b_h$ in the notation of Section~\ref{sec:all-signedlattice}, since any low inactive vertex has degree one. The case of all degrees even and all vertices low has already been excluded there. In the other cases,
\displaybox{v_2(d)=n+A,\qquad h=n+(A-3)/2,\qquad 4t=(2n+3-A)/2 .}
Indeed there are $6n+20-5l$ entries of weight two, including the branch nodes, and $4l-16$ entries of weights one and four, of which $2p-2b_h$ have weight four. The fixed dual contains $V^*$, whose half-squares contain all half-integers. Since $4h$ is integral, even the double-multiplicity progression gives integral values of $P(s/2)$ at all integers $s$. Taking the $n$-th difference with step one gives $2^{-n}d\in\ZZ$, hence $A\ge0$. If $A$ were even, reflection through $s\mapsto -4t-s$ would give all half-integer arguments as well, forcing $v_2(d)\ge2n$. But $A\le l-3<n$ since an active vertex has degree at least three and $l\le n+1$. Thus $A$ is positive and odd.

If the sectional genus $g$ is zero, $T_0$ is a smooth rational normal scroll or the Veronese plane. Eight rational components in $|-2K_0|$ force the quadric with its two groups of four rulings, by the counting argument of Section~\ref{sec:all-fixednodes}. The polarization on the quadric has bidegree $(1,u)$. Every component of the second group meets a degree-one component, so all of them must be active. Thus $u\ge3$, and $A=7-2(1+u)<0$, impossible.

We now treat both the nodal and the smooth branch. In the smooth case set $q=0$ and declare all vertices inactive, as in Section~\ref{sec:all-gridnogap}. In both cases $g\ge1$. As in Section~\ref{sec:all-grid} write the bidegrees as $(a,b)$ and the grid multiplicities as $m_{ij}$, each nonnegative. Necessarily $a,b\ge2$, since a smooth integral member maps birationally to its image on the quadric, and bidegree one in either variable would give genus zero. Conjugate by a sequence of grid re-markings to have all permutation gaps $D_P(H)\ge0$. The degree and activity restrictions continue to hold after each change of marking. In particular, any position with $m_{ij}=0$ has at least one active endpoint.

\subsection{A sufficient configuration}
We use two types of effective divisor $E$.

\begin{enumerate}
\item An eight-cycle of Section~\ref{sec:all-grid} has a smooth elliptic representative disjoint from the branch, with connected étale lift.
\item A class of square zero, with nonnegative multiplicities, branch degrees and gaps, and branch degrees even with sum four, supported only on active vertices, gives a free pencil of rational curves by the nefness and generation argument in Section~\ref{sec:all-grid}. Its anticanonical degree is two, so it is a single ruling fibre. Use a general member. It has four simple branch intersections and lifts connectedly.
\end{enumerate}
We seek a decomposition
\displaybox{H=E+\sum_{j\in I}J_j+N}
in which the $J_j$ are disjoint curves of the first kind, $EJ_j=1$ or, only in the eight-cycle case, two, and $N$ has anticanonical degree at least two and has nonnegative multiplicities, branch degrees and gaps in some marking. Lemmas~\ref{lem:signed-nef} and~\ref{lem:signed-free} give nefness and generation of $N$. A general member is smooth, either connected or a union of disjoint rational fibres. In the connected case it lifts connectedly by its positive anticanonical degree and transversality to the branch, and in the other case this applies to every fibre.

Since $J_j^2=-1$ and $J_iJ_j=0$ for $i\ne j$, we have $HJ_j=EJ_j-1+NJ_j$. If $NJ_j>0$, add $J_j$ back to $N$, which stays nef since the new intersection with this curve is nonnegative and the other intersections cannot decrease. Its anticanonical degree increases. The resulting nef system is again free by Lemma~\ref{lem:signed-free}. Since the $J_j$ are disjoint, restoring one of them does not alter the intersection numbers with the others. The remaining $J_j$ are disjoint from a general residual member. When $EJ_j=1$, the intersection is transverse and off the branch, by generality for a pencil and by disjointness from the branch for an eight-cycle. In this case $HJ_j=0$. When $EJ_j=2$, the intersection consists of two distinct transverse points by the check below and $HJ_j=1$. Every $J_j$ lifts connectedly because its two branch intersections are simple, as follows also from the re-markings which produce these curves.

All other crossings are ordinary and off the branch by freeness and generality. Every contracted curve absent from the member misses it by degree zero. The whole member is connected by nefness and bigness of $H$, so the $E$ side has nonempty boundary. In the nodal case of orientation $A$ the intersections of $E$ with the branch are even in number on each component and supported on low components. By Section~\ref{sec:all-fixednodes} the half-sum of the corresponding independent primitive moving periods lies in the actual lattice, including the periods arising from contracted bridges.

For the smooth grid only eight-cycles occur. The half-sum belongs to $M$ by the free double cover argument of Section~\ref{sec:all-signed} applied to $E$ with boundary. The local meridians are ordinary surface tangencies with distinct smoothing branches by very ampleness. Since $M\subseteq\Lambda$, in both orientations the simultaneous moving generators span a nonprimitive sublattice of $\Lambda$, contrary to Section~\ref{sec:all-torus}.

\subsection{Intersection check for the eight-cycle}
Only curves $J_j$ of bidegree $(k,k)$, $k\le2$, are used. For the sixteen coordinate exceptional curves the intersection with $E$ is at most one. Reduce by row and column permutation to the eight-cycle with rows
$1010,\quad0110,\quad1001,\quad0101$.
For $k=1,2$, the multiplicity matrix of $J$ plus a unit at the two deficient vertices is the sum of $k$ permutation matrices by Section~\ref{sec:all-grid}. To reproduce the following table, form all such sums, subtract a unit at each positive position in turn, and retain $J^2=-1, EJ=2$. Keep the lexicographically least row-major string for each orbit under row and column permutations and transposition preserving the specified eight-cycle. The stabilizer has order $16$, the order of the dihedral group of the cycle.

Specialize the two lists of grid coordinates to $(0,1,3,7)$ and $(0,1,5,13)$. In each class the bidegree equation is determined up to scale by vanishing to the specified orders. This is ordinary linear interpolation, setting to zero at each point the coefficients of the translated monomials of total degree below its multiplicity. For $E$ the polynomial is
$5x^2y^2-128x^2y+195x^2+43xy^2-34xy-585x-126y^2+630y$.
Take the resultant in $y$ with the equation for $J$ and remove factors supported on the four listed $x$-values. Up to nonzero scalars the results are as follows.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}lll@{}}\toprule
$k$ & Row-major string for $J$ & Remaining quadratic \\
\midrule
1 & 0000000110000100 & $4x^2-19x+9$ \\
1 & 0000001000011000 & $9x^2-76x-245$ \\
1 & 0000010000100001 & $5x^2+14x-27$ \\
2 & 0001011020000101 & $23x^2+238x-393$ \\
2 & 0010001110010200 & $1949x^2-6316x-5929$ \\
2 & 0010001120000101 & $369x^2-2084x+1995$ \\
2 & 0010010120000101 & $3397x^2-3586x-16695$ \\
2 & 0010011011000002 & $5081x^2-9204x-7161$ \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
Each quadratic has distinct roots outside the four grid rows. Using the homogeneous resultant on the $y$-line gives a common point over each such root, allowing a point at infinity. The resultant is nonzero, so the curves have no common component dominating the $x$-line. The curve $E$ has no vertical component, as one checks from its three coefficients as a quadratic in $y$. Each of the two points just found is off the exceptional curves since its $x$-coordinate is outside the four grid rows. They exhaust $EJ=2$ on the blowup, so both are transverse. Transversality is open, so the result holds for generic cross ratios.

\subsection{The subtraction for nonempty short lists}\label{sec:grid-subtraction}

We now prove existence of the required decomposition. We give the finite recurrence in detail, including how to determine the exceptional curves and the changes of marking. It uses only the intersection form and rational inequalities.

Let $S$ consist of the short permutations, each labelled by its gap in $\{0,1,2,3\}$. Start with singletons and adjoin one unused permutation with each possible label, excluding disjoint pairs and triples of pairwise overlap one. By Section~\ref{sec:all-gridnogap} this retains every possibility. Use the lexicographically least sorted list of pairs (permutation, gap) under row and column permutations and transposition. To find it, send each permutation of smallest gap to the identity in turn and apply simultaneous permutations and transposition. Indeed the first permutation in a least list is the identity, and among all ways of attaining the identity its gap must be least. The stabilizer of the identity consists of simultaneous permutations and their composites with transposition. Deleting one pair from a permissible list preserves the overlap restrictions, so the successive construction omits no orbit. The numbers of lists of lengths $1,2,3,4,5$ are $4,20,40,55,0$. For example two different permutations meeting in two places differ by a transposition, and those meeting in one place differ by a three-cycle. The two gaps can be interchanged, giving $2\binom{5}{2}=20$ pairs.

For each representative take the greatest activity vector in each orbit of its stabilizer, using first the four rows and then the four columns, with one denoting activity. The counts by number $q$ of active vertices are
\[
\begin{array}{c|rrrrr}
 |S|\backslash q &0&1&2&3&4\\ \hline
 1&4&4&12&12&24\\
 2&20&40&142&188&292\\
 3&40&144&560&944&1296\\
 4&55&288&1042&1920&2486
\end{array}
\]
Complementing the activity vector gives the same counts for $8-q$. Counting the middle column once and the other columns twice gives $14\,928$ cases. These counts can also be obtained by averaging the coefficient of $z^q$ in $\prod_C(1+z^{|C|})$ over the stabilizer, with $C$ its element's cycles on the eight vertices.

For $D=(a,b\mid m)$ set
\[
 X(D)=\left((m_{ij})_{i,j},(D_P(D))_{P\in\mathfrak S_4},
     (DB_i)_{1\le i\le8},-K_TD\right)\in\ZZ^{49}.
\]
Order the multiplicities by rows, the permutations lexicographically, and the branch curves by rows followed by columns. Use the following lower bounds $L$ on $X(H)$.
\begin{enumerate}
\item Each multiplicity is at least one at an inactive pair and at least zero otherwise.
\item The gaps on $S$ are fixed at their labels. All other gaps are at least four.
\item The branch degrees are at least three at active vertices and at least one elsewhere.
\item The lower bound on $l$ is four if $q=0$ and $\max(4+q,6)$ otherwise.
\end{enumerate}
In addition impose
\[
 a,b\ge2,\qquad l-\sum_{i\ \mathrm{active}} h_i\ge 2-q .
\]
For $q>0$ we have $A=l+q-1-\sum_{i\ \mathrm{active}} h_i$, so the last inequality is $A\ge1$. For $q=0$ it follows from $l\ge4$.

Take as candidates for $E$ the $72$ eight-cycles and the $72$ pencils of Section~\ref{sec:all-gridnogap}, before imposing activity. For the first number choose a permutation and a second differing by a four-cycle, and divide by two. For the second choose the two used columns, a two-element set of rows for the first and the orientation. Only when $|S|=4$ and all labels are zero, also include the row, column and transposition orbits of
\[
\begin{array}{c|c|r}
 (a_E,b_E)&\text{multiplicity rows}&\text{orbit size}\\ \hline
 (2,2)&2000,0000,0110,0110&144\\
 (2,3)&0200,0002,0101,1010&288\\
 (3,4)&2001,0030,2001,0012&576
\end{array}
\]
Transposition interchanges the bidegrees. Each displayed class has square zero, branch degrees summing to four, all even, and nonnegative gaps, as follows by taking the maximum matching sum in each array. In all cases retain only candidates with positive branch degrees confined to active vertices. Put the $144$ candidates with multiplicities at most one before the other $1\,008$ candidates, when the latter are allowed. Within each of these two groups order the candidates lexicographically by the sixteen multiplicities followed by the two bidegrees, in increasing order.

\subsubsection*{Subtraction with given lower bounds}
For each $E$ start with the array $b'=L-X(E)$, the identity change of marking $w$ and no exceptional curves. Write its entries as $(u_{ij},d_P,v_i,c)$. The $d_P$ for $P\in S$ are exact. Perform the following operations.
\begin{enumerate}
\item At each negative $u_{ij}$ in row order, let $F_{ij}$ be the corresponding coordinate exceptional curve in the current marking. The curve in the initial marking is $J=w^{-1}F_{ij}$. Require $u_{ij}=-1$, fewer than sixteen curves already removed, $J$ of bidegree $(k,k)$ with $0\le k\le2$, disjointness from all earlier curves, and $EJ=1$ unless $E$ is an eight-cycle, when $EJ\in\{1,2\}$ is allowed. If a requirement fails, stop this trial and mark the failing multiplicity. Otherwise record $J$ and subtract $X(F_{ij})$ from $b'$. This increases $u_{ij}$ by one and decreases by one the two corresponding branch degrees, $c$, and every gap through $(i,j)$.
\item If some $d_P<0$ for $P\in S$, choose the least such value, breaking ties by the order of the permutations. Set $z=d_P$ and replace
\[
 w\longleftarrow s_Pw,\qquad
 u_{ij}\longleftarrow u_{ij}+zP_{ij},\qquad
 d_Q\longleftarrow d_Q+z(2-P\cdot Q)
\]
for every position and every permutation $Q$, where $P\cdot Q$ counts common positions. Return to the first step. Discard the trial upon the twelfth reflection. This only removes one possible witness for the decomposition.
\item Otherwise mark all negative gaps and branch degrees, and mark the anticanonical degree if $c<2$. If there is no mark, this trial succeeds.
\end{enumerate}
Indeed, throughout these operations $b'$ bounds $X(w(H-E-\sum J))$ from below. Subtractions are exact and the coefficient $z$ in every reflection is exact, since it is a gap on $S$. The other entries stay lower bounds because each correction is a known integer. The branch and anticanonical degrees are unchanged under a reflection, since $R_P$ is perpendicular to the branch classes. Thus even if some multiplicity bounds are strict, a successful trial proves the assertion for every integral class satisfying the given bounds.

\subsubsection*{Refinement of the inequalities}
If no trial succeeds, let $\mathcal D$ be the real polyhedron given by the current bounds, all equations at fixed entries, both bidegree bounds and the activity inequality above. Discard an empty polyhedron. Otherwise replace all bounds simultaneously by
\[
 L_i' = \left\lceil \min_{H\in\mathcal D} X_i(H)\right\rceil .
\]
This preserves every integral class. The following elimination computes the minima over $\QQ$. Introduce a nonnegative variable for the difference of each left side and its lower bound, using also the reverse inequalities at fixed entries. Take the differences for the sixteen multiplicities and the two bidegrees as coordinates $y_j$. All differences are affine functions $r_i+\sum_j c_{ij}y_j$.

For an exchange of $z_i=r_i+\sum_j c_{ij}y_j$ and $y_j$, write $d=c_{ij}\ne0$. Retain the column index $j$ for $z_i$ and the row index $i$ for $y_j$. The new entries are
\[
\begin{aligned}
 r'_i&=-r_i/d, & c'_{ij}&=1/d, &c'_{ih}&=-c_{ih}/d,\\
 r'_k&=r_k-c_{kj}r_i/d, & c'_{kj}&=c_{kj}/d,
 & c'_{kh}&=c_{kh}-c_{kj}c_{ih}/d
\end{aligned}
\]
for $k\ne i$ and $h\ne j$. The names of the exchanged variables move with them.

If some $r_i<0$, exchange $z_i$ with a coordinate having $c_{ij}>0$. If there is no such coordinate the polyhedron is empty. Once all constants are nonnegative, minimize each desired difference in turn. A difference already among the coordinates has minimum zero. For a negative coefficient in column $j$ of that row, increase $y_j$ from zero to
\[
 \min_{i:\,c_{ij}<0} \frac{r_i}{-c_{ij}}
\]
and exchange the attaining difference with $y_j$. The objective row is one of the rows in the minimum. If its difference becomes a coordinate, its minimum is zero. When the desired row has no negative coefficient, its constant is the minimum difference, since the new origin is feasible. For these exchanges use the first eligible difference or coordinate in the original inequality order, including for ties. Order the lower inequalities by gaps, branch degrees, multiplicities, $l$, $a$, $b$ and the activity inequality, followed by the reverses at fixed entries in the same order. This is the least-index rule for the dual and primal simplex methods, respectively, with zero objective in the feasibility step. The exchanges preserve the region since the old coordinate is retained among the nonnegative affine functions. Each attained minimum gives a valid lower bound independently of the order of minimization. All minima use the same original polyhedron before any of the rounded bounds are imposed.

Repeat the trials with $L'$. If they all fail, use the marks of this second round to subdivide as follows. For each failed trial let $D$ be its marks at failure, $R$ the positions of all removed coordinate exceptional curves in their markings at removal, and $F$ the positions with original multiplicity fixed. Use $D\cup(R\setminus F)$ as the marked set. In particular a failure mark in $F$ still counts in the cardinality. Ignore discarded trials and sets containing no unfixed multiplicity. Choose a set of least cardinality, breaking ties by candidate order. For its first unfixed multiplicity $m_{ij}$ in row order, put $t=L'_{ij}$ and take the two alternatives
\[
                 m_{ij}=t\qquad\text{or}\qquad m_{ij}\ge t+1 .
\]
Retain all other refined bounds in both alternatives and start the same calculation with each of them. The marks serve only to choose the position. The split is exhaustive regardless of that choice.

To make the finite count explicit, start each case at depth zero and allow trials through depth $23$, counting as unresolved any case requiring a further subdivision at that depth. Also count a case as unresolved if neither round succeeds, the polyhedron is nonempty and no marked set with an unfixed multiplicity exists. A resolved terminal case contributes $(1,0,0,0)$, $(0,1,0,0)$ or $(0,0,1,0)$ to $(F_1,F_2,Z,U)$ according to the two success tests and the emptiness test, respectively. For a subdivision with descendants $\mathcal D_0,\mathcal D_1$ put
\[
 (F_1,F_2,Z,U)(\mathcal D)=
 \sum_{\nu=0}^1(F_1,F_2,Z,U)(\mathcal D_\nu)+(0,0,0,1).
\]
An unresolved case contributes zero to all four counts. In each row $I$ counts the initial cases, $F_1,F_2$ count successes in the first and second rounds, $Z$ counts empty polyhedra, $U$ counts subdivisions and $D$ gives the maximum number of successive subdivisions. The row $4_0$ has all four labels zero and $4_*$ has at least one positive label.
\[
\begin{array}{cc|rrrrrr}
 q&|S|&I&F_1&F_2&Z&U&D\\ \hline
 0&1&4&4&0&0&0&0\\
 0&2&20&19&14&0&13&13\\
 0&3&40&37&28&0&25&7\\
 0&4_0&1&1&1&0&1&1\\
 0&4_*&54&39&15&0&0&0\\ \hline
 >0&1&84&106&191&3&216&12\\
 >0&2&1052&1163&2795&18&2924&23\\
 >0&3&4632&3842&10670&39&9919&17\\
 >0&4_0&77&889&1686&1&2499&19\\
 >0&4_*&8964&3918&11070&53&6077&13
\end{array}
\]
For $|S|=1$ and $q=0$, choose an eight-cycle containing the permutation. The chosen gap is unchanged, the other gaps decrease by at most four, and no multiplicity becomes negative. The branch and anticanonical degrees are unchanged, giving all four first-round successes. In each row the number of terminal cases is $I+U$. Summing the columns gives $14\,928+21\,674=10\,018+26\,470+114$, so no unresolved case remains. Every nonempty terminal case admits the required subtraction. Together with Section~\ref{sec:all-gridnogap} this completes the exclusion of both grid cases.

\section{Exhaustion of the exceptional systems and of triality}\label{sec:all-exceptional}

We classify the remaining irreducible systems in \hyperref[sec:all-groups]{the root calculation}. We assume $n\ge4$, $\rho(X)=2$, and that $f$ has a regular section. Write $r=b_2(X)$ and suppose $r\ge5$. By Lemma~\ref{lem:integral} the geometric generic fibres over prime divisors are integral. Thus Proposition~\ref{gn:fixed} applies to translations fixing the singular stratum over a hyperplane.

Let $R\subset W$ be the root lattice and $P=R^\vee$ its dual for the positive form in which the roots have square two. If $R$ has type $E_l$, let $2y$ be the square of a tangent root before normalization. Then all nonlinear tangent weights equal $y$, the star group contains the even Weyl group and $n\le l+1$ by Section~\ref{sec:all-groups}. Write $\Lambda=H_1(A,\ZZ)$ for the lattice of a very general fibre, $\lambda$ for its primitive alternating form, $1=d_1\mid\cdots\mid d_n$ for the elementary divisors and $d=\prod d_j$. Let $G$ be the group of monodromy invariants in $\Lambda^\#/\Lambda$, $k=|G|$, $S=G^\perp$ for the finite alternating pairing, $M=\exp S$ and $\Lambda_S$ the inverse image of $S$ in $\Lambda^\#$. By Section~\ref{sec:all-ineq}, \eqref{eq:all-ineq-10}--\eqref{eq:all-ineq-11}, the two evaluations in $A^\vee$ and $A/G$ give the common target with
\displaybox{B=\Lambda+y\Lambda_S,\qquad Q=\lambda/y,\qquad
D=\Pf(Q|_B)=\frac{d}{y^n|yS|}.}
We write $s_i$ for the formal weights and $N$ for their number. In the exceptional case the rank identity is $N=4n+l+r-2$.

\begin{proposition}\label{prop:exc-E}
If $R$ has type $E_l$, $l=6,7,8$, then $l=6$, $d=1$, $n=5$ and $X$ is of $\mathrm{OG10}$-type.
\end{proposition}
\begin{proof}
Suppose $d=1$. Proposition~\ref{prop:exc-princ} gives $N=6(n+3)$. For $l=7$ it gives $n=4$, and the descended genus-four family in Subsection~\ref{sec:all-Ecases-sub5} would force $l=5$. For $l=6,8$ it gives $n=5$, $r=30-l$. The theta tangent cones in Subsection~\ref{sec:all-Ecases-sub6} give the cubic to which Proposition~\ref{prop:exc-cubic} applies. Thus $X$ has type $\mathrm{OG10}$ and $r=24$, giving $l=6$.

Suppose $d>1$. The moment bounds of Subsections~\ref{sec:all-Ecases-sub2}--\ref{sec:all-Ecases-sub3} and Lemma~\ref{lem:exc-residue-bound} enter the enumeration in Section~\ref{sec:all-Earithmetic}. The table in Subsection~\ref{sec:all-Earithmetic-sub8} gives $56$ possibilities in $27$ groups, all with $n=4$ or $5$. We exclude them as follows.
\begin{enumerate}
\item Let $l=6$. Proposition~\ref{prop:exc-eight} excludes $n=4$. For $n=5$ and $y=2$ use Subsection~\ref{sec:all-residue-sub5}. For $y=1$ the only remaining row has $r=6$, $d=k=32$, projection index three and all elementary divisors on $B$ equal to one. The construction in Section~\ref{sec:all-E6five} gives a principally polarized quotient and contradicts the second Betti number after applying Proposition~\ref{prop:exc-cubic}.
\item Let $l=7$. Then $n=4$, $y=2$, $2\mid d_2$, and the projection index is two. All formal weights are powers of two. By Subsections~\ref{sec:all-residue-sub6}--\ref{sec:all-residue-sub8}, at most six entries equal one, and the corresponding hyperplanes contain a plane $Z$. The table therefore gives exactly four entries equal to one. After excluding $d=80$ by Subsection~\ref{sec:all-Earithmetic-sub9}, the elementary divisors listed in Subsection~\ref{sec:all-E7surface-sub1} give $(d,k)\in\{(16,4),(32,16),(64,16)\}$, $4\mid d_4$.
The inertia bound in Subsection~\ref{sec:all-residue-sub9} excludes the moving lattice $D_5$. In Section~\ref{sec:all-E7surface} we exclude $D_4+A_1$ and reduce $D_4$ to two or three nonconstant projected axes. Both are excluded in Section~\ref{sec:all-E7axes}.
\item Let $l=8$. For $y=1$ we have $n=5$, $d=32$, $k=16$, hence $D=k/d=1/2$, contrary to Proposition~\ref{prop:exc-proper}. For $y=2$, Subsection~\ref{sec:all-Earithmetic-sub9} gives $2\mid d_2$. All the weights in these rows are powers of two. The bound of six entries equal to one leaves only
\displaybox{n=5,\qquad(d_i)=(1,2,2,4,4),\qquad (d,k,M)=(64,16,2),\qquad (s_i)=1^4 2^{28}.}
By Subsection~\ref{sec:all-residue-sub9}, the moving lattice of the inertia is $D_4$. The vanishing cycles of Section~\ref{sec:all-E8five} give binary rank at least six for a form of rank four.
\end{enumerate}
\end{proof}

\begin{proposition}\label{prop:exc-triality}
For $R=D_4$, the line group preserves an orthogonal frame defined over $\QQ$.
\end{proposition}
\begin{proof}
Otherwise both triples of frames in the $F_4$ realization are permuted transitively. By Section~\ref{sec:all-F4}, the group contains the Weyl group of one length, and after interchanging lengths if necessary, $W\cap L=D_4$, $L=D_4\perp T$, $2S\subset G$, where $T=W^\perp\cap L$. The trace gives $n\le5$. The rank and divisor estimates and the arithmetic in Sections~\ref{sec:all-F4} and~\ref{sec:all-F4arith} leave $n=4$, with one orbit giving a surface and the other a divisor. In Section~\ref{sec:all-F4arith} the $31$ remaining rows have $M=4$, $N=r+18\ge23$ and $N_4\in\{4,8,12\}$, where $N_4$ counts the entries of weight four.

The cubic reconstructed in Section~\ref{sec:all-F4geometry} and the local estimates of Section~\ref{sec:all-F4local} identify the entries of weight four with distinct nodal hyperplanes. By Lemma~\ref{lem:exc-centres} and Subsection~\ref{sec:all-F4mod-sub2}, their half-periods give $N_4<|2S|$, whereas the arithmetic bounds give $|2S|\le N_4$.
\end{proof}

By irreducibility the line group acts transitively on any preserved frame. Transporting a rational generator of one axis yields an orthogonal basis of equal lengths permuted up to signs, so the signed case applies.

\section{Orbit moments and principal polarizations}\label{sec:all-Ecases}

We compute the moments for $E_w$, $w\in\{6,7,8\}$, and determine the principally polarized cases.

\subsection{Notation}
We work on the section model with $\rho(X)=2$ and $n\ge4$. By Proposition~\ref{prop:variation} and Corollary~\ref{cor:hodge}, the very general fibre is simple, with Hodge group $\Sp(\Lambda_{\QQ},\lambda)$. Put $r=b_2(X)$. With the normalization of Section~\ref{sec:all-radonhigher} and the formal weights $s_i$, we have
\displaybox{\int_X x^{2n}=(2n-1)!!\,d\,q(x)^n,\qquad
     12h=\sum_i s_i,\qquad 12t=\sum_i s_i^{-1}.}
We write $\chi(X,x)=P(q(x)/2)$, with $P(z)=d(z^n+ntz^{n-1}+\cdots)/n!$.

\subsection{Moments on the finite star}\label{sec:all-Ecases-sub2}
Use Lemmas~\ref{lem:star-extension} and~\ref{lem:star-trace} for the extension to the finite star cover and the trace identity, and Section~\ref{sec:all-star} for its conormal interpretation. We suppose that $W$ carries an irreducible exceptional root system of type $E_w$, $w=6,7,8$, with the determinant-one subgroup of its Weyl group in the monodromy. A diagram automorphism is allowed. By \hyperref[sec:all-groups]{the root calculation} this subgroup already has the required root and minuscule orbits and the same invariants as the Weyl group in the degrees used here. The star has the full line monodromy by \hyperref[sec:all-radonhigher]{the incidence comparison}. For integrality on a single orbit cover we always use the actual size of that orbit.

Let $D_\star=\deg(Y\to\PP^{n-1})$ for the Galois cover of the star. Let $H$ be the pulled-back hyperplane class and $\eta_x$ be the pullback of the rational positive dual polarization $\lambda^{-1}$ by the label $x$. These are homogeneous quadratic classes in the label. On a resolution use actual maps after clearing denominators for rational labels, and extend the pullbacks of one-forms by real linearity. For a real label the rank means the generic rank of this collection of pulled-back holomorphic forms. In either case $\eta_x$ is represented by a semipositive form, while $H$ has a representative positive on the dense open where the projection is étale. Set
\displaybox{F_j(x)=\frac{\int_Y H^{n-1-j}\eta_x^j}{D_\star\,n(n-1)\cdots(n-j+1)},\qquad 0\le j\le n-1.}
Then $F_0=1$, $F_j\ge0$, with strict positivity exactly when the evaluation has rank at least $j$. For a label which actually lifts on an orbit of size $M$, one has
\begin{equation}\label{eq:all-Ecases-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle M F_j(x) d_1\cdots d_j\in\ZZ.$}
\end{equation}
Indeed cut the orbit cover by $n-1-j$ general star hyperplanes and push the resulting $j$-cycle to $A_b^\vee$. Its alternating functional on $2j$ integral one-forms is $M F_j(x)\lambda^j/j!$, where $\lambda$ is viewed as an alternating pairing on $H^1(A_b^\vee,\ZZ)$. Indeed the full symplectic Hodge group leaves just the line of $\lambda^j$ invariant among alternating $2j$-forms. Contracting $\lambda^j/j!$ with $(\lambda^{-1})^j$ in a symplectic basis gives $j!\binom nj$, which determines the coefficient. The gcd of its Pfaffians is $d_1\cdots d_j$. If the label lifts only after multiplication by $a$, then the left side of \eqref{eq:all-Ecases-1} multiplied by $a^{2j}$ is integral. All of these statements also apply to an isogenous target with the transported rational pairing and its own elementary divisors.

Let $\Delta_W$ be the Laplacian for the positive definite metric on the real label space. We claim
\begin{equation}\label{eq:all-Ecases-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \Delta_W F_j=2j F_{j-1}.$}
\end{equation}
Take an orthonormal basis of holomorphic forms on the abelian variety for which the dual rational polarization is $\sum i\omega_k\wedge\bar\omega_k$ and write $a_k(x)=v_x^*\omega_k$. For distinct indices the product $a_{i_1}(x)\wedge\cdots\wedge a_{i_j}(x)$ is harmonic in $x$ as a cohomology class by the holomorphic-holomorphic trace zero. Pair with its conjugate and the complementary power of $H$, with the usual positive sign. In the cross derivative all terms involving different slots vanish by the mixed trace, while equal slots give $H$ times the corresponding product of one less degree. With the displayed normalization $F_j$ is exactly the average of these pairings over the $j$-subsets, divided by $D_\star$. There are $n-j+1$ ways to complete each $(j-1)$-subset and $(n-j+1)\binom n{j-1}=j\binom nj$, proving \eqref{eq:all-Ecases-2}. For a standard Gaussian vector $x\in W_\RR$ we therefore have $\mathbb E F_j(x)=(\Delta_W^j F_j)(0)/(2^j j!)=1$. Indeed the middle formula follows on monomials from the one-variable Gaussian moments. The radial moment $\mathbb E\|x\|^{2j}$ is the product $D_j(w)$ below by integration in polar coordinates. Write
\displaybox{D_j(w)=w(w+2)\cdots(w+2j-2),\quad
 f_j(x)=D_j(w) F_j(x)/\|x\|^{2j}.}
Then the spherical average of each $f_j$ is 1. The first two normalized moments are constant by the invariant degrees of the exceptional Weyl groups, so each equals one. Thus every nonzero label of type $E_w$ has evaluation rank at least two. For $1\le j\le n-2$, Khovanskii--Teissier applied to $H$ and $\eta_x$ gives
\begin{equation}\label{eq:all-Ecases-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle f_{j+1} f_{j-1}\le \frac{n-j+1}{n-j}\frac{w+2j}{w+2j-2} f_j^2.$}
\end{equation}
Use roots of square two in the standard Euclidean model. If the common geometric root weight is $g$, the integral dual root labels are these vectors divided by $\sqrt g$. On the standard root orbits of size $72,126,240$, respectively, $M F_1=24,36,60$ and $M F_2=6,8,12$. On the minuscule orbits of sizes 27 and 56, with squared lengths $4/3$ and $3/2$, the corresponding pairs are $(6,1)$ and $(12,2)$. Divide the moments by $g^j$ in the geometric scaling. For $E_6$ double the orbit coefficients computed with size $27$ when both signs belong to the orbit. For the dual root evaluations, \eqref{eq:all-Ecases-1} gives
\displaybox{g\mid C_1,\qquad g^2\mid C_2d_2,\qquad
(C_1,C_2)=
\begin{cases}(24,6)&w=6,\\ (36,8)&w=7,\\ (60,12)&w=8.\end{cases}}

\subsection{The exceptional sextic and octic constraints}\label{sec:all-Ecases-sub3}
The degrees of the basic invariants are $2,5,6,8,9,12$ for $E_6$, $2,6,8,10,12,14,18$ for $E_7$, and $2,8,12,14,18,20,24,30$ for $E_8$, by the usual Weyl invariant theorem. All moment statements require the indicated degree $j\le n-1$.

In ranks six and seven let $u,v$ be the values of $f_3$ at roots and minuscule weights. With $P_j(x)=\sum_{r\text{ root}}(r,x)^j$, the sextic invariants on the unit sphere are spanned by 1 and $P_6$. For a root there are $4h_R-8$ roots having pairing of absolute value one, where $h_R=12,18,30$ is the Coxeter number. This follows from the second-moment sum $2h_R\|x\|^2$. For a minuscule weight all nonzero pairings have absolute value one. Thus the triples of values of $P_6$ on unit root directions, unit minuscule directions and the spherical average are
\displaybox{(21,27/2,18),\qquad(24,16,240/11).}
Consequently
\displaybox{\begin{aligned} E_6\quad &3u+2v=5,\quad R=6u/5,\quad B=2v/15,\quad R+6B=2,\\
 E_7\quad &8u+3v=11,\quad R=16u/11,\quad B=3v/11,\quad R+2B=2.\end{aligned}}
Here $R,B$ denote the unscaled third moments times orbit size, using size 27 in rank six. For $E_8$, $f_3=1,R=2$. Formula \eqref{eq:all-Ecases-3} gives $0\le u,v\le (n-1)(w+4)/((n-2)(w+2))$. This upper bound decreases with $n$. At $n=4$ it is $15/8$ in rank six and $11/6$ in rank seven. The values of $v$ required by $u=0$ are $5/2$ and $11/3$, respectively. Thus $u>0$ for all $n\ge4$, so the root evaluation has rank at least three.

For $n\ge5$, write $U,V$ for the values of $f_4$ on the root and minuscule directions, respectively, whenever defined. Then
\displaybox{\begin{array}{c|c|c|c}
 &V &M_{\rm root}F_4 &M_{\rm min}F_4\\\hline
 E_6&3U/4-6u+25/4&U/5&2V/135\\
 E_7&32U/45-416u/45+143/15&32U/143&9V/286\\
 E_8&\text{--}&2U/7&\text{--}
 \end{array}}
All entries are before scaling. To verify the two linear relations, on the sphere \eqref{eq:all-Ecases-2} gives
\displaybox{f_4=1+\frac{4(w+6)}{w+12}(f_3-1)+c H_8,
\qquad
 H_8=P_8-\operatorname{av}P_8-
        \frac{56}{w+12}(P_6-\operatorname{av}P_6).}
Indeed the last expression is the spherical restriction of a harmonic octic, by $\Delta P_8=112 P_6$. Its root and minuscule values are $(25/6,25/8)$ in rank six and $(1500/247,3200/741)$ in rank seven. The values follow from the same root counts, with spherical averages $\#\{r\}\cdot 1680/D_4(w)$. Eliminate $c$. Indeed, for the restriction $H_d$ of a homogeneous harmonic polynomial of degree $d$, on $\|x\|=1$ we have
\[
 \Delta\!\left(\|x\|^{2j}H_d(x/\|x\|)\right)
   =(2j-d)(2j+d+w-2) H_d(x).
\]
Thus in the octic calculation the multiplier taking the sextic harmonic of $f_3$ to that of $f_4$ is $8(w+6)/(2(w+12))$. If $v=0$ then $V=0$ by rank, so $U=5$ or $143/32$ respectively. In both cases the unscaled fourth root orbit coefficient is exactly one. Equation \eqref{eq:all-Ecases-3} gives $U\le u^2(n-2)(w+6)/((n-3)(w+4))$. When $v=0$, the upper bound in rank seven at $n=5$ is $(11/8)^2\cdot39/22<143/32$, and in rank six at $n=6$ it is $(5/3)^2\cdot8/5<5$. It decreases with $n$, giving the respective exclusions for $n\ge5$ and $n\ge6$. In rank eight with $n\ge6$ there is no new invariant at degree ten, hence \eqref{eq:all-Ecases-2} gives
$f_5=1+\tfrac{10}{3}(f_4-1)$.
In particular $U\ge 7/10$ then.

\subsection{Principal exceptional types}
\begin{proposition}[Principal polarization]\label{prop:exc-princ}
Suppose $d=1$, $n\ge4$ and $W$ has type $E_w$. Then $N=6(n+3)$ and one of the following holds.
\begin{enumerate}
\item $w=7$, $n=4$ and $r=21$.
\item $w\in\{6,8\}$, $n=5$ and $r=30-w$. In this case there is a rigidified symmetric principal line bundle on $X$.
\end{enumerate}
\end{proposition}
\begin{proof}
Since $d_n=1$, all $s_i=1$. Thus $12h=12t=N=4n+w+r-2$ and $L$ is unimodular. The lattice $W_0=W\cap L$ contains $R$ with the negative root form. As $\lvert\det R\rvert=9-w$ is squarefree, $W_0=R$ and $W_0$ is even. By Lemma~\ref{lem:exc-lift}, there exists $m\in H^2(X,\ZZ)$ with $m|_{A_b}=\lambda$. In particular,
\displaybox{\int_X\ell^nm^n=\int_{A_b}\lambda^n=n!.}
By \cite[Theorem~3.1]{DHMV24}, which only requires an integral class $m$, the primitive Beauville--Bogomolov form $q_X$ is even and $q_X(\ell,m)=\pm1$. To fix the sign choose an ample class $A$. The mixed Fujiki relation gives
\[
 \frac{q_X(\ell,m)}{q_X(\ell,A)}
   =\frac{\int_X\ell^n m A^{n-1}}{\int_X\ell^n A^n}>0,
\]
since $m$ and $A$ restrict to positive classes on the fibre. Thus $q_X(\ell,m)=1$. The two positive normalizations satisfy $q_X(\ell,m)=q(\ell,m)=1$, whence $q_X=q$. The same theorem gives
\displaybox{P(z)=\binom{z+n+1}{n},\qquad t=\frac{n+3}{2},\qquad N=6(n+3).}
Here $t$ is read off from the coefficient of $z^{n-1}$.

Set $T=W^\perp\cap L$. Unimodularity gives $[L:W_0\oplus T]=9-w$, and the two discriminant groups are identified by the gluing. The action on $T$ is trivial, so the diagram involution of $E_6$, which acts by $-1$ on $\ZZ/3\ZZ$, cannot occur. Since $T\subset L^\vee$ by unimodularity, every class of $T$ lifts integrally with the same square by Subsection~\ref{sec:parabolic-sub3} and Section~\ref{sec:all-radonhigher}. Hence $T$ is even. For $w=6,8$ the gluing index is odd, so $L$ is even. The parity criterion of Subsection~\ref{sec:parabolic-sub4} gives a rigidified symmetric line bundle $\Theta$ restricting to $\lambda$. Here $L$ is even unimodular with positive index two, so its signature is divisible by eight. Hence
$0\equiv 4-\rk L=4-N+4n=-2n-14\pmod 8$.
Thus $n\equiv1\bmod4$ in these two types. We now apply Subsections~\ref{sec:all-Ecases-sub2}--\ref{sec:all-Ecases-sub3} and $n\le w+1$.

\begin{enumerate}
\item For $E_6$, integrality of the root coefficient forces $R=1$ or 2. The value one gives $B=1/6$, impossible even on scaling a minuscule weight by three. Indeed $3^6/6\notin\ZZ$ and the orbit has size $27$. Thus $R=2$, $v=0$, and $n\le5$, whence $n=5$.
\item For $E_7$, $R=1$ gives $v=11/6$, violating \eqref{eq:all-Ecases-3} for $n\ge5$, while $R=2$ gives $v=0$, excluded in the same range by Subsection~\ref{sec:all-Ecases-sub3}. Thus $n=4$ and $r=21$.
\item For $E_8$ and $n\ge5$, $U\le7/4$ by \eqref{eq:all-Ecases-3}, so integrality of $2U/7$ forces $U=0$. The degree-ten relation excludes $n\ge6$, and $n\equiv1\bmod4$ gives $n=5$.
\end{enumerate}
\end{proof}

In the second case $q(c_1(\Theta))=h=4$. Since $\rho(X/B)=1$, the line bundle $\Theta$ is relatively ample. Relative Kodaira vanishing and flatness give a line bundle $f_*\Theta$, and $P(j+2)=\binom{j+8}{5}$ gives $f_*\Theta=\cO_B(3)$. The evaluation homomorphism defines a section of $\Theta\otimes f^*\cO_B(-3)$. Along the zero section its first nonzero normal term belongs to $H^0(B,\Sym^j T_B\otimes\cO_B(-3))$. For $1\le j<3$ the symmetric Euler sequence after twisting has first two terms sums of $\cO_B(j-4)$ and $\cO_B(j-3)$, with vanishing $H^1$ of the former and $H^0$ of the latter. The case $j=0$ gives $\cO_B(-3)$. Hence $j\ge3$ and the theta divisor of a general fibre has multiplicity at least three at the origin.

\subsection{The genus-four argument, excluding principal rank seven}\label{sec:all-Ecases-sub5}
Assume $w=7$. By Proposition~\ref{prop:exc-princ}, $n=4$ and $N=42$. Let $J_8$ be the Schottky--Igusa cusp form of weight eight in genus four. On the indecomposable locus its divisor is the reduced Jacobian divisor by \cite[Theorem~3.8]{Gru12}. This divisor is smooth at the nonhyperelliptic Jacobians by infinitesimal Torelli. Its first derivative vanishes at hyperelliptic Jacobians and decomposables. For the hyperelliptic case take the marked local deformation space of a general hyperelliptic curve of genus four. The involution negates the two normal coordinates $u,v$ to the hyperelliptic locus and fixes the other seven coordinates. The transverse quotient has coordinates $x=u^2$, $y=uv$, $z=v^2$ and equation $xz=y^2$, singular at the origin. The quotient maps finitely and birationally onto the local Jacobian image in marked period space. Indeed the fibre germ is isolated by Torelli, and two nearby general markings with the same period differ only by sign under the curve isomorphism. At the central curve the two identifications are the identity and the hyperelliptic involution. Thus a smooth image would be normal and isomorphic to the singular quotient. The remaining hyperelliptic points follow by closure. For decomposables one may first consider general products of Jacobians of genera adding to four. The form vanishes along the product locus, and reflection of one block kills the mixed first derivative by the even weight. Use density for all degenerations of products.

The upper Hodge extension is $E=T_{\PP^4}$ in codimension one by Subsection~\ref{sec:heights-sub1}. In particular $(\det E)^8=\cO_{\PP^4}(40)$. Every local weight is one. The additive pairs $(s,js)$ therefore allow only $j=1$, i.e.\ type II. Write $a,b'$ for the total degrees of the nodal and type II divisors. If the Schottky form did not vanish identically on this family, its zero divisor of degree forty would contain each nodal component with order at least one, by the rank-one cusp expansion. At II, the good cover $t=u^6$ gives order at least eight upstairs from the determinant factor, hence at least two downstairs by integrality. This gives $40\ge a+2b'=42$, impossible. Thus the generic principally polarized fibre is geometrically a Jacobian of a smooth genus-four curve by simplicity. Here the nodal width is one because the primitive axis has divisibility one and the local moving image is saturated. In a normalized symplectic marking the first diagonal period $\tau_{11}$ is $(2\pi i)^{-1}\log t$ plus a holomorphic function for a local equation $t=0$, so $\exp(2\pi i\tau_{11})$ is a uniformizer.

If the very general curve is hyperelliptic, the principally polarized Jacobian descends as a Jacobian over the ground field. Indeed in this case the strong Torelli map on isomorphisms is bijective, with inversion supplied by the hyperelliptic involution. Otherwise descent of the curve holds by strong Torelli modulo sign, with a possible quadratic twisting character for its Jacobian. Concretely take the geometric curve with its given identification of Jacobian. On each Galois conjugate there is a unique curve isomorphism giving the prescribed identification up to sign. Their uniqueness gives descent, and the residual signs form the character. We now exclude that character in the nonhyperelliptic case.

\subsubsection*{The gradient and additive boundary}
Since the form vanishes on the period image, its ambient derivative transforms tensorially as an element of $(\det E)^8\otimes\Sym^2 E$, and is nonzero at the general point. Its normal Fourier derivative at a node is a logarithmic derivative in the rank-one boundary variable and still has a factor of that variable. All the other derivatives have the same vanishing by the cusp expansion. Here the logarithmic frame for periods is the upper frame for the Hodge bundle. At II the conversion from the good frame to the original one gives order at least eight upstairs, since each active Hodge vector introduces one further power of $u$, never a pole. In a holomorphic frame downstairs the pulled-back coefficients have orders divisible by six, so the lower bound eight gives at least two downstairs. Thus this derivative too is divisible by the weighted discriminant of degree 42. Dividing and extending over codimension two gives a nonzero element of
$H^0(\PP^4,\Sym^2 T_{\PP^4}(-2))$.
Writing $\PP^4=\PP(V)$, the symmetric Euler sequence gives
\[
 0\longrightarrow V\otimes\cO_{\PP^4}(-1)
 \longrightarrow \Sym^2 V\otimes\cO_{\PP^4}
 \longrightarrow \Sym^2 T_{\PP^4}(-2)\longrightarrow0 .
\]
Since $H^i(\PP^4,\cO(-1))=0$ for $i=0,1$, the gradient is the restriction of a single quadric on $V^\vee$ to the successive hyperplanes. At the general point it is the canonical quadric, since the conormal space of the Torelli image identifies with the kernel of multiplication on canonical differentials. The canonical curve is irreducible and nondegenerate, so this restriction, and hence the ambient quadric, has rank at least three. Vanishing on a hyperplane would give a linear factor and rank at most two. Thus the normalized gradient never vanishes. On the smooth abelian base this excludes hyperelliptic and decomposable values.

At II the normalized gradient would vanish. Choose the good integral symplectic splitting using the projector $T^2-T+1$ onto the fixed lattice. The fixed and moving lattices are orthogonal and unimodular. In a flat marking over the good cover the abelian limit is the product of the moving elliptic curve with complex multiplication and the fixed threefold. Write the A-period one-forms from the moving and fixed cycles as $\xi_1$ and $dx_j\ (j>1)$, respectively. Fixed A-cycles can be chosen to give independent tangential differentials along $t=0$, by the comparison with the good Lie lattice and the nondegenerate fixed-period matrix. More explicitly, the four A-periods in the good Lie frame are invertible at the boundary, and in the original frame they have a simple pole only in the moving row. Closedness makes the leading polar covector conormal. The fixed A-periods are holomorphic and independent together with $dt$. In these coordinates one has
\displaybox{\xi_1=u^{-1}\left(A\,dt+t\sum_{j>1}B_j\,dx_j\right)}
with coefficients holomorphic on the cover and $A\ne0$ there after shrinking. Indeed the moving A-cycle has simple pole by the lattice comparison, and in a Laurent expansion downstairs $d\xi_1=0$ makes every tangential coefficient of $\xi_1$ of order at least five in $u$, except possibly a term of order zero. That term is absent since the moving plane has no invariant vector (both moving periods are linear combinations of characters of order six). Equivalently integrate the moving $du$ coefficient of order at least four and use closedness for the tangential coefficients.

For normalized good periods $\tau$, the value $\tau_{11}(0,x)$ is constant, while $\tau_{1j}(0,x)=0$ for $j>1$. The closed moving B-period gives
\displaybox{d\tau_{11}\wedge\xi_1+\sum_{j>1}d\tau_{1j}\wedge dx_j=0.}
Its $du\wedge dx_j$ coefficients show $\partial_u\tau_{1j}=O(u^5)$, hence $\tau_{1j}=O(u^6)$. Indeed $\xi_1$ has $du$ coefficient $O(u^4)$ and tangential coefficients $O(u^5)$, while the tangential derivatives of $\tau_{11}$ are $O(u)$ by constancy of its boundary value. Since the Schottky gradient vanishes on the product locus, its coefficients in the good frame vanish to order at least six, by expansion in the off-diagonal periods. Downstairs its order is at least $(8+6)/6>2$, giving the contradiction. Thus there are no II divisors in this case.

\subsubsection*{The sign around an ordinary node}
The character is unramified on the good nonhyperelliptic Jacobian locus by the Torelli isomorphism there, or by taking a sufficiently high level and using the local inverse of the period map to the Jacobian locus. At a general point of each remaining divisor the principally polarized abelian variety has a rank-one semiabelian limit of width one. Denote its exponential Fourier variable by $q_0$. In the upper Hodge frame the normalized gradient differs by a unit from $q_0^{-1}\nabla J_8$, a holomorphic vector-valued function of $q_0$, the fixed period matrix, and the extension parameter, by the Fourier expansion. In particular it vanishes at any such boundary value that is a limit of hyperelliptic Jacobians or decomposable principally polarized abelian varieties.

If the sign is negative, use stable reduction of the curve after finite base change. The dual graph has first Betti number one. The finite part of the Jacobian monodromy acts by minus one on the cohomology of every positive-genus component and on the graph cycle. Indeed by the weight filtration for nodal reduction the weight-one part is the sum of the normalization cohomologies and the outer weights are the homology and cohomology of the graph. The generalized Jacobian extension parameter, up to sign, is the tuple of differences of the preimages of successive cycle nodes on the components on the cycle, with zero on every component off the cycle. These are precisely the rank-one boundary data of the original family. After killing the character the polarized systems agree, and ramified base change replaces the Fourier variable by a power times a unit without changing its limiting abelian part or extension class. In particular the vanishing test for $q_0^{-1}\nabla J_8$ only uses this datum. A change of marking at the cusp changes $q_0$ by a unit and the upper Hodge frame by an invertible matrix. This also follows by gluing a degree-zero bundle on the normalization, where the product of gluing scalars around the cycle is the torus coordinate.

If a positive-genus component is off the cycle, the parameter is zero on its factor. The boundary datum then lies in the closure of the decomposable locus. Indeed choose a block-diagonal period matrix with that factor separated, the specified remaining matrix and extension parameter, and send the imaginary part of the single degenerating diagonal entry to infinity. This contradicts nonvanishing. Thus every positive-genus component lies on the cycle. Stability now rules out trees of rational components and any rational vertex of valency two, so all vertices on the cycle have positive genus.

The generator of the finite descent group acts on the stable limit by uniqueness of stable reduction. This automorphism fixes all these vertices since it acts by minus one on their cohomology. It reverses the cycle. A cycle of length at least three with all vertices fixed has every edge fixed with its orientation. Hence the graph is one loop or two vertices joined by two edges. The induced automorphism on each component exchanges the two attaching branches. It is a hyperelliptic involution in genus at least two by strong Torelli, and in genus one is inversion followed by a translation, also an involution. The stable curve therefore admits smoothing with this involution. For the loop the branches are exchanged and the product of the two tangent multipliers is one, so one can use the invariant local smoothing $xy=s$. For two exchanged nodes choose the smoothing at the other node by transport. On the smoothings the involution acts by minus one on first cohomology, since it acts by minus one on every graded piece of the limiting cohomology and is of finite order. The resulting curves are hyperelliptic. Their generalized Jacobian limit has the same extension parameter and normalization, a contradiction to the normalized gradient again. Thus the character is unramified at all prime divisors. The normalization in the corresponding cover is étale by purity, so simple connectivity of the base kills the character.

\subsubsection*{The surface over a general line}
Let $V$ be the first cohomology local system of the descended family of curves on a dense open of the base. Over the function field of the Grassmannian take a smooth projective model of the curve over the generic line and resolve its map to that line. Spread this model out over a dense open of the Grassmannian. On a general line write $S\to\PP^1$ for the resulting surface fibration and $j$ for the inclusion of its smooth open in $\PP^1$. For each $p\in\PP^1$ let $r_p$ be the number of irreducible components of $S_p$ and put $l=\sum_p(r_p-1)$. The decomposition theorem for the smooth surface gives
\displaybox{H^1(S)=0,\qquad
 H^2(S)=\QQ(-1)^{2+l}\oplus H^1(\PP^1,j_* V).}
Here no generic invariants occur and the two classes are the base and generic fibre degree. Point supports count exactly the excess components, by the top cohomology of each fibre. Deleting more good points has no effect on the middle extension. By the parabolic rank formula, $\dim H^1(\PP^1,j_*V)=42-16=26$. The fixed part has $h^{2,0}=1$ and $W$ has type $(1,1)$. Hence $p_g(S)=1$, $\chi(\cO_S)=2$ and $e(S)=30+l$. Noether's formula gives $K_S^2=12\chi(\cO_S)-e(S)=-6-l$.

Blow down $m$ times to the minimal model, whose canonical divisor is nef since $p_g=1$, giving $m\ge6+l$. The canonical divisor of $S$ is the pullback of the minimal canonical divisor plus a positive integral combination of the $m$ strict exceptional transforms. At most $l$ of these can be vertical by their negative definite intersection matrix and the rank of the vertical space modulo the fibre class. A smooth fibre intersects the canonical divisor in degree six. Each horizontal exceptional curve has fibre degree and discrepancy at least one. Thus $6=K_S\cdot F\ge m-l\ge6$, where $F$ denotes a general smooth fibre, so equality holds throughout. There are exactly six horizontal exceptional curves of degree and discrepancy one, $l$ vertical exceptional curves, and the minimal canonical divisor pairs trivially with the general fibre. If $\pi:S\to S_{\min}$ is the contraction, then $K_{S_{\min}}\cdot \pi_*F=0$ and $(\pi_*F)^2>0$, since the pullback of $\pi_*F$ differs from $F$ by a nonzero exceptional class and is orthogonal to that negative definite space. By Hodge index the minimal canonical divisor is numerically trivial, hence trivial by the nonzero form. Therefore the six horizontal sections are intrinsically the horizontal components of the unique canonical divisor. In particular they are permuted under transport of the general line. Indeed, after shrinking the open once more, the unique canonical divisor in each fibre is the zero divisor of the evaluation of the line bundle of fibrewise holomorphic two-forms. Its horizontal components over the line are distinguished by positive fibre degree. No choice of a relatively minimal model or of a simultaneous contraction is required.

Their differences give a monodromy-invariant subspace of dimension five in the parabolic group. Indeed the negative definite span of the strict exceptional curves is disjoint from the fibre class, while the $l$ vertical exceptions span the vertical space modulo the fibre. Passing to the degree-zero part and dividing by the vertical classes therefore preserves all five independent differences. The resulting classes have type $(1,1)$. Their projections to the fixed part vanish by the Lefschetz theorem on $(1,1)$-classes, since this part is $\NS(X)_{\QQ}^{\perp}$ on the Picard-rank-two model. Hence they lie in $W$. The absolute simplicity of $W$ now forces $w=5$, contradicting rank seven.

We will also use this argument for a descended genus-five family with $N=48$. In general, when $N=6(n+3)$,
\displaybox{e(S)=2n+22+l,\qquad K_S^2=2-2n-l,\qquad K_S\cdot F=2n-2.}
Thus the number of horizontal components is $2n-2$, and their differences generate an invariant subspace of $W$ of dimension $2n-3$. By simplicity $w=2n-3$.

\subsection{Completing the principal exceptional alternatives}\label{sec:all-Ecases-sub6}
For a principally polarized indecomposable abelian fivefold, a theta point of multiplicity at least three has multiplicity exactly three and the variety is either a hyperelliptic Jacobian or the intermediate Jacobian of a smooth cubic threefold. Use \cite[Theorem~2.2.3 and Corollary~2.2.4]{CM08}, including the discussion of admissible Pryms and the Jacobian case. For an intermediate Jacobian the triple point is the only singularity and the tangent cubic is the smooth threefold itself by Mumford.

In the two remaining rank-six and rank-eight principal cases of Proposition~\ref{prop:exc-princ} the hyperelliptic alternative is impossible. Indeed strong Torelli gives descent without a sign. For $n=5$ the surface calculation of Subsection~\ref{sec:all-Ecases-sub5} gives $w=2n-3=7$. In the intermediate Jacobian case the cubic Taylor coefficient belongs to $H^0(\Sym^3 T_{\PP^5}(-3))$. For $B=\PP(V)$ the symmetric Euler sequence
\[
 0\longrightarrow \Sym^2 V\otimes\cO_B(-1)
 \longrightarrow \Sym^3 V\otimes\cO_B
 \longrightarrow (\Sym^3 T_B)(-3)\longrightarrow0
\]
identifies it with a cubic $F\in\Sym^3 V$. At $b$ it is the image in $\Sym^3(V/b)$, hence the restriction to $b^\perp\subset\PP(V^\vee)$. This fourfold is integral and contains no hyperplane, since its general hyperplane section is smooth. Applying the singular-cubic descent and deformation theorem in \hyperref[sec:all-Ecubic]{the cubic calculation} gives OG10. Since $r=30-w$, this also excludes the rank-eight case.

\section{Descent and deformation for the recovered cubic}\label{sec:all-Ecubic}

We identify the deformation type of a family with a section recovered from a cubic, including the case of a singular ambient cubic.

Let $F=0$ be an integral cubic fourfold in $\PP^5$ whose general hyperplane section $Y_b$ is smooth. Set $B=(\PP^5)^\vee$. Over a dense open of $B$, let $P$ be the principally polarized abelian scheme given by the original fibration or by its quotient by a finite group of fixed translations. The quotient has the tangent coordinates induced by the isogeny.

For an abelian variety $A$ let $\End^0(A)=\End(A)\otimes_{\ZZ}\QQ$.

\begin{proposition}\label{prop:exc-cubic}
Suppose that for very general $b$ the following conditions hold.
\begin{enumerate}
\item $\End^0(P_b)=\QQ$ and $P_b$ is the intermediate Jacobian of a smooth cubic threefold.
\item In the tangent coordinates induced by the symplectic form, the projectivized tangent cone at the theta triple point of $P_b$ is $Y_b$.
\end{enumerate}
Then the following hold.
\begin{enumerate}
\item The generic fibre of $P$ is isomorphic over $\CC(B)$ to the intermediate Jacobian of the generic hyperplane section.
\item Every non-uniruled projective model of the total space of $P$ is birational to a hyper-K\"ahler manifold of type $\mathrm{OG10}$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{The isomorphism over the function field.}
We use the intermediate Jacobian and tangent theorems of Clemens--Griffiths and Mumford for smooth cubic threefolds \cite{CG72,Mum74}. The intermediate Jacobian $J_b$ is the Albanese of its Fano surface of lines, with the principal polarization given by the difference theta. It varies algebraically, using the relative Albanese and this polarization. Its Hodge space of one-forms is identified via incidence with $H^{2,1}(Y_b)$. The projective tangent space of $J_b$ is thus the projective hyperplane containing $Y_b$, under Griffiths' residue identification of the holomorphic one-forms with linear numerators. In these coordinates the tangent cone to the triple point is $Y_b$. These statements have no scalar normalization requirement.

We check compatibility of the tangent identification and the residue coordinates. Write $Y=(F=0)\subset\PP^4$ for a fixed smooth section, with $F$ now the restricted cubic. By adjunction $\Omega_Y^2=T_Y(-2)$. The residue with a linear numerator $L$ is, up to the same nonzero constant for all $L$, the connecting class of $L$ for
\displaybox{0\longrightarrow T_Y(-2)\longrightarrow T_{\PP^4}|_Y(-2)
          \xrightarrow{\,dF\,}\cO_Y(1)\longrightarrow0 .}
Indeed on $F_i=\partial_i F\ne0$ lift $L$ by $L\partial_i/F_i$. The differences of these local lifts under adjunction give the Čech cocycle of the residue, obtained by contracting the homogeneous volume form successively with the two local normal lifts of $1$. If $L$ vanishes on a line $\ell'\subset Y$, this class restricts to zero in $H^1(\ell',\Omega_Y^2|_{\ell'})$. The differential of the Abel--Jacobi map of lines pairs this restriction with $v\in H^0(\ell',N_{\ell'/Y})$ by contraction and trace on $\ell'$, as follows by differentiating the integral over the moving chain. Thus the projectivized tangent to the Abel--Jacobi image at $\ell'$ lies on $\ell'$ in the residue coordinates. Equality follows from the Abel--Jacobi immersion. The tangent cone of the difference divisor contains every such line, by varying one of the two equal arguments in the difference map. The lines cover $Y$, and the cone is cubic by the triple-point theorem. Thus it gives exactly $Y$ in the stated coordinates.

The two assumptions and the triple-point theorem imply an isomorphism $P_b\simeq J_b$ of polarized abelian varieties at very general $b$. Indeed identifying the tangent cones gives a projective isomorphism of the reconstructed threefolds. The scheme of polarized group isomorphisms is finite and unramified. Its closed image contains the very general points, so it is surjective. Generic flatness makes it finite étale on a dense open. Its fibres have two elements because $\End^0(P_b)=\QQ$ at very general points. The derivative of either isomorphism is projectively the identity in the stated coordinates. In fact it gives a projective automorphism of $Y_b$. Such an automorphism acts on the intermediate Jacobian, thus by a scalar at very general $b$. Its projective action on linear numerators is faithful, by the residue formula, so the projective automorphism is trivial. The projective identity then holds throughout the shrunken open.

Take affine coordinates $b_1,\dots,b_5$ and write the moving hyperplane as $X_0=\sum b_i X_i$. On the intermediate Jacobian the frame corresponding to $\partial/\partial b_i$ is given by the residues
\displaybox{\omega_i=\operatorname{Res}_{Y_b}\frac{X_i\Omega_4}
                         { F(\sum b_j X_j,X_1,\ldots,X_5)^2},}
using the homogeneous volume numerator in the five remaining coordinates. For every locally flat cycle $\delta$ the one-form $\sum_i(\int_\delta\omega_i)\,db_i$ is closed. Indeed Gauss--Manin differentiation in $b_j$ gives a residue with numerator $-2X_iX_jF_{X_0}\Omega_4$ and a cubic denominator, symmetric in $i,j$. This computation works for every cubic with these smooth sections. The original symplectic frame also has closed periods, and the quotient frame retains this property since the quotient period lattice sits in the rational span of the original lattice.

On the isomorphism cover the frames correspond up to a nowhere-zero scalar function $a$. Both systems of periods are closed, so $da$ wedges to zero with every local period. The periods span the cotangent space at each point and its dimension exceeds one, giving $da=0$. The two isomorphisms have opposite values of $a$. They therefore lie on different connected components, proving the descent. Each component surjects onto the connected open base because the cover is finite étale. Its total degree is two, so each component has degree one. The proportionality scalar here was computed in a single affine chart on the base, which suffices over its function field. Thus the isomorphism is defined over $\CC(B)$.

\emph{Spreading a smooth compactification.}
Let $T$ be the projective space of cubic equations. Over the open of $T\times B$ where the section is smooth, take the algebraic relative intermediate Jacobian $\mathcal J$ just used. For a very general smooth cubic its total fibre over $T$ admits a smooth projective compactification of $\mathrm{OG10}$-type by \cite[Main Theorem]{LSV17}.

We obtain a smooth projective family of such models over a variety dominating a dense open of $T$, with a birational identification over its generic point. Choose a very general cubic with affine coordinates algebraically independent over a countable algebraically closed field of definition of the data. Its compactification and the birational maps are defined over a finitely generated extension of that generic field. Spread over an integral model of this extension, restricting to a smooth open with smooth projective family and the birational data. Take the integral model over the chosen countable algebraically closed field. It is geometrically integral, and the embedding of its function field in $\CC$ gives a complex point over the chosen cubic, with fibre the original compactification. Shrink about that point to the hyper-K\"ahler locus. Indeed simple connectivity is locally constant by smooth proper transport, the dimension of holomorphic two-forms is one by Hodge theory, and nondegeneracy is open by properness and the relative top exterior power. The resulting fibres have OG10 deformation type. Shrink the auxiliary variety so that the two birational maps are inverse on opens dense in every fibre. Indeed their common isomorphism open is dense in the generic fibres, and after generic flatness the complements have smaller fibre dimension. The image of this shrunken variety contains an open of $T$ by constructibility.

Take a general pencil through $F$, with parameter zero at $F$. Its generic point lies in the indicated open. A closed point in the fibre of the auxiliary variety over this generic point has residue field finite over the function field of the pencil. Normalize the pencil in that extension and take a neighborhood of a point over zero on this smooth curve. On the punctured neighborhood we have the smooth projective family of OG10 manifolds, birational over the generic point to the prescribed intermediate Jacobian family.
The relative intermediate Jacobian over the locus of smooth hyperplane sections is a smooth abelian scheme there, also after this curve base change. Its fibre over the generic point of the central copy of $B$ is geometrically integral and isomorphic to the generic fibre of $P$ by (a). The local ring at the generic point of this central fibre is a discrete valuation ring. Indeed the total space is smooth over the curve there and the fibre is reduced of codimension one. Its valuation $v$ is a divisorial valuation of the function field of the family, with $v(t)=1$ for a uniformizer $t$ on the normalized curve and $\kappa(v)\simeq_{\CC(B)}\CC(P)$. Apply Lemma~\ref{lem:six-specialization} to any non-uniruled projective model of $P$.
\end{proof}

\section{Integral residues on a pencil of lines}\label{sec:all-residue}

We bound the denominators of the polarization using a general pencil of lines. For $n\ge3$ let $W$ be the variable rational summand for the family of lines, $w=\dim W>0$. We use the finite normalization of the star and the trace identity of Section~\ref{sec:all-lift}.

\subsection{An inertia bound}
\begin{lemma}[Inertia on a star]\label{lem:exc-inertia}
Let $U$ be an irreducible subvariety of the finite Galois normalization of the star through a very general $b$. If $I$ is its inertia group, then $\dim W^I\ge\dim U$. In particular a generator $g$ of divisorial inertia satisfies
\begin{equation}\label{eq:all-residue-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \dim W^g\ge n-2.$}
\end{equation}
\end{lemma}
\begin{proof}
For $g\in I$, the evaluations of $x$ and $gx$ agree on $U$, after a common integral multiplication. Thus only $W^I$ contributes to the restriction of the trace formula. On a resolution of $U$ choose $a,a'$ with $\lambda(a,a')=1$ and an orthonormal basis $e_1,\ldots,e_s$ of $W^I$. Then
\displaybox{H|_U=\sum_{i=1}^s x_{e_i}(a)\smile x_{e_i}(a'),\qquad H^{s+1}|_U=0.}
Since $H$ is pulled back by a finite map before resolution, $\int_U H^{\dim U}>0$. Hence $s\ge\dim U$.
\end{proof}

A general pencil in this star is the pencil of lines through $b$ in a general plane. It meets only ordinary points of the branch divisors, so the same bound applies at every puncture used below.

\subsection{The coefficient lattices and their two maps}\label{sec:all-residue-sub2}
Let $R\subset W$ be the lattice generated by a spanning orbit of tangent roots of common weight $y$. Let $Q$ be its normalized positive pairing, so the parabolic form on $W$ in the positive convention is $yQ$. All roots have $Q$-square two and pair into $y\ZZ$ with the global integral parabolic lattice $L$. The root system spans an integral simply laced lattice, and the full line monodromy lies in its automorphism group. Put
\displaybox{P=R^\vee\quad\text{for }Q,\qquad
          \delta=\exp(P/R).}
Let $\Lambda^\#$ denote the dual of $\Lambda$ via the primitive alternating form $\lambda$, and write $d_1=1\mid\dots\mid d_n$ for its elementary divisors. The orthogonal projections to $W$ satisfy $\pr_W L\subset P$, $\pr_W L^\vee\subset y^{-1}P$.
The first follows by tangency divisibility. The second uses only $R\subset L$.

Let $C\simeq\PP^1$ be the pencil and $C^o$ the open of transverse lines. For the local system $P$ define
\displaybox{\widehat J(P)=\im\bigl(H^1(C^o,P)\to H^1(C^o,P_{\QQ})\bigr)
                     \cap H^1(C,j_*P_{\QQ}).}
Thus integral lifts are required on the open and only rationally parabolic at the punctures. The intersection pairing with coefficient form $Q$ is written $\omega_Q$.

Let $D=\sum_i(T_i-1)\Lambda^\#$, with all transports to $\Lambda^\#$ included. There is an integral inclusion
\begin{equation}\label{eq:all-residue-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle B_0=\Lambda+yD\ \longrightarrow\ \widehat J(P),
      \qquad \omega_Q|_{B_0}=\pm\lambda/y .$}
\end{equation}
For the proof, blow up the primal plane at $b$ and take the exceptional section with an integral coefficient $a\in\Lambda_b$. Its degree-two Gysin class uses the pulled-back sheaf of fibre homology, extended by direct image off the discriminant. Over $C^o$ this is the ordinary degree-zero normalization of the intersection complex, since only smooth transverse punctures occur there. For the projection to $C^o$ the second direct image of this sheaf vanishes integrally. Indeed the group on a punctured line completed with direct image is the coinvariant group by compact support and the exact sequence at the punctures. The moving images generate $\Lambda$ integrally. Since $C^o$ has the homotopy type of a graph, Leray identifies the kernel of restriction to the second direct image with first cohomology of the first direct image. This gives an integral class with coefficients in parabolic degree one. Projecting to the free quotient and then to $P$ gives the first of the two maps.

For coefficients $\Lambda^\#$, the degree-two group is $\Lambda^\#/D$. Its section for the exceptional class is the image of $a$ in the coinvariant group. The dual construction therefore applies precisely to $a\in D$. Projection of the dual parabolic lattice takes values in $y^{-1}P$. Multiplication by $y$ yields the map on $yD$.

For either map the restriction over the open is the rational exceptional class. Its rational parabolicity and pairing follow from the double Radon calculation and the exceptional summand of the blowup, as in Subsection~\ref{sec:radon-sub7}. The constant coefficient summand has zero degree-one cohomology on the complete pencil. The exceptional self-intersection is $-1$ and the coefficient form on the variable part is $yQ$, giving the factor in \eqref{eq:all-residue-2} up to the specified orientation. Both restrictions come from the same rational Gysin map. They thus agree on the intersection, and nondegeneracy on $\Lambda_\QQ$ proves injectivity on the sum.

\subsection{Local denominators}\label{sec:all-residue-sub3}
For a monodromy $g$ at a puncture let
\displaybox{A_g(P)=\operatorname{tors}\operatorname{coker}(g-1:P\to P),\qquad
  C_g=\im\left(A_g(P)\xrightarrow{\delta} A_g(R)\right).}
There is a natural perfect finite pairing of $A_g(R)$ with $A_g(P)$ by the coefficient form and the rational inverse of $g-1$ on the moving subspace. In particular the pairing on $A_g(P)$ associated with $\delta Q$ has radical exactly the kernel of this displayed map, giving a perfect pairing on $C_g$. To verify this, write the torsion coinvariants as the intersection of the lattice with the rational moving subspace, modulo $(g-1)$ of the full lattice. The orthogonal projection of the dual lattice to that subspace is the dual of the intersection lattice, by primitivity. Pairing a rational solution of $(g-1)x=v$ with $w$ now proves both well-definedness and perfectness. The adjoint identity
$(g-1)^{-1}+(g^{-1}-1)^{-1}=-1$
gives skew symmetry modulo integers for the $\delta Q$-pairing on $A_g(P)$. It gives alternation when $\delta Q$ is even, and in every case at odd primes. In fact for $v$ in the moving intersection the rational self-pairing before reduction is $-\delta Q(v,v)/2$.

For $u,v\in\widehat J(P)$ the fractional part of $\delta\omega_Q(u,v)$ is the sum, up to a common orientation sign, of these local pairings on their residues. To compute the relative cup product, choose integral cocycles on a sphere with small discs removed, trivialize the first on each boundary circle by a rational primitive, and subtract the boundary terms. The interior product is integral. Changing an integral lift of a rational class by torsion changes the individual residues but leaves this formula unchanged. Equivalently apply the triangular formula in Section~\ref{sec:parabolic} to the coefficient system on the pencil. It follows that the pairing defect of any sublattice $B'$ mapping as in \eqref{eq:all-residue-2}, for the alternating pairing $\delta\lambda/y$, is a subquotient of $\bigoplus_g C_g$. Indeed take the inverse image of the sublattice in integral open cohomology, take its image in the local residue groups, and quotient by the radical of the restricted pairing modulo integers.

\subsection{Bounds for the exceptional blocks}
Assume that $n\ge4$ and $R=E_w$, with $w=6,7,8$. Let $c_0$ be the least common multiple of the exponents of the groups $C_g$ at the punctures. By Subsections~\ref{sec:all-residue-sub2}--\ref{sec:all-residue-sub3},
\displaybox{y\mid\delta c_0,\qquad q_0\mid y\delta c_0,}
where $G\subset K=\Lambda^\#/\Lambda$ is fixed torsion, $S=G^\perp$ for the kernel pairing, and $q_0=\exp(S/(S\cap G))$. Indeed restriction to $\Lambda$ uses the primitivity of $\lambda$. On $yD$ the pairing is $\delta y\lambda$ on $D$. The image of $D$ in $K$ is the sum of the moving images in $K$, which equals $S$ by finite duality. Its radical is $S\cap G$. More precisely the finite group obtained by restricting this pairing to $yD$, modulo its integral radical, is the image under multiplication by $\delta y$ of $S/(S\cap G)$, as an abstract group. Its number of cyclic factors and its order at each prime are bounded by those of the sum of the local $C_g$.

\begin{lemma}\label{lem:exc-residue-bound}
The integer $\delta c_0$ divides $6$ in type $E_6$, $4$ in type $E_7$, and $6$ in type $E_8$. In type $E_8$ with $n\ge5$, it divides $2$.
\end{lemma}
\begin{proof}
Write $u$ for the local monodromy and $r=\rk(1-u)\le w-n+2$ by \eqref{eq:all-residue-1}. Set $m_u=|\det(1-u)_{\mathrm{mov}}|$. For either coefficient lattice $T=R,P$, we have $|A_u(T)|\mid m_u$, by replacing the projected lattice by the moving intersection in the denominator. If $f$ is the minimal polynomial of $u$ on the moving space, then $f(1)A_u(T)=0$, by applying $(f(x)-f(1))/(x-1)$. Thus $p^j\mid\exp A_u(T)$ requires $j$ distinct factors $\Phi_{p^a}$ with $a\ge1$, and $v_p(m_u)$ counts these with multiplicity in the characteristic polynomial.

For $p\nmid\delta$, the $p$-primary part of $A_u(P)$ coincides with that of $C_u$ and has a perfect alternating pairing by Subsection~\ref{sec:all-residue-sub3}. At two this uses the evenness of $3Q$ on $E_6^\vee$ and of $Q$ on $E_8$. In the former case $E_6^\vee/E_6$ is generated by the class of a minuscule weight $\mu$, and $3Q(\mu,\mu)=4$. Thus an exponent divisible by $p^j$ implies $p^{2j}\mid m_u$. Since $r\le6$, we obtain $p\le3$. The factors $\Phi_3,\Phi_9$ require eight dimensions, so $9\nmid\exp C_u$. Two distinct factors of $2$-power order and at least four such factors counted with multiplicity require at least $1+2+1+1=5$ dimensions. In particular $4\nmid\exp C_u$ in type $E_6$.

Suppose $p=\delta\in\{2,3\}$. Then $C_u$ contains $p A_u(R)$ with cyclic quotient of order at most $p$, since $(P\cap W_{\rm mov})/(R\cap W_{\rm mov})\subset P/R$. For $E_6$ the $3$-part of $A_u(R)$ is killed by three, so $C_u$ has cyclic $3$-part, necessarily trivial by alternation. For $E_7$ the $2$-part of $A_u(R)$ is killed by four since $\Phi_2,\Phi_4,\Phi_8$ require seven dimensions. Hence the $2$-part of $C_u$ has exponent at most four and at most one cyclic factor of order four. If there were a generator of a cyclic summand of order four, its pairing with itself and with all the other summands would have order at most two. Its double would lie in the radical, contrary to perfectness.

It remains to exclude three in ranks $r\le5$ for $E_7,E_8$, and four for $E_8$. In these two types $u$ belongs to the Weyl group. Put $D_u=R\cap W_{\rm mov}$. For $p\nmid\delta$, projection of the unimodular lattice at $p$ to $D_u^\vee$ gives
$v_p(|C_u|)=v_p(m_u)-v_p(\det D_u)$.
By Carter's reflection length theorem \cite[Lemmas~2 and~3]{Car72} we can write $u=s_{\alpha_1}\cdots s_{\alpha_r}$ for independent roots. Telescoping gives $1-u=\sum_{i=1}^r s_{\alpha_1}\cdots s_{\alpha_{i-1}}\alpha_i\otimes(\alpha_i,-)$. The first factors are obtained from the roots by a unit triangular matrix, whence
\displaybox{m_u=\det\big((\alpha_i,\alpha_j)\big)=[D_u:\textstyle\sum_i\ZZ\alpha_i]^2\det D_u.}
If $3\mid |C_u|$ and $r\le5$, the moving characteristic polynomial is $\Phi_3^2$ or $\Phi_3^2\Phi_2$, so $m_u=9$ or $18$. Thus $\det D_u=1$ in rank four or $2$ in rank five, contrary to the Hermite bound for an even positive lattice.

Finally let $R=E_8$, $4\mid\exp C_u$. Then $5\le r\le6$ and $16\mid |C_u|$. Since at least two distinct cyclotomic factors of $2$-power order occur, $v_2(m_u)\le5$. No odd prime divides $m_u$, since another factor of degree at least two would give $r\ge7$. The orthogonal complement of $D_u$ is even of rank two or three, with the same determinant, hence $\det D_u\ge3$. This contradicts $|C_u|=m_u/\det D_u\ge16$.
\end{proof}

\subsection{The single \texorpdfstring{$E_6$}{E6} at two}\label{sec:all-residue-sub5}
Suppose $y$ is even. In type $E_6$ the scale $3Q$ is even on $P$, so some $A_g(P)$ has order divisible by four by Subsections~\ref{sec:all-residue-sub2}--\ref{sec:all-residue-sub3}. Put $D_g=R\cap W_{\rm mov}$, $d_g=\det D_g$, $e_g=[P\cap W_{\rm mov}:D_g]$, and $m_g=|\det(1-g)_{\rm mov}|$. Then
$|A_g(P)|=m_g e_g/d_g$.
Indeed projection of $P$ to this space is $D_g^\vee$. We have $e_g=1,3$ and $m_g\le2^r$ for $r=\dim W_{\rm mov}$. If $r\le3$ and $e_g=1$ even the small-rank minimum determinants of even positive lattices, namely $2,3,4$, make this impossible. For $e_g=3$, the determinant of $P\cap W_{\rm mov}$ would be $d_g/9\le2^r/12$, impossible by its minimum squared norm at least $4/3$ and the Hermite bounds in ranks one through three. Thus $n\ge5$ is excluded.

If $n=4$ and the line group lies in the Weyl group, the pointwise stabilizer of the fixed space is parabolic. In particular $D_g$ is generated by a subset of a simple basis, after conjugation, since the moving space is spanned by roots of this parabolic subgroup. In rank four the possible determinants are $4,5,8,9,12,16$. Since $e_g$ is odd, $A_g(P)$ has order of valuation $v_2(m_g)-v_2(d_g)$. By Carter's determinant calculation above $m_g/d_g$ is an integral square. Consequently $m_g\ge4d_g$, so $r=4$, $D_g=D_4$ and $g=-1$ on this subspace.

No root of $E_6$ is perpendicular to this $D_4$. To verify this, label the five-vertex chain consecutively and attach vertex 6 to 3. The unique simple $D_4$ uses vertices $2,3,4,6$. For an orthogonal vector with coefficients $a,b$ at vertices 1 and 5, those at $2,3,4,6$ are $a+b/2,a+b,b+a/2,(a+b)/2$. In particular $a,b$ are both even, and the square is $a^2+b^2-ab$. Thus every Weyl element fixing the moving $D_4$ pointwise is trivial, by the same parabolic subgroup theorem. This applies to each disjoint meridian $h$ over a general point of the associated codimension-two centre by Subsections~\ref{sec:all-exceptions-sub2}--\ref{sec:all-exceptions-sub3}. The angular argument in Subsection~\ref{sec:all-exceptions-sub4} therefore bounds the joint rank of all evaluations on that star divisor by one. This contradicts the trace identity because the divisor has dimension two. In this argument $g$ cannot occur at a nonlinear tangency since those move at most two directions. The Weyl hypothesis in the four-dimensional base case holds in particular when the gluing to the fixed part has index three, since the diagram acts nontrivially on the discriminant group while the fixed part is pointwise fixed.

\subsection{Canonical residues for a single \texorpdfstring{$E_7$}{E7} or \texorpdfstring{$E_8$}{E8}}\label{sec:all-residue-sub6}
Suppose the line group contains the even Weyl group, as in Section~\ref{sec:all-groups}. The fundamental group of a general punctured pencil maps onto it, by the star surjectivity of Section~\ref{sec:all-radonhigher} and the hyperplane section theorem for the complement. We first obtain a more precise form of Subsection~\ref{sec:all-residue-sub2} for $\Lambda$. For inertia $g$, set $D_g=R\cap(g-1)W_\QQ$, $d_g=\det D_g$, $m_g=|\det(1-g)_{\rm mov}|$, and
$A_g^{\rm eff}=D_g/(g-1)P$.
The denominator is contained in the numerator since the Weyl action on $P/R$ is trivial. This is the image of $A_g(R)$ in $A_g(P)$. The pairing of Subsection~\ref{sec:all-residue-sub3} with coefficient $Q$ induces on this image a perfect alternating pairing. Indeed on $A_g(R)$ its radical is the kernel of the map to $A_g(P)$, by the perfect pairing between these two finite groups, and $R$ is even. Since the projection of $P$ to the moving space equals $D_g^\vee$, its order is $m_g/d_g$.

For the systems in this subsection $H^1(C^o,P)$ is torsion-free. Indeed $R$ has no coinvariants for the even Weyl group. For each simple root $\alpha$ use another simple root $\gamma$ adjacent to it and a third $\beta$ orthogonal to $\gamma$. Then $(s_\alpha s_\beta-1)\gamma=\alpha$. Such a $\beta\ne\alpha$ exists in each diagram in question. Dualizing gives no fixed elements in $P\otimes\QQ/\ZZ$, proving the claim by the long exact sequence. Hence the exceptional map on $\Lambda$ from Subsection~\ref{sec:all-residue-sub2} gives canonical integral classes in $H^1(C^o,P)$.

For $E_7$ these classes all come from $H^1(C^o,R)$. To see this, reduce them to $H^1(C^o,P/R)$, with constant coefficients $P/R=\FF_2$. At an ordinary nonlinear tangency the residue is zero because the moving space is an $A_1$ or $A_2$ root span and meets $P$ only in the root lattice. For $A_1$ this uses the minimum squared norm $3/2$ of $P$, and for $A_2$ its odd determinant. Rational parabolicity means a local representing vector lies in this moving space. The other punctures correspond to lines from $b$ to the fixed finite set of bad points $z$ of a fixed general primal plane. As $b$ varies on the open where the punctures remain distinct, each of these punctures is individually marked by $z$. Its positive meridian is preserved up to conjugation. Thus its residue with constant coefficients has trivial monodromy. The exceptional map is natural in families by its Gysin and Leray construction. The lattice $\Lambda$ has no trivial quotients, also over this open of the plane by integral generation and the hyperplane section theorem. Thus all these residues are zero as well. Since puncture residues detect first cohomology of the punctured sphere with constant coefficients, the claimed lifting follows. For $E_8$ we have $P=R$ to begin with.

Consequently the local residues
$\rho_z:\Lambda_b\longrightarrow A_g^{\rm eff}$
are canonical. Indeed we take the residue with coefficients in $P$, which is independent of the lift to $R$. Their local pairings sum to $\pm\lambda/y$ modulo integers. This follows from the integral $R$-lift and the relative cup calculation of Subsection~\ref{sec:all-residue-sub3}. These maps also vary naturally when the plane is allowed to move. More explicitly, over the open family of triples $(b,z,\Pi)$ with $\Pi$ a good primal plane through $b,z$, the local coefficient group at $bz$ is pulled back from the smooth bad-line divisor. It is computed on a small transverse circle to that divisor. A change of transverse parameter or of a base point on the circle changes transport only by a power of $g$, which acts trivially on the coinvariants. The exceptional map is functorial for transport in this family, using the exceptional section on the relative blowup and the integral direct image over ordinary lines. Equivalently one restricts the Leray map on the open star to a pencil. In particular every loop with $b$ fixed acts trivially on the image of $\rho_z$, since its action on the source $\Lambda_b$ is trivial. Since planes through a general pair $b,z$ form an irreducible family, this statement holds for loops in a sufficiently small Zariski open of the pair incidence without recording the plane. Indeed a dense smooth open of the projection has connected fibres and gives a surjection on fundamental groups by stratified local triviality. Shrinking the target open does not lose any monodromy of a local system defined on the original smooth open.

\subsection{The two-dimensional binary quotient}
Assume now $y=2$, $2\mid d_2$. Write
$V_0=(\Lambda/2\Lambda)/\operatorname{rad}(\lambda\bmod2)$.
Only the first elementary plane survives on $V_0$, so it has dimension two. It is simple, since any invariant line over $\FF_2$ would be fixed pointwise and the perfect alternating pairing would supply a trivial quotient. The image is $C_3$ or $S_3$. Its nontrivial meridians are exactly the discriminant components carrying an odd formal weight by Subsection~\ref{sec:parabolic-sub1}. These components are all hyperplanes by Section~\ref{sec:all-groups}. There are at least two distinct such hyperplanes, since a single meridian of a hyperplane cannot support a nontrivial local system. In fact the sum of moving ranks on $V_0$ is at least four by the parabolic rank formula. The meridian at an ordinary node contributes one when its weight is odd. At an additive component this rank counts the odd members of its formal pair.

On a fixed general plane let $b$ vary. By Subsection~\ref{sec:all-residue-sub6} the kernel of the combined residue map lies in the integral inverse image of the radical modulo two, so $V_0$ is a quotient of its image. All nonzero targets are indexed by the individual fixed bad points $z$ of this plane since the ordinary tangent groups $A_g^{\rm eff}$ vanish. Filter the image by the successive kernels of its coordinate projections. Each subquotient embeds in one $\rho_z(\Lambda)$, so $V_0$ is a composition factor of $\rho_z(\Lambda)$ for at least one such point. This assertion is about the monodromy in $b$ on the plane. The target local system is pulled back from the line of directions at $z$, since it depends only on $bz$. Therefore every odd-weight hyperplane passes through $z$, since a general meridian of a line not through $z$ projects to a contractible loop in the good direction set. The plane is general, so the point is its intersection with the fixed linear codimension-two space $Z$ obtained by intersecting any two of these hyperplanes. Every other odd-weight hyperplane contains $Z$, and the divisor of lines meeting $Z$ carries the residue whose image has $V_0$ as a composition factor. We call $Z$ its centre. To justify the last identification, a general plane misses the intersection of $Z$ with any other distinct codimension-two centre, and with the bad higher-codimension strata.

For the single blocks $E_7$ with $n=4$ and $E_8$ with $n=5$, \eqref{eq:all-residue-1} gives $r=\rk(g-1)\le5$. The minimum determinants of even positive definite lattices in ranks $1,\ldots,5$ are $2,3,4,4,4$. Thus $m_g/d_g\le 2^r/d_g\le8$ for a nontrivial inertia. Since $A_g^{\rm eff}$ has a perfect alternating pairing, its order is a square, hence $1$ or $4$. An image admitting $V_0$ as a composition factor has order at least four. At this puncture $|A_g^{\rm eff}|=4$, the map $\rho_z$ is surjective, and the action on this group with $b$ varying is the action on $V_0$. Indeed $A_g^{\rm eff}\simeq\FF_2^2$ by the perfect alternating pairing. Its composition factor $V_0$ already has order four, so $A_g^{\rm eff}\simeq V_0$ as a monodromy module. The action for fixed $b$ and variable $z\in Z$ is trivial by the last paragraph of Subsection~\ref{sec:all-residue-sub6} and surjectivity. Here the surjectivity persists over the open pair incidence. Indeed the point selected in the general plane is its intersection with the fixed $Z$, and these intersections are dense in $Z$. The image order is locally constant under transport. This proves triviality for fixed $b$ on $A_g^{\rm eff}$ alone.

\subsection{A local bound on the number of odd entries}\label{sec:all-residue-sub8}
Continue with $y=2$, assume all formal weights are powers of two, and assume $W\cap L=R$, which holds for $E_8$ and for $E_7$ with gluing index two. Let $Z$ be a codimension-two centre whose incident-line meridian is nontrivial. Write $u$ for the number of odd formal entries in the cluster at $Z$, counted with multiplicities. We have
$u\le6$.
The meridian acts nontrivially on $W$, a summand of the rational second cohomology of the transverse line family. Proposition~\ref{prop:toric-meridian} excludes both an affine part of dimension at most one and a nontrivial torus. The defect bound in Proposition~\ref{geo:movrank} therefore makes the affine part a two-dimensional vector group. By Subsection~\ref{sec:all-local-sub2}, the cluster sum map $s:E\to V_{\ZZ}$ has image $V_{\ZZ}=sE$ of rank four, and the kernel $K$ embeds in $W\cap L$ with its induced triangular pairing $B$. Thus $B(K,K)\subseteq 2\ZZ$.

Modulo two the triangular pairing on $E$ factors through a nonsingular, possibly nonsymmetric, pairing on a quotient $E_0$ of dimension $u$. Indeed for each local moving summand $U_i$ let $N_i$ be the kernel of the reduced pairing with $\Lambda/2\Lambda$. The off-diagonal terms vanish on these subspaces in either argument. In the diagonal terms $B_i(v,w)=\lambda((T_i-1)^{-1}v,w)$ the right radical is exactly $N_i$ because the inverse lifts can be taken in $\Lambda$ and traverse it. The left radical is the same by the skew formula. The elementary divisors of $U_i\times\Lambda$ are precisely the formal entries. Thus taking the quotient by $N=\bigoplus N_i$ gives the stated dimension and nonsingularity by triangularity.

Let $h$ be the dimension of the image of $N$ in $V_{\ZZ}/2V_{\ZZ}$. The projection of $K/2K$ to $E_0$ is totally isotropic of codimension $4-h$ there, by exactness of the sum sequence modulo two. The image has dimension $u-4+h$ and lies in its left annihilator, of dimension $4-h$ by nonsingularity. Hence $u\le8-2h$. If any even formal entry occurs, $h\ge1$ because each $U_i$ is saturated in $\Lambda$ and hence in $V_{\ZZ}$. Otherwise every entry in the cluster is one. Each diagonal block then has determinant of absolute value one. For the radial monodromy $M_Z$ the determinant formula of Subsection~\ref{sec:all-local-sub2} gives
\[
 |\det K|=\frac{|\det((M_Z-1)|_V)|}{|\det(\lambda|_{V_{\ZZ}})|}\le 2^4 .
\]
Here $|\det((M_Z-1)|_V)|\le 2^4$ by quasi-unipotence, and $|\det(\lambda|_{V_{\ZZ}})|\ge1$ by integrality and nondegeneracy. If $u\ge7$, then $3\le\rk K=u-4\le4$. Dividing its form by two gives an even positive lattice, of determinant at least four in either rank. Thus $|\det K|\ge 2^{u-4}\cdot4>16$.

In particular for $d_2$ even and all weights powers of two, the total number of odd entries is at most six, since the binary quotient argument places every odd-weight component at the single carrying centre.

\subsection{Rank five for the carrying inertia}\label{sec:all-residue-sub9}
Here $y=2$, and a carrying point means the puncture with residue surjecting onto the copy of $V_0$ in the binary quotient argument. For $E_7,n=4$ and $E_8,n=5$ its inertia $g$ has moving rank four or five. The moving lattice $D_g$ has a simple parabolic basis by the pointwise stabilizer theorem. For $r\le3$, $m_g/d_g\le2$, so $r\ge4$. If $r=4$, then $16\ge m_g=4d_g\ge16$, giving $D_g=D_4$ and $g=-1$ on that space. Here $D_4$ is the only rank-four simply laced parabolic with determinant four, and equality in $\prod_\zeta |1-\zeta|\le 2^r$ on the moving eigenvalues requires every $\zeta=-1$. If $r=5$, $m_g=4d_g\le32$, so the possible parabolics of rank five and determinant at most eight are $A_5,D_5,D_4+A_1$. The elliptic element in $A_5$ is a six-cycle, giving $m_g=6$ and no residue. In $D_5$ an elliptic signed permutation has only negative cycles, each contributing two to the determinant. We need four cycles, hence a negative two-cycle and three negative singletons. In $D_4+A_1$ we necessarily have minus the identity.

In $E_7$ the $D_5$ case is impossible. The perpendicular rank-two lattice has determinant $2j^2/4$ for $j$ the index of the orthogonal direct sum, with $j\mid4$ by primitivity. Evenness and the rank-two minimum force determinant eight. It contains at most one root axis since a full-rank pair of roots has determinant at most four. Every non-angular disjoint meridian fixes $D_5$ pointwise, so is generated in this pointwise stabilizer by the perpendicular reflections. There is a nonzero line in the fixed plane perpendicular to all those roots. Its span is preserved by transport along the incident-line divisor if one root axis exists. If there is none, use the whole fixed plane. The specialized evaluations in this subspace have only angular monodromy at fixed $z$. By Subsection~\ref{sec:all-exceptions-sub4} their derivatives for fixed $b$ and variable $z$ land in the annihilator of the hyperplane spanned by $b$ and $Z$, which is constant because $Z$ is linear. They are therefore constant by simplicity of the abelian fibre. The specialized trace identity then has at most one nonzero summand in an adapted orthonormal basis. Its square vanishes, contrary to positivity of the square of the hyperplane class on the surface.

\subsubsection*{The two rank-five possibilities for \texorpdfstring{$E_8$}{E8} in base dimension five}
We exclude both if $d_2d_3\le4$. For fixed very general $b$ the incident directions form a linear $\PP^3$ identified with $Z$. On a connected finite cover trivializing the specialized labels the trace identity restricts with $H$ pulled back from this $\PP^3$. Work on a resolution and divide all integrals by the degree over $\PP^3$. In particular the active label space has dimension at least three by the same argument as \eqref{eq:all-residue-1}. It is exactly the three-dimensional fixed space $U=W^g$. The joint evaluation has rank three by positivity of this trace and the ample class on the finite normalization.

Use the actual dual evaluations for labels $x/2$, $x\in R$, which are additive and integral by the tangency divisibility. Their differentials depend only on the projection $v$ of $x$ to $U$, and their squared lengths for the trace formula are $Q(v,v)/2$. At fixed projection there are at most four values. Differences of lifts lie in $D_g$ and $(g-1)R$ vanishes on specialization. Thus the translations between lifts factor through $D_g/(g-1)R=A_g^{\rm eff}$, of order four. One may take as a cover the normalization in the field of the specialized label modulo $(g-1)R$, so this counts the degrees needed for integrality even when different lifts of a projection have different evaluations. Transport fixes $g$ by the oriented normal circle and acts by isometries of the fixed and moving lattices.

Denote the normalized moments in Subsection~\ref{sec:all-Ecases-sub2}, on this divisor of dimension three, by $F_j(v)$, using the same denominators $5\cdots(6-j)$. Thus if the specialized orbit of the chosen lift has size $a$ then $aF_j(v)d_1\cdots d_j$ is integral. This follows directly by pushing the linear cut to the very general abelian variety, as in that section. The Khovanskii--Teissier inequalities give
$F_2(v)\le\tfrac54 F_1(v)^2$.
For three orthogonal projected axes $v_i$ of the same trace squared length $l$, put $\mu_i=F_1(v_i)/l$. The trace on the three-space gives $\sum_i\mu_i=1$ by contraction with the inverse polarization. Each $\mu_i$ is positive. Indeed a vanishing first moment would make that evaluation constant by positivity, removing a direction from the restricted trace and forcing $H^3=0$ as in \eqref{eq:all-residue-1}.

In the $D_5$ case use the ordinary coordinate realization in $E_8$, with $D_5$ the first five coordinates and the perpendicular $D_3$ the last three. Indeed the two possible simple $D_5$ diagrams are interchanged by the longest element of the containing $E_6$, and the coordinate subsystem is parabolic, by intersecting its real span with the roots. The fixed lattice is $D_3$, whose isometries permute the coordinate axes since they are the only three axes of squared norm one in the dual lattice. The projected lattice is $D_3^\vee$ by unimodularity.

Take $v_i$ the last three coordinate units, so $l=1/2$. For a lift add a fixed coordinate unit on a moving negative singleton. The orbit of the lift modulo $(g-1)R$ has size at most $2s$ for an orbit of $s$ fixed coordinate axes. We justify this orbit bound. The centralizer on $D_5$ consists of signed permutations preserving the cycle lengths. In
$D_5/(g-1)D_5^\vee$
the differences between the three singleton units give the three distinct nonzero classes. Indeed modulo two on the three singleton coordinates, $(g-1)D_5^\vee$ projects into the span of the all-ones vector. The three differences are therefore distinct and nonzero. The quotient is exactly $A_g^{\rm eff}$, on which transport for fixed $b$ is trivial by surjectivity of $\rho_z$. Thus the singletons cannot be permuted, and a sign change adds twice a singleton, which is in $(g-1)D_5^\vee$. Projection of $R$ onto $D_5^\vee$ is surjective. This proves the orbit bound. First-moment integrality forces $\mu_i\ge 1/s$, so there is just one orbit and $\mu_i=1/3$. Then $a d_2F_2\le6\cdot2\cdot(5/4)(1/6)^2<1$, hence every coordinate evaluation has rank one.

In the $D_4+A_1$ case the perpendicular is $A_1^3$. Indeed the simple $D_4$ is unique up to conjugacy, and its coordinate model has perpendicular $D_4$ on whose roots the Weyl group is transitive. Orthogonality to one of those roots leaves three orthogonal root axes. Here take $v_i$ the three half-roots generating the projected lattice $(A_1^\vee)^3$. Their squared lengths in the trace are $l=1/4$, and each orbit including torsion ambiguities has size at most $8s$ for an orbit of $s$ axes. Thus $\mu_i\ge1/(2s)$ by first-moment integrality. All three axes are active, so there is either one orbit with $\mu_i=1/3$, or a singleton and a pair with respective values $1/2$ and $1/4$. In all cases $F_1\le1/8$, whence $a d_2 F_2\le24\cdot2\cdot(5/4)(1/8)^2<1$. Again every axis has rank one.

In both cases use orthonormal trace coordinates $x_1,x_2,x_3$ along these axes. The third moment is exactly
$F_3=x_1^2x_2^2x_3^2$.
Indeed a wedge of three pulled-back holomorphic forms uses each axis exactly once if nonzero, since each axis has rank one. Pairing with its conjugate gives the displayed monomial up to a scalar. The trace recursion in Subsection~\ref{sec:all-Ecases-sub2} still applies on the divisor in degrees up to three, since the same trace identities hold after restriction and the normalized top integral of $H$ is one. Thus $\Delta^3 F_3=2^3 3!$, fixing the coefficient to be one.

For $D_5$ take a signed half-sum of the three fixed units. Its projection has eight possible signs, hence its lift modulo $(g-1)R$ has at most $8\cdot4=32$ values. Each $x_i^2=1/8$, so
$0<a d_2d_3 F_3\le32\cdot4/512<1$,
contrary to integrality.

For $D_4+A_1$ take a sum of the three fixed half-roots with arbitrary signs. Its $Q$-square is $3/2$. In the discriminant gluing of $E_8$ the moving lift must therefore have $Q$-square $1/2$ modulo $2\ZZ$. In the discriminant group of $D_4+A_1$ there is just one such class, represented by half the root $t$ of the moving $A_1$, since all three nonzero $D_4$ classes have square one modulo two. Thus one can choose the integral lift obtained by adding $t/2$. Transport preserves the two factors of the moving lattice and hence the axis of $t$. A sign change of $t$ adds an element of $(g-1)R$, since $g=-1$ on the moving space and $R$ projects onto $(D_4+A_1)^\vee$. Consequently the orbit of this lift modulo $(g-1)R$ has at most eight values. Each $x_i^2=1/4$, giving
$0<a d_2 d_3 F_3\le8\cdot4/64<1$.
This completes the exclusions.

\section{Arithmetic for one exceptional block}\label{sec:all-Earithmetic}

We obtain the finite list of nonprincipal exceptional cases in Subsection~\ref{sec:all-Earithmetic-sub8}. The integral lift in Lemma~\ref{lem:exc-lift} applies also to the principal case and to triality.

Assume $n\ge4$, $d>1$ and a single exceptional block. Here $l=6,7,8$ is the rank of the exceptional system, $r=b_2(X)$, and $g$ the common weight of the nonlinear tangent roots. We take their lattice to be $\sqrt g R$, where $R$ has roots of square two. The sign on this lattice in parabolic cohomology is negative. The dimension bound in Section~\ref{sec:all-lift} gives $4\le n\le l+1$.

We first bound the primary groups and the moments. For $n\ge6$ the elementary divisors of the common target give a short list before the index test. For $n=4,5$ we determine the possible indices by finite differences. In all counts we retain a tuple once if the auxiliary moment coefficients, local forms and index polynomial exist, irrespective of the number of choices for them.

\subsection{Finite groups and the index}
Use the notation of Section~\ref{sec:all-ineq}. Set
\displaybox{K=\Lambda^\#/\Lambda,\quad G=K^\Gamma,\quad k=|G|,\quad
 S=G^\perp,\quad J=|S|=d^2/k,\quad
 M=\exp S,\quad q_0=\exp(S/(G\cap S)).}
Let $d_i,e_i$ be the rational elementary divisors of the alternating form on $\Lambda,\Lambda_S$, respectively, ordered by divisibility. Then
\displaybox{d_1=1,\quad d=\prod d_i,\quad \prod e_i=k/d.}
On each prime, the negative elementary levels of $e_i$ encode $S/(G\cap S)$, and the positive ones encode $G/(G\cap S)$, each level occurring twice. Indeed the dual of $\Lambda_S$ is $\Lambda_G$, and their intersection is the inverse image of $G\cap S$. Take the two quotients by this intersection and compute in a symplectic elementary basis. The highest denominator is $q_0$.

Write $E_i=\operatorname{num}(e_i)>0$ in lowest terms. The index of every topological line class of fibre multiplicity $a$ is divisible by
\displaybox{I(a)=\prod_i \frac{E_i}{\gcd(E_i,a)}.}
Lift the translations of $G$ to connection-preserving maps as in Section~\ref{sec:arithmetic}. The curvature can be averaged over the finite group, since its cohomology class is fixed. Indeed each translation is symplectic and fixes the Néron--Severi plane by finite order and the fibre degree. The image of its difference from the identity on $H^2(X,\QQ)$ has type $(1,1)$, so the translation also fixes the orthogonal complement. The commutator on $G$ is the kernel pairing raised to $a$, since on a smooth fibre one can further make the curvature translation-invariant by a finite-group-invariant change of connection. In the equivariant index, both kernel and cokernel have the prescribed central action. Let $R_a$ be the radical of the commutator and $U_a$ the inverse image in $G$ of a maximal isotropic subgroup of $G/R_a$. The lifts of $U_a$ commute. Their character spaces with the prescribed central action are permuted by $G$, and the stabilizer of any such character is $U_a$ by maximality. Thus each dimension, and also the virtual dimension, is divisible by $[G:U_a]=|G/R_a|^{1/2}$. On a plane of elementary order $E_i$ raising the pairing to $a$ reduces the order by $\gcd(E_i,a)$, proving the formula.

For $p>3$ one has
$v_p(I(1))\le v_p(n+1)$.
Indeed for the rigidified class of multiplicity $b\mid 2$, twisting by all base lines gives the progression $b^2h/2+b\ZZ$ in the variable $z=q(x)/2$. Since $12h$ is integral this progression is dense in $\ZZ_p$, so apply the divisibility by $I(b)$ at $P(0)=n+1$. No such conclusion is assumed at two or three.

\subsection{The primitive topological class}
In this subsection we allow $d=1$ and any variable summand $W$. Write $L$ for the integral parabolic lattice modulo torsion, $W_0=W\cap L$, $T=L\cap W^\perp$, and $H=L^\vee\cap W^\perp$. All elements of $H$ lift integrally and can be taken orthogonal to the rational Picard plane, by the fixed-part theorem and subtraction of the section degree times the base class.

Let $\theta_2$ be the rigidified symmetric line class of fibre multiplicity two.
\begin{lemma}[Integral class of fibre multiplicity one]\label{lem:exc-lift}
Assume that $W_0$ is even. There exists $\eta\in H$ such that $(\eta,x)\equiv(x,x)\bmod 2$ for all $x\in L$.
For every such $\eta$, using the preceding lift, $(\theta_2+\eta)/2\in H^2(X,\ZZ)$.
\end{lemma}
\begin{proof}
Write $\mathcal P$ for the rigidified Poincaré bundle. By Section~\ref{sec:torsor}, the line bundle of class $\theta_2$ restricts to $(1,\lambda)^*\mathcal P$ on the smooth locus. For any local symmetric rigidified representative $M$ of $\lambda$, the theorem of the square gives
$(1,\lambda)^*\mathcal P\simeq[2]^*M\otimes M^{-2}\simeq M^2$.
Thus the square roots are the symmetric representatives of $\lambda$, a torsor under $A^\vee[2]$.

On the punctured line the first Leray coefficient of the mod-two reduction of the rigidified doubled class is the cocycle of the choices of symmetric square roots. Indeed take local rigidified symmetric representatives on contractible charts of the punctured line. The quotients on overlaps are rigidified two-torsion bundles on the fibres. In the Kummer sequence these are precisely the mixed Čech cocycle for the doubled class, with rigidification eliminating the base ambiguity. The choices are quadratic refinements of the alternating form, also for a degenerate form modulo two. Fix a quadratic refinement $Q$ and use the left action on the dual coefficients. For $c(g)=gQ-Q$ we have
$c(T_i)(T_i a)=Q((T_i-1)a)+\lambda(a,T_i a)\pmod 2$.
As $c(T_i)$ annihilates the fixed subspace, write $c(T_i)=(T_i-1)z_i$ in the dual coefficients modulo two.
Put $x_i=P_i(T_i-1)a_i$ and suppose $\sum_i x_i=0$.
Apply \eqref{eq:parabolic-2} of Section~\ref{sec:parabolic} with the dual cocycle in the first argument. The diagonal terms and the partial sums are
\[
 z_i((T_i-1)a_i)=c(T_i)(T_i a_i),\qquad
 \sum_{j<i} P_jc(T_j)=P_iQ-Q.
\]
Consequently the pairing modulo two equals
\[
 \sum_i\bigl(\lambda(a_i,T_i a_i)+Q(x_i)\bigr)
 =\sum_i\lambda(a_i,T_i a_i)+\sum_{j<i}\lambda(x_j,x_i).
\]
The last equality follows by expanding $Q(\sum_i x_i)=0$. This is the diagonal of the integral form modulo two.

The primal complex ends in a surjection of free abelian groups, so every mod-two middle class is the reduction of an integral class, including possible torsion in the integral middle group. The pairing of the primal and dual parabolic groups over the field is perfect by relative Poincaré duality. Saturation identifies the mod-two complexes with the parabolic ones. The diagonal of the integral form vanishes on the torsion, so the mod-two cocycle is the reduction of an element of $L^\vee$. More explicitly the diagonal modulo two is additive, because the integral form is symmetric. It factors through $L/2L$, so one lifts its values on a basis of $L$ to an integral functional. The mod-two reductions of this functional and of the cocycle pair equally with every primal class. Perfectness identifies the two reductions. Since $W_0$ is even and primitive in $L$, that element can be adjusted by twice an integral functional to vanish on $W_0$, giving $\eta$. If $\eta,\eta'$ are two such choices then $(\eta-\eta')/2\in L^\vee\cap W^\perp=H$.

On the smooth open the same mod-two equality follows by surjectivity on fundamental groups from the general punctured line, for crossed homomorphisms. Both reductions restrict to zero on the fibres. Their first Leray terms agree by the cocycle calculation. Thus their difference lies in $F^2H^2(X_U,\FF_2)=f^*H^2(U,\FF_2)$, where $U$ is the smooth base and $X_U=f^{-1}(U)$. The section annihilates both reductions and hence this difference. The mod-two kernel of restriction to this open is generated by divisorial classes by purity. The boundary classes are pullbacks from the base by generic reduced irreducibility and equidimensionality. Restricting again to the section kills that possible discrepancy. This proves the required divisibility in integral cohomology by the coefficient sequence.
\end{proof}

\subsection{Parameters and bounds}\label{sec:all-Earithmetic-sub3}
Let
\displaybox{H_0=12h=\sum s_i,\qquad T_0=12Mt=\sum M/s_i,\qquad
 N=4n+l+r-2,\qquad U=(n+1)!/A_n(r).}
The $s_i$ are the formal weights. There are at least two occurrences of $g$ from a nonlinear component. At each prime dividing $M$ there are at least two occurrences of its highest valuation. Otherwise on $p^{v_p(M)-1}K_p$ exactly one local meridian acts nontrivially, contradicting the product relation. The bottom count of entries prime to $p$ is at least $4\#\{i:p\nmid d_i\}$. On the nondegenerate quotient of the fibre polarization modulo $p$, moving images generate by saturation and integral generation, there are no invariants by duality, and the total of local moving ranks is the bottom count. The parabolic complex over the field gives the bound. At two this count is even if the bottom dimension is two or four, by the permutation sign argument in Subsection~\ref{sec:parabolic-sub1}.

We have $N<6(n+3)$ by Section~\ref{sec:all-ineq}, since $d>1$. Multiplying the two leading-coefficient inequalities of that section and using $12\sqrt{ht}\ge N$ gives
\displaybox{k\le K_0(r,N):=\left\lfloor U^2 (12/N)^{2n}\right\rfloor.}
If $N>6(n-1)$, then $z\mapsto\binom{z+(n-1)/2}{n}$ is positive and increasing for $z\ge N/12$. Proposition~\ref{prop:two-vectors}(c) gives $k\binom{N/12+(n-1)/2}n^2\le(n+1)^2$. Moreover,
\displaybox{k H_0^n\le U d\,12^n,\qquad d T_0^n\le U(12M)^n .}
Let $\kappa(r,N)$ be the integer part of the smaller of the applicable upper bounds on $k$. Set $r_*=4$ for $n=4,5$ and $r_*=5$ for $n\ge6$. Write $N_*=4n+l+r_*-2$, $U_*=(n+1)!/A_n(r_*)$ and $\kappa_*=\kappa(r_*,N_*)$. Since $A_n(r)$ is increasing, these give uniform upper bounds. For $n=4,5$ the count in Subsection~\ref{sec:all-Earithmetic-sub7} uses the weaker bound $r\ge4$. We impose $r\ge5$ before applying the geometric restrictions.

In the notation of Section~\ref{sec:all-residue} let $\delta$ now denote the upper bound for the product of the discriminant exponent and the effective residue exponent. Thus for $l=6,7,8$, respectively,
\displaybox{(\delta_6,\delta_7,\delta_8)=
\begin{cases}
(6,4,6)& n=4,\\
(6,4,2)& n\ge5.
\end{cases}}

Taking $\delta=\delta_l$, we have $g\mid\delta$ and $q_0\mid g\delta$. Since $g\delta S\subset q_0S\subset G$, we have $\exp(g\delta S)=M/\gcd(M,g\delta)\mid k$.

For the common evaluation lattice of Section~\ref{sec:all-ineq}, write $D_0=\prod\epsilon_i$. The third root moment is positive and at most two, giving
\displaybox{\epsilon_1\epsilon_2\epsilon_3\ge 1/2,\qquad
 \epsilon_1\le 1/g,\qquad \epsilon_3\ge\sqrt{g/2}.}
Consequently, with $C_2=(6,8,12)_l$, take
\displaybox{C^2=\max\big\{g^{n-3}/2^{n-1},\,\mathbf 1_{n=4}(C_2/8)^2\big\}.}
The divisor bound \eqref{eq:all-ineq-12} of Section~\ref{sec:all-ineq} gives $D_0\ge C$. The same inequalities also give $D_0\ge2^{-n/3}$. From \eqref{eq:all-ineq-11} there we get
\displaybox{k\ge C^2 g^2 M/\gcd(M,g),\qquad
 D_0=\frac{d}{g^n|gS|}\le \frac{k g^{n-2}}d,\qquad
 H_0^n\le U 12^n g^{n-2}/C .}
In the second inequality use $S[g]\subset K[g]$ and $d_1=1$. The two required occurrences of each maximal valuation give
\displaybox{H_0\ge N+2\sum_{p^m\Vert M}(p^m-1).}
Indeed $s-1\ge\sum_{p^j\Vert s}(p^j-1)$ termwise, by expanding the product of $1+(p^j-1)$. For each $g\mid\gcd(C_1,\delta)$, where $C_1=(24,36,60)_l$, take the positive multiples $M$ of $g$ satisfying
\[
 \frac{M}{\gcd(M,g\delta)}\le\kappa_*,
 \qquad C^2gM\le\kappa_*,
 \qquad C^2\left(N_*+2\sum_{p^m\Vert M}(p^m-1)\right)^{2n}
 \le (12^n U_*g^{n-2})^2 .
\]
For $g=1$ this includes $M=1$.

\subsection{Elementary divisors and multiplicities}
We give the remaining conditions prime by prime.

\begin{enumerate}
\item For a prime $p$ use the notation $m=v_p(M)$, $u=v_p(g)$, $c=v_p(k)$, $x_i=v_p(d_i)$, $y_i=v_p(e_i)$. Only primes dividing $6M(n+1)$ need be considered. Indeed an omitted prime has $S_p=0$, hence $G_p=K_p$, and is excluded by the bound on $v_p(I(1))$. If $m=0$ one has $x_i=y_i$ with sum $c/2$.
\item Otherwise $y_i$ are weakly increasing and include zero by the direct unimodular first plane of $\Lambda$. Put $a=\sum x_i=c-\sum y_i$, $j=2a-c=v_p(J)$, $f=\sum\max(y_i,0)$. Then $2f\le c$, $f\le v_p(n+1)$ when $p>3$, and $m\le c-2f-y_1$ since $p^{c-2f}$ is the order of the $p$-part of $G\cap S$. Also $y_1\ge-u-v_p(\delta)$, $y_1\ge-m$, $x_1=0$, $x_n\ge m$. The two inclusions $\Lambda\subseteq\Lambda_S\subseteq p^{-m}\Lambda$ locally give $x_i-2m\le y_i\le x_i$, and $\Lambda_S\subseteq\Lambda^\#$ gives $y_i\ge-x_{n+1-i}$. Use $2\sum\max(x_i-m,0)\le c$ since $MK\subset G$. The bound $y_i\ge-x_{n+1-i}$ follows by restriction from $\Lambda^\#$, whose ordered levels are $-x_n,\ldots,-x_1$.
\item For $m=1$, the restriction of the kernel pairing to $K[p]$ is supported on the elementary planes at level one. Thus $S_p$ projects to dimension at least $j-2\#\{i:x_i>1\}$ in a symplectic space of dimension $2\#\{i:x_i=1\}$. The rank of the restricted form there is $2\#\{i:y_i=-1\}$. A subspace of dimension $a$ in a symplectic space of dimension $2b$ has radical of dimension at most $2b-a$. Thus $j-2\#\{i:x_i>1\}\le\#\{i:x_i=1\}+\#\{i:y_i=-1\}$.
\item Write $C_1=(24,36,60)_l$. The first and second moment divisibilities apply with both sets of elementary factors $d_i/g$ and $g e_i$. For an initial third-moment test the product of the first three factors times $2(9-l)^5$ is integral. Indeed in types six and seven, with $c_0=9-l$, the third moments obey $R+aB=2$, with $a=6,2$ respectively. A minuscule weight multiplied by $c_0$ is in the root lattice, so its integral third moment uses at worst the multiplier $c_0^6$ and an extra sign count of two in type six. Multiply the equation by $c_0^5$ and use the two divisibilities. For rank eight $R=2$.
\item The lattice bounds are $\sqrt g R\subset W_0\subset\pr_W L\subset\sqrt g R^\vee$. Write $\sigma=[W_0:\sqrt g R]$, $i=[L:W_0\oplus T]$. Thus $\sigma i\mid9-l$ and $\Delta_W=(9-l)g^l/\sigma^2$. The case $\sigma>1$ requires $9-l\mid g$ by the minuscule norm. In that case $W_0$ is even except for $l=7,\ g\equiv2\bmod4$. Put $\Delta_L=\prod s_i/J^2$, $\Delta_T=i^2\Delta_L/\Delta_W$ and $\Delta_H=\Delta_W/\Delta_L$. We use
\displaybox{\Delta_W/i\mid\Delta_L,\qquad
           \Delta_L\mid (\Delta_W/i) M^{r-2},\qquad
           \Delta_W/i\mid M^l .}
\end{enumerate}
Indeed the glue embeds into both discriminant groups, so $\Delta_L/(\Delta_W/i)=\Delta_T/i$ is an integer. Since $M L^\vee\subset L$, intersection with the fixed subspace gives $MH\subset T$ and projection to $W$ gives $M W_0^\vee\subset\pr_W L$. The orders $[H:T]=\Delta_T/i$ and $[W_0^\vee:\pr_W L]=\Delta_W/i$ therefore divide the corresponding powers of $M$. In particular at each prime $p^m\Vert M$ the sum of valuations of the weights is at least $v=2j+v_p(\Delta_W/i)$. Their contribution to the excess $H_0-N$ is at least $v(p-1)+2(p^m-1-m(p-1))$. In fact $p^a-1\ge a(p-1)$ for every level $a$, with the indicated improvement for the two required occurrences of level $m$. These bounds add over primes by the product expansion in Subsection~\ref{sec:all-Earithmetic-sub3}.

In addition to Subsection~\ref{sec:all-Earithmetic-sub3}, we use $d/g^n\ge D_0$, $d\ge(g^3/2)^{(n-1)/2}$ by $d_2d_3\ge g^3/2$, and $d/k\le(2g^3)^{n/3}$ from $D_0\le g^n k/d$. Also $d/k\le (C_2g^2)^{n/2}$ since $(ge_1)(ge_2)\ge1/C_2$ and the factors are increasing. For $p\mid M$, the exponent of $gS_p$ is $p^{m-u}$, whereas $|S_p[g]|\le p^{2(n-1)u}$ since $d_1=1$. Thus $v_p(|gS|)\ge\max\{0,m-u,j-2(n-1)u\}$. In particular, $D_0\ge C$ requires
\[
 Cg^n\prod_{p\mid M}p^{\max\{0,m-u,j-2(n-1)u\}}\le d .
\] Two further bounds in the enumeration are immediate from Subsection~\ref{sec:all-Earithmetic-sub3}. Substituting $D_0^2\ge g^{n-3}/2^{n-1}$ into $D_0^2\le k/(g^2|gS|)$ and $D_0\le k g^{n-2}/d$ gives, respectively, $2^{n-1}k\ge g^{n-1}$ and $d^2\le k^2(2g)^{n-1}$.

\subsubsection*{The primary groups}
Take $1\le k\le\kappa_*$ supported at primes dividing $6M(n+1)$. For each such prime start with $-m\le y_1\le\dots\le y_n\le\lfloor c/2\rfloor$, and use $a=c-\sum y_i$, $j=2a-c\ge m$. For fixed $a$, list the $x_i$ of sum $a$ between $0$ and $m+\lfloor c/2\rfloor$, with $x_1=0$. In either list a tail of length $s$ and prescribed sum $A$, whose entries are between $L$ and $U'$, is obtained by taking its first entry $x$ in $\max(L,A-(s-1)U')\le x\le\min(U',\lfloor A/s\rfloor)$
and replacing $(s,A,L)$ by $(s-1,A-x,x)$. At length zero keep just the empty tail of sum zero. The bounds are precisely those from the remaining entries, so induction gives each list once. Combine the prime powers coordinatewise, subject to the preceding restrictions. Discard $d=1$.

\subsubsection*{The multiplicities}
For each $4\le r<2n+20-l$ with $r\ge r_*$ take $N=4n+l+r-2$, recomputing $U$ and $\kappa(r,N)$. List the divisors of $M$ in increasing order. For a divisor $s$ put
\[
 A_s=\bigl(1,s,M/s,(v_p(s),\mathbf1_{p\nmid s},\mathbf1_{p^m\mid s})_{p^m\Vert M}\bigr).
\]
Starting at $2A_g$, extend a partial sum $A$ to $A+a_s A_s$ for $0\le a_s\le N-A_1^{\rm tot}$, where $A_1^{\rm tot}$ denotes the first coordinate of $A$. Keep the multiplicities, adding two to that of $g$. At the last divisor the first coordinate must be $N$. Subtraction of the two reserved entries gives the inverse construction for every admissible multiset.

The second and third coordinates are $H_0,T_0$. For the last triples write $a_p,b_p,c_p$ for the three coordinates at $p^m\Vert M$. The determinant and count conditions are
\[
\begin{gathered}
 2j+v_p(\Delta_W/i)\le a_p\le 2j+v_p(\Delta_W/i)+m(r-2),\\
 b_p\ge4\#\{i:p\nmid d_i\},\qquad c_p\ge2 ,
\end{gathered}
\]
where $j=v_p(J)$. At $p=2$ require $b_p$ even when one or two of the $d_i$ are odd. Also impose $\Delta_W/i\mid M^l$ and $J$ supported on the primes of $M$, so the determinant conditions hold away from $M$ as well. Apply the bounds on $H_0,T_0$ and \eqref{eq:all-ineq-5} of Section~\ref{sec:all-ineq} with $h=H_0/12$, $t=T_0/(12M)$. A partial sum with second and third coordinates $a,b'$ and $L'$ further entries has $\sqrt{H_0T_0}\ge\sqrt{ab'}+L'\sqrt M$ by Cauchy--Schwarz. This permits the binomial bound to be used before the last step.

\subsection{Moment tests with integral lifts}\label{sec:all-Earithmetic-sub5}
We use Subsections~\ref{sec:all-Ecases-sub2}, \ref{sec:all-Ecases-sub3} with the conventions of Section~\ref{sec:all-ineq} on the common target. Put
\displaybox{D_i=\gcd_{\QQ}(d_i/g,ge_i),\qquad
      D'_i=\gcd_{\QQ}(a_1^2d_i/g,a_2^2g e_i).}
Here the rational gcd takes the smaller valuation at every prime. The elementary divisors for the two joint evaluations divide $D_i$ for roots and $D'_i$ for minuscule weights. Thus integrality with the latter bounds is necessary even without knowing the joint lattice. The primal multiplier $a_2$ is one if $\sigma=9-l$, otherwise $9-l$. The dual multiplier $a_1$ is one if $\sigma i=1$ by duality, or if $l=7$ or $i=3$ by the lift below. Otherwise we use $a_1=9-l$. Count both signs for $E_6$ unless $i=3$, so that the count remains valid when a diagram action is possible. When $i=3$, triviality on the fixed part forces trivial action on the full glue quotient, ruling out the diagram involution.

For $l=7$ the discriminant group has order two, and for $i=3$ the gluing identifies the entire discriminant group with a subgroup on the fixed side. In both cases the monodromy on the discriminant quotient is trivial. The invariant representative criterion of Section~\ref{sec:all-lift} applies at a simple nodal tangency and at a type II tangency. In the latter case both weights are $g$. Its action on the complement of the two tangent arcs is trivial, and these arcs span an $A_2$ subsystem. At a node there is just one root. Either subsystem can be taken to a simple subsystem admitting a perpendicular minuscule weight in the required coset. Indeed a pair of adjacent roots generating $A_2$ is conjugate to a simple pair, by taking a chamber whose closure contains a general point of the perpendicular intersection. All edges of the simply laced $E$ diagram are conjugate by successive $A_3$ reversals. The orthogonal subsystem to a minuscule weight contains an $A_2$. This verifies the criterion. Multiple-root-length tangency types are excluded here by the single exceptional root hypothesis.

The third root coefficient $R$ and third minuscule coefficient $B$ satisfy
\displaybox{E_6\quad R+6B=2,\qquad E_7\quad R+2B=2.}
If $R_4$ denotes the fourth root coefficient, the corresponding minuscule coefficient is $(3R_4-4R+5)/54$ or $(R_4-2R+3)/10$ respectively. These coefficients are for the undoubled minuscule counts. In rank eight $R=2$, and the fifth coefficient is $(5R_4-1)/12$. Put $Y_j=\prod_{a\le j}D_a$, $Y'_j=\nu\prod_{a\le j}D'_a$, where $\nu=2$ for $l=6$ and $i\ne3$ and $\nu=1$ otherwise. Require integrality of the root coefficient times $Y_j$ and of the minuscule coefficient times $Y'_j$. At orders one and two take the coefficients of Subsection~\ref{sec:all-Ecases-sub2}.

Put $K_j=(n-j+2)(l+2j-2)/((n-j+1)(l+2j-4))$. At order three take $0\le f_3\le K_3$, with strict positivity for the roots. At order four take $0\le f_4\le K_4 f_3^2$ for $n\ge5$ and $l=6,7$. In rank eight stop at order three if $n\le5$. If $n\ge6$ impose both $7/10\le f_4\le K_4$ and $0\le f_5=1+10(f_4-1)/3\le K_5 f_4^2$, with integrality also at order five. Here $f_j$ is the normalized coefficient of Subsection~\ref{sec:all-Ecases-sub2}, on the corresponding orbit. These are \eqref{eq:all-Ecases-3} there. For $n=4,5$ use \eqref{eq:all-ineq-12} of Section~\ref{sec:all-ineq} if the coefficient of order $n-1$ is tested and positive. The upper bounds on the two determinants are
\[
 D_* = \min\left(\prod D_a,\frac{d\gcd(J,|K[g]|)}{g^nJ}\right),
 \qquad D'_* =\prod D'_a .
\]
Use the sign factor $\nu$ on both minuscule coefficients in \eqref{eq:all-ineq-12}. Also require $D_*^3 2^n\ge1$, $(\prod D_a)^2\ge C^2$, $2Y_3\ge1$ and, for $n=4$, $8D_*\ge C_2$.

For each order, a root coefficient $x\in[L,U']$ with opposite coefficient $a x+b'$ gives the integers
\[
 \lceil Y_j L\rceil\le m\le\lfloor Y_j U'\rfloor,\qquad
 Y'_j(a m/Y_j+b')\in\ZZ,
 \qquad x=m/Y_j .
\]
Here the second condition is omitted in rank eight. Intersect the intervals of the two coefficients before this step and impose the divisor bounds afterwards. For order four take the order-three values already selected. Explicitly, if $x$ and $x'$ denote the coefficients of orders $n-2$ and $n-1$ for one orbit and $x'>0$, the divisor test is
\[
  x\le 2 D_* (x')^2 \quad\text{for the roots},\qquad
  x\le 2\nu D'_* (x')^2 \quad\text{for the minuscule weights}.
\]
The factor $\nu$ occurs once because doubling the orbit doubles both coefficients. To impose the congruence explicitly, let $c$ clear the denominators of $Y^{\prime}_j a/Y_j$ and $Y^{\prime}_j b^{\prime}$. Put $A=cY^{\prime}_j a/Y_j$ and $B=cY^{\prime}_j b^{\prime}$. If $\gcd(A,c)\nmid B$ there is no solution. Otherwise divide $Am\equiv-B\bmod c$ by the gcd and take the resulting single residue class modulo $c/\gcd(A,c)$ in the interval. This includes modulus one. When the lower endpoint is strict, omit it if attained.

\subsubsection*{The case \texorpdfstring{$n\ge6$}{n at least 6}}
We reduce the number of primary groups by starting with the elementary divisors $\epsilon_j$ of $\lambda/g$ on $\Lambda+g\Lambda_S$. Put $u_0=1/\epsilon_1$. Pairing the two summands separately and then with each other gives
\[
 u_0=\operatorname{lcm}\bigl(g,q_0/\gcd(q_0,g)\bigr),\qquad
 g\mid u_0\mid\gcd(C_1,\delta).
\]
Indeed $q_0\mid g\delta$, $g\mid\delta$ and the cross pairings are integral. Let $q_*$ be the least divisor $q'$ of $\delta$ such that $\operatorname{lcm}(g,q')=u_0$. Prime by prime $q_*$ divides every such $q'$. Put $z=|gS|$ and $w=|S[g]|$. The nondegenerate quotient of $S$ has at least two cyclic factors of order $q_0$ if $q_0>1$, so $q_*^2\mid z$. By \eqref{eq:all-ineq-11} of Section~\ref{sec:all-ineq},
\[
 w\mid g^{2(n-1)},\qquad d=g^n z D_0,\qquad
 k=g^{2n}D_0^2 z/w,\qquad
 D_0^2 g^2 q_*^2\le\kappa_* .
\]

Write $a_j=u_0\epsilon_j$. Start with $a_1=1$ and successively take positive multiples $a_j$ of $a_{j-1}$ such that
\[
 g^2 q_*^2\left(\prod_{b<j} a_b\right)^2 a_j^{2(n-j+1)}
 \le \kappa_* u_0^{2n}.
\]
The exponent uses the smallest possible remaining entries. Equivalently the next entry is $t a_{j-1}$ with $t\ge1$, stopping at the first $t$ for which the displayed inequality fails. First stop at $j=4$ for $l=6,7$ and at $j=5$ for $l=8$. Apply the moment intervals and integrality above with $D_b=\epsilon_b$, $D'_b=(9-l)^2\epsilon_b$ and $\nu=2$ in rank six. These weaker minuscule divisibilities hold since the corresponding lattice contains $(9-l)(\Lambda+g\Lambda_S)$. There is no list in rank eight. For the integer bounds in this step, the successive values of $\kappa_*$ in increasing order of $n$ starting with $n=6$ are $2711,11046$ in rank six and $1895,7604,31050$ in rank seven. For each allowed $n$ the other lists are as follows, with braces indicating that each entry gives a separate choice.
\[
\begin{array}{c|c|c|l}
 l&g&u_0&(a_2,a_3,a_4)\\\hline
 6&1&1&(1,1,1),(1,1,2),(1,1,3),(1,2,2),(2,2,2)\\
 6&\{1,2\}&2&(2,4,4),(4,4,4)\\
 6&\{1,3\}&3&(6,6,6)\\
 7&1&1&(1,2,2),(2,2,2)\\
 7&\{1,2\}&2&(4,4,4)
\end{array}
\]

Complete the lists by the same bound through $j=n$, requiring $2^nD_0^3\ge1$.

For the middle column take $w\mid g^{2(n-1)}$ and $q_*^2\mid z$ with $1\le z\le\kappa_*w/(g^{2n}D_0^2)$. Require $d=g^nzD_0$ and $k=d^2/(wz)$ integral with $d>1$. Write $\pi(a)$ for the set of prime divisors of $a$, so $\pi(1)=\varnothing$. Put $J=wz$ and take $M$ subject to
\[
 \begin{gathered}
 g\mid M,\qquad q_*\mid M,\qquad M\mid J,\qquad \pi(M)=\pi(J),\\
 M/g\mid z,\qquad \pi(M/g)=\pi(z).
 \end{gathered}
\]
Indeed the exponent and order of a finite abelian group have the same prime divisors. Apply this to $S$ and to $gS$, whose exponent is $M/g$. In particular $M=g$ requires $z=1$.
For the pairs $\sigma,i$ above put $D_W=\Delta_W/i$ and
\[
 H_{\min}=N_*+\sum_{p^m\Vert M}
 \left((2v_p(J)+v_p(D_W))(p-1)+2(p^m-1-m(p-1))\right).
\]
Finish the middle column by requiring
\[
 M/\gcd(M,g\delta)\mid k,\qquad D_W\mid M^l,\qquad
 kH_{\min}^n\le U_*d\,12^n .
\]
For the last column impose the primary and moment conditions with $\epsilon_j\mid D_j$ and $\epsilon_j=e_j$ if $g=1$.

The following entries count complete lists $(\epsilon_j)$, then tuples $(\epsilon_j,d,k,M,\sigma,i)$, and finally their extensions by $(d_j),(e_j)$ before adjoining $r$. We group by $g$ in the order $1,2,3$ for $l=6$ and $1,2$ for $l=7$.
\[
\begin{array}{cc|r|r|r}
 n&l&\text{lists}&\text{tuples}&\text{elementary divisors}\\\hline
6&6&94,4,1&1586,25,4&17,0,0\\
7&6&197,4,1&3669,27,4&20,0,0\\
6&7&4,1&13,2&7,0\\
7,8&7&4,1&10,2&5,0
\end{array}
\]
The last line is for each of $n=7,8$ separately. For all $54$ tuples in the last column we have $g=1$, and the possible $M$ are $1,2,3,4,6,12,15$, occurring respectively $3,12,11,1,19,6,2$ times. Adjoin $r$ and the multiplicities by the multiplicity recurrence, reserving two entries of weight one and deferring \eqref{eq:all-ineq-5} of Section~\ref{sec:all-ineq} until after the integrality tests. Apply the two integrality conditions on $h^n,t^n$ below and the congruence of order $n-1$ there for at least one permissible $b$. There are three tuples at this stage. One has
\[
\begin{gathered}
n=7,\quad l=6,\quad r=5,\quad g=\sigma=i=1,\quad d=k=1458,\quad M=6,\\
 (d_j)=(1,3,3,3,3,3,6),\qquad e_j=1,\qquad (s_i)=1^{18}2^4 3^{15}.
\end{gathered}
\]
Here $h=71/12$, $t=25/12$ and $b=2$. Put $x=ht$. Using the recurrence for $Z_j$ gives
\[
 \frac{(B_5,B_3,B_1)}{\sqrt x}
 =\left(\frac{630125}{50761728},
 -\frac{2031665}{644972544},-\frac{485310361}{586925015040}\right).
\]
Thus $(|B_5|+|B_3|+|B_1|)^2>3/1000$, whereas
$(8-V_7)(8/k-W_7)<1/2000$, contradicting \eqref{eq:all-ineq-5}. The remaining data have $l=6$, $r=5$, $g=\sigma=i=1$, $M=3$, $d=k=3^{n-1}$, $(d_j)=(1,3,\ldots,3)$, $e_j=1$ and $(n,(s_i))=(6,1^{21}3^{12})$, $(7,1^{22}3^{15})$.
In both cases $\Delta_T$ is odd. Hence $H=T^\vee$ is unimodular at two of rank three. Equation \eqref{eq:all-ineq-7} of Section~\ref{sec:all-ineq} forces it to be even since $d$ is odd and $b\mid2$. Reduction modulo two would give a nondegenerate alternating form of odd rank, a contradiction.

\subsection{Riemann--Roch and the local lattices}
Since $q(\theta_2)=4h$, we have $\int_X\theta_2^{2n}=d(2n-1)!!\,4^n h^n\in\ZZ$. The identity
\displaybox{\int\sqrt{\mathrm{td}}=d t^n/(2^n n!)}
follows also by taking the lowest and highest degrees of the top spherical component. To bound the denominator of $t^n$ use the product over the symplectic root pairs of $x/(2\sinh(x/2))$. Put $D_j=2^{3j+v_2(j!)}\prod_{p>2}p^{\lfloor2j/(p-1)\rfloor}$. Inverting $\sum_{j\ge0}x^{2j}/(2^{2j}(2j+1)!)$ gives $D_j[x^{2j}](x/(2\sinh(x/2)))\in\ZZ$. Indeed $v_2((2j+1)!)=j+v_2(j!)$ and $v_p((2j+1)!)\le\lfloor 2j/(p-1)\rfloor$ for odd $p$ by Legendre's formula. The bound is preserved by products because $i!j!\mid(i+j)!$ and the floor exponents are superadditive. After clearing this denominator the result is symmetric with integral coefficients in the squares of the roots. Expressing it in elementary symmetric functions uses only integer coefficients, so the same denominator bound holds for its integral. Cancelling $2^n n!$ gives the condition
\[
 2^{2n}\prod_{2<p\le 2n+1}p^{\lfloor2n/(p-1)\rfloor-v_p(n!)}\, d t^n\in\ZZ ,
\]
where the product is over primes.

With $P(z)=R_X(2z)$, the required values on $b^2h/2+q(a)/2+b\ZZ$, $a\in H$, are in $I(b)\ZZ$. By Corollary~\ref{cor:sym}, $P(-2t-z)=(-1)^nP(z)$. Here $b$ denotes the least positive fibre multiplicity of a rigidified symmetric line bundle. By Subsection~\ref{sec:parabolic-sub4}, $b=1$ if $L$ is even and $b=2$ otherwise. Take $b\in\{1,2\}$, excluding $b=1$ if $W_0$ is odd. In particular $d_2$ even implies $b=1$ since the bottom binary quotient has dimension two and the odd refinement on it is invariant.

At each prime $p\mid6M$, write the Jordan decomposition of $H\otimes\ZZ_p$ as $\bigoplus_j^{\perp} p^j B_j$ with $B_j$ unimodular. The levels lie in $[-v_p(M),0]$, with at most $v_p(i)$ additional entries at level one. Indeed $MH\subset T\subset H^\vee$, and $H^\vee/T$ has order $i$, while $T\subset H$. For a Jordan line or a direction in a unimodular block at level $j$, the inclusion $MH\subset H^\vee$ gives $j\ge-v_p(M)$. The sum of the positive levels is the valuation of $[H^\vee:H^\vee\cap H]$, bounded by $v_p(i)$. Since $i$ is one or prime, this proves the stated range. The sum of all levels is $v_p(\Delta_H)$, and the signed determinant is $(-1)^{r-4}\Delta_H$. At odd primes diagonalize each unimodular block with at most one nonsquare unit, using the classification of unimodular forms over $\ZZ_p$ by dimension and determinant square class. At two use odd diagonal blocks or sums of the hyperbolic and the even anisotropic plane. If $i$ is odd, then $T=H^\vee$ locally at two, so the parity of its unimodular block and that of $W_0$ determine $b$.

At $p=2$ the odd lines have unit $1,3,5,7$ and the two even planes have matrices
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}2&1\\1&2\end{pmatrix}.
\]
At odd $p$ take units $1$ and the least positive nonsquare modulo $p$. List the levels by the sum recurrence for elementary divisors. For a constituent $p^j B$ take the residues of $p^jB(x,x)/2$ modulo $b\ZZ_p$, with every coordinate of $x$ taken modulo $p^{m+v_p(2b)}$, $m=v_p(M)$. This suffices by expansion of the square since $j\ge-m$. Starting with $\{0\}$, replace a set $A$ by $\{a+c:a\in A,c\in C\}$ modulo $b\ZZ_p$ for each successive residue set $C$. This gives the full set for the orthogonal sum. Keep sets belonging to the required determinant square class. For each such set add $b^2h/2$ and test $P(z+sb)\in I(b)\ZZ_p$, $0\le s\le n$
at each of its representatives $z$. Density of $H$ in $H\otimes\ZZ_p$ and continuity give necessity. By Newton interpolation the test is independent of the choice of representatives. For fixed $p,b$ the existence test is unchanged if only the inclusion-minimal sets are retained, since every polynomial passing on a set also passes on any allowed subset.

We describe the finite list of polynomials on which to make these tests. Put $z_0=b^2h/2$ and $\Delta_b F(z)=F(z+b)-F(z)$. The highest two differences at $z_0$ must lie in $I(b)\ZZ$. Their values are
\[
 d b^n,\qquad d b^{n-1}\bigl(z_0+t+(n-1)b/2\bigr).
\]
The first divisibility follows also from $e_i\mid d_i$. In \eqref{eq:all-ineq-4} of Section~\ref{sec:all-ineq} take $P(z)=\sum_j V_j Z_j(1+z/t)$ with $V_n=A_n(r)dt^n/n!$, $V_j\ge0$, $\sum V_j=n+1$ and $j\equiv n\pmod2$. We require
\[
 \sum_j B_j^2/V_j\le(n+1)/k,
\]
with $B_j=0$ whenever $V_j=0$, omitting that summand. For the coefficients one can use $Z_0=1$, $Z_1(x)=x$ and $(j+r)Z_{j+1}(x)=(2j+r)xZ_j(x)-jZ_{j-1}(x)$. Thus every $B_j$ is determined by subtracting multiples of $Z_j$ in descending order from the binomial in \eqref{eq:all-ineq-4}. For odd $n$ divide that polynomial by $\sqrt{ht}$ first and restore the factor after taking the coefficients. In either parity all squared coefficients and the square of the sum of absolute values in \eqref{eq:all-ineq-5} are rational, as the centered binomial has parity $n$.

Suppose the coefficients above $j$ have been chosen. Put
\[
 F_j(z)=\sum_{a>j} V_a Z_a(1+z/t),\quad
 L_j=n+1-\sum_{a>j}V_a,\quad
 c_j=\frac{j!}{A_j(r)}(b/t)^j,\quad
 u_j=\Delta_b^j F_j(z_0).
\]
The $j$-th difference is $u_j+c_j V_j$, since lower degrees disappear. Hence the complete set of candidates is
\[
 V_j=\frac{m I(b)-u_j}{c_j},\qquad
 \left\lceil\frac{u_j}{I(b)}\right\rceil\le m\le
 \left\lfloor\frac{u_j+c_jL_j}{I(b)}\right\rfloor .
\]
For $j=n\bmod 2$ require $V_j=L_j$. If $j>0$ also test the difference of order $j-1$, which is unchanged by all lower terms of the same parity. Thus each polynomial occurs once and the differences are equivalent to the required divisibility on $z_0+b\ZZ$. At the end impose the norm inequality, the residue conditions for at least one form at each prime, and ordinary integrality at $(ab)^2 h/2+abs$ for $2\le a\le2n$, $0\le s\le n$, by twisting the $a$-th power of the rigidified bundle. For $n=4,5$ the only undetermined coefficient before fixing the bottom term is $V_{n-2}$. In these dimensions the last two coefficients are $V_{n-2}$ and $V_{n-4}=n+1-V_n-V_{n-2}$. Thus the tests use a single integer interval for each choice of the earlier data.

\subsection{Final binary refinement}\label{sec:all-Earithmetic-sub7}
For $n=4,5$ use the bounds of Subsection~\ref{sec:all-Earithmetic-sub3} and the preceding three recurrences for the elementary divisors, moments and index. We count a row by $(n,l,g,r,d,k,M,b,\sigma,i,(d_j),(e_j),(s_j))$,
with the weights ordered. In the following table the entries within each column are indexed by the indicated values of $g$. The first count is taken after the two integrality conditions on $h^n,t^n$, the norm bound \eqref{eq:all-ineq-5} of Section~\ref{sec:all-ineq} and the congruence of order $n-1$ at $z_0$. The second imposes the remaining polynomial and residue conditions above. The last imposes the additional conditions below on that same polynomial.
\[
\begin{array}{cc|c|r|r|r}
 n&l&g&\text{weights}&\text{index}&\text{lattice}\\\hline
 4&6&1,2,3,6&1248,1370,106,4&11,3,0,0&4,3,0,0\\
 4&7&1,2,4&1557,1992,0&51,35,0&0,22,0\\
 4&8&1,2,3,6&164,107,8,0&0,2,0,0&0,2,0,0\\
 5&6&1,2,3,6&7247,10141,0,0&13,9,0,0&4,9,0,0\\
 5&7&1,2,4&4,0,0&0,0,0&0,0,0\\
 5&8&1,2&5653,28104&3,30&3,23
\end{array}
\]
After the second count, all rows have $\sigma=1,\ g\le2$, so the primitive topological lift of Lemma~\ref{lem:exc-lift} applies. Also $\Delta_T$ is dyadic except possibly for a single factor three at $l=6,i=3$. Recompute the Jordan possibilities using the integral lattice $T$, with levels between zero and $v_2(Mi)$ since $iT^\vee\subset H$ and $MH\subset T$.

Use the Hasse invariant of the rational quadratic form of $T$, with the convention $\prod_{i<j}(a_i,a_j)_p$ on a diagonal form. At infinity it is $(-1)^{(r-4)(r-5)/2}$, and at all odd primes it is one except for the indicated factor three. In that case the local level-one constituent is a line $3a$. Gluing to the negative root lattice of $E_6$ gives $a^{-1}\equiv4g\bmod3$ from the minuscule norm. The Hasse invariant at three is therefore the quadratic character of $(-1)^{r-4}(\Delta_T/3)g$ modulo three. These data fix the Hasse invariant at two by reciprocity. Use the Jordan forms above at two. Both the determinant square class and Hasse invariant must agree. Test the following two progressions on a single choice of the integral lattice and the gluing at two, using the same polynomial that passes the preceding tests. For the Hasse invariant the two planes above have rational diagonals $(1,-1)$ and $(2,6)$ up to squares. For odd $a,b$ the Hilbert symbol of $2^s a,2^t b$ is $(-1)^e$ with
\[
 e=\frac{(a-1)(b-1)}4+s\frac{b^2-1}8+t\frac{a^2-1}8 .
\]

When $i$ is odd, $H=T^\vee$ at two and $\eta$ is characteristic on $T$. When $i=2$, we are in rank seven. Enumerate every possible order-two gluing element represented by $v/2\in T^\vee$, with $v$ nonzero modulo $2T$. Its partner is the scaled minuscule weight of norm $-3g/2$. Thus
\displaybox{e=(v,v)-6g\in4\ZZ_2,\qquad
 H=\{a\in T^\vee:(a,v)\equiv0\bmod2\}.}
The lift $\eta\in T^\vee$ is characteristic on $T$ and satisfies $(\eta,v)/2\equiv e/4\bmod2$. The lattice $L$ is even exactly if $T$ is even at two and $e\equiv0\bmod8$, since $W_0$ is even. In both cases take all norms of the allowable $\eta$'s modulo eight and of the elements of $H$ modulo four. For $i=2$ the two congruences on the gluing vector are $(\eta,v)\equiv e/2\bmod4$ and $(a,v)\equiv0\bmod2$ for $a\in H$. In a block $2^j B$ with $B$ unimodular, an element of the dual is $x/2^j$ in the original coordinates. It suffices to take $x$ modulo $2^{j+2}$. Indeed, the change in $2^{-j}B(x,x)$ under $x\mapsto x+2^{j+2}y$ is $8B(x,y)+2^{j+4}B(y,y)$. For $i=2$ write $v_j$ for the component of $v$ in this block. Form the two sets of residue pairs
\[
 \begin{aligned}
 &\left(2^{-j}B(x,x)\bmod8,\ B(x,v_j)\bmod4\right),\\
 &\left(2^{-j}B(x,x)\bmod4,\ B(x,v_j)\bmod2\right).
 \end{aligned}
\]
In the first set require $B(x,u)\equiv2^j B(u,u)\bmod2$ on every basis vector $u$ of the block. Add pairs componentwise over the blocks and impose the two respective congruences. For $i$ odd omit the second coordinates. We require the binary valuations of $P$ on
\displaybox{\frac h2+\frac{q(\eta)}8+\ZZ,\qquad
                 2h+\frac{q(a)}2+2\ZZ}
to be at least $v_2(I(1))$ and $v_2(I(2))$ respectively. This follows from the index bound and Lemma~\ref{lem:exc-lift}. The characteristic lifts form a coset of $2(H\otimes\ZZ_2)$, with global representatives dense by Lemma~\ref{lem:exc-lift}. The basis test suffices since the norm modulo two is additive on $T$. For $i=2$ the congruence on the gluing vector is an additional condition, as this vector and $W_0\oplus T$ generate $L$. On each progression it suffices to test $n+1$ consecutive values by Newton interpolation.

\subsection{The remaining numerical possibilities}\label{sec:all-Earithmetic-sub8}
Of the $70$ possibilities in Subsection~\ref{sec:all-Earithmetic-sub7}, exactly $14$ have $r=4$. For $r\ge5$ the remaining $56$ have $\sigma=1$. We group them by all parameters except the two lists of elementary divisors. The last column counts the pairs of lists. Exponents in the weight column denote multiplicities.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}lllllllllll@{}}\toprule
$n$ & $l$ & $g$ & $r$ & $d$ & $k$ & $M$ & $b$ & $i$ & weights & rows \\
\midrule
4 & 6 & 1 & 5 & 16 & 16 & 4 & 2 & 3 & $1^{19}\,2^{2}\,4^{4}$ & 1 \\
4 & 6 & 2 & 8 & 64 & 16 & 4 & 1 & 3 & $1^{4}\,2^{20}\,4^{4}$ & 1 \\
4 & 7 & 2 & 5 & 16 & 4 & 2 & 1 & 2 & $1^{4}\,2^{22}$ & 1 \\
4 & 7 & 2 & 5 & 32 & 16 & 2 & 1 & 2 & $1^{4}\,2^{22}$ & 1 \\
4 & 7 & 2 & 5 & 64 & 16 & 4 & 1 & 2 & $1^{8}\,2^{10}\,4^{8}$ & 6 \\
4 & 7 & 2 & 5 & 80 & 25 & 4 & 1 & 2 & $1^{8}\,2^{10}\,4^{8}$ & 1 \\
4 & 7 & 2 & 7 & 64 & 16 & 4 & 1 & 2 & $1^{4}\,2^{20}\,4^{4}$ & 6 \\
4 & 7 & 2 & 7 & 80 & 25 & 4 & 1 & 2 & $1^{4}\,2^{20}\,4^{4}$ & 1 \\
4 & 7 & 2 & 9 & 16 & 8 & 2 & 1 & 2 & $1^{12}\,2^{18}$ & 1 \\
4 & 7 & 2 & 13 & 16 & 4 & 2 & 1 & 2 & $1^{8}\,2^{26}$ & 1 \\
4 & 8 & 2 & 6 & 32 & 16 & 2 & 1 & 1 & $1^{8}\,2^{20}$ & 1 \\
4 & 8 & 2 & 6 & 40 & 25 & 2 & 1 & 1 & $1^{8}\,2^{20}$ & 1 \\
5 & 6 & 1 & 6 & 32 & 32 & 2 & 2 & 3 & $1^{18}\,2^{12}$ & 1 \\
5 & 6 & 2 & 6 & 192 & 24 & 12 & 1 & 1 & $1^{10}\,2^{12}\,3^{2}\,4^{5}\,12^{1}$ & 3 \\
5 & 6 & 2 & 6 & 384 & 48 & 12 & 1 & 1 & $1^{2}\,2^{24}\,3^{2}\,4^{1}\,12^{1}$ & 6 \\
5 & 8 & 1 & 6 & 32 & 16 & 2 & 1 & 1 & $1^{16}\,2^{16}$ & 2 \\
5 & 8 & 2 & 6 & 16 & 16 & 2 & 1 & 1 & $1^{16}\,2^{16}$ & 2 \\
5 & 8 & 2 & 6 & 32 & 16 & 4 & 1 & 1 & $1^{20}\,2^{4}\,4^{8}$ & 1 \\
5 & 8 & 2 & 6 & 64 & 4 & 4 & 1 & 1 & $1^{8}\,2^{16}\,4^{8}$ & 4 \\
5 & 8 & 2 & 6 & 64 & 16 & 2 & 1 & 1 & $1^{4}\,2^{28}$ & 1 \\
5 & 8 & 2 & 6 & 192 & 18 & 4 & 1 & 1 & $1^{8}\,2^{16}\,4^{8}$ & 1 \\
5 & 8 & 2 & 6 & 192 & 36 & 4 & 1 & 1 & $1^{8}\,2^{16}\,4^{8}$ & 5 \\
5 & 8 & 2 & 10 & 32 & 2 & 4 & 1 & 1 & $1^{16}\,2^{12}\,4^{8}$ & 2 \\
5 & 8 & 2 & 10 & 32 & 4 & 4 & 1 & 1 & $1^{16}\,2^{12}\,4^{8}$ & 2 \\
5 & 8 & 2 & 10 & 32 & 8 & 2 & 1 & 1 & $1^{12}\,2^{24}$ & 1 \\
5 & 8 & 2 & 14 & 32 & 2 & 4 & 1 & 1 & $1^{12}\,2^{20}\,4^{8}$ & 2 \\
5 & 8 & 2 & 14 & 32 & 4 & 2 & 1 & 1 & $1^{8}\,2^{32}$ & 1 \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
There is no case with $n\ge6$ or with $d>1$ and $M=1$.

\subsection{Small additional exclusions on the simultaneous target}\label{sec:all-Earithmetic-sub9}
We deduce the elementary-divisor restrictions needed below directly from the grouped rows with $r\ge5$.

\begin{enumerate}
\item In type $E_6$ with $g=1$ the table gives $k=d$, $i=3$ and $M$ a power of two. The minuscule orbit has size $27$. Its second coefficient is one, with multipliers $a_1=1$, $a_2=3$ in Subsection~\ref{sec:all-Earithmetic-sub5}. Thus $3^4e_1e_2\in\ZZ$. The $e_i$ are powers of two since $d$ and $M$ are. Hence $e_1e_2\ge1$. As $\prod e_i=1$ and the $e_i$ are weakly increasing, all are one.

\item Suppose $g=2$. Put $B=\Lambda+2\Lambda_S$. Its form $\lambda/2$ has elementary factors $\epsilon_i$ and
\[
 D_0=\frac{d\,|S[2]|}{2^n J},\qquad
 |S[2]|\le2^{2\#\{i:2\mid d_i\}} .
\]
In rank seven, $n=4$ and $D_0\ge1$ by the divisor estimate and $0<R\le2$. If $d_2$ were odd, we would have $D_0\le k/d<1$ in every row.
In rank eight with $n=4$, the two rows have $J=64$ and $M=2$, so $64=|S[2]|$ forces $2\mid d_2$. For $n=5$, an odd $d_2$ must equal one, since $d_2^4\mid d$ and $d$ has no odd prime square factor. Thus $\epsilon_1\epsilon_2\le1/4$ by $\epsilon_i\mid d_i/2$. The third moment gives $\epsilon_1\epsilon_2\epsilon_3\ge1/2$, hence $\epsilon_3\ge2$. Thus $2\le D_0\le\min\{d/32,2k/d\}$.
This requires $d\ge64$ and $k\ge d$, excluded by the table.
\item In type $E_7$, $d=80$ now forces $(d_i)=(1,2,2,20)$. Since $k=25$, we have $S_2=K_2$. At two the lattice $B$ therefore equals $\Lambda+2\Lambda^\#$, with levels $\min(0,1-x_i)$ on the two generators of elementary plane $i$, relative to $\Lambda$. The levels of $\lambda/2$ there are $x_i-1+2\min(0,1-x_i)$, namely $-1,0,0,-1$. At odd primes $B=\Lambda$ since $M=4$, whence $\epsilon_1\epsilon_2\epsilon_3=1/4$. This contradicts $R\epsilon_1\epsilon_2\epsilon_3\in\ZZ_{>0}$.

\item In type $E_8$ with $n=5$, $g=2$ and four entries of weight one, the table gives $d=64$, $k=16$, $M=2$, $b=1$, $r=6$. Thus $S=K[2]$ by order. The only possible elementary types are $(1,2,2,2,8)$, $(1,2,2,4,4)$.
The first gives $(e_i)=(1/2,1/2,1/2,1,2)$ by adjoining $K[2]$, so $I(1)=2$. Here $h=5$, $t=3/2$. By reflection and the index progression,
\[
 p(x)=P(x-3/2)=\tfrac8{15}x^5+c x^3+c'x,\qquad
 p(\ZZ)\subset 2\ZZ,\qquad p(3/2)=6 .
\]
Put $m=p(1)$. Then $p(2)-2m=16+6c\in2\ZZ$ and $15c=22-12m$. Hence $3c\in\ZZ$ and $m\equiv1\bmod5$. Expanding $p(3z/2)$ in the normalized zonal polynomials of parameter $r=6$ gives $V_5=243/160$ and $V_3=(549-189m)/100$. The bound $0\le V_3\le6$ forces $m=1$ in that congruence class, contradicting evenness. This leaves the second type.

\end{enumerate}

\section{Specializing the evaluation covers}\label{sec:all-EFspecial}

We justify specialization of the evaluations, the trace formula and the degrees of the orbit covers used in Sections~\ref{sec:all-E6five}--\ref{sec:all-F4mod}. For a very general smooth value $b$ let $P_b$ be the star of lines through $b$, and $Y_b\to P_b$ its finite Galois normalization splitting the labels. We use Section~\ref{sec:all-lift}.

\subsection{Varying the marking}
The splitting normalization over the Grassmannian pulls back to the splitting normalization on the full marked incidence, since the projection is smooth with geometrically integral fibres. For the map from this incidence to the point base, after shrinking the base, the fibre of the pulled-back normalization is normal. Indeed the generic fibre is normal by localization, geometrically normal in characteristic zero, and one uses generic flatness and openness of geometric normality. It is connected over the transverse-line open by surjectivity of star monodromy. Thus it is the required star normalization. The same argument works for the individual orbit covers.

Resolve the normalization on the Grassmannian and pull back the universal line. The dual evaluations extend over the smooth markings by Lemma~\ref{jac:dual}. Over any line through a very general $b$, the zero-trace argument of Lemma~\ref{lem:star-extension} makes each evaluation constant on every fibre of the resolution over a fixed sheet and marking. The projection of its closed graph to the normal marked incidence is proper. Its locus of positive-dimensional fibres has closed image in the smooth point base, by properness of the incidence, and misses very general $b$. Removing this image makes the projection finite birational, hence an isomorphism. This applies simultaneously to a finite generating set of integral labels.

Let $a\in W\cap L$ have integral image in $L^\vee$ under the pairing, and let $C^\circ=C\cap U$ for a transverse line $C$. By Lemma~\ref{jac:dual} the period of $\nu_a$ lies in the image of $H^1(C^\circ,\Lambda)\to H^1(C^\circ,\Lambda^\vee)$. Indeed the primal class gives this period rationally, and $H^1(C^\circ,\Lambda^\vee)$ has no torsion since $(A^\vee[N])^{\pi_1(C^\circ)}=0$ for all $N>0$. Hence the finite étale cover of lifts through the polarization has a section on $C^\circ$, by reduction of the period cocycle. Its sheets fixed by $\pi_1(C^\circ)$ form a torsor under $G$. They are preserved under transport of the labelled line by local triviality of the punctured lines. Modulo $G$ they give one sheet and thus an algebraic evaluation $\phi_a$ on the marked label cover. Uniqueness gives $\phi_{a+a'}=\phi_a+\phi_{a'}$. Since $\bar\lambda\phi_a=\nu_a$ with $\bar\lambda:A/G\to A^\vee$ finite, normality extends $\phi_a$ wherever $\nu_a$ extends.

On a fixed star a lift to a larger label lattice is used only after the torsor test of Section~\ref{sec:all-lift}. For $E_6$ two additive lifts to the weight lattice agreeing on the root lattice differ by a homomorphism $\ZZ/3\to(A_b/G)[3]$. The twenty-seven weights in one orbit have the same residue, so all their pairwise differences are independent of the lift.

\subsection{Restriction, degree and the contribution of each orbit}\label{sec:all-EFspecial-sub2}
Write $H$ for the hyperplane class on the star. The labelled trace
\displaybox{\sum_i x_{e_i}(a) x_{e_i}(a')=\lambda(a,a')H}
for an orthonormal basis of the real label space is an equality of ordinary cohomology classes on the finite normalization. It may be pulled back to the normalization of any irreducible subvariety of this cover and then to a resolution. Pairings on other isogeny targets are obtained by rational identification of first cohomology and the same rescaling on every label.

Suppose the base subvariety is a branch prime in the star, and choose one component of its inverse image in the Galois normalization. Its inertia is cyclic, generated by $g$, and the decomposition group centralizes $g$ over $\CC$, by the faithful character of inertia on the normal line. Over the general prime, the normalization of that component is a Galois cover with group the decomposition group modulo inertia. In the variable-base version use the same assertion at the general point of the total incidence prime. On restriction to one general star take the group of the corresponding connected component there. The two groups need not be equal.

For the orthogonal projection $p_g$ onto $W^g$, all first-cohomology evaluations on the component satisfy
$x_v=x_{p_g v}$.
Indeed $p_g$ is the average of the powers of $g$, all of which fix the ramification component pointwise. Additivity proves equality of actual evaluations after clearing a common denominator in $v,p_gv$ and the averaging formula. Before that step one may retain constant torsion translations. Thus the trace is the sum on the fixed space alone. The projection may create coincidences and reduce orbit sizes. For a fixed root itself there is no averaging ambiguity.

Write $D$ for the decomposition group on the chosen star and $I=\langle g\rangle$ for inertia. For a label $v$ let $D_v$ be its stabilizer in $D$. On the orbit cover the ramification index and residue degree of the component corresponding to $v$ are
\[
 e_v=[I:I\cap D_v],\qquad f_v=[D:ID_v].
\]
Indeed an $I$-orbit completes over a transverse disc with multiplicity its length, and transport permutes these orbits with stabilizer $ID_v$. If $gv=v$, the normalization of this component is the quotient of the normalized Galois component by $D_v/I$. Thus for a class $\alpha$ of top degree there, writing $q$ for the quotient map and $Y_0$ for the normalized Galois component,
\[
 \int_{Y_0/(D_v/I)}\alpha
   =\frac{f_v}{[D:I]}\int_{Y_0}q^*\alpha.
\]
In particular the factor for the integral moment of a fixed root is $f_v$, since its evaluation is defined on the orbit cover itself. For a projected rational label the same integrality assertion requires an actual lift. If only a multiple $Nv$ is evaluated there, the $j$-th moment acquires the factor $N^{2j}$.

\begin{lemma}[Restriction to a star hyperplane]\label{lem:exc-restrict}
Let $S$ be the image of an orbit in the simple abelian variety $A'$ of dimension $n$, with $\dim S=n-2$. Assume the evaluations are distinct over a general direction and the orbit is birational to the projectivized conormal of $S$. Over a fixed hyperplane of the star there is exactly one component of the orbit cover dominating $S$. It has multiplicity one and maps birationally onto $S$.
\end{lemma}
\begin{proof}
Projection and evaluation give a finite birational map to the conormal incidence, since the map is proper with finite fibres. The normal orbit cover therefore agrees over $S_{\mathrm{sm}}$ with the projectivized conormal bundle. Its fibre at $p$ is the line $\PP((T_pS)^\perp)$, in translation-invariant coordinates. If a fixed star hyperplane contained the general such line, then some $0\ne v\in\Lie A'$ would lie in $T_pS$ for general $p$. The corresponding invariant vector field is tangent to $S$, so $v\in\Lie\operatorname{Stab}(S)$, contradicting simplicity. Hence the fixed hyperplane cuts the general line transversely in one point.
\end{proof}

By the cycle description above, the dominating component comes from inertia-fixed labels. Its top evaluation moment equals the full-star moment cut by one hyperplane.

In Section~\ref{sec:all-E8five} we also restrict to the pencil of hyperplanes containing the translated tangent space at a general smooth image point, with one root marked. On a splitting component the marked evaluation is constant, so only its orthogonal complement contributes to the trace. The sum over the partners counts each ordered choice once at every ordinary direction after division by the degree over the pencil. This agrees with integration on the incidence of partners even when that incidence splits.

\subsection{Signed axes over a carrying centre}
In the setting of Section~\ref{sec:all-E7axes} or Section~\ref{sec:all-E8five}, the signed axes form an actual set of labels over the incidence prime, after one common integral multiplication of the fixed-space representatives. The choice is invariant under transport, since the fixed-space projection commutes with the decomposition group, and the ranks of vertical derivatives over the base are intrinsic algebraic conditions at the generic point. Thus the designation of the nonconstant signed axes, or of the inactive frame in the $E_8$ calculation, is preserved by transport on a dense open. A marked motion on one fixed line has trivial action on the signed labels since they come from the line cover. The evaluation at different markings need not be constant.

Fix a general hyperplane of the pencil through the linear centre $Z$ and identify its complement of $Z$ with the affine space of markings $b$. Assume that the projected tangent curve in $Z^\vee$ is fixed. Write $Q$ for its normalization, $k_0=\CC(Q)$ and $\ell_x$ for a rational representative of the linear form at $x\in Q$. We use the case where, for a general marking, the unsigned cover is birational via the projected tangent to the incidence $z\in\PP(\ker\ell_x)$, and the signed cover comes from a double cover of $Q$. The unsigned identification is birational over the marking space, since the rational map has degree one on general fibres.

The signed extension over $k_0(b,z)$ is quadratic. Its square class comes from $k_0(b)$. Indeed an odd valuation on a prime of the projective $z$-fibre over $k_0(b)$ would give a branch divisor dominating $(x,b)$. In characteristic zero this ramification persists on a general marking, contrary to pullback from the double cover of $Q$. Unique factorization on an affine chart of $\PP(\ker\ell_x)$ gives the assertion.

Represent the class by a square-free polynomial $h(b)$ over $k_0$, retaining its constant factor. For generic $z\in\PP(\ker\ell_x)$ choose a vector representing $z$ and write $b=b'+tz$ in complementary affine coordinates over $k_0(z)$. The field of signed labels is pulled back from the field of lines by adjoining the marking parameter $t$. Indeed the labels are defined on lines, and the unsigned point $x$ stays fixed on each such line, since for general $z$ there are only finitely many possibilities for $x$. Thus the square class of $h(b'+tz)$ comes from $k_0(z,b')$. This polynomial is square-free over $k_0(z)$ in $(b',t)$, by pure transcendence and the invertible linear change of variables. Any irreducible factor involving $t$ would have odd valuation in $k_0(z,b')[t]$. Hence $\partial_z h=0$ for generic $z$, and therefore in every direction of $\ker\ell_x$. We obtain $h\in k_0[v]$ for $v=\ell_x(b)$.

Normalize the product of $Q$ and the affine marking space in the extension given by $w^2=h(\ell_x(b))$. After shrinking the marking space this is a smooth proper family of curves by normality of its generic fibre and generic smoothness. The signed incidence is generically a projective bundle over this family, with fibre $\PP(\ker\ell_x)$. Its actual evaluation after the fixed multiplication descends rationally, since an abelian variety contains no rational curves, and extends by the extension theorem for abelian schemes. Thus its pullback on first cohomology divided by the multiplier is a homomorphism of rational local systems on the marking space itself. The displayed field description determines the family there, including its sign. In particular one need not pass to a finite cover of the punctured transverse disc to compare monodromies.

\section{\texorpdfstring{The nonprincipal $E_6$ case in dimension eight}{The nonprincipal E6 case in dimension eight}}\label{sec:all-pinch}

We exclude $E_6$ for $n=4$ and $d>1$. We use Proposition~\ref{gn:fixed} for a translation of order four.

\begin{proposition}\label{prop:exc-eight}
Suppose $n=4$, $b_2(X)\ge5$ and $d>1$. Then $W$ is not a single $E_6$ factor.
\end{proposition}
\begin{proof}
By Subsection~\ref{sec:all-Earithmetic-sub8}, the gluing index is three. In particular the diagram involution is absent. If $y=2$, apply Subsection~\ref{sec:all-residue-sub5}. For $y=1$ the unique possibility has $r=5$ and satisfies
\displaybox{d=k=16,\qquad M=4,\qquad (e_1,e_2,e_3,e_4)=(1,1,1,1).}
Thus $\Lambda_S$ is self-dual for $\lambda$, whence $G=S$ is isotropic. The weights have multiplicities $1^{19}\,2^2\,4^4$.

At an additive prime with monodromy $T$, put $V=(T-1)\Lambda$ and $j=\det((T-1)|_V)\in\{1,2,3\}$. Write $jg'$ for the alternating divisor of $V$. The image in $K$ is represented by $(T-1)V/(jg')$ as in Subsection~\ref{sec:parabolic-sub1}. For a basis $v,w$ with $\lambda(v,w)=jg'$,
\displaybox{\lambda\left(\frac{(T-1)v}{jg'},\frac{(T-1)w}{jg'}\right)=\pm\frac1{g'}.}
Since the image is contained in $S$, we get $g'=1$. Consequently an additive prime contributes no weight four. Such a weight therefore comes from a node, necessarily on a hyperplane since the nonlinear weight is one. The generator of its local kernel image has order four and lies in $S=G$. Its translation fixes the singular stratum, contradicting Proposition~\ref{gn:fixed}.
\end{proof}

\section{\texorpdfstring{The nonprincipal $E_6$ case in dimension ten}{The nonprincipal E6 case in dimension ten}}\label{sec:all-E6five}

We exclude $E_6$ in dimension ten when $d>1$. The even root weight is excluded by Subsection~\ref{sec:all-residue-sub5}. For $y=1$, Subsection~\ref{sec:all-Earithmetic-sub8} gives $\sigma=1$ and $[\pr_W L:R]=3$. The only remaining possibility has
\displaybox{r=6,\qquad d=k=32,\qquad (s_i)=1^{18}2^{12}.}
By Subsection~\ref{sec:all-Earithmetic-sub9} the lattice $B=\Lambda+\Lambda_S=\Lambda_S$ of Section~\ref{sec:all-ineq} has elementary divisors $(1,1,1,1,1)$ for $Q=\lambda|_B$. Hence it is self-dual and $G^\perp=G$. In particular $G$ is maximal isotropic in the kernel of the polarization. Put $P=A'=A/G$, with the induced principal polarization of class $\eta$. The identification $H^1(P,\ZZ)=B$ carries its inverse polarization pairing to $Q$. Work with the Picard-rank-two section model. The very general fibre is simple with full symplectic Hodge group, and the star group contains the determinant-one Weyl group. The gluing has index three. Since monodromy fixes the complementary lattice pointwise, it fixes the entire discriminant group of the root lattice, excluding the diagram involution.

\subsection{The two conormal orbits}
The oriented roots give actual evaluations on $A'$. The primal lifts modulo $G$ are additive by their uniqueness. The minuscule weights lift on this star by the torsor argument of \hyperref[sec:all-lift]{the lifting calculation}, since the centre has order three with trivial action, and $A'\to A^\vee$ has degree $d^2/k$, a power of two. Thus fixed 3-torsion on $A'$ vanishes as on $A^\vee$. At an ordinary nonlinear reflection or type II rotation there is a fixed minuscule weight representing a generator modulo the roots. Indeed every root and every root triangle of type $A_2$ is conjugate to one in the $D_5$ fixing that weight, as in Subsection~\ref{sec:all-Earithmetic-sub5}. These observations apply the trivial-action criterion to $A'$ itself. The lifts are additive in the weight lattice. Use a single orbit of twenty-seven, denoting the evaluations by $p_u$.

In the notation of \hyperref[sec:all-Ecases]{the exceptional calculation}, the third root coefficient $R$ is positive integral at most two. The minuscule coefficient $(2-R)/6$ is integral since the first three elementary divisors of $Q$ are one. Thus $R=2$, and the fourth root coefficient is one. The twenty-seven evaluations have rank two and the seventy-two root evaluations have rank four. Their images are irreducible subvarieties $S,Z\subset A'$, respectively. They have alternating functionals $Q^2/2!$ and $Q^4/4!$. For $S$ one uses the second moment on cutting the conormal with two star hyperplanes, since on its general fibre $\PP^2$ their intersection has degree one. Every root $\alpha$ is a difference of two weights of this orbit. Indeed the weights span the root space and their pairings with $\alpha$ lie in $\{0,\pm1\}$. By reflection one can choose $u$ with $(u,\alpha)=1$, whence $\alpha=u-s_\alpha u$. Additivity gives $Z\subset S-S$. Both sides are irreducible and $\dim Z=4=2\dim S$, so equality holds. All these uses of conormal birationality are unchanged by finite isogenies and by the lifts because multiplication by three identifies minuscule evaluations with the evaluations of three times the label, distinct over a general star direction.

\subsection{The triple point and the fixed cubic}
The two alternating functionals just computed identify the integral cycle classes on $P$ as $[S]=\eta^3/3!$, $[Z]=\eta$.
Indeed in a symplectic basis of $B$ the functional obtained by cupping with $\eta^{5-j}/(5-j)!$ and integrating is $Q^j/j!$. Apply this with $j=2,4$. Thus $\Theta=Z=S-S$ is a theta divisor for the given principal polarization. Since $P$ is simple, $(P,\eta)$ is indecomposable.

The Gauss map of $\Theta$ has degree $72$ by the birational root incidence. On a genus-five Jacobian the Gauss map of a theta divisor has degree at most $\binom84=70$. Indeed a smooth point of $W_4(C)$ is represented by a unique effective divisor $D$ of degree four. Its conormal line is $H^0(C,K_C(-D))$ by the differential of the Abel map. Over a general differential one can therefore choose only four of its eight distinct zeros. Hence $P$ is not a Jacobian. If $S$ were singular, \cite[Theorem~4.1]{CMPS18} applied to $S$ and $-S$ would give a hyperelliptic Jacobian. Thus $S$ is smooth.

By \cite[Theorem~6.1]{CMPS18}, $P$ is the intermediate Jacobian of a smooth cubic threefold and $S$ is, up to translation and sign, its Fano surface. By Mumford's tangent cone theorem \cite{Mum74}, the difference divisor $\Theta$ has its unique triple point at zero and the projectivized tangent cone there is the smooth cubic $Y_b$.

We show that $Y_b$ is a hyperplane section of a fixed integral cubic fourfold. In fact blowing up the ordinary triple point resolves the Gauss map there. The gradient along the exceptional cubic, after removing the common factor of order two, is the ordinary Gauss map of $Y_b$. The partial derivatives have no common zero there by smoothness. They give a finite map since their line bundle $\cO_{Y_b}(2)$ is ample, and this map is birational onto the dual hypersurface by biduality. The exceptional cubic gives a divisor in the normalized Gauss graph, and inversion fixes this divisor pointwise while acting nontrivially on the general point. The divisorial valuation of this exceptional cubic lies above the generic point of the dual hypersurface. Inversion gives a nonidentity element of its inertia group, since it fixes the exceptional cubic pointwise. The valuation is ramified in characteristic zero, so the dual hypersurface is a branch divisor of the star root cover. Here the function field of the cover is that of the graph and inversion is over the star.

The star cover is unramified where the line is transverse to the discriminant, hence every branch hypersurface comes from tangent lines to a nonlinear component or lines meeting a fixed codimension-two stratum. In the latter case the branch hypersurface is the projection of that stratum from $b$. Write $D_0$ for the corresponding fixed variety, with closure understood, and $D_0^*$ for its dual. If the branch comes from tangent lines, use conormal pairs $(z,\xi)$ of $D_0$ with $b\in\xi$. Differentiating the projection of $z$ from $b$ shows that its image tangent space lies in the hyperplane defined by $\xi$. At a general point of the branch equality follows by generic smoothness and the dimension of the branch. For a projected codimension-two stratum the tangent hyperplane of the projection lifts to the hyperplane spanned by $b$ and the tangent space of the stratum. In either case biduality gives $Y_b\subset D_0^*\cap b^\perp$. Since $b$ is very general, the presence of a threefold forces $\dim D_0^*=4$. The cut is irreducible and reduced by Bertini, hence is $Y_b$. This also gives $\deg D_0^*=3$. There are only finitely many original strata, hence only finitely many ambient cubics to consider.

For each candidate cubic consider the relative scheme of polarized group isomorphisms from $A/G$ to the intermediate Jacobian of its hyperplane sections on their common smooth open. It is of finite type, for instance by using the Hilbert scheme of graphs with Hilbert polynomial fixed by the polarizations. The requirement that the induced projective tangent identification agree with that of the recovered cubic is closed, being given in local frames by the minors for proportionality of two invertible matrices. The images in the base are constructible. Their finite union contains every very general point by the construction and the tangent identification in Section~\ref{sec:all-Ecubic}. One of these images contains a dense open, giving a single ambient cubic.

\subsection{Filling the quotient and comparing ranks}
Rational linearity transfers closedness of the periods of $X$ to the isogenous family $A/G$. The cubic identification above uses the projectivized vertical tangent space in the original symplectic coordinates. Thus the period argument of Section~\ref{sec:all-Ecubic} identifies $A/G$ over the ground field with the intermediate Jacobian of the generic hyperplane section.

The group $G$ acts by regular symplectic automorphisms of $X$. Indeed the birational translations fix the base class and act trivially modulo that class on the rank-two Néron--Severi space, by restriction to a general fibre. Finite order gives the identity on this space and hence regularity by the ample cone criterion. The mixed vertical-horizontal pairing shows that the scalar on the holomorphic symplectic form is one. The finite quotient $Y=X/G$ has canonical singularities and trivial canonical class by the symplectic quotient criterion, so is non-uniruled.

By Proposition~\ref{prop:exc-cubic}, $Y$ is birational to a smooth manifold $M$ of type $\mathrm{OG10}$, so $b_2(M)=24$.

Let $a$ be the number of prime divisors of $M$ exceptional over $Y$. On a common resolution of $Y$ and $M$ the canonical forms agree up to scalar by birationality and the canonical quotient singularities. Thus any divisor on $M$ exceptional over $Y$ has discrepancy zero, and a divisor of $Y$ cannot disappear over the smooth $M$. We claim $b_2(M)\le b_2(X)+a$. Indeed the rational map $X\dashrightarrow M$ induces an injection of transcendental cohomology by resolving and using the degree formula, since the exceptional classes of the resolution over $X$ are algebraic. For the algebraic part, pushforward of divisors from $M$ to $Y$ is onto the class group modulo linear equivalence with kernel generated by the new divisors. The class group of $Y$ injects rationally by pullback into that of $X$. Indeed pull back a Weil divisor with the ramification indices in codimension one, then push forward. The composite is multiplication by $|G|$, and the norm takes principal divisors to principal divisors. Both smooth hyper-K\"ahler varieties have vanishing $H^1(\cO)$.

Only images of codimension-two fixed components can give discrepancy-zero exceptional divisors on the quotient. Extend such a valuation to $X$, with cyclic inertia of order $e$. Its log discrepancy on $X$ is $e$ by the finite ramification formula. For $e=1$ it could not be exceptional over a smooth variety. At the generic centre of the lifted valuation choose normal parameters diagonalizing a generator of inertia, chosen to act by a primitive $e$-th root on the valuation uniformizer. The orders of the parameters have the corresponding residues modulo $e$ since inertia fixes the residue field. The log discrepancy on a smooth variety is at least their sum, by the normal crossings discrepancy bound, or by differentiating these parameters. If the fixed component has codimension $2m$, the symplectic weights come in $m$ opposite nonzero pairs, so the sum is at least $me$, with any additional parameter contributing positively. This forces $m=1$ and the centre to be the entire fixed component. At a general point of such a component the stabilizer fixes its tangent space pointwise and acts faithfully on the symplectic normal plane by finite linearization. As a finite abelian subgroup of $\mathrm{SL}_2$ it is cyclic, of order $h$. There are at most $h-1$ discrepancy-zero divisors by the minimal resolution of $A_{h-1}$, also an upper bound in the presence of monodromy.

A codimension-two fixed component is symplectic of dimension eight, so its intersection with a Lagrangian fibre has dimension at most four. It therefore lies over a prime discriminant component. Over a general point of such a prime it must lie in the singular stratum, the smooth group orbit being free for nonidentity torsion translations by specialization in characteristic zero. There is a unique irreducible singular stratum in each rank-one integral fibre, by the ruled model or the transitive additive untangling of \hyperref[sec:heights]{the local calculation}. Thus each prime contributes at most one such centre. At a node of weight $s$ the torus stabilizer meets the polarization kernel in order $s$, by divisibility of the primitive period. In the additive cases the central singular stratum on the étale untangling is a copy of the abelian factor. Translation by its invariant real period torus acts freely there and the deck group has order $j$. Every invariant torsion point has a representative in the rational invariant space modulo the lattice, by saturation of $(T-1)\Lambda$. Consequently the stabilizer downstairs has order at most $j$. The local pairing in the proof of Proposition~\ref{prop:exc-eight} and isotropy of $S$ force the smaller additive entry to be one. Thus the only possibilities are II with $j=1$ and III/2 with $j=2$ and formal weights $1,2$.

It follows that
\displaybox{24=b_2(M)\le r+a\le r+\#\{\text{formal entries of weight two}\}.}
Here a node contributes at most $s-1$, type II contributes zero and type III/2 contributes at most one. Each possible positive contribution uses a distinct formal entry of weight two. The right side is $6+12=18$, a contradiction.

\section{Seven roots and the specialization of the minuscule surface}\label{sec:all-E7surface}

We determine the image of the minuscule orbit for $E_7$ and its restriction to the hyperplane of directions through the common centre.

The nonprincipal $E_7$ rows of Subsection~\ref{sec:all-Earithmetic-sub8} all have $n=4$, nonlinear root weight $y=2$, gluing index $i=2$, $\sigma=1$ and $d_2$ even by Subsection~\ref{sec:all-Earithmetic-sub9}. Here $y$ is denoted by $g$ in the arithmetic table. All formal weights are powers of two. By Subsections~\ref{sec:all-residue-sub6}--\ref{sec:all-residue-sub8}, every odd-weight component contains the same carrying centre and the total number of odd entries is at most six. This removes the rows with eight or twelve odd entries, including the $d=64$ rows with $r=5$. Of the nine possibilities with four odd entries, $d=80$ is excluded by Subsection~\ref{sec:all-Earithmetic-sub9}.

\subsection{The two general orbits}\label{sec:all-E7surface-sub1}
Keep the notation $\lambda,\Lambda,K,G,S,\Lambda_S,d_j,e_j$ of Section~\ref{sec:all-Earithmetic}.

The eight remaining possibilities are listed below. An entry $\mathcal E$ allows each member of the set
\displaybox{\mathcal E=\bigl\{(1/4,1,1,1),\ (1/2,1/2,1,1)\bigr\}.}
The exponents in the last column are multiplicities.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}lllllll@{}}\toprule
$r$ & $d$ & $k$ & $M$ & $(d_j)$ & $(e_j)$ & Formal weights \\
\midrule
5 & 16 & 4 & 2 & $(1,2,2,4)$ & $(1/2,1/2,1,1)$ & $1^4\,2^{22}$ \\
5 & 32 & 16 & 2 & $(1,2,4,4)$ & $(1/2,1,1,1)$ & $1^4\,2^{22}$ \\
7 & 64 & 16 & 4 & $(1,2,2,16)$ & $\mathcal E$ & $1^4\,2^{20}\,4^4$ \\
7 & 64 & 16 & 4 & $(1,2,4,8)$ & $\mathcal E$ & $1^4\,2^{20}\,4^4$ \\
7 & 64 & 16 & 4 & $(1,4,4,4)$ & $\mathcal E$ & $1^4\,2^{20}\,4^4$ \\

\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
Normalize roots to squared length two. By \hyperref[sec:all-ineq]{the common-target calculation}, equations \eqref{eq:all-ineq-10}--\eqref{eq:all-ineq-11}, the simultaneous root evaluation uses the lattice $B=\Lambda+2\Lambda_S$ and the alternating form $Q=\lambda/2$. Its rational elementary divisors $\epsilon_j$ and their product $D$ satisfy
\displaybox{\epsilon_j\mid d_j/2,\qquad \epsilon_j\mid 2e_j,\qquad
 D=\prod_{j=1}^4\epsilon_j=\frac{d}{16\,|2S|}.}
Here divisibility means that the quotient is integral. Since $d_1=1$ and the other three $d_j$ are even, we have
\displaybox{|S|=\frac{d^2}{k},\qquad |S[2]|\le |K[2]|=2^6,\qquad
 |2S|=\frac{|S|}{|S[2]|}.}
Write $R$ and $\beta$ for the third moments times orbit size on the root and minuscule orbits, in standard root coordinates. By Subsections~\ref{sec:all-Ecases-sub2}--\ref{sec:all-Ecases-sub3} the second coefficients are $8$ and $2$, respectively, and $0<R\le 2$, $R+2\beta=2$.
In particular the root evaluation has rank three, so the divisor estimate \eqref{eq:all-ineq-12} of Section~\ref{sec:all-ineq} applies. That estimate and the integral third moment on $B$ give
\displaybox{2DR^2\ge 8,\qquad
 R\epsilon_1\epsilon_2\epsilon_3\in\ZZ_{>0},\qquad
 R\,\frac{d_1d_2d_3}{8}\in\ZZ_{>0}.}
The last assertion follows from $\epsilon_j\mid d_j/2$. For the geometric argument we need only $2\mid d_2$, $4\mid d_4$ and the pairs $(d,k)$ in the table. Indeed $4\nmid d_4$ would give $v_2(d)=\sum_{j=2}^4 v_2(d_j)\le3$, contradicting $16\mid d$. We check the three values of $d$ separately.

\begin{enumerate}
\item For $d=16$ we have $|S|=64$ and $M=2$, so $|2S|=1$ and $D=1$. The divisor estimate forces $R=2$.
\item For $d=32$ we again have $|S|=64$ and $M=2$, giving $D=2$. Since $4\mid d_4$, we have $d_1d_2d_3\mid8$, so $R$ is integral. Since $R^2\ge 2$, we get $R=2$.
\item For $d=64$ all six rows have $|S|=256$. Hence $|2S|\ge4$ and $D=4/|2S|\le1$. The divisor estimate forces $D=1$, $|2S|=4$ and $R=2$. This applies also to $(1,4,4,4)$, where the third moment on $\Lambda$ alone gives only $2R\in\ZZ$.

\end{enumerate}
Thus the $56$ minuscule weights have third coefficient $\beta=0$ and positive second coefficient. Their evaluation has rank exactly two. Fix a very general $b$ and now use $A_b^\vee$ as target. Choose a common positive integer multiple of the dual labels for which all evaluations are defined. The evaluation image is a surface $S_0\subset A_b^\vee$.

By Section~\ref{sec:all-star} and Section~\ref{sec:all-EFspecial}, the finite normal minuscule cover of the star $\PP^3$ is birational to the projectivized conormal variety of $S_0$. Its image under projection and evaluation is the whole conormal variety, including at special directions. This variety is therefore finite over the star. Above a smooth point of $S_0$ the normal cover agrees with the conormal projective bundle, since the bundle there is smooth. After any further common nonzero integral multiplication the labels still have distinct evaluations at a general pointed line, and the same argument applies. A very general choice allows all these multiplications simultaneously.

\subsection{The 56 weights at a carrying centre}
By Subsections~\ref{sec:all-residue-sub6}--\ref{sec:all-residue-sub9} the carrying point in a general plane lies on a fixed linear centre $Z\simeq\PP^2\subset B_{\mathrm{base}}=\PP^4$. Its incident-line divisor cuts the star at $b$ in the plane $P$ of lines $bz$ with $z\in Z$. The inertia generator $g$ acts by minus the identity on a moving lattice $D_4$ or $D_4\oplus A_1$. The same residue argument excludes $D_5$.

Writing $e_j$ now for the orthonormal coordinate vectors, use the model $E_7\subset E_8$ perpendicular to $e_7-e_8$, with the first four coordinates for $D_4$. Its perpendicular in $E_7$ is $A_1^3$, with roots
\displaybox{u_1=e_5+e_6,\qquad u_2=e_5-e_6,\qquad u_3=e_7+e_8.}
There is a single parabolic $D_4$ up to conjugacy, as seen from the Dynkin diagram. The normalizer permutes the three further root axes by simultaneous triality. Indeed $D_4\oplus A_1^3$ has index four in $E_7$, and the glue pairs the three nonzero discriminant classes of $D_4$ with the three two-element subsets of the axes. Thus any of the three axes can serve as the additional moved root. Projecting the $E_8$ roots with pairing one against $e_7-e_8$ gives the minuscule weights
\displaybox{\frac{\pm u_1\pm u_2\pm u_3}{2},
 \qquad
\pm\frac{u_i}{2}+v.}
For each $1\le i\le3$, the vector $v$ ranges over the eight shortest weights in one nonzero discriminant class of $D_4$. The three classes correspond bijectively to the three indices. The two families have sizes $8$ and $48$.

By Lemma~\ref{lem:exc-restrict}, exactly one component over $P$ dominates $S_0$, and it has multiplicity one. The multiplicity is the length of an inertia cycle by Subsection~\ref{sec:all-EFspecial-sub2}. Thus $g$ fixes some minuscule weight. This excludes $D_4\oplus A_1$, since the first eight weights all have a nonzero component on the extra axis and the remaining forty-eight have nonzero $D_4$-projection.

Restrict the evaluations to the normalization of a component over $P$ in the Galois cover, with inertia $g$. After a common multiplication the evaluations depend only on orthogonal projection to $W^g$, by averaging over inertia on its fixed locus as in Section~\ref{sec:all-EFspecial}. Let $v_i$ be the evaluations of the three projected half-roots $u_i/2$. Each occurs as the projection of a moved minuscule weight. Its cycle has length two and hence cannot occur on the unique component dominating $S_0$. Its image has dimension at most one, also after multiplication since multiplication is finite. The restricted trace identity of Section~\ref{sec:all-lift} is supported on the three axes. Their joint rank is at least two. Otherwise the square of the sum of their pulled-back polarization forms would vanish, whereas this sum is a positive multiple of the hyperplane class in cohomology by the trace identity. Transport acts by signed permutations on the axes, preserving the perpendicular root lattice.

Call an axis active if its evaluation is nonconstant. Under transport with $b$ fixed and $z$ varying, the active axes form a single orbit of size $s=2$ or $3$. To see this, a singleton would give a class $v_i^*a\smile v_i^*a'$ invariant under the covering group for every pair $a,a'\in H^1(A_b^\vee,\QQ)$. The two signs cancel, so this class descends in rational cohomology to a multiple of the hyperplane class on $P$. Its square vanishes since the map has curve image. Thus the multiple is zero for every pair, contrary to positivity of the pullback of a polarization. There are at least two active axes by the joint rank bound, and the absence of a singleton gives the assertion.

The action on the $2s$ oriented labels is also transitive. Otherwise one orbit would choose a sign on each axis. The sum of those signed evaluations would descend to $P$ and hence be constant. For $s=2$ this contradicts joint rank two. For $s=3$ each pair of curves varies independently. Indeed transport is transitive on pairs, so if one pair had joint rank one, the kernels of the three differentials would coincide at a general point, contradicting joint rank two. The sum of the first two image curves has dimension two by simplicity and cannot lie in a translate of the third. This rules out an invariant sign choice.

The same independence and nonconstancy imply that distinct active labels have distinct generic values under any further fixed nonzero integral multiplication. A common doubling clears the half-root denominators, and any inactive terms in a projected weight contribute only a constant translation on the chosen component.

\subsection{The plane of directions}\label{sec:all-E7surface-sub3}
Let $C$ be the normalization of the common image curve of an active label and let $Y$ be the normal degree-$2s$ cover of $P$ recording the signed axis. Evaluation lifts to $Y\to C$ by normality. At a general value $p\in C$, the translated tangent line of its image determines a covector at $b$ up to scale. That covector annihilates the direction $bz$. Indeed the two-form on the marked family is pulled back from the labelled-line space. Pair a variation of $z$ at fixed $b$ with a motion of $b$ on the fixed marked line. The pairing vanishes, which gives the assertion even when the curve consists of singular points of $S_0$.

The fibre over $p$ thus maps onto a line $\ell_p$ in $P\simeq Z$. The linear equation on $P$ is nonzero for general $p$, and the lines vary nontrivially. In fact the translated tangents of the curve span the full abelian tangent space since the curve generates the simple abelian variety up to translation. Restriction of the covectors to the three-dimensional space of directions underlying $P$ therefore spans its entire dual. Thus the image curve $B_0\subset Z^\vee$ of the map $p\mapsto\ell_p$ is nondegenerate, of degree at least two.

Opposite evaluations determine the same line. Over a general $z$, the $s$ unsigned axes determine distinct points of $B_0$. Indeed equality gives an invariant equivalence relation on a transitive set of prime size two or three. All equivalence classes have the same size. Universal equality would imply joint rank at most one, since the nonconstant morphism $C\to B_0$ is finite.

Finally $Y$ maps birationally onto the incidence of pairs $(p,z)$ with $z\in\ell_p$. It dominates this irreducible incidence surface by dimension, and the $2s$ distinct evaluations over general $z$ give generic injectivity. Hence every line from $B_0$ through a general $z$ occurs, and each such line contributes exactly the two opposite evaluations. We conclude that $\deg B_0=s$, $\deg(C\to B_0)=2$,
with the double cover given generically by sign.

\section{\texorpdfstring{Projected minuscule axes for $E_7$ in dimension eight}{Projected minuscule axes for E7 in dimension eight}}\label{sec:all-E7axes}

We exclude the two cases in Section~\ref{sec:all-E7surface}. Thus $n=4$, $y=2$, $Z=\PP^2\subset B=\PP^4$, and inertia acts by $-1$ on $D_4$ and by $1$ on its perpendicular $A_1^3$. We use the common multiple of the projected labels with values in $A_b^\vee$ constructed there.

\subsection{Two active axes}
Suppose precisely two half-axis evaluations are nonconstant on the cover of the plane of directions meeting $Z$. By the list in Section~\ref{sec:all-E7surface}, $\mu=(u_1+u_2+u_3)/2$ is minuscule.

Let $C\subset A_b^\vee$ be the common image of the two active half-axes, as in Subsection~\ref{sec:all-E7surface-sub3}. The third evaluation is constant, say $p_0$. On the Galois component the first two evaluations induce a dominant map to $C\times C$, by their joint rank. The minuscule weight $\mu$ therefore gives $p_0+C+C\subset S_0$. Since $C$ generates $A_b^\vee$ up to translation, its translated tangent directions span the tangent space. Hence the sum has dimension two, and $S_0=p_0+C+C$.

Let $\Gamma\subset\PP(\Lie A_b^\vee)\simeq\PP^3$ be the curve of translated tangent directions to $C$. It is integral and nondegenerate, of degree $d_\Gamma\ge3$. For a general plane $P$, the monodromy on $P\cap\Gamma$ is the full symmetric group. Indeed the incidence of two distinct smooth points and planes through them is irreducible, hence the action is doubly transitive. A general smooth tangency gives a transposition by biduality. The points of $P\cap\Gamma$ span $P$, since a second plane containing them would cut out the same divisor on the normalization and consequently be proportional to $P$. Thus no three of these points are collinear, by transitivity on triples.

For $p$ general on $S_0$, generic smoothness of addition shows that $\PP(T_pS_0)$ joins the two translated tangent directions of a general presentation of $p-p_0$. Over a general plane $P$ the conormal incidence consists of 56 such points by Subsection~\ref{sec:all-E7surface-sub1}. Consequently the assignment
$\{\pm p\}\longmapsto \PP(T_pS_0)\cap\Gamma$
defines an equivariant map from the 28 antipodal pairs to the two-element subsets of $P\cap\Gamma$. Indeed the projective tangent lines at $p,-p$ coincide, and there are no collinear triples in the section. The map is defined on the common open of the star where the two finite covers are étale and the stated general-position conditions hold. Restricting to this open preserves both monodromy images. Its image is a nonempty invariant subset, so the map is surjective by transitivity on two-element subsets.

The even Weyl group of $E_7$ is doubly transitive on its 28 antipodal pairs. To verify this, conjugate by the change of sign of $e_8$ and one of $e_1,\ldots,e_6$, so that the defining perpendicular is $e_7+e_8$. Put $h=(e_7-e_8)/2$. The minuscule set consists of the 24 vectors $\pm e_i\pm h$ for $1\le i\le6$, and the 32 half-sign vectors on the first six coordinates with even minus parity. Relative to $e_1+h$, orient each of the other 27 pairs to have inner product $1/2$. Under the stabilizing $D_5$ signed permutations on indices 2 to 6 these are three sets of sizes 1, 10, 16, respectively $e_1-h$, $\pm e_i+h$ for $i\ge2$, and the half-signs with positive first sign. The even Weyl subgroup of this $D_5$ remains transitive on each set, since each stabilizer contains an odd reflection. The reflection in
$(e_1-e_2+e_3+e_4+e_5+e_6)/2-h$
fixes $e_1+h$ and links the first and second sets to the third. Compose it with an odd element of the stabilizing $D_5$ for even parity. The even Weyl group itself is transitive on minuscule weights by the odd reflection in a stabilizer. In the displayed reflection, the pairing with $e_1-h$ is one and that with $e_2+h$ is minus one, so their images have half-integral first six coordinates as required. This proves the assertion.

Equality of images is therefore an invariant equivalence relation for a doubly transitive action. As $d_\Gamma\ge3$, there is more than one image, so no two distinct pairs are equivalent. Hence $\binom{d_\Gamma}{2}=28$ and $d_\Gamma=8$. This is impossible. The two-element subsets of an eight-element set are not doubly transitive under the symmetric group, since the cardinality of the intersection of two such subsets is invariant.

\subsection{The cubic alternative for three active axes}
For this argument use a common multiple $N$ of the half-axis labels to have actual evaluations into $A_b^\vee$. Their trace on the degree-six signed cover of $Z$, with one power of the pulled-back line class, divided by $N^2$, is $\lambda/2$ on $\Lambda_{\QQ}$. Indeed in the normalized coordinates the evaluations use $u_i/(2\sqrt2)$ of squared length one quarter. Both signs of each contribute to the trace. Put
$B_0=\{a\in\Lambda:\lambda(a,\Lambda)\subset 2\ZZ\}$.
Since $2\mid d_2$ and $4\mid d_4$, we have
\begin{equation}\label{eq:all-E7axes-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \rk _{\FF_2}
              ((\lambda/2)|_{B_0}\bmod2)\le4 .$}
\end{equation}
Indeed, the elementary factors before ordering are $2,d_2/2,d_3/2,d_4/2$, since on the first symplectic plane both generators must be doubled. Only the middle two factors can be odd.

Suppose all three axes are active, with oriented cover transitive over the general incident plane. By Section~\ref{sec:all-E7surface}, for general $b$ the evaluation on the signed cover is a curve, and the general fibre of its map to the normalized image is mapped with degree one onto a line in $Z$, with that line determined by the tangent direction in $A_b^\vee$ via the symplectic pairing. In particular the degree-one assertion is for the entire general fibre. The curve image is invariant under negation. Write $C_b$ for its normalization. By the trace and degree-one assertion the pullback on cohomology divided by $N$ gives a rational map
\begin{equation}\label{eq:all-E7axes-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \phi:\Lambda_{\QQ}\longrightarrow H^1(C_b,\QQ),\qquad
        (\phi a,\phi a')=\lambda(a,a')/2$}
\end{equation}
which is injective. We identify first cohomology with first homology by Poincaré duality, using compatible orientation conventions. The evaluations give this map of rational local systems over a suitable open.

By Subsection~\ref{sec:all-E7surface-sub3}, the quotient $Q_b$ of $C_b$ by sign is the normalization of an integral plane cubic. For the double cover $x:C_b\to Q_b$ and the line $L_x\subset Z$ represented by $x$, the signed incidence is birational to
$\{(p,z)\in C_b\times Z:z\in L_{x(p)}\}$.

\subsubsection*{Fixing an angular hyperplane}
Fix a general member $H_u\simeq\PP^3$ of the pencil of hyperplanes through $Z$, and vary $b\in H_u\setminus Z\simeq\mathbf A^3$. For this variation the unoriented axis cover over $Z$ is fixed. For general $z$, continuation over all lines through $z$ commutes with the oriented meridian $g$ at the incident divisor. For non-angular meridians the disjoint-cluster argument of Subsections~\ref{sec:all-exceptions-sub2}--\ref{sec:all-exceptions-sub3} lifts the motion to one that fixes the moving $D_4$ pointwise. In the $E_7$ Weyl group the pointwise stabilizer is generated by the perpendicular root reflections, so it changes at most the signs of the three axes. The direction cover of unoriented axes over $z$ is therefore pulled back from the angular line on its good open. For fixed general $u$ it is trivial in the remaining affine two-space of directions, because that space is simply connected and the additional deleted divisors have trivial inertia. The same conclusion holds for marked points $b$, adding the marking along each line. As $z$ varies generally, the unoriented covering over $(b,z)$ is thus pulled back from $z$. For example restrict to a dense open over $Z$ where projection is topologically locally trivial, use the exact sequence on fundamental groups, and pass to the finite fields of definition.

The cubic just found is fixed as $b$ varies in this angular hyperplane. Indeed its dual is a nonlinear branch component of the fixed degree-three cover over $Z$, by a general simple tangency to the cubic. Thus there are only finitely many possibilities, and the construction varies algebraically. Denote the fixed normalization by $Q$. The identification of the unoriented cover with the incidence of $L_x$ for $x\in Q$ persists in the family. There is no ambiguity from a deck transformation, since the transitive monodromy of the degree-three incidence contains a transposition and is $S_3$. One can also take the line given by the actual projected differential, which identifies the generic degree-three fields directly.

\subsubsection*{The signed field and a holomorphic two-form}
In affine coordinates on $H_u\setminus Z$, the plane at infinity is $Z$. Work over a dense open of $Q$, choosing a representative linear form $\ell_x$ for its point in $Z^*$, so that $L_x=\PP(\ker\ell_x)$. Write
$v=\ell_x(b)$.
By the square-class descent of Section~\ref{sec:all-EFspecial}, the signed double cover of the incidence is pulled back birationally from a double cover of the $(x,v)$-surface. Indeed the fibres in $z$ are rational lines, and the translations of $b$ preserving the incidence line span $\ker\ell_x$.

Denote by $F$ a smooth projective model of this double cover of $(x,v)$. On a smooth projective model of the signed marked incidence there is a holomorphic two-form $\beta$ pulled back from the symplectic form by evaluation, after a fixed multiple and isogeny back to the original fibration. It is regular by resolution of rational maps to the compact smooth total space. It vanishes on pairs of motions with $b$ fixed, and on pairs with $z$ fixed. For the second assertion use the constant-intercept limit at the incident divisor proved in Subsection~\ref{sec:all-exceptions-sub4}, which does not require a block hypothesis. In parameters $(x,z,b)$ with $z$ running along $L_x$, the first assertion eliminates the purely vertical terms, and the second eliminates all terms purely in $b$. The derivative along the $z$-fibre is zero for the evaluations by the curve description. The remaining mixed part pairs a motion of $x$ with the cotangent of the translated tangent direction of $C_b$. On the affine $b$-space this direction is exactly the covector $\ell_x$ up to scalar, by the definition of the projected line. Hence locally
$\beta=f\,dx\wedge dv$, since $dv=\ell_x(db)+(\partial_x\ell_x)(b)\,dx$.
It is nonzero since the curve generates the abelian variety. Closedness gives $df\wedge dx\wedge dv=0$. The generic fibre over $F$ is rational with coordinates $z$ along the line and two free affine $b$-coordinates, so $f$ descends to $F$. The resulting two-form is holomorphic on $F$. For instance resolve the dominant map to $F$, slice to a generically finite proper map and test poles over each prime divisor. A pole of a two-form remains a pole after ramified pullback by the local formula $t=u^e$. The form is anti-invariant under the sign, since its mixed pairing changes sign with the evaluation.

After resolving the projection $F\to Q$, contract the two-form with a lift of a nonzero tangent vector at a general base point and restrict to the smooth complete fibre. This is independent of the lift, since a two-form restricts to zero on a curve. The resulting holomorphic differential is nonzero at a general point by nonvanishing of the two-form. A disconnected double cover of the $v$-line would consist of two rational curves and admit no such differential. Thus the cover is connected of positive genus and has at least four branch points by Riemann--Hurwitz. At most one is the point at infinity. In the affine $v$-line there are therefore irreducible horizontal branch curves with degrees $m_i$ over $Q$ satisfying
\begin{equation}\label{eq:all-E7axes-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \sum_i m_i\ge3 .$}
\end{equation}
\subsubsection*{Counting integral vanishing circles}
Map each of these horizontal branch curves birationally to a projective curve $R_i\subset H_u^*$ by $(x,v)\mapsto[\ell_x:-v]$. Indeed projection away from the vertex recovers $x$ birationally on the cubic, and then $v$ is recovered in the chosen trivialization. The curves are distinct and their degrees satisfy
\begin{equation}\label{eq:all-E7axes-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle d_i=\deg R_i\ge3m_i .$}
\end{equation}
This follows by projecting to the plane cubic, with any base points of the projection adding nonnegative degree. For general $b$ the intersections of $R_i$ with the plane represented by $b$ give $d_i$ branch points of $C_b\to Q$, since this is exactly the restriction $v=\ell_x(b)$. Other fixed branch points on $Q$ are allowed.

A general simple tangency to $R_i$ merges two of these branch points, producing a single ordinary node on the double cover, with first-order smoothing. All these assertions are on a dense open of the dual hypersurface. Ordinary unique tangency follows by duality and generic smoothness. It occurs at an affine $v$ and an unramified $x$ over the smooth cubic locus. The finitely many exceptional $x$, poles or crossings of the horizontal branches cause only linear conditions on $b$ for a graph to contain any specified exceptional point. To check this also at poles, use the ruled compactification of the line bundle $\cO_Q(1)$, in which $v=\ell_x(b)$ is a regular graph and avoids infinity. Near a fixed vertical branch the general graph meets it transversely away from the other branches. After removing even multiplicities of a rational square class, the double cover is locally the square root of the reduced branch times a unit. Distinct nonlinear duals and the finitely many linear exceptions can be avoided at the chosen tangency. The pullback of the reduced branch to the family of graphs contains no entire graph at the general tangency. Indeed at a fixed general $x$ this would force the nonlinear tangency divisor into the finite union of affine hyperplanes $\ell_x(b)=v$ over the branch values at $x$. Consequently the same quadratic extension gives a smooth family elsewhere on the transverse disc. Near the collision it has equation $w^2=X^2-t$ after a local analytic change of coordinates, with $t$ a uniformizer of that disc. The double cover remains connected upon normalizing the single node by the remaining branch points, using \eqref{eq:all-E7axes-3}--\eqref{eq:all-E7axes-4}.

We need that the moving circle $\delta$ of this node occurs in the rational subsystem in \eqref{eq:all-E7axes-2}. Here it is essential to allow possible zeros of the two-form on the branch. At a general point of the chosen branch write $w^2=v-r(x)$ and $\beta=w^{2a}F(x,w^2)\,dx\wedge dw$, $F(x,0)\ne0$
locally, for some $a\ge0$, by regularity and anti-invariance. Contract with a motion of $b$ whose value changes $\ell_x(b)$ nontrivially at the point. On the curve the corresponding differential has a nonzero analytic unit times $w^{2a-1}dx$. It belongs to the complex subsystem in \eqref{eq:all-E7axes-2} by the definition of evaluation and the symplectic identification. In detail, for $w\ne0$ lift the motion with $x$ fixed, so $2w\,\dot w=\ell_x(\dot b)$. Contraction on the curve is $-\tfrac12\ell_x(\dot b)w^{2a-1}F(x,w^2)\,dx$. On the abelian side this is, up to the constant normalizing factor, the pullback of the invariant differential corresponding to $\dot b$. A different lift differs by a tangent to the fibre and gives the same restriction. In Morse coordinates along the disk one has $w^2=X^2-t$. Its period about the vanishing neck has nonzero leading coefficient at order $t^a$, as one sees by integrating along the lifted interval between the two square roots, scaling $X=\sqrt t\,s$. The leading coefficient is a nonzero constant times $\int_{-1}^1(1-s^2)^{a-1/2}ds>0$. Hence for some vector of the complexified subsystem the pairing with $\delta$ is nonzero. The same holds for a rational vector, by linearity. By the Picard--Lefschetz formula the difference of this vector and its transport is a nonzero rational multiple of $\delta$. Monodromy invariance of \eqref{eq:all-E7axes-2} puts $\delta$ in its rational image.

This nonlinear tangency divisor in $H_u$ comes from a nonlinear discriminant prime of the full system with nodal weight two. Indeed a general member $H_u$ of the angular pencil is transverse to the smooth discriminant strata away from $Z$ by generic smoothness. Strata contained in individual pencil members can be avoided by general choice, and those of codimension at least two dominating the angular line cut subsets of codimension at least two. Thus generic meridians on the open affine space are ordinary full-base meridians. This divisor is nonlinear, so it cannot be a section of a hyperplane. Its nontrivial unipotent monodromy excludes the finite-order additive types. The weight assertion follows from the common exceptional tangent weight in Section~\ref{sec:all-groups}.

Write $e$ for the primitive period of this nodal meridian on $\Lambda$. Its divisibility is two, hence $e\in B_0$. By \eqref{eq:all-E7axes-2} the transvection on the image has coefficient one on $\phi(e)$, exactly as the ordinary Picard--Lefschetz transvection has coefficient one on $\delta$. Comparison gives $\phi(e)=\pm\delta$. Indeed, up to the orientation signs, the two differences from the identity at $v=\phi(a)$ are
\[
 \phi\bigl(\lambda(a,e)e/2\bigr)=(v,\phi(e))\phi(e),\qquad (v,\delta)\delta.
\]
Their images coincide and are nonzero. Thus $\phi(e)=c\delta$ with $c\in\QQ^\times$ and $c^2=1$ by comparison of absolute values.
In particular all transported circles of these tangencies belong to $\phi(B_0)$. Although $\phi(B_0)$ itself need not be contained in integral curve cohomology, for these integral circles the intersection matrix is the matrix of the integral pairing $\lambda/2$ on their preimages in $B_0$.

On each $R_i$ the monodromy on its $d_i$ intersection points is symmetric by the ordered-pair and simple tangency argument used above. We may delete the other branch divisors and the loci where the cohomological comparison is undefined, since the resulting fundamental group still surjects onto that of the original open. The circles are transported by lifting arcs between branch points on $Q$, using local isotopies of the marked curve $Q$. Thus the tangency circles give every pair of endpoints among the corresponding $d_i$ branch points. Modulo two the intersection of two such circles is exactly the parity of the number of common endpoints, including for different transports. Away from an endpoint critical arcs have two lifts at an intersection, whereas a common endpoint contributes once after making the projected arcs transverse there. Consequently the rank of the pairing matrix on a list of those circles is at least
\displaybox{\sum_i (d_i-1-\mathbf 1_{2\mid d_i}).}
Indeed choose successive edges of a spanning tree on each disjoint endpoint set. Their characteristic vectors form a basis for the even-sum subspace, on which the dot product has one-dimensional radical for even $d_i$ and zero radical for odd $d_i$. By \eqref{eq:all-E7axes-4},
$d_i-1-\mathbf1_{2\mid d_i}=2\lfloor(d_i-1)/2\rfloor\ge2m_i$.
Thus \eqref{eq:all-E7axes-3} gives rank at least six. This contradicts \eqref{eq:all-E7axes-1} and \eqref{eq:all-E7axes-2}, completing the exclusion of the cubic case.

\section{\texorpdfstring{Intersections of the $E_8$ orbit in dimension ten}{Intersections of the E8 orbit in dimension ten}}\label{sec:all-E8five}

We exclude the remaining $E_8$ orbits by a proper intersection bound and the integral pairings of vanishing cycles.

Use the finite normal star cover and a simultaneous evaluation as in \hyperref[sec:all-lift]{the lifting calculation} and \hyperref[sec:all-ineq]{the simultaneous lattice}, equations \eqref{eq:all-ineq-10}--\eqref{eq:all-ineq-11}. Suppose $n=5$, and the group on a single $E_8$ block contains the even Weyl group. Normalize roots to have squared norm two and absorb the root weight into the alternating form $Q=\lambda/y$ on $B=\Lambda+y\Lambda_S=H^1(A',\ZZ)$ as in that calculation. For the application with $y=1$, $A'=A/G$. Write $D$ for the product of the elementary divisors of $Q$, and $\eta$ for the dual positive rational polarization of $A'$, of volume $1/D$. Assume the root evaluations are additive in the root lattice, distinct over a general star direction, and extend on the finite cover. At $y=1$ these properties follow by the unique lift modulo $G$, composition to the dual, and extension under a finite isogeny. At general weight, combine the two additive evaluations by taking the closed subgroup
$\{(x,z)\in A^\vee\times A/G : [y]x=\phi(z)\}$,
where $\phi:A/G\to A^\vee$ is induced by the primitive polarization. Its identity component has first cohomology lattice $B$, since restriction from the product to a subtorus is surjective in degree one and the second projection scales the rational identification by $y$. On the connected splitting cover the components of the evaluations give a monodromy-invariant homomorphism from the $E_8$ root lattice to the group of components. This homomorphism vanishes because even Weyl coinvariants of the root lattice vanish. Indeed for every simple root $\alpha$, use a neighbor $\gamma$ and a different root $\beta$ orthogonal to that neighbor. This gives $(s_\alpha s_\beta-1)\gamma=\alpha$. Thus the joint maps take values in the identity component and have the stated properties.

\begin{proposition}\label{prop:exc-proper}
In the above setting $D\ge1$.
\end{proposition}
\begin{proof}
Suppose $D<1$. The orbit coefficients in Section~\ref{sec:all-Ecases} are $240,60,12,2,a_4$, where $0\le a_4\le1/2$ by Khovanskii--Teissier. For the increasing elementary factors $\epsilon_i$ of $Q$,
\displaybox{a_4\epsilon_1\epsilon_2\epsilon_3\epsilon_4\in\ZZ,\qquad
    0<\epsilon_1\epsilon_2\epsilon_3\epsilon_4\le D^{4/5}<1.}
Thus $a_4=0$, and the positive third coefficient gives rank three.

Let $S\subset A'$ be the image of the root orbit. The conormal graph of $S$ is finite over the projective star, including over its special directions. In fact it is the image in the product of the star and $A'$ of the finite normal orbit cover by the regular evaluation map. Over a general smooth point $p\in S$ its fibre is the pencil $\Pi_p$ of hyperplanes containing the translated tangent space $L_p=T_pS$. By the third orbit coefficient the class of $S$ is
\displaybox{[S]=2D\,\frac{\eta^2}{2!}.}
Here the third coefficient computes the image of one star hyperplane on the conormal, of degree one on the general pencil fibre.

Fix a root $u$ with value $p$. For each of the 56 roots $v$ with $(u,v)=1$, $u-v$ is also a root. At a general star direction write $q$ for the value of $v$, so the value of $u-v$ is $p-q$. For a general star direction we have $L_p\ne L_q$. Otherwise transitivity on the ordered pairs would imply equality for all such pairs and thus for all roots by connectedness on root axes and symmetry. This would contradict the trace identity, whose fourth power for a normalized holomorphic one-form and its conjugate is a positive multiple of the fourth power of the hyperplane class. In detail, the sum of the pulled-back positive forms in the trace would have pointwise rank at most three, since the differentials of the root maps, as symmetric matrices on the quotient by the tautological direction (Subsection~\ref{sec:all-star-sub3}), have kernels equal to the annihilators of their images. The assumed common image would therefore give a common nonzero kernel. The roots span the label space, so the same kernel annihilates the pullbacks in the trace. The even Weyl group suffices for the pair transitivity since one can change parity in the stabilizer using a perpendicular root reflection. Alternatively the stabilizer of a root acts by the even $E_7$ Weyl group on the 56 minuscule weights in its orthogonal complement, transitively. The 56 projected vectors $v-u/2$ have squared norm $3/2$ and second tensor sum $12\,\mathrm{id}_{u^\perp}$, by irreducibility of this seven-dimensional representation.

\par\smallskip\noindent\emph{Properness at a general point of the image.}\enspace
For general $p\in S$, the intersection $S\cap(p-S)$ is nonempty by the root pairs above. Its components have dimension at least $2\dim S-\dim A'=1$. We prove the reverse inequality. Dimension three would give translation invariance as $p$ varies, impossible in the simple abelian variety. If there is a surface component for general $p$, form a dominating incidence of pairs $(p,q)$ with $q,p-q\in S$, choosing a component with these surface fibres. Its general $q$ and $p-q$ are both smooth on $S$. Otherwise a fixed surface component of the singular locus would be contained in $p-S$ for general $p$, implying that translation by every point of this surface takes $S$ onto $S$, again impossible. For a general pair the tangent spaces $L_q,L_{p-q}$ meet in at least two dimensions, by the surface fibre. Their sum has dimension at most four and contains $L_p$ by generic smoothness of the projection to $p$ and the addition formula. Thus some hyperplane of $\Pi_p$ contains $L_q$. Such $q$'s form a set of dimension at most one by finiteness of the conormal over this pencil. This proves the claim.

\par\smallskip\noindent\emph{The curve of partners.}\enspace
Keep a general $p$ fixed and take the 56 partners over its pencil. The resulting finite cover of the general part of $\Pi_p$ can have several components. Write $C$ for the reduced union of images under the map to $q\in S\cap(p-S)$. This map is generically one-to-one, with no constant component. Indeed $L_p,L_q$ are distinct three-spaces in a four-dimensional hyperplane. They determine that hyperplane by spanning it, and over a general hyperplane all root values are distinct. For fixed $p,q$ the hyperplane is thus unique and determines the two marked values on the root orbit. The map to $q$ has finite general fibres, so no component is constant. Every component is counted once.

For $x,x'\in B$, the alternating functional on this reduced curve cycle is
\displaybox{\int_C x\smile x'=12Q(x,x').}
To verify this, restrict the degree-two trace identity to the inverse image of $\Pi_p$ on a splitting cover with the first root marked at $p$. Resolve these curves and normalize the integral by the degree over $\Pi_p$. Pullback is valid since the identity concerns ordinary cohomology on the finite cover and regular evaluations there. On each such curve the $u$ evaluation is constant. The 56 partner sum on $x,x'$ is thus twelve times the orthonormal sum on $u^\perp$, which here equals the full trace. This proves the displayed identity since the hyperplane class has degree one on the pencil, and the partner trace counts the image curves once. In particular $\eta C=60$.

On every component of $C$ the intersection of $S$ and $p-S$ is generically nontransverse. Indeed $L_q,L_{p-q}$ are both contained in the star hyperplane, so the tangent space of the intersection has dimension at least two. Both varieties are smooth there, and a generically reduced curve intersection would be smooth at a general point. The two local defining equations of $p-S$ restrict to a regular sequence on the smooth threefold $S$, since their common zero scheme has codimension two. Hence the intersection multiplicity equals the generic length of this scheme and is at least two. Other components have nonnegative multiplicities by positivity of proper intersections in a smooth variety. We conclude that
$120D=\eta [S]^2\ \ge\ 2\eta C=120$.
\end{proof}

\subsection{The rank-four carrying inertia with fibre type \texorpdfstring{$(1,2,2,4,4)$}{(1,2,2,4,4)}}
We treat $n=5,\ y=2$ with the central incidence of Subsections~\ref{sec:all-residue-sub6}--\ref{sec:all-residue-sub9}, at a carrying generic inertia $g$ negating a $D_4$ and fixing its perpendicular in $E_8$. Thus the centre $Z\simeq\PP^3$ is linear in the base $\PP^5$ and the specialized star is a hyperplane $P_Z$ of the star, identified with $Z$. Here the abelian target is the original dual $A^\vee_b$, the pairing on its first cohomology is $\lambda$, and labels $r$ in the usual $E_8$ coordinates give actual additive dual evaluations in scale $r/\sqrt2$. The first three elementary divisors of $\lambda$ are $1,2,2$. The argument below uses also the upper bound four for the binary rank of $\lambda/2$ on the inverse image of the radical modulo two, true for the stated type.

\subsection{One dominant orbit on the specialized hyperplane}
In unscaled root coordinates write $a_4$ for the fourth coefficient. Since $0\le a_4\le1/2$ and $a_4d_1d_2d_3d_4/2^4=a_4\in\ZZ$, it vanishes. The third coefficient in the dual evaluation scale is $2/2^3=1/4$. The image $S\subset A_b^\vee$ is therefore a threefold. By Lemma~\ref{lem:exc-restrict}, exactly one component over $P_Z$ dominates $S$, with multiplicity and degree one.

Use coordinates on the $E_8$ lattice $R$ with the moving and fixed $D_4$'s on the two groups of four coordinates. The moving $D_4$ is a simple parabolic subsystem, unique up to conjugation, and this coordinate $D_4$ is parabolic by intersection with its real span. The orthogonal fixed space will be denoted by $U$. There are 24 roots in each $D_4$. The remaining 192 roots have projections onto $U$ among the 24 short vectors $\pm e_i$, $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$.
On a connected splitting cover of the specialized star, the moving part has zero differential by equality of the evaluations for $g$-conjugates. Thus the ranks of evaluations depend only on their projections, rational multiples being allowed. A root not fixed by $g$ is on a cycle of length two, giving multiplicity two in the pullback of the specialized hyperplane on the orbit normalization. It cannot give the dominant component. In particular every short vector has rank at most two. For a fixed root the cycle has length one. Exactly one orbit $\cO$ of fixed roots is dominant, of rank three. The orbits here are those of transport on the specialized monodromy cover, or equivalently of the decomposition group on the $g$-fixed roots. This is the local description over the general incidence point by cycles of inertia. The dominant orbit is stable under negation by uniqueness and inversion symmetry of $S$.

\subsection{A quartic average on \texorpdfstring{$U$}{U}}
Normalize integrals by the degree of the specialized splitting cover over $P_Z$. Use the moments $F_j(v)$ with the denominators $5\cdot4\cdots(6-j)$ for $j\le3$, as in Subsection~\ref{sec:all-residue-sub9}, and label length squared $(v,v)/2$. Thus the 24 long vectors have length one. Both trace identities restrict to $U$, since the moving evaluations are constant. This gives $\Delta_U F_j=2j F_{j-1}$ for $j=1,2$, by precisely the contraction proof in Subsection~\ref{sec:all-Ecases-sub2}. In particular the spherical averages in the scaled Euclidean coordinates are $1/4$ and $1/(4\cdot6)$ at length one. The long roots are a spherical design through degree four. In fact the normalized vectors are $(\pm e_i\pm e_j)/\sqrt2$, giving averages $1/4,1/8,1/24$ respectively for a coordinate square, its fourth power and the product of two different coordinate squares. Monomials odd in any coordinate have average zero. Consequently
\displaybox{\sum_{\text{24 long}} F_1=6,\qquad
         \sum_{\text{24 long}} F_2=1 .}
No triality transitivity is assumed.

Write $m=|\cO|$ and $A_j=m F_j$ on this orbit. The fixed-root evaluations are actual maps on their own orbit cover. Thus $A_1$ is a positive integer and $2A_2$ is a positive integer. We have $A_3=1/4$ by birationality to $S$ and the third full-star coefficient. The two Khovanskii--Teissier inequalities give $A_2^2\ge 3A_1/16$, $A_2\le5 A_1^2/(4m)$.
If $A_2=1/2$ then $A_1=1$, $m\le2$. The orbit contains each root together with its negative, so $m=2$. Since the dominant component maps birationally to $S$, this presents $S$ birationally as a double cover of $\PP^3$ with inversion as its deck transformation. Every ambient holomorphic two-form would be invariant on a resolution and descend to projective space, impossible since some restrict nontrivially to $S_{\rm sm}$. Descent can be checked along a general point of every branch prime using the coordinate $t=u^2$ and invariance, then across codimension two by reflexivity.

Since $2A_2$ is a positive integer and the sum of all second moments is one, we now have $A_2=1$. The first inequality gives $A_1\le16/3$ and integrality gives $A_1\le5$. The first moments sum to six, so there are remaining long roots. All have rank at most one by nonnegativity of the second moments. We call the roots in $\cO$ active and the others inactive.

\subsection{The inactive roots are an orthogonal frame}
Suppose an inactive long root $r$ is orthogonal to an active long root $t$. Then $v=(r+t)/2$ and $w=(r-t)/2$ are both short vectors. Their evaluations have rank at most two, where we can clear denominators and constant translations for these rank comparisons. Since $t=2v-r$ has rank three, $v$ has rank two and $r$ has rank one. The joint map for $(v,r)$ dominates the product of their surface and curve images. At a general pair the tangent line of the curve is independent of the surface tangent plane, as the tangent directions to the curve span the simple abelian variety. Therefore $w=r-v$ has rank three, a contradiction.

In $D_4$ every root is perpendicular to exactly three other projective root axes which, together with it, constitute an orthogonal frame. Thus the inactive roots contain a full frame. For such a frame $\pm u_i$, the other sixteen long roots are all the signed half-sums $\sum\pm u_i/2$. They are connected under addition or subtraction of individual $u_i$ by changing one sign at a time. If any were inactive then those obtained by changing a sign would have rank at most two, hence also be inactive. This would leave no active long root. We have proved that the inactive roots are exactly one frame.

\subsection{The projected curve of degree three or four}
Let $j$ be the number of nonconstant axes of this frame. Their joint rank is three, by restriction of the trace to $P_Z$, so $j=3$ or 4. Their signed evaluations use $u_i/\sqrt2$, with signs understood. Equivalently use twice the half-axis labels $u_i/(2\sqrt2)$, a convention needed for comparison with \hyperref[sec:all-E7axes]{the $E_7$ argument}. Dividing the signed trace by this multiplier squared gives $\lambda/2$. Indeed each orthonormal direction appears twice, and any constant axes make zero contribution.

Identify $P_Z$ with $Z$ by sending $z$ to the direction of $bz$. The projected tangent directions of any nonconstant image curve give a nondegenerate curve in $Z^*\simeq\PP^3$. In fact the translates of the tangent lines span the full Lie algebra by simplicity. Restriction to the star hyperplane is projection onto a four-dimensional vector space. The star condition says that $z$ belongs to the plane of $Z$ represented by the projected tangent. The image of the map recording the curve point and $z$ is dense in the incidence of these planes, by irreducibility and dimension three. The same argument applies to the map recording the projected tangent and $z$. In particular the degree of the unsigned cover for any orbit of nonconstant axes is a multiple of the degree of its projected curve. Every nondegenerate space curve has degree at least three. Since there are at most four axes, two such orbits are impossible, and the only multiple of the degree between three and four is the degree itself. Thus the $j$ axes constitute a single orbit, the degree equals $j$, and the unsigned cover is birational to plane incidence on the normalization $Q$ of this curve. A nondegenerate degree-three or degree-four space curve has normalization of genus at most one by the Castelnuovo bound. The signed cover cannot split, since otherwise a component would be birational to this incidence and admit a nonconstant map to a simple abelian fivefold. Such a map factors through $Q$ by the rational plane fibres, impossible. On the connected signed cover the two signs give distinct evaluations generically by nonconstancy. Hence the signed field is precisely that of incidence on a double cover $C_b\to Q$, the normalization of the signed image curve. Its general fibre over $C_b$ maps with degree one to the corresponding plane. In particular the signed trace pairing just computed with $H^2$ gives exactly the pairing on $H^1(C_b)$ of the half-scaled pullbacks.

\subsection{Constancy on an angular hyperplane}
Fix a general hyperplane $H_u\cong\PP^4$ of the pencil through $Z$ and vary $b$ on $H_u\setminus Z$. The projected curve in $Z^*$ is fixed. Here the disjoint meridians can permute the axes, so we justify this assertion separately.

For general $b$ the dual of the projected integral curve is an irreducible nonlinear branch hypersurface in $Z$ of the unsigned cover. At a general smooth point of this dual the inertia is one transposition, by ordinary unique tangency. Indeed apply biduality and generic smoothness to the conormal, excluding hyperplanes through singular points or other special points of the normalized curve. This branch component and the unsigned cover vary algebraically on an open of the parameter, as is also clear from the construction by the actual projected tangent directions. The designation of the inactive frame is intrinsic at a general pair $(b,z)$, since it is determined by generic ranks of the vertical derivatives of the evaluations over $b$. Continuation in the family therefore preserves the frame and its nonconstant axes. Equivalently on an algebraic splitting cover these derivatives have constant ranks on a dense open, and the designation is invariant under its monodromy.

If this family of tangent branch hypersurfaces moved in $Z$ with $b$, its total locus would dominate $Z$ and, for general $z$, give a divisor of $b$-values in $H_u\setminus Z$. To see this, an irreducible varying family of hypersurfaces in $Z$ cannot be contained in a fixed proper closed subset of $Z$. The projection of the reduced total branch divisor to $Z$ is generically smooth, so a transverse disc in the $b$-fibre meets this divisor with multiplicity one. Its meridian therefore acts on the unsigned axes by the same single transposition. At a general $z$ the angular parameter $u$ is ordinary by the general choice of the pencil member. All such additional meridians of directions at $z$ have lifts supported off the cluster at $z$ by Subsection~\ref{sec:all-exceptions-sub3}. This applies also for $b$ in the fixed angular fibre, since the line directions are an affine space there and a movement in the marking along a fixed line does not affect a label. The lifted action fixes the moving $D_4$ pointwise. Its action on $U$ therefore lies in the Weyl group of the perpendicular $D_4$, by the pointwise stabilizer theorem. Changing the lift by inertia acts trivially on $U$.

But a Weyl element preserving the inactive frame cannot induce a single transposition on that frame. Indeed in the model with axes $e_1\pm e_2,e_3\pm e_4$ a signed permutation preserving the frame preserves the partition into these two pairs or exchanges the pairs. It can interchange the two axes in a pair only by an odd sign change on that pair, so it must do this for both pairs or neither. Exchanging the pairs also has no single-transposition action on the four axes. If only three axes are nonconstant the fourth is fixed, again excluding a single transposition. This contradiction proves that the tangent branch hypersurface is fixed, hence also its dual curve.

\subsection{The endpoint contradiction}
Apply the proof in \hyperref[sec:all-E7axes]{the $E_7$ calculation} from \emph{The signed field and a holomorphic two-form} through \emph{Counting integral vanishing circles}, with the following dimension and degree changes. Here $Q$ normalizes the just obtained fixed curve of degree $j=3$ or 4 in $Z^*$, the affine space of $b$ has dimension four, and the hyperplanes $L_x$ of $Z$ are planes. The incidence coordinates $x,z,b$, with $z\in L_x$, work over the given field because the unsigned label is determined by its actual projected tangent and $z$. The signed field is a square class in $\CC(Q)(v)$, $v=\ell_x(b)$, since after descent along the rational plane of $z$, translation of $b$ along each such $z$ forces the branch divisors to be pulled back from the $v$-line. The mixed part of the restricted two-form is again a nonzero $f\,dx\wedge dv$, and the constant-intercept calculation, closedness and descent are unchanged. A complete general fibre over $Q$ therefore has a nonzero holomorphic differential, so at least three finite horizontal branch points occur counted with degrees $m_i$.

The curves in $H_u^*$ swept out by the resulting finite branch sections have degrees $d_i\ge j m_i$. Their generic tangencies give the endpoint circles of the cited argument in the rational image of $\Lambda$ in $H^1(C_b)$. This uses the same period integral at a node and only ordinary nonlinear meridians of weight two. Because the half-axis trace gives $\lambda/2$, these circles are the images up to sign of the corresponding primitive moving periods in
$B_0=\{x\in\Lambda:\lambda(x,\Lambda)\subset2\ZZ\}$.
Their intersection matrix modulo two has rank at least
\displaybox{\sum_i(d_i-1-\mathbf1_{2\mid d_i})
                     \ \ge\ 2\sum_i m_i\ \ge\ 6.}
The elementary divisors of $\lambda/2$ on $B_0$ are $2,1,1,2,2$ before sorting. Its binary rank is four. This final contradiction excludes the stated rank-four carrying inertia.

\section{Triality and the two orbits of twenty-four labels}\label{sec:all-F4}

In this section we prove that a single triality block forces $n=4$ and give the estimates on both orbits used in Section~\ref{sec:all-F4arith}. The star and line monodromy groups coincide by Section~\ref{sec:all-radonhigher}.

Use the integral parabolic lattice and the evaluation constructions in \hyperref[sec:all-lift]{the lifting calculation} and \hyperref[sec:all-ineq]{the second target calculation}, equations \eqref{eq:all-ineq-10}--\eqref{eq:all-ineq-11}. The weight-space notation is Euclidean with positive definite sign. Consider a block with roots of type $D_4$, whose signed permutation axes are not preserved because triality is transitive on the three frames. We use the group assertion proved independently below. Up to interchanging the two lengths, the group contains the Weyl group of this $D_4$ and induces a transitive triality action. At the outset, if the action on \emph{either} of the two triples of frames is intransitive, it fixes a frame. This gives a signed permutation representation, already covered by \hyperref[sec:all-cubic]{the cubic argument}. Thus both triple actions can be taken transitive, including after such an interchange.

Write $e_i$ for the orthonormal basis of the standard four-space. In standard coordinates use the two orbits
\displaybox{S_0=\{\pm e_i\}\cup\{(\pm1,\pm1,\pm1,\pm1)/2\},\qquad
 R_0=\{\pm e_i\pm e_j:i<j\}.}
They have squared lengths one and two respectively. The three orthogonal frames of $S_0$ are the coordinate frame and the two half-spin frames. An orthogonal change of basis interchanges $R_0/\sqrt2$ and $S_0$, for example take the normalized sum and difference in each of two coordinate pairs. A group containing $W(D_4)$ and acting transitively on the three frames has index at most two in the full Weyl group of $F_4$, since the quotient by $W(D_4)$ is $\mathfrak S_3$. Its action on each set of twenty-four vectors is transitive. It acts transitively on ordered orthogonal pairs of distinct projective points in each set. Indeed, within a frame the stabilizer contains the even permutations of its four axes, and the frames are permuted transitively. The same assertions hold after the orthogonal change of basis, since in the quotient of the triality group by the subgroup fixing all three frames of each length this change interchanges the two permutation factors. Indeed the kernel of the action on both triples consists of the even sign changes and the Klein four of double transpositions, of total order $32$. In the coordinate frame this follows because fixing the other two short frames requires sign product $+1$, and the long frames correspond to the three partitions into two pairs. The joint quotient of $W(F_4)$ has order $1152/32=36$, so is the full $\mathfrak S_3\times\mathfrak S_3$. Our group contains the kernel and both cyclic factors of order three, since it contains one Weyl group and maps transitively to the other triple. In either coordinate system it therefore contains the even sign changes and the even coordinate permutations. These are the subgroups needed below.

\subsection{Integral scale for a single block}
Assume that the initial root orbit has squared norm $2g$ and pairs with the integral parabolic lattice $L$ in multiples of $g$. Then
\displaybox{\sqrt{g}\, D_4\subset W_{\ZZ}\subset\pr_W L
                                      \subset\sqrt{g}\,D_4^\vee .}
The triality element of order three modulo the Weyl group has no nonzero fixed vectors on the quotient of the endpoints, the two-dimensional binary vector space. This quotient has no invariant line. Moreover for every monodromy element $a$, $(a-1)L\subset W_{\ZZ}$ as the complementary space is fixed pointwise. If the middle lattices differed, the quotient $\pr_W L/W_{\ZZ}$ would be the whole two-dimensional module with trivial action. Thus the two middle lattices agree and $L=W_{\ZZ}\perp T$ integrally. The upper endpoint requires $g$ even by integrality. After the orthogonal reorientation above,
\displaybox{W_{\ZZ}=\sqrt{c}\,D_4,\quad c=g\text{ or }g/2,\qquad
 \operatorname{disc}(W_{\ZZ})=4c^4,\quad 2c\mid M.}
Here $c$ is an integer and $M$ is the least common multiple of the formal weights. Indeed the dual quotient of $\sqrt c D_4$ has exponent $2c$, since $D_4^\vee/D_4$ has exponent two and a coordinate vector has order two modulo $D_4$. The integral splitting and Section~\ref{sec:parabolic}, \eqref{eq:parabolic-4}, give $2c\mid M$. Both standard orbits divided by $\sqrt c$ give actual labels for $A^\vee$, and the long orbit multiplied by $\sqrt c$ gives actual labels for $A/G$. In particular the lattice of the second target, $\Lambda_S=\lambda^{-1}H^1(A/G,\ZZ)$, has rational elementary divisors $e_i'$ satisfying $\prod e_i'=k/d$, and $12c S\subset G$, where $S=G^\perp$. Indeed the root orbit on that target gives $12c\lambda$ integral there by its first moment, or one can use the stronger independent residue test below.

\subsection{Moment identities}
Use the moments $F_j$ of \hyperref[sec:all-Ecases]{the exceptional calculation}, before scaling the labels. Here $w=4$ and $f_j(x)=4\cdot6\cdots(2j+2)F_j(x)/\|x\|^{2j}$. The invariant polynomials through degree eight are the same as for the full Weyl group of $F_4$. To see this in the index-two case, the polynomial invariants of $D_4$ have degrees $2,4,4,6$. Modulo the square of the quadratic, the quartics form the two-dimensional triality representation, seen from the independent quartic sums of the four axes of the three frames with their trace relation. The degree-six generator can be taken invariant under full triality, by using the sixth power sum on $S_0$. This sum has different normalized values on the two orbits and hence is not a multiple of the cubic power of the quadratic. Through degree eight the invariants of a 3-cycle on the quartic generators are just the constants and the quadratic on that two-space. This proves the assertion, including the uniqueness of a harmonic invariant in each of degrees six and eight. If the contained Weyl group belongs to the other length, conjugate the calculation by the orthogonal change of basis above. This change normalizes $W(F_4)$ since it permutes the reflecting hyperplanes, so the invariant spaces are unchanged.

By the trace recursion $\Delta F_j=2j F_{j-1}$, the first and second normalized moments equal one. Thus $24(F_1,F_2)(S_0)=(6,1)$, $24(F_1,F_2)(R_0)=(12,4)$.
The integrality test in the dual lattice gives $c\mid6$ and $c^2\mid d_2$. Set $u=f_3(R_0)$, $v=f_3(S_0)$, so $24F_3(R_0)=u$ and $24F_3(S_0)=v/8$. Then
\displaybox{u+v=2,\qquad 0\le u,v\le\frac{4(n-1)}{3(n-2)}.}
For the first identity the normalized primitive sextic changes sign under interchange of the orbits. This can be checked by the sum of sixth powers of the linear forms given by the short roots. On the two unit orbit directions its values are $9/4$ and $3/2$, with spherical average $15/8$. The inequalities are Khovanskii--Teissier.

For $n\ge5$, put $U=24F_4(R_0)$ and $V=24F_4(S_0)$, so $f_4(R_0)=5U$, $f_4(S_0)=80V$. One has
\begin{equation}\label{eq:all-F4-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle U-16V=u-1,\qquad
       5U\le\frac{5(n-2)}{4(n-3)}u^2,\quad
       80V\le\frac{5(n-2)}{4(n-3)}v^2.$}
\end{equation}
Indeed $f_4=1+\frac52(f_3-1)+h_8$ on the unit sphere by the Laplacian recursion, and the invariant harmonic octic has equal values on the two directions. For the last assertion, the harmonic part of the sum of eighth powers of the short-root forms is the octic sum minus its average and minus $7/4$ times the centered sixth-power sum, by applying the Laplacian. The eighth-power values on short and normalized long roots are $33/16$ and $3/4$. Their difference is $21/16$, exactly $7/4$ times the sixth-power difference $3/4$. This harmonic is nonzero, since the sum of eighth powers has average $21/16$ and $33/16-21/16-(7/4)(9/4-15/8)=3/32\ne0$. Now subtract and use $u+v=2$.

\subsection{The ranks for five-dimensional fibres}
\begin{lemma}\label{lem:exc-five}
One has $n\le5$. If $n=5$, both orbits have rank four.
\end{lemma}
\begin{proof}
The bound $w\ge n-1$ of Section~\ref{sec:all-lift} gives $n\le5$. Suppose $n=5$. Both orbits have rank at least three by the strict upper bound on $u,v$. At a general lifted star direction take the symmetric matrices $Q_i$ of \hyperref[sec:all-star]{the star calculation}, acting on a four-space $U_0$ with values in its dual. They give a symmetric bilinear map $B:U_0\times U_0\to W_{\CC}$, $B(x,y)=(Q_i(x,y))_i$.
In particular
\begin{equation}\label{eq:all-F4-2}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle (B(x,y),B(z,t))=(B(x,t),B(z,y)) .$}
\end{equation}
This is the holomorphic trace identity in degree two, evaluated at the direction. More explicitly, the trace of the wedges of two holomorphic forms is zero in cohomology by Lemma~\ref{lem:star-trace}. It is a holomorphic two-form on a smooth projective resolution and so vanishes there as a form. Its value on two tangent vectors gives \eqref{eq:all-F4-2}.

For a general $a\in U_0$ the map $B(a,-)$ is invertible. Indeed take a general invariant holomorphic one-form $a$ of the abelian fibre and use
\displaybox{\sqrt{-1}\sum_i\alpha_i(a)\wedge\overline{\alpha_i(a)}=C H}
in cohomology on the Galois star, with $C>0$. Its fourth power has positive integral. Thus generically the four covectors are independent. At the direction they depend only on $a$ modulo the tautological line, giving the stated assertion. Here $H$ is the hyperplane class and $\alpha_i$ denotes the pullback by the $i$-th orthonormal label, by linearity up to isogeny.

Transport the inner product of $W_{\CC}$ by $B(a,-)$. Put $L_x=B(a,-)^{-1}B(x,-)$. Identity \eqref{eq:all-F4-2} makes all $L_x$ self-adjoint for the transported bilinear form by taking $z=a$. In the transported bilinear form, \eqref{eq:all-F4-2} reads $(L_xy,L_zt)=(L_xt,L_zy)$. Self-adjointness of $L_x$ and $L_z$ shows that $L_xL_z$ is also self-adjoint, whence $L_xL_z=L_zL_x$. For the label $B(a,x)$ one has $(B(a,x),B(y,z))=(B(a,z),B(y,x))=(z,L_xy)$
in the transported pairing on the right. Thus the kernel of the corresponding matrix is $\ker L_x$. Any one-dimensional kernel is therefore a joint eigenline of all the $L_x$. Its joint eigenspace is one-dimensional, since one of the operators vanishes on that space and has kernel of dimension one. There are at most four distinct such lines, by linear independence of joint eigenspaces with different joint characters.

If an orbit has rank three, its twelve projective labels are thus partitioned into at most four groups according to equality of their kernels. Equality for any particular pair is an algebraic condition at a general point, so this equivalence relation is invariant under monodromy. It cannot identify orthogonal axes, since transitivity on orthogonal pairs would make all four axes of a frame have a common kernel, contrary to invertibility above. It cannot identify nonorthogonal axes either, since the even sign changes preserving the first axis projectively act transitively on the other four projective axes of either of the two remaining frames, forcing equality of kernels for orthogonal axes. This works for either length by the group description above. Consequently both orbits have rank four.
\end{proof}

\subsection{A divisor estimate}
For an orbit $\cO$ of rank $n-1$ with actual evaluations, write $a_j=|\cO|F_j$ in the chosen scale. If $D$ is the product of the elementary divisors on the target, Section~\ref{sec:all-ineq}, \eqref{eq:all-ineq-12}, gives
\begin{equation}\label{eq:all-F4-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle D a_{n-1}^2\ge a_{n-2}/2.$}
\end{equation}
The conormal birationality for the target $A/G$ follows from distinctness after composition with the isogeny to $A^\vee$.

\subsection{Exclusion of two orbits of rank four}
We use $c=1$, proved independently in the residue argument below. Suppose $n=5$.
Both orbits have rank four by Lemma~\ref{lem:exc-five}. The products of elementary divisors on $A^\vee$ and $A/G$ are $d$ and $k/d$, respectively. Apply \eqref{eq:all-F4-3} to the short orbit on the first target and the long orbit on the second. This gives $d V^2\ge v/16$, $(k/d)U^2\ge u/2$.
By \eqref{eq:all-F4-1}, $0<V\le 3v^2/128$ and $0<U\le 3u^2/8$. Hence
\[
 d v^3\ge \frac{1024}{9},\qquad k u^3\ge\frac{32d}{9},
 \qquad k(uv)^3\ge\frac{32768}{81}.
\]
Since $u+v=2$, we have $k\ge405$.

Put $z=\sqrt{ht}$. Then $12z\ge N=22+r\ge27$.
The binomial estimate of Proposition~\ref{prop:two-vectors} gives $z<13/5$, since $\binom{23/5}{5}>6/\sqrt{405}$ and the binomial increases for $z>2$. The leading term and the sum of the remaining terms in \eqref{eq:all-ineq-4} of Section~\ref{sec:all-ineq} imply
\[
 \frac{6}{\sqrt{k}}\ge\sum_j|B_j|\ge
  \frac{2A_5(5)}{5!}z^5-\binom{z+2}{5}.
\]
The last polynomial is increasing on $[9/4,13/5]$. Indeed, replacing $A_5(5)=48/143$ by $A_5(4)=7/24$ gives the concave polynomial
$-z^5/288+z^3/24-z/30$ with derivative $659/36000$ at the right endpoint. Its derivative is therefore positive on the whole interval. Restoring $A_5(5)$ adds a positive multiple of $z^5$.
At $9/4$ the original polynomial equals $1415523/5857280$, whence $k\le616$.
Thus $(uv)^3\ge32768/(81\cdot616)>(55/64)^3$. Using $uv=1-(u-1)^2$ gives $5/8<u,v<11/8$. We obtain $d\le450$ from $32d\le9ku^3$.

Write $(x,y,z',w)=(d_2,d_3,d_4,d_5)$ and $T_1=xy$. The third short moment gives $m=vT_1/8\in\ZZ_{>0}$. In particular $T_1\ge6$. Also $2\mid w$ since $2\mid M$. We list the possible pairs $(z',w)$ below. Take $xy^3\le450$, $x\mid y$ and $xy\ge6$, retaining in the first column only pairs admitting an even $w$. In particular $(x,y)=(1,7)$ would require $w\ge14$ and $xyz'w\ge686$. In the second take $z'$ a multiple of $y$ with $xy(z')^2\le450$, then $w$ a multiple of $\operatorname{lcm}(2,z')$ at most $450/(xyz')$. The last column retains the triples $(z',w,m)$ satisfying
\[
 5T_1<64m<11T_1,\qquad
 \frac{1024}{9v^3}\le xyz'w\le \frac{9\cdot616}{32}(2-v)^3,
 \qquad v=8m/T_1 .
\]
\[
\begin{array}{c|l|l}
(x,y)&(z',w)&(z',w,m)\\\hline
(1,6)&(6,6),(6,12)&\varnothing\\
(2,4)&(4,4),(4,8),(4,12)&(4,4,1)\\
(2,6)&(6,6)&\varnothing\\
(3,3)&(3,6),(3,12),(6,6)&(3,6,1)\\
(4,4)&(4,4)&\varnothing
\end{array}
\]
In the two remaining cases $0<xyz' V\le3xyz'v^2/128$ is bounded above by $3/4$ and $1/2$, respectively. Both contradict fourth-moment integrality. This proves $n=4$.

\subsection{The Weyl subgroup of a single triality block}
We prove the group assertion used above, independently of the moment calculation. On the Galois star cover $Y$ with group $\Gamma_{\rm star}$ we have
\[
 \Hom_{\Gamma_{\rm star}}\!\left(W,\mathrm{IH}^3(Y,\QQ)\right)
       \simeq \mathrm{IH}^3(P_b,W).
\]
Indeed the finite direct image of the intersection complex is the middle extension of the regular representation over the ordinary open. Taking the $W$-multiplicity commutes with middle extension by semisimplicity of the finite group algebra, and the invariant metric identifies $W^\vee$ with $W$. Thus the degree-three multiplicity bound of Section~\ref{sec:all-cubic} applies before any choice of a signed frame. The map $a\mapsto (v\mapsto H\alpha_v(a))$ accounts for its varying copy of $V(-1)$, by the positive first moment. First we show that the line group for $w=4$ and $n\ge4$ cannot lie in $\mathrm{SO}(W)$. Write $\alpha_v(a)$ for evaluation in cohomology on the finite Galois star cover, with the same conventions as in \hyperref[sec:all-cubic]{the cubic argument}. Alternating in three labels and symmetrizing in the fibre input defines a map
\displaybox{\Sym^3 V\longrightarrow
       \Hom_{\Gamma_{\rm star}}(\bigwedge^3 W,\mathrm{IH}^3(Y)).}
For a repeated argument $a$ its value on $v_1\wedge v_2\wedge v_3$, computed in ordinary cohomology before comparison, is
$\alpha_{v_1}(a)\alpha_{v_2}(a)\alpha_{v_3}(a)$.
If the full group preserves orientation then $\bigwedge^3 W\cong W$, and this map vanishes by the multiplicity calculation in the cubic argument and the irreducibility of the third symmetric power for the symplectic group. The unit argument there gives the same vanishing on a resolution. Choosing a nonzero holomorphic one-form $a$, the cube of
\displaybox{i\sum_j \alpha_{e_j}(a)\overline{\alpha_{e_j}(a)}}
would vanish. This is impossible by the trace identity since the class is a positive multiple of $H$ and $n-1\ge3$.

The conjugates of the divisorial meridians generate the group, since the star is simply connected. Each moves a space of dimension at most two by Lemma~\ref{lem:exc-inertia}. An orientation-reversing meridian must therefore be a reflection. Every reflection in the automorphism group of $D_4$ is a root reflection for one of the two lengths of $F_4$. The span of the orbit of its roots is all of $W$ by simplicity. Its reflection closure is a simply laced root system of rank four, and its irreducible components are permuted transitively. An irreducible component of full rank is $D_4$, since the determinant of $A_4$ is five and a full sublattice of a root lattice $D_4$ of the same root length must have determinant four times a square. Thus the subgroup contains the entire Weyl group of that length, since there are exactly twenty-four roots of the length. A decomposition into two $A_2$'s is also excluded by the determinant, which would be nine. A decomposition into four $A_1$'s has an invariant signed frame. These alternatives use an overall similarity to give the length in question squared norm two. In the remaining triality case, if the orbit of reflections is of the opposite length to the initially chosen integral tangencies, make the orthogonal change of basis on the standard frame for the group argument. All moment and transitivity statements hold in either orientation.

\subsection{Further restrictions for triality}
\subsubsection*{The residue obstruction}
In the single-block situation one in fact has $c=1$ and
$2S\subset G$.
The construction through the calculation of the finite pairing in Subsections~\ref{sec:all-residue-sub2}--\ref{sec:all-residue-sub3} needs only a spanning invariant sublattice $R\subset W_{\ZZ}$ with the stated pairing divisibility. It applies to $R=\sqrt c D_4$ with weight $c$ and to $R=2\sqrt c D_4^\vee$ with weight $2c$. The latter is contained in the former, and its pairings with $L$ are multiples of $2c$ by the integral splitting. Both normalized root lattices are of type $D_4$.

For either choice, normalize so $R=D_4$, $P=R^\vee=\ZZ^4+\ZZ(1/2,1/2,1/2,1/2)$, and $\delta=2$. The defect pairing on the finite group $C_g$ is alternating since $2Q$ is even on $P$. For an element of the triality group moving at most two directions, the torsion coinvariants of $P$ are cyclic. The pointwise stabilizer in the full reflection group of the fixed subspace of $g$ is generated by the root reflections whose normals are in the moving space. This is the usual parabolic subgroup theorem, also obtained by taking the chambers incident to a general point of the fixed space. In rank two the possibilities are $A_2,B_2,A_1^2$, up to interchanging lengths and allowing rotations inside these groups. For a reflection the assertion follows from the rank. For a rotation in $A_2$ the determinant on the moving plane of $g-1$ is three, and for a quarter-turn in $B_2$ it is two. The torsion coinvariants have order dividing this determinant by using the intersection lattice in the plane. The remaining possibility is minus the identity on a plane spanned by two orthogonal roots. If the roots have equal length, their plane is conjugate to the coordinate plane (the plane of two orthogonal long roots either has the same two indices or uses disjoint pairs, which are interchanged by triality). In that plane $P$ intersects in $\ZZ^2$ and $(1-g)P$ is generated by $2e_1,2e_2,e_1+e_2$, of index two. In the mixed case the plane is conjugate to the span of $e_1,e_2-e_3$. The intersection with $P$ is generated by those two vectors and both occur in the image, using the half-vector for $e_1$. This proves cyclicity.

By Lemma~\ref{lem:exc-inertia} all relevant $g$ are of these kinds. Thus the alternating perfect group $C_g$ is zero. The residue test gives $y\mid2$, $2yS\subset G$ for the two choices of weight. The choice $y=2c$ gives $c=1$, and $y=c$ gives the second assertion.

\subsubsection*{The addition map of the rank-two surface}
Suppose the orbit of twenty-four surface labels is realized by additive evaluations into an abelian fourfold $A'$. Normalize its pairing $\lambda'$ so that these labels have squared norm one. Let $Z\subset A'$ be the image surface and $D'$ the product of the elementary divisors of $\lambda'$.
\begin{lemma}\label{lem:exc-addition}
Assume that the other orbit has rank three. Then $D'\ge2$.
\end{lemma}
\begin{proof}
The class $[Z]$ as an alternating functional on the cohomology of the target is $(\lambda')^2/2$ by the second moment. Indeed the extra star hyperplane used in that moment meets the general conormal line once. Write $\eta=(\lambda')^{-1}$. Then $[Z]=D'\eta^2/2$ in cohomology, by contraction in a symplectic basis. Hence $[Z]^2=(D')^2(4!)/(4D')=6D'$. Since $Z=-Z$, the fibre of addition over $p$ is $Z\cap(p-Z)$, a general translate intersection for general $p$. Its positive intersection number gives dominance and degree $6D'$. A long label has six ordered expressions as a sum of orthogonal short labels, by the two coordinate expressions and four half-spin expressions for $e_1+e_2$. Their sum evaluations vary in a divisor.

At a general point of the divisor the six ordered pairs are distinct and in the smooth part of $Z$, by distinctness over a general star direction and conormal birationality for the long orbit. The common conormal direction annihilates the differential of addition at each pair. A proper generically finite map from an irreducible fourfold to a smooth fourfold has zero-dimensional fibres over general points of any divisor, by the dimension of the preimage of that divisor. Near these pairs the source and target are smooth and the finite map is flat, by the dimension criterion for flatness. At a critical pair the local fibre has length at least two, since its tangent space is nonzero. Summing the six local lengths gives $6D'\ge12$.
\end{proof}

\subsubsection*{The two correspondences of nonorthogonal labels}
Continue with the norm-one orbit realized by actual additive evaluations into a single abelian fourfold $A'$. Denote the associated alternating form by $\lambda'$ and the rational polarization class on the target by $\eta=(\lambda')^{-1}$. Let $S_1$ be a smooth resolution of the image surface, with map $j:S_1\to A'$. Resolve all rational maps $f_m:Y\dashrightarrow S_1$ from the Galois star on a common equivariant resolution $Y'$. They are lifts of the evaluations for $m\in S_0$. Put $D=\deg(Y\to P_b)$, $P_m=f_m^*j^*\eta$, and $\alpha_m(a)=f_m^*j^*a$. For either sign define
\displaybox{R_\pm=\frac1D\sum_{m\cdot l=\pm1/2}(f_m,f_l)_*[Y']
              \quad\text{on }S_1\times S_1 .}
These are integral divisors. At a general star direction any two distinct, nonopposite labels have different tangent two-planes. Otherwise equality would be an invariant equivalence relation, impossible by the same frame argument as for the kernels in dimension five, since a whole frame with the same plane contradicts joint rank three. The two distinct tangent planes lie in the common conormal hyperplane, so their span has dimension three and determines it uniquely. At that direction all evaluations are distinct. Each pair in the image is counted exactly $D$ times from choices of a Galois sheet and the labels on it.

For $a,b\in H^1(A')$, let $a,b$ in integrals on $S_1$ denote their pullbacks. Then
\begin{equation}\label{eq:all-F4-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \int_{R_+-R_-}(a\,j^*\eta)\boxtimes(b\,j^*\eta)=18\lambda'(a,b).$}
\end{equation}
Here one chooses the common sign of the alternating form as in the orbit formula. To see this consider the $W$-valued cubic class
\displaybox{M(a)=\sum_{m\in S_0}m\, P_m\alpha_m(a).}
The varying multiplicity in degree three gives $M(a)=q H\sum_i e_i\alpha_{e_i}(a)$, first by comparison to intersection cohomology and then on the resolution as in the cubic calculation. If the reorientation uses irrational scalar coefficients this is interpreted over the reals after linear extension. More precisely $M$ is a map from $V(-1)$ to the $W$-multiplicity space displayed above, since the orbit tensor is invariant and each $P_m$ is obtained from the fixed polarization tensor. The varying copy of $V(-1)$ has multiplicity one and has scalar commutant. Therefore the proportionality holds after ordinary-to-intersection comparison. The unit argument of Section~\ref{sec:all-cubic} identifies the two ordinary pullbacks on $Y'$. Pair with $H\sum_i e_i\alpha_{e_i}(b)$ using the Euclidean product and the integral divided by $D$. Each of the twenty-four summands contributes $3\lambda'(a,b)/24$ by the second moment, since $\int_{S_1}a b j^*\eta=3\lambda'(a,b)$. The trace formula on the right therefore gives $q=3$. Pairing $M(a)$ with $M(b)$ now gives $9\lambda'(a,b)$. Orthogonal pairs have zero coefficient. The equal and opposite pairs contribute zero since their joint image has dimension two. The two remaining coefficients are $1/2$ and $-1/2$, respectively. Thus the pairing is half the left side of \eqref{eq:all-F4-4}.

Thus the mixed Künneth component of this integral difference, after orthogonal projection to the two copies of $H^1(A')$ using the form induced by $j^*\eta$, is up to sign twice the inverse tensor of $\lambda'$. The factor is $18/3^2$.

\section{Arithmetic of the two triality orbits}\label{sec:all-F4arith}

In this section we show that precisely one triality orbit has rank two and determine the remaining numerical possibilities.
By Section~\ref{sec:all-F4}, $n=4$, $W_0=D_4$ in the positive convention, $L=W_0\perp T$ and $2S\subset G$. In particular $\Delta_W=4$, $2\mid M$, $q_0\mid2$. We use $K,G,S,J,\Lambda_S,d_i,e_i,M$ as in Section~\ref{sec:all-Earithmetic}.

\subsection{Conditions from the two orbits}\label{sec:all-F4arith-sub1}
Put $B=v/8$ and $R=u$. Then $R+8B=2$. Both ranks are at least two by the second moments. An orbit has rank three precisely when its third coefficient is positive. There are two sets of necessary conditions, indexed here by $g=1,2$ independently of the tangent weight.
\begin{enumerate}
\item For $g=1$ take
\[
 d\le8k,\qquad 4\mid d_2d_3,\qquad
 d\gcd(J,|K[2]|)\ge 8J.
\]
\item For $g=2$ take $d\le2k$, $2e_1e_2e_3\in\ZZ$.
\end{enumerate}
We verify that these alternatives cover all cases.

If $B>0$, the short label $v_0\in D_4^\vee$ and its double $2v_0\in D_4$ give evaluations on $A^\vee$ and $A/G$ on the same orbit. By Section~\ref{sec:all-ineq} the joint target has integral first cohomology $\Lambda+2\Lambda_S$, with form $\lambda$ of product $d/|2S|$. Thus
\[
 B d_2 d_3\in\ZZ,\qquad \frac{dB^2}{|2S|}\ge\frac12,
 \qquad d\ge 8|2S|\ge\frac{8J}{\gcd(J,|K[2]|)}.
\]
These follow from integrality on $A^\vee$, the divisor estimate on the joint target and $B\le1/4$. If $R=0$, then $B=1/4$ and the long orbit is a surface. Its additive evaluations on $A/G$ have form $2\lambda$ on $\Lambda_S$ after normalizing the labels to have square one. The product is $16k/d$, so Lemma~\ref{lem:exc-addition} gives $d\le8k$. This yields $g=1$.

If $R>0$, the long divisor on $A/G$ gives
\[
 R e_1e_2e_3\in\ZZ,\qquad (k/d)R^2\ge2,\qquad d\le2k.
\]
For $B=0$ this gives $g=2$. Suppose now that both ranks are three. We have $k\ge |2S|/(BR)^2\ge64$ since $BR=B(2-8B)\le1/8$. If $4\mid d_2d_3$ the first alternative applies. Otherwise $Bd_2d_3\in\ZZ$ implies $v_2(8B)\ge2$ and $v_2(R)=1$. As each $e_i$ has denominator dividing two, $R e_1e_2e_3\in\ZZ$ implies $2e_1e_2e_3\in\ZZ$, giving the second alternative.

\subsection{Finite conductors and index tests}
Set $U=5!/A_4(4)$ and $c=8,2$ for $g=1,2$, respectively. The bound for $k$ of Subsection~\ref{sec:all-Earithmetic-sub3}, at $N=22$, $r=4$ is $589$. Since $2S\subset G$, $M/2\mid k$. Take $M=2a$ with $1\le a\le589$ and
\[
 24+2\sum_{p^m\Vert M}(p^m-1)\le 12(cU)^{1/4}.
\]
Indeed $N\ge22$. If $2^m\Vert M$, the valuation sum at two is at least $2v_2(J)+2\ge2m+2$. After counting the two maximal levels, the remaining levels therefore add at least two to the lower bound on $12h$. The upper bound uses $d/k\le c$.

Use the recurrences of Section~\ref{sec:all-Earithmetic} with $N=r+18$ and $4\le r\le23$. For the primary groups take $y_1\ge-v_p(2)$ and use one of the two alternatives in Subsection~\ref{sec:all-F4arith-sub1} in place of the exceptional moment conditions. In particular the parameter $g$ labels the alternative throughout this section. Set $\sigma=i=1$ and $\Delta_W=4$. Start the weight recurrence with the empty multiset, since $g$ is independent of the actual tangent weight. The bottom and top counts at primes of $M$, the determinant bounds, the two tests on $h^4,t^4$, the norm bounds and the index tests are unchanged. Here $W_0$ is even, $H=T^\vee$, $\Delta_T=\Delta_L/4$. Impose Hasse reciprocity only if $\Delta_T$ is a power of two.

The successive counts are as follows. The first column counts conductors. The next three count tuples including $b$ and the elementary factors, in the same order as the three tests of Subsection~\ref{sec:all-Earithmetic-sub7}. The last column lists the orders $k$ with multiplicities after the last test, including $r=4$.
\[
\begin{array}{c|r|r|r|r|l}
g&\# M&\text{weights}&\text{index}&\text{lattice}& k\\\hline
1&149&13712&50&31& 2^3,4^4,8^{12},16^4,32^7,50^1\\
2&47&7120&54&20&8^7,16^4,32^7,54^2
\end{array}
\]
In the last column a superscript denotes the number of rows having that order. In particular $k<64$, contradicting the lower bound in Subsection~\ref{sec:all-F4arith-sub1} if both orbits have rank three. For the remaining geometric cases assign $g=1$ when the long orbit gives the surface and $g=2$ when the short orbit gives it. A tuple satisfying both numerical alternatives is tested with the assignment arising from its surface.

Imposing $r\ge5$ leaves $29$ possibilities for $g=1$ and $16$ for $g=2$, all with $M=4$.

\subsection{The elementary divisors at two for \texorpdfstring{$M=4$}{M=4}}\label{sec:all-F4arith-sub4}
In this subsection put $B=\Lambda+2\Lambda_S$, the cohomology lattice of the common target for the short label and its double. Write $t_2=\log_2|2S|$, $j=v_2(J)$, $x_i=v_2(d_i)$, $y_i=v_2(e_i)$ and $N_4$ for the number of weights four. Then
\displaybox{1\le t_2\le \min(j/2,v_2(k),2\#\{x_i\ge2\},N_4/2),\qquad
                  t_2\ge j-2\#\{x_i>0\}.}
In fact $S$ has $t_2$ cyclic factors of order four, and $j-t_2$ factors altogether. The inclusion $S\subset K$ bounds the number of cyclic factors by $2\#\{x_i>0\}$ and the number of factors of order four by $2\#\{x_i\ge2\}$. Also $2S\subset G$ gives $t_2\le v_2(k)$. In Subsection~\ref{sec:parabolic-sub2}, use $l_1(P_{\rm loc})=N_4$ at two. The inequality $0\le l_1(L^\vee/L)\le N_4-2t_2$ gives $t_2\le N_4/2$.

The form $\lambda$ on $B$ is integral because $2S\subset G$. Write $w_i$ for its binary elementary levels. Then
\displaybox{\begin{gathered}
    \max(0,y_i,x_i-2)\le w_i\le\min(x_i,y_i+2),\\
    \sum w_i=v_2(d)-t_2,\qquad
           \#\{w_i=0\}=\#\{x_i=0\}.
 \end{gathered}}
The two upper bounds follow by restricting to $\Lambda$ and $2\Lambda_S$. For the lower bounds use integrality, $B\subset\Lambda_S$ and $2B=\allowbreak 2\Lambda+4\Lambda_S\subset\Lambda$, since $M=4$. The sum follows from $[B:\Lambda]=|2S|$. For the rank modulo two, the cross pairing of the two summands is even and so is the entire pairing on $2\Lambda_S$ by $q_0\mid2$. Use the surjection from the direct sum. When $g=1$ the short third coefficient is $1/4$. Its integrality after multiplication by the first three elementary factors gives $\sum_{i\le3}w_i\ge2$. The divisor bound gives $d\ge8\cdot2^{t_2}$.

Finally $q_0=1$ is impossible when $M=4$. It would imply $S\subset G$, so the kernel pairing vanishes on $S$. An additive prime with shorter entry $s$ gives a local pair of denominator $s$, forcing $s=1$. Its larger entry is then at most three. Thus every weight four would occur at a node with a local generator of order four in $S\subset G$. Such a node is linear, as $D_4^\vee$ has minimum one and a nonlinear weight-four arc would be in $4D_4^\vee$ of square eight. Apply Proposition~\ref{gn:fixed}. For each of the $29$ and $16$ rows, respectively, take the integers $t_2$ in the displayed range and list the weakly increasing $w_i$ of the indicated sum in the four indicated intervals. Requiring at least one such pair with the rank and moment conditions leaves $21$ and $14$ rows. Removing $q_0=1$ leaves $21$ and $10$ rows.

Each row records $g,r,d,k,M,b$, the two lists of elementary factors, the multiplicities of the formal weights and the set of possible pairs $(t_2,(w_i))$. Grouping by $g,N_4,d$ gives the following table. The counts in the last column correspond in order to the degrees in the preceding column.

\par\smallskip\noindent\makebox[\linewidth][c]{\begin{adjustbox}{max width=.99\linewidth}\small\setlength{\tabcolsep}{4.6pt}\begin{tabular}{@{}llll@{}}\toprule
$g$ & $N_4$ & $d$ & Number of rows \\
\midrule
1 & 4 & $16,32,64,80$ & $5,4,6,1$ \\
1 & 8 & $16,32$ & $1,2$ \\
1 & 12 & $64$ & $2$ \\
2 & 4 & $16,64$ & $7,3$ \\
\bottomrule\end{tabular}\end{adjustbox}}\par\smallskip
In particular $N_4\le12$, and $g=1$ in every row with $N_4>4$.

\section{Geometry of one rank-two orbit in triality}\label{sec:all-F4geometry}

We recover a cubic fourfold with involution from the rank-two orbit and identify the anti-invariant variation of its hyperplane sections.

Use Section~\ref{sec:all-F4}, with $n=w=4$. Assume the presence of one rank-two orbit and normalize it as the short orbit $S_0$ of unit vectors. Thus the other orbit $R_0$ of norm squared two has rank three. For the second normalization a unit label represents an original long root and a long label represents twice an original short vector. In both normalizations use actual additive evaluations into the dual fourfold, so the pairing $\lambda'$ in these coordinates is $\lambda$ for the unrotated short orbit and $2\lambda$ if the original long orbit has rank two. Write $S$ for a smooth equivariant resolution of the image surface with maps to its Nash model and the abelian fourfold, and $K$ for the determinant of the rank-two tautological cotangent quotient, distinguished from the canonical class of the resolution. The sign involution is denoted by $\iota$. Put $V=H^0(A',\Omega^1)$, so the star of directions is $\PP(V)$. At a smooth point of the surface the tangent plane defines a projective line in $\PP(V^*)$, and its annihilator is the line of conormal directions in the star.

\subsection{Three plane distributions}
At a general star direction the four projective axes of a frame yield four distinct conormal lines through that point. Indeed equality of two tangent planes would be an invariant equivalence relation at the generic Galois point. Transitivity on orthogonal pairs forces all four in a frame to coincide if any orthogonal two do. For a pair from different frames, even sign changes fixing one axis projectively are transitive on the four axes of the other frame, so the same conclusion follows. Four equal tangent planes in one frame contradict the rank-three differential of a sum of two axes.

By the quadratic Plücker argument in Section~\ref{sec:all-star}, applied to the four orthonormal labels in one frame, the four conormal lines are coplanar. The identity needed here is the vanishing of the sum of the four exterior squares of the symmetric matrices, independent of the orthonormal basis. Hence the degree-three cover of the star parametrizing a choice of frame carries a plane field on its étale locus after shrinking. The three planes are distinct. Otherwise transitivity on three frames would make all three equal. In the three-dimensional tangent space to the star the conormal line directions would then belong to a single two-dimensional subspace. Under $\bigwedge^2 U^*\simeq U\otimes\det U^*$, where $U$ is the quotient by the tautological direction, the Plücker vectors correspond to these line directions. This contradicts Lemma~\ref{lem:conormal-span}. For a general direction the zero scheme of the corresponding tautological cotangent section on the Nash resolution consists of the twenty-four labelled points. Indeed the incidence over the exceptional curves has dimension at most two, and over the immersion locus the incidence is generically étale over the star. Each plane field contains four straight line foliations locally. Indeed each point of the resolved surface gives the complete line of conormal directions, and locally the incidence over the star is étale at a general point.

For a defining one-form $\omega$ of this plane field, each straight line with constant direction $v$ in an affine chart satisfies $\omega(v)=0$ along the line. Differentiating gives $(\partial_v\omega)(v)=0$. The resulting binary quadratic on $\ker\omega$ has four distinct zeros in its projective line and hence vanishes identically. In affine coordinates use
\displaybox{\omega=dz+a\,dx+b\,dy,\qquad X=\partial_x-a\partial_z,\qquad Y=\partial_y-b\partial_z.}
Evaluation on $X$, $Y$ and $X+Y$ gives $Xa=Yb=0$ and $Xb=-Ya=:c$. Suppose $c$ is nonzero on an open set and restrict to this set. The identity $[X,Y]=-2c\partial_z$ gives $X\log c=2a_z$, $Y\log c=2b_z$.
Since $[\partial_z,X]=-a_z\partial_z$ and $[\partial_z,Y]=-b_z\partial_z$, one obtains
\[
 -2c_z=[X,Y]\log c=2(Xb_z-Ya_z)=2\partial_z(Xb-Ya)=4c_z .
\] Hence $c_z=0$. Put $\rho=c^{-1/2}$. Then $\rho_z=0$, $\rho_x=-a_z\rho$, $\rho_y=-b_z\rho$. Together with $Xa=Yb=Xb+Ya=0$ these identities give $\partial_i(\rho\omega_j)+\partial_j(\rho\omega_i)=0$ for all $i,j$. The coefficients of $\rho\omega$ are affine linear with skew linear part, as follows by differentiating this last equation and permuting the three indices. The kernel of this affine linear one-form defines a rational plane field on the star. It agrees on an analytic open with the chosen branch. Since the three-sheeted frame cover is irreducible, the agreement holds as rational maps on that whole cover. This contradicts distinctness of the three planes.

It follows that $c=0$ identically. In particular $[X,Y]=0$ and $a,b$ are constant on the integral surfaces of $\ker\omega$. The map from the frame cover to the plane parameters thus has fibres of dimension at least two. Each fibre projects into its corresponding plane under the finite map to the star, so its dimension is at most two. The planes consequently sweep an integral curve $C_0\subset\PP(V^*)$. The frame cover is birational to the incidence of this curve with the planes it parametrizes in the star. Indeed the planes are distinct at a general direction and the image contains an open in each general plane. Hence $\deg C_0=3$. Write $C$ for its normalization. For a general surface point the associated frame is uniquely determined at every general direction of its conormal line, since each of the twelve projective axes occurs in one frame. Its plane parameter is locally constant there and hence constant on that irreducible line. Descent from the conormal bundle gives a rational map from the surface to $C$ fixed by the involution. Resolve it equivariantly as $g:S\to C$.

\subsection{The quartic over a general frame}
For a general $f\in C$, let $p_f\in\PP(V^*)$ be its point, $H_f\subset\PP(V)$ its plane of star directions, and $L=g^{-1}(f)$ the smooth fibre, initially possibly disconnected. Each tangent line of the surface corresponding to a point of $L$ contains $p_f$. Projection modulo $p_f$ makes these into points of the dual plane of $H_f$. We claim that the resulting reduced curve $\Gamma$ has degree four and that the map from $L$ is generically the quotient by $\iota$. To see this, over a general direction in the plane the incidence consists of four distinct projective axes and their opposite partners. Each component of a general fibre maps nonconstantly to the abelian variety, since the exceptional set of a resolution has finitely many components. No such component can have constant tangent plane even along that component, since no nonconstant curve in a simple abelian variety is annihilated by a nonzero invariant one-form. Thus every component contributes to the intersection of $\Gamma$ with a general line. Each of the four distinct directions in that intersection comes from exactly two opposite points of $L$, proving the claim. It follows that $K\cdot L=8$ by restricting the Plücker bundle to the plane of lines through $p_f$.

There is a parity identity over $H_f$. The parity of sign changes in the frame equals the character interchanging the other two frames, by the explicit half-spin formulas. The corresponding branch divisor modulo two is a union of lines. More precisely, each branch point of the double cover $L\to\widetilde\Gamma$, with $\widetilde\Gamma$ the normalization, contributes the line in $H_f$ dual to its image in $\Gamma$. This follows by taking a square-root equation for each double cover and taking its norm in the degree-four incidence. The valuation of the norm is the pushforward of the valuation divisor. Equivalently a local loop permuting unbranched points of the normalization has total sign even. The incidence of the normalization is a projective-line bundle, and a fibre over a branch point maps isomorphically to the indicated line.

An integral nonplanar cubic would be the twisted cubic. Projection from a general $p_f$ gives a smooth conic. Selecting one of the remaining two frames is then the double cover branched on the dual conic, contradicting this parity identity. Hence $C_0$ is planar. The other frames are selected by projection of $C_0$ from $p_f$ to the pencil of lines in its plane through $p_f$, a degree-two map on the normalization. The branch on $H_f$ consists of $2g(C)+2$ distinct lines through the vertex dual to the common plane of the cubic. Thus in the dual plane of $H_f$ all their defining points are on a fixed line $l_0$. The curve $\Gamma$ does not contain $l_0$, since such a component would be annihilated by the fixed one-form represented by the vertex.

Write $c$ for the number of components of $\Gamma$, $g_i$ for their geometric genera, and $\delta=3+c-1-\sum_i g_i$ for the total delta invariant. Every component of $L$ has genus at least four, since its Jacobian surjects onto the simple abelian fourfold. Hence two components cannot be exchanged by the involution, since each would then be birational to the corresponding quotient component of genus at most three. Write $b$ for the total number of branch points of the double covers. At most four of them map to $l_0$, by Bézout. Away from this line, over each point they occur in even sets. A singularity with $k$ branches has delta invariant at least $k(k-1)/2$, so the sum of the delta invariants there is at least half the number of these branch points. Thus $b\le4+2\delta$. Each component of the normalized quotient therefore has a connected double cover, since a split cover would exchange two components of $L$. By Riemann--Hurwitz the total dimension of the Pryms is
\displaybox{\sum_i g_i-c+b/2\le4 .}
On each component the induced map of Jacobians to the simple fourfold is nonzero and annihilates the invariant part, since evaluation intertwines the involution and negation. Its restriction to the Prym is therefore surjective, so each Prym has dimension at least four. Hence $c=1$, equality holds throughout and the surjection is an isogeny. In particular all the delta invariants are accounted for away from $l_0$, and the four intersections with $l_0$ are smooth, distinct and transverse. At a singularity away from that line, equality in the bound for $\delta$ requires twice the local delta invariant to equal the number of ramified branches. With $k$ branches this gives $k(k-1)\le k$, and a singular unibranch point cannot give equality. Thus $k=2$, both branches ramify and the local delta invariant is one. They are smooth and transverse. The four transverse intersections on $l_0$ yield four distinct lines with odd parity and no other point contributes odd parity. Hence $2g(C)+2=4$ and $g(C)=1$. The plane cubic is smooth.

The anti-invariant subspace $H^1(S,\QQ)^-$ equals the image of $H^1(A',\QQ)$. Indeed the latter injects into $H^1(L,\QQ)^-$ by simplicity, and both spaces have dimension eight by the Prym calculation. The kernel of restriction of holomorphic one-forms to a general smooth fibre comes from the base, on which the involution acts trivially. Thus restriction is injective on the anti-invariant subspace, and complex conjugation gives the same conclusion in type $(0,1)$. For the assertion about the kernel, a form vanishing on fibres is locally a multiple of the base differential. Closedness and connectedness make its coefficient a function on the base. Across a multiple fibre a pole of order $a\ge1$ would give order $-ma+m-1<0$ on a transverse disk of multiplicity $m$, which is impossible. Here the kernel is independent of the smooth fibre by the flatness of the restriction map on cohomology.

\subsection{Integral Künneth calculation}
Let $U$ be the tautological rank-two tangent subbundle on $S$ and $p_i:S\times S\to S$ the projections. The determinant of
\[
  p_1^*U\oplus p_2^*U\longrightarrow V^*\otimes\cO_{S\times S}
\]
cuts out the pairs with intersecting projective tangent lines, in class $p_1^*K+p_2^*K$. As a divisor it is the sum of the two incidences of Section~\ref{sec:all-F4}, denoted $R_+,R_-$, and the fibre product $S\times_C S$, with all generic multiplicities one. No component is vertical over one factor, since no fixed two-plane intersects all the other two-planes nontrivially. Otherwise a nonzero exterior two-form of the abelian fourfold would vanish on the surface, impossible by its cohomology class. A generic pair on a component consists of two general surface points. The locus of coincident tangent planes is generically finite over the first factor, since the projective line of conormals to a given tangent plane determines only finitely many points by finiteness of the conormal map. For each fixed conormal direction the choices on the open of immersion are finite as well. Hence the common direction is general in the star. Near such a pair the two conormal incidences are étale over the star and the direction is uniquely recoverable by a rank-three linear system. Indeed a nonzero three-by-three minor solves for the projective direction uniquely and regularly. Substitution in the fourth equation gives the determinant divided by that minor, up to sign. The resulting local scheme is the fibre product of the two étale incidences over the star, so the determinant has multiplicity one there. Since the fibres of $g$ are connected and smooth over a dense open of $C$, the fibre product has one component dominating $C$, and its special fibres have dimension two. A general pair in this product has distinct tangent lines through $p_f$. Conversely distinct labels on a common frame have the same value of $g$. Thus the equal-frame pairs give exactly the fibre-product divisor.

Put $\Omega=H^1(S,\ZZ)^-$, $E=g^*H^1(C,\ZZ)$. Both are saturated. For the latter the smooth locus surjects on fundamental groups of the open base by connected fibres. On $\Omega$ use the transported pairing $\lambda'$. Let $\kappa$ denote projection to the rational $H^1\otimes H^1$ summand. Simultaneous inversion preserves $R_-$, so its mixed class has only $++$ and $--$ parts for the two involutions. Inverting one factor interchanges $R_+$ and $R_-$. Hence
\[
  2\kappa(R_-)^{++}=-\kappa(S\times_C S),\qquad
  2\kappa(R_-)^{--}=-\kappa(R_+-R_-).
\]
The first tensor on the right is pulled back from the diagonal of $C$, giving, up to sign, the inverse of the principal pairing on $E$. For the second tensor the projection used in \eqref{eq:all-F4-4} of Section~\ref{sec:all-F4} now captures the whole anti-invariant space, by the calculation of $H^1(S,\QQ)^-$. Thus the $--$ part of $\kappa(R_-)$ is, up to sign, the inverse tensor of $\lambda'$.

Write $D$ for the positive product of the rational elementary divisors of $\lambda'$ on $\Omega$. The mixed tensor is integral in $H^1(S,\ZZ)\otimes H^1(S,\ZZ)$, as is also seen by evaluating the integral divisor on products of integral one-cycles. Its rational support lies in $(\Omega\oplus E)_\QQ^{\otimes 2}$. Hence it is integral in the tensor square of the saturation of $\Omega\oplus E$, since the saturation is a direct summand of a free abelian group. This saturation has index $I\le4$ over $\Omega\oplus E$. Indeed the even projection maps the quotient injectively into $(\tfrac12 E)/E$, by the two saturations and application of $1+\iota$. If $T_-$ denotes the alternating coefficient matrix of $\kappa(R_-)$ on the saturation, then $|\Pf T_-|=I/(2D)$. Indeed its coefficient matrix on $\Omega\oplus E$ has absolute Pfaffian $1/(2D)$ by the two inverse tensors. Expressing those basis vectors in a basis of the saturation acts on this bivector by a matrix of absolute determinant $I$. Hence $D\le2$.

The cup pairing on $H^1(L)$ restricted to $\Omega$ is $2\lambda'$. Indeed it is proportional to $\lambda'$ by the full symplectic Hodge group. To compute the factor, write $\eta=(\lambda')^{-1}$ and let $P_i$ be its pullback by the $i$-th evaluation in an orthonormal frame on the Galois star. The trace formula and the surface rank give $\sum_i P_i=4H$ and $P_i^3=0$. Thus
\displaybox{P_i^2\sum_{j\perp i}P_j=2P_i^2(4H-P_i)=8P_i^2H,}
where the sum is over the six signed orthogonal partners. Sum over all twenty-four first labels and divide by the covering degree. Since the orthogonal correspondence is $S\times_C S$ with multiplicity one and the conormal fibres are lines, we obtain
\displaybox{(\eta\cdot L)\int_S\eta^2=8\int_S\eta^2.}
Hence $\eta\cdot L=8$, while contraction of $\eta$ with $\lambda'$ gives four. In particular $2\lambda'$ is integral on $\Omega$.

The functional $(\lambda')^2/2$ on $\Omega$ is integral. Its equality with the fourfold cup integral on $S$ holds first on the pullbacks of $H^1(A',\ZZ)$ by the second orbit moment, then on their rational span, which contains $\Omega$. Consequently the first two elementary divisors have integral product. The first factor divides the first elementary divisor on the finite-index sublattice $H^1(A',\ZZ)$, which is one or two. Since $2\lambda'$ is integral, a nonintegral first factor must be $1/2$. This would give a second factor at least two and $D\ge4$. Thus all are integral. If $D=1$, the inverse tensor on $\Omega$ is integral. Subtracting it from the mixed tensor leaves half the inverse principal tensor on $E$. Since $E$ is saturated, this would be integral on $E$, contradicting its coefficient $1/2$ on a symplectic basis. We conclude $D=2$, $I=4$.
Thus the elementary divisors of $\lambda'|_\Omega$ are $1,1,1,2$.

\subsection{A principally polarized fivefold and the degree of subtraction}
Put $\Xi=(\Omega\oplus E)_{\QQ}\cap H^1(S,\ZZ)$. This primitive Hodge sublattice defines an abelian quotient $B$ of the Albanese of $S$ with $H^1(B,\ZZ)=\Xi$. The tensor calculation gives the principal polarization
$\theta=\eta+\tfrac12\eta_C$
on $B$, where $\eta_C$ is the positive generator on the elliptic base. Changing the sign of the second summand adds or subtracts the integral tensor $\eta_C$, so the Künneth calculation gives integrality for the indicated positive signs. The two summands are positive on their respective factors. Indeed $\eta$ is pulled back from the original fourfold up to a positive rational factor and $\eta_C$ from $C$. The involution descends to $B$ since it preserves $\Xi$, and preserves the polarization. Its Pfaffian is one by the same change of basis with $I=4$ and $D=2$. The polarization is indecomposable. The rational Hodge summands are nonisomorphic simple objects of dimensions four and one, so a decomposition of the polarized abelian variety would split their integral lattices, contrary to the index four.

Write $Z\subset B$ for the image of $S$. The original map to the abelian fourfold factors through this quotient up to translation and was birational onto its image. The same is true of $S\to Z$. We have
$[Z]=\theta^3/3!$.
Indeed the functional on four anti-invariant classes is $(\lambda')^2/2$. On two anti-invariant and two elliptic classes it is twice the product of the two pairings by restriction to $L$. It vanishes on an odd number of anti-invariant classes by the involution. Four elliptic classes have zero product by dimension. The inverse tensor of $\theta$ is the direct sum of $\lambda'$ and twice the elliptic pairing, giving precisely these functionals by contraction.

For a general point $x\in S$, write $F_x$ for the curve cut out by $R_-$ on the second surface. Its numerical class is
$F=(K-L)/2$.
This follows from the determinant calculation, since inversion interchanges the two nonorthogonal correspondences, and inversion of \emph{both} variables preserves each correspondence. Thus the two fibre curves are numerically equivalent, by varying the first point. In particular
$F^2=(K^2-16)/4\ge3$.
For the inequality, $c_2(U)=24$ by the conormal degree, and the rank-two ambient quotient has second Chern number $K^2-24$. The latter is strictly positive. The projective tangent lines of the image surface cover $\PP(V^*)$. Indeed their parameter space has dimension two, since otherwise a general positive-dimensional fibre would have constant tangent plane, impossible by simplicity. A two-dimensional family of lines contained in an irreducible surface in three-space forces that surface to be planar. Indeed a general point of the swept-out surface lies on a curve of lines, all in its tangent plane, and their union fills that plane. Planarity would contradict nonvanishing of the pullback of every nonzero invariant one-form. The second Chern number counts the tangent planes containing a fixed general vector and is therefore positive. Integrality of $F^2$ proves the inequality.

For a general pair $(x,z)\in R_-$, the third short label $-m_x-m_z$ is again a short label. Denote its point by $x'$. We have, on $B$,
$x+z+x'=c$
for a single constant $c$, viewing points of $S$ by their images. Indeed the fourfold-coordinate sum is constant by additivity of the actual evaluations. The three frame points belong to the intersection of the same line with the plane cubic, so their sum in the elliptic coordinate is constant as well. The product of these two quotient maps on $B$ is an isogeny. Constancy therefore holds on each component, and the constants agree because the group is transitive on unordered short pairs with product $-1/2$. For this group assertion the even sign changes fixing one axis transitively permute the four permissible vectors in either other frame. Cyclic triality and the exchange of the two positions suffice to identify the two choices of frame order.

For general $x,y\in S$, the curves $F_x,F_y$ meet in $F^2$ distinct general points. To justify this also for reducible incidences, consider the triples $(x,y,z)$ with $(x,z),(y,z)\in R_-$. Over each fixed $z$ the determinant on the other surface is nonzero, so the space of pairs $(x,y)$ with both incident to $z$ has dimension at most two. The incidence of triples therefore has dimension at most four, and special closed subsets of the third surface can be avoided for general $x,y$. Over a general third point the two correspondences have generically smooth fibres by characteristic zero. On this open the fibre product over the third surface is smooth of dimension four. If one pair is in a proper closed subset of a correspondence, the resulting locus of triples has dimension at most $2+1=3$, since every fibre over the third point has dimension at most one. Projection to the first two factors is generically étale on every dominating component. This proves the assertion by proper intersection.

Every such common point gives an ordered pair
$(c-y-z, c-x-z)\in Z\times Z$
with difference $x-y$. They are distinct by generic injectivity. None equals $(x,y)$ generically. Indeed equality would give $x+y+z=c$. By generic injectivity this would identify $y$ with the third short evaluation for $(x,z)$, forcing $(x,y)\in R_-$.

The Pontryagin product of the minimal class with its inverse image under negation is $6\theta$. Indeed negation fixes the even class and, under Poincaré duality, subtraction on two even-dimensional cycles gives the exterior product in the exterior algebra of first homology. In a symplectic basis let $a_i$ be the bivector of the $i$-th plane. The minimal surface class corresponds to $\sum_{i<j}a_i a_j$. Its square is $6\sum_{i<j<k<l}a_i a_j a_k a_l$, which represents $6\theta$. Consequently subtraction has degree dividing six onto a divisor. Indeed the nonzero product forces image dimension four, and the pushforward is the generic degree times the reduced image. The principal class $\theta$ is primitive in integral cohomology, since its alternating matrix is unimodular. The bound on the number of distinct pairs applies over a general image point, since the chosen $(x,y)$ is general on the irreducible source. Thus the degree is at least $1+F^2\ge4$, forcing degree six and image a theta divisor. In particular it is a translate of the theta divisor for the given principal polarization.

\subsection{The Eckardt cubic threefold}
Suppose $Z$ is singular. Since $(B,\theta)$ is indecomposable, $[Z]=[-Z]=\theta^3/3!$ and $Z-Z$ is a theta divisor, \cite[Theorem~4.1]{CMPS18} applied to $Z$ and $-Z$ gives $B\simeq J(C')$ for a hyperelliptic curve $C'$ of genus five. Then the linear involution on the polarized Jacobian, induced by $\iota$, comes by Torelli from a curve involution, since the hyperelliptic involution supplies the possible minus sign. The invariant differentials have dimension one, so the quotient is elliptic. The degree-two maps to the line and to the elliptic curve give distinct subfields, since their genera differ. They generate the function field of the original curve since each extension has prime degree. Castelnuovo--Severi then bounds the genus by $2\cdot0+2\cdot1+(2-1)^2=3$, a contradiction.

Thus $Z$ is smooth. By \cite[Theorem~6.1]{CMPS18}, $B$ is the intermediate Jacobian of a smooth cubic threefold and $Z$ is a translate of its Fano surface. By the tangent bundle theorem of Clemens and Griffiths \cite{CG72}, the translated tangent lines of $Z$ in $\PP(\Lie B)$ sweep the cubic threefold, and are its individual lines. The Albanese morphism intertwines the two involutions up to translation, so the linear action preserves the swept-out cubic. Use coordinates $[x,t]$ on the projective four-space, with $x\in V^*$ and $t$ the elliptic coordinate. The equation has the form
$t^2 L(x)+F_b(x)=0$.
Here $L$ is linear and $F_b$ is cubic. A cubic anti-invariant under the sign of $t$ would be reducible, and $L\ne0$ by smoothness. Smoothness also gives that both the cubic surface $F_b=0$ and its plane section by $L=0$ are smooth, by differentiating the equation (at a point where $dF_b$ is proportional to $dL$ on their intersection choose a cancelling square $t^2$).

Projection from the vertex $[0,1]$ sends a general line of the cubic to one of the tangent lines of our original image in $\PP(V^*)$. Consider the twelve such projected lines in a general plane $P$ of that space. They meet $L=0$ in the three points of the plane cubic section in $P$. Through each such point there are four of the lines. Indeed the residual quadratic of $F_b$ on a line of this pencil must be a square, by the displayed equation, and conversely a square gives the two lifted lines. These four lines are the branch directions for projection of the smooth plane cubic $F_b|_P=0$ from its indicated point. The residual intersections form the fibres of a degree-two map to the pencil. Riemann--Hurwitz gives four distinct simple branch values. The line at infinity is not a branch direction by transversality. This identifies the three points with the original three frame centres, since any pencil of four of these twelve lines must contain two from one of the three original pencils, so its centre is one of the original three. Consequently the smooth plane cubic of the frames is exactly $F_b=L=0$.

\subsection{A single cubic fourfold}
Use $B_{\rm base}=\PP(V_5)$ for the original projective base and regard $\PP(V^*)$ at $b$ as the hyperplane $b^\perp$ of $\PP(V_5^*)$. The projective tangent lines in $\PP(V^*)$ above a direction $\ell\ni b$ lie in the plane $\ell^\perp$ and are independent of the marked point $b$ on it. Indeed they are the projectivized images of the symmetric tensors on the quotient by $\ell$ from the universal-line calculation of Subsection~\ref{sec:radon-sub8}, used in Section~\ref{sec:all-star}. The same is true of their three frame centres.

The frame centres sweep an integral surface $\Sigma\subset\PP(V_5^*)$. The frame cover is irreducible by transitivity on the three frames. To justify dimensions, hold one centre $p$ fixed. Through each general point of the marked line the local sheet is constant on the lines through that point in the hyperplane $p^\perp$, by the plane distribution. Writing $U$ for the vector two-plane of the marked line, these tangents at the marking $b\in\PP(U)$ are $\Hom(U/b,p^\perp/U)\subset\Hom(U,p^\perp/U)$.
For two distinct general markings they span the latter four-space. Thus the map from the six-dimensional frame cover to centres has rank at most two. It has rank at least two since all lines in its fibre lie in the indicated hyperplane. The incidence of $p\in\Sigma$ with lines in $p^\perp$ is an irreducible Grassmannian bundle of dimension six. The map to this incidence from the frame cover is generically finite since it records the underlying line, and hence dominant. For general $b$, intersect this incidence with the star of lines through $b$. The hyperplane section $\Sigma\cap b^\perp$ is integral by Bertini and is swept out by the frame centres on that star. Indeed these already form a curve in it. Hence the section is the plane cubic found above. In particular $\Sigma$ lies in a fixed hyperplane $L=0$, since a nondegenerate integral variety has nondegenerate general hyperplane section, as is also seen by restricting the sequence of its ideal sheaf and using $H^1(\mathcal I_\Sigma)=0$. We use the same letter $L$ for that global linear equation in this subsection only.

Fix a defining cubic of $\Sigma$ on $L=0$, and normalize the polynomials $F_b$ to restrict to this cubic. This is possible because the two cubics on the intersection plane cut out the same smooth plane cubic, so differ by a nonzero scalar. Rescaling the extra coordinate $t$ restores the coefficient of $t^2L$ and does not change the projected lines. On the common plane $P=\ell^\perp$ there are three fixed points at infinity and the four known branch directions for each pencil through one of them. These data uniquely determine $F_b|_P$. Indeed, choosing affine coordinates and a common scalar, write
$xy(x+y)+a x^2+b'xy+c y^2+d x+e y+f$.
The three monic discriminants, as polynomials in the respective pencil parameters $y,x,u=x+y$, have cubic coefficients $2b'-4c,2b'-4a,2b'$, respectively. This follows by viewing the equation as quadratic in the other coordinate, using $y=u-x$ for the third pencil. The first two quadratic coefficients then give $2d-4e$ and $2e-4d$ after subtracting known terms. The first linear coefficient finally determines $f$. In fact the discriminants in the indicated affine parameters are
\[
\begin{aligned}
 &(y^2+b'y+d)^2-4(y+a)(cy^2+ey+f),\\
 &(x^2+b'x+e)^2-4(x+c)(ax^2+dx+f),\\
 &\bigl(u^2+(b'-2c)u+d-e\bigr)^2-4(-u+a-b'+c)(cu^2+eu+f).
\end{aligned}
\]
The systems for the six coefficients are invertible since the third cubic coefficient first fixes $b'$, and the matrix for $d,e$ has determinant $-12$. The monic quartics themselves are determined by their branch directions. Thus the normalized restrictions agree on every general pairwise intersection.

It follows that the cubics are the restrictions of a fixed cubic $F$ on $\PP(V_5^*)$. For example choose four general initial hyperplanes with pairwise compatible cubics, extending successively by adding multiples of the equations of the preceding hyperplanes taken together. At step $i\le4$ the difference on the new hyperplane vanishes on the previous $i-1$ plane sections and hence is divisible by the product of their linear equations. Lift the quotient of degree $4-i$ to the ambient space to make the correction. When the reconstruction is given only at very general points, choose the four initial parameters successively so that compatibility holds pairwise and with a very general further parameter. This is possible by taking general fibres of the countably many exceptional closed sets in the product of parameter spaces. Every further very general cubic agrees on the four distinct plane sections of its hyperplane, so agrees identically. We have obtained a cubic fourfold
\displaybox{t^2 L(x)+F(x)=0\quad\text{in }\PP^5 ,}
whose general invariant hyperplane sections are the smooth cubic threefolds above. Since their fixed cubic surfaces and elliptic plane sections are smooth, $F=0$ and $\Sigma$ have at most isolated singularities.

\section{Singular sections of the recovered cubic}\label{sec:all-F4local}

We prove that the linear discriminant components are nodal and identify their centres. We use the cubic of Section~\ref{sec:all-F4geometry} and the numerical list in Section~\ref{sec:all-F4arith}. In particular,
\displaybox{M=4,\qquad N=r+18\ge23,\qquad N_4\ge4 ,}
where $N_4$ is the number of entries of weight four.

Use $P=\PP(V_5^*)$, and write $D=(F=0)\subset P$ for the fixed cubic threefold and $\Sigma=(F=L=0)$ for the cubic surface. Both are integral with at most isolated singularities because their general hyperplane sections are smooth. For $b\in\PP(V_5)$, let $Y_b$ denote the threefold cut from $t^2L+F=0$ by the hyperplane in the $x$ variables given by $b$. The anti-invariant part below is for $t\mapsto-t$.

\subsection{The normalization of periods}
Over the smooth locus the weight-one rational variation of the original abelian scheme is identified, up to the standard use of a polarization to identify homology with cohomology and a Tate twist, with the anti third cohomology of $Y_b$.

On an affine chart, solve the hyperplane equation for the last variable as $x_5=\sum_{i=1}^4 b_i x_i$. The involution $t\mapsto-t$ multiplies the volume numerator by $-1$. Hence the linear numerator $t$ is invariant after taking residues, while the four linear numerators $x_i$ give the anti-invariant classes in $H^{2,1}(Y_b)$. They are represented by
\displaybox{\operatorname{Res}\frac{x_i\,\Omega_4}{(t^2 L+F)^2},
                         \qquad 1\le i\le4 ,}
where the substitution is understood and $\Omega_4$ is the projective volume numerator in the five remaining variables. This is the Griffiths residue description for a smooth cubic threefold. Under the tangent line theorem for the Fano surface the projectivized tangent coordinates are dual to these linear numerators. Let $j\colon B\to J(Y')$ be the identification of the fivefold of Section~\ref{sec:all-F4geometry} with the intermediate Jacobian of a smooth cubic $Y'$ carrying $Z$ to a translate of the Fano surface. By the tangent sequence and incidence calculation in Section~\ref{sec:all-Ecubic}, $\PP(dj)$ identifies the swept cubic $Y_b\subset\PP(\Lie B)$ with $Y'$ in the residue coordinates. Write $\varphi\colon Y_b\to Y'$ for this projective isomorphism. Replacing $j$ by $\varphi^*\circ j\colon B\to J(Y_b)$ makes its differential projectively the identity, by functoriality of the Abel--Jacobi map. In these coordinates the involution of $B$ acts projectively by $[x,t]\mapsto[x,-t]$. The two linear involutions on the spaces of one-forms therefore agree up to sign. Their invariant spaces both have dimension one, by the elliptic quotient on $B$ and by the numerator $t$ on $Y_b$, so the sign is positive.

Under symplectic contraction the four projected tangent coordinates on $B$ are the coordinates of $\PP(T_b^*\PP(V_5))=\PP(b^\perp)$. Differentiating $x_5-\sum_i b_i x_i$ in the direction $\dot b$ gives $-\sum_i\dot b_i x_i$. Thus the map on the anti-invariant spaces takes the frame of the coordinate vectors $\partial/\partial b_i$ to the four displayed residues up to a common factor.

One may obtain a local-system identification on a simply connected open by the following countability argument. Mark the two rational systems. At each very general point there is a rational isomorphism from the abelian fourfold up to isogeny to the anti factor of the intermediate Jacobian, with the projective compatibility just described. This uses the actual intermediate Jacobian with its Abel--Jacobi surface, since the integral saturation in the preceding section gives a quotient Albanese, and the tangent identification uses that quotient. Regard each frame as a single vector in the direct sum of four copies of the flat space. For each invertible rational matrix proportionality of the transported and residue frames is the closed analytic condition that all two-by-two minors of these two vectors vanish. Since the complement of the very general locus is contained in a countable union of proper closed analytic sets, the Baire theorem gives a matrix for which this condition holds on a nonempty open. It then holds identically by analytic continuation. The scalar is a nowhere-zero holomorphic function since both frames have full rank. The matrix identifies the real and complex Hodge structures by conjugation. The alternating form in the two systems has the factor determined by the reconstruction, namely $\lambda'=\gamma\lambda$ with $\gamma=2/g$, in the convention of Section~\ref{sec:all-F4geometry}. One can impose this fixed equality on the matrices in the countability argument.

Both frames are closed one-forms with values in the respective flat systems. For the original this is the period identity for the symplectic form. For the cubic, differentiating the rational representatives gives, up to the common factor, $x_i x_j\,\partial_{x_5}(t^2L+F)\,\Omega_4/(t^2L+F)^3$, symmetric in the indices. Hence the scalar relating the two frames is constant, since they have rank four. The identity continues on the universal cover. Writing $\mathcal A$ for the original frame, $\mathcal R$ for the residue frame and $T$ for the rational comparison, we have $T\mathcal A=c\mathcal R$. For any loop with respective monodromies $M,N$, continuation gives $N^{-1}TM\mathcal A=c\mathcal R$ in a consistent marking convention. For any deck transformation the two transported rational identifications agree on the frame, since the scalar is the same, and therefore on its conjugate as well. This proves descent. The comparison is therefore defined on the common smooth open. Indeed the inclusion of its intersection with the affine chart induces a surjection of fundamental groups. One can choose the chart to meet any prescribed finite set of generic points.

In particular, for a general transverse disk of parameter $s$ the periods of each residue on any flat cycle have growth at most
\begin{equation}\label{eq:all-F4local-1}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle O\bigl(|s|^{-1/3}(1+|\log |s||)^a\bigr) .$}
\end{equation}
Throughout the estimates we may take $s$ on a fixed positive ray. The upper extension calculation in Subsection~\ref{sec:heights-sub1} gives logarithmic growth at a node, and at most a single inverse uniformizer on a cover of degree six, four, or three at an additive prime. At a regular value the periods are bounded. The estimate holds also on cycles of the full cubic, since pairing an anti class uses only their anti projection.

\subsection{The degrees of the dual varieties}
For an isolated singular point $p$ of either cubic $Z=D,\Sigma$, denote by
$d_Z(p)=\mu(Z,p)+\mu(Z\cap H,p)$
the sum of its Milnor number and that of its section by a general hyperplane through the point. Put this quantity equal to zero at all other points. The degrees of the projective duals, using degree zero when the dual is not a hypersurface, are
\displaybox{m_D=24-\sum_p d_D(p),\qquad
       m_\Sigma=12-\sum_p d_\Sigma(p) .}
In the primal projective four-space the second dual is the cone over the dual of $\Sigma\subset\{L=0\}$, with vertex $[L]$. To check the formulas, take a general pencil and intersect the cubic with the partial derivatives transverse to its pencil parameter. The total Bézout number is three times the appropriate power of two. The base of the pencil meets the smooth locus transversely, avoids the singularities and gives no contribution. Away from the singular points the contributions are one at ordinary tangencies, by projective biduality. Locally at a singularity write the affine equation as $f$ and take a general linear pencil coordinate $z$. On the relative polar curve defined by the other partials one has $df=f_z\,dz$. Taking orders on each branch with its multiplicity shows that the intersection with $f=0$ is the sum of the intersections with $f_z=0$ and $z=0$, which are the two Milnor numbers. This is valid since those last intersections are isolated and the polar curve is a complete intersection. Affine coordinates can be chosen using the nonvanishing member of the pencil.

The cubic section $Y_b$ is smooth if both $D\cap b^\perp$ and $\Sigma\cap b^\perp$ are smooth, provided $b^\perp\ne (L=0)$. This follows directly from the derivatives in $x,t$. Thus outside the nonlinear duals the only possible primes with nontrivial monodromy are the hyperplanes corresponding to singular points of the two fixed cubics. At a general ordinary tangency of the first dual the threefold has a single node on the fixed hyperplane. Indeed the point of tangency is general on $D$ by biduality, so $L$ is nonzero there and the $t$ coordinate contributes a nondegenerate square. At a general ordinary tangency of the second it has two exchanged nodes, as is seen by solving for the two nonzero values of $t$ over the tangency point. The duals, when hypersurfaces, are different by biduality. Each therefore contributes at most rank one to the anti monodromy. The number of formal weights counts precisely the rank of the moving space of a meridian, summed with the degrees. All primes of the original fibration have nontrivial moving monodromy by the integral-fibre models. Hence
\begin{equation}\label{eq:all-F4local-3}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle N\le36-\sum_{p\in\operatorname{Sing}D\cup\operatorname{Sing}\Sigma}
                    \bigl(d_D(p)+d_\Sigma(p)-a_p\bigr),$}
\end{equation}
where $a_p\in\{0,1,2\}$ is the moving rank on the linear prime.

Every summand in \eqref{eq:all-F4local-3} is at least one. Indeed each singular point contributes at least two to the polar degree loss, and if the total is just two it is an ordinary double point of one cubic, off the singular locus of the other. A general hyperplane through it then gives a node or two exchanged nodes, with anti moving rank at most one. For a point of $D$ alone, $L(p)\ne0$ and the new square term in $t$ suspends the hyperplane singularity. For a point of $\Sigma$ alone the local cubic near each of the two values of $t$ is the suspension by two variables of the plane-curve singularity. In fact one can take $u=L$ as a local coordinate and write the family as
\displaybox{F_s|_{u=0}+u\bigl(t^2+G_s\bigr)=0.}
The expression in parentheses is another coordinate at either such point, since $2t\ne0$ there.

Every weight four occurs on a linear prime, since a nonlinear tangent vector would be in $4D_4^\vee$ and have square eight, impossible. A prime cannot give two weights four, since at type II with both weights four the local moving images on the kernel have a pair of denominator four by the moving-plane formula of Subsection~\ref{sec:parabolic-sub1}, contradicting $2S\subset G$. The other additive types have unequal weights. Thus there are at least four distinct singular centres.

At an isolated hypersurface singularity in $m$ variables with quadratic rank $a$, the Milnor number is at least $2^{m-a}$. Indeed, after splitting off the nondegenerate squares the remaining partial derivatives have orders at least two, and their isolated intersection multiplicity is at least the product of these orders. The same bound applies with $m-1$ variables and the restricted rank on a general hyperplane. Thus a point of quadratic rank zero on $D$ would give $d_D(p)\ge16+8$, contradicting \eqref{eq:all-F4local-3}. At a simultaneous singularity of $D$ and $\Sigma$, rank one on $D$ gives $d_D(p)+d_\Sigma(p)-a_p\ge 8+4+2-2=12$.
There are at least three other centres, each contributing at least one, whence $N\le21$, again impossible. Consequently the quadratic rank on $D$ is at least one off $\Sigma$ and at least two at a simultaneous singularity.

\subsection{A local residue estimate}
Suppose that, in analytic coordinates at an isolated singularity of the central threefold section, a nearby equation is
$uv+P(x,y,s)=0$.
Take a double-pole residue with holomorphic numerator $h(u,v,x,y,s)\,du\,dv\,dx\,dy$, where $h(0)\ne0$. Denote the plane Milnor fibre by $C_s=(P_s=0)$ in a fixed small Milnor neighbourhood. Shrink the parameter disc and choose a Milnor ball for $P_0$ such that $C_s$ is smooth and transverse to its boundary for $0<|s|\ll1$. Then there is a holomorphic differential on this bordered curve of the form
\begin{equation}\label{eq:all-F4local-4}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle \omega_s=h(0,0,x,y,s)\operatorname{Res}\frac{dx\,dy}{P_s}
                              +\beta_s|_{C_s},$}
\end{equation}
where $\beta_s$ is a bounded holomorphic one-form in the ambient small bidisk. Up to a fixed nonzero constant and signs its periods are periods of the double-pole class on local suspended cycles.

Replace the equation temporarily by $uv+P_s=\tau$ and transport a closed curve $\xi_\tau$ on $P_s=\tau$. It suffices to take a smooth embedded loop, since these generate first homology. Bound it by a real two-chain $D_\tau$ in the bidisk, with an inward collar transverse to the level set along the loop. Over that chain take the circle $|u|=|v|,\ uv=\tau-P_s$, collapsed on the boundary. This gives a three-cycle. One can take the chain transverse to the curve in its interior, and collapse the circles also at the isolated interior intersections. Equivalently parametrize by the chain times a circle, with $u=|\tau-P_s|^{1/2}e^{i\vartheta}$ and $v=(\tau-P_s)/u$, both set to zero at a collapse. The image of the boundary lies in the real curve $\xi_\tau$. Since $H_2(\xi_\tau)=H_3(\xi_\tau)=0$, the relative fundamental class determines a class in $H_3(\{uv+P_s=\tau\})$. At the interior intersections take the oriented real blowup and at every collapse use the square root of the distance to the boundary as radial coordinate. This gives a piecewise smooth representative. The additional boundary tori map to points. For the simple-pole class, taking the circle integral first gives a fixed factor times
\displaybox{\int_{D_\tau} H(\tau-P_s,x,y,s)\,dx\,dy ,}
where $H(z,x,y,s)$ is the diagonal power series obtained from $h$ by retaining the terms $u^jv^j$ and replacing them by $z^j$. Indeed the simple residue in the chart $u\ne0$ is given by $h\,du/u\,dx\,dy$ up to sign. Differentiate at $\tau=0$ to obtain the double-pole class. Indeed replace the simple residue integral by the integral of the simple-pole form over a small tube about the cycle, divided by $2\pi i$. For fixed $s\ne0$ this tube remains in the complement for all small $\tau$ and represents the transported tube class. Differentiation of the factor $(uv+P_s-\tau)^{-1}$ on this fixed tube gives $(uv+P_s)^{-2}$. On the moving boundary the diagonal series has value $H(0,x,y,s)=h(0,0,x,y,s)$. Contraction with a lift $v$ of the parameter derivative, $dP_s(v)=1$, gives the first term of \eqref{eq:all-F4local-4}. The interior derivative is $H_z(-P_s,x,y,s)\,dx\wedge dy$. Hence by Stokes we may take, up to the residue sign,
\[
 \beta_s=\left(\int_0^x H_z(-P_s(X,y),X,y,s)\,dX\right)dy .
\]
The series converges normally on a smaller bidisk uniformly for small $s$, by convergence of the power series of $h$. The construction works for continuously transported cycles along a ray in $s$. One can transport the bounding chains by isotopy of the plane curves. The same tube in the global complement computes the period of the global residue on the image cycle. Hence \eqref{eq:all-F4local-1} bounds all the transported periods in \eqref{eq:all-F4local-4}.

If the periods satisfy \eqref{eq:all-F4local-1}, then
\begin{equation}\label{eq:all-F4local-5}
\adjustbox{max width=\dimexpr\linewidth-3.7em\relax}{$\displaystyle A_s=\int_{C_s}i\omega_s\wedge\overline{\omega_s}
              =O\bigl(|s|^{-2/3}(1+|\log |s||)^b\bigr)$}
\end{equation}
for some $b$. Choose the Milnor neighbourhood with boundary transverse to the smooth branches of the special curve. The forms on the boundary collars are bounded in smooth coordinates extending to $s=0$. Work on each connected component of $C_s$. Each meets the boundary by the maximum principle applied to $x,y$. Transport the following cuts along the parameter ray. Join the boundary circles by disjoint arcs forming a tree, and choose a system of handle loops based on the root circle, disjoint from the arcs and meeting only at the base point. Cutting gives a polygon $P$. For a primitive $W$ of $\omega_s$ on $P$, normalized to vanish at one lift of the base point, we have
$\int_P i\omega_s\wedge\overline{\omega_s}=i\int_{\partial P}W\overline{\omega_s}$.
Summing over the components bounds $A_s$ by a constant times
\displaybox{1+\sum_i\left|\int_{\xi_i}\omega_s\right|^2
                      +\sum_j\left|\int_{c_j}\omega_s\right| .}
Here $\xi_i$ are transported absolute homology generators and $c_j$ the connecting arcs. Across a handle cut the jump of $W$ is an absolute period, so the paired integrals contribute products of absolute periods. Across a connecting arc the jump is the sum of boundary periods on the subtree separated from the root, hence is uniformly bounded. On an original boundary segment the variation of $W$ is bounded on the collar. Its initial value is bounded by a constant plus a fixed sum of absolute values of the handle and arc integrals, by following the polygon boundary from the chosen lift.

For the connecting arcs we need a bound on $\left|\int_{c_j}\omega_s\right|$. We obtain $O(1+\sqrt{A_s(1+|\log |s||)})$ up to sums of absolute values of periods in a fixed transported basis. To see it, resolve the family of the plane curves and the central divisor near the singular point, leaving the boundary collars unchanged. Away from crossings of components the nearby surfaces have smoothly bounded charts, allowing the mean-value bound $O(\sqrt{A_s})$ on fixed compact interior paths. At crossings the map is $z^a w^b=s$ after absorbing a unit. The necks are finite covers of annuli of logarithmic lengths $O(1+|\log |s||)$. Indeed on a component one can parametrize by $z=z_0\zeta^{b/d}$, $w=w_0\zeta^{-a/d}$, where $d=\gcd(a,b)$ and $z_0^aw_0^b=s$. The fixed bounds on $|z|,|w|$ give the logarithmic length bound directly. For a holomorphic differential on such an annulus, averaging over rays and using Cauchy--Schwarz in the logarithmic radial coordinate gives a ray with absolute integral bounded by the asserted expression. Join its ends in the fixed-width end collars with bounded angular winding, where the mean-value bound applies. The topological choices can be fixed along a radial ray in the base, using the same chains of components and a bounded choice of the end angles. Changing among bounded windings adds only finitely many combinations of absolute periods. This also proves the bound for any initially fixed finite list of relative arcs by subtracting absolute cycles. One may work after finite base change in this argument since the lengths only change by a constant factor. With $p_i=\int_{\xi_i}\omega_s$ and $L_s=1+|\log|s||$, the resulting inequality is
\[
 A_s\le C\biggl(1+\sum_i|p_i|^2+\sqrt{A_sL_s}\biggr).
\]
Now $C\sqrt{A_sL_s}\le (A_s+C^2L_s)/2$, so \eqref{eq:all-F4local-1} implies \eqref{eq:all-F4local-5}.

At a point where $h(0)\ne0$ formula \eqref{eq:all-F4local-4} can be written as a unit times $dx/P_y$ on the curve, since the correction from $\beta_s$ changes its numerator by multiples of the two first derivatives of $P$. After shrinking the bidisk the absolute value of this unit has a uniform positive lower bound. Thus on every unbranched sheet the area density is bounded below by a positive constant times $|P_y|^{-2}$ times Euclidean area in $x$. Branch values have measure zero. In each of the following cases integration gives a lower bound contradicting \eqref{eq:all-F4local-5}.

\begin{enumerate}
\item If $P=y^2+Q(x,s)$ with $Q$ of order at least three in $(x,s)$, use $|x|\le |s|$. Then $|P_y|=O(|s|^{3/2})$ on the curve and $A_s\ge c/|s|$.
\item If $P=y^2+Q(x,s)$ with $Q=O(|s|^2)$ for $|x|\le |s|^{1/2}$, one has $|P_y|=O(|s|)$ there and again $A_s\ge c/|s|$.
\item Suppose $P$ has order at least three in $(x,y,s)$. Put $m=\operatorname{ord}_{(x,y)}P_0\ge3$, finite since the central singularity is isolated. Choose $y$ with nonzero pure $y^m$ coefficient in $P_0$. Set $\rho=|s|^{1/(m-2)}$. On $|x|\le\rho$, $|y|\le C\rho$ one has
\displaybox{
 P-P_0=O\!\left(|s|(|x|+|y|)^2+|s|^2(|x|+|y|)+|s|^3\right),
 \qquad P_y=O(\rho^{m-1}).
}
On $|y|=C\rho$ the pure term of degree $m$ dominates the other terms for large fixed $C$ and then small $|s|$. Indeed the remaining terms of degree $m$ in $P_0$ are bounded by $O(C^{m-1}\rho^m)$, the parameter terms by $O(C^2\rho^m)$, and the higher central terms are $o(\rho^m)$ for fixed $C$. Hence there are $m$ small roots counted with multiplicity. Integration gives $A_s\ge c\rho^{2-2(m-1)}=c|s|^{-2}$.
\end{enumerate}
\subsection{Applying the estimate}
At every relevant point of a special threefold section some $x_i$ is nonzero, since the vertex of the Eckardt model is smooth for a general member of any parameter divisor. Choose that numerator in the residue argument. For a general hyperplane through a singular centre the singularities of the special section are isolated. This follows by Bertini away from the centre for both cubics and from the explicit equations over the centre, where there is one point or a pair. Thus the residual plane-curve singularities in the splitting argument are isolated.

First let $p\in\operatorname{Sing}D$ with $L(p)\ne0$. The quadratic rank of the full equation is $\rk Q_{D,p}+1$, where $Q_{D,p}$ is the quadratic part of $D$ at $p$. If $\rk Q_{D,p}$ is one or two, restriction to a general hyperplane through the centre preserves the full rank. By the parametric Morse lemma split off two or three squares, respectively, with the transverse parameter $s$ retained. The residual series has order at least three, including in $s$. Indeed the family of sections near the point is parametrized by solving the pencil equation for one ambient affine coordinate, with $s$ as the last coordinate. The Hessian rank in all variables is therefore the ambient rank, already exhausted on the central section. Writing two squares as $uv$, rank one on $D$ gives case (c) above and rank two gives case (a). Likewise, at a singular point of $\Sigma$ smooth on $D$, the expression after \eqref{eq:all-F4local-3} adds a hyperbolic plane to the hyperplane section of $\Sigma$. Ranks zero and one on $\Sigma$ give the same two contradictions.

It remains to exclude simultaneous singularities, that is $p\in\operatorname{Sing}D$ with $L(p)=0$. If the quadratic rank on $D$ is at least three, its restriction to a general hyperplane through $p$ has rank three. Split these three squares, leaving $t$ and the parameter $s$. In local affine coordinates the original equation has the form $F(z,s)+t^2L(z,s)$, where $z$ is a triple, $F$ has order at least two, and $L$ vanishes at the origin. The critical solution in the three variables $z$ is $O(|s|+|t|^2)$, by the implicit function theorem. Substitution gives a residual series of size $O(|s|^2)$ when $|t|\le |s|^{1/2}$. This contradicts \eqref{eq:all-F4local-5} by case (b).

Finally suppose the rank on $D$ is two. A general hyperplane through $p$ preserves this rank. Since $t^2 L$ has order at least three, the full quadratic rank including the parameter is two. Splitting off $uv$ leaves a plane equation of order at least three in the two remaining variables and the parameter. Case (c) contradicts \eqref{eq:all-F4local-5}, even if the central cubic term vanishes.

Writing $Q_{D,p}$ and $Q_{\Sigma,p}$ for the local quadratic parts at the respective singular points, we have proved
\displaybox{\operatorname{Sing}D\cap\{L=0\}=\varnothing,\qquad
  \rk  Q_{D,p}\ge3,\qquad
  \rk  Q_{\Sigma,p}\ge2 .}
Every generic linear section degeneration at one of these points is therefore nodal or an exchanged pair of nodes on the cubic side. The anti monodromy is unipotent, so every actual linear discriminant component is nodal on the original fibration. The argument allows higher orders of the smoothing parameters.

\section{Simultaneous degenerations in the Eckardt construction}\label{sec:all-F4mod}

To exclude the remaining triality cases, we prove that the $N_4$ nodal hyperplanes of weight four yield distinct nonzero elements of $2S$ and use Subsection~\ref{sec:all-F4arith-sub4} to bound $|2S|$.

\subsection{Simultaneous nodal centres}
Write $F\subset\PP^4$ for the fixed cubic threefold, $L$ for the distinguished linear equation and $\Sigma=F\cap\{L=0\}$ for the fixed cubic surface. By Section~\ref{sec:all-F4local} we have

\begin{enumerate}
\item $\operatorname{Sing} F$ is disjoint from $\Sigma$.
\item The Hessian rank is at least three at every singular centre of $F$ and at least two at every singular centre of $\Sigma$. Ranks are measured in local ambient affine coordinates.
\end{enumerate}
For each singular centre $p$ its parameter hyperplane consists of sections through it. Over a general point of this hyperplane, the cubic threefold
$Y_b=\{t^2L+F=0\}\cap\{b=0\}$
has one ordinary node for a centre of $F$, or a pair of exchanged ordinary nodes for a centre of $\Sigma$. Indeed the local Hessian of $F$, respectively $\Sigma$, has corank at most one. Its restriction to a general hyperplane through the centre is nondegenerate. In corank one the chosen hyperplane is complementary to the radical. In the first case $L(p)\ne0$ and the term $t^2L$ supplies the fourth square. In the second case, at the two solutions of $dF+t^2dL=0$, both with $t\ne0$, the extra variables $L,t-t_0$ give a nondegenerate hyperbolic plane. The Eckardt point itself is smooth for $b\ne L$. Elsewhere apply Bertini to both sections.

\begin{lemma}\label{lem:exc-centres}
Let $p,q$ be distinct singular centres. At a general parameter in the intersection of the corresponding two hyperplanes the following hold.
\begin{enumerate}
\item The only singularities of $Y_b$ are the nodes over $p$ and $q$ described above.
\item The two vanishing directions in anti-invariant rational homology are independent.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $R_{pq}$ for the joining line. If both centres are on $F$ as singularities, the line is contained in $F$ by multiplicity. Its direction is not in the radical of the Hessian at either endpoint. Indeed along it the gradient of the cubic is a vector of quadrics vanishing at both endpoints. Vanishing also to order two at one endpoint would make the entire line singular. The same reasoning works for two singularities of $\Sigma$ inside its ambient three-space. In either case the projective tangent hyperplane is constant on the open joining line, and a general section through the line avoids tangency there. In addition, for two singularities of $F$, the point $R_{pq}\cap\{L=0\}$ cannot be singular on $\Sigma$. Otherwise the tangent hyperplane of $F$ there would equal $\{L=0\}$, although it contains a line not lying in that hyperplane. The restriction of $b$ to $\{L=0\}$ varies over all planes through that point. For two singularities of $\Sigma$, smooth points of $F$ along the line have at most a one-dimensional family of tangent hyperplanes, which can again be avoided since hyperplanes through the line in $\PP^4$ form a plane.

In the mixed case let $p$ be singular on $F$, $q$ singular on $\Sigma$. Since $dF(q)(p)\ne0$, the line is not in $F$ and the zero at $q$ is simple. Thus the zero at $p$ has multiplicity exactly two, so its direction is not in the Hessian radical there. The restriction of $b$ to $\{L=0\}$ varies over all planes through $q$. These checks and Bertini prove the asserted description. In particular the joining line contains no further singular centre. For two singularities on the same cubic, a third singular point on the line would force all the quadratic partial derivatives to vanish identically there. In the mixed case the intersection multiplicities at the two given points already total three, and the line meets $L=0$ only at $q$. To verify nondegeneracy with the prescribed direction, let $Q$ be the quadratic form and $v$ the direction of $R_{pq}$ at the centre. In corank one, $v\notin\operatorname{rad}Q$, so a general hyperplane containing $v$ is complementary to $\operatorname{rad}Q$. For nonsingular $Q$ the restriction to $\ker\alpha$ is singular precisely when $Q^{-1}(\alpha,\alpha)=0$. The linear condition $\alpha(v)=0$ does not imply this equation, since a quadratic form of rank at least three has no linear factor.

For a cubic threefold $Y_0$ with $a\le4$ ordinary nodes as its only singularities, the dimension of the space of relations among its vanishing spheres equals $b_4(Y_0)-1$. Indeed the specialization from a smoothing collapses the disjoint vanishing spheres, by the local Morse models. Writing $V_j$ for the vanishing spheres, the exact sequence is
\[
 0\longrightarrow H_4(Y_{\rm sm},\QQ)
 \longrightarrow H_4(Y_0,\QQ)
 \longrightarrow \bigoplus_{j=1}^a H_3(V_j,\QQ)
 \longrightarrow H_3(Y_{\rm sm},\QQ).
\]
This follows by excision or by collapsing the spheres, as they have no fourth homology. The first term has dimension one by Lefschetz and duality and is generated by a hyperplane section. The sequence is equivariant under the involution for our family.

By \cite[Introduction]{Dol16}, projection from one node gives a curve $C$ of bidegree $(3,3)$ on its smooth tangent quadric and $b_4(Y_0)$ is the number of irreducible components of $C$. Indeed the blowup of the node is the blowup of $\PP^3$ along $C$, with local equation $uv=f$ above $C$, where $f=0$ defines $C$ on the quadric. Thus $C$ is reduced with exactly $a-1$ ordinary nodes. If $C$ has $c$ irreducible components, the exceptional divisor $E$ of the blowup of $\PP^3$ is a projective-line bundle over $C$ since $C$ is a complete intersection. Write $\widehat Y$ for the common blowup. The relative homology of $(\widehat Y,E)$ agrees with that of $(\PP^3,C)$ by collapsing the closed subsets. Since $H_j(C,\QQ)=0$ for $j>2$, the relative groups in degrees five and four are $0$ and $\QQ$, respectively. The degree-four generator lifts by the strict transform of a general plane. The exact sequence therefore gives
$b_4(\widehat Y)=b_4(E)+1=c+1$.
Collapsing the exceptional quadric over the chosen node lowers $b_4$ by one. The quadric has zero third homology and its fundamental class is nonzero in $\widehat Y$ by intersection with the square of an ample class. A nontrivial splitting into bidegrees $(u,v)+(3-u,3-v)$ has intersection $3u+3v-2uv\ge3$, with equality only for a ruling line and the residual class. The residual class is ample, of bidegree $(2,3)$ or $(3,2)$. For $a=4$ it cannot split further since its divisor is connected and all three nodes have been accounted for. Consequently $b_4(Y_0)=1$ for $a\le3$ and $b_4(Y_0)\le2$ for $a=4$.

Four nodes occur only for two singularities of $\Sigma$. They lie in the invariant plane spanned by the joining line and the Eckardt point, entirely in $Y_b$. This plane contributes an invariant class independent of a hyperplane. Indeed blow up all the nodes. In rational degree-four homology the kernel of pushforward is generated by the exceptional quadrics by the exact sequence of the pair. The blowup is smooth and each exceptional quadric has normal bundle $\cO(-1,-1)$. The strict transform of the plane cuts one such quadric in a ruling line, whereas pullbacks of hyperplanes and the exceptional divisors restrict in the span of $(1,1)$. Thus even in this case all relations among vanishing spheres are invariant. At a node over a singularity of $F$ the involution acts by minus one on the vanishing sphere, since it inverts one quadratic coordinate. At a pair of exchanged nodes take the difference of exchanged vanishing spheres. In the direct sum of the local groups the two anti-invariant classes so obtained have disjoint supports and are independent. Since the kernel of the map to global homology is invariant pointwise, their images remain independent.
\end{proof}

Now use the rational identification with the original abelian variation furnished by the reconstruction. The period argument in Section~\ref{sec:all-F4local} identifies the rational local systems on the common open. Over any additional omitted divisors where both systems extend, continuation is unique since removing those divisors induces a surjection on fundamental groups. All nearby vanishing spheres lie in disjoint nodal Milnor balls. The local monodromy is therefore generated by commuting transformations fixing the individual vanishing cycles. The nontrivial anti-invariant moving lines of the two meridians are the lines of the corresponding cycles or differences of cycles. Indeed each node has just one local smoothing parameter pulled back to the family, with the two exchanged nodes sharing their vanishing divisor. There is no branch common to the two distinct centres, since the local smoothing parameter at each centre vanishes set-theoretically on just its parameter hyperplane near this general point.

To see this in local coordinates, eliminate the nondegenerate hyperplane variables in the fixed hypersurface by the parametric Morse lemma. On moving the hyperplane normally by $s$ while allowing its slope to vary, the critical value has leading term a nonzero multiple of $s^{\mu+1}$ where $\mu$ is the Milnor number of the fixed hypersurface singularity. More precisely, for each slope $a$ the splitting gives $Q_a(z)+\psi_a(s)$, where $Q_a$ is nondegenerate. The local Jacobian algebra is isomorphic to $\CC\{s\}/(\psi'_a)$. Its dimension is $\mu$, independently of $a$, since the change of slope is an invertible analytic change of ambient coordinates. Hence $\ord_s\psi_a=\mu+1$ for every nearby slope for which the Hessian restriction stays nondegenerate. This applies on $F$ or on $\Sigma$, respectively. In particular the smoothing function in slope parameters $a$ is $s^{\mu+1}U(s,a)$ for a unit $U$, after shrinking. The reduced discriminant is therefore the union of the two transverse parameter hyperplanes at this point.

On the anti-invariant part a single nodal sphere gives a nonzero transvection power. For exchanged spheres $\delta_1,\delta_2$ with the involution taking the first to the second, their product of Picard--Lefschetz transformations has difference from the identity on anti vectors $x$ equal, up to the common orientation sign, to $\frac{\mu+1}{2}(x,\delta_1-\delta_2)(\delta_1-\delta_2)$. The two directions found in Lemma~\ref{lem:exc-centres} are independent and orthogonal because the local balls are disjoint. Thus the two commuting meridians fix both primitive axes in the original integral lattice.

No further discriminant divisor of the original fibration can pass through this general intersection point. Its meridian would have trivial monodromy on the smooth cubic family and hence on the original variation, contrary to the local fibre models. For each axis the moving image in $\Lambda$ is saturated by the rank-one model, and the toric vector field vanishes on the nodal stratum. With the given section all hypotheses of Lemma~\ref{geo:joint} hold. Hence the integral moving generators $e_p,e_q\in\Lambda$ are a primitive pair. In particular
$e_p/2\ne e_q/2\pmod\Lambda$.

\subsection{Counting the weights equal to four}\label{sec:all-F4mod-sub2}
By Section~\ref{sec:all-F4local}, every linear discriminant component comes from a singular centre and every weight four occurs at a linear component. Each such centre gives just one weight by the nodal model. For a nodal weight four, Subsection~\ref{sec:parabolic-sub1} gives $e/4\bmod\Lambda\in S$ of order four. Its double $e/2\bmod\Lambda$ is therefore nonzero in $2S\subset G$. As an element of the invariant group it is independent of the choice of path from a reference fibre. By the primitivity just proved all these elements are distinct. Hence
$N_4\le |2S|-1$.
Use the table in Subsection~\ref{sec:all-F4arith-sub4}. If $N_4=4$, the inequality $2\log_2 |2S|\le N_4$ in that section gives $|2S|\le4$, a contradiction. Otherwise the orientation is $g=1$, so the divisor bound of Subsection~\ref{sec:all-F4arith-sub1} gives $8|2S|\le d$. For $N_4=8$ the table gives $d\le32$, hence $|2S|\le4$. For $N_4=12$ it gives $d=64$, hence $|2S|\le8$. Both contradict the displayed inequality. This exhausts all 31 rows.

\section{Proof of the main theorem}\label{sec:conclusion}
In this section, we deduce Theorem~\ref{thm:main} from the deformation theorem of Part~I and the analysis of the monodromy of the lines in Part~II.

\begin{proof}[Proof of Theorem~\ref{thm:main}]\leavevmode\phantomsection\label{pr:thm:main}
If $n=1$, then $\sigma$ trivializes the canonical bundle. For $n=2$ the assertion follows from Proposition~\ref{prop:fourfold-type}. Suppose $n\ge3$. By Theorem~\ref{st:main}, a deformation of $X_0$ admits a projective Lagrangian fibration over $\PP^n$ with a rational section. For $n=3$ apply Theorem~\ref{thm:six}.

Assume $n\ge4$. By Propositions~\ref{prop:section} and~\ref{prop:rank2}, and deformation equivalence of birational hyper-K\"ahler manifolds \cite{Huy99}, we may work with a projective Lagrangian fibration $f\colon X\to B=\PP^n$ with a regular section and $\rho(X)=2$. We take a very general period on the two hyperplanes in the proof of Proposition~\ref{prop:rank2}. This is possible since $r=b_2(X)=b_2(X_0)\ge5$. The geometric fibres in codimension one are integral by Lemma~\ref{lem:integral}. Let $U\subset B$ be the smooth locus of the fibration, $\Lambda$ the first integral homology system there and $K$ the kernel of its primitive fibre polarization. Then $G=K^{\pi_1(U)}$ acts by translations as in Section~\ref{sec:torsor}. Since $G\subset(\Lambda_{\QQ}/\Lambda)^{\pi_1(U)}$, Proposition~\ref{gn:fixed} applies to $G$ along each hyperplane component of $B\setminus U$.

\par\smallskip\emph{Step 1. The variable lattice.}
By Proposition~\ref{prop:variation} and Corollary~\ref{cor:hodge}, the period map has generic rank $n$ and the very general fibre is simple with full symplectic Hodge group. For a general line $C\subset B$ write $j\colon C\cap U\hookrightarrow C$ and $N=\sum_{p_i\in C\setminus U}\rk(T_i-1)$, where $T_i$ is the local monodromy at $p_i$. Put
\[
 L=H^1(C,j_*\Lambda)/\mathrm{tors},\qquad
 T_{\QQ}=\mathrm{IH}^1(B,\Lambda_{\QQ})\subset L_{\QQ},\qquad W=T_{\QQ}^\perp .
\]
By Sections~\ref{sec:parabolic}--\ref{sec:radon}, $\rk L=N-4n$ and $T_{\QQ}\simeq\NS(X)_{\QQ}^\perp$. Proposition~\ref{gn:line} gives a nonlinear discriminant component and absolute irreducibility on $W$. A general tangency gives a nonzero arc by Subsection~\ref{sec:parabolic-sub5}. The monodromy is finite since it preserves the definite lattice $L\cap W$.

Change the sign of the pairing on $W$ to make it positive. For an arc of weight $y$, let $R$ be the integral span of its orbit. By Section~\ref{sec:parabolic}, the arc has square $2y$ and pairs with $L$ in $y\ZZ$. After division of the form by $y$, $R$ is an integral lattice generated by roots of square two and $R\subseteq L\cap W\subseteq\pr_W L\subseteq R^\vee$.
Here $R^\vee$ is the dual for the divided form. Irreducibility implies that the line monodromy permutes the irreducible factors of $R$ transitively. The factors are simply laced. The argument below allows the local action at a tangency to be a rotation of a root plane.

\par\smallskip\emph{Step 2. The ranks of the evaluations.}
Fix a very general $b\in U$. Let $Y$ be the normalization of $\PP(T_bB)$ in the cover trivializing $W$. The monodromy comparison in Section~\ref{sec:all-radonhigher} gives the full line group on this space of directions. By Section~\ref{sec:all-linecomparison} and Lemma~\ref{lem:star-extension}, each $v\in W\cap L^\vee$ gives a morphism $\nu_v\colon Y\to X_b^\vee$. For $v\in W$ define its rank to be the generic rank of $\nu_{av}$ for any positive integer $a$ with $av\in L^\vee$. Additivity and étaleness of multiplication by a nonzero integer make this independent of $a$.

Write $m=n-1$ and $w=\dim W$. Lemma~\ref{lem:star-trace} and the bound $N\le6(n+3)$ in Section~\ref{sec:all-ineq} give $m\le w=N-4n-r+2\le 2n+20-r$.
We use the following consequences of Sections~\ref{sec:all-cubic}--\ref{sec:all-exceptions}.
\begin{enumerate}
\item If the line group permutes a rational basis up to sign, each basis vector has rank one.
\item For an orthogonal decomposition into nonzero rational subspaces permuted transitively by the line group, the joint evaluation of a summand of dimension $l\ge2$ has rank one or $m$. In the latter case $l\ge m$ and there is only one summand.
\end{enumerate}
For rank one the incidence construction in Section~\ref{sec:all-groups} associates to each label a hyperplane containing the corresponding line. These hyperplanes sweep out a nondegenerate surface in $B^\vee$. Several labels may determine the same point of this surface.

\par\smallskip\emph{Step 3. The irreducible factors.}
The irreducible factors of $R$ are isomorphic by transitivity. We apply the classification of simply laced root systems.
\begin{enumerate}
\item Proposition~\ref{prop:signed-exclusion} excludes a signed permutation representation. This treats $A_1$, $A_3=D_3$, $D_l$ for $l\ge5$ and $D_4$ with an invariant frame.
\item Suppose the factors are $A_{p-1}$ with $p=3$ or $p\ge5$. Realize each factor in the standard coordinates of $\QQ^p$ and take the weights $e_i-p^{-1}\sum_j e_j$, including their negatives if the diagram sign occurs. They have rank one by Section~\ref{sec:all-block} and Lemma~\ref{lem:signed-rank}. For $p=3$ the whole factor has rank one since $2<m$. The permutation action within each factor is primitive by Section~\ref{sec:all-groups}. Distinct positions give a single ordinary permutation block by Lemma~\ref{lem:distinct-positions}. For coincident positions, Section~\ref{sec:all-Ablocks} reduces the problem to triples over a cubic cone for $n=4$ and excludes the ordinary triple by adjunction. Proposition~\ref{prop:no-signed-triples} excludes the signed triple.
\item If there are repeated factors of type $E_l$ or $D_4$, each has joint rank one by Step~2. A position would then have multiplicity at least the rank of a factor, whereas the normal Morse rank bound of Section~\ref{sec:all-Ablocks} gives at most two. For a single $D_4$ factor, Proposition~\ref{prop:exc-triality} supplies an invariant frame, excluded in (a).
\item For a single $E_l$ factor, Sections~\ref{sec:all-exceptions} and~\ref{sec:all-groups} give the even Weyl group as a subgroup of the line group. Proposition~\ref{prop:exc-E} then gives $l=6$, $n=5$ and $\mathrm{OG10}$-type.
\end{enumerate}

\par\smallskip\emph{Step 4. The ordinary case.}
It remains to treat $R=A_{p-1}$ with $p=w+1\ge n\ge4$. Since $A_3$ was excluded, $p\ge5$. The position map is birational by Section~\ref{sec:all-Ablocks}. Proposition~\ref{prop:minimal-ordinary} gives a K3 surface or an abelian surface. Proposition~\ref{prop:ordinary-conclusion} identifies the corresponding deformation types as $\mathrm{K3}^{[n]}$ and $\mathrm{Kum}^{[n]}$, respectively.

Finally, for $n\ge2$ the two infinite series have second Betti numbers $23$ and $7$ \cite{Bea83}. For $\mathrm{OG6}$ and $\mathrm{OG10}$ the second Betti numbers are $8$ and $24$ \cite{Rap07,Rap08}. Thus the alternatives are mutually exclusive.
\end{proof}

\end{document}